\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[american]{babel}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=14cm,vmargin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage[prevent-all]{widows-and-orphans}
\usepackage{needspace}
\AddToHook{cmd/section/before}{\Needspace{11\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{9\baselineskip}}
\AddToHook{cmd/paragraph/before}{\Needspace{4\baselineskip}}
\usepackage[section]{placeins}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usepackage{mathrsfs}
\usetikzlibrary{plotmarks,arrows.meta}
\definecolor{Clev}{HTML}{0072B2}\definecolor{Ctraj}{HTML}{B34F00}
\tikzset{
  lev/.style={Clev,line width=.7pt,line join=round},
  lowb/.style={Clev,line width=.4pt,line join=round},
  band/.style={Clev!22},
  traj/.style={Ctraj,line width=.5pt,dash pattern=on 3pt off 1.6pt},
  front/.style={black,line width=1.7pt,line cap=round},
  face/.style={black,line width=.8pt},
  ax/.style={black,line width=.35pt,-{Stealth[length=4pt]}},
  aux/.style={black!55,line width=.35pt},
  open pt/.style={draw=black,fill=white,line width=.6pt},
  hal/.style={fill=white,inner sep=1pt}}
\tikzset{every picture/.append style={every node/.append style={font=\footnotesize,inner sep=2pt}}}
\usepackage{stmaryrd}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Entropic time in Lorentzian geometry: regularity and discontinuities},pdfauthor={Benoit Vignali},pdfsubject={MSC2020: 35B65, 53C50, 06A07, 35J62, 60F10},pdfkeywords={causal sets, time functions, Lorentzian geometry, regularity of maximizers, functions of bounded variation, variational principle, linear extensions},pdflang={en-US},pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksdepth=2}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{mainthm}{Theorem}
\newtheorem{maincor}[mainthm]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\cS}{\mathcal{S}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}

\title{Entropic time in Lorentzian geometry: regularity and discontinuities}
\author{Benoit Vignali\\ Independent researcher, France\\ ORCID: \href{https://orcid.org/0009-0007-3541-4077}{0009-0007-3541-4077}\\ \href{mailto:b.vignali.research@gmail.com}{\texttt{b.vignali.research@gmail.com}}}
\date{Version 3, December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let $\rho$ be a probability density with compact support and finite entropy, $\int\rho\,|\log\rho|<\infty$, on a globally hyperbolic spacetime. Sample $N$ independent points with density $\rho$, and choose uniformly at random a linear extension of the resulting causal set, that is, a total order compatible with causality. As $N\to\infty$, the ranks divided by $N$ converge in the mean to a deterministic function $\tau^*$, the entropic time of $\rho$. It maximizes $\int\rho\log|\nabla\tau|$ among functions $\tau$ with values in $[0,1]$ that never decrease toward the future, and it is the unique maximizer up to null sets of the sampling measure. This convergence and our other results on random orders rest on a companion paper, which establishes limit shapes for uniform linear extensions of sprinkled causal sets. The Euler--Lagrange equation of $\tau^*$ is elliptic for timelike gradients and degenerates at the light cone. We prove regularity theorems for $\tau^*$ on the closed region between two disjoint smooth compact spacelike Cauchy hypersurfaces. If $\rho$ is smooth and positive, $\tau^*$ is smooth up to the boundary, with timelike gradient. If $\rho$ is only bounded between two positive constants, $\tau^*$ is a Sobolev function and solves the equation weakly; with one of these bounds alone, the equation can fail. Under both bounds, $\tau^*$ is H\"older continuous in spacetime dimension $D\le4$, but for every $D\ge5$ it can be discontinuous along a segment of a light ray, even in flat geometry. If $\rho$ is continuous and positive, $\tau^*$ is continuous in every dimension. The random orders detect discontinuities: under both bounds, on an open subset of the interior, the ranks converge locally uniformly in probability if and only if $\tau^*$ is continuous there. In causal diamonds of Minkowski space with constant density and $D\ge3$, we prove that $\tau^*$ is smooth in the interior and has a Gaussian profile near the sphere where the null faces meet.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 35B65, 53C50; Secondary 06A07, 35J62, 60F10.\par
\par}

\clearpage
\section{Introduction}\label{sec:introC}

\subsection{Random orders and their time}

Random points in a spacetime, ordered by causality, carry no clock. They carry only a partial order: some points are born before others, and many pairs are not comparable. Choose at random one of the total orders compatible with this partial order, all equally likely. When there are many points, almost all choices give most of them nearly the same relative birth rank. The random order has produced a time.

This time is a deterministic function $\tau^*$ on the spacetime region, the \emph{entropic time}. It maximizes an entropy, and formally it solves a degenerate elliptic equation. Al-Jiddah~\cite{AJ26} proposed a logarithmic entropy of this kind for constant density. The companion paper~\cite{ArtA} proves that the maximizer is unique and that the ranks converge to it in the mean. Here we ask how regular it is, and where regularity stops. The question matters on both sides. For the equation, it decides whether the variational problem has a classical solution at all. For the random order, it decides whether all ranks are predictable or only most of them, and whether the sets of points born before a given stage end on smooth spacelike slices.

We answer as follows. For smooth positive densities of points, $\tau^*$ is smooth up to the boundary, with timelike gradient, between any two disjoint smooth spacelike Cauchy hypersurfaces with compact sections. For constant density, this leads to a proof of part (a) of a conjecture of Al-Jiddah~\cite{AJ26} for these regions (details after Corollary~\ref{mcor:birth}). If the density is only bounded above and below, the gradient is slightly better than integrable and the equation still holds weakly. Whether $\tau^*$ is then continuous depends on the dimension of spacetime: it is in dimension at most four, and it need not be from dimension five on. If one of the two bounds is dropped, the equation itself can fail. In our examples these failures come from segments of light rays, and for discontinuities under two bounds there is no other possibility: each of them lies on a null segment of discontinuities. Finally, under two density bounds, the random order detects the discontinuities: on an open subset of the interior, the ranks converge locally uniformly in probability if and only if $\tau^*$ is continuous there, and the largest jump of $\tau^*$ is the threshold below which deviations of some rank are no longer exponentially unlikely.

The precise statements come next. No knowledge of causal sets is needed to read them, and very little Lorentzian geometry. In flat space $\R\times\R^{D-1}$ the metric is $dt^2-|dx|^2$, and a curve is \emph{causal} if its speed is at most one. A point precedes another if a future causal curve joins the first to the second. The points that follow $P$ fill a solid cone, bounded by the light rays, or \emph{null} lines, issued from $P$. A direction is \emph{timelike} if it or its opposite points inside the cone, null if it lies on the boundary, and \emph{spacelike} otherwise; a spacelike hypersurface is, locally, a graph $t=a(x)$ of slope less than one. A general spacetime has such a cone at every point, and the order depends only on these cones. A \emph{Cauchy hypersurface} is met exactly once by every inextendible causal curve; a spacetime that has one is \emph{globally hyperbolic}.

\subsection{Main results}

\paragraph{The setting.} Let $(M,g)$ be a smooth globally hyperbolic spacetime of dimension $D\ge2$ and signature $(+,-,\dots,-)$, with compact Cauchy hypersurfaces. Let $\Sigma_0$ and $\Sigma_1\subset I^+(\Sigma_0)$ be smooth spacelike Cauchy hypersurfaces, where $I^+(\Sigma_0)$ is the set of points reached from $\Sigma_0$ by future timelike curves, and let $\cR$ be the compact region between them; we call $\Sigma_0$ and $\Sigma_1$ its \emph{faces}. Let $\rho$ be a probability density on $\cR$ for the volume $d\mathrm{vol}_g$, positive almost everywhere and of finite entropy, $\int_\cR\rho|\ln\rho|\,d\mathrm{vol}_g<\infty$. The \emph{entropic time} $\tau^*$ of $(\cR,g,\rho)$ is the maximizer of
\[
\cS_\rho[\tau]=\int_\cR\rho\Bigl[\frac12\ln q(\nabla\tau)-\frac1D\ln\rho\Bigr]d\mathrm{vol}_g,\qquad q(p)=g^{-1}(p,p),
\]
among the functions $\tau:\cR\to[0,1]$ that are non-decreasing along future causal curves. Such functions have bounded variation, and $\nabla\tau$ denotes the absolutely continuous part of the gradient, a covector; in~\eqref{eq:ELC} below its index is raised with $g$. The maximizer exists and is unique up to null sets (Theorems~\ref{thm:Exist} and~\ref{thm:suppE}).

It describes random orders as follows. Take $N$ independent points with density $\rho$, ordered by causality. A \emph{birth order} is a linear extension of this causal set, that is, a total order in which every point comes after its causal predecessors; we choose it uniformly at random. As $N\to\infty$, the ranks divided by $N$ concentrate on $\tau^*$, in the mean: the average over the sample of their distance to $\tau^*$ tends to $0$ in probability. This was proved in~\cite{ArtA} for toric sections and for causally convex regions of Minkowski space, with continuous positive densities; Section~\ref{sec:sections} extends it to every compact section, and Section~\ref{sec:support} to every density of finite entropy. Among all functions that are monotone along causal curves, $\tau^*$ is the one that the counting of birth orders selects. If $e(X_N)$ is the number of birth orders of the cloud $X_N$, then, for continuous positive densities, almost surely
\[
\ln e(X_N)=\ln N!-\tfrac1DN\ln N+N\bigl(c_D+\sup\cS_\rho\bigr)+o(N),
\]
with $c_D$ depending only on $D$ (\cite{ArtA}; Theorem~\ref{thm:secconc}). The form of the entropy can be guessed as follows. The number $e(X_N)/N!$ is the volume of the set of increasing labelings $X_N\to[0,1]$. Suppose that the labels follow a profile $\tau$ whose differential is timelike. In local inertial coordinates at $x$, with the time axis normal to the level set of $\tau$, a box of side $(N\rho(x))^{-1/D}$ contains on average about one other point. This suggests that the label of $x$ can move freely in an interval of length about $q(\nabla\tau)^{1/2}(N\rho)^{-1/D}$. The logarithm of the product of these lengths is $N\cS_\rho[\tau]-\frac1DN\ln N$, up to a multiple of $N$.

Formally, $\tau^*$ solves
\begin{equation}\label{eq:ELC}
\operatorname{div}\Bigl(\rho\,\frac{\nabla\tau}{q(\nabla\tau)}\Bigr)=0,\qquad\tau=0\text{ on }\Sigma_0,\quad\tau=1\text{ on }\Sigma_1,
\end{equation}
the equation of $0$-harmonic time functions for the effective metric $\rho^{2/D}g$~\cite{BGMOS24,Oha26}. The word ``formally'' is part of the problem. The equation is elliptic where $\nabla\tau$ is timelike, and it degenerates as $\nabla\tau$ approaches the light cone. The constraint of monotonicity may be active, and a priori $\tau^*$ is only a function of bounded variation; the examples below show that~\eqref{eq:ELC} can fail.

\paragraph{Smooth data.} The first theorem says that nothing goes wrong for smooth data between spacelike faces, in any dimension.

\begin{mainthm}[Classical solutions]\label{mthm:CQ1}
Let $(M,g)$ be a smooth globally hyperbolic spacetime of dimension $D\ge2$ with compact Cauchy surfaces, $\cR$ the region between two smooth spacelike Cauchy hypersurfaces $\Sigma_0$ and $\Sigma_1\subset I^+(\Sigma_0)$, and $\rho\in C^\infty(\bar\cR)$ positive. Then $\tau^*$ is $C^\infty$ up to the boundary and $d\tau^*$ is timelike on $\bar\cR$.

Moreover, if $\Sigma_0$ and $\Sigma_1$ are graphs in a fixed ambient slab, the tilt of $\nabla\tau^*$, that is, the hyperbolic angle between $\nabla\tau^*$ and the observer field $\nabla T/|dT|$ of a fixed temporal function $T$ of the slab, is bounded by a constant that depends only on the ambient data listed in setting~(S), \S\ref{sec:Q1setting}. These are $D$, the geometry of the slab with its atlas and with $T$, the numbers $\min\rho$, $\max\rho$ and $\|d\ln\rho\|_\infty$ on $\cR$, and a lower bound for the spacelikeness of the two graphs. It does not depend on their curvature or on the distance between them.
\end{mainthm}

This is Theorems~\ref{thm:Q1}, \ref{thm:D2} and~\ref{thm:GT}. No symmetry, smallness, curvature or energy condition is assumed. Because the tilt bound ignores the curvature of the faces and their separation, it passes to the limit: it holds between uniformly spacelike Lipschitz graphs that may touch (Section~\ref{sec:graphs}), and it leads to the sharp modulus of continuity $d\log(1/d)$ of the gradient when $\ln\rho$ is only Lipschitz (Section~\ref{sec:lipschitz}).

\paragraph{Densities with two bounds.} Suppose now that $\rho$ is only measurable. Two bounds, with constants valid on the whole region, are enough for the equation.

\begin{mainthm}[Two density bounds]\label{mthm:Ccrit}
In the geometry of Theorem~\ref{mthm:CQ1}, let $\rho$ be measurable with $0<m\le\rho\le M$ almost everywhere. Then $\tau^*\in W^{1,1+\varepsilon}(\cR)$ for some $\varepsilon>0$ that depends only on $M/m$, and $\tau^*$ solves~\eqref{eq:ELC} weakly, with its boundary values in the sense of traces. One can take $\varepsilon=\frac13(M/m)^{-1/2}$, and the order $(M/m)^{-1/2}$ is optimal as $M/m\to\infty$. 

If we drop either one of the two bounds, no exponent $1+\varepsilon$ is guaranteed (Theorem~\ref{thm:bvsNoGain}), and more can fail:
\begin{enumerate}
\item[(a)] there are a density $\rho\ge c>0$ and a density $0<\rho\le C$ for which $\tau^*$ is continuous and Sobolev but~\eqref{eq:ELC} fails in the sense of distributions;
\item[(b)] in dimension $2$ there is a density $0\le\rho\le C$, smooth and positive off a null segment $\Gamma$, for which~\eqref{eq:ELC} holds in the sense of distributions but $\tau^*$ jumps across $\Gamma$, so that $\tau^*\notin W^{1,1}$; in dimension $D\ge3$ the product with a flat torus gives the same with the null strip $\Gamma\times\mathbb T^{D-2}$ in place of $\Gamma$.
\end{enumerate}
\end{mainthm}

This is Theorems~\ref{thm:bvW}, \ref{thm:bvsSharp} and~\ref{thm:cu5-9}, with the counterexamples of Theorems~\ref{thm:cu5-7} and~\ref{thm:cuJump}. A lower bound alone does not exclude a jump either, even if $\rho$ is also bounded on every compact subset of the interior $\cR^\circ$ (Theorem~\ref{thm:cuJumpLow}). What fails in (a) has a simple description. The mass $\rho\,d\mathrm{vol}_g$ is always carried from $\Sigma_0$ to $\Sigma_1$ by a family of causal trajectories, along which $\tau^*$ is the time parameter. Some of them may run along a light ray while $\tau^*$ stays constant, so that they use no time there. The flux that they carry on such a ray is singular; we call it the \emph{defect}. When $\rho>0$ almost everywhere, \eqref{eq:ELC} holds in the sense of distributions if and only if the defect vanishes (Proposition~\ref{prop:cu5-2}). A defect can occur without a jump, and a jump can occur without a defect.

\paragraph{A critical dimension.} Theorem~\ref{mthm:Ccrit} does not say whether $\tau^*$ is continuous, and its exponent is too small to give continuity by Sobolev embedding. The answer changes between dimensions four and five. Under two bounds the derivative of $\tau^*$ has no jump part, so discontinuity is understood through essential limits: $\tau^+(P)$ and $\tau_-(P)$ are the essential upper and lower limits of $\tau^*$ at $P$, and $\tau^*$ jumps at $P$ if $\mathsf j(P)=\tau^+(P)-\tau_-(P)>0$.

\begin{mainthm}[The dimension threshold]\label{mthm:Cthr}
Under the hypotheses of Theorem~\ref{mthm:Ccrit}, $\tau^*$ is H\"older continuous on $\bar\cR$ when $D\le4$, with exponent and constant depending only on the geometry and on $M/m$. For every $D\ge5$ there are a flat slab and a density bounded above and below for which $\tau^*$ is discontinuous along a null segment, although it belongs to $W^{1,1}$ and solves~\eqref{eq:ELC} weakly. In dimension $D\ge5$, $\tau^*$ is still continuous if $\nabla\tau^*\in L^{D/2}_{\mathrm{loc}}$. It
is continuous in every dimension when $\rho$ is continuous and positive on $\bar\cR$, and more generally, for a density with two bounds on the whole region, near every point where its local contrast is below an explicit constant $K(D)$ (Theorem~\ref{thm:thrK}, Corollary~\ref{cor:thrC}; $K(5)\approx322$).
\end{mainthm}

This is Theorems~\ref{thm:thr} and~\ref{thm:thrHol} and Proposition~\ref{prop:thrL}. The local contrast at a point is below $K(D)$ if, on some neighborhood of it, the essential supremum of $\rho$ is less than $K(D)$ times its essential infimum. The exponent $D/2$ is critical: the discontinuous examples of Theorem~\ref{thm:thr}(b) have $\nabla\tau^*$ in weak $L^{D/2}$. The set of discontinuities is a union of null segments, and its Hausdorff dimension can be any integer from $1$ to $D-4$ (Corollary~\ref{cor:thrH}). Theorem~\ref{thm:thrH} gives a weaker upper bound in general; whether $D-4$ is the maximum is open. In the local criterion the contrast is measured near the point, but the two bounds are still assumed on the whole region, and this cannot be dropped (Theorem~\ref{thm:cuJumpLow}). Figure~\ref{fig:meet}(b) shows how the level sets meet at a point of discontinuity.

\begin{figure}[t]\centering
\begin{tikzpicture}[scale=2.1,baseline=(c)]
  \coordinate (c) at (0,0);
  \fill[black!5] (0,-1)--(1,0)--(0,1)--cycle;
  \draw[lev] (0.0000,-0.8536) -- (0.0105,-0.8533) -- (0.0210,-0.8524) -- (0.0315,-0.8510) -- (0.0421,-0.8490) -- (0.0528,-0.8464) -- (0.0635,-0.8433) -- (0.0744,-0.8395) -- (0.0853,-0.8353) -- (0.0964,-0.8305) -- (0.1076,-0.8251) -- (0.1189,-0.8192) -- (0.1304,-0.8128) -- (0.1421,-0.8059) -- (0.1539,-0.7984) -- (0.1660,-0.7905) -- (0.1782,-0.7820) -- (0.1906,-0.7731) -- (0.2032,-0.7637) -- (0.2161,-0.7539) -- (0.2291,-0.7436) -- (0.2423,-0.7329) -- (0.2557,-0.7218) -- (0.2693,-0.7103) -- (0.2832,-0.6985) -- (0.2971,-0.6863) -- (0.3113,-0.6737) -- (0.3256,-0.6609) -- (0.3401,-0.6477) -- (0.3548,-0.6343) -- (0.3696,-0.6207) -- (0.3844,-0.6068) -- (0.3994,-0.5927) -- (0.4145,-0.5785) -- (0.4297,-0.5641) -- (0.4449,-0.5495) -- (0.4602,-0.5349) -- (0.4755,-0.5201) -- (0.4908,-0.5053) -- (0.5060,-0.4905) -- (0.5213,-0.4757) -- (0.5365,-0.4608) -- (0.5516,-0.4460) -- (0.5666,-0.4313) -- (0.5815,-0.4166) -- (0.5963,-0.4021) -- (0.6109,-0.3876) -- (0.6254,-0.3733) -- (0.6397,-0.3592) -- (0.6538,-0.3453) -- (0.6676,-0.3315) -- (0.6813,-0.3180) -- (0.6947,-0.3047) -- (0.7078,-0.2916) -- (0.7207,-0.2789) -- (0.7332,-0.2663) -- (0.7455,-0.2541) -- (0.7575,-0.2422) -- (0.7691,-0.2306) -- (0.7805,-0.2193) -- (0.7915,-0.2083) -- (0.8022,-0.1977) -- (0.8125,-0.1874) -- (0.8225,-0.1774) -- (0.8321,-0.1678) -- (0.8414,-0.1585) -- (0.8504,-0.1495) -- (0.8590,-0.1409) -- (0.8673,-0.1326) -- (0.8752,-0.1247) -- (0.8828,-0.1171) -- (0.8901,-0.1099) -- (0.8970,-0.1030) -- (0.9036,-0.0964) -- (0.9099,-0.0901) -- (0.9159,-0.0841) -- (0.9216,-0.0784) -- (0.9269,-0.0730) -- (0.9320,-0.0680) -- (0.9369,-0.0631) -- (0.9414,-0.0586) -- (0.9457,-0.0543) -- (0.9497,-0.0503) -- (0.9535,-0.0465) -- (0.9571,-0.0429) -- (0.9604,-0.0396) -- (0.9635,-0.0365) -- (0.9664,-0.0336) -- (0.9692,-0.0308) -- (0.9717,-0.0283) -- (0.9741,-0.0259) -- (0.9762,-0.0238) -- (0.9783,-0.0217) -- (0.9802,-0.0198) -- (0.9819,-0.0181) -- (0.9835,-0.0165) -- (0.9850,-0.0150) -- (0.9864,-0.0136) -- (0.9876,-0.0124) -- (0.9888,-0.0112) -- (0.9899,-0.0101) -- (0.9908,-0.0092) -- (0.9917,-0.0083) -- (0.9925,-0.0075) -- (0.9933,-0.0067) -- (0.9940,-0.0060) -- (0.9946,-0.0054) -- (0.9951,-0.0049) -- (0.9956,-0.0044) -- (0.9961,-0.0039) -- (0.9965,-0.0035) -- (0.9969,-0.0031) -- (0.9972,-0.0028) -- (0.9975,-0.0025) -- (0.9978,-0.0022) -- (0.9981,-0.0019) -- (0.9983,-0.0017) -- (0.9985,-0.0015) -- (0.9987,-0.0013) -- (0.9988,-0.0012) -- (0.9990,-0.0010) -- (0.9991,-0.0009) -- (0.9992,-0.0008) -- (0.9993,-0.0007) -- (0.9994,-0.0006) -- (0.9995,-0.0005) -- (0.9995,-0.0005) -- (0.9996,-0.0004) -- (0.9996,-0.0004) -- (0.9997,-0.0003) -- (0.9997,-0.0003) -- (0.9998,-0.0002) -- (0.9998,-0.0002) -- (0.9998,-0.0002) -- (0.9998,-0.0002) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,0.0000);
\draw[lev] (0.0000,-0.6352) -- (0.0200,-0.6348) -- (0.0399,-0.6338) -- (0.0599,-0.6321) -- (0.0798,-0.6297) -- (0.0997,-0.6267) -- (0.1196,-0.6230) -- (0.1395,-0.6186) -- (0.1593,-0.6137) -- (0.1791,-0.6081) -- (0.1988,-0.6019) -- (0.2185,-0.5951) -- (0.2381,-0.5878) -- (0.2576,-0.5799) -- (0.2770,-0.5715) -- (0.2964,-0.5627) -- (0.3156,-0.5533) -- (0.3348,-0.5435) -- (0.3538,-0.5333) -- (0.3727,-0.5228) -- (0.3914,-0.5118) -- (0.4100,-0.5006) -- (0.4285,-0.4890) -- (0.4467,-0.4772) -- (0.4648,-0.4652) -- (0.4827,-0.4530) -- (0.5003,-0.4406) -- (0.5177,-0.4280) -- (0.5349,-0.4154) -- (0.5519,-0.4027) -- (0.5686,-0.3899) -- (0.5850,-0.3771) -- (0.6012,-0.3643) -- (0.6170,-0.3516) -- (0.6326,-0.3389) -- (0.6478,-0.3263) -- (0.6627,-0.3138) -- (0.6773,-0.3014) -- (0.6915,-0.2892) -- (0.7054,-0.2772) -- (0.7190,-0.2653) -- (0.7322,-0.2537) -- (0.7450,-0.2423) -- (0.7574,-0.2311) -- (0.7695,-0.2202) -- (0.7812,-0.2096) -- (0.7925,-0.1992) -- (0.8035,-0.1892) -- (0.8140,-0.1794) -- (0.8242,-0.1699) -- (0.8340,-0.1608) -- (0.8434,-0.1519) -- (0.8525,-0.1434) -- (0.8612,-0.1352) -- (0.8695,-0.1273) -- (0.8774,-0.1197) -- (0.8850,-0.1124) -- (0.8923,-0.1055) -- (0.8992,-0.0989) -- (0.9058,-0.0925) -- (0.9120,-0.0865) -- (0.9179,-0.0807) -- (0.9235,-0.0753) -- (0.9289,-0.0701) -- (0.9339,-0.0652) -- (0.9386,-0.0606) -- (0.9431,-0.0562) -- (0.9473,-0.0521) -- (0.9513,-0.0482) -- (0.9550,-0.0446) -- (0.9585,-0.0411) -- (0.9617,-0.0379) -- (0.9648,-0.0349) -- (0.9676,-0.0321) -- (0.9703,-0.0295) -- (0.9727,-0.0271) -- (0.9750,-0.0248) -- (0.9772,-0.0227) -- (0.9791,-0.0208) -- (0.9810,-0.0189) -- (0.9826,-0.0173) -- (0.9842,-0.0157) -- (0.9856,-0.0143) -- (0.9870,-0.0130) -- (0.9882,-0.0118) -- (0.9893,-0.0107) -- (0.9903,-0.0096) -- (0.9913,-0.0087) -- (0.9921,-0.0079) -- (0.9929,-0.0071) -- (0.9936,-0.0064) -- (0.9943,-0.0057) -- (0.9948,-0.0051) -- (0.9954,-0.0046) -- (0.9959,-0.0041) -- (0.9963,-0.0037) -- (0.9967,-0.0033) -- (0.9971,-0.0029) -- (0.9974,-0.0026) -- (0.9977,-0.0023) -- (0.9979,-0.0021) -- (0.9982,-0.0018) -- (0.9984,-0.0016) -- (0.9986,-0.0014) -- (0.9987,-0.0013) -- (0.9989,-0.0011) -- (0.9990,-0.0010) -- (0.9991,-0.0009) -- (0.9992,-0.0008) -- (0.9993,-0.0007) -- (0.9994,-0.0006) -- (0.9995,-0.0005) -- (0.9996,-0.0004) -- (0.9996,-0.0004) -- (0.9997,-0.0003) -- (0.9997,-0.0003) -- (0.9997,-0.0003) -- (0.9998,-0.0002) -- (0.9998,-0.0002) -- (0.9998,-0.0002) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,0.0000);
\draw[lev] (0.0000,-0.3666) -- (0.0269,-0.3664) -- (0.0537,-0.3656) -- (0.0805,-0.3644) -- (0.1072,-0.3627) -- (0.1337,-0.3606) -- (0.1602,-0.3580) -- (0.1864,-0.3549) -- (0.2125,-0.3514) -- (0.2383,-0.3475) -- (0.2639,-0.3432) -- (0.2892,-0.3385) -- (0.3141,-0.3334) -- (0.3388,-0.3279) -- (0.3631,-0.3221) -- (0.3870,-0.3160) -- (0.4106,-0.3096) -- (0.4337,-0.3030) -- (0.4564,-0.2960) -- (0.4786,-0.2889) -- (0.5004,-0.2816) -- (0.5217,-0.2740) -- (0.5425,-0.2664) -- (0.5628,-0.2586) -- (0.5825,-0.2507) -- (0.6018,-0.2427) -- (0.6205,-0.2347) -- (0.6387,-0.2266) -- (0.6564,-0.2185) -- (0.6735,-0.2104) -- (0.6900,-0.2024) -- (0.7060,-0.1944) -- (0.7214,-0.1865) -- (0.7363,-0.1786) -- (0.7507,-0.1709) -- (0.7645,-0.1633) -- (0.7778,-0.1558) -- (0.7905,-0.1484) -- (0.8027,-0.1413) -- (0.8144,-0.1343) -- (0.8256,-0.1274) -- (0.8363,-0.1208) -- (0.8465,-0.1143) -- (0.8562,-0.1081) -- (0.8654,-0.1020) -- (0.8742,-0.0962) -- (0.8825,-0.0906) -- (0.8904,-0.0852) -- (0.8979,-0.0800) -- (0.9050,-0.0750) -- (0.9117,-0.0702) -- (0.9180,-0.0657) -- (0.9239,-0.0614) -- (0.9295,-0.0572) -- (0.9348,-0.0533) -- (0.9397,-0.0496) -- (0.9443,-0.0461) -- (0.9486,-0.0428) -- (0.9527,-0.0396) -- (0.9565,-0.0367) -- (0.9600,-0.0339) -- (0.9633,-0.0313) -- (0.9663,-0.0288) -- (0.9692,-0.0265) -- (0.9718,-0.0244) -- (0.9742,-0.0224) -- (0.9765,-0.0205) -- (0.9786,-0.0188) -- (0.9805,-0.0172) -- (0.9823,-0.0157) -- (0.9839,-0.0143) -- (0.9854,-0.0130) -- (0.9868,-0.0118) -- (0.9880,-0.0108) -- (0.9892,-0.0098) -- (0.9902,-0.0088) -- (0.9912,-0.0080) -- (0.9921,-0.0072) -- (0.9929,-0.0065) -- (0.9936,-0.0059) -- (0.9943,-0.0053) -- (0.9949,-0.0047) -- (0.9954,-0.0043) -- (0.9959,-0.0038) -- (0.9963,-0.0034) -- (0.9967,-0.0030) -- (0.9971,-0.0027) -- (0.9974,-0.0024) -- (0.9977,-0.0022) -- (0.9980,-0.0019) -- (0.9982,-0.0017) -- (0.9984,-0.0015) -- (0.9986,-0.0013) -- (0.9988,-0.0012) -- (0.9989,-0.0010) -- (0.9990,-0.0009) -- (0.9992,-0.0008) -- (0.9993,-0.0007) -- (0.9993,-0.0006) -- (0.9994,-0.0005) -- (0.9995,-0.0005) -- (0.9996,-0.0004) -- (0.9996,-0.0004) -- (0.9997,-0.0003) -- (0.9997,-0.0003) -- (0.9997,-0.0002) -- (0.9998,-0.0002) -- (0.9998,-0.0002) -- (0.9998,-0.0002) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (0.9999,-0.0001) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,-0.0000) -- (1.0000,0.0000);
\draw[lev] (0.0000,0.3666) -- (0.0269,0.3664) -- (0.0537,0.3656) -- (0.0805,0.3644) -- (0.1072,0.3627) -- (0.1337,0.3606) -- (0.1602,0.3580) -- (0.1864,0.3549) -- (0.2125,0.3514) -- (0.2383,0.3475) -- (0.2639,0.3432) -- (0.2892,0.3385) -- (0.3141,0.3334) -- (0.3388,0.3279) -- (0.3631,0.3221) -- (0.3870,0.3160) -- (0.4106,0.3096) -- (0.4337,0.3030) -- (0.4564,0.2960) -- (0.4786,0.2889) -- (0.5004,0.2816) -- (0.5217,0.2740) -- (0.5425,0.2664) -- (0.5628,0.2586) -- (0.5825,0.2507) -- (0.6018,0.2427) -- (0.6205,0.2347) -- (0.6387,0.2266) -- (0.6564,0.2185) -- (0.6735,0.2104) -- (0.6900,0.2024) -- (0.7060,0.1944) -- (0.7214,0.1865) -- (0.7363,0.1786) -- (0.7507,0.1709) -- (0.7645,0.1633) -- (0.7778,0.1558) -- (0.7905,0.1484) -- (0.8027,0.1413) -- (0.8144,0.1343) -- (0.8256,0.1274) -- (0.8363,0.1208) -- (0.8465,0.1143) -- (0.8562,0.1081) -- (0.8654,0.1020) -- (0.8742,0.0962) -- (0.8825,0.0906) -- (0.8904,0.0852) -- (0.8979,0.0800) -- (0.9050,0.0750) -- (0.9117,0.0702) -- (0.9180,0.0657) -- (0.9239,0.0614) -- (0.9295,0.0572) -- (0.9348,0.0533) -- (0.9397,0.0496) -- (0.9443,0.0461) -- (0.9486,0.0428) -- (0.9527,0.0396) -- (0.9565,0.0367) -- (0.9600,0.0339) -- (0.9633,0.0313) -- (0.9663,0.0288) -- (0.9692,0.0265) -- (0.9718,0.0244) -- (0.9742,0.0224) -- (0.9765,0.0205) -- (0.9786,0.0188) -- (0.9805,0.0172) -- (0.9823,0.0157) -- (0.9839,0.0143) -- (0.9854,0.0130) -- (0.9868,0.0118) -- (0.9880,0.0108) -- (0.9892,0.0098) -- (0.9902,0.0088) -- (0.9912,0.0080) -- (0.9921,0.0072) -- (0.9929,0.0065) -- (0.9936,0.0059) -- (0.9943,0.0053) -- (0.9949,0.0047) -- (0.9954,0.0043) -- (0.9959,0.0038) -- (0.9963,0.0034) -- (0.9967,0.0030) -- (0.9971,0.0027) -- (0.9974,0.0024) -- (0.9977,0.0022) -- (0.9980,0.0019) -- (0.9982,0.0017) -- (0.9984,0.0015) -- (0.9986,0.0013) -- (0.9988,0.0012) -- (0.9989,0.0010) -- (0.9990,0.0009) -- (0.9992,0.0008) -- (0.9993,0.0007) -- (0.9993,0.0006) -- (0.9994,0.0005) -- (0.9995,0.0005) -- (0.9996,0.0004) -- (0.9996,0.0004) -- (0.9997,0.0003) -- (0.9997,0.0003) -- (0.9997,0.0002) -- (0.9998,0.0002) -- (0.9998,0.0002) -- (0.9998,0.0002) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000);
\draw[lev] (0.0000,0.6352) -- (0.0200,0.6348) -- (0.0399,0.6338) -- (0.0599,0.6321) -- (0.0798,0.6297) -- (0.0997,0.6267) -- (0.1196,0.6230) -- (0.1395,0.6186) -- (0.1593,0.6137) -- (0.1791,0.6081) -- (0.1988,0.6019) -- (0.2185,0.5951) -- (0.2381,0.5878) -- (0.2576,0.5799) -- (0.2770,0.5715) -- (0.2964,0.5627) -- (0.3156,0.5533) -- (0.3348,0.5435) -- (0.3538,0.5333) -- (0.3727,0.5228) -- (0.3914,0.5118) -- (0.4100,0.5006) -- (0.4285,0.4890) -- (0.4467,0.4772) -- (0.4648,0.4652) -- (0.4827,0.4530) -- (0.5003,0.4406) -- (0.5177,0.4280) -- (0.5349,0.4154) -- (0.5519,0.4027) -- (0.5686,0.3899) -- (0.5850,0.3771) -- (0.6012,0.3643) -- (0.6170,0.3516) -- (0.6326,0.3389) -- (0.6478,0.3263) -- (0.6627,0.3138) -- (0.6773,0.3014) -- (0.6915,0.2892) -- (0.7054,0.2772) -- (0.7190,0.2653) -- (0.7322,0.2537) -- (0.7450,0.2423) -- (0.7574,0.2311) -- (0.7695,0.2202) -- (0.7812,0.2096) -- (0.7925,0.1992) -- (0.8035,0.1892) -- (0.8140,0.1794) -- (0.8242,0.1699) -- (0.8340,0.1608) -- (0.8434,0.1519) -- (0.8525,0.1434) -- (0.8612,0.1352) -- (0.8695,0.1273) -- (0.8774,0.1197) -- (0.8850,0.1124) -- (0.8923,0.1055) -- (0.8992,0.0989) -- (0.9058,0.0925) -- (0.9120,0.0865) -- (0.9179,0.0807) -- (0.9235,0.0753) -- (0.9289,0.0701) -- (0.9339,0.0652) -- (0.9386,0.0606) -- (0.9431,0.0562) -- (0.9473,0.0521) -- (0.9513,0.0482) -- (0.9550,0.0446) -- (0.9585,0.0411) -- (0.9617,0.0379) -- (0.9648,0.0349) -- (0.9676,0.0321) -- (0.9703,0.0295) -- (0.9727,0.0271) -- (0.9750,0.0248) -- (0.9772,0.0227) -- (0.9791,0.0208) -- (0.9810,0.0189) -- (0.9826,0.0173) -- (0.9842,0.0157) -- (0.9856,0.0143) -- (0.9870,0.0130) -- (0.9882,0.0118) -- (0.9893,0.0107) -- (0.9903,0.0096) -- (0.9913,0.0087) -- (0.9921,0.0079) -- (0.9929,0.0071) -- (0.9936,0.0064) -- (0.9943,0.0057) -- (0.9948,0.0051) -- (0.9954,0.0046) -- (0.9959,0.0041) -- (0.9963,0.0037) -- (0.9967,0.0033) -- (0.9971,0.0029) -- (0.9974,0.0026) -- (0.9977,0.0023) -- (0.9979,0.0021) -- (0.9982,0.0018) -- (0.9984,0.0016) -- (0.9986,0.0014) -- (0.9987,0.0013) -- (0.9989,0.0011) -- (0.9990,0.0010) -- (0.9991,0.0009) -- (0.9992,0.0008) -- (0.9993,0.0007) -- (0.9994,0.0006) -- (0.9995,0.0005) -- (0.9996,0.0004) -- (0.9996,0.0004) -- (0.9997,0.0003) -- (0.9997,0.0003) -- (0.9997,0.0003) -- (0.9998,0.0002) -- (0.9998,0.0002) -- (0.9998,0.0002) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000);
\draw[lev] (-0.0000,0.8536) -- (0.0105,0.8533) -- (0.0210,0.8524) -- (0.0315,0.8510) -- (0.0421,0.8490) -- (0.0528,0.8464) -- (0.0635,0.8433) -- (0.0744,0.8395) -- (0.0853,0.8353) -- (0.0964,0.8305) -- (0.1076,0.8251) -- (0.1189,0.8192) -- (0.1304,0.8128) -- (0.1421,0.8059) -- (0.1539,0.7984) -- (0.1660,0.7905) -- (0.1782,0.7820) -- (0.1906,0.7731) -- (0.2032,0.7637) -- (0.2161,0.7539) -- (0.2291,0.7436) -- (0.2423,0.7329) -- (0.2557,0.7218) -- (0.2693,0.7103) -- (0.2832,0.6985) -- (0.2971,0.6863) -- (0.3113,0.6737) -- (0.3256,0.6609) -- (0.3401,0.6477) -- (0.3548,0.6343) -- (0.3696,0.6207) -- (0.3844,0.6068) -- (0.3994,0.5927) -- (0.4145,0.5785) -- (0.4297,0.5641) -- (0.4449,0.5495) -- (0.4602,0.5349) -- (0.4755,0.5201) -- (0.4908,0.5053) -- (0.5060,0.4905) -- (0.5213,0.4757) -- (0.5365,0.4608) -- (0.5516,0.4460) -- (0.5666,0.4313) -- (0.5815,0.4166) -- (0.5963,0.4021) -- (0.6109,0.3876) -- (0.6254,0.3733) -- (0.6397,0.3592) -- (0.6538,0.3453) -- (0.6676,0.3315) -- (0.6813,0.3180) -- (0.6947,0.3047) -- (0.7078,0.2916) -- (0.7207,0.2789) -- (0.7332,0.2663) -- (0.7455,0.2541) -- (0.7575,0.2422) -- (0.7691,0.2306) -- (0.7805,0.2193) -- (0.7915,0.2083) -- (0.8022,0.1977) -- (0.8125,0.1874) -- (0.8225,0.1774) -- (0.8321,0.1678) -- (0.8414,0.1585) -- (0.8504,0.1495) -- (0.8590,0.1409) -- (0.8673,0.1326) -- (0.8752,0.1247) -- (0.8828,0.1171) -- (0.8901,0.1099) -- (0.8970,0.1030) -- (0.9036,0.0964) -- (0.9099,0.0901) -- (0.9159,0.0841) -- (0.9216,0.0784) -- (0.9269,0.0730) -- (0.9320,0.0680) -- (0.9369,0.0631) -- (0.9414,0.0586) -- (0.9457,0.0543) -- (0.9497,0.0503) -- (0.9535,0.0465) -- (0.9571,0.0429) -- (0.9604,0.0396) -- (0.9635,0.0365) -- (0.9664,0.0336) -- (0.9692,0.0308) -- (0.9717,0.0283) -- (0.9741,0.0259) -- (0.9762,0.0238) -- (0.9783,0.0217) -- (0.9802,0.0198) -- (0.9819,0.0181) -- (0.9835,0.0165) -- (0.9850,0.0150) -- (0.9864,0.0136) -- (0.9876,0.0124) -- (0.9888,0.0112) -- (0.9899,0.0101) -- (0.9908,0.0092) -- (0.9917,0.0083) -- (0.9925,0.0075) -- (0.9933,0.0067) -- (0.9940,0.0060) -- (0.9946,0.0054) -- (0.9951,0.0049) -- (0.9956,0.0044) -- (0.9961,0.0039) -- (0.9965,0.0035) -- (0.9969,0.0031) -- (0.9972,0.0028) -- (0.9975,0.0025) -- (0.9978,0.0022) -- (0.9981,0.0019) -- (0.9983,0.0017) -- (0.9985,0.0015) -- (0.9987,0.0013) -- (0.9988,0.0012) -- (0.9990,0.0010) -- (0.9991,0.0009) -- (0.9992,0.0008) -- (0.9993,0.0007) -- (0.9994,0.0006) -- (0.9995,0.0005) -- (0.9995,0.0005) -- (0.9996,0.0004) -- (0.9996,0.0004) -- (0.9997,0.0003) -- (0.9997,0.0003) -- (0.9998,0.0002) -- (0.9998,0.0002) -- (0.9998,0.0002) -- (0.9998,0.0002) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (0.9999,0.0001) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000) -- (1.0000,0.0000);

  \draw[lev] (0,0)--(1,0);
  \draw[face] (0,-1)--node[below right,pos=.42]{$\tau^*=0$}(1,0)--node[above right,pos=.58]{$\tau^*=1$}(0,1);
  \draw[ax] (0,-1.12)--(0,1.25) node[left]{$t$};
  \draw[ax] (0,-1.12)--(1.2,-1.12) node[below]{$r=|x|$};
  \foreach \y/\h in {-.854/.02,-.635/.1,-.367/.25,0/.5,.367/.75,.635/.9,.854/.98}\node[left] at (0,\y){$\h$};
  \draw[open pt] (1,0) circle(.028); \node[right=3pt] at (1,0){$\Sigma_c$};
  \node[anchor=base] at (.55,-1.6){(a) at a null boundary};
\end{tikzpicture}\hfill
\begin{tikzpicture}[baseline=(c)]
  \coordinate (c) at (0,0);
  \begin{scope}[shift={(-4.35,-.2)}]
    \fill[black!5] (-.95,-1.1) rectangle (.95,1.1);
    \draw[face] (-.95,-1.1)--(.95,-1.1) (-.95,1.1)--(.95,1.1);
    \draw[front] (-.5,-.5)--(.5,.5) node[right=0pt,pos=1.02]{$\gamma$};
    \draw[aux,dash pattern=on 2pt off 1.5pt] (-.6,.6)--(.6,-.6);
    \fill (0,0) circle(.05) node[left=2pt]{$P$};
    \node[above] at (0,1.1){$\tau^*=1$};\node[below] at (0,-1.1){$\tau^*=0$};
  \end{scope}
  \begin{scope}[x=1.15cm,y=1.6cm]
    \fill[black!5] (-2.2,-1.15) rectangle (2.2,1.15);
    \draw[lev] (-0.0400,-0.0016) -- (-0.0643,-0.0041) -- (-0.0885,-0.0078) -- (-0.1128,-0.0126) -- (-0.1371,-0.0184) -- (-0.1613,-0.0254) -- (-0.1856,-0.0333) -- (-0.2099,-0.0422) -- (-0.2342,-0.0520) -- (-0.2584,-0.0626) -- (-0.2827,-0.0740) -- (-0.3070,-0.0861) -- (-0.3312,-0.0989) -- (-0.3555,-0.1122) -- (-0.3798,-0.1260) -- (-0.4040,-0.1403) -- (-0.4283,-0.1550) -- (-0.4526,-0.1700) -- (-0.4769,-0.1853) -- (-0.5011,-0.2007) -- (-0.5254,-0.2163) -- (-0.5497,-0.2320) -- (-0.5739,-0.2478) -- (-0.5982,-0.2635) -- (-0.6225,-0.2793) -- (-0.6467,-0.2949) -- (-0.6710,-0.3105) -- (-0.6953,-0.3259) -- (-0.7196,-0.3411) -- (-0.7438,-0.3562) -- (-0.7681,-0.3711) -- (-0.7924,-0.3857) -- (-0.8166,-0.4001) -- (-0.8409,-0.4142) -- (-0.8652,-0.4281) -- (-0.8894,-0.4417) -- (-0.9137,-0.4550) -- (-0.9380,-0.4680) -- (-0.9622,-0.4808) -- (-0.9865,-0.4932) -- (-1.0108,-0.5054) -- (-1.0351,-0.5172) -- (-1.0593,-0.5288) -- (-1.0836,-0.5401) -- (-1.1079,-0.5510) -- (-1.1321,-0.5617) -- (-1.1564,-0.5722) -- (-1.1807,-0.5823) -- (-1.2049,-0.5922) -- (-1.2292,-0.6017) -- (-1.2535,-0.6111) -- (-1.2778,-0.6202) -- (-1.3020,-0.6290) -- (-1.3263,-0.6376) -- (-1.3506,-0.6459) -- (-1.3748,-0.6540) -- (-1.3991,-0.6619) -- (-1.4234,-0.6695) -- (-1.4476,-0.6770) -- (-1.4719,-0.6842) -- (-1.4962,-0.6912) -- (-1.5204,-0.6980) -- (-1.5447,-0.7047) -- (-1.5690,-0.7111) -- (-1.5933,-0.7174) -- (-1.6175,-0.7235) -- (-1.6418,-0.7294) -- (-1.6661,-0.7352) -- (-1.6903,-0.7407) -- (-1.7146,-0.7462) -- (-1.7389,-0.7515) -- (-1.7631,-0.7566) -- (-1.7874,-0.7616) -- (-1.8117,-0.7665) -- (-1.8360,-0.7712) -- (-1.8602,-0.7758) -- (-1.8845,-0.7803) -- (-1.9088,-0.7846) -- (-1.9330,-0.7889) -- (-1.9573,-0.7930) -- (-1.9816,-0.7970) -- (-2.0058,-0.8009) -- (-2.0301,-0.8047) -- (-2.0544,-0.8084) -- (-2.0787,-0.8121) -- (-2.1029,-0.8156) -- (-2.1272,-0.8190) -- (-2.1515,-0.8223) -- (-2.1757,-0.8256) -- (-2.2000,-0.8288);
\draw[lev] (0.0400,-0.0016) -- (0.0643,-0.0041) -- (0.0885,-0.0078) -- (0.1128,-0.0126) -- (0.1371,-0.0184) -- (0.1613,-0.0254) -- (0.1856,-0.0333) -- (0.2099,-0.0422) -- (0.2342,-0.0520) -- (0.2584,-0.0626) -- (0.2827,-0.0740) -- (0.3070,-0.0861) -- (0.3312,-0.0989) -- (0.3555,-0.1122) -- (0.3798,-0.1260) -- (0.4040,-0.1403) -- (0.4283,-0.1550) -- (0.4526,-0.1700) -- (0.4769,-0.1853) -- (0.5011,-0.2007) -- (0.5254,-0.2163) -- (0.5497,-0.2320) -- (0.5739,-0.2478) -- (0.5982,-0.2635) -- (0.6225,-0.2793) -- (0.6467,-0.2949) -- (0.6710,-0.3105) -- (0.6953,-0.3259) -- (0.7196,-0.3411) -- (0.7438,-0.3562) -- (0.7681,-0.3711) -- (0.7924,-0.3857) -- (0.8166,-0.4001) -- (0.8409,-0.4142) -- (0.8652,-0.4281) -- (0.8894,-0.4417) -- (0.9137,-0.4550) -- (0.9380,-0.4680) -- (0.9622,-0.4808) -- (0.9865,-0.4932) -- (1.0108,-0.5054) -- (1.0351,-0.5172) -- (1.0593,-0.5288) -- (1.0836,-0.5401) -- (1.1079,-0.5510) -- (1.1321,-0.5617) -- (1.1564,-0.5722) -- (1.1807,-0.5823) -- (1.2049,-0.5922) -- (1.2292,-0.6017) -- (1.2535,-0.6111) -- (1.2778,-0.6202) -- (1.3020,-0.6290) -- (1.3263,-0.6376) -- (1.3506,-0.6459) -- (1.3748,-0.6540) -- (1.3991,-0.6619) -- (1.4234,-0.6695) -- (1.4476,-0.6770) -- (1.4719,-0.6842) -- (1.4962,-0.6912) -- (1.5204,-0.6980) -- (1.5447,-0.7047) -- (1.5690,-0.7111) -- (1.5933,-0.7174) -- (1.6175,-0.7235) -- (1.6418,-0.7294) -- (1.6661,-0.7352) -- (1.6903,-0.7407) -- (1.7146,-0.7462) -- (1.7389,-0.7515) -- (1.7631,-0.7566) -- (1.7874,-0.7616) -- (1.8117,-0.7665) -- (1.8360,-0.7712) -- (1.8602,-0.7758) -- (1.8845,-0.7803) -- (1.9088,-0.7846) -- (1.9330,-0.7889) -- (1.9573,-0.7930) -- (1.9816,-0.7970) -- (2.0058,-0.8009) -- (2.0301,-0.8047) -- (2.0544,-0.8084) -- (2.0787,-0.8121) -- (2.1029,-0.8156) -- (2.1272,-0.8190) -- (2.1515,-0.8223) -- (2.1757,-0.8256) -- (2.2000,-0.8288);
\draw[lev] (-0.0400,-0.0008) -- (-0.0643,-0.0021) -- (-0.0885,-0.0039) -- (-0.1128,-0.0063) -- (-0.1371,-0.0092) -- (-0.1613,-0.0127) -- (-0.1856,-0.0167) -- (-0.2099,-0.0211) -- (-0.2342,-0.0260) -- (-0.2584,-0.0313) -- (-0.2827,-0.0370) -- (-0.3070,-0.0431) -- (-0.3312,-0.0494) -- (-0.3555,-0.0561) -- (-0.3798,-0.0630) -- (-0.4040,-0.0702) -- (-0.4283,-0.0775) -- (-0.4526,-0.0850) -- (-0.4769,-0.0926) -- (-0.5011,-0.1004) -- (-0.5254,-0.1082) -- (-0.5497,-0.1160) -- (-0.5739,-0.1239) -- (-0.5982,-0.1318) -- (-0.6225,-0.1396) -- (-0.6467,-0.1475) -- (-0.6710,-0.1552) -- (-0.6953,-0.1629) -- (-0.7196,-0.1706) -- (-0.7438,-0.1781) -- (-0.7681,-0.1855) -- (-0.7924,-0.1928) -- (-0.8166,-0.2000) -- (-0.8409,-0.2071) -- (-0.8652,-0.2140) -- (-0.8894,-0.2208) -- (-0.9137,-0.2275) -- (-0.9380,-0.2340) -- (-0.9622,-0.2404) -- (-0.9865,-0.2466) -- (-1.0108,-0.2527) -- (-1.0351,-0.2586) -- (-1.0593,-0.2644) -- (-1.0836,-0.2700) -- (-1.1079,-0.2755) -- (-1.1321,-0.2809) -- (-1.1564,-0.2861) -- (-1.1807,-0.2911) -- (-1.2049,-0.2961) -- (-1.2292,-0.3009) -- (-1.2535,-0.3055) -- (-1.2778,-0.3101) -- (-1.3020,-0.3145) -- (-1.3263,-0.3188) -- (-1.3506,-0.3229) -- (-1.3748,-0.3270) -- (-1.3991,-0.3309) -- (-1.4234,-0.3348) -- (-1.4476,-0.3385) -- (-1.4719,-0.3421) -- (-1.4962,-0.3456) -- (-1.5204,-0.3490) -- (-1.5447,-0.3523) -- (-1.5690,-0.3556) -- (-1.5933,-0.3587) -- (-1.6175,-0.3617) -- (-1.6418,-0.3647) -- (-1.6661,-0.3676) -- (-1.6903,-0.3704) -- (-1.7146,-0.3731) -- (-1.7389,-0.3757) -- (-1.7631,-0.3783) -- (-1.7874,-0.3808) -- (-1.8117,-0.3832) -- (-1.8360,-0.3856) -- (-1.8602,-0.3879) -- (-1.8845,-0.3901) -- (-1.9088,-0.3923) -- (-1.9330,-0.3944) -- (-1.9573,-0.3965) -- (-1.9816,-0.3985) -- (-2.0058,-0.4005) -- (-2.0301,-0.4024) -- (-2.0544,-0.4042) -- (-2.0787,-0.4060) -- (-2.1029,-0.4078) -- (-2.1272,-0.4095) -- (-2.1515,-0.4112) -- (-2.1757,-0.4128) -- (-2.2000,-0.4144);
\draw[lev] (0.0400,-0.0008) -- (0.0643,-0.0021) -- (0.0885,-0.0039) -- (0.1128,-0.0063) -- (0.1371,-0.0092) -- (0.1613,-0.0127) -- (0.1856,-0.0167) -- (0.2099,-0.0211) -- (0.2342,-0.0260) -- (0.2584,-0.0313) -- (0.2827,-0.0370) -- (0.3070,-0.0431) -- (0.3312,-0.0494) -- (0.3555,-0.0561) -- (0.3798,-0.0630) -- (0.4040,-0.0702) -- (0.4283,-0.0775) -- (0.4526,-0.0850) -- (0.4769,-0.0926) -- (0.5011,-0.1004) -- (0.5254,-0.1082) -- (0.5497,-0.1160) -- (0.5739,-0.1239) -- (0.5982,-0.1318) -- (0.6225,-0.1396) -- (0.6467,-0.1475) -- (0.6710,-0.1552) -- (0.6953,-0.1629) -- (0.7196,-0.1706) -- (0.7438,-0.1781) -- (0.7681,-0.1855) -- (0.7924,-0.1928) -- (0.8166,-0.2000) -- (0.8409,-0.2071) -- (0.8652,-0.2140) -- (0.8894,-0.2208) -- (0.9137,-0.2275) -- (0.9380,-0.2340) -- (0.9622,-0.2404) -- (0.9865,-0.2466) -- (1.0108,-0.2527) -- (1.0351,-0.2586) -- (1.0593,-0.2644) -- (1.0836,-0.2700) -- (1.1079,-0.2755) -- (1.1321,-0.2809) -- (1.1564,-0.2861) -- (1.1807,-0.2911) -- (1.2049,-0.2961) -- (1.2292,-0.3009) -- (1.2535,-0.3055) -- (1.2778,-0.3101) -- (1.3020,-0.3145) -- (1.3263,-0.3188) -- (1.3506,-0.3229) -- (1.3748,-0.3270) -- (1.3991,-0.3309) -- (1.4234,-0.3348) -- (1.4476,-0.3385) -- (1.4719,-0.3421) -- (1.4962,-0.3456) -- (1.5204,-0.3490) -- (1.5447,-0.3523) -- (1.5690,-0.3556) -- (1.5933,-0.3587) -- (1.6175,-0.3617) -- (1.6418,-0.3647) -- (1.6661,-0.3676) -- (1.6903,-0.3704) -- (1.7146,-0.3731) -- (1.7389,-0.3757) -- (1.7631,-0.3783) -- (1.7874,-0.3808) -- (1.8117,-0.3832) -- (1.8360,-0.3856) -- (1.8602,-0.3879) -- (1.8845,-0.3901) -- (1.9088,-0.3923) -- (1.9330,-0.3944) -- (1.9573,-0.3965) -- (1.9816,-0.3985) -- (2.0058,-0.4005) -- (2.0301,-0.4024) -- (2.0544,-0.4042) -- (2.0787,-0.4060) -- (2.1029,-0.4078) -- (2.1272,-0.4095) -- (2.1515,-0.4112) -- (2.1757,-0.4128) -- (2.2000,-0.4144);
\draw[lev] (-0.0400,0.0000) -- (-0.0643,0.0000) -- (-0.0885,0.0000) -- (-0.1128,0.0000) -- (-0.1371,0.0000) -- (-0.1613,0.0000) -- (-0.1856,0.0000) -- (-0.2099,0.0000) -- (-0.2342,0.0000) -- (-0.2584,0.0000) -- (-0.2827,0.0000) -- (-0.3070,0.0000) -- (-0.3312,0.0000) -- (-0.3555,0.0000) -- (-0.3798,0.0000) -- (-0.4040,0.0000) -- (-0.4283,0.0000) -- (-0.4526,0.0000) -- (-0.4769,0.0000) -- (-0.5011,0.0000) -- (-0.5254,0.0000) -- (-0.5497,0.0000) -- (-0.5739,0.0000) -- (-0.5982,0.0000) -- (-0.6225,0.0000) -- (-0.6467,0.0000) -- (-0.6710,0.0000) -- (-0.6953,0.0000) -- (-0.7196,0.0000) -- (-0.7438,0.0000) -- (-0.7681,0.0000) -- (-0.7924,0.0000) -- (-0.8166,0.0000) -- (-0.8409,0.0000) -- (-0.8652,0.0000) -- (-0.8894,0.0000) -- (-0.9137,0.0000) -- (-0.9380,0.0000) -- (-0.9622,0.0000) -- (-0.9865,0.0000) -- (-1.0108,0.0000) -- (-1.0351,0.0000) -- (-1.0593,0.0000) -- (-1.0836,0.0000) -- (-1.1079,0.0000) -- (-1.1321,0.0000) -- (-1.1564,0.0000) -- (-1.1807,0.0000) -- (-1.2049,0.0000) -- (-1.2292,0.0000) -- (-1.2535,0.0000) -- (-1.2778,0.0000) -- (-1.3020,0.0000) -- (-1.3263,0.0000) -- (-1.3506,0.0000) -- (-1.3748,0.0000) -- (-1.3991,0.0000) -- (-1.4234,0.0000) -- (-1.4476,0.0000) -- (-1.4719,0.0000) -- (-1.4962,0.0000) -- (-1.5204,0.0000) -- (-1.5447,0.0000) -- (-1.5690,0.0000) -- (-1.5933,0.0000) -- (-1.6175,0.0000) -- (-1.6418,0.0000) -- (-1.6661,0.0000) -- (-1.6903,0.0000) -- (-1.7146,0.0000) -- (-1.7389,0.0000) -- (-1.7631,0.0000) -- (-1.7874,0.0000) -- (-1.8117,0.0000) -- (-1.8360,0.0000) -- (-1.8602,0.0000) -- (-1.8845,0.0000) -- (-1.9088,0.0000) -- (-1.9330,0.0000) -- (-1.9573,0.0000) -- (-1.9816,0.0000) -- (-2.0058,0.0000) -- (-2.0301,0.0000) -- (-2.0544,0.0000) -- (-2.0787,0.0000) -- (-2.1029,0.0000) -- (-2.1272,0.0000) -- (-2.1515,0.0000) -- (-2.1757,0.0000) -- (-2.2000,0.0000);
\draw[lev] (0.0400,0.0000) -- (0.0643,0.0000) -- (0.0885,0.0000) -- (0.1128,0.0000) -- (0.1371,0.0000) -- (0.1613,0.0000) -- (0.1856,0.0000) -- (0.2099,0.0000) -- (0.2342,0.0000) -- (0.2584,0.0000) -- (0.2827,0.0000) -- (0.3070,0.0000) -- (0.3312,0.0000) -- (0.3555,0.0000) -- (0.3798,0.0000) -- (0.4040,0.0000) -- (0.4283,0.0000) -- (0.4526,0.0000) -- (0.4769,0.0000) -- (0.5011,0.0000) -- (0.5254,0.0000) -- (0.5497,0.0000) -- (0.5739,0.0000) -- (0.5982,0.0000) -- (0.6225,0.0000) -- (0.6467,0.0000) -- (0.6710,0.0000) -- (0.6953,0.0000) -- (0.7196,0.0000) -- (0.7438,0.0000) -- (0.7681,0.0000) -- (0.7924,0.0000) -- (0.8166,0.0000) -- (0.8409,0.0000) -- (0.8652,0.0000) -- (0.8894,0.0000) -- (0.9137,0.0000) -- (0.9380,0.0000) -- (0.9622,0.0000) -- (0.9865,0.0000) -- (1.0108,0.0000) -- (1.0351,0.0000) -- (1.0593,0.0000) -- (1.0836,0.0000) -- (1.1079,0.0000) -- (1.1321,0.0000) -- (1.1564,0.0000) -- (1.1807,0.0000) -- (1.2049,0.0000) -- (1.2292,0.0000) -- (1.2535,0.0000) -- (1.2778,0.0000) -- (1.3020,0.0000) -- (1.3263,0.0000) -- (1.3506,0.0000) -- (1.3748,0.0000) -- (1.3991,0.0000) -- (1.4234,0.0000) -- (1.4476,0.0000) -- (1.4719,0.0000) -- (1.4962,0.0000) -- (1.5204,0.0000) -- (1.5447,0.0000) -- (1.5690,0.0000) -- (1.5933,0.0000) -- (1.6175,0.0000) -- (1.6418,0.0000) -- (1.6661,0.0000) -- (1.6903,0.0000) -- (1.7146,0.0000) -- (1.7389,0.0000) -- (1.7631,0.0000) -- (1.7874,0.0000) -- (1.8117,0.0000) -- (1.8360,0.0000) -- (1.8602,0.0000) -- (1.8845,0.0000) -- (1.9088,0.0000) -- (1.9330,0.0000) -- (1.9573,0.0000) -- (1.9816,0.0000) -- (2.0058,0.0000) -- (2.0301,0.0000) -- (2.0544,0.0000) -- (2.0787,0.0000) -- (2.1029,0.0000) -- (2.1272,0.0000) -- (2.1515,0.0000) -- (2.1757,0.0000) -- (2.2000,0.0000);
\draw[lev] (-0.0400,0.0008) -- (-0.0643,0.0021) -- (-0.0885,0.0039) -- (-0.1128,0.0063) -- (-0.1371,0.0092) -- (-0.1613,0.0127) -- (-0.1856,0.0167) -- (-0.2099,0.0211) -- (-0.2342,0.0260) -- (-0.2584,0.0313) -- (-0.2827,0.0370) -- (-0.3070,0.0431) -- (-0.3312,0.0494) -- (-0.3555,0.0561) -- (-0.3798,0.0630) -- (-0.4040,0.0702) -- (-0.4283,0.0775) -- (-0.4526,0.0850) -- (-0.4769,0.0926) -- (-0.5011,0.1004) -- (-0.5254,0.1082) -- (-0.5497,0.1160) -- (-0.5739,0.1239) -- (-0.5982,0.1318) -- (-0.6225,0.1396) -- (-0.6467,0.1475) -- (-0.6710,0.1552) -- (-0.6953,0.1629) -- (-0.7196,0.1706) -- (-0.7438,0.1781) -- (-0.7681,0.1855) -- (-0.7924,0.1928) -- (-0.8166,0.2000) -- (-0.8409,0.2071) -- (-0.8652,0.2140) -- (-0.8894,0.2208) -- (-0.9137,0.2275) -- (-0.9380,0.2340) -- (-0.9622,0.2404) -- (-0.9865,0.2466) -- (-1.0108,0.2527) -- (-1.0351,0.2586) -- (-1.0593,0.2644) -- (-1.0836,0.2700) -- (-1.1079,0.2755) -- (-1.1321,0.2809) -- (-1.1564,0.2861) -- (-1.1807,0.2911) -- (-1.2049,0.2961) -- (-1.2292,0.3009) -- (-1.2535,0.3055) -- (-1.2778,0.3101) -- (-1.3020,0.3145) -- (-1.3263,0.3188) -- (-1.3506,0.3229) -- (-1.3748,0.3270) -- (-1.3991,0.3309) -- (-1.4234,0.3348) -- (-1.4476,0.3385) -- (-1.4719,0.3421) -- (-1.4962,0.3456) -- (-1.5204,0.3490) -- (-1.5447,0.3523) -- (-1.5690,0.3556) -- (-1.5933,0.3587) -- (-1.6175,0.3617) -- (-1.6418,0.3647) -- (-1.6661,0.3676) -- (-1.6903,0.3704) -- (-1.7146,0.3731) -- (-1.7389,0.3757) -- (-1.7631,0.3783) -- (-1.7874,0.3808) -- (-1.8117,0.3832) -- (-1.8360,0.3856) -- (-1.8602,0.3879) -- (-1.8845,0.3901) -- (-1.9088,0.3923) -- (-1.9330,0.3944) -- (-1.9573,0.3965) -- (-1.9816,0.3985) -- (-2.0058,0.4005) -- (-2.0301,0.4024) -- (-2.0544,0.4042) -- (-2.0787,0.4060) -- (-2.1029,0.4078) -- (-2.1272,0.4095) -- (-2.1515,0.4112) -- (-2.1757,0.4128) -- (-2.2000,0.4144);
\draw[lev] (0.0400,0.0008) -- (0.0643,0.0021) -- (0.0885,0.0039) -- (0.1128,0.0063) -- (0.1371,0.0092) -- (0.1613,0.0127) -- (0.1856,0.0167) -- (0.2099,0.0211) -- (0.2342,0.0260) -- (0.2584,0.0313) -- (0.2827,0.0370) -- (0.3070,0.0431) -- (0.3312,0.0494) -- (0.3555,0.0561) -- (0.3798,0.0630) -- (0.4040,0.0702) -- (0.4283,0.0775) -- (0.4526,0.0850) -- (0.4769,0.0926) -- (0.5011,0.1004) -- (0.5254,0.1082) -- (0.5497,0.1160) -- (0.5739,0.1239) -- (0.5982,0.1318) -- (0.6225,0.1396) -- (0.6467,0.1475) -- (0.6710,0.1552) -- (0.6953,0.1629) -- (0.7196,0.1706) -- (0.7438,0.1781) -- (0.7681,0.1855) -- (0.7924,0.1928) -- (0.8166,0.2000) -- (0.8409,0.2071) -- (0.8652,0.2140) -- (0.8894,0.2208) -- (0.9137,0.2275) -- (0.9380,0.2340) -- (0.9622,0.2404) -- (0.9865,0.2466) -- (1.0108,0.2527) -- (1.0351,0.2586) -- (1.0593,0.2644) -- (1.0836,0.2700) -- (1.1079,0.2755) -- (1.1321,0.2809) -- (1.1564,0.2861) -- (1.1807,0.2911) -- (1.2049,0.2961) -- (1.2292,0.3009) -- (1.2535,0.3055) -- (1.2778,0.3101) -- (1.3020,0.3145) -- (1.3263,0.3188) -- (1.3506,0.3229) -- (1.3748,0.3270) -- (1.3991,0.3309) -- (1.4234,0.3348) -- (1.4476,0.3385) -- (1.4719,0.3421) -- (1.4962,0.3456) -- (1.5204,0.3490) -- (1.5447,0.3523) -- (1.5690,0.3556) -- (1.5933,0.3587) -- (1.6175,0.3617) -- (1.6418,0.3647) -- (1.6661,0.3676) -- (1.6903,0.3704) -- (1.7146,0.3731) -- (1.7389,0.3757) -- (1.7631,0.3783) -- (1.7874,0.3808) -- (1.8117,0.3832) -- (1.8360,0.3856) -- (1.8602,0.3879) -- (1.8845,0.3901) -- (1.9088,0.3923) -- (1.9330,0.3944) -- (1.9573,0.3965) -- (1.9816,0.3985) -- (2.0058,0.4005) -- (2.0301,0.4024) -- (2.0544,0.4042) -- (2.0787,0.4060) -- (2.1029,0.4078) -- (2.1272,0.4095) -- (2.1515,0.4112) -- (2.1757,0.4128) -- (2.2000,0.4144);
\draw[lev] (-0.0400,0.0016) -- (-0.0643,0.0041) -- (-0.0885,0.0078) -- (-0.1128,0.0126) -- (-0.1371,0.0184) -- (-0.1613,0.0254) -- (-0.1856,0.0333) -- (-0.2099,0.0422) -- (-0.2342,0.0520) -- (-0.2584,0.0626) -- (-0.2827,0.0740) -- (-0.3070,0.0861) -- (-0.3312,0.0989) -- (-0.3555,0.1122) -- (-0.3798,0.1260) -- (-0.4040,0.1403) -- (-0.4283,0.1550) -- (-0.4526,0.1700) -- (-0.4769,0.1853) -- (-0.5011,0.2007) -- (-0.5254,0.2163) -- (-0.5497,0.2320) -- (-0.5739,0.2478) -- (-0.5982,0.2635) -- (-0.6225,0.2793) -- (-0.6467,0.2949) -- (-0.6710,0.3105) -- (-0.6953,0.3259) -- (-0.7196,0.3411) -- (-0.7438,0.3562) -- (-0.7681,0.3711) -- (-0.7924,0.3857) -- (-0.8166,0.4001) -- (-0.8409,0.4142) -- (-0.8652,0.4281) -- (-0.8894,0.4417) -- (-0.9137,0.4550) -- (-0.9380,0.4680) -- (-0.9622,0.4808) -- (-0.9865,0.4932) -- (-1.0108,0.5054) -- (-1.0351,0.5172) -- (-1.0593,0.5288) -- (-1.0836,0.5401) -- (-1.1079,0.5510) -- (-1.1321,0.5617) -- (-1.1564,0.5722) -- (-1.1807,0.5823) -- (-1.2049,0.5922) -- (-1.2292,0.6017) -- (-1.2535,0.6111) -- (-1.2778,0.6202) -- (-1.3020,0.6290) -- (-1.3263,0.6376) -- (-1.3506,0.6459) -- (-1.3748,0.6540) -- (-1.3991,0.6619) -- (-1.4234,0.6695) -- (-1.4476,0.6770) -- (-1.4719,0.6842) -- (-1.4962,0.6912) -- (-1.5204,0.6980) -- (-1.5447,0.7047) -- (-1.5690,0.7111) -- (-1.5933,0.7174) -- (-1.6175,0.7235) -- (-1.6418,0.7294) -- (-1.6661,0.7352) -- (-1.6903,0.7407) -- (-1.7146,0.7462) -- (-1.7389,0.7515) -- (-1.7631,0.7566) -- (-1.7874,0.7616) -- (-1.8117,0.7665) -- (-1.8360,0.7712) -- (-1.8602,0.7758) -- (-1.8845,0.7803) -- (-1.9088,0.7846) -- (-1.9330,0.7889) -- (-1.9573,0.7930) -- (-1.9816,0.7970) -- (-2.0058,0.8009) -- (-2.0301,0.8047) -- (-2.0544,0.8084) -- (-2.0787,0.8121) -- (-2.1029,0.8156) -- (-2.1272,0.8190) -- (-2.1515,0.8223) -- (-2.1757,0.8256) -- (-2.2000,0.8288);
\draw[lev] (0.0400,0.0016) -- (0.0643,0.0041) -- (0.0885,0.0078) -- (0.1128,0.0126) -- (0.1371,0.0184) -- (0.1613,0.0254) -- (0.1856,0.0333) -- (0.2099,0.0422) -- (0.2342,0.0520) -- (0.2584,0.0626) -- (0.2827,0.0740) -- (0.3070,0.0861) -- (0.3312,0.0989) -- (0.3555,0.1122) -- (0.3798,0.1260) -- (0.4040,0.1403) -- (0.4283,0.1550) -- (0.4526,0.1700) -- (0.4769,0.1853) -- (0.5011,0.2007) -- (0.5254,0.2163) -- (0.5497,0.2320) -- (0.5739,0.2478) -- (0.5982,0.2635) -- (0.6225,0.2793) -- (0.6467,0.2949) -- (0.6710,0.3105) -- (0.6953,0.3259) -- (0.7196,0.3411) -- (0.7438,0.3562) -- (0.7681,0.3711) -- (0.7924,0.3857) -- (0.8166,0.4001) -- (0.8409,0.4142) -- (0.8652,0.4281) -- (0.8894,0.4417) -- (0.9137,0.4550) -- (0.9380,0.4680) -- (0.9622,0.4808) -- (0.9865,0.4932) -- (1.0108,0.5054) -- (1.0351,0.5172) -- (1.0593,0.5288) -- (1.0836,0.5401) -- (1.1079,0.5510) -- (1.1321,0.5617) -- (1.1564,0.5722) -- (1.1807,0.5823) -- (1.2049,0.5922) -- (1.2292,0.6017) -- (1.2535,0.6111) -- (1.2778,0.6202) -- (1.3020,0.6290) -- (1.3263,0.6376) -- (1.3506,0.6459) -- (1.3748,0.6540) -- (1.3991,0.6619) -- (1.4234,0.6695) -- (1.4476,0.6770) -- (1.4719,0.6842) -- (1.4962,0.6912) -- (1.5204,0.6980) -- (1.5447,0.7047) -- (1.5690,0.7111) -- (1.5933,0.7174) -- (1.6175,0.7235) -- (1.6418,0.7294) -- (1.6661,0.7352) -- (1.6903,0.7407) -- (1.7146,0.7462) -- (1.7389,0.7515) -- (1.7631,0.7566) -- (1.7874,0.7616) -- (1.8117,0.7665) -- (1.8360,0.7712) -- (1.8602,0.7758) -- (1.8845,0.7803) -- (1.9088,0.7846) -- (1.9330,0.7889) -- (1.9573,0.7930) -- (1.9816,0.7970) -- (2.0058,0.8009) -- (2.0301,0.8047) -- (2.0544,0.8084) -- (2.0787,0.8121) -- (2.1029,0.8156) -- (2.1272,0.8190) -- (2.1515,0.8223) -- (2.1757,0.8256) -- (2.2000,0.8288);

    \draw[ax] (-2.2,-1.15)--(2.45,-1.15) node[pos=.5,below]{transverse coordinate};
    \draw[ax] (-2.2,-1.15)--(-2.2,1.35) node[above right,inner xsep=0pt]{null coordinate};
    \foreach \y/\h in {.829/$h_2$,.4145/$h_1$,0/$h_0$,-.4145/$h_{-1}$,-.829/$h_{-2}$}\node[right] at (2.2,\y){\h};
    \draw[open pt] (0,0) circle[radius=2pt]; \node[above=4pt] at (0,0){$P$};
  \end{scope}
  \node[anchor=base] at (-1.05,-3.36){(b) inside the region, $D\ge5$, under two density bounds};
\end{tikzpicture}
\caption{\textbf{Where levels of the entropic time accumulate.} Curves: level sets. In (a) every level in $(0,1)$ reaches the corner sphere; in (b) a whole interval of levels accumulates at a point inside the region. (a) The causal diamond with constant density, in the half-plane $(r,t)$. The numbers on the left are the values of the profile on the curves, not values of $t$. The levels drawn are those of the Gaussian profile $\Phi\bigl((\Phi^{-1}(U)+\Phi^{-1}(V))/\sqrt2\bigr)$. It is $\tau^*$ itself for $D=2$, and its leading term at the corner sphere $\Sigma_c$ for $D\ge3$ (Theorem~\ref{mthm:Cdiamond}). (b) The example of Theorem~\ref{mthm:Cthr}. Left: a point $P$ of the interior null segment $\gamma$ (schematic); dashed, the direction of the section. Right: the section through $P$ transverse to $\gamma$, computed from the formula of Section~\ref{sec:cuthr}, with the two axes magnified separately. The levels $h_i$ are distinct and all have $P$ in their closure, so $\tau^*$ has no limit at $P$. Its gradient has no singular part.}\label{fig:meet}\end{figure}

\paragraph{Null boundaries.} The causal diamond is a standard region in causal set theory, and its boundary is null. Let $\diamond=\{|x|<1-|t|\}\subset\R^{1,D-1}$ with $\rho$ constant, and put $r=|x|$, $U=\frac12(1+t-r)$ and $V=\frac12(1+t+r)$. The faces $\{U=0\}$ and $\{V=1\}$ meet along the corner sphere $\Sigma_c=\{t=0,\ r=1\}$, where $\tau^*$ must pass from $0$ to $1$. Let $\Phi$ be the standard normal distribution function.

\begin{mainthm}[Null boundaries]\label{mthm:Cdiamond}
Let $D\ge3$. The entropic time of the diamond with constant density is $C^\infty$ in the open diamond, with gradient in a compact subset of the open future cone on every compact set, the axis included. It is the only classical temporal solution with values in $[0,1]$ that tends to $0$ on $\{U=0\}$ and to $1$ on $\{V=1\}$ away from $\Sigma_c$. At the corner sphere,
\[
\tau^*=\Phi\Bigl(\frac{\Phi^{-1}(U)+\Phi^{-1}(V)}{\sqrt2}\Bigr)+O\Bigl(\frac1L\Bigr),\qquad L=\ln\frac1{\max(U,1-V)},
\]
and the order $1/L$ is exact along each fixed level of the main term other than $\frac12$. The same Gaussian profile, with an error $O(L^{-1/2})$, holds at every simple null edge with tip-free collars of a relatively compact causally convex region of a smooth globally hyperbolic spacetime, for every density that is $C^1$ and positive up to the boundary of the region.
\end{mainthm}

This is Theorems~\ref{thm:Cdiamond}, \ref{thm:diamondrate} and~\ref{thm:edgeU}; simple null edges with tip-free collars are defined in Section~\ref{sec:corners}, conditions (T1)--(T5). In short, two smooth null faces meet transversally along a compact spacelike surface of codimension two, and no light ray that generates one of the two faces meets a tip or a focal point in the closure of the region. A curved diamond whose null faces end at tips is not covered (Problem~\ref{prob:edges}). In dimension $1+1$ the main term is the exact entropic time of the diamond~\cite{ArtA}, so the leading profile at the corner is the same in every dimension. All the level sets accumulate at the corner sphere, and near it they separate according to the law $\ln(U/(1-V))=(2\Phi^{-1}(h)+o(1))\sqrt L$ on $\{\tau^*=h\}$, for every fixed $h\in(0,1)$ (Figures~\ref{fig:meet}(a) and~\ref{fig:corner}).

\paragraph{What a random order sees.} These results have a direct meaning for birth orders. At stage $h$, mark the first $\lfloor hN\rfloor$ points of the order. The random leaf at level $h$ bounds the set where the local fraction of marked points, averaged at a small scale $\varepsilon_N$, exceeds one half.

\begin{maincor}[Birth orders]\label{mcor:birth}
\textup{(a)} \emph{Smooth densities: the leaves converge.} In the setting of Theorem~\ref{mthm:CQ1}, let $\varepsilon_N\to0$ with $N\varepsilon_N^D/\ln N\to\infty$. The leaves of a uniform birth order smoothed at the scale $\varepsilon_N$ (\S\ref{sec:smoothleaves}) converge in probability to the leaves of $\tau^*$, in the Hausdorff distance and uniformly for the levels in $[\eta,1-\eta]$, for every $\eta\in(0,\frac12)$. These leaves are smooth spacelike hypersurfaces and satisfy the local volume slicing $\rho\,\alpha_{\mathrm{lap}}\sqrt{\mathfrak h}=C(x)$, in coordinates $(\tau^*,x)$ with zero shift, $\alpha_{\mathrm{lap}}$ being the lapse and $\mathfrak h$ the determinant of the induced metric.

\textup{(b)} \emph{Two bounds: the ranks converge where $\tau^*$ is continuous.} In the setting of Theorem~\ref{mthm:Ccrit}, for almost every sequence of sprinkled points the following holds conditionally on the points. The normalized ranks of a uniform birth order converge to $\tau^*$, in probability at exponential rate, uniformly on every compact set $K$ such that $\tau^*$, as a function on $\cR$, is continuous at every point of $K$. If $D\le4$, one can take $K=\bar\cR$.

\textup{(c)} \emph{Two bounds: the ranks see a jump.} In the same setting, let $\mathsf j(P)>0$ at a point $P$ of $\cR^\circ$ interior to a compact set $K$. If $0<\eta<\frac12\mathsf j(P)$, the probability, over the points and the order, that some normalized rank in $K$ differs from $\tau^*$ by more than $\eta$ does not tend to $0$. If $0<a<\mathsf j(P)$, then, for almost every sequence of points, the conditional probability $p_N$ that some normalized rank in $K$ differs from $\tau^*$ by more than $a$ satisfies $\frac1N\ln p_N\to0$: it does not decay exponentially.
\end{maincor}

Part (a) is Corollary~\ref{cor:AJC}. On toric slabs the convergence of the leaves was proved in~\cite[Theorem~7.4]{ArtA}; here the region is general and the limit is a classical solution. For constant density, the Poisson version of this corollary proves Al-Jiddah's \cite[Conjecture~7.1(a)]{AJ26} for the regions of Theorem~\ref{mthm:CQ1}, with leaf boundaries taken relative to the region; the conjecture itself does not mention global hyperbolicity, but some causality condition is necessary (\S\ref{sec:AJC}). For a general density it is a weighted extension. Part (b) is Theorem~\ref{thm:ranksB}, and part (c) is Theorem~\ref{thm:ranksNo} and Proposition~\ref{prop:ranksJ}. On the whole region, almost surely, the largest jump is the exact threshold for the conditional probability given the points: above it the probability of a deviation decays exponentially, below it the exponential rate is zero (Corollary~\ref{cor:ranksthr}). So the threshold of Theorem~\ref{mthm:Cthr} is visible in the random order. Uniform convergence is governed by continuity alone: on an open set, the ranks converge uniformly on compact subsets, in probability, if and only if $\tau^*$ is continuous there (Corollary~\ref{cor:ranksNo}).

\subsection{What each hypothesis gives}

Table~\ref{tab:frontier} collects the results on a region between two spacelike faces. It keeps three questions apart, because they can have different answers: the gradient, the continuity of $\tau^*$, and the validity of~\eqref{eq:ELC}.

\begin{table}[t]
\centering\small\setlength{\belowcaptionskip}{6pt}
\caption{What each hypothesis on the density gives, between two disjoint smooth spacelike Cauchy hypersurfaces with compact sections, for a density that is positive almost everywhere and has finite entropy. Three separate questions: the distributional derivative $D\tau^*$, the continuity of $\tau^*$ on $\bar\cR$, and whether \eqref{eq:ELC} holds weakly. The bounds are global: $m,M>0$ are constants on the whole region. ``Can fail'' and ``can jump'' refer to an example in the paper, in every dimension listed on that line. In the last two lines, the moment condition concerns the derivative only, and the examples do not satisfy it. Optimal H\"older exponents, the critical ratio in the fifth line and the weak equation under the moment conditions of the last two lines are open (Section~\ref{sec:open}).}\label{tab:frontier}
\begin{tabular}{@{}l@{\hspace{7pt}}l@{\hspace{7pt}}>{\raggedright\arraybackslash}p{4.2cm}@{\hspace{7pt}}>{\raggedright\arraybackslash}p{4.0cm}@{\hspace{8pt}}>{\raggedright\arraybackslash}p{1.8cm}@{}}
\toprule
Density $\rho$ & $D$ & Derivative $D\tau^*$ & Continuity of $\tau^*$ & Weak equation\\
\midrule
smooth, $>0$ & all & smooth and timelike up to the faces (Thms.~\ref{thm:Q1}, \ref{thm:D2}) & $C^\infty(\bar\cR)$ & yes\\\addlinespace[3pt]
$\ln\rho$ Lipschitz & all & in $W^{1,s}$ for all $s<\infty$, modulus $d\log(1/d)$ (Thms.~\ref{thm:L}, \ref{thm:M}, Cor.~\ref{cor:LG}), attained (Props.~\ref{prop:O}, \ref{prop:Of}) & $C^1(\bar\cR)$ & yes\\\addlinespace[3pt]
continuous, $>0$ & all & in $L^{1+\varepsilon}$ for some $\varepsilon>0$ (Thm.~\ref{thm:bvW}) & continuous (Cor.~\ref{cor:thrC}) & yes (Thm.~\ref{thm:cu5-9})\\\addlinespace[3pt]
$m\le\rho\le M$ & $\le4$ & in $L^{1+\varepsilon}$, $\varepsilon\asymp(M/m)^{-1/2}$ (Thm.~\ref{thm:bvW}); order of $\varepsilon$ optimal (Thm.~\ref{thm:bvsSharp}) & H\"older (Thms.~\ref{thm:thr}, \ref{thm:thrHol}) & yes (Thm.~\ref{thm:cu5-9})\\\addlinespace[3pt]
$m\le\rho\le M$ & $\ge5$ & the same & can be discontinuous along null segments (Thm.~\ref{thm:thr}); not where the local ratio is $<K(D)$ (Thm.~\ref{thm:thrK}) & yes (Thm.~\ref{thm:cu5-9})\\
\midrule
$\rho\ge m$ & all & a measure; in $L^1$ if $e^{\alpha\sqrt\rho}\in L^1$ for some $\alpha>0$ (Thm.~\ref{thm:bvsOne}) & can jump, even if $\rho$ is locally bounded in $\cR^\circ$ (Thm.~\ref{thm:cuJumpLow}) & can fail (Thm.~\ref{thm:cu5-7})\\\addlinespace[3pt]
$\rho\le M$ & all & a measure; in $L^1$ if $e^{\alpha/\sqrt\rho}\in L^1$ for some $\alpha>0$ (Thm.~\ref{thm:bvsOne}) & can jump (Thm.~\ref{thm:cuJump}) & can fail (Thm.~\ref{thm:cu5-7})\\
\bottomrule
\end{tabular}
\end{table}

Other results complete this picture. When the faces touch, the gradient is unbounded near every point where fibers of positive width shrink to a contact. On the central part of each fiber it is comparable to the inverse of the width (Proposition~\ref{prop:grW}), and this comparison extends to the whole fiber if the differentials of the two graphs have a common Dini modulus (Theorem~\ref{thm:grW}). Between one and two bounds, exponential moments of $\rho$ and $1/\rho$ still give $\tau^*\in W^{1,1}$ with a small gain of integrability, up to an exact threshold for the gain (Theorems~\ref{thm:bvsOne} and~\ref{thm:bvsNoGain}). The variational problem has a strong dual, and the entropy lost by a competitor of finite entropy is an explicit sum of three non-negative terms (Section~\ref{sec:current}); this gives a sharp stability of $\tau^*$ in the density.

\subsection{Ideas of the proofs}\label{sec:ideas}

\paragraph{A global bound for the tilt.} We deform the density from one for which the solution is explicit (Theorem~\ref{thm:DC}). Everything then rests on a uniform bound, along the deformation, for the hyperbolic angle $\theta$ between the gradient of the solution $u$ and a fixed observer field. In dimension $1+1$ a pointwise maximum principle gives it. In higher dimension the maximum principle leaves a term without a sign. For general local solutions, local data and oscillation do not control the tilt: in Minkowski space, linear functions with nearly null gradient solve the equation with constant density and have bounded oscillation. Our global proof uses both faces, and it is integral (Theorem~\ref{thm:GT}). Three fluxes through the slices, cut off where the angle is small, control a moment of $\cosh\theta$ jointly with the rate at which $u$ changes along the observer; the cut-off vanishes near the faces, which is why their curvature never enters. A barrier built from the Lorentzian distance shows that $u$ gains a fixed amount along causal curves on which $T$ increases by a fixed amount. A transport inequality along the normal flow converts this gain into higher moments of $\cosh\theta$, and a Moser iteration ends the proof.

\paragraph{Two bounds on the density.} For the Sobolev gain we compare $\tau^*$ with itself after a small variable shift along a time direction. The optimality of $\tau^*$ and the rising sun lemma on almost every vertical line give a self-improving integral inequality, in which the two bounds on $\rho$ enter only through their ratio. It excludes a singular part and gives a gain of order $(M/m)^{-1/2}$ in the exponent. Convex integration shows that this order is optimal.

The weak equation is a separate matter. Figure~\ref{fig:twofailures} shows the two types of failure side by side: in (a) the time is continuous and the current has a defect, in (b) the time jumps and there is no defect. The variational problem has a dual problem, solved by causal currents of the form $J=\rho\,\nabla\tau^*/q(\nabla\tau^*)+S$, where the defect $S$ is a singular vector measure with future causal directions. The current is carried by causal trajectories, along which $\tau^*$ is the time parameter (Theorem~\ref{thm:cuR}), and the defect records the singular variation of the trajectories when they are parametrized by the level of $\tau^*$. The example of Theorem~\ref{thm:cu5-7} sends a positive mass along null segments on which $\tau^*$ is constant (Figure~\ref{fig:twofailures}(a)). Under two density bounds, we compare the trajectories with auxiliary causal geodesics that minimize a smooth cost to a common target, so that, in the middle of the way, they are compressed by at most a fixed factor. The bounds turn this into a comparison of masses, which rules out all singular variation.

\paragraph{Why dimension five.} A jump of $\tau^*$ at a point forces a jump along an open null segment through that point. Let $D\ge3$; for $D=2$ there is no transverse variable, and the argument is simpler. In a tube of null width $\delta$ around the segment, the natural transverse radius is $\sqrt\delta$, and we count the trajectories that cross the tube. In units of the largest flux that the volume of the tube allows, with a small constant $\lambda_0$, each annulus of transverse radius $\lambda\lambda_0\sqrt\delta$, $\lambda\le1$, forces a flux of at least $c\lambda^{D-4}$ once $\delta$ is small enough, depending on $\lambda$. The sum over dyadic $\lambda\le1$ diverges exactly when $D\le4$, which is the contradiction (Figure~\ref{fig:whyfive}). For $D\ge5$ it converges, and the jump is realized by an explicit time function, for a density that is obtained by transport and oscillates near the segment. Continuity where the local contrast is moderate uses instead a test function that depends on the level and concentrates at a contact point of the jump, so that in this last step only the contrast of the density near this point matters; the two bounds on the whole region are used before it.

\paragraph{The corner.} In the interior, the diamond is approximated by smooth regions to which Theorem~\ref{mthm:CQ1} applies, and a maximum principle for radial solutions gives estimates that do not see the approximation. At the corner, the $1+1$ solution is transported by explicit changes of variables into sub- and supersolutions, which are compared directly with the maximizer. On a curved region the barriers are local, and the comparison needs no interior regularity.

\paragraph{Ranks.} Where $\tau^*$ is continuous, uniform convergence follows from convergence in the mean and monotonicity. For a deviation smaller than a jump, we raise $\tau^*$ on the causal future of a point $Q$ just before the discontinuity $P$. As $Q\to P$, the set where the function changes shrinks to a part of the light cone of $P$, which has measure zero, while the ranks just before $P$ are raised by almost the whole jump. The raised profile is constant on a small open set, so its own entropy is $-\infty$; mixing it with a small proportion of a smooth temporal function makes the entropy cost as small as we like. That the ranks do not converge uniformly near a jump has another cause. With probability bounded below, there are two incomparable sample points $x$ and $z$ on the two sides of the jump, with $\tau^*(x)$ larger than $\tau^*(z)$, such that every sample point in the past of $x$ is also in the past of $z$. Given the order of the other points, the rank of $x$ is uniform on an interval of integers. If some place in it gives a small error at both points, the interval also contains the places down to that of $z$, and a positive fraction of them give $x$ a large error; otherwise a large error is certain.

\subsection{Relation to earlier work}

\paragraph{The companion paper.} From~\cite{ArtA} we use the probabilistic interpretation of $\tau^*$, some estimates of the flat case, and, for the diamond, the results of its Section~10. The deterministic foundations are proved in Section~\ref{sec:found} for an arbitrary compact Cauchy surface. On toric sections,~\cite{ArtA} proves existence and uniqueness for continuous metrics and continuous positive densities, and its Theorem~5.3 gives uniqueness for more general densities when the supremum is finite. Beyond this, we quote from~\cite{ArtA} a few elementary lemmas and explicit solutions, and we adapt its probabilistic arguments in Sections~\ref{sec:sections} to~\ref{sec:secleaves}. On toric slabs, \cite[Theorems~5.19 and~5.21, Corollary~7.7]{ArtA} proves classical solvability and local volume slicing for the flat metric with constant density and for sufficiently small $C^{1,\alpha}$ perturbations of both. Theorem~\ref{mthm:CQ1} removes the smallness and the restriction on the topology for smooth data.

\paragraph{The equation.} Equation~\eqref{eq:ELC} is the case $p=0$ of the Lorentzian $p$-d'Alembertian. Mondino and Suhr~\cite[Appendix~A]{MoSu22} introduced the operator for negative exponents. Beran et al.~\cite[pp.~4, 6--7]{BBCGMORS24} studied its nonuniform ellipticity for nonzero $p<1$. Braun, Gigli, McCann, Ohanyan and S\"amann~\cite{BGMOS24} used it in an elliptic proof of the splitting theorems; the logarithmic case $p=0$ is included there, in~(2). A first-order Sobolev calculus for causal functions was introduced in~\cite{BBCGMORS24}; a relaxation approach to it, with the associated gradient flows, is developed for $p<0$ in~\cite{BGMV26}. Ohanyan~\cite{Oha26} proves interior smoothness of weak solutions that are assumed to be uniformly temporal, and rigidity statements. Theorem~\ref{mthm:CQ1} proves this uniform timelike bound, up to the faces. The exponential weight in our moment estimate is a form of an inequality of his work (Section~\ref{sec:Q1}). Braun~\cite{Bra26} constructs local $p$-harmonic temporal functions with perturbative gradient bounds; for a function that is already temporal and $p$-harmonic, Proposition~1.1 there gives local $C^{k+1,\alpha}$ regularity for a $C^{k,\alpha}$ metric. Here we establish the timelike bound for the maximizer itself, up to the boundary, and the Lipschitz endpoint. A joint work of De Philippis, Gigli, McCann, Ohanyan, Picerni and Zanardini~\cite{DPGMOPZ} on Lorentz $p$-harmonic functions in Minkowski space is in preparation. According to the abstract of a talk by Picerni~\cite{Pic26}, minimizers may be discontinuous and the natural setting is $\mathrm{BV}$; for $0<p<1$ they jump only across null hypersurfaces, in a way entirely determined by the boundary datum; and conditions on this datum, of bounded slope type, give existence, uniqueness and $C^{1,\alpha}$ regularity. We have seen this abstract, but not a manuscript of~\cite{DPGMOPZ}. The questions are close, but the cause of the singularities is different. There the jumps are determined by the boundary datum. Here the exponent is $p=0$, the data on the faces are the constants $0$ and $1$, and the density varies; the discontinuous maximizers of Theorem~\ref{mthm:Cthr} have no limit at the points of a null segment, but they belong to $W^{1,1}$.

\paragraph{Maximal surfaces and prescribed mean curvature.} The level sets of $\tau^*$ need not be maximal surfaces, but the difficulty is the same: to keep spacelike what could become null. For light segments and integral estimates in Minkowski space, see Bartnik and Simon~\cite{BS82} and the discussion in~\cite[pp.~145--147]{Bar88}. In a curved spacetime, Bartnik~\cite[\S3]{Bar88} used a maximum principle to estimate the tilt. For the $C^{1,1}$ regularity of area maximizing hypersurfaces across their light rays, see~\cite{Eck26}. For graphs in Minkowski space and Born--Infeld type equations, see Byeon, Ikoma, Malchiodi and Mari~\cite{BIMM24}, De Filippis and Mingione~\cite{DFM26} and Maniscalco and Mari~\cite{MM25}. The criterion of Proposition~\ref{prop:thrL} has the same structure as one of~\cite{DFM26}: a Lorentz space of finite second index, and a counterexample at the weak endpoint. For prescribed mean curvature between barriers, in a globally hyperbolic manifold with compact Cauchy hypersurface, Gerhardt obtained gradient bounds by truncation and weighted integral estimates~\cite[\S4]{Ger83}, and later by a parabolic maximum principle~\cite[Proposition~3.7]{Ger00}.

\paragraph{Duality and degenerate equations.} The dual problem of Section~\ref{sec:current} is related to Kantorovich duality for Lorentzian costs~\cite{McC20,KeSu20,MoSu22,Met24}; the differences are explained in \S\ref{sec:cu4}. The discontinuities of Theorem~\ref{mthm:Cthr} recall those of linear degenerate elliptic equations~\cite{FSSC98,Zho08}; there the coefficients degenerate, while here the density is bounded above and below and the degeneracy comes from the light cone. Detailed credits are given in each section.

\subsection{Limits and open questions}

The bounds of Theorems~\ref{mthm:Ccrit} and~\ref{mthm:Cthr} are global. We do not know the best H\"older exponent for $D=3,4$, nor the critical contrast for $D\ge5$, which lies between $K(D)$ and the contrast of our example. Curved regions whose null faces end at a tip are not covered by the last part of Theorem~\ref{mthm:Cdiamond}. Parts (b) and (c) of the conjecture of Al-Jiddah, on fluctuations, are not treated. Section~\ref{sec:open} lists these and other questions.

\subsection{Methods and use of AI tools}\label{sec:method}

The results, proofs and text of this paper were produced with an AI system (Claude Opus~5.5 and~5.6, Anthropic) under the author's direction; this applies to every result stated as proved. Several strategies and examples were first suggested in exchanges with ChatGPT (OpenAI), in particular for \S\S\ref{sec:Q1Mo}--\ref{sec:Q1tr}, for Theorems~\ref{thm:grW}, \ref{thm:bvW}, \ref{thm:bvsTyp}, \ref{thm:bvsOne}, \ref{thm:cu5-9} and~\ref{thm:ranksNo}, and for the counterexamples of Section~\ref{sec:cuone}; they were then derived again and checked. The proofs were checked in several AI reviews (ChatGPT, and separate Claude sessions). The longer algebraic identities (Lemmas~\ref{lem:W} and~\ref{lem:dnO}, the oscillating profile of Theorem~\ref{thm:thr}(b), the test function in the proof of Theorem~\ref{thm:thrK} and the barriers of \S\ref{sec:diamondbounds}) were also checked by computer algebra, or in exact or high-precision arithmetic; the scripts are in the archive deposited on Zenodo with this paper, \href{https://doi.org/10.5281/zenodo.25544632}{doi:10.5281/zenodo.25544632}.
On flat space-times, Theorems~\ref{thm:bvW}, \ref{thm:bvsOne}, \ref{thm:bvsNoGain}(b), \ref{thm:cu5-7}, \ref{thm:cuJump}, \ref{thm:thr}(b) and~\ref{thm:ranksNo} and Corollary~\ref{cor:bvsOrder} are formalized in Lean~4 with Mathlib, some with other explicit densities, and so is Theorem~\ref{thm:cuJumpLow} with the exponent $\frac{12}{11}$ in place of $\frac85$. On the flat slab with torus sections, and assuming a classical solution, so is the convergence of the ranks and of the smoothed leaves in Corollaries~\ref{cor:secunif} and~\ref{cor:AJC}. The code and the list of its differences from this paper are at \url{https://github.com/b-vignali/entropic-time-lean} and in the archive on Zenodo.
 In addition, the literature was searched with the same tools and with OpenAlex. All these reviews were automated: the paper has not been reviewed by a human specialist. The author takes full responsibility for its content.

\begin{table}[t]
\centering\small\setlength{\belowcaptionskip}{6pt}
\caption{The settings used in the paper. This is a guide; the definitions are in the sections indicated. In all of them $D\ge2$. Sampling densities are normalized, $\int\rho\,d\mathrm{vol}_g=1$. In (S) the equation and its estimates use a positive weight, and in (Gr) the ambient weight is normalized on the region for the variational problem.}\label{tab:settings}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.7cm}>{\raggedright\arraybackslash}p{3.4cm}l@{}}
\toprule
Setting & Region & Density & Defined in\\
\midrule
(G) & between two disjoint smooth spacelike Cauchy hypersurfaces, compact sections & continuous, $>0$; only measurable where stated & Sec.~\ref{sec:found}\\\addlinespace[2pt]
(B) & as in (G) & $0<m\le\rho\le M$ a.e. & \S\S\ref{sec:RP}, \ref{sec:cu5bis}, \ref{sec:cuthr}\\\addlinespace[2pt]
(S) & between two smooth, uniformly spacelike graphs in a fixed ambient slab & smooth, $>0$ & \S\ref{sec:Q1setting}\\\addlinespace[2pt]
(Gr) & the same with Lipschitz graphs, which may touch & smooth, $>0$ & Sec.~\ref{sec:graphs}\\\addlinespace[2pt]
(L) & product cylinder $[0,1]\times\Sigma$, metric $C^{1,1}$ & $\ln\rho$ Lipschitz & \S\ref{sec:Lset}\\\addlinespace[2pt]
(H) with (T) & causally convex, with a simple null edge and tip-free collars & $C^1$ and $>0$ up to the boundary & Sec.~\ref{sec:corners}\\\addlinespace[2pt]
(Slab$_\Sigma$) & between two $C^1$ spacelike graphs over a compact $\Sigma$, metric continuous & continuous, $>0$ & \S\ref{sec:secstate}\\\addlinespace[2pt]
(Conv$_S$) & non-empty, open, relatively compact and causally convex, metric continuous & continuous, $>0$ & \S\ref{sec:secstate}\\\addlinespace[2pt]
(Supp) & any compact support in a smooth globally hyperbolic spacetime & $\ge0$, finite entropy & \S\ref{sec:suppvar}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Guide to reading}

The paper has four parts and four appendices. Section~\ref{sec:found} proves existence and uniqueness, and is used everywhere. The rest of \textbf{Part~I} treats smooth and Lipschitz data: Section~\ref{sec:curved} reduces Theorem~\ref{mthm:CQ1} to a bound on the tilt and settles dimension two, Section~\ref{sec:Q1} proves the bound, and Sections~\ref{sec:lipschitz} and~\ref{sec:graphs} lower the regularity of the density and of the faces. \textbf{Part~II} treats measurable densities: Section~\ref{sec:current} develops the duality with causal currents, Sections~\ref{sec:RP} to~\ref{sec:cuone} prove Theorem~\ref{mthm:Ccrit}, and Sections~\ref{sec:cuthr} and~\ref{sec:cuhol} prove Theorem~\ref{mthm:Cthr}. \textbf{Part~III} treats null boundaries: Theorem~\ref{mthm:Cdiamond} is proved in Section~\ref{sec:Cdiamond} for the diamond and in Section~\ref{sec:corners} for curved regions. \textbf{Part~IV} returns to random orders: Section~\ref{sec:sections} extends the variational principle to general regions, Section~\ref{sec:support} treats general densities and proves Corollary~\ref{mcor:birth}(b)--(c), and Section~\ref{sec:secleaves} proves part~(a). The proofs of Section~\ref{sec:sections} list the changes to be made in those of~\cite{ArtA}, and must be read together with that paper. Section~\ref{sec:open} lists open problems. The appendices contain an interior estimate, the densities that attain the modulus of Section~\ref{sec:lipschitz}, the corner computations of Section~\ref{sec:graphs}, and a complement to Section~\ref{sec:current} on densities whose maximizers have the same leaves.

The parts are largely independent. The logical order is
\[
\begin{gathered}
\ref{sec:found}\to\ref{sec:curved}\to\ref{sec:Q1}\to\{\ref{sec:lipschitz},\ref{sec:graphs},\ref{sec:Cdiamond}\},\qquad \ref{sec:found}\to\ref{sec:sections}\to\{\ref{sec:support},\ref{sec:secleaves}\},\\
\ref{sec:found}\to\ref{sec:current}\to\{\ref{sec:RP},\ref{sec:cu5bis}\}\to\{\ref{sec:cuone},\ref{sec:cuthr}\to\ref{sec:cuhol}\}.
\end{gathered}
\]
The two halves of Theorem~\ref{mthm:Ccrit}, the Sobolev gain (Section~\ref{sec:RP}) and the weak equation (Section~\ref{sec:cu5bis}), can be read separately; the first needs little from Section~\ref{sec:current}. In addition, Section~\ref{sec:corners} uses Section~\ref{sec:Cdiamond} and one bound of Section~\ref{sec:RP}, Section~\ref{sec:support} uses Sections~\ref{sec:current}, \ref{sec:cuthr} and~\ref{sec:cuhol}, and Section~\ref{sec:secleaves} uses Theorem~\ref{mthm:CQ1} and one bound of Section~\ref{sec:cuthr}. On a first reading one can skip Sections~\ref{sec:graphs} and~\ref{sec:corners} and the appendices. A reader interested in the equation with smooth data can read Sections~\ref{sec:found} to~\ref{sec:Q1}; one interested in the dimension threshold, Section~\ref{sec:found}, the statements of Section~\ref{sec:current}, and Sections~\ref{sec:RP} to~\ref{sec:cuhol}; one interested in random orders, the statements of Section~\ref{sec:cuthr} and Sections~\ref{sec:sections} to~\ref{sec:secleaves}.

Table~\ref{tab:settings} lists the settings. The letter $N$ denotes a number of points in probabilistic statements, and the lapse of a time function in Sections~\ref{sec:curved} to~\ref{sec:cu5bis}.

\clearpage
\setcounter{tocdepth}{1}
{\small\makeatletter
\renewcommand*\l@section[2]{\addpenalty\@secpenalty\addvspace{1.5pt}\begingroup\setlength\@tempdima{1.8em}\parindent\z@\rightskip\@pnumwidth\parfillskip-\@pnumwidth\leavevmode\advance\leftskip\@tempdima\hskip-\leftskip#1\nobreak\hfil\nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup}%
\renewcommand*\l@part[2]{\addpenalty{-\@highpenalty}\addvspace{5pt}\begingroup\setlength\@tempdima{1.8em}\parindent\z@\rightskip\@pnumwidth\parfillskip-\@pnumwidth\leavevmode\bfseries#1\hfil\hb@xt@\@pnumwidth{\hss#2}\par\nobreak\endgroup}%
\makeatother
\tableofcontents}

\clearpage
\part{Smooth and Lipschitz data}
\section{Existence and uniqueness of the entropic time}\label{sec:found}
The definition of $\tau^*$ asks for a maximizer in a class of functions that are only monotone along causal curves. We prove that it exists and is unique, first between two smooth spacelike Cauchy hypersurfaces and then for every density of finite entropy with compact support, and we give the two tools used later to recognize and to control it: calibration by a divergence-free field, and comparison with barriers.

The companion paper~\cite{ArtA} proves existence and uniqueness for toric sections and continuous positive densities (\cite{ArtA}, \S2.2, setting (Slab), and \S\S4--5). Here the compact section is arbitrary, as in Theorem~\ref{mthm:CQ1}, and the density is only measurable, positive almost everywhere, with finite entropy. The proofs follow~\cite{ArtA}, \S5, except at three places: the adapted time function, the global bound of variation, and the Gauss--Green formula behind the calibration.

We start with a continuous positive density, in setting (G) below. Theorem~\ref{thm:Exist} allows a measurable density. Theorem~\ref{thm:suppE} also allows the density to vanish and its support to be an arbitrary compact set, with uniqueness modulo the sampling measure.

\paragraph{Setting (G).} Let $(M,g)$ be a smooth, connected, time-oriented, globally hyperbolic spacetime of dimension $D\ge2$ and signature $(+,-,\dots,-)$, with compact Cauchy hypersurfaces. Let $\Sigma_0,\Sigma_1$ be smooth spacelike Cauchy hypersurfaces with $\Sigma_1\subset I^+(\Sigma_0)$, and let $\cR=J^+(\Sigma_0)\cap J^-(\Sigma_1)$; it is causally convex. Let $\rho\in C^0(\bar\cR)$, $\rho>0$, with $\int_\cR\rho\,d\mathrm{vol}_g=1$.

Let $\mathcal C$ be the open cone of future timelike covectors and $q(p)=g^{-1}(p,p)$. On $\overline{\mathcal C}$ put $F(p)=\frac12\ln q(p)$, with $F=-\infty$ where $q=0$, and on $\mathcal C$ put $A(p)=p^\sharp/q(p)$. Let $\cM_D$ be the set of functions $\cR\to[0,1]$ that are non-decreasing along future causal curves, up to equality almost everywhere.

For $\tau\in L^1_{\mathrm{loc}}(\cR^\circ)$, $D_g\tau$ denotes the covector-valued distribution $\int D_g\tau(X)=-\int\tau\operatorname{div}_gX\,d\mathrm{vol}_g$, for compactly supported smooth fields $X$. When it is a measure, $\nabla\tau$ is the density of its absolutely continuous part and $D_g^s\tau$ its singular part. The functional is
\[
\cS_\rho[\tau]=\int_\cR\rho\Bigl[F(\nabla\tau)-\frac1D\ln\rho\Bigr]d\mathrm{vol}_g\in[-\infty,\infty).
\]
By the conformal reduction (\cite{ArtA}, equation (2.1)), $\cS_\rho[\tau]=\int_\cR\frac12\ln q_{\tilde g}(\nabla\tau)\,d\mathrm{vol}_{\tilde g}$ with $\tilde g=\rho^{2/D}g$, a metric with the same cones.

A \emph{classical temporal solution} is a function $u\in C^2(\bar\cR)$ with $du\in\mathcal C$ on $\bar\cR$, $u=0$ on $\Sigma_0$, $u=1$ on $\Sigma_1$, and $\operatorname{div}(\rho A(du))=0$ in the sense of distributions in $\cR^\circ$. For $\rho\in C^1$ this is the classical equation~\eqref{eq:ELC}. For a merely continuous $\rho$ the distributional sense is needed. Take $u=t$ on a flat cylinder and $\rho$ proportional to $1+\mathsf c(t)$, with $\mathsf c$ the Cantor function: the pointwise divergence vanishes almost everywhere, but $u$ is not the maximizer.

For $\Sigma_0\cong\mathbb T^{D-1}$, Lemma~\ref{lem:Tadapt} identifies $\cR$ with $[0,1]\times\mathbb T^{D-1}$, which is an instance of (Slab).

\subsection{An adapted time and bounded variation}
\begin{lemma}[Adapted time function]\label{lem:Tadapt}
(o) $\cR$ is compact, and a smooth manifold with boundary $\Sigma_0\sqcup\Sigma_1$. (a) There is a smooth function $T$ near $\bar\cR$ with $T=0$ on $\Sigma_0$, $T=1$ on $\Sigma_1$ and $dT\in\mathcal C$ on $\bar\cR$. (b) Let $V=\nabla T/q(dT)$, so that $dT(V)=1$, and let $\phi_s$ be its flow. Then $\Psi(s,y)=\phi_s(y)$ is a diffeomorphism $[0,1]\times\Sigma_0\to\bar\cR$ with $T\circ\Psi(s,y)=s$; in particular $\cR$ is connected.
\end{lemma}

\begin{proof}
By Bernal and S\'anchez~\cite{BeSa06}, Theorem~1.2, for each $i$ there is a smooth Cauchy temporal function $T_i$ on $M$ with $T_i^{-1}(0)=\Sigma_i$. In our signature, $dT_i\in\mathcal C$.

(o) The flow of $\nabla T_0/q(dT_0)$ identifies $M$ with $\R\times\Sigma_0$, with $T_0$ as the first coordinate. Each flow line is an inextendible timelike curve. It therefore meets the Cauchy hypersurface $\Sigma_1$ exactly once, and it does so in $\{T_0>0\}$ since $\Sigma_1\subset I^+(\Sigma_0)$. Hence $\Sigma_1=\{s=F_1(y)\}$ for some smooth $F_1>0$, by the implicit function theorem: the flow is transverse to the spacelike $\Sigma_1$. Since $J^+(\Sigma_0)=\{T_0\ge0\}$ and $J^-(\Sigma_1)=\{s\le F_1(y)\}$, we get $\cR\cong\{0\le s\le F_1(y)\}$.

(a) On $\bar\cR=\{T_0\ge0\}\cap\{T_1\le0\}$ the functions $T_0$ and $-T_1$ are non-negative and do not vanish together, since $\Sigma_0\cap\Sigma_1=\emptyset$. By compactness $T_0-T_1>0$ on a neighborhood of $\bar\cR$, and there we put
\[
T=\frac{T_0}{T_0-T_1},\qquad dT=\frac{(-T_1)\,dT_0+T_0\,dT_1}{(T_0-T_1)^2}.
\]
Then $T=0$ on $\Sigma_0$ and $T=1$ on $\Sigma_1$. On $\bar\cR$ the two coefficients of $dT$ are non-negative and not both zero, and $dT_0,dT_1\in\mathcal C$; since $\mathcal C$ is a convex cone, $dT\in\mathcal C$ on $\bar\cR$.

(b) Along the integral curve from $y\in\Sigma_0$, $T(\phi_sy)=s$ as long as the curve stays in $\bar\cR$. The curve cannot leave $\bar\cR$ before $s=1$, because $T$ takes only the values $0$ and $1$ on $\partial\cR$ and $V$ is transverse to both faces. By compactness it exists up to $s=1$, and $\phi_1(y)\in\Sigma_1$. Backwards, the curve from $z$ reaches $\Sigma_0$ at the parameter $-T(z)$. So $\Psi$ has the smooth inverse $z\mapsto(T(z),\phi_{-T(z)}(z))$. Finally, $\Sigma_0\cong M/\R$ is connected.
\end{proof}

\begin{lemma}[Bounded variation]\label{lem:BV}
Fix a smooth Riemannian metric $h$ near $\bar\cR$, used for norms.

(a) Let $\tau\in\cM_D$. Then $\tau\in BV_{\mathrm{loc}}$ in every chart of $\cR^\circ$, and $D_g\tau$ is a Radon measure whose polar lies in $\overline{\mathcal C}$, $|D_g\tau|_h$-almost everywhere. Moreover $|D_g\tau|_h(\cR^\circ)\le C_0$, with $C_0$ depending only on $(\cR,g,h,T)$. Consequently $\tau\in BV$ in every \emph{regular} chart $\kappa:W\to\R^D$, that is, the restriction of a chart of $M$ defined on a neighborhood of $\bar W$. This includes regular boundary charts, which send $W\cap\cR^\circ$ to an open half-ball; there the conclusion is $\tau\in BV(\kappa(W\cap\cR^\circ))$.

(b) $\sup_{\cM_D}\cS_\rho<\infty$ and $\cS_\rho[T]>-\infty$.
\end{lemma}

Bounded variation in an arbitrary chart is false. On a flat cylinder, $t$ has infinite variation in the chart $(r,x)\mapsto(r+\frac18\sin(1/x),x)$.

\begin{proof}
(a) Near a point of $\cR^\circ$, choose a chart and an open cone $\Gamma$ of constant vectors that are future timelike on a neighborhood $W$. First, $\tau$ is Lebesgue measurable (compare~\cite{ArtA}, Lemma~2.3): along $D$ independent vectors of $\Gamma$ it is non-decreasing in each coordinate, so in these coordinates the boundary of each superlevel set meets every line of direction $(1,\dots,1)$ in at most one point, and is null by Fubini. For $e\in\Gamma$, $\tau(x+\varepsilon e)\ge\tau(x)$, so $\partial_e\tau$ is a positive distribution, hence a positive measure. Taking $D$ independent vectors of $\Gamma$ gives $\tau\in BV(W')$ for $W'\Subset W$. Test with the countable family of pairs $(e_j,B_j)$, where $e_j$ has rational coordinates, $B_j$ is a rational ball of the chart and $e_j$ is future timelike on $B_j$: at every point $z$, the $e_j$ with $z\in B_j$ are dense in the future timelike cone of $g(z)$. This shows that the polar lies in the dual cone of the future cone, which is $\overline{\mathcal C}$.

For the global bound, there is $C_1$ with $|p|_h\le C_1\,p(V)$ for all $p\in\overline{\mathcal C}$ over $\bar\cR$, so $|D_g\tau|_h\le C_1\,D_g\tau(V)$. Write $\Psi^*d\mathrm{vol}_g=J_g\,ds\,dA_0$, with $J_g$ smooth and positive. For every $y\in\Sigma_0$, the function $s\mapsto\tau(\Psi(s,y))$ is non-decreasing with values in $[0,1]$. Slicing along $\partial_s$ (Fubini in the coordinates $(s,y)$, with~\cite{AFP00}, Theorem~3.103, which applies to $L^1_{\mathrm{loc}}$ functions, on a finite Borel partition of $\Sigma_0$ subordinate to charts) then gives $\int D_g\tau(V)\le\max J_g\cdot A_0(\Sigma_0)$.

(b) As in~\cite{ArtA}, \S5, $F(p)\le\ln(1+|p|_h)+C$ on $\overline{\mathcal C}$, and $a\ln b\le a\ln a-a+b$. So $\rho F(\nabla\tau)^+\le\rho|\ln\rho|+1+|\nabla\tau|_h+C\rho$, whose integral is bounded by (a). Finally, $F(dT)$ is bounded on $\bar\cR$.
\end{proof}

\subsection{Calibration by divergence-free fields}\label{sec:calib}
\begin{lemma}[Normal trace of a continuous field]\label{lem:trace}
Let $\Omega=B_r\cap\{x_D>0\}$, and let $Y\in C^0(\bar\Omega;\R^D)$ have support compact in $B_r\cap\{x_D\ge0\}$ and $\operatorname{div}Y\in C^0(\bar\Omega)$ in $\mathcal D'(\Omega)$. Then Anzellotti's weak normal trace~\cite{Anz83} of $Y$ equals $Y\cdot\nu$ almost everywhere on $\partial\Omega$.
\end{lemma}

\begin{proof}
Extend $Y$ by $0$ to the closed half-space. The extension is continuous, and its divergence on the open half-space is $\operatorname{div}Y$ extended by $0$, since $Y$ vanishes near the curved part of $\partial\Omega$. Let $Y_j=Y(\cdot+\varepsilon_je_D)*\eta_{\delta_j}$, with $0<\delta_j<\varepsilon_j\to0$. These fields are smooth near $\bar\Omega$, converge uniformly to $Y$, and have bounded divergence. Their weak normal trace is $Y_j\cdot\nu$ (\cite{Anz83}, formula~(1.8)). Apply the bound $\|[Z\cdot\nu]\|_{L^\infty(\partial\Omega)}\le\|Z\|_{L^\infty(\Omega)}$ of~\cite{Anz83}, Theorem~1.2, to $Z=Y_j-Y$: the traces converge uniformly to that of $Y$.
\end{proof}

In the calibration argument we evaluate the boundary flux of a continuous field against the trace of a $BV$ competitor. Lemma~\ref{lem:trace} says that the normal trace of the Gauss--Green formula is then the ordinary normal component.

\begin{proposition}[Calibration]\label{prop:Cal}
Let $\tau_A\in C^1(\bar\cR)$ with $\tau_A=0$ on $\Sigma_0$, $\tau_A=1$ on $\Sigma_1$, $d\tau_A\in\mathcal C$ on $\bar\cR$, and $\operatorname{div}(\rho A(d\tau_A))=0$ in $\mathcal D'(\cR^\circ)$. Then $\cS_\rho[\sigma]\le\cS_\rho[\tau_A]$ for every $\sigma\in\cM_D$, with equality if and only if $\sigma=\tau_A$ almost everywhere.
\end{proposition}

\begin{proof}
Let $X=\rho A(d\tau_A)$, a continuous future timelike field with $\operatorname{div}_gX=0$. Take a finite atlas of $\bar\cR$ whose charts are defined near the closures of their domains, map onto balls and half-balls, and flatten $\partial\cR$. Take a partition of unity $(\varphi_k)$ supported away from the artificial boundaries of these domains. In each chart, the field $Y_k=\sqrt{|\det g|}\,\varphi_kX$ is continuous, with continuous divergence $\sqrt{|\det g|}\,d\varphi_k(X)$, and $\sigma\in BV\cap L^\infty$ there by Lemma~\ref{lem:BV}. Anzellotti's Gauss--Green formula (\cite{Anz83}, Theorem~1.9 and Proposition~2.3), with Lemma~\ref{lem:trace} for the boundary term, gives, with the positive flux measures $d\Phi_i=g(X,n_i)\,dA_{g,i}$, where $n_i$ is the future unit normal of $\Sigma_i$ (no orientation of $\cR$ is needed),
\[
\int\sigma\,d\varphi_k(X)\,d\mathrm{vol}_g+\int\varphi_k\,D_g\sigma(X)=\int_{\Sigma_1}\varphi_k\,\mathrm{Tr}\,\sigma\,d\Phi_1-\int_{\Sigma_0}\varphi_k\,\mathrm{Tr}\,\sigma\,d\Phi_0 .
\]
Summing over $k$, the first terms cancel because $\sum_kd\varphi_k=0$. Hence
\[
\int_\cR D_g\sigma(X)=\int_{\Sigma_1}\mathrm{Tr}\,\sigma\,d\Phi_1-\int_{\Sigma_0}\mathrm{Tr}\,\sigma\,d\Phi_0 .
\] With $\sigma\equiv1$, $\Phi_0(\Sigma_0)=\Phi_1(\Sigma_1)=:\Phi$.

The conclusion is that of~\cite{ArtA}, Proposition~5.9, in three steps. First, $\int D_g\sigma(X)\le\Phi$ since $0\le\sigma\le1$. Second, $D^s_g\sigma(X)\ge0$. Third, the pointwise inequality (see~\eqref{eq:ptdual} below) $F(p)\le p(a)-1-\ln|a|$ of~\cite{ArtA}, Lemma~5.8, applied with $a=A(d\tau_A)$, gives $\cS_\rho[\sigma]\le\Phi-1-\int\rho\ln|A(d\tau_A)|-\frac1D\int\rho\ln\rho$. For $\tau_A$ every inequality is an equality, and $\Phi=1$. In the case of equality, $\nabla\sigma=\nabla\tau_A$ and $D^s_g\sigma=0$, so $\sigma-\tau_A$ is constant on the connected set $\cR^\circ$. The trace on $\Sigma_1$ shows that this constant is $0$.
\end{proof}

\subsection{Uniqueness}\label{sec:uniq}
Uniqueness needs neither strict concavity nor any regularity. It comes from two operations that preserve monotone functions: taking the maximum and the minimum of two of them, and relabeling the values. We state the lemma so that it covers every class of competitors used in this paper.

\begin{lemma}[Relabeling and lattice]\label{lem:relabel}
Let $\Omega$ be an open subset of a manifold with a continuous time-oriented Lorentzian metric, let $\mu=\rho\,d\mathrm{vol}_g$ be a probability on $\Omega$, $\rho\ge0$, and let $\mathcal T\subset BV_{\mathrm{loc}}(\Omega;[0,1])$ be a class of functions with $\nabla u\in\overline{\mathcal C}$ almost everywhere. Assume that $u\wedge v$, $u\vee v$ and $g\circ u$ are in $\mathcal T$ whenever $u,v\in\mathcal T$ and $g$ is an increasing $C^1$ diffeomorphism of $[0,1]$, that $F(\nabla u)^+\in L^1(\mu)$ for $u\in\mathcal T$, and that $\mathcal F(u)=\int F(\nabla u)\,d\mu$ has a finite supremum on $\mathcal T$.

(a) If $u$ is a maximizer of $\mathcal F$ on $\mathcal T$, then $\int\varphi'(u)\,d\mu=0$ for every $\varphi\in C^1([0,1])$ with $\varphi(0)=\varphi(1)=0$. Equivalently $u_\#\mu=\mathrm{Leb}_{[0,1]}$; in particular $\int u\,d\mu=\frac12$.

(b) Two maximizers agree $\mu$-almost everywhere.
\end{lemma}

\begin{proof}
(a) For $|\varepsilon|$ small, $g_\varepsilon(t)=t+\varepsilon\varphi(t)$ is an increasing diffeomorphism of $[0,1]$. By the chain rule in $BV$ (\cite{AFP00}, Theorem~3.96), $\nabla(g_\varepsilon\circ u)=(1+\varepsilon\varphi'(u))\nabla u$ almost everywhere, and $F(cp)=\ln c+F(p)$. So
\[
0\ge\mathcal F(g_\varepsilon\circ u)-\mathcal F(u)=\int\ln\bigl(1+\varepsilon\varphi'(u)\bigr)\,d\mu
\]
for both signs of $\varepsilon$. Divide by $\varepsilon$ and let $\varepsilon\to0$. For the law of $u$, let $k$ be continuous on $[0,1]$ and take $\varphi(t)=\int_0^tk-t\int_0^1k$: then $\int k(u)\,d\mu=\int_0^1k$. The choice $\varphi(t)=t(1-t)$ gives the mean.

(b) Let $u,v$ be maximizers. Almost everywhere the pair $\{\nabla(u\vee v),\nabla(u\wedge v)\}$ is the pair $\{\nabla u,\nabla v\}$ (\cite{ArtA}, Lemma~5.2, which is local). Hence
\begin{equation}\label{eq:lattice}
\mathcal F(u\wedge v)+\mathcal F(u\vee v)=\mathcal F(u)+\mathcal F(v)=2\sup\mathcal F ,
\end{equation}
so $u\wedge v$ and $u\vee v$ are maximizers too. By (a) both have mean $\frac12$, and $u\wedge v\le u\vee v$. They coincide $\mu$-almost everywhere, and so do $u$ and $v$.
\end{proof}

The domain may be disconnected and $\rho$ may vanish; uniqueness then holds $\mu$-almost everywhere only. This is the argument of~\cite{ArtA}, Theorem~5.3, with its Lemma~5.1 replaced by the two-sided variation in~(a). The hypothesis $F(\nabla u)^+\in L^1(\mu)$ holds whenever $\rho\ln\rho$ and $|\nabla u|_h$ are integrable on $\Omega$ and $\Omega$ has compact closure: then $\rho F(\nabla u)^+\le\rho|\ln\rho|+1+|\nabla u|_h+C\rho$, as in the proof of Lemma~\ref{lem:BV}(b).

\begin{theorem}[Uniqueness]\label{thm:Uniq}
(a) $\cS_\rho$ has at most one maximizer on $\cM_D$.

(b) Let $u\in C^1(\bar\cR)$ with $du\in\mathcal C$ on $\bar\cR$, $u=0$ on $\Sigma_0$ and $u=1$ on $\Sigma_1$, solve $\operatorname{div}(\rho A(du))=0$ in $\mathcal D'(\cR^\circ)$; for instance, $u$ is a classical temporal solution. Then $u$ is the unique maximizer, and we write $\tau^*=u$.
\end{theorem}

\begin{proof}
(a) By Lemma~\ref{lem:BV}, Lemma~\ref{lem:relabel} applies to $\mathcal T=\cM_D$: maxima, minima and relabelings of functions non-decreasing along causal curves are again non-decreasing. Since $\rho>0$, equality $\mu$-almost everywhere is equality almost everywhere.

(b) This is Proposition~\ref{prop:Cal}.
\end{proof}

\subsection{Comparison and barriers}\label{sec:comp}
\begin{proposition}[Comparison and barriers]\label{prop:comp}
Let $u$ be a classical temporal solution.

(a) Let $w\in C^1(\bar\cR)$ with $dw\in\mathcal C$ be a weak subsolution in the sense of~\cite{ArtA}, \S5.6, that is, $\operatorname{div}(\rho A(dw))\le0$ in the sense of distributions, with $w\le u$ on $\partial\cR$. Then $w\le u$ on $\bar\cR$. The same holds, symmetrically, for supersolutions.

(b) Let $\rho\in C^1(\bar\cR)$ and let $T$ be as in Lemma~\ref{lem:Tadapt}. Let $b_T=\max_{\bar\cR}|\operatorname{div}(\rho A(dT))|/\rho$ and $K\ge b_T$ with $K>0$, and put
\[
\psi_-(s)=\frac{e^{Ks}-1}{e^K-1},\qquad\psi_+(s)=\frac{1-e^{-Ks}}{1-e^{-K}}.
\]
Then $\psi_-(T)\le u\le\psi_+(T)$. Moreover $du=\kappa\nu$ on $\partial\cR$, where $\nu$ is the future unit conormal and
\[
\kappa\in\bigl[c_TK/(e^K-1),\,C_TKe^K/(e^K-1)\bigr],\qquad c_T=\min_{\bar\cR}\sqrt{q(dT)},\quad C_T=\max_{\bar\cR}\sqrt{q(dT)}.
\]
\end{proposition}

\begin{proof}
(a) Test the subsolution inequality and the equation with $\phi_\varepsilon=(w-u-\varepsilon)^+$. It is Lipschitz with compact support in $\cR^\circ$, and we get $\int_{\{w-u>\varepsilon\}}\rho\langle A(dw)-A(du),dw-du\rangle\ge0$. The map $-A=-\nabla F$ is strictly monotone on $\mathcal C$, because $D^2F(p)[ap+\omega]^2=-a^2+q(\omega)/q(p)<0$ whenever $g^{-1}(p,\omega)=0$ and $(a,\omega)\ne0$. Hence $d\phi_\varepsilon=0$ almost everywhere. So $\phi_\varepsilon$ is constant on the connected set $\cR^\circ$, and therefore $\phi_\varepsilon=0$.

(b) We have $\operatorname{div}(\rho A(d\psi(T)))=\psi'(T)^{-1}[\operatorname{div}(\rho A(dT))-\rho\psi''/\psi']$, and $\psi_\mp''/\psi_\mp'=\pm K$. So $\psi_-(T)$ is a subsolution and $\psi_+(T)$ a supersolution, with the same boundary values as $u$, and (a) applies. On each face, $u$ and $\psi_\pm(T)$ are constant, so their differentials are conormal. The one-sided normal derivatives compare in the right order, and $\psi_-'(0)=\psi_+'(1)=K/(e^K-1)$, $\psi_+'(0)=\psi_-'(1)=Ke^K/(e^K-1)$. This gives the bounds.
\end{proof}

\begin{corollary}[Interior values and a priori estimate]\label{cor:EInt}
Let $u=\tau^*$ be a classical temporal solution. Then $0<u<1$ in $\cR^\circ$, with bounds uniform on compact sets, since $\frac d{ds}u(\Psi(s,y))=du(V)>0$. For every $\zeta\in\cM_D$,
\[
\int\rho\,\frac{\langle du,\nabla\zeta\rangle}{q(du)}\,d\mathrm{vol}_g\le1,
\]
by the proof of~\cite{ArtA}, Lemma~5.14, or by the flux formula of Proposition~\ref{prop:Cal} with $\sigma=\zeta$. For $\zeta=T$, with $\theta$ the rapidity of $du$ with respect to $dT$, this reads $\int\rho\cosh\theta/\sqrt{q(du)}\,d\mathrm{vol}_g\le1/c_T$.
\end{corollary}

\paragraph{Flat case.} In Minkowski space with toric sections and constant density, $\tau^*$ is a classical solution (\cite{ArtA}, Theorem~5.19).

\subsection{Measurable densities}\label{sec:exist}

\begin{theorem}[Existence on every compact section]\label{thm:Exist}
Keep the geometry of setting (G), and let $\rho$ be measurable, with $\rho>0$ almost everywhere, $\int_\cR\rho\,d\mathrm{vol}_g=1$ and $\int_\cR\rho|\ln\rho|\,d\mathrm{vol}_g<\infty$. Then $\cM_D$ is compact in $L^1(\cR)$, $\cS_\rho$ is upper semicontinuous on $(\cM_D,L^1)$, and $\cS_\rho$ has exactly one maximizer $\tau^*$ on $\cM_D$.
\end{theorem}

The proof rests on a pointwise duality. For $p\in\overline{\mathcal C}_x$ and a future timelike vector $Y\in T_xM$, with $|Y|=\sqrt{g(Y,Y)}$,
\begin{equation}\label{eq:ptdual}
F(p)\le p(Y)-1-\ln|Y|,
\end{equation}
with equality if and only if $p\in\mathcal C$ and $Y=A(p)$, and $\inf_Y\{p(Y)-1-\ln|Y|\}=F(p)$ for every $p\in\overline{\mathcal C}$, including the value $-\infty$ on $\partial\mathcal C$. Indeed, the reverse Cauchy--Schwarz inequality and $\ln x\le x-1$ give~\eqref{eq:ptdual} when $q(p)>0$ (\cite{ArtA}, Lemma~5.8), with equality if and only if $Y=A(p)$. If $p\ne0$ is null, take a frame with $p=e^0-e^1$ and $Y=e^{s/2}(\cosh s\,e_0+\sinh s\,e_1)$; the right side is $e^{-s/2}-1-s/2\to-\infty$. If $p=0$, let $|Y|\to\infty$.

\begin{proof}[Proof of Theorem~\ref{thm:Exist}]
\emph{Compactness.} Cover $\bar\cR$ by finitely many regular charts, each mapping its part of $\cR^\circ$ onto a ball or an open half-ball. By Lemma~\ref{lem:BV}(a), whose proof does not use the continuity of $\rho$, every $\tau\in\cM_D$ is bounded in $BV$ of these domains, uniformly. The compact embedding of $BV$ into $L^1$ on bounded extension domains (\cite{AFP00}, Theorem~3.23), with a common subsequence for all charts, gives precompactness. $\cM_D$ is closed: if $\tau_n\to\tau$ in $L^1$, a subsequence converges almost everywhere, and its pointwise $\limsup$ is non-decreasing along causal curves, takes values in $[0,1]$ and equals $\tau$ almost everywhere (\cite{ArtA}, Lemma~4.8(a), whose argument uses only the order).

\emph{Interior upper semicontinuity.} Since $\rho$ is only measurable, we put $\rho\,d\mathrm{vol}_g$ into the measure, as a second component, and keep it out of the integrand. Let $\chi\in C^\infty_c(\cR^\circ)$, $0\le\chi\le1$, and $S_\chi(\tau)=\int\chi\rho F(\nabla\tau)\,d\mathrm{vol}_g\in[-\infty,\infty)$. Fix a smooth unit future timelike field $X_0$ near $\bar\cR$ and put, for $p\in T^*_xM$ and $a\in\R$,
\[
L_x(p,a)=\sup\bigl\{p(X_0-Z)+a\ln|Z|:\ Z\in T_xM\ \text{future timelike}\bigr\}\in[0,\infty].
\]
Taking $Z=X_0$ gives $L_x\ge0$. $L_x$ is convex and positively homogeneous of degree $1$ in $(p,a)$, and $L$ is lower semicontinuous in $(x,p,a)$: in a smooth time-oriented Lorentz-orthonormal frame, $Z$ ranges over a fixed open cone of components. By~\eqref{eq:ptdual} with $Z=aY$, for $p\in\overline{\mathcal C}_x$,
\[
L_x(p,a)=p(X_0)-aF(p)-a+a\ln a\quad(a>0),\qquad L_x(p,0)=p(X_0),
\]
and $L_x(p,a)=+\infty$ if $a<0$ or $p\notin\overline{\mathcal C}_x$. In each chart, $\mathfrak m_\tau=(D_g\tau,\rho\,d\mathrm{vol}_g)$ is a finite $\R^{D+1}$-valued measure ($|D_g\tau|_h(\cR^\circ)\le C_0$ and $\int\rho=1$). Its absolutely continuous part has density $(\nabla\tau,\rho)$ and its singular part is $(D^s_g\tau,0)$, with polar in $\overline{\mathcal C}$ (Lemma~\ref{lem:BV}(a)). With $\mathcal L_\chi(\mathfrak m)=\int\chi\,L_x(d\mathfrak m/d|\mathfrak m|)\,d|\mathfrak m|$ and $0\cdot(+\infty)=0$, the two formulas give
\[
S_\chi(\tau)=\int\chi\,D_g\tau(X_0)+\int\chi(\rho\ln\rho-\rho)\,d\mathrm{vol}_g-\mathcal L_\chi(\mathfrak m_\tau),
\]
including the case $S_\chi(\tau)=-\infty=-\mathcal L_\chi$. The first term equals $-\int\tau\operatorname{div}_g(\chi X_0)$ and is continuous in $L^1$; the second is a finite constant. If $\tau_n\to\tau$ in $\cM_D$, the uniform bound of variation gives $\mathfrak m_{\tau_n}\rightharpoonup^*\mathfrak m_\tau$ near $\operatorname{supp}\chi$, and Reshetnyak's lower semicontinuity theorem (\cite{AFP00}, Theorem~2.38), applied in finitely many charts to the non-negative lower semicontinuous integrand $\chi L$, gives $\mathcal L_\chi(\mathfrak m_\tau)\le\liminf\mathcal L_\chi(\mathfrak m_{\tau_n})$. So $S_\chi$ is upper semicontinuous on $\cM_D$.

\emph{The collar.} For $0<\epsilon<1$ and $a,b>0$, $a\ln b\le\epsilon b+a\ln(a/\epsilon)-a$. With $F(p)^+\le\ln^+|p|_h+C_F$ on $\overline{\mathcal C}$ over $\bar\cR$,
\[
\rho F(\nabla\tau)^+\le\epsilon|\nabla\tau|_h+\rho|\ln\rho|+\rho\ln(1/\epsilon)+C_F\rho .
\]
Let $\chi_k\in C^\infty_c(\cR^\circ)$ with $0\le\chi_k\le\chi_{k+1}\le1$, $\chi_k=1$ off a collar $L_k$ of $\partial\cR$ and $|L_k|\to0$. Then $\sup_{\cM_D}\int(1-\chi_k)\rho F(\nabla\tau)^+\le\eta_k(\epsilon):=\epsilon C_0+\int_{L_k}\rho(|\ln\rho|+\ln(1/\epsilon)+C_F)$, and $\eta_k(\epsilon)\to\epsilon C_0$ as $k\to\infty$.

\emph{Conclusion.} If $\tau_n\to\tau$ in $\cM_D$, then $\limsup_n\int\rho F(\nabla\tau_n)\le S_{\chi_k}(\tau)+\eta_k(\epsilon)$ for every $k$. As $k\to\infty$, $S_{\chi_k}(\tau)\to\int\rho F(\nabla\tau)$, by dominated convergence for the positive part (Lemma~\ref{lem:BV}(b)) and monotone convergence for the negative part; then let $\epsilon\to0$. So $\cS_\rho$ is upper semicontinuous. It is bounded above (the proof of Lemma~\ref{lem:BV}(b) uses only $\rho|\ln\rho|\in L^1$) and finite at $T$, so it attains its supremum on the compact $\cM_D$. Uniqueness is Lemma~\ref{lem:relabel} for $\mathcal T=\cM_D$, with $\rho>0$ almost everywhere.
\end{proof}

\begin{remark}
\cite{ArtA} already proves upper semicontinuity by Reshetnyak's theorem applied to a perspective extended by its recession function (\cite{ArtA}, proofs of Theorems~4.19 and~10.1, and Lemma~4.16 for a scalar dual representation). What is specific here is the density $\rho\,d\mathrm{vol}_g$ taken as a component of the measure, which allows measurable $\rho$, and the intrinsic setting of an arbitrary compact section. Equivalently, $\rho F(\nabla\tau)=\varphi(\rho,\nabla\tau)+\rho\ln\rho$ with the concave perspective $\varphi(r,p)=rF(p/r)$, extended by its recession value $\varphi(0,p)=0$ on $\overline{\mathcal C}$.
\end{remark}

Proposition~\ref{prop:Cal} needs a continuous density. The examples of \S\ref{sec:rough} have discontinuous densities, and for them we use the following version.

\begin{lemma}[Calibration for rough data]\label{lem:CalRough}
Keep the geometry of setting (G), and let $\rho$ be measurable with $0<m\le\rho\le M_0$ almost everywhere and $\int\rho=1$. Let $\tau_A\in\cM_D\cap W^{1,1}(\cR)$ have traces $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$, with $d\tau_A\in\mathcal C$ and $\rho F(d\tau_A)\in L^1$, and suppose that $\rho A(d\tau_A)$ agrees almost everywhere with a field $X\in C^0(\bar\cR)$ such that $\operatorname{div}X=0$ in $\mathcal D'(\cR^\circ)$. Then $\tau_A=\tau^*$.
\end{lemma}

\begin{proof}
The proof of Proposition~\ref{prop:Cal} uses $\tau_A$ only through the Gauss--Green argument given there for the continuous field $X$, with Lemma~\ref{lem:trace} for the normal trace, valid for every competitor; the absence of a singular part of $D_g\tau_A$ and its traces; equality in~\eqref{eq:ptdual} almost everywhere with $Y=A(d\tau_A)$; and the total flux $\int D_g\tau_A(X)=\int\rho\,d\tau_A(A(d\tau_A))=\int\rho=1$. All of these hold here. The two signs needed for a competitor, $D_g^s\sigma(X)\ge0$ and nonnegative boundary fluxes, may concern sets of volume zero; they hold because $X$ is causal and future directed, in the wide sense, at every point of $\bar\cR$, by continuity and density. Since~\eqref{eq:ptdual} is pointwise, $\cS_\rho[\sigma]\le\cS_\rho[\tau_A]$ for every $\sigma\in\cM_D$. Uniqueness is Theorem~\ref{thm:Exist}.
\end{proof}

If $\tau_A\in W^{1,\infty}$ has traces $0$ and $1$ and $d\tau_A$ lies almost everywhere in a compact subset of $\mathcal C$, then $\tau_A\in\cM_D$, by the argument of~\cite{ArtA}, Theorem~5.15: the margin persists under small translations of a causal arc, Fubini gives monotonicity along almost every translate, continuity gives it along the arc, and the flow lines of $V$ give values in $[0,1]$. Under setting (G) itself, with $d\tau_A$ in a compact subset of $\mathcal C$, Lemma~\ref{lem:CalRough} reduces to Proposition~\ref{prop:Cal}, since $d\tau_A=\rho X^\flat/g(X,X)$ is then continuous; its content is for discontinuous $\rho$ or unbounded $d\tau_A$ (Proposition~\ref{prop:rough}).

\subsection{Arbitrary compact supports}\label{sec:suppvar}

The variational problem does not need a region. Zeros of the density, holes, several components, empty interior and the absence of causal convexity are allowed. The probabilistic meaning of $\tau^*$ in this generality is the subject of Section~\ref{sec:support}.

\paragraph{Setting (Supp).} $(M,g)$ is a smooth, connected, time-oriented, globally hyperbolic spacetime of dimension $D\ge2$, signature $(+,-,\dots,-)$. $\mu=\rho\,d\mathrm{vol}_g$ is a probability measure with $\rho\ge0$ measurable, $\int\rho|\ln\rho|\,d\mathrm{vol}_g<\infty$, and $K=\operatorname{supp}\mu$ compact. The order on $K$ is the \emph{ambient} causal order $\preceq$ of $M$ restricted to $K$: no curve is required to stay in $K$. $X_N$ is the set of the first $N$ terms of an i.i.d.\ sequence of law $\mu$.

\paragraph{Condition (Tor).} This condition says when the host of Lemma~\ref{lem:suppH} can be chosen with toric sections; Theorem~\ref{thm:suppE} does not need it. It reads: $D=2$; or a Cauchy surface of $M$ is diffeomorphic to $\mathbb T^{D-1}$; or (Loc) holds: for an orthogonal Cauchy splitting $M\cong\mathbb R\times\Sigma$, $g=\beta\,dt^2-h_t$ (\cite[Theorem~1.1]{BeSa05}; see also~\cite{BeSa06}, (1)), the projection of $J^+(K)\cap J^-(K)$ to $\Sigma$ lies in an open set $O\subset\Sigma$ diffeomorphic to an open subset of $\mathbb R^{D-1}$. (Loc) holds whenever $\Sigma\cong\mathbb R^{D-1}$, e.g.\ in Minkowski space.

Let \(\mathcal I\) be the set of functions \(U:M\to[0,1]\) non-decreasing for \(\preceq\) (``ambient isotone''). Every \(u:K\to[0,1]\) isotone for \(\preceq|_K\) is the restriction of \(U(z)=\sup\{u(x):x\in K,\ x\preceq z\}\) (\(\sup\emptyset=0\)), which is in \(\mathcal I\) (for \(z\in K\), \(u(x)\le u(z)\) for all predecessors, and \(z\) is one of them). Let \(K_\mu=\{U|_K\}/\!\sim_\mu\) (equality \(\mu\)-a.e.) with the metric of \(L^1(\mu)\).

\begin{lemma}[The functional is intrinsic; local form]\label{lem:supp0} Every \(U\in\mathcal I\) is \(BV_{\mathrm{loc}}\) in every chart, and the density \(\nabla U\) of the absolutely continuous part of \(D_gU\) lies in \(\overline{\mathcal C}\) a.e. (Lemma~\ref{lem:BV}(a), local part). If \(U_1,U_2\in\mathcal I\) agree \(\mu\)-a.e. on a Borel set \(S\), then \(\nabla U_1=\nabla U_2\) a.e. on \(S\cap\{\rho>0\}\). Hence \[S_\mu[u]=\int\rho\Big[F(\nabla U)-\tfrac1D\ln\rho\Big]d\mathrm{vol}_g\in[-\infty,\infty),\qquad F=\tfrac12\ln q,\] with integrand \(0\) on \(\{\rho=0\}\), is well defined on \(K_\mu\), depends only on \(g\) near \(K\) and on \(\preceq|_K\), and is \(<+\infty\): on a relatively compact neighborhood \(W\) of \(K\), with an auxiliary Riemannian metric \(h\), \(\rho F(\nabla U)^+\le\rho|\ln\rho|+1+|\nabla U|_h+C\rho\) (the proof of Lemma~\ref{lem:BV}(b)) and \(|D_gU|_h(W)<\infty\).
\end{lemma}

\begin{proof} \(w=U_1-U_2\in BV_{\mathrm{loc}}\) vanishes \(\mathrm{vol}_g\)-a.e. on \(S\cap\{\rho>0\}\) (a \(\mu\)-null subset of \(\{\rho>0\}\) is \(\mathrm{vol}_g\)-null, since \(\rho>0\) there); \cite[Lemma~5.2]{ArtA} is stated for any \(u\in BV_{\mathrm{loc}}\): \(\nabla w=0\) a.e. on \(\{w=0\}\). Transport by an isometry of neighborhoods of \(K\) preserving the order on \(K\) (Lemma~\ref{lem:suppH}) changes nothing, by the same argument.
\end{proof}

\begin{theorem}\label{thm:suppE} In (Supp): \(K_\mu\) is compact; \(S_\mu\) is upper semicontinuous on \(K_\mu\), bounded above, and finite at some point; it has exactly one maximizer \(\tau^*_\mu\in K_\mu\), and \((\tau^*_\mu)_\#\mu=\mathrm{Leb}_{[0,1]}\).
\end{theorem}

\begin{proof} By Lemma~\ref{lem:suppH}, whose proof is independent and is given at the end of this subsection, and Lemma~\ref{lem:supp0} we may assume that \(K\subset\cR^\circ\) for a region \(\cR=J^+(\Sigma_0)\cap J^-(\Sigma_1)\) of setting (G). Let \(\cM_\cR\) be the isotone functions on \(\cR\) modulo \(\mathrm{vol}\)-null sets and \(\pi:\cM_\cR\to K_\mu\) the restriction. \(\pi\) is onto (sup-extension within \(\cR\), which is causally convex) and continuous: for \(0\le U,V\le1\) and \(R>0\), \(\|U-V\|_{L^1(\mu)}\le R\|U-V\|_{L^1(\mathrm{vol})}+\int_{\{\rho>R\}}\rho\).

\emph{Compactness.} \(\cM_\cR\) is compact (Theorem~\ref{thm:Exist}, compactness part, which uses only the order), so \(K_\mu=\pi(\cM_\cR)\) is compact.

\emph{Upper semicontinuity on \(\cM_\cR\).} Fix \(\chi\in C^\infty_c(\cR^\circ)\), \(0\le\chi\le1\), \(\chi=1\) near \(K\). Since \(\rho=0\) off \(K\), \(S_\mu[\pi U]=\int\chi\rho F(\nabla U)-\frac1D\int\rho\ln\rho\): no collar term. In the interior step of Theorem~\ref{thm:Exist}, \(S_\chi(U)=\int\chi D_gU(X_0)+\int\chi(\rho\ln\rho-\rho)-\mathcal L_\chi(D_gU,\rho\,d\mathrm{vol}_g)\), with \(L_x(p,a)=p(X_0)-aF(p)-a+a\ln a\) for \(a>0\) and \(L_x(p,0)=p(X_0)-\inf_Zp(Z)=p(X_0)\) on \(\overline{\mathcal C}\) (scale \(Z\to0\)). On \(\{\rho=0\}\) the absolutely continuous part \((\nabla U,0)\) and the singular part \((D^s_gU,0)\) cancel exactly against \(\int\chi D_gU(X_0)\); no \(0\cdot(-\infty)\) appears. Reshetnyak's lower semicontinuity (\cite[Theorem~2.38]{AFP00}: positive, l.s.c., convex, positively 1-homogeneous integrand, weak-* convergence) never uses \(\rho>0\). So \(U\mapsto S_\mu[\pi U]\) is u.s.c. on \(\cM_\cR\).

\emph{Upper semicontinuity on \(K_\mu\).} If \(u_n\to u\) in \(K_\mu\), take a subsequence realizing \(\limsup S_\mu[u_n]\) and lifts \(U_n\); a further subsequence converges in \(\cM_\cR\) to some \(V\) with \(\pi V=u\) by continuity of \(\pi\); hence \(\limsup S_\mu[u_n]\le S_\mu[u]\).

\emph{Bounds.} \(\sup S_\mu<\infty\) by Lemma~\ref{lem:BV}(b), whose proof uses only \(\rho|\ln\rho|\in L^1\). Let \(T\) be the adapted function of Lemma~\ref{lem:Tadapt}; \(T|_\cR\) takes values in \([0,1]\) and is isotone on \(\cR\), so its sup-extension is in \(\mathcal I\) and \(S_\mu[T]=\int\rho F(dT)-\frac1D\int\rho\ln\rho>-\infty\) (\(F(dT)\) is bounded on \(K\)).

\emph{Existence} follows. \emph{Law and uniqueness.} Apply Lemma~\ref{lem:relabel} on $\cR^\circ$ to the class of all isotone functions $\cR\to[0,1]$; it is stable under maxima, minima and relabelings. Since $\pi$ is onto and $S_\mu[\pi U]$ is computed from any lift $U$ (Lemma~\ref{lem:supp0}), a lift of a maximizer on $K_\mu$ is a maximizer on this class. So every maximizer $\tau$ satisfies $\tau_\#\mu=\mathrm{Leb}_{[0,1]}$, and two maximizers agree $\mu$-a.e. They need not agree Lebesgue-a.e. (Section~\ref{sec:suppstop}(a)).
\end{proof}

\emph{Remark.} Uniqueness holds modulo \(\mu\) only: \cite{ArtA} (after Theorem 5.5, p.~56) gives two incomparable squares where two lifts of the maximizer differ on an open set.

\begin{lemma}\label{lem:suppQ} A class \(u\in L^\infty(\mu;[0,1])\) belongs to \(K_\mu\) if and only if \(u(x)\le u(y)\) for \(\mu\otimes\mu\)-a.e. \((x,y)\) with \(x\ll y\). Then \(\bar u(z)=\operatorname{ess\,sup}_\mu\{u(x):x\ll z\}\) (\(0\) if \(\mu(I^-(z))=0\)) is in \(\mathcal I\), lower semicontinuous, equal to \(u\) \(\mu\)-a.e., and \(\bar u\le W\) everywhere for every isotone \(W\) with \(W=u\) \(\mu\)-a.e.
\end{lemma}

\begin{proof} ``Only if'': a lift satisfies it everywhere on \(K\). Isotony: \(z\preceq w\) implies \(I^-(z)\subset I^-(w)\). Lower semicontinuity: for \(c<0\), \(\{\bar u>c\}=M\); for \(c\ge0\), \(\{\bar u>c\}=\{z:\mu(I^-(z)\cap\{u>c\})>0\}\); if \(z_n\to z\), openness of \(\ll\) and Fatou give \(\mu(I^-(z)\cap\{u>c\})\le\liminf\mu(I^-(z_n)\cap\{u>c\})\). \(\bar u\le u\) \(\mu\)-a.e. by Fubini. \(\bar u\ge u\) at every Lebesgue point \(z\) of \(\rho\) and \(\rho u\) with \(\rho(z)>0\): in a normal chart the truncated past cone \(C_r=I^-(z)\cap B_r(z)\) has \(|C_r|\ge c|B_r|\), so \(\int_{C_r}\rho u/\int_{C_r}\rho\to u(z)\) and \(\operatorname{ess\,sup}_{C_r}u\ge u(z)-o(1)\). Minimality: \(W(z)\ge W(x)=u(x)\) for \(\mu\)-a.e. \(x\ll z\).
\end{proof}

Lemma~\ref{lem:suppQ} is mostly used to pick Borel isotone representatives (\(\bar u\) is l.s.c., hence Borel).

\paragraph{The compact host.} The last lemma places the support, with its ambient order, in a spacetime with compact Cauchy surfaces. Compactifying the spatial section could create new causal shortcuts between points of $K$. We leave the metric unchanged where the original connections run, and slow down spatial travel in a surrounding collar, which a curve between points of $K$ then has no time to cross.

\begin{lemma}\label{lem:suppH} Let \((M,g)\) be smooth globally hyperbolic and \(K\subset M\) nonempty and compact. There are a smooth globally hyperbolic \((M',g')\) with compact connected Cauchy surfaces, an open set \(V\supset J^+(K)\cap J^-(K)\) of \(M\), and an isometric embedding \(\iota:(V,g)\to(M',g')\) such that, for \(x,y\in K\), \(x\preceq_g y\iff\iota x\preceq_{g'}\iota y\). If the Cauchy surfaces of \(M\) are compact, \(M'=M\) can be taken when only a (G) host is required or when \(\Sigma\) is already a torus. Under (Tor) the Cauchy surfaces of \(M'\) are tori, so \(K\) lies in the interior of a region of setting (Slab) of~\cite{ArtA} with a smooth metric.
\end{lemma}

\begin{proof} \emph{Case distinction.} (1) If \(\Sigma\cong\mathbb T^{D-1}\) (in particular \(D=2\) and \(\Sigma\) compact, \(\Sigma\cong S^1\)), or if \(\Sigma\) is compact and only a (G) host is required, take \(M'=M\), \(\iota=\mathrm{id}\). (2) Otherwise, if (Loc) holds, whether \(\Sigma\) is compact or not, use the toric construction below. (3) Otherwise (\(\Sigma\) non-compact, no toric conclusion claimed) use the double below. For \(D=2\), a connected 1-manifold is \(S^1\) or \(\mathbb R\), and \(\mathbb R\) satisfies (Loc), so (Tor) is always covered by (1) or (2). The construction in (2) does not use non-compactness of \(\Sigma\): \(\bar\Omega''\subset O\subsetneq\Sigma\) is all it needs (e.g.~\(M=\mathbb R\times S^2\), \(K\) a small diamond).

\emph{Constructions (2) and (3).} Fix an orthogonal Cauchy splitting \(M\cong\mathbb R\times\Sigma\), \(g=\beta\,dt^2-h_t\) (\cite[Theorem~1.1]{BeSa05}; the same splitting as in (Loc) when (Loc) is used). \(J:=J^+(K)\cap J^-(K)\) is compact and \(t(J)\subset[a,b]:=[\min_Kt,\max_Kt]\). Choose relatively compact open sets \(W\Subset\Omega_2\Subset\Omega_3\Subset\Omega''\subset\Sigma\) with \(\pi_\Sigma(J)\subset W\), \(\Omega''\) open with smooth compact closure. In (3), take them connected (possible since \(\Sigma\) is connected) with \(\partial\Omega''\neq\emptyset\), and let \(\Sigma'\) be the double of \(\bar\Omega''\), connected and compact. In (2), take \(\bar\Omega''\subset O\), with possibly several components if \(O\) is disconnected (the torus is connected anyway); then identify \(O\) with an open subset of \(\mathbb R^{D-1}\), scale the compact set \(\bar\Omega''\) into a cube \((0,L)^{D-1}\), and let \(\Sigma'=(\mathbb R/L\mathbb Z)^{D-1}\). With \(\varphi\in C^\infty_c(\Omega'')\), \(0\le\varphi\le1\), \(\varphi=1\) on \(\Omega_3\), set \(\tilde\beta=\varphi\beta+(1-\varphi)\) and \(\tilde h_t=\varphi h_t+(1-\varphi)k\), with \(k\) a fixed Riemannian metric on \(\Sigma'\): smooth, positive, and equal to \(\beta,h_t\) on \(\mathbb R\times\Omega_3\). Let \(\psi\in C^\infty(\Sigma')\), \(\psi\ge1\), \(\psi=1\) on \(W\), \(\psi=\lambda^{-2}\) off \(\Omega_2\), and \[g'=\tilde\beta\,dt^2-\psi\,\tilde h_t .\] \((M',g')\) is globally hyperbolic with Cauchy surfaces \(\{t\}\times\Sigma'\): \(t\) is a time function, so \(M'\) is strongly causal; a causal curve that is inextendible in both directions cannot stay in a compact \([t_0,t_1]\times\Sigma'\) in the future or in the past (non-imprisonment), so \(t\) takes every real value along it and each level is met exactly once.

On \(\mathbb R\times W\), \(g'=g\). On \(\mathbb R\times\Omega_3\), \(\psi\ge1\), so the cones of \(g'\) lie in those of \(g\). \emph{Collar crossing.} Fix \(h_0=h_a\) on \(\bar\Omega_3\); by compactness there is \(c_0>0\) with \(|v|_{h_t}\ge c_0|v|_{h_0}\) for \(t\in[a,b]\), \(x\in\bar\Omega_3\setminus\Omega_2\); let \(w_0=d_{h_0}(\partial\Omega_2,\partial\Omega_3)>0\) (distance in \(\bar\Omega_3\)) and \(B=\max_{[a,b]\times\bar\Omega_3}\sqrt\beta\). A \(g'\)-causal vector over \(\bar\Omega_3\setminus\Omega_2\) with \(t\in[a,b]\) satisfies \(|v_x|_{h_t}\le\lambda Bv_t\), so a causal curve crossing from \(\partial\Omega_2\) to \(\partial\Omega_3\) within \(t\in[a,b]\) needs \(w_0\le\int|\dot x|_{h_0}\le\frac{\lambda B}{c_0}\Delta t\). Choose \(\lambda\le1\) with \(c_0w_0/(\lambda B)>b-a\).

(\(\Leftarrow\)) A \(g'\)-causal curve from \(\iota x\) to \(\iota y\), \(x,y\in K\), has \(t\)-range in \([a,b]\); it starts in \(\mathbb R\times W\) and cannot cross the collar \(\Omega_3\setminus\Omega_2\), so it stays in \(\mathbb R\times\Omega_3\), where it is \(g\)-causal (with several components, the crossing bound applies to each component of the collar). (\(\Rightarrow\)) A \(g\)-causal curve from \(x\) to \(y\) lies in \(J\subset\mathbb R\times W\), where \(g'=g\). Take \(V=(\mathbb R\times W)\cap\{a-1<t<b+1\}\). In the toric case, \([a-1,b+1]\times\Sigma'\) is a region of (Slab): \(\partial_t\) is timelike, the cones lie in \(\{|v_x|\le Cv_t\}\) by compactness, the faces are spacelike.
\end{proof}

So the whole problem in (Supp) is a problem on a smooth (G) host, toric under (Tor). The host density may be taken positive and continuous on the host region; only \(\mu\) needs to be supported in \(K\).

\begin{lemma}[Existence for \(\rho\ge0\)]\label{lem:cu1-0} \(\mathcal S_\rho\) has a maximizer on \(\mathcal M_D\) for every measurable \(\rho\ge0\) with \(\int_\cR\rho\,d\mathrm{vol}_g=1\) and \(\rho|\ln\rho|\in L^1\), with \(0\ln0=0\) and the integrand equal to \(0\) on \(\{\rho=0\}\). Two maximizers agree \(\rho\,d\mathrm{vol}_g\)-almost everywhere. \end{lemma}

\begin{proof}Repeat the proof of Theorem~\ref{thm:Exist}. Compactness of \(\mathcal M_D\) does not involve \(\rho\). In the upper semicontinuity, the perspective function has the right value at \(a=0\): \(L_x(p,0)=p(X_0)\) for \(p\in\overline{\mathcal C}\). So on \(\{\rho=0\}\) the \(L\)-term cancels the linear term \(D_g\tau(X_0)\), including in the absolutely continuous part, and the integrand vanishes there, as the convention requires. The collar estimate holds with \(0\ln0=0\), and \(T\) is still a competitor of finite energy. Uniqueness is Lemma~\ref{lem:relabel}(b) for \(\mathcal T=\mathcal M_D\) and the probability \(\rho\,d\mathrm{vol}_g\). \end{proof}

\section{Deformation of the density and dimension two}\label{sec:curved}
We now assume that all data are smooth and ask for a classical solution. Deforming the density along a segment reduces the question to a bound on the tilt of the gradient (Theorem~\ref{thm:DC}, Lemma~\ref{lem:H}). In dimension $1+1$ a maximum principle gives this bound (Theorem~\ref{thm:D2}); Section~\ref{sec:Q1} proves it in every dimension.

Densities are normalized by $\int_\cR\rho\,d\mathrm{vol}_g=1$, which changes neither the equation nor $\tau^*$. Let $\mathcal H=-DA$, which is positive definite on $\mathcal C$, and let $n$ be the future unit normal of the leaves, $du^\sharp=c\,n$ with $c=\sqrt{q(du)}$. The \emph{lapse} is $N=1/c$, and the \emph{tilt} with respect to a future timelike field $X$ is the rapidity $\theta_X$ between $n$ and $X/|X|$.

\subsection{Continuity in the density}
For a general region $\cR$ we deform the density, not the domain. Let $T$, $V=\nabla T/q(dT)=A(dT)$ and $\Psi$ be as in Lemma~\ref{lem:Tadapt}, write $\Psi^*d\mathrm{vol}_g=J\,ds\,dA_0$ with $J>0$ smooth on $[0,1]\times\Sigma_0$, and put
\begin{equation}\label{eq:rho0}
\rho_0=\frac1{A_0(\Sigma_0)\,J}\circ\Psi^{-1},\qquad\rho_\vartheta=(1-\vartheta)\rho_0+\vartheta\rho\quad(\vartheta\in[0,1]).
\end{equation}
Each $\rho_\vartheta$ is smooth and positive on $\bar\cR$, with $\int_\cR\rho_\vartheta\,d\mathrm{vol}_g=1$, and $\min\rho_\vartheta\ge\min(\min\rho_0,\min\rho)$; so every norm of $\ln\rho_\vartheta$ used below is bounded uniformly in $\vartheta$. The density $\rho_0$ is the one for which $T$ is its own entropic time: in the coordinates $(s,y)$, $V=\partial_s$ and $\operatorname{div}_g(\rho_0V)=J^{-1}\partial_s(\rho_0J)=0$. Let $\mathsf S$ be the set of $\vartheta\in[0,1]$ for which $\cR$ has a classical temporal solution $u_\vartheta\in C^\infty(\bar\cR)$ for the density $\rho_\vartheta$; by Proposition~\ref{prop:Cal}, $u_\vartheta=\tau^*_{\rho_\vartheta}$, and it is unique.

\begin{theorem}[Continuity in the density]\label{thm:DC}
Let $g$, $\rho$, $\Sigma_0$ and $\Sigma_1$ be smooth, $D\ge2$. (i) $0\in\mathsf S$, with $u_0=T$. (ii) $\mathsf S$ is open in $[0,1]$. (iii) If
\begin{itemize}
\item[$(\mathrm{AP})$] there is a compact $\mathcal K$ of the cone bundle over $\bar\cR$ with $du_\vartheta(\bar\cR)\subset\mathcal K$ for all $\vartheta\in\mathsf S$,
\end{itemize}
then $\mathsf S=[0,1]$, and $\tau^*_\rho=u_1$ is a smooth classical temporal solution.
\end{theorem}

There are two ellipticity issues. At one solution the linearized Dirichlet operator is uniformly elliptic, and this gives openness. For closedness we need estimates along the whole path: a common compact set of timelike gradients lets us change the coefficients away from the gradients that the solutions actually take.

\begin{proof}
(i) $T=0$ on $\Sigma_0$, $T=1$ on $\Sigma_1$, $dT\in\mathcal C$ on $\bar\cR$, and $\operatorname{div}(\rho_0A(dT))=\operatorname{div}(\rho_0V)=0$.

(ii) Let $\bar \vartheta\in\mathsf S$, $X_0=\{w\in C^{2,\alpha}(\bar\cR):w=0\text{ on }\partial\cR\}$, $Y_0=C^\alpha(\bar\cR)$, and $F(\vartheta,w)=\operatorname{div}(\rho_\vartheta A(d(u_{\bar\vartheta}+w)))$, defined and smooth on $I\times\{\|w\|_{X_0}<r\}$ for $r$ small, where $I\supset[0,1]$ is an open interval on which the affine formula~\eqref{eq:rho0} keeps $\rho_\vartheta>0$, since $du_{\bar\vartheta}(\bar\cR)$ is a compact subset of the open cone bundle. Its differential $Lw=D_wF(\bar\vartheta,0)w=-\operatorname{div}(\rho_{\bar\vartheta}\mathcal H(du_{\bar\vartheta})\,dw)$ is uniformly elliptic on $\bar\cR$, with smooth coefficients and no zero-order term. It is onto. Let $h$ be a smooth Riemannian metric near $\bar\cR$ and $L_t=(1-t)(-\Delta_h)+tL$, $t\in[0,1]$: each $L_t$ is uniformly elliptic with smooth coefficients, uniformly in $t$, and has no zero-order term. Its principal part $a_t$ satisfies $a_t(dT,dT)\ge c>0$ on $\bar\cR$, uniformly in $t$, so for $\lambda$ large $\psi=e^\lambda-e^{\lambda T}\ge0$ satisfies $L_t\psi\ge1$ on $\bar\cR$; comparing $\pm w$ with $(\sup|L_tw|)\psi$ by the maximum principle gives $\sup|w|\le e^\lambda\sup|L_tw|$ for $w\in X_0$. With the global Schauder estimate (\cite{GT01}, Theorem~6.6, in a finite atlas of the manifold with boundary $\bar\cR$), $\|w\|_{X_0}\le C\|L_tw\|_{Y_0}$ uniformly in $t$. The Dirichlet problem for $-\Delta_h$ is uniquely solvable in $X_0$ (variational solution in $H^1_0$ and global regularity,~\cite{GT01}, Chapters~6 and~8, in the same atlas), so the method of continuity (\cite{GT01}, Theorem~5.2) shows that $L=L_1:X_0\to Y_0$ is bijective. The implicit function theorem gives $w(\vartheta)$, $|\vartheta-\bar\vartheta|$ small, with $F(\vartheta,w(\vartheta))=0$ and $w(\vartheta)\to0$ in $X_0$; for these $\vartheta$, $u_{\bar\vartheta}+w(\vartheta)$ has the boundary values $0$ and $1$ and a timelike differential, and it is smooth up to the boundary by the Schauder bootstrap. So $\vartheta\in\mathsf S$.

(iii) Let $\vartheta_j\in\mathsf S$, $\vartheta_j\to\bar\vartheta$. In a chart the equation reads $\partial_i\mathcal A^i_\vartheta(x,Du)=0$, with $\mathcal A^i_\vartheta(x,p)=\sqrt{|\det g|}\rho_\vartheta g^{ij}p_j/q(p)$, defined only on the cone. Let $\chi(x,p)$ be smooth, $0\le\chi\le1$, equal to $1$ on a neighborhood of $\mathcal K$ and compactly supported in the open cone bundle over $\bar\cR$, and replace the coefficients of the non-divergence form $a^{ij}=-\partial_{p_j}\mathcal A^i_\vartheta$, $b=-\partial_{x_i}\mathcal A^i_\vartheta$ by $\chi a+(1-\chi)I$ and $\chi b$. Since $du_\vartheta\in\mathcal K$, $u_\vartheta$ solves the extended equation, which is uniformly elliptic for all $(x,p)$ with structure constants bounded uniformly in $\vartheta$. The $C^{1,\beta}$ estimate for such equations with bounded gradient (\cite{GT01}, Theorem~13.7), in the interior and, with the boundary localization~(13.41) there, near the faces, where the Dirichlet data are constant, bounds $u_{\vartheta_j}$ in $C^{1,\beta}(\bar\cR)$ in a finite atlas; then the Schauder estimates for the non-divergence form, whose coefficients are now $C^\beta$, bound $u_{\vartheta_j}$ in $C^{2,\beta}(\bar\cR)$. By Arzel\`a--Ascoli a subsequence converges in $C^2$ to a solution $u$ for $\rho_{\bar\vartheta}$, with the same boundary values and $du(\bar\cR)\subset\mathcal K$, so $u$ is temporal; by the bootstrap it is smooth, and $\bar \vartheta\in\mathsf S$. So $\mathsf S$ is open, closed and non-empty in $[0,1]$, and Proposition~\ref{prop:Cal} identifies $u_1$ with $\tau^*_\rho$.
\end{proof}

The path stays on the true region with the true metric; only the weight moves, from the explicit pair $(\rho_0,T)$ to $(\rho,\tau^*_\rho)$. The a priori estimates are therefore taken on one fixed region, uniformly over the compact family $\{\rho_\vartheta\}$. The next lemma reduces $(\mathrm{AP})$ to a bound on the tilt.

\subsection{Sufficiency of a tilt bound}
For smooth data, each classical temporal solution $u$ is in $C^\infty(\bar\cR)$: $du$ takes its values in a compact subset of the cone bundle, the coefficients of the equation evaluated at $du$ are $C^1$, and the Schauder estimates iterate, up to the faces. So the derivatives taken in this section are classical. This is used for one solution at a time, and no uniform bound is drawn from it.

\begin{lemma}[The tilt suffices]\label{lem:H}
Let $g,\rho$ be smooth, $u$ a classical temporal solution on $\cR$ and $X$ a smooth future timelike field on $\bar\cR$. If $\theta_X(du)\le\Theta$ on $\bar\cR$, then $du(\bar\cR)$ lies in a compact $\mathcal K$ of the cone bundle that depends only on $\Theta$ and on:
\begin{itemize}
\item[(i)] a finite atlas of $\bar\cR$, and bounds in it on the components of $g$, $g^{-1}$, $X$ and $dT$, on the first derivatives of $g$ and $X$, and on $\rho^{\pm1}$ and $d\rho$;
\item[(ii)] lower bounds of $|X|$, $dT(X)$ and $\sqrt{q(dT)}$;
\item[(iii)] the constant $b_T$ of Proposition~\ref{prop:comp}(b), and $\max_{\partial\cR}\theta_X(\nu)$, $\nu$ the conormal of the faces (it vanishes when $X$ is proportional to $\nabla T$).
\end{itemize}
Here this means that, for each $g$, $\mathcal K$ can be chosen with an upper bound on the norm of its elements and a positive lower bound on $q$ that depend only on this list.
\end{lemma}

\emph{Idea.} A tilt bound controls the direction of $du$; only its size is missing. The function $z=1/du(X)$ solves a linear equation in divergence form, which the tilt bound makes uniformly elliptic. Proposition~\ref{prop:comp} bounds $z$ on the faces, two integral bounds hold inside, and the local maximum principle turns them into pointwise ones. This is the architecture of Trudinger's gradient bound~\cite{Tru73}, Theorem~2.

\begin{proof}
Let $f=du(X)$ and $z=1/f$, and write $du^\sharp=c\,n$ with $c=\sqrt{q(du)}$, so $f=c|X|\cosh\theta$. Taking the Lie derivative along $X$ of the equation, written as the closed form $d(\iota_{\rho A(du)}d\mathrm{vol})=0$ (a pointwise computation, with $\pi=\mathcal L_Xg$), gives
\[
\operatorname{div}\bigl(-\rho\mathcal H(du)\,df+B_X(du)\bigr)=0,\qquad B_X(p)=\bigl(X\rho+\rho\operatorname{div}X\bigr)A_g(p)+\rho\,D_gA_g(p)[\pi],
\]
where the term in $\operatorname{div}X$ comes from the variation of the volume form and $D_gA_g(p)[\pi]$ is the derivative of $A_g(p)$ in the direction $\pi$ of the metric; each term of $B_X$ is homogeneous of degree $-1$ in $p$. Since $\mathcal H=c^{-2}\hat g^{-1}$ with the Riemannian metric $\hat g=2n^\flat\otimes n^\flat-g$, the function $z$ solves
\[
\operatorname{div}(M\,dz+bz)=0,\qquad M=\rho|X|^2\cosh^2\theta\,\hat g^{-1},\quad b=|X|\cosh\theta\,B_X(n^\flat),
\]
which is uniformly elliptic with bounded coefficients, with constants depending only on the data of the statement: in the frame of $X/|X|$ the eigenvalues of $\hat g^{-1}$ lie between $e^{-2\theta}$ and $e^{2\theta}$, and the comparison of that frame with the charts uses the bounds on $g$, $g^{-1}$, $X$ and the lower bound of $|X|$; the coefficient $b$ uses in addition the first derivatives of $g$, $X$ and $\rho$. On the boundary $z\in[z_-,z_+]$, with $z_\pm$ given by Proposition~\ref{prop:comp}(b) with $K=\max(1,b_T)$ and by $\max_{\partial\cR}\theta_X(\nu)$, since $du$ is conormal to the faces. \emph{A lower bound for $z$, from an upper bound for $\ln f$.} Put $\sigma=\ln f=-\ln z$. The equation for $z$ reads $\operatorname{div}\bigl(e^{-\sigma}(M\,d\sigma-b)\bigr)=0$. For Lipschitz $\psi\ge0$ vanishing on $\partial\cR$, the test function $\psi f$ and the completion of the square $M(\xi,\xi)-b(\xi)\ge-\frac14M^{-1}(b,b)$ give $\int(M\,d\sigma-b)\cdot d\psi\le C_b\int\psi$, with $C_b=\sup\frac14M^{-1}(b,b)$ bounded by the same data. So $\sigma$ is a weak subsolution of $\operatorname{div}(M\,d\sigma)\ge\operatorname{div}b-C_b$: the operator has no zero-order term, and $b$ enters only as a bounded right-hand side. On $\partial\cR$, $\sigma\le K':=\max(0,\ln(1/z_-))$. Since $u$ increases from $0$ to $1$ along each flow line of $X$, $\int_{\cR}f\,d\mathrm{vol}\le J_{\max}|\Sigma_0|$, with $J_{\max}$ a bound for the Jacobian of the flow of $X$ between the faces (each line crosses $\cR$ in a time $\le1/\min dT(X)$, and the Jacobian is controlled by the $C^1$ bounds of $X$), and $(\ln^+f)^2\le f$ bounds $\|\sigma^+\|_{L^2}$. The local maximum principle in the interior and up to the boundary (\cite{GT01}, Theorems~8.17 and~8.25, in the finite atlas), applied to $\sigma-K'$ with test functions supported in $\{\sigma>K'\}$, needs no sign on the coefficients and no condition on the shape of $\partial\cR$, and bounds $\sup\sigma$. The lower bound on $\rho$ cannot be dropped. This gives $z\ge z_*>0$, without any Harnack inequality.

\emph{An upper bound for $z$, from the flux identity.} $T-u$ vanishes on $\partial\cR$, so the equation gives $\int\rho A(du)\cdot dT=\int\rho A(du)\cdot du=\rho(\cR)$ ($=1$ after the normalization $\int\rho=1$). Since $A(du)\cdot dT=\sqrt{q(dT)}\cosh\theta(du,dT)/c\ge\sqrt{q(dT)}/c$ and $z\le1/(c\min|X|)$, this bounds $\int\rho z$ by $\rho(\cR)/(\min|X|\min\sqrt{q(dT)})$. The local maximum principle (\cite{GT01}, Theorems~8.17 and~8.25) applied to $z$, with the term $bz$ kept in the operator (its coefficient $b$ is bounded) and, near the faces, with test functions supported in $\{z>z_+\}$, gives $\sup_{\cR\cap B_R}z\le CR^{-D/2}\|Z\|_{L^2(B_{2R})}$, where $Z=\max(z,z_+)$ in $\cR$ and $Z=z_+$ outside (the truncated extension of~\cite{GT01}, Theorem~8.25; the inequality is used for $z$, not for $Z$). The standard interpolation $\|Z\|_{L^2(B)}^2\le\|Z\|_{L^\infty(B)}\bigl(\|z\|_{L^1(B\cap\cR)}+z_+|B|\bigr)$, iterated on shrinking balls, replaces $L^2$ by $L^1$. This gives $z\le z^*$. The future causal covectors $\omega$ with $\theta_X(\omega)\le\Theta$ and $\omega(X)\in[1/z^*,1/z_*]$ form a compact subset of the cone bundle.
\end{proof}

The bound on $g^{-1}$ in (i) cannot be dropped: without it the comparison between the adapted frame and the charts is lost. The bound on $dT$ controls $\max\sqrt{q(dT)}$ in Proposition~\ref{prop:comp}(b). All constants of Lemma~\ref{lem:H} are uniform over the family $\{\rho_\vartheta\}$ of~\eqref{eq:rho0}. So a bound $\theta_X(du_\vartheta)\le\Theta$ for all $\vartheta\in\mathsf S$ gives $(\mathrm{AP})$, and Theorem~\ref{thm:DC} then gives a smooth classical $\tau^*_\rho$.

\subsection{A maximum principle in dimension two}
In dimension $2$ every region between two closed spacelike curves can be put in a conformal normal form.

\begin{lemma}[Conformal normal form]\label{lem:C0}
Let $\cR$ be a cylinder in a $1+1$ spacetime bounded by two disjoint closed spacelike curves $\Sigma_0,\Sigma_1$ of class $C^k$, $k\ge1$, which are Cauchy surfaces of $\cR$, with $\tilde g$ of class $C^k$ near $\bar\cR$. Then there is a $C^k$ diffeomorphism $\Phi$ of the universal cover of $\cR$ onto $\{(x',t'):0\le t'\le f_1(x')\}$, with $f_1>0$ periodic of period $P$, of class $C^k$, and $|f_1'|\le1-\kappa_0<1$, conjugating the deck transformation to $x'\mapsto x'+P$, with $\Phi(\tilde\Sigma_0)=\{t'=0\}$, $\Phi(\tilde\Sigma_1)=\{t'=f_1\}$, and $\Phi_*\tilde g=\Omega^2(dt'^2-dx'^2)$ with $\Omega\in C^{k-1}$.
\end{lemma}

\begin{proof}
Work on the universal cover and parametrize $\tilde\Sigma_0$ by a $C^k$ parameter $s\in\R$, with the deck transformation acting by $s\mapsto s+P$. The two null direction fields are $C^k$ (the null directions are the distinct roots of a quadratic form with $C^k$ coefficients), so their flows are $C^k$. By the Cauchy property, the past-directed null curves of the two families through $z\in\tilde\cR$ meet $\tilde\Sigma_0$ exactly once; let $a(z)$ and $b(z)$ be the parameters of the two feet, oriented so that $a=b$ on $\tilde\Sigma_0$. The feet are $C^k$ by transversality of the null directions to the spacelike curve $\tilde\Sigma_0$, their differentials are independent, and their level curves are null, so $\tilde g$ is a multiple of $da\,db$ (compare~\cite[\S2.1]{Kul85}). Along the null curve $\{a=a_0\}$, $b$ is strictly monotone, since $db$ does not vanish on the transverse null direction; it increases from $a_0$ on $\tilde\Sigma_0$ to a value $B(a_0)$ where the curve meets $\tilde\Sigma_1$. Hence $z\mapsto(a,b)$ is injective, and its image is exactly $\{a\le b\le B(a)\}$. The function $B$ is $C^k$ by transversality of the null directions to $\tilde\Sigma_1$; $B'>0$ since $\tilde\Sigma_1$ is spacelike, $B(a)>a$, and $B(a+P)=B(a)+P$. Put $x'=(a+b)/2$ and $t'=(b-a)/2$. Then $\tilde\Sigma_0=\{t'=0\}$, and $\tilde\Sigma_1$ is the graph of $f_1$ parametrized by $a\mapsto((a+B)/2,(B-a)/2)$, with $f_1>0$ and $f_1'=(B'-1)/(B'+1)$, so $|f_1'|<1$ and, by periodicity and compactness, $|f_1'|\le1-\kappa_0$. The conformal factor involves first derivatives of $a,b$, hence is $C^{k-1}$.
\end{proof}

So the problem becomes the flat problem with density $\varrho=\Omega^2$, periodic in $x'$. From here to the end of the section we denote the solution by $\tau$, and $u,v$ are null coordinates. The log ratio $m$ below records the direction of the gradient, and the log product $n$ its size. In the coordinates $u=t'-x'$, $v=t'+x'$ the equation is $\partial_u(\varrho/\tau_u)+\partial_v(\varrho/\tau_v)=0$. Let $r=\ln\varrho$, and define the \emph{tilt} $m=\ln(\tau_u/\tau_v)$ and $n=\ln(\tau_u\tau_v)$.

\begin{lemma}[Closed tilt equation]\label{lem:tilt2}
For a classical temporal solution of class $C^3$ in the interior, with $\varrho$ of class $C^2$ there, $n_u=r_u+e^m(r_v+m_v)$, $n_v=r_v+e^{-m}(r_u-m_u)$, and $m$ solves
\[
e^{-m}(m_{uu}-m_u^2+r_um_u-r_{uu})+e^{m}(m_{vv}+m_v^2+r_vm_v+r_{vv})=0,
\]
equivalently $\partial_u(e^{-m}m_u)+\partial_v(e^mm_v)=\partial_uR_2-\partial_vR_1$ with $R_1=r_u+e^mr_v$, $R_2=r_v+e^{-m}r_u$.
\end{lemma}

\begin{proof}
The equation gives $a_u-r_u=e^m(r_v-b_v)$ for $a=\ln\tau_u$, $b=\ln\tau_v$, and $\tau_{uv}=\tau_{vu}$ gives $e^ma_v=b_u$. Eliminating yields the first-order relations, and $n_{uv}=n_{vu}$ is the closed equation.
\end{proof}

The tilt $m$ itself can have an interior maximum: along a null line, in the parameter $\sigma=\int e^r\,dv$, the equation reads $\partial_\sigma^2e^{r+m}=-e^{-m-r}(m_{uu}-m_u^2+r_um_u-r_{uu})$, and the right side has no sign. We therefore apply the maximum principle to $m+r-\ln Y$, where $Y$ is a positive concave function of $t$ alone. This respects periodicity and excludes large interior maxima of the sum.

\begin{lemma}[Weighted maximum principle]\label{lem:M2}
Let $k_1=\max(\sup|r_u|,\sup|r_v|)$, $K=2k_1+2$, $t=(u+v)/2\in[0,t_+]$, $Y=(2-e^{-Kt})/K$, $\phi=r-\ln Y$, $\beta_2=-\phi_{uu}-\phi_u^2-r_u\phi_u-r_{uu}$, $B=\sup\beta_2^+$ and $c_1=\frac K4e^{-Kt_+}$. Every periodic solution $m\in C^2(\cR^\circ)\cap C^0(\bar\cR)$ of the closed tilt equation satisfies
\[
\sup m\le\max\Bigl(\sup_{\partial\cR}m,\tfrac12\ln(B/c_1)\Bigr)+\operatorname{osc}\phi ,
\]
and symmetrically for $\inf m$, with $B$ replaced by $\sup(-\phi_{vv}-\phi_v^2-r_v\phi_v-r_{vv})^+$ (the symmetry also exchanges $u$ and $v$ in $r$), with $\operatorname{osc}\phi\le\operatorname{osc}r+\ln2$; if $B=0$ the second term is read as $-\infty$ (then $m+\phi$ has no interior maximum).
\end{lemma}

\begin{proof}
With $\mathbf M=m+\phi$ the equation reads $e^m[\mathbf M_{vv}+\mathbf M_v(\mathbf M_v-2\phi_v+r_v)+\beta_1]+e^{-m}[\mathbf M_{uu}-\mathbf M_u(\mathbf M_u-2\phi_u-r_u)+\beta_2]=0$ with $\beta_1=-\phi_{vv}+\phi_v^2-r_v\phi_v+r_{vv}=e^r\partial_v(e^{-r}Y_v)/Y=(-r_v-K/2)e^{-Kt}/(2Y)\le-c_1$. At an interior maximum of $\mathbf M$, the first derivatives vanish and the second are $\le0$, so $c_1e^{m}\le e^{-m}B$. The minimum follows from the symmetry $(u,v,m)\mapsto(v,u,-m)$.
\end{proof}

\begin{theorem}[Dimension $1+1$]\label{thm:D2}
Under the hypotheses of Lemma~\ref{lem:C0}, with $\Sigma_0,\Sigma_1$ smooth curves, $g$ and $\rho$ smooth and $\rho>0$, the maximizer $\tau^*$ is a classical temporal solution in $C^\infty(\bar\cR)$. The flow of $A(d\tau^*)$ preserves $\rho\,d\mathrm{vol}$, so the local volume slicing $\rho N\sqrt{\mathfrak h}=C(x)$ holds.
\end{theorem}

\begin{proof}
Work on the flat region of Lemma~\ref{lem:C0} with the densities $\varrho_s=(1-s)+s\varrho$. At $s=0$, \cite[Theorem~5.19]{ArtA} gives a classical solution; openness follows from the implicit function theorem. For closedness, Lemma~\ref{lem:M2} bounds $|m|$ uniformly in $s$ (on $\Sigma_0$, $m=0$; on $\Sigma_1$, $m=\ln\frac{1+f_1'}{1-f_1'}$, so $|m|$ is twice the rapidity of the boundary). The divergence form of Lemma~\ref{lem:tilt2} is then a linear uniformly elliptic equation for $m$ with bounded measurable coefficients, so De Giorgi--Nash--Moser with boundary (\cite{GT01}, Theorem~8.29, after mapping the periodic strip to an annulus) gives $m\in C^\beta$; then $e^{\pm m}$ and the $R_i$ are $C^\beta$, and the $C^{1,\beta}$ estimate in divergence form (\cite{GT01}, Theorem~8.33) bounds $m$ in $C^{1,\beta}$. The first-order relations then bound $|dn|$, and Proposition~\ref{prop:comp} bounds $n$ on $\Sigma_0$, so $n$ is bounded by integration along vertical segments. Hence $\tau_u=e^{(n+m)/2}$ and $\tau_v=e^{(n-m)/2}$ lie in a fixed compact of $(0,\infty)$, and Arzel\`a--Ascoli and bootstrapping conclude. Pulling back by $\Phi$ and Proposition~\ref{prop:Cal} identify the solution with $\tau^*$.
\end{proof}

Interior gradient estimates for prescribed mean curvature without energy conditions are due to Bartnik~\cite{Bar88}. In dimension $1+1$ and in every case covered by Theorem~\ref{thm:Q1}, the conclusions of Corollary~7.6 of~\cite{ArtA}, and the weighted formula of Corollary~7.7 there, hold: the leaves are smooth and spacelike, and the local volume slicing holds with respect to $\rho\,d\mathrm{vol}$ (Corollary~\ref{cor:AJC}).

\section{A global tilt bound}\label{sec:Q1}
Section~\ref{sec:curved} leaves one estimate to prove, a bound on the tilt of $\nabla\tau^*$. We establish it in every dimension, with a constant that ignores the curvature of the faces and the distance between them. Theorem~\ref{mthm:CQ1} follows. The same bound is used for Lipschitz densities in Section~\ref{sec:lipschitz} and for faces in contact in Section~\ref{sec:graphs}, and Theorem~\ref{thm:Q1} is used for the diamond in Section~\ref{sec:Cdiamond}.

\subsection{Statement, strategy and earlier methods}

\begin{theorem}[Classical solutions in every dimension]\label{thm:Q1}
Let $(M,g)$ be a smooth globally hyperbolic spacetime of dimension $D\ge3$ with compact Cauchy surfaces, $\Sigma_0,\Sigma_1$ two smooth spacelike Cauchy hypersurfaces with $\Sigma_1\subset I^+(\Sigma_0)$, $\cR$ the closed region between them, and $\rho\in C^\infty(\bar\cR)$, $\rho>0$. Then the maximizer $\tau^*$ of $\cS_\rho$ on $\cM_D$ is a classical solution: it is $C^\infty$ up to the boundary, and $d\tau^*$ is timelike on $\bar\cR$.
\end{theorem}

No symmetry, smallness, sign, curvature or energy condition is assumed, and the Cauchy surfaces may have any topology. The proof also works in dimension $2$, where Theorem~\ref{thm:D2} gives a different proof.

\paragraph{Strategy.} By Theorem~\ref{thm:DC} and Lemma~\ref{lem:H}, it suffices to bound the tilt $\theta$ of the classical solutions $u_\vartheta$ of the continuity path~\eqref{eq:rho0} uniformly in $\vartheta$. We prove a more general a priori bound, Theorem~\ref{thm:GT}: on any domain between two smooth uniformly spacelike graphs in a fixed ambient slab, the tilt of a classical solution is bounded by a constant that depends only on the ambient data listed in \S\ref{sec:Q1setting}, in particular on bounds of $g$ in $C^{1,1}$, on $\max\rho$, $\min\rho$ and $\|d\ln\rho\|_\infty$, and on the slope margin of the faces: the a priori estimates use only the first derivatives of $\ln\rho$ (its Hessian appears in the intermediate identity of Lemma~\ref{lem:W} and is then removed from the current). The same theorem gives the Lipschitz data of \S\ref{sec:lipschitz} and the graphs in contact of \S\ref{sec:graphs}.

For the unit observer $X$ of \S\ref{sec:Q1setting} put $c=\sqrt{q(du)}$, $n=\nabla u/c$, $v=g(n,X)=\cosh\theta$ and $f=du(X)=cv$. The quantity to bound is $v$. The speed $f$ enters the first estimate and must disappear from the last one: when the faces approach each other, as in Section~\ref{sec:graphs}, $f$ is not bounded uniformly while $v$ is. On a fixed region Lemma~\ref{lem:H} then controls the size of the gradient. The proof has four steps.
\begin{enumerate}
\item A truncated moment $\int_{\{v\ge V\}}v^4f^{b}\le C$, $b=8D$ (\S\ref{sec:Q1K}). Three fluxes through the slices of the ambient slab are weighted by a cut-off in the tilt that vanishes near the faces, so that no curvature of the faces ever enters, and they are combined with an exponential weight in time (a Gronwall argument).
\item An interior H\"older bound, and a barrier from the Lorentzian distance with a density, which together give a uniform gain of $u$ along causal curves of fixed duration (\S\S\ref{sec:Q1Mo}--\ref{sec:Q1gain}).
\item A transport inequality for the mass $v^p$ along the normal flow, which turns the gain into a bound on $\int v^{16D}$ (\S\ref{sec:Q1tr}).
\item A Moser iteration (\S\ref{sec:Q1tr}).
\end{enumerate}
No bound on second derivatives of $\ln\rho$ is used in the estimates: the corrected current of Lemma~\ref{lem:CC} eliminates them.

The exponential weight of Step~1 is a form of an inequality of Ohanyan~\cite{Oha26}, and the estimate~\eqref{eq:geobd} used in Step~2 follows Bartnik~\cite{Bar88}; the other sources are given at the end of the section. We know of no announced or published bound of the kind of Theorem~\ref{thm:GT}, up to the faces and with a constant independent of their curvature and of their distance. This uniformity is what the later sections use.

\subsection{Setting and ambient data}\label{sec:Q1setting}

\paragraph{Setting (S).} $(M,g)$ is a smooth globally hyperbolic spacetime of dimension $D\ge2$ with compact Cauchy surfaces, and $\mathcal B$ is a compact \emph{ambient slab} between two smooth spacelike Cauchy surfaces, with a smooth function $T$ near $\mathcal B$ such that $dT$ is future timelike, $T=0$ and $T=1$ on the two boundary surfaces, and every level $\{T=t\}$, $t\in[0,1]$, is a Cauchy surface (for instance the function of Lemma~\ref{lem:Tadapt}). Let $X=\nabla T/|dT|_g$ and $N=1/|dT|_g$. In the coordinates $(T,y)\in[0,1]\times\Sigma$ given by the flow of $NX$, $g=N^2dT^2-\sigma_T$. Let $a_-<a_+$ be smooth functions on $\Sigma$ with values in $(0,1)$ such that, for some $\delta_0\in(0,1)$,
\begin{equation}\label{eq:grus}
N(a_\pm(y),y)\,|da_\pm(y)|_{\sigma^{-1}_{a_\pm(y)}}\le1-\delta_0\qquad(\text{uniformly spacelike faces}),
\end{equation}
and $\Omega=\{a_-(y)<T<a_+(y)\}$, with lower face $\Sigma_-=\{T=a_-\}$ and upper face $\Sigma_+=\{T=a_+\}$. Let $\rho\in C^\infty(\bar\Omega)$, $\rho>0$, and let $u\in C^\infty(\bar\Omega)$ be a classical temporal solution, $\operatorname{div}(\rho A(du))=0$ with $du$ future timelike on $\bar\Omega$, $u=0$ on $\Sigma_-$ and $u=1$ on $\Sigma_+$.

\paragraph{Ambient data.} These are: $D$ and $\delta_0$; a fixed finite atlas of a neighborhood of $\mathcal B$, and bounds in that atlas on the components of $g$ and $g^{-1}$, on the derivatives of $g$ of order $\le2$ (in $L^\infty$) and on the derivatives of $T$ of order $\le2$; bounds on $N^{\pm1}$; the Sobolev constant of $\mathcal B$; $\rho_+=\max_{\bar\Omega}\rho$, $\rho_-=\min_{\bar\Omega}\rho$ and $\|d\ln\rho\|_{L^\infty(\Omega)}$. No second derivative of $\rho$, no third derivative of $g$ and no quantity of the faces other than $\delta_0$ is included. The flow coordinates $(T,y)$ enter only through quantities of order $\le1$ ($\sigma_T$, its derivative $\mathcal L_{NX}g$ in $T$, and the slope in~\eqref{eq:grus}), which these data bound. In particular $\|\Gamma\|_\infty+\|\partial\Gamma\|_\infty+\|\mathrm{Rm}\|_\infty$ is bounded by the ambient data.

\begin{theorem}[Global tilt bound]\label{thm:GT}
In setting (S), $\sup_\Omega\cosh\theta_X(du)\le\Theta$, where $\Theta$ depends only on the ambient data. It does not depend on the curvature of the faces, on a lower bound of $a_+-a_-$, or on higher norms of $g$ and $\rho$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:Q1} from Theorem~\ref{thm:GT}]
Let $\Sigma_0',\Sigma_1'$ be smooth spacelike Cauchy surfaces with $\Sigma_0'\subset I^-(\Sigma_0)$ and $\Sigma_1'\subset I^+(\Sigma_1)$ (levels of the Cauchy temporal functions of Bernal and S\'anchez~\cite{BeSa06}), $\mathcal B$ the slab between them and $T$ its adapted time function. Each line of $NX$ in $\mathcal B$, extended to an inextendible timelike curve of $M$, meets each of the Cauchy surfaces $\Sigma_0,\Sigma_1$ exactly once, transversally, and inside $\mathcal B^\circ$, at a time in $(0,1)$. (This $T$ is the ambient time of setting (S); the time function of $\cR$ that defines the path~\eqref{eq:rho0} is another one, and only the ambient field $X$ enters below.) Hence $\Sigma_i=\{T=a_i(y)\}$ with $a_i$ smooth (implicit function theorem), $a_0<a_1$ since $\Sigma_1\subset I^+(\Sigma_0)$ and $\Sigma_0\cap\Sigma_1=\varnothing$; with $a_-=a_0$ and $a_+=a_1$,~\eqref{eq:grus} holds for some $\delta_0>0$ because the $\Sigma_i$ are spacelike and compact. So $\cR$ is the closure of a domain $\Omega$ of setting (S). The densities $\rho_\vartheta$ of~\eqref{eq:rho0} are convex combinations of $\rho_0$ and $\rho$, so $\max\rho_\vartheta$, $\min\rho_\vartheta$ and $\|d\ln\rho_\vartheta\|_\infty$ are bounded uniformly in $\vartheta$. Theorem~\ref{thm:GT} therefore gives $\theta_X(du_\vartheta)\le\Theta$ on $\bar\cR$ for all $\vartheta\in\mathsf S$, with the ambient field $X$. Lemma~\ref{lem:H}, applied with this field $X$, has constants uniform in $\vartheta$, and gives (AP). Theorem~\ref{thm:DC}(iii) then gives $\mathsf S=[0,1]$, and $\tau^*=u_1$ is a smooth classical temporal solution, by Proposition~\ref{prop:Cal}.
\end{proof}

The rest of this section proves Theorem~\ref{thm:GT}. From now on we are in setting (S).

\paragraph{Fields and frame.} $X=\nabla T/|dT|_g$ is the unit future timelike field of setting (S), $N=1/|dT|_g$ the lapse of $T$, and $h=2X^\flat\otimes X^\flat-g$, a Riemannian reference metric. Write $c=\sqrt{q(du)}$, $n=\nabla u/c$, $v=g(n,X)=\cosh\theta$, $s=\sinh\theta$, $\tau=\tanh\theta$, $w=\ln v\ge0$, $\ell=\ln c$, $r=\ln\rho$, $\operatorname{div}_\rho=\rho^{-1}\operatorname{div}(\rho\,\cdot)$ and $A=n/c=A(du)$, so the equation is $\operatorname{div}_\rho A=0$. Let
\[
G=\hat g^{-1}=2n\otimes n-g^{-1},
\]
a positive definite form on covectors. The adapted frame is $E_0=n$, $E_1=(vn-X)/s$, and $E_A$, $A=2,\dots,D-1$, orthonormal and orthogonal to $n$ and $X$; in it $G$ is the identity on the components of covectors. Where $\theta=0$, $E_1$ is any unit spatial direction, chosen measurably; the intrinsic identities below do not depend on this choice. We write $U=\nabla^2u/c$, $U_i=U(\cdot,E_i)$, $U_{ij}=U(E_i,E_j)$, $\mathcal T=\sum_A|U_A|_G^2$, $|U|^2_{G,G}=\sum_{i,j}U_{ij}^2$ and $|U|^2_{G,h}=G^{ac}h^{bd}U_{ab}U_{cd}$. Decompose
\[
\nabla X/v=\alpha\otimes n+\sum_{i\ge1}b_i\otimes E_i,\qquad\alpha(Y)=g(n,\nabla_YX)/v,\quad b_i(Y)=-g(\nabla_YX,E_i)/v .
\]
Since $E_1=sX+ve$ with $e=(n-vX)/s$, one has $b_1(Y)=-g(e,\nabla_YX)$ and $\alpha=-\tau b_1$. In a fixed frame $|b_1|_h\le C$, $|b_A|_h\le C/v$ and $|\alpha|_h\le C$, so $|b_1|_G\le Cv$, $|b_A|_G\le C$, $|\alpha|_G\le Cv$. For every covector $\beta$, $|\beta|_G\le2v|\beta|_h$ and $|\beta|_h\le2v|\beta|_G$ ($G$ and $h^{-1}$ are Euclidean in two frames related by a boost of rapidity $\theta$, of norm $e^\theta\le2v$); also $|U|_{G,h}\le Cv|U|_{G,G}$.

\paragraph{Speed.} With $f=du(X)=cv>0$, the three logarithms are related by $l=\ln f=\ell+w$. We write
\[
W=dw-\alpha=-\tau U_1,\qquad R=dl-\alpha=U_0-\tau U_1=U(\cdot,X)/v .
\]
In \S\ref{sec:Q1Ba}, $W$ and $R$ get other, local meanings, which are recalled there.

\paragraph{Constants.} $C$, $c$, $\kappa$ denote constants that depend only on the ambient data; a dependence on an exponent $b$, $k$ or $p$, or on a margin $\varepsilon$ fixed by the ambient data, is indicated by an index. No constant depends on the curvature of the faces, on a lower bound of $a_+-a_-$, or on higher derivatives of $g$ and $\rho$. They are explicit in principle but very large, and we do not try to optimize them. We write $M_p=\int_\Omega v^p\,d\mathrm{vol}$, and $\Sigma_t=\{T=t\}$ for the slices of the ambient slab, with $d\mathrm{vol}=N\,d\sigma_t\,dt$.

\paragraph{Local meanings of letters.} A few letters have a second, local meaning; it is always recalled where it is used: $s=\sinh\theta$, while $\mathfrak s$ is the cut-off of \S\ref{sec:Q1K} and $s(x,p)$ an affine time in Lemma~\ref{lem:Y}; $L$ is the cut-off level in Lemma~\ref{lem:largetilt} and the exponent of the barrier in \S\S\ref{sec:Q1Ba}--\ref{sec:Q1gain}; $B$ is the integral over $\Omega$ that controls the transition terms in \S\ref{sec:Q1K} and a local constant in \S\ref{sec:Q1Ba}; $\kappa$ is the Sobolev exponent ($D/(D-2)$, or $2$ for $D=2$); $k$ is the truncation exponent, and $W,R$ denote $\tau(p,\cdot)^2$ and $\langle dW,dT\rangle$ in \S\ref{sec:Q1Ba}; $\vartheta$ is the parameter of the continuity path and $\vartheta_0$ the exponent of Lemma~\ref{lem:TMB}; $\tau=\tanh\theta$, $\tau(p,q)$ is the time separation, and $\tau^*$ the solution.

\paragraph{Facts used.} The proof of Theorem~\ref{thm:GT} uses Lemma~\ref{lem:Tadapt} and the equation for $z$ in the proof of Lemma~\ref{lem:H}; Theorem~\ref{thm:DC}, Lemma~\ref{lem:H} and Proposition~\ref{prop:Cal} serve only for Theorem~\ref{thm:Q1}. It also uses two classical facts of causality theory in globally hyperbolic spacetimes: the existence of maximizing geodesics between causally related points (Avez--Seifert; see~\cite{BEE96}, Theorem~6.1,~\cite{ONe83}, Proposition~14.19,~\cite{Min19}, Theorem~4.123, or~\cite{Min19b}, Theorem~2.55) and the continuity of the time separation (Minguzzi~\cite{Min19}, Theorem~4.124; see also~\cite[Lemma~4.5]{BEE96}).

\begin{lemma}[Uniformly spacelike graphs]\label{lem:graph}
Let $a$ be a smooth function on $\Sigma$ with values in $(0,1)$ and slope $N|da|_{\sigma^{-1}}\le1-\delta$ on its graph. (a) The graph $\{T=a\}$ is a spacelike Cauchy surface of $M$. (b) There is $\sigma_0>0$, depending only on $\delta$ and the ambient data, such that along every future causal curve $\gamma(T)=(T,y(T))$ and every $T_1<T_2$ with $|T-a(y(T))|\le\sigma_0$ on $[T_1,T_2]$,
\[
\bigl(T_2-a(y(T_2))\bigr)-\bigl(T_1-a(y(T_1))\bigr)\ge\tfrac\delta4(T_2-T_1).
\]
(c) In setting (S), $\Omega$ is causally convex, $\{T\le a_-\}$ is a past set and $\{T\ge a_+\}$ a future set, and each line of $NX$ meets $\bar\Omega$ in one segment, from $\Sigma_-$ to $\Sigma_+$.
\end{lemma}

\begin{proof}
(b) $\frac d{dT}(T-a(y(T)))=1-da(\dot y)\ge1-N|da|_{\sigma_T^{-1}}\cdot N^{-1}|\dot y|_{\sigma_T}$, and $|\dot y|_{\sigma_T}\le N$ for causal curves. Since $N$ and $\sigma_T$ are Lipschitz in $T$, with constants bounded by the ambient data ($\partial_TN$ and $\partial_T\sigma_T$), $N(T,y)|da(y)|_{\sigma_T^{-1}}\le1-\delta+C|T-a(y)|$, which is $\le1-\delta/2$ in the band $|T-a(y)|\le\sigma_0$ for $\sigma_0=\delta/(2C)$; integrate. (a) The graph is spacelike by the slope bound. An inextendible causal curve crosses $\mathcal B$ from $T=0$ to $T=1$, so $T-a(y(T))$ changes sign along it; by (b) it is strictly increasing near each zero, so it vanishes exactly once. (c) By (b), a future causal curve that leaves $\{T\le a_-\}$ never comes back, and one that enters $\{T\ge a_+\}$ never leaves it; this gives the first three claims. A line of $NX$ is a timelike curve on which $T$ increases from $0$ to $1$, and it meets each face exactly once by (a).
\end{proof}

\begin{lemma}[Elementary bounds]\label{lem:elem}
(a) On $\partial\Omega$, $v\le V_0:=\bigl(1-(1-\delta_0)^2\bigr)^{-1/2}$. (b) $\int_\Omega f\le C$, $\int_\Omega\rho A(du)\cdot dT\le\rho(\Omega)\le C$ and $\int_\Omega1/f\le C$.
\end{lemma}

\begin{proof}
(a) $u$ is constant on each face, so $du$ is conormal to it, proportional to $dT-da_\pm$; then $v=(1-N^2|da_\pm|^2_{\sigma^{-1}})^{-1/2}$. (b) Along each line of $NX$, $\partial_Tu=Nf$, and $u$ goes from $0$ to $1$ on the segment where the line meets $\bar\Omega$ (Lemma~\ref{lem:graph}(c)); integrate against the bounded Jacobian of the flow. For the flux: $\operatorname{div}(\rho TA)=\rho A\cdot dT$; the outward flux of $\rho A$ through the upper face is $\rho(\Omega)$ (Gauss for $\rho uA$, since $\operatorname{div}(\rho uA)=\rho$), it is $\le0$ through the lower face, and $0\le T\le1$. Finally $1/f=1/(cv)\le v/c=N\,dT(A)$.
\end{proof}

\subsection{The equation satisfied by the tilt}\label{sec:Q1W}

\begin{lemma}[Kinematics]\label{lem:K}
For every $u\in C^2$ with $du$ future timelike:
(a) $\nabla_Yn=-\sum_{i\ge1}U(Y,E_i)E_i$, hence $\operatorname{div}n=-\sum_{i\ge1}U_{ii}$; (b) $d\ell=U_0$; (c) $dw=-\tau U_1+\alpha$, so in the flat case $X=\partial_t$, $dw=-\tau U_1$ and $|dw|_G^2=\tau^2|U_1|^2_G$; (d) $J_p:=v^{p-1}n$ satisfies $g(J_p,X)=v^p$ and $\operatorname{div}J_p=v^{p-1}\bigl(\operatorname{div}n+(p-1)n(w)\bigr)$. If moreover $u$ solves the equation, then (e) $\operatorname{div}_\rho n=n(\ell)=U_{00}$, that is, $U_{00}+\sum_{i\ge1}U_{ii}=dr(n)$, with $|dr(n)|\le Cv$.
\end{lemma}

\begin{proof}
(a) $n$ is a unit timelike field, so $\nabla_Yn\perp n$, and $c\nabla_Yn=\nabla^2u(Y,\cdot)^\sharp-dc(Y)n$; hence $g(\nabla_Yn,E_i)=U(Y,E_i)$ for $i\ge1$, and the signature gives (a). (b) $dc(Y)=\nabla^2u(n,Y)$. (c) $dv(Y)=g(\nabla_Yn,X)+g(n,\nabla_YX)=-sU(Y,E_1)+v\alpha(Y)$, since $g(E_1,X)=s$ and $g(E_A,X)=0$. (d) is the product rule. (e) The equation $\operatorname{div}_\rho(n/c)=0$ gives $\operatorname{div}_\rho n=n(\ell)$, and $n(\ell)=U_{00}$ by (b); with (a), $-\sum_{i\ge1}U_{ii}+dr(n)=U_{00}$.
\end{proof}

Let $J^a{}_b=-\nabla_bA^a=c^{-1}G^{ad}U_{db}$ (indeed $DA=-\mathcal H=-c^{-2}G$), $Q=\nabla^2r-\mathrm{Ric}_g$ and $Z=c(X/v-n)$, a field that vanishes where $n=X$. For a covector $\beta$ we write $G\beta=G^{ab}\beta_b$.

\begin{lemma}[Derived equation and corrected current]\label{lem:CC}
Let $g,\rho\in C^2$ and let $u\in C^3$ be a classical temporal solution. Then
\begin{equation}\label{eq:DE}
\nabla_a(\rho J^a{}_b)=\rho\,Q_{bd}A^d,
\end{equation}
and the second derivatives of $r$ form a divergence along the conserved current $\rho A$:
\[
\nabla_a\bigl(\rho\,(J^a{}_b-A^a\,r_b)\bigr)=-\rho\,\mathrm{Ric}_{bd}A^d .\tag{CC}
\]
Consequently, for every $C^1$ vector field $Y$,
\[
\operatorname{div}_\rho\bigl(JY-dr(Y)A\bigr)=-\mathrm{Ric}(A,Y)+J^a{}_b\nabla_aY^b-dr(\nabla_AY).\tag{CC$_Y$}
\]
\end{lemma}

\begin{proof}
Differentiate $\nabla_a(\rho A^a)=0$ in the direction $b$ and commute derivatives, $\nabla_a\nabla_bA^a=\nabla_b\nabla_aA^a+\mathrm{Ric}_{bd}A^d$. With $\nabla_aA^a=-dr(A)$, $\rho^{-1}\nabla_a(\rho J^a{}_b)=-\nabla_a\nabla_bA^a-r_a\nabla_bA^a=\nabla_b(r_dA^d)-\mathrm{Ric}_{bd}A^d-r_a\nabla_bA^a$, and the two terms $r_d\nabla_bA^d$ cancel, which gives~\eqref{eq:DE}. The connection is torsion free, so $\nabla_b\nabla_dr=\nabla_d\nabla_br$, and by the equation $\rho A^d\nabla_dr_b=\nabla_d(\rho A^dr_b)$; subtracting from~\eqref{eq:DE} gives (CC). For (CC$_Y$), contract with $Y^b$ and use $A^ar_b\nabla_aY^b=dr(\nabla_AY)$.
\end{proof}

Wherever a proof below contracts~\eqref{eq:DE} with a field $Y$, (CC$_Y$) replaces $Q=\nabla^2r-\mathrm{Ric}$ by $-\mathrm{Ric}$, at the price of the modified flux $-dr(Y)A$ and the first-order term $-dr(\nabla_AY)$. This is what removes $\nabla^2\ln\rho$ from the estimates; it is used in Lemmas~\ref{lem:Pg}, \ref{lem:KK} and~\ref{lem:largetilt}. With $\rho\equiv1$ the lemma says nothing new; this is why we do not pass to the effective metric $\tilde g=\rho^{2/D}g$ in the integral estimates, since its curvature contains $\nabla^2r$.

\begin{lemma}[Tilt identity]\label{lem:W}
For a classical temporal solution, $JZ=G(dw-\alpha)$ and
\begin{equation}\label{eq:W}
\begin{aligned}
\operatorname{div}_\rho\bigl(G(dw-\alpha)\bigr)={}&v^{-2}\bigl(|U_1|^2_G+G(U_1,b_1)\bigr)\\
&+\sum_A\bigl(|U_A|^2_G+G(U_A,b_A)\bigr)+Q(n,X/v-n).
\end{aligned}
\end{equation}
In Minkowski space with $X=\partial_t$ this reads $\operatorname{div}_\rho(G\,dw)=v^{-2}|U_1|^2_G+\mathcal T+S$ with $S=n(r_t)/v-\nabla^2r(n,n)=-s^2(r_{tt}+r_{ee}+2\coth(2\theta)r_{te})$, $e$ the spatial direction of $n$; and $|S|\le C_rv^2$, $C_r\le C(D)\|r\|_{C^2}$.
\end{lemma}

\begin{proof}
\emph{Step 1.} Since $U(\cdot,X/v-n)=dw-\alpha$ by Lemma~\ref{lem:K}(b),(c) ($X=vn-sE_1$), $JZ=G(dw-\alpha)$, and the derived equation~\eqref{eq:DE} and the product rule give $\operatorname{div}_\rho(JZ)=Q(n,X/v-n)+J^a{}_b\nabla_aZ^b$.
\emph{Step 2.} From $X=vn-sE_1$, $d\ell=U_0$, $dw=-\tau U_1+\alpha$ and the decomposition of $\nabla X$, $\nabla Z/c=(d\ell-dw)\otimes X/v+\nabla X/v-g^{-1}U$.
\emph{Step 3.} The three contractions of $J$ with these terms are $G(U_0-\tau U_1,U_0+\tau U_1-\alpha)$, then $G(U_0,\alpha)+\sum_{i\ge1}G(U_i,b_i)$, and $-|U_0|^2_G+\sum_{i\ge1}|U_i|^2_G$. Their sum is $(1-\tau^2)|U_1|^2_G+\tau G(U_1,\alpha)+G(U_1,b_1)+\sum_A(|U_A|^2_G+G(U_A,b_A))$, and $\alpha=-\tau b_1$, $1-\tau^2=v^{-2}$ give~\eqref{eq:W}.
\emph{Flat case.} $\nabla X=0$, so $\alpha=b_i=0$, and $Q(n,\partial_t/v-n)=n(r_t)/v-\nabla^2r(n,n)$; for $n=v\partial_t+se$, $2vs-\tau=s^2\cdot2\coth2\theta$ gives the second form, and $|S|\le\sqrt2|\nabla r_t|+|\nabla^2r|_{op}\cosh2\theta$.
\emph{Points with $\theta=0$.} There both sides are independent of the choice of $E_1$. Directly: at such a point $u_i=0$ for spatial $i$ in a frame where $X=\partial_t$, $n=X$, $w=-\frac12\ln(1-|\nabla_xu|^2/u_t^2)$ has $dw=0$ and $w_{ab}=c^{-2}\sum_{i\ge1}u_{ia}u_{ib}$ in the flat case, so $G^{ab}w_{ab}=\sum_{i\ge1}|U_i|^2_G$ and $S=0$, which is the identity at the point, even inside an open set where $\theta=0$.
\end{proof}

The scale factor $c$ has disappeared from the operator, since $\hat g$ depends only on the direction $n$; the drift of $\mathfrak Lw$ coming from the scale factor $c$ is absorbed exactly by the weight, since $c^2\mathcal H=\hat g^{-1}$; the transverse term $\mathcal T$ has a good sign; and as $\theta\to\infty$, $S/v^2\to-\partial_k^2r$, $k=\partial_t+\partial_e$: the normalized source is minus the null convexity of $\ln\rho$.

\begin{corollary}[Corrected tilt identity]\label{cor:CC1}
For a classical temporal solution,
\begin{multline*}
\operatorname{div}_\rho\bigl(G(dw-\alpha)-dr(X/v-n)\,n\bigr)=v^{-2}\bigl(|U_1|^2_G+G(U_1,b_1)\bigr)\\+\sum_A\bigl(|U_A|^2_G+G(U_A,b_A)\bigr)-\mathrm{Ric}(n,X/v-n)+\mathcal R,
\end{multline*}
\[
\begin{gathered}
\mathcal R=-\frac{(U_{00}-dw(n))\,dr(X)+dr(\nabla_nX)}v+g^{-1}(dr,U_0),\\ |\mathcal R|\le C\bigl(v^2+v|U_1|_G+v\,\mathcal T^{1/2}\bigr),
\end{gathered}
\]
where $C$ depends only on $\|dr\|_\infty$ and on $C^1$ bounds of $X$. The flux vanishes where $n=X$.
\end{corollary}

\begin{proof}
Apply (CC$_Y$) with $Y=Z$. By Steps~2--3 of the proof of Lemma~\ref{lem:W}, $J^a{}_b\nabla_aZ^b$ is the sum of the first two groups of terms, $JZ=G(dw-\alpha)$, $dr(Z)A=dr(X/v-n)\,n$ and $-\mathrm{Ric}(A,Z)=-\mathrm{Ric}(n,X/v-n)$. By Step~2, $\nabla_nZ/c=(U_{00}-dw(n))X/v+\nabla_nX/v-U_0^\sharp$, so $-dr(\nabla_AZ)=\mathcal R$. For the bound: $|U_{00}|,|dw(n)|\le|U_0|_G+|U_1|_G+Cv$ and $|dr(X)|/v\le C$; in the adapted frame $g^{-1}(dr,U_0)=\sum_i\epsilon_i\,dr(E_i)U_{0i}$ with $|dr(E_i)|\le|dr|_h|E_i|_h\le Cv$; by the symmetry of $U$, $U_{01}=U_{10}$ and $U_{0A}=U_{A0}$, and by Lemma~\ref{lem:K}(e), $U_{00}=dr(n)-U_{11}-\sum_AU_{AA}$, so $|U_0|_G\le C(v+|U_1|_G+\mathcal T^{1/2})$.
\end{proof}

\subsection{A weighted Hessian estimate}\label{sec:Q1P}

Fix $V_1=2V_0$ and a threshold $V\ge2V_1$ (enlarged in \S\ref{sec:Q1K}).

\begin{lemma}[Weighted Hessian]\label{lem:Pg}
For $p\ge3$,
\begin{equation}\label{eq:Pprime}
\int_{\{v\ge V\}}v^{p-2}\bigl(|U|^2_{G,G}+|dw|^2_G\bigr)\le Cp^2M_p .
\end{equation}
\end{lemma}

\begin{proof}
Let $\phi=(v^{p-2}-V_1^{p-2})_+$, a Lipschitz function that vanishes near $\partial\Omega$ by Lemma~\ref{lem:elem}(a). Test Corollary~\ref{cor:CC1} by $\rho\phi$ and integrate by parts; there is no boundary term. Since $d\phi=(p-2)v^{p-2}dw$ on $\{v>V_1\}$ and, by Lemma~\ref{lem:K}(c) and $\alpha=-\tau b_1$, $G(dw-\alpha,dw)=\tau^2\bigl(|U_1|^2_G+G(U_1,b_1)\bigr)$, we get
\begin{multline*}
\int\rho\Bigl[a_\phi\bigl(|U_1|^2_G+G(U_1,b_1)\bigr)+\phi\sum_A\bigl(|U_A|^2_G+G(U_A,b_A)\bigr)\Bigr]\\
=\int\rho\Bigl[\phi\bigl(\mathrm{Ric}(n,X/v-n)-\mathcal R\bigr)+(p-2)v^{p-2}\mathbf 1_{v>V_1}dr(X/v-n)\,dw(n)\Bigr],
\end{multline*}
with $a_\phi=\phi v^{-2}+(p-2)v^{p-2}\tau^2\mathbf 1_{v>V_1}\in\bigl[(1-V_1^{-2})v^{p-2},(p-1)v^{p-2}\bigr]$ on $\{v>V_1\}$ (and $\phi\le v^{p-2}$). On the left, $a_\phi|G(U_1,b_1)|\le\frac14a_\phi|U_1|^2_G+Cpv^p$ and $\phi|G(U_A,b_A)|\le\frac14\phi|U_A|^2_G+C\phi$, since $|b_1|_G\le Cv$ and $|b_A|_G\le C$. On the right, $\phi|\mathrm{Ric}(n,X/v-n)|\le Cv^p$; by Corollary~\ref{cor:CC1}, $\phi|\mathcal R|\le\frac18\phi(|U_1|^2_G+\mathcal T)+Cv^p$; and since $|dr(X/v-n)|\le Cv$ and $|dw(n)|\le|U_1|_G+Cv$, $(p-2)v^{p-2}|dr(X/v-n)\,dw(n)|\le\frac18v^{p-2}|U_1|^2_G+Cp^2v^p$. Since $a_\phi\ge\frac34v^{p-2}$ and $\phi\le v^{p-2}$ on $\{v>V_1\}$ ($V_1\ge2$), the coefficients left on the left are at least $(\frac9{16}-\frac18-\frac18)v^{p-2}\ge\frac14v^{p-2}$ for $|U_1|^2_G$ and $\frac58\phi$ for $\mathcal T$, and $\phi\ge\frac12v^{p-2}$ on $\{v\ge V\}$ since $V\ge2V_1$ and $p\ge3$. Hence $\int_{\{v\ge V\}}v^{p-2}(|U_1|^2_G+\mathcal T)\le Cp^2M_p$, with $C$ independent of $V$ (it depends on $V_1$ only). Then $|U|^2_{G,G}=|U_0|^2_G+|U_1|^2_G+\mathcal T$, $|U_0|^2_G\le U_{00}^2+|U_1|^2_G+\mathcal T$ by the symmetry of $U$, and $U_{00}=dr(n)-\sum_{i\ge1}U_{ii}$ (Lemma~\ref{lem:K}(e), with $|dr(n)|\le Cv$) give $|U|^2_{G,G}\le(D+2)(|U_1|^2_G+\mathcal T)+Cv^2$; finally $|dw|^2_G\le2|U_1|^2_G+2|\alpha|^2_G$ with $|\alpha|_G\le Cv$.
\end{proof}

The second derivatives of $\ln\rho$ do not enter: they have been absorbed into the flux by (CC). Only polynomial growth in $p$ is used below.

\subsection{A multiplier from parallel transport}\label{sec:Q1Y}

In Lemma~\ref{lem:largetilt} we test the equation with a multiplier that depends on the position and on $du$. Its derivative in the fiber must give a positive term, and its horizontal derivative in the geodesic direction must vanish. Parallel transport gives the second property (Lemma~\ref{lem:Y}); Lemma~\ref{lem:coer} gives the first.

\begin{lemma}[Geodesic multiplier]\label{lem:Y}
Let $\mathcal K$ be the compact set of all $(x,p)$ with $x\in\mathcal B$ and $p$ a future causal covector such that $p(X)=1$. For $(x,p)\in\mathcal K$ let $\gamma$ be the geodesic from $x$ with velocity $-p^\sharp$ (toward the past). It meets the past boundary $\{T=0\}$ of $\mathcal B$ at a finite affine time $s(x,p)$, transversally; let $Y_g(x,p)$ be the parallel transport along $\gamma$, from $\{T=0\}$ back to $x$, of $X(\gamma(s(x,p)))$, extended to all non-zero future causal covectors by homogeneity of degree $0$. Then (i) $Y_g$ is a unit future timelike vector, smooth on a neighborhood of $\mathcal K$, and uniformly timelike: $g(Y_g,X)\le C$; (ii) $Y_g$ is parallel along the horizontal lift of the cotangent geodesic flow: $D^H_{p^\sharp}Y_g=0$. The bounds on $Y_g$, $D_pY_g$, $D^HY_g$ depend only on the ambient data.
\end{lemma}

\begin{proof}
By the Cauchy property the past inextendible causal geodesic $\gamma$ meets $\{T=0\}$, once since this surface is acausal, and it stays in $\mathcal B$ until then. Let $V=-\dot\gamma$, future causal and parallel, and $b=g(V,X)>0$, with $b=p(X)=1$ at the start. Then $|V|_h^2=2b^2-g(V,V)\le2b^2$, $d(T\circ\gamma)/d\sigma=-|dT|_gb$ and $|b'|=|g(V,\nabla_{\dot\gamma}X)|\le Cb^2$; so $|d\ln b/dT|\le C$, and since $T$ decreases from $T(x)\le1$ to $0$, $e^{-C}\le b\le e^C$ along $\gamma$. Hence $T$ decreases at affine speed $\ge e^{-C}/\max N$, $s(x,p)\le e^C\max N$, and the velocity stays in a compact set of the tangent bundle: the geodesic flow is defined up to the meeting point, uniformly on $\mathcal K$, null directions included. The meeting is transversal, so $s$ is differentiable near $\mathcal K$ by the implicit function theorem, and so is $Y_g$. The first variations $D_pY_g$, $D^HY_g$ and the derivative of $s$ solve linear differential equations along $\gamma$ with coefficients bounded by $\|\Gamma\|_\infty+\|\partial\Gamma\|_\infty$, with the transversality $-dT(\dot\gamma)\ge e^{-C}/\max N$; Gronwall bounds them by the ambient data. The parallel transport $Y$ of $X(\gamma(s))$ is unit timelike with $|\frac d{d\sigma}g(Y,X)|=|g(Y,\nabla_{\dot\gamma}X)|\le Cg(Y,X)$ (since $|Y|_h\le\sqrt2g(Y,X)$ and $|\dot\gamma|_h\le\sqrt2e^C$), so $g(Y_g,X)\le C$. (ii) is the definition of parallel transport along $\gamma$.
\end{proof}

Let $\mathcal P_1(x,p)=p(Y_g(x,p))\,Y_g(x,p)$, homogeneous of degree $1$ in $p$; then $|\mathcal P_1|_h\le C|p|_h$, $|D_p\mathcal P_1|_h\le C$ and $D^H_{p^\sharp}\mathcal P_1=0$. On $\mathcal K$, $\omega(Y_g)\ge g(Y_g,X)-\sqrt{g(Y_g,X)^2-1}\ge1/(2g(Y_g,X))\ge\delta:=1/(2C)$, since $Y_g$ is unit future timelike, $\omega$ future causal with $\omega(X)=1$, and $g(Y_g,X)\le C$ by Lemma~\ref{lem:Y}(i); the bounds of $D_pY_g$ are taken on the normalized covectors of $\mathcal K$. With $\omega=du/du(X)=n^\flat/v\in\mathcal K$ and $du=f\omega$, write, for a covector $\zeta$, $\zeta^\perp=\zeta-\zeta(X)\omega$; then $\zeta^\perp(X)=0$, $\zeta^\perp(E_A)=\zeta(E_A)$ and $\zeta^\perp(e)=\zeta(E_1)/v$ on the orthonormal basis $(e,E_A)$ of $X^\perp$, $e=vE_1-sn$, so
\begin{equation}\label{eq:zetaperp}
|\zeta^\perp|_h^2=v^{-2}\zeta(E_1)^2+\sum_A\zeta(E_A)^2 .
\end{equation}

\begin{lemma}[Vertical coercivity]\label{lem:coer}
Let $m>0$ and $\mathcal P(x,p)$ be homogeneous of degree $m$ in $p$, smooth near $\mathcal K$, with $\omega(D_p\mathcal P(x,\omega)\omega)\ge\delta_m>0$ on $\mathcal K$. Then for every covector $\zeta$,
\[
\zeta\bigl(D_p\mathcal P(x,du)\zeta\bigr)\ge f^{m-1}\Bigl[c_0|\zeta|_h^2-C_0\Bigl(v^{-2}\zeta(E_1)^2+\sum_A\zeta(E_A)^2\Bigr)\Bigr],
\]
with $c_0,C_0>0$ depending on $\delta_m$ and on the bounds of $D_p\mathcal P$ on $\mathcal K$. For $\mathcal P=\mathcal P_1$, $\omega(D_p\mathcal P_1(x,\omega)\omega)=\omega(Y_g)^2\ge\delta^2$.
\end{lemma}

\begin{proof}
By homogeneity it suffices to take $du=\omega$. Write $\zeta=\zeta(X)\omega+\zeta^\perp$. Since $|D_p\mathcal P(x,\omega)|\le C$ and $|\omega|_h\le\sqrt2$, Young's inequality gives $\zeta(D_p\mathcal P\zeta)\ge\frac{\delta_m}2\zeta(X)^2-C|\zeta^\perp|^2_h$, and $|\zeta|_h\le\sqrt2|\zeta(X)|+|\zeta^\perp|_h$; conclude with~\eqref{eq:zetaperp}. For $\mathcal P_1$, Euler's identity gives $D_p\mathcal P_1(x,\omega)\omega=\mathcal P_1(x,\omega)$.
\end{proof}

\subsection{A truncated moment of the tilt}\label{sec:Q1K}

\emph{Idea.} The proof follows two scalar functions of the ambient time $t$. The first, $F(t)$, is the part of the moment $M$ carried by the slice $\Sigma_t$, so that $\int_0^1F\,dt$ is comparable to $M$. The second, $\tilde H(t)$, is a flux. By the equation for the tilt, its derivative is bounded below by a sum of squares of the first derivatives of the tilt and of the speed, up to errors of the size of $F$ and to terms in the transition zone of a cut-off. The cut-off makes both functions vanish at $t=0$ and $t=1$: the faces, and hence their curvature, never enter.

The two functions are linked, since $\tilde H$ is $\frac12F'$ up to terms that are controlled separately. We complete the square in $\tilde H'$ with a multiple $\varphi(t)\,dT$ of the differential of the time, which costs exactly $2\varphi^2F$ up to linear errors, and we integrate against a weight $\eta=e^{\psi(t)}$ with $\varphi=-\psi'/2$. After an integration by parts this loss is compensated by the convexity of $\ln\eta$, and what remains is a gain $\frac12\int\eta\psi''F$. For $\psi=e^{At}$ with $A$ large it exceeds the errors, and $M$ is bounded by the remaining terms. Two of these need an argument. The transition terms are sublinear in $M$ (Lemma~\ref{lem:TMB}), and the flux terms $K$ and $L_0$ are small where the tilt is large (Lemma~\ref{lem:largetilt}); the multiplier of \S\ref{sec:Q1Y} was built for the latter.

\begin{lemma}[Divergence of $G$]\label{lem:G16}
For a classical solution, $\rho^{-1}\nabla_a(\rho G^{ab})=\nabla^b(2\ell-r)$.
\end{lemma}

\begin{proof}
$\nabla_aG^{ab}=2(\operatorname{div}n)n^b+2\nabla_nn^b$. The equation gives $\operatorname{div}_\rho n=n(\ell)$ (Lemma~\ref{lem:K}(e)), and $\nabla_Yn=\nabla^2u(Y,\cdot)^\sharp/c-Y(\ell)n$ with $\nabla^2u(n,Y)=dc(Y)$ gives $\nabla_nn=\nabla\ell-n(\ell)n$. Hence $\rho^{-1}\nabla_a(\rho G^{ab})=2(\operatorname{div}_\rho n)n^b+2\nabla_nn^b-\nabla^br=2\nabla^b\ell-\nabla^br$.
\end{proof}

\paragraph{The truncation.} Fix $b=8D$, $w_0=\ln V_1+1$, an integer $k>b$ fixed in Lemma~\ref{lem:TMB}, and put
\[
{\mathfrak s}=\min\Bigl\{1,\frac{(w-w_0)_+}{k+1}\Bigr\},\qquad P=v^2f^b{\mathfrak s}^k,\qquad\lambda=b{\mathfrak s},\qquad V=e^{w_0+k+1}.
\]
${\mathfrak s}$ is a Lipschitz function of $w$, and ${\mathfrak s}=0$ in a neighborhood of $\partial\Omega$ by Lemma~\ref{lem:elem}(a). We call $\{0<{\mathfrak s}<1\}$ the \emph{transition} and $\{{\mathfrak s}=1\}=\{v\ge V\}$ the \emph{plateau}, and put
\[
M=\int_\Omega Pv^2=\int_\Omega v^4f^b{\mathfrak s}^k,\qquad B=\int_\Omega {\mathfrak s}^{k-1}f^b\quad(\text{integrands }0\text{ on }\{{\mathfrak s}=0\}).
\]
All fields weighted by $P$ vanish near $\partial\Omega$ and are extended by $0$ to $\mathcal B$; the identities below hold a.e.\ and weakly (on a level set of $w$ of positive measure, $dw=0$ a.e.).

\begin{proposition}[Truncated moment]\label{prop:TM}
$M\le C$. In particular $\int_{\{v\ge V\}}v^4f^b\le C$.
\end{proposition}

\paragraph{The corrected fluxes.} On each slice $\Sigma_t$, $t\in[0,1]$, let
\begin{gather*}
F=\int_{\Sigma_t}\rho NP\,|dT|_G^2,\qquad J=\int_{\Sigma_t}\rho NP\,G(W,dT),\qquad K=\int_{\Sigma_t}\rho NP\,G(R,dT),\\
\tilde H=J+\int_{\Sigma_t}\rho NP\,\lambda\,G(R,dT)-\int_{\Sigma_t}\rho P\bigl[(1+\lambda)\,dr(X)-v\,dr(n)\bigr].
\end{gather*}
With $Z_K=\sigma X$, $\sigma=Pf/v^2$, one has $\mathscr JZ_K=P\,GR$ (since $\mathscr JX=(v/c)\,GR$), where $\mathscr J^a{}_b=-\nabla_bA^a$ is the tensor of Lemma~\ref{lem:CC}. Since $N\,dT(A)=v/c$, $dr(Z)=c\,dr(X/v-n)$ and $dr(Z_K)=(Pc/v)\,dr(X)$, $\tilde H$ is the flux through $\Sigma_t$ of
\[
\rho P\bigl(GW-dr(X/v-n)\,n\bigr)+\rho\lambda\bigl(\mathscr JZ_K-dr(Z_K)A\bigr),
\]
the corrected fluxes of Corollary~\ref{cor:CC1} and (CC$_{Z_K}$). These are Lipschitz fields with compact support in $\Omega$, so $F$, $J$, $K$, $\tilde H$ are Lipschitz in $t$ and vanish at $t=0$ and $t=1$. Since $|dT|_G^2=(2v^2-1)/N^2$, $c\int_{\Sigma_t}\rho Pv^2\le F\le C\int_{\Sigma_t}\rho Pv^2$, $\int_0^1F\,dt\asymp M$, and
\begin{equation}\label{eq:HtH}
\tilde H=J+bK+E_3+E_5,\qquad E_3=\int_{\Sigma_t}\rho NP(\lambda-b)G(R,dT),\qquad|E_5|\le C_bF .
\end{equation}

\begin{lemma}[Derivative of $\tilde H$]\label{lem:KK}
Let $a=2+k{\mathfrak s}'/{\mathfrak s}$, where ${\mathfrak s}'=d{\mathfrak s}/dw$; so $a=2$ on the plateau and $a=2+\frac k{(k+1){\mathfrak s}}$ on the transition. Let $\lambda'=d\lambda/dw$,
\[
j=b+\lambda(a-2)+\lambda',\qquad h_0=\lambda(1+b),\qquad q_{\mathfrak s}(\xi,\eta)=a\xi^2+j\xi\eta+h_0\eta^2 .
\]
Then
\begin{equation}\label{eq:Hprime}
\begin{gathered}
\tilde H'=\int_{\Sigma_t}\rho NP\Bigl[\sum_iq_{\mathfrak s}(W_i,R_i)+v^{-2}|U_1|^2_G+\mathcal T+\mathcal E\Bigr],\\
|\mathcal E|\le C_{b,k}\Bigl(\frac{v|W|_G}{\mathfrak s}+v|U|_{G,G}+\frac{v^2}{\mathfrak s}\Bigr),
\end{gathered}
\end{equation}
with $W_i=W(E_i)$ and $R_i=R(E_i)$.
\end{lemma}

\begin{proof}
\emph{First flux.} By Corollary~\ref{cor:CC1}, $\operatorname{div}\bigl(\rho P(GW-dr(X/v-n)n)\bigr)$ equals $\rho P$ times
\begin{align*}
&aG(dw,W)+bG(dl,W)+v^{-2}\bigl(|U_1|^2_G+G(U_1,b_1)\bigr)+\sum_A\bigl(|U_A|^2_G+G(U_A,b_A)\bigr)\\
&\qquad-\mathrm{Ric}(n,X/v-n)+\mathcal R-dr(X/v-n)\bigl(a\,dw(n)+b\,dl(n)\bigr),
\end{align*}
since $d\ln P=a\,dw+b\,dl$ and $dP(A)=P(a\,dw(n)+b\,dl(n))/c$. With $dw=W+\alpha$ and $dl=R+\alpha$ the weight gives $a|W|^2_G+bG(W,R)+(a+b)G(\alpha,W)$.
\emph{Second flux.} By (CC$_{Z_K}$) and the product rule, $\operatorname{div}\bigl(\rho\lambda(\mathscr JZ_K-dr(Z_K)A)\bigr)$ equals
\[
\rho\lambda\bigl[\mathscr J^a{}_b\nabla_aZ_K^b-\mathrm{Ric}(A,Z_K)-dr(\nabla_AZ_K)\bigr]+\rho\lambda'\bigl[\mathscr JZ_K-dr(Z_K)A\bigr](dw).
\]
The term $d\sigma\otimes X$ of $\nabla Z_K$ gives $(v/c)G(R,d\sigma)=P[(a-2)G(W,R)+(b+1)|R|^2_G+(a+b-1)G(\alpha,R)]$, since $d\ln\sigma=(a-2)dw+(b+1)dl$. The term $\sigma\nabla X$ is $\sigma c^{-1}G^{ad}U_{db}\nabla_aX^b$, which divided by $P$ is at most $v^{-1}|U|_{G,h}|\nabla X|_{G,h}\le Cv|U|_{G,G}$. Then $-\mathrm{Ric}(A,Z_K)=-(P/v)\mathrm{Ric}(n,X)$, of modulus $\le CP$, and
\[
-dr(\nabla_AZ_K)=-\frac Pv\Bigl[\bigl((a-2)\,dw(n)+(b+1)\,dl(n)\bigr)dr(X)+dr(\nabla_nX)\Bigr].
\]
Finally $\lambda'\,\mathscr JZ_K(dw)=\lambda'PG(R,W+\alpha)$ and $\lambda'\,dr(Z_K)\,dw(A)=\lambda'P\,dr(X)\,dw(n)/v$.
\emph{Quadratic part.} The quadratic terms in $(W,R)$ are $a|W|^2_G+[b+\lambda(a-2)+\lambda']G(W,R)+\lambda(b+1)|R|^2_G=\sum_iq_{\mathfrak s}(W_i,R_i)$, since $G$ is the identity in the adapted frame.
\emph{The rest.} Use $|\alpha|_G\le Cv$, $|b_1|_G\le Cv$, $|b_A|_G\le C$, $|dr(X)|\le C$, $|dr(X/v-n)|\le Cv$, $|\mathrm{Ric}|\le C$, $dw(n)=W_0+\alpha(n)$, $dl(n)=R_0+\alpha(n)$, $|R|_G\le2|U|_{G,G}$, $v\ge1$, ${\mathfrak s}\le1$, and the bounds $a\le C_k/{\mathfrak s}$, $\lambda\le b$, $\lambda a\le C_{b,k}$, $\lambda(a-2)\le b$, $\lambda'\le b$ on $\{{\mathfrak s}>0\}$. The terms in $\alpha$ are $\le C_{b,k}(v|W|_G/{\mathfrak s}+v|U|_{G,G})$; the terms in $b_i$, $\nabla X$, $\mathrm{Ric}$ and $\mathcal R$ (Corollary~\ref{cor:CC1}) are $\le C_b(v|U|_{G,G}+v^2)$; the term $dr(X/v-n)(a\,dw(n)+b\,dl(n))$ is $\le C_{b,k}v(|W|_G/{\mathfrak s}+|U|_{G,G}+v/{\mathfrak s})$; $\lambda|dr(\nabla_AZ_K)|/P\le C_b(|W|_G/v+|U|_{G,G}/v+1)$; and $\lambda'|dr(X)\,dw(n)|/v\le C_b(|W|_G/v+1)$. Each is bounded as stated.
\end{proof}

\paragraph{Coercivity.} On the plateau we can complete the square with the full coefficient $b$. On the transition the derivative of the cut-off also enters; there $\lambda=b{\mathfrak s}$, and we keep track of the determinant, since one of the two controls weakens as ${\mathfrak s}\to0$. On the plateau $a=2$, $\lambda=b$, $\lambda'=0$, and
\begin{equation}\label{eq:qb}
q_b(\xi,\eta)=2\xi^2+b\xi\eta+b(1+b)\eta^2=\xi^2+(\xi+b\eta/2)^2+(b+\tfrac34b^2)\eta^2\ge\xi^2+\tfrac34b^2\eta^2 .
\end{equation}
On the transition, ${\mathfrak s}'=1/(k+1)$ and $\lambda'=b/(k+1)$, so $\lambda(a-2)+\lambda'=b$ and
\[
\begin{gathered}
j=2b,\qquad h_0=b(1+b){\mathfrak s},\\
ah_0-\tfrac{j^2}4=b\,\frac{k-b}{k+1}+2b{\mathfrak s}(1+b)\ \ge\ b\,\frac{k-b}{k+1}>0\quad(k>b).
\end{gathered}
\]
In the variables $(\xi/\sqrt {\mathfrak s},\sqrt {\mathfrak s}\,\eta)$ the form has the coefficients $(2{\mathfrak s}+\frac k{k+1},\,2b,\,b(1+b))$, bounded above, and the same determinant. Hence, with $c_{b,k}>0$,
\begin{equation}\label{eq:G31}
q_{\mathfrak s}(\xi,\eta)\ge c_{b,k}\bigl(\xi^2/{\mathfrak s}+{\mathfrak s}\eta^2\bigr)\quad\text{on }\{{\mathfrak s}>0\}.
\end{equation}
On the plateau $a=2$, $\lambda'=0$ and $j=b$, and the bound~\eqref{eq:G31} (with ${\mathfrak s}=1$) is~\eqref{eq:qb}; $a$, $j$ and $\lambda'$ jump at ${\mathfrak s}=1$, which is irrelevant almost everywhere. Let $\mathcal D=|W|^2_G/{\mathfrak s}+{\mathfrak s}|R|^2_G+v^{-2}|U_1|^2_G+\mathcal T$.

\begin{lemma}[Hessian control]\label{lem:TMU}
$|U|^2_{G,G}\le C(\mathcal D+v^2)$ on $\{{\mathfrak s}>0\}$, and $\tilde H'\ge c_{b,k}\int_{\Sigma_t}\rho NP\,\mathcal D-C_{b,k}\int_{\Sigma_t}\rho NPv^2/{\mathfrak s}$.
\end{lemma}

\begin{proof}
$W=-\tau U_1$ and $\tau^2+v^{-2}=1$ give $|U_1|^2_G=|W|^2_G+v^{-2}|U_1|^2_G\le\mathcal D$, and $\mathcal T\le\mathcal D$. By symmetry the row $U_0$ has the entries $U_{00}$, $U_{01}\in U_1$ and $U_{0A}\in U_A$, and $U_{00}=dr(n)-\sum_{i\ge1}U_{ii}$ (Lemma~\ref{lem:K}(e)) with $|dr(n)|\le Cv$. This gives the first bound (it uses the trace, not ${\mathfrak s}|R|^2$, so it is uniform across the transition). For the second, the quadratic part is $\ge c\mathcal D$ by~\eqref{eq:G31}, and by~\eqref{eq:Hprime}, $|\mathcal E|\le\epsilon|W|^2_G/{\mathfrak s}+\epsilon|U|^2_{G,G}+C_\epsilon v^2/{\mathfrak s}$; take $\epsilon$ small and use the first bound.
\end{proof}

\begin{lemma}[Energy bound]\label{lem:TMen}
(a) $\int P(\mathcal D+|U|^2_{G,G})\le C_{b,k}(M+B)$. (b) $\int_{\{0<{\mathfrak s}<1\}}Pv^2/{\mathfrak s}\le V^4B$.
\end{lemma}

\begin{proof}
(b) On the transition $v<V$ and $Pv^2/{\mathfrak s}=v^4f^b{\mathfrak s}^{k-1}$. (a) Integrate Lemma~\ref{lem:TMU} on $[0,1]$: $0=\tilde H(1)-\tilde H(0)\ge c\int P\mathcal D-C\int Pv^2/{\mathfrak s}$, and $\int Pv^2/{\mathfrak s}\le M+V^4B$. Then the first bound of Lemma~\ref{lem:TMU}.
\end{proof}

\begin{lemma}[Transition terms]\label{lem:TMB}
$B\le C_{b,k}(1+M)^{\vartheta_0}$ with $\vartheta_0=\kappa\frac{b-1}{\kappa b-1}<1$, where $\kappa=D/(D-2)$ for $D\ge3$ and $\kappa=2$ for $D=2$, provided $(k+1)\vartheta_0\le k-1$.
\end{lemma}

\begin{proof}
Let $\Phi={\mathfrak s}^{(k+1)/2}f^{b/2}$, zero near $\partial\Omega$ and extended by $0$. Then $d\Phi=\Phi\bigl(\frac{dw}{2{\mathfrak s}}\mathbf 1_{0<{\mathfrak s}<1}+\frac b2dl\bigr)$, $|dw|_h\le2v|W|_G+C$ and $|dl|_h\le2v|R|_G+C$, so $|d\Phi|_h^2\le C_b\bigl({\mathfrak s}^{k-1}f^b(v^2|W|^2_G+1)+{\mathfrak s}^{k+1}f^b(v^2|R|^2_G+1)\bigr)\le C_b\bigl(P\mathcal D+{\mathfrak s}^{k-1}f^b\bigr)$, and $\int|d\Phi|_h^2\le C(M+B)$ by Lemma~\ref{lem:TMen}; also $\int\Phi^2\le B$. The Sobolev inequality on the fixed compact $\mathcal B$ (no boundary condition is needed, since $\Phi$ has compact support in $\Omega\subset\mathcal B^\circ$) gives $\|\Phi\|_{2\kappa}^2\le C(M+B)$. With $\gamma=(b-1)/(\kappa b-1)$, ${\mathfrak s}^{k-1}f^b=({\mathfrak s}^{k+1}f^b)^{\kappa\gamma}\,f^{1-\gamma}\,{\mathfrak s}^{k-1-(k+1)\vartheta_0}$ (the exponents of $f$ add up to $b$), the last factor is $\le1$, and H\"older with the exponents $1/\gamma$, $1/(1-\gamma)$ and Lemma~\ref{lem:elem}(b) give $B\le(\int\Phi^{2\kappa})^{\gamma}(\int f)^{1-\gamma}\le C(M+B)^{\vartheta_0}$. Since $\vartheta_0<1$, $B\le C(1+M)^{\vartheta_0}$. We fix $k$ as the least integer with $k\ge(1+\vartheta_0)/(1-\vartheta_0)$ and $k>b$: $k=61$ for $D=2$ and $k=8D^2-D+1$ for $D\ge3$. This fixes $V$.
\end{proof}

\begin{lemma}[An exponential weight in time]\label{lem:TMexp}
For every bounded measurable $\varphi(t)$,
\[
\tilde H'\ge4\varphi J+b\varphi K-\bigl[2\varphi^2+C_{b,k}(1+|\varphi|)\bigr]F-E_2(t),\qquad\int_0^1|E_2|\le C_{b,k}(1+\|\varphi\|_\infty^2)B,
\]
with $C_{b,k}$ independent of $\varphi$.
\end{lemma}

\begin{proof}
\emph{Plateau.} With $Z_\varphi=\varphi\,dT$, exactly $\sum_iq_b(W_i,R_i)=\sum_iq_b(W_i-Z_{\varphi,i},R_i)+4G(W,Z_\varphi)+bG(R,Z_\varphi)-2|Z_\varphi|_G^2$. Let $\mathcal Q=\sum_iq_b(W_i-Z_{\varphi,i},R_i)+v^{-2}|U_1|^2_G+\mathcal T$, so $\mathcal Q\ge|W-Z_\varphi|^2_G+\frac34b^2|R|^2_G+v^{-2}|U_1|^2_G+\mathcal T$ by~\eqref{eq:qb}. As in Lemma~\ref{lem:TMU}, $|U|_{G,G}\le C(\sqrt{\mathcal Q}+|Z_\varphi|_G+v)$ and $|Z_\varphi|_G\le C|\varphi|v$. On the plateau~\eqref{eq:Hprime} gives $|\mathcal E|\le C(v^2+v|U|_{G,G})\le\frac12\mathcal Q+C(1+|\varphi|)v^2$. So the plateau density is $\ge4G(W,Z_\varphi)+bG(R,Z_\varphi)-2|Z_\varphi|^2_G-C(1+|\varphi|)v^2$: the coefficient $2$ of $|Z_\varphi|^2_G$ is kept exactly, and the error is linear in $|\varphi|$.
\emph{Transition.} Let $D_H$ be the density of~\eqref{eq:Hprime} and $D_c=4\varphi G(W,dT)+b\varphi G(R,dT)-2\varphi^2|dT|^2_G$ the comparison density, and write $D_H=D_c+(D_H-D_c)$. By Lemma~\ref{lem:TMU}, $D_H\ge c\mathcal D-Cv^2/{\mathfrak s}$, and $|D_c|\le\epsilon\mathcal D+C_\epsilon(1+\varphi^2)v^2/{\mathfrak s}$, since $|dT|_G\le Cv$. With $\epsilon=c/2$, $D_H-D_c\ge-C(1+\varphi^2)v^2/{\mathfrak s}$ on the transition. Put
\[
E_2(t)=C(1+\varphi(t)^2)\int_{\Sigma_t\cap\{0<{\mathfrak s}<1\}}\rho NP\,v^2/{\mathfrak s}\ \ge0 ;
\]
then the slice integral of $D_H-D_c$ over the transition is $\ge-E_2(t)$, and $\int_0^1E_2\le C(1+\|\varphi\|^2_\infty)V^4B$ by Lemma~\ref{lem:TMen}(b), with $V^4$ absorbed in $C_{b,k}$.
\end{proof}

\begin{lemma}[Derivative of $F$]\label{lem:TMH}
With $L_0(t)=\int_{\Sigma_t}\rho P\,X\ell$,
\begin{equation}\label{eq:Fprime}
\begin{gathered}
F'=2J+bK+2L_0+E_0+E_4,\qquad|E_0|\le C_bF,\\
\int_0^1(|E_3|+|E_4|)\le C_{b,k}\bigl(B+\sqrt{B(M+B)}\bigr).
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
$F$ is the flux of $\rho P\,G\,dT$. By Lemma~\ref{lem:G16} and $d\ln P=a\,dw+b\,dl$, $F'=\int_{\Sigma_t}\rho NP[aG(dw,dT)+bG(dl,dT)+N^{-1}(2X\ell-Xr)+G:\nabla^2T]$; there is no boundary term since $P$ vanishes near the faces. $E_4=\int\rho NP(a-2)G(dw,dT)$ lives on the transition and is $\le C\int_{0<{\mathfrak s}<1}P(v|W|_G/{\mathfrak s}+v^2/{\mathfrak s})$; the terms in $\alpha$, $Xr$ and $\nabla^2T$ form $E_0$, each $\le C\rho NPv^2$. $E_3$ lives on the transition, and $|E_3|\le C\int_{0<{\mathfrak s}<1}Pv|R|_G\le C(\int P{\mathfrak s}|R|^2_G)^{1/2}(\int_{0<{\mathfrak s}<1}Pv^2/{\mathfrak s})^{1/2}$. Cauchy--Schwarz and Lemma~\ref{lem:TMen}.
\end{proof}

\begin{lemma}[Gronwall form]\label{lem:TMgron}
$M\le C_{b,k}\bigl[\int_0^1(|K|+|L_0|)\,dt+(1+M)^{(1+\vartheta_0)/2}\bigr]$.
\end{lemma}

\begin{proof}
Take $\psi(t)=e^{At}$, $\eta=e^\psi$ and $\varphi=-\psi'/2$, so that $\eta\varphi=-\eta'/2$ and $2\eta\varphi^2=(\eta')^2/(2\eta)$. Multiply Lemma~\ref{lem:TMexp} by $\eta>0$ and integrate; $\tilde H$ and $F$ vanish at $0$ and $1$, so $\int\eta\tilde H'=-\int\eta'\tilde H$ and $\int\eta'F'=-\int\eta''F$. Substitute~\eqref{eq:HtH}, $|E_5|\le C_bF$, and then $J=\frac12(F'-bK-2L_0-E_0-E_4)$ from~\eqref{eq:Fprime}:
\[
\int_0^1\Bigl[\frac{\eta''}2-\frac{(\eta')^2}{2\eta}-C(\eta+|\eta'|)\Bigr]F\le C_A\Bigl[\int(|K|+|L_0|)+B+\sqrt{B(M+B)}\Bigr],
\]
with $C_A$ depending on $A$ and the constant $C$ in front of $F$ independent of $A$ (Lemma~\ref{lem:TMexp}, \eqref{eq:HtH} and~\eqref{eq:Fprime}). Since $\eta''-(\eta')^2/\eta=\eta\psi''$, the bracket is $\eta[\frac12A^2e^{At}-C-CAe^{At}]\ge1$ for $A=A(C)$ large, and $\eta\in[e,e^{e^A}]$. We fix this $A$; from now on $C_{b,k}$ includes $C_A$. Then $\int F\ge cM$, and Lemma~\ref{lem:TMB} gives $B+\sqrt{B(M+B)}\le C(1+M)^{(1+\vartheta_0)/2}$.
\end{proof}

The coefficient $2$ of $|Z_\varphi|^2_G$ in Lemma~\ref{lem:TMexp} is what makes the cancellation exact. It remains to make the large-tilt contributions of $K$ and $L_0$ small compared with $M$.

\paragraph{Large tilt.} Let $\mathcal P_b(x,p)=p(Y_g)^{b+1}Y_g$, with $Y_g$ the field of Lemma~\ref{lem:Y}. It is homogeneous of degree $b+1$ in $p$, and with $\omega=du/f\in\mathcal K$: $|\mathcal P_b(x,du)|_h\le Cf^{b+1}$, $D_p\mathcal P_b(x,du)=f^bD_p\mathcal P_b(x,\omega)$ with $|D_p\mathcal P_b(x,\omega)|\le C$, and $D^H_{p^\sharp}\mathcal P_b=0$ (along the geodesic of velocity $p^\sharp$, $p$ and $Y_g$ are parallel, so $p(Y_g)$ is constant). By Euler's identity, $\omega(D_p\mathcal P_b(x,\omega)\omega)=(b+1)\omega(Y_g)^{b+2}\ge(b+1)\delta^{b+2}$, so Lemma~\ref{lem:coer} applies with $m=b+1$.

\begin{lemma}[Large tilt]\label{lem:largetilt}
For $L>\max(4,V)$, $\int_{\{v\ge L^2\}}v^2f^b|R|^2_G\le C_b(L^{-1}+1/\ln L)(1+M)$.
\end{lemma}

\begin{proof}
Let $\chi_L(v)\in[0,1]$ be a cut-off, $0$ for $v\le L$ and $1$ for $v\ge L^2$, with $|v\chi_L'(v)|\le C/\ln L$ (a function of $\ln v/\ln L$). The field $\mathcal V=\chi_L(v)\mathcal P_b(x,du)$ vanishes near $\partial\Omega$, and on its support ${\mathfrak s}=1$ and $P=v^2f^b$, so Lemma~\ref{lem:TMen}(a) gives $\int_{\{v\ge L\}}v^2f^b|U|^2_{G,G}\le C(1+M)$, using Lemma~\ref{lem:TMB}. Test (CC) by $\mathcal V$: $\int\rho\mathscr J^a{}_b\nabla_a\mathcal V^b=\int\rho\,\mathrm{Ric}(A,\mathcal V)+\int\rho\,dr(\nabla_A\mathcal V)$, with $\nabla_a\mathcal V^b=\chi_L[(D^H_a\mathcal P_b)^b+c(D_p\mathcal P_b)^{bd}U_{da}]+\chi_L'v\,\partial_aw\,\mathcal P_b^b$.
\emph{Vertical.} By Lemma~\ref{lem:coer} and the symmetry of $U$, this term is $\ge\rho\chi_Lf^b[c_0|U|^2_{G,h}-C_0(v^{-2}|U_1|^2_G+\mathcal T)]$, and on the support of $\chi_L$, $v\ge L$, so $\int\chi_Lf^b(v^{-2}|U_1|^2_G+\mathcal T)\le L^{-2}\int_{\{v\ge L\}}v^2f^b|U|^2_{G,G}\le CL^{-2}(1+M)$. The factor $v^2$ in $P$ gives this gain.
\emph{Horizontal.} By homogeneity $|D^H\mathcal P_b(x,du)|_{h,h}\le Cf^{b+1}$. Since $D^H_n\mathcal P_b=0$ and $X=vn-sE_1$, only the directions $E_i$, $i\ge1$, enter the contraction with $G$; $D^H_{E_A}$ is bounded directly, and $D^H_{E_1}=-D^H_X/\sinh\theta$ (because $D^H_n=0$ and $X=vn-\sinh\theta\,E_1$), so each has $|D^H_{E_i}\mathcal P_b|_h\le Cf^{b+1}$ on $\{v\ge2\}$; without this, $|E_1|_h\sim v$ would cost a factor $v$. So the term is $\le Cvf^b|U|_{G,h}$, and its integral is $\le\frac{c_0}4\int\chi_Lf^b|U|^2_{G,h}+C\int\chi_Lv^2f^b$.
\emph{Right side.} $|\mathrm{Ric}(A,\mathcal V)|\le C\chi_Lf^bv^2$. Since $D^H_n\mathcal P_b=0$, $\nabla_A\mathcal V=\chi_LD_p\mathcal P_b(x,du)U_0+\chi_L'(v)\,dw(n)\,v\,\mathcal P_b/c$; with $|U_0|_h\le2v|U_0|_G$, the first part is $\le C\chi_Lvf^b|U|_{G,G}\le C\chi_L\bigl(L^{-1}v^2f^b|U|^2_{G,G}+Lf^b\bigr)$, and the second is $\le(C/\ln L)v^2f^b(|U|^2_{G,G}+1)$.
\emph{Cut-off.} $|\mathscr J^a{}_b\chi_L'v\,\partial_aw\,\mathcal P_b^b|\le(C/\ln L)vf^b|U|_{G,h}|dw|_G\le(C/\ln L)v^2f^b(|U|^2_{G,G}+v^2)$, whose integral over $\{v\ge L\}$ is $\le C(1+M)/\ln L$.
\emph{Sum.} $\int\chi_Lv^2f^b\le L^{-2}\int_{\{v\ge L\}}v^4f^b\le L^{-2}M$ and $\int\chi_Lf^b\le L^{-4}M$, so $\int_{\{v\ge L^2\}}f^b|U|^2_{G,h}\le C(L^{-1}+1/\ln L)(1+M)$, and $v^2|R|^2_G=|U(\cdot,X)|^2_G\le|U|^2_{G,h}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:TM}]
$|dT|_G\le Cv$ and $X\ell=U(n,X)=vR_0$ give $|K|+|L_0|\le C\int_{\Sigma_t}Pv|R|_G$. On $\{v<L^2\}$: $\int Pv|R|_G\le(\int_{\{v<L^2\}}Pv^2)^{1/2}(\int P|R|^2_G)^{1/2}\le L^4(BM')^{1/2}$ with $M'=C(M+B)$, using $Pv^2\le L^8{\mathfrak s}^{k-1}f^b$ there and $|R|_G\le2|U|_{G,G}$; this is $\le CL^4(1+M)^{(1+\vartheta_0)/2}$. On $\{v\ge L^2\}$, ${\mathfrak s}=1$ and $\int Pv|R|_G\le M^{1/2}\bigl(C(L^{-1}+1/\ln L)(1+M)\bigr)^{1/2}$ by Lemma~\ref{lem:largetilt}. In Lemma~\ref{lem:TMgron}, choose $L$ (after $A$) so that $C_{b,k}C(L^{-1}+1/\ln L)^{1/2}\le\frac12$. Then $M\le\frac12(1+M)+C_L(1+M)^{(1+\vartheta_0)/2}$, and $M\le C$.
\end{proof}

\subsection{Interior H\"older continuity}\label{sec:Q1Mo}

All statements of this subsection and the next are \emph{quantitative in a vertical margin}. For $\varepsilon\in(0,\sigma_0]$, with $\sigma_0$ of Lemma~\ref{lem:graph}(b) for $\delta=\delta_0$, put $\Omega^\varepsilon=\{a_-+\varepsilon\le T\le a_+-\varepsilon\}$. The flow coordinates $(T,y)$ and the charts of the atlas are comparable, with constants that depend only on the ambient data: the field $NX=N^2\nabla T$ and its first derivatives are bounded in the atlas, so Gr\"onwall's inequality on a time $\le1$ bounds the first differential of its flow and of the inverse flow, and $dT(NX)=1$ separates the time direction from the tangent directions of the levels. By the slope bound, $|a_\pm(y')-a_\pm(y)|\le C|y-y'|$ in the coordinates of the atlas. Hence there is $c_1>0$ such that, for $p=(T_p,y_p)\in\Omega^\varepsilon$, the coordinate ball of radius $r_\varepsilon:=c_1\varepsilon$ around $p$ and the boxes $\mathsf b^\pm_p=\{\pm(T-T_p)\in[\varepsilon/4,\varepsilon/2],\ |y-y_p|\le r_\varepsilon\}$ lie in $\Omega^{\varepsilon/8}$, and $\mathsf b^\pm_p\subset I^\pm(p)$. These sets have volume $\ge c(\varepsilon)$.

\begin{corollary}[Interior H\"older bound]\label{cor:Hol}
For $\varepsilon\in(0,\sigma_0]$, $u$ is $\frac78$-H\"older on each coordinate ball of radius $r_\varepsilon/2$ centered in $\Omega^\varepsilon$, with a constant $C_\beta(\varepsilon)$.
\end{corollary}

\begin{proof}
By the proof of Lemma~\ref{lem:H}, $z=1/f$ solves $\operatorname{div}(\mathsf M\,dz+\mathfrak bz)=0$ with $\mathsf M=\rho v^2G$ ($|X|=1$) and $\mathfrak b=vB_X(n^\flat)$, whose coefficients involve only first derivatives of $g$ and $\rho$. In a fixed frame the eigenvalues of $G$ lie in $[e^{-2\theta},e^{2\theta}]$ up to bounded factors, and $v^2e^{-2\theta}\ge\frac14$, $v^2e^{2\theta}\le4v^4$, so $c_0I\le\mathsf M\le Cv^4I$; $B_X(n^\flat)$ is the sum of a bounded multiple of $n$ (with $|n|_{G^{-1}}=1$) and $D_gA(n^\flat)[\pi]=-\pi(n,\cdot)^\sharp+\pi(n,n)n$, of $G^{-1}$-norm $\le Cv^2$; hence $|\mathfrak b|^2_{\mathsf M^{-1}}\le Cv^4$. (Here $\mathfrak b$ is the lower-order field, and $b=8D$ is the exponent of Proposition~\ref{prop:TM}.) Testing by $\chi^2z^{-q-1}$, $q=b=8D$, with $\chi\in[0,1]$ a cut-off in a coordinate ball $B_R$, equal to $1$ on $B_r$, with $|d\chi|_h\le C/(R-r)$ ($C$ depending on the atlas), of radius $R\le R_0=r_\varepsilon$ around a point of $\Omega^\varepsilon$, and Young's inequality in the metric $\mathsf M$,
\[
\int\chi^2|d(f^{q/2})|^2_h\le C_q\int(\chi^2+|d\chi|_h^2)v^4f^q .
\]
The part of the right side over $\{v\ge V\}$ is $\le C(\varepsilon)(1+(R-r)^{-2})$ by Proposition~\ref{prop:TM}, and the part over $\{v<V\}$ is $\le C(\varepsilon)(1+(R-r)^{-2})V^4\int_{B_R}f^q$. With $\mathsf A(r)=(\int_{B_r}f^{\kappa q})^{1/\kappa}$, the Sobolev inequality and the H\"older interpolation of Lemma~\ref{lem:TMB} (with ${\mathfrak s}\equiv1$) give $\mathsf A(r)\le C(\varepsilon)(R-r)^{-2}(1+\mathsf A(R)^{\vartheta_0})$. Here the inequality holds for every pair of concentric balls $B_r\subset B_R$, $0<r<R\le R_0=r_\varepsilon$ (apply Sobolev to $\chi f^{q/2}$ with the cut-off between $r$ and $R$, the $L^2$ term included). Iterating on the radii $r_i=R_0(1-2^{-i-1})$ gives $\ln^+\mathsf A(r_0)\le\sum_i\vartheta_0^iC(\varepsilon)(i+1)+\vartheta_0^n\ln^+\mathsf A(r_n)$, and $\mathsf A(R)<\infty$ since $u\in C^\infty(\bar\Omega)$, so the last term tends to $0$ as $n\to\infty$ (after taking logarithms the recursion is linear, as in the iteration lemma of~\cite{Gia83}, Chapter~V, Lemma~3.1). Hence $\int_{B_{R_0/2}}f^{\kappa q}\le C(\varepsilon)$, and since $|du|_h\le\sqrt2f$ and $\kappa q\ge8D$, Morrey's inequality on this ball (\cite{GT01}, Theorem~7.26(ii)) gives the bound.
\end{proof}

\begin{lemma}[Values at positive margin]\label{lem:val}
There is $c(\varepsilon)>0$ with $c(\varepsilon)\le u\le1-c(\varepsilon)$ on $\Omega^\varepsilon$.
\end{lemma}

\begin{proof}
For $p\in\Omega^\varepsilon$, $u\ge u(p)$ on $\mathsf b^+_p\subset I^+(p)\cap\Omega$ and $u\le1$, so integrating $\partial_Tu=Nf$ along the vertical segments of $\mathsf b^+_p$, $\int_{\mathsf b^+_p}f\le C(\varepsilon)(1-u(p))$. By Cauchy--Schwarz and Lemma~\ref{lem:elem}(b), $|\mathsf b^+_p|^2\le\int_{\mathsf b^+_p}f\int_{\mathsf b^+_p}1/f\le C(\varepsilon)(1-u(p))$, and $|\mathsf b^+_p|\ge c(\varepsilon)$. The same argument in the past, with $\mathsf b^-_p$, bounds $u(p)$ from below.
\end{proof}

\subsection{A barrier from the Lorentzian distance}\label{sec:Q1Ba}

For $w$ with future timelike differential, $G_w=2\nabla w\otimes\nabla w/q(dw)-g^{-1}$ is positive definite, homogeneous of degree $0$ in $dw$, and
\begin{equation}\label{eq:nondiv}
\operatorname{div}\bigl(\rho\nabla w/q(dw)\bigr)=\rho\,q(dw)^{-1}\bigl(dr(\nabla w)-G_w:\nabla^2w\bigr),
\end{equation}
so the equation reads $G_u:\nabla^2u=dr(\nabla u)$. In this subsection $W$ and $R$ denote $\tau(p,\cdot)^2$ and $\langle dW,dT\rangle$, where $\tau(p,q)$ is the time separation of $g$; we write $p\ll q$ if $\tau(p,q)>0$.

\begin{lemma}[Distance barrier]\label{lem:Ba}
Let $\alpha\in(\frac12,1)$ and $\varepsilon\in(0,\sigma_0]$. There are $L,a(\varepsilon)>0$, with $L$ depending only on $\alpha$ and the ambient data, such that for every $p\in\Omega^\varepsilon$ and $q\in I^+(p)\cap\Omega$,
\begin{equation}\label{eq:Ba}
u(q)-u(p)\ge a(\varepsilon)\,r^L\tau(p,q)^{2\alpha},\qquad r=T(q)-T(p).
\end{equation}
\end{lemma}

\paragraph{Maximizing geodesics.} Let $p\ll q$ in $\bar\Omega$ and $\gamma:[0,1]\to M$ a maximizing geodesic from $p$ to $q$, affinely parametrized; it is timelike, $\gamma((0,1))\subset\Omega$ and $\gamma([0,1])\subset\bar\Omega$ and in $\{T(p)\le T\le T(q)\}$ (causal convexity, Lemma~\ref{lem:graph}(c)). Let $y=dT(\dot\gamma)>0$ and $\xi=\dot\gamma/y$. Then
\begin{equation}\label{eq:geobd}
\begin{gathered}
y\in[cr,Cr],\qquad|\dot\gamma|_h\le Cr,\\
W=\tau(p,q)^2=g(\dot\gamma,\dot\gamma)\le Cr^2,\qquad R=\langle k,dT\rangle=2y(1)\in[2cr,2Cr],
\end{gathered}
\end{equation}
with $k=2\dot\gamma(1)^\flat$. Indeed $\xi$ is causal with $dT(\xi)=1$, so $|\xi|_h\le C$; along the geodesic $dy/ds=y^2\nabla^2T(\xi,\xi)$ and $dT/ds=y$, so $|d\ln y/dT|\le C$; on a time interval of length $r\le1$, $\ln y$ varies by at most $C$, and $\int_0^1y\,ds=r$ gives the first bound, and the others follow. This is the argument of Bartnik~\cite{Bar88}, proof of Proposition~3.2.

\paragraph{A lower support function.} For $Y\in T_qM$ small let $\gamma_Y(s)=\exp_{\gamma(s)}(sP_{1\to s}Y)$, $P$ the parallel transport along $\gamma$, and $\underline W(\exp_qY)=\bigl(\int_0^1\sqrt{g(\dot\gamma_Y,\dot\gamma_Y)}\,ds\bigr)^2$. Then $\underline W$ is $C^2$ near $q$, $\underline W\le\tau(p,\cdot)^2$ near $q$, $\underline W(q)=W$, $d\underline W(q)=k$ (so $q(k)=4W$), and
\begin{gather}\label{eq:support}
\nabla^2\underline W(q)=2g+\mathsf E,\qquad\mathsf E(Y,Y)=\pm2\int_0^1s^2\mathrm{Rm}(P_{1\to s}Y,\dot\gamma,\dot\gamma,P_{1\to s}Y)\,ds,\\
|\mathsf E|_h\le Cr^2,\qquad\mathsf E(\dot\gamma(1),\cdot)=0 .\notag
\end{gather}
Indeed $\gamma_Y$ joins $p$ to $\exp_qY$ and is timelike for $Y$ small, so its length is $\le\tau(p,\exp_qY)$, with equality at $q$. For the Hessian, let $\beta(s,Y)=g(\dot\gamma_Y,\dot\gamma_Y)$, $\mathcal E(Y)=\int_0^1\beta\,ds$ and $\mathcal L(Y)=\int_0^1\sqrt\beta\,ds$; at $Y=0$, $\beta\equiv W$, and $D^2(\mathcal L^2)=D^2\mathcal E-\operatorname{Var}_s(D_Y\beta)/(2W)$. But $D_Y\beta(s,0)[Y]=2g(\dot\gamma(s),P_{1\to s}Y)=2g(\dot\gamma(1),Y)$ does not depend on $s$: the variance vanishes, and the term in $1/W$ disappears exactly (the energy alone is not a support function of $\tau^2$). The curves $\epsilon\mapsto\exp_{\gamma(s)}(\epsilon sP_{1\to s}Y)$ are geodesics, so the second variation of the energy has no boundary term, and the variation field $J(s)=sP_{1\to s}Y$ has $\nabla_sJ=P_{1\to s}Y$, $\int_0^1g(\nabla_sJ,\nabla_sJ)=g(Y,Y)$; hence $D^2\mathcal E=2g+\mathsf E$ with $\mathsf E$ as stated (the sign depends on the convention for $\mathrm{Rm}$ and is not used). $|\mathsf E|_h\le C|\dot\gamma|^2_h\le Cr^2$ by~\eqref{eq:geobd}, since $|P_{1\to s}Y|_h\le C|Y|_h$: along $\gamma$, a parallel field $Z$ satisfies $|\frac d{ds}h(Z,Z)|\le C|\dot\gamma|_h\,h(Z,Z)$. Moreover, for $Y=\dot\gamma(1)$, $P_{1\to s}Y=\dot\gamma(s)$ and $\mathrm{Rm}(\dot\gamma,\dot\gamma,\cdot,\cdot)=0$. Finally $d\underline W(q)[Y]=\int_0^1D_Y\beta\,ds=2g(\dot\gamma(1),Y)$.

\paragraph{The barrier.} Fix $p$ and write, near $q$, $r=T-T(p)$, $W=\underline W$, $B=L/r$, $\varphi=r^LW^\alpha$, $l=dT$, $k=dW$, $a=d\ln\varphi=\alpha k/W+Bl$, $Q=q(a)>0$ and $\mathcal H=WQ$. Then $\langle a,k\rangle=4\alpha+BR$, $\mathcal H=4\alpha^2+2\alpha BR+B^2Wq(l)$ and $BR\ge cL$. With $\nabla^2\varphi/\varphi=a\otimes a+\nabla^2\ln\varphi$ and $G_\varphi(a,a)=Q$,
\[
\frac{G_\varphi:\nabla^2\varphi}\varphi=Q-\frac{\alpha G_\varphi(k,k)}{W^2}+\frac{\alpha G_\varphi:\nabla^2W}W+BG_\varphi:\nabla^2T-\frac L{r^2}G_\varphi(l,l).
\]
\emph{The term in $G(k,k)$.} $G_\varphi(k,k)=2(4\alpha+BR)^2/Q-4W$, and since $\mathcal H\ge2\alpha(2\alpha+BR)$, $\alpha G_\varphi(k,k)/(W^2Q)\le\frac1{2\alpha}(1+x)^2$ with $x=2\alpha/(2\alpha+BR)\le1$, so it is $\le\frac1{2\alpha}+\frac3{cL}$.
\emph{The term in $\nabla^2W$.} By~\eqref{eq:support}, $G_\varphi:\nabla^2W=2G_\varphi:g+G_\varphi:\mathsf E$ with $G_\varphi:g=2-D$; since $a^\sharp=\alpha k^\sharp/W+Bl^\sharp$ and $\mathsf E(k^\sharp,\cdot)=0$, $\mathsf E(a^\sharp,a^\sharp)=B^2\mathsf E(l^\sharp,l^\sharp)$, so $|G_\varphi:\mathsf E|\le Cr^2(1+B^2/Q)\le Cr^2$ ($Q\ge cB^2$), and $\alpha|G_\varphi:\nabla^2W|/(WQ)\le C_\alpha/L$. Without the longitudinal cancellation $\mathsf E(k^\sharp,\cdot)=0$, a term $\alpha^2\mathsf E(k,k)/W^2$, unbounded near the cone, would remain.
\emph{The term in $\nabla^2T$.} With $\mathcal A=r/W+B$, $|a|_h\le C\mathcal A$ and $Q\ge cB\mathcal A$; since $|G_\varphi:\nabla^2T|\le C(1+|a|_h^2/Q)$, $(B/Q)|G_\varphi:\nabla^2T|\le C(1/\mathcal A+1/B)\le C/L$.
\emph{The term in $G(l,l)$.} $|G_\varphi(l,l)|\le C(1+\mathcal A^2/Q)$ and $L/r^2=B^2/L$, so $(L/(r^2Q))|G_\varphi(l,l)|\le C/L$.
\emph{The density.} $|d\ln\rho(\nabla\varphi)|/(\varphi Q)=|d\ln\rho(a^\sharp)|/Q\le\|d\ln\rho\|_\infty|a|_h/Q\le C/B\le C/L$.
Altogether, at the point of contact,
\begin{equation}\label{eq:barrier}
\frac{G_\varphi:\nabla^2\varphi-d\ln\rho(\nabla\varphi)}{\varphi Q}\ge1-\frac1{2\alpha}-\frac{C_\alpha}L,
\end{equation}
with $C_\alpha$ depending only on $\alpha$ and the ambient data (through $\|\mathrm{Rm}\|_\infty$, $\nabla^2T$, $\|d\ln\rho\|_\infty$, the opening of the cones with respect to $dT$, and~\eqref{eq:geobd}). We fix $L$ so that the right side is $\ge\frac12(1-\frac1{2\alpha})>0$. No sign condition on the curvature is used, and no second derivative of $\rho$ enters.

\begin{proof}[Proof of Lemma~\ref{lem:Ba}]
Let $\mathsf U=I^+(p)\cap\Omega$ and $w(q)=u(p)+a_0r^L\tau(p,q)^{2\alpha}$ on $\bar{\mathsf U}$, which is compact, with $w$ continuous. On $\partial I^+(p)\cap\bar\Omega$, $\tau(p,\cdot)=0$ and $w=u(p)\le u$, since $u$ increases along future causal curves. On $\Sigma_+\cap\bar{\mathsf U}$, $u=1$, while $1-u(p)\ge c(\varepsilon)$ by Lemma~\ref{lem:val} and $r^L\tau^{2\alpha}\le C$ by~\eqref{eq:geobd}; with $a_0=a(\varepsilon):=c(\varepsilon)/C$, $w\le u$ there. The lower face does not meet $I^+(p)$, since $\{T\le a_-\}$ is a past set (Lemma~\ref{lem:graph}(c)). Suppose $\max_{\bar{\mathsf U}}(w-u)>0$, attained at $q_0\in\mathsf U$; then $\tau(p,q_0)>0$. Let $\gamma$ be a maximizing geodesic from $p$ to $q_0$ and $\underline W$ its support function; $\underline w=u(p)+a_0r^L\underline W^\alpha$ satisfies $\underline w\le w$ near $q_0$ with equality at $q_0$, so $\underline w-u$ has a local maximum at $q_0$: $d\underline w=du$, hence $G_{\underline w}=G_u$, and $\nabla^2\underline w\le\nabla^2u$ there. Since $G_u$ is positive definite, $G_u:\nabla^2\underline w\le G_u:\nabla^2u=d\ln\rho(\nabla u)=d\ln\rho(\nabla\underline w)$, while $G_u:\nabla^2\underline w-d\ln\rho(\nabla\underline w)=a_0\bigl(G_\varphi:\nabla^2\varphi-d\ln\rho(\nabla\varphi)\bigr)>0$ by~\eqref{eq:barrier}, $G$ being homogeneous of degree $0$. This is a contradiction, so $w\le u$ on $\mathsf U$.
\end{proof}

We take $\alpha=\frac34$; the H\"older exponent of Corollary~\ref{cor:Hol} is $\beta=\frac78$.

\subsection{Uniform gain along causal curves}\label{sec:Q1gain}

We use the coordinates $(T,y)$ of $\mathcal B$, and $C_g\ge1$ is a constant with $\|g_{(T',y)}-g_{(T,y)}\|_{h_{(T,y)}}\le C_g|T'-T|$ on $\mathcal B$ (the norm of a bilinear form with respect to $h$); it is bounded by the ambient data.

\emph{Idea.} A solution cannot be constant along a light ray, and we need this fact with a uniform constant. We push an interior point of the curve slightly into the future, by $\epsilon$. The distance barrier of Lemma~\ref{lem:Ba} gives a gain of order $\epsilon^{3/4}$, while returning to the curve costs at most order $\epsilon^{7/8}$, by Corollary~\ref{cor:Hol}. We first find room for this perturbation, uniformly in the two faces.

\begin{lemma}[Uniform causal gain]\label{lem:gain}
For $d\in(0,1]$ there is $e_d>0$, depending only on $d$ and the ambient data, such that $u(y)-u(x)\ge e_d$ for every future causal curve $\gamma$ of class $C^1$ in $\Omega$ from $x$ to $y$ with $T(y)-T(x)=d$.
\end{lemma}

\begin{proof}
\emph{The middle third has a margin.} Put $\varepsilon_d=\frac12\min(\sigma_0,\delta_0d/12)$. By Lemma~\ref{lem:graph}(b), $T-a_-(y(T))$ increases at rate $\ge\delta_0/4$ along $\gamma$ while it is $\le\sigma_0$, and never returns below $\sigma_0$ once above; so after time $d/3$ it is $\ge\min(\sigma_0,\delta_0d/12)=2\varepsilon_d$. The same holds backwards for $a_+-T$. So the middle third $\gamma_1$ of $\gamma$, of duration $d_1=d/3$, lies in $\Omega^{2\varepsilon_d}$; no lower bound on $a_+-a_-$ is used.
\emph{Deformation.} Write $\gamma_1(t)=(t,z(t))$, $t\in[t_0,t_0+d_1]$, with $\dot\gamma_1=\partial_T+\dot z$, $g(\dot\gamma_1,\dot\gamma_1)\ge0$ and $|\dot\gamma_1|_h\le\sqrt2\max N$. Since $X^\flat=N\,dT$, $g(\partial_T,\dot\gamma_1)=N^2\ge c_*:=\min N^2$. Let $d_2=\min(d_1,c_*/(8C_g\max N^2))$; replacing $\gamma_1$ by its initial piece of duration $d_2$ only decreases $u(y)-u(x)$. For $\epsilon\in(0,d_2)$ let $\tilde\gamma(t)=\bigl(t+\epsilon(t-t_0)/d_2,\ z(t)\bigr)$, $t\in[t_0,t_0+d_2]$. With $\eta=\epsilon/d_2<1$, $\tilde\gamma'=\dot\gamma_1+\eta\partial_T$, evaluated at a point that differs from $\gamma_1(t)$ by at most $\epsilon$ in $T$ at the same $z$; the change of base point costs at most $2C_g\max N^2\epsilon(1+\eta)^2$, and dropping $\eta^2g(\partial_T,\partial_T)\ge0$,
\[
g(\tilde\gamma',\tilde\gamma')\ge2\eta\,g(\partial_T,\dot\gamma_1)-8C_g\max N^2\,\epsilon\ge\frac\epsilon{d_2}\bigl(2c_*-8C_g\max N^2d_2\bigr)\ge\frac{c_*\epsilon}{d_2}.
\]
Hence $\tilde\gamma$ is future timelike, $x_1\ll z':=\tilde\gamma(t_0+d_2)$ with $x_1=\gamma_1(t_0)$, and $\tau(x_1,z')\ge\sqrt{c_*\epsilon d_2}$. Let $z_1=\gamma_1(t_0+d_2)$; $z'$ lies on the $\partial_T$-line of $z_1$, at vertical distance $\epsilon$. For $\epsilon\le\varepsilon_d/C$, $\tilde\gamma$ stays within coordinate distance $C\epsilon$ of $\gamma_1$, hence in $\Omega^{\varepsilon_d}$; we take $C$ so large that also $\epsilon\le r_{\varepsilon_d}/2$ in the coordinates of the atlas (comparable to the flow coordinates $(T,y)$, see \S\ref{sec:Q1Mo}), so that $z_1$ and $z'$ lie in one ball of Corollary~\ref{cor:Hol} centered at $z_1$.
\emph{Comparison.} By Lemma~\ref{lem:Ba} at $x_1\in\Omega^{\varepsilon_d}$, $u(z')-u(x_1)\ge a(\varepsilon_d)d_2^L(c_*\epsilon d_2)^{3/4}$, and by Corollary~\ref{cor:Hol} on $\Omega^{\varepsilon_d}$, $u(z')-u(z_1)\le C_\beta(\varepsilon_d)\epsilon^{7/8}$. With $u(y)\ge u(z_1)$ and $u(x_1)\ge u(x)$, $u(y)-u(x)\ge\mathsf a\epsilon^{3/4}-\mathsf b\epsilon^{7/8}$ with $\mathsf a,\mathsf b>0$ depending only on $d$ and the ambient data. The choice $\epsilon=\min(d_2/2,\varepsilon_d/C,(\mathsf a/2\mathsf b)^8)$ gives $u(y)-u(x)\ge\frac{\mathsf a}2\epsilon^{3/4}=:e_d$.
\end{proof}

\subsection{Transport inequality and Moser iteration}\label{sec:Q1tr}

\begin{proposition}[Transport inequality]\label{prop:III}
$M_{16D}\le C$.
\end{proposition}

\begin{proof}
The time interval on a flow line may be too short for Lemma~\ref{lem:gain}. We therefore weight the lines by the high-tilt mass, normalized to total mass one. A bound on its variation in time leaves at least half of the mass after we replace its density by the minimum over a short time window. Every window with positive minimum stays inside the region for its full duration, and on these windows the uniform gain in $u$ applies.

Let $p=16D$, $\chi(v)\in[0,1]$ smooth, $0$ for $v\le V$ and $1$ for $v\ge2V$, with $|v\chi'|\le C$, and $\mathcal V=\rho\chi(v)v^{p-1}n$. Then $dT(\mathcal V)=\rho\chi v^p/N$, $du(\mathcal V)=\rho\chi v^{p-2}f$ and $\operatorname{div}\mathcal V=\rho v^{p-1}[\chi U_{00}+((p-1)\chi+v\chi')n(w)]$ (Lemma~\ref{lem:K}(d),(e)), so by Lemma~\ref{lem:Pg} and Cauchy--Schwarz, $\int|\operatorname{div}\mathcal V|\le C_pM_p$. If $M_p\ge2(2V)^p|\mathcal B|$ then $I:=\int dT(\mathcal V)\ge\frac{\rho_-}{2\max N}M_p$; otherwise $M_p$ is already bounded.
$\hat V=Nn/v$ is smooth and timelike on $\bar\Omega$, with $dT(\hat V)=1$. Its integral curve from $y$ on $\Sigma_-$ reaches $\Sigma_+$ at $T=\mathsf t(y)$ (Cauchy property, transversality), and $\Phi(t,y)$, $t\in[a_-(y),\mathsf t(y)]$, is a diffeomorphism onto $\bar\Omega$. Let $m=\jmath\,dT(\mathcal V)\circ\Phi/I$, with $\jmath$ the Jacobian against a fixed measure on $\Sigma_-$, extended by $0$ to $t\in\mathbb R$; since $\chi=0$ near the faces, the extension is Lipschitz in $t$. Since $\mathcal V=dT(\mathcal V)\,\hat V$ is parallel to $\hat V$, Liouville's formula gives $\partial_tm=\jmath\,(\operatorname{div}\mathcal V)\circ\Phi/I$ pointwise, so $\iint|\partial_tm|=I^{-1}\int|\operatorname{div}\mathcal V|\le C'_p$ and $\iint m=1$. For $d\le\min(1,1/(2C'_p))$, since $\min_{[t,t+d]}m(\cdot,y)\ge m(t,y)-\int_t^{t+d}|\partial_sm(s,y)|\,ds$, Tonelli gives
\[
\iint\min_{t\le s\le t+d}m(s,y)\,dt\,dy\ \ge\ 1-d\iint|\partial_tm|\ \ge\ \tfrac12 .
\]
A window with $\min m>0$ lies inside the interval of its line, so its curve is a causal curve in $\Omega$ of duration $d$, and Lemma~\ref{lem:gain} applies; windows with $\min m=0$ contribute $0$. Since $m\,\partial_t\hat u=\jmath\,du(\mathcal V)\circ\Phi/I$ with $\hat u=u\circ\Phi$, extended by $0$ before $a_-(y)$ and by $1$ after $\mathsf t(y)$ (where $m=0$),
\[
\begin{aligned}
\frac{e_d}2&\le\iint\min_{[t,t+d]}m\,\bigl(\hat u(t+d)-\hat u(t)\bigr)\le d\iint m\,\partial_t\hat u\\
&=\frac dI\int du(\mathcal V)\le C_pd\,M_p^{-2/p}\Bigl(\int_{\{v\ge V\}}f^{p/2}\Bigr)^{2/p},
\end{aligned}
\]
using $\int_{\{v\ge V\}}v^{p-2}f\le M_p^{1-2/p}(\int_{\{v\ge V\}}f^{p/2})^{2/p}$, and $\int_{\{v\ge V\}}f^{8D}\le\int_{\{v\ge V\}}v^4f^{8D}\le C$ (Proposition~\ref{prop:TM}). Hence $M_p\le C$, with $d=\min(1,1/(2C'_p))$ fixed by the ambient data.
\end{proof}

\begin{lemma}[Moser iteration for the tilt]\label{lem:Mov}
$\sup_\Omega v\le C$.
\end{lemma}

\begin{proof}
Let $\bar v=\max(V,v)$ on $\Omega$ and $\bar v=V$ on $\mathcal B\setminus\Omega$, a Lipschitz function on $\mathcal B$ (constant near $\partial\Omega$). Let $\kappa_S=D/(D-2)$ for $D\ge3$ and $\kappa_S=2$ for $D=2$. For $p\ge p_0:=16D$, $d(\bar v^{(p-4)/2})=\frac{p-4}2\bar v^{(p-4)/2}dw$ on $\{v>V\}$, so Lemma~\ref{lem:Pg} and $|dw|_h\le2v|dw|_G$ give $\int_{\mathcal B}|d(\bar v^{(p-4)/2})|_h^2\le Cp^4\int_{\mathcal B}\bar v^p$, and $\int_{\mathcal B}\bar v^{p-4}\le\int_{\mathcal B}\bar v^p$. The Sobolev inequality $\|\varphi\|_{2\kappa_S}\le C(\|d\varphi\|_2+\|\varphi\|_2)$ on $\mathcal B$ gives
\[
\|\bar v\|_{\kappa_S(p-4)}^{p-4}\le C_Sp^4\|\bar v\|_p^p,
\]
with $C_S\ge1$ independent of $p$. Let $p_{j+1}=\kappa_S(p_j-4)$; since $4\kappa_S/(\kappa_S-1)=2D$ for $D\ge3$ (and $8$ for $D=2$), $p_j$ increases to infinity. With $\mathfrak a_j=\max(0,\ln\|\bar v\|_{p_j})$, $\mathfrak a_{j+1}\le A_j\mathfrak a_j+B_j$, $A_j=\frac{p_j}{p_j-4}\ge1$, $B_j=\frac{\ln C_S+4\ln p_j}{p_j-4}$. Since $\prod_jA_j<\infty$ and $\sum_jB_j<\infty$, $\sup_\Omega v\le\lim_m\|\bar v\|_{p_m}\le C\max(1,\|\bar v\|_{p_0})^{C}$, and $\|\bar v\|_{p_0}^{p_0}\le V^{p_0}|\mathcal B|+M_{16D}\le C$ by Proposition~\ref{prop:III}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:GT}]
This is Lemma~\ref{lem:Mov}, since $\cosh\theta_X(du)=v$. The constant depends on Proposition~\ref{prop:TM} (ambient data, through $V_0$ and $V$), on Corollary~\ref{cor:Hol}, Lemma~\ref{lem:val} and Lemma~\ref{lem:Ba} (margins $\varepsilon_d$ fixed by $\sigma_0$, $\delta_0$ and $d$), on the choice of $d$ in Proposition~\ref{prop:III} (fixed by $C_p$ of Lemma~\ref{lem:Pg}), and on the Sobolev constant of $\mathcal B$. All of these are ambient data.
\end{proof}

\paragraph{What is used.} Proposition~\ref{prop:TM} enters only through the single moment $\int_{\{v\ge V\}}v^4f^{8D}$ (Corollary~\ref{cor:Hol} and Proposition~\ref{prop:III}); Lemma~\ref{lem:Ba} only through Lemma~\ref{lem:gain}. No maximum principle at a point of large tilt, no test function on the bundle of null directions and no curvature quantity along null rays are needed.

\begin{remark}[Local and global]\label{rem:Q1local}
The fluxes of \S\ref{sec:Q1K} vanish near the faces, and the barrier and the gain are interior estimates at a positive vertical margin. The proof is nevertheless global: the fluxes run through the whole ambient slab between $t=0$ and $t=1$, the transport of \S\ref{sec:Q1tr} runs from $\Sigma_-$ to $\Sigma_+$, and Lemma~\ref{lem:val} uses the values $0$ and $1$ on the faces. We do not claim an interior version of Theorem~\ref{thm:GT}. Whether an interior estimate holds is Problem~\ref{prob:interior}.
\end{remark}

\begin{remark}[Role of the dimension]\label{rem:Q1D}
The dimension enters only through $b=8D$ (Morrey), $G:g=2-D$ in the barrier and hence the choice of $L$, $\kappa=D/(D-2)$ (or $2$) in Lemma~\ref{lem:TMB} and the choice of $k$, and $p_0=16D$ in Lemma~\ref{lem:Mov}. No mechanism depends on the sign of a dimensional constant, and $D=2$ is included. No sign of the curvature is used; compare Corollary~\ref{cor:Wmax}, where a pointwise argument needs a sign on the second derivatives of the density.
\end{remark}

\paragraph{A pointwise argument.} The next corollary is not used elsewhere. It shows what the identity of Lemma~\ref{lem:W} gives by a pointwise argument in the flat case.

\begin{corollary}[Exact maximum principle]\label{cor:Wmax}
In Minkowski space with a density and $X=\partial_t$, if there is $\theta_1>0$ such that $r_{tt}+r_{ee}+2\coth(2\theta)r_{te}<0$ (here $\theta>0$, so $\coth2\theta$ is defined) at every point of $\bar\cR$ where $\theta\ge\theta_1$, for every unit direction $e$, then $\theta\le\max(\theta_1,\sup_{\partial\cR}\theta)$.
\end{corollary}

\begin{proof}
If the conclusion fails, $w$ has an interior maximum at a point where $\theta>\theta_1>0$. There $dw=0$, and the left side of the flat identity is $\hat g^{-1}:D^2w\le0$, while the right side is $\ge S>0$.
\end{proof}

For $r=r(t)$ the condition is $r_{tt}<0$: in a strictly decelerating flat FRW spacetime with toric sections the corollary gives $\theta\le\sup_\partial\theta$.

\paragraph{Notes and references.} \emph{Method.} The closest source is Ohanyan~\cite{Oha26}. Definition~2.5 there takes $u_0=\log$, so Theorems~1.5, 2.7 and~5.2 of that paper cover the exponent $p=0$, our case for constant $\rho$. Theorem~1.5 there proves interior smoothness of a locally Lipschitz weakly $p$-harmonic function that is \emph{temporal} (gradient locally uniformly future timelike, Definition~1.3 there); a tilt bound alone does not give this, and that theorem says nothing at the faces. In the flat case with constant density,~\cite{ArtA}, Theorem~5.19, bounds the whole gradient by its values on the faces, by the maximum principle for the derivatives in constant directions; there are no such directions in general. The proof of Ohanyan's Theorem~5.2 uses fluxes on the level sets and an inequality $B_p^2\le-C_pB_p'$ ((5.14)--(5.34) there); the exponential weight of Lemma~\ref{lem:TMgron} is a Gronwall form of an inequality of this type, and the idea is due to that paper. The divergence identity of Lemma~\ref{lem:W} combines the Bochner--Ohta identity for the $p$-d'Alembertian (\cite{BGMOS24}, Lemma~12; \cite{Oha26}, Theorem~2.7), a weighted Bakry--\'Emery version~\cite{BMS25}, \S7, and Assouline--Manini~\cite{AM26}, (5); what is specific here is its form for $w=\ln\cosh\theta$ relative to a non-Killing time function. The second-order term of the non-divergence form~\eqref{eq:nondiv} is that of~\cite{BGMOS24}, (11), at $p=0$; differentiating the weight gives the drift term. The bound~\eqref{eq:geobd} follows Bartnik~\cite{Bar88}, proof of Proposition~3.2, and the Moser iteration of Lemma~\ref{lem:Mov} is of the type of Bartnik--Simon~\cite{BS82}, Theorem~3.5; Bartnik's gradient bound itself is a maximum principle for $\operatorname{arcosh}v+f(\tau)$ (\cite{Bar88}, Theorem~3.1; see also~\cite[Theorem~2.1]{Eck03} for a related estimate along the mean curvature flow), whereas ours is integral. For one hypersurface of prescribed mean curvature between barriers in a globally hyperbolic manifold, Gerhardt bounds $\tilde v\exp(\mu e^{\lambda u})$ by the parabolic maximum principle (\cite{Ger00}, Theorem~2.2 and Proposition~3.7; an earlier proof by integral estimates is in~\cite[\S4]{Ger83}): the closest analogue of our two-faced setting, for one hypersurface rather than a foliation. For lower support functions of the Lorentzian distance, see~\cite[proof of Lemma~3.3]{Esc88}; for the analogous construction for cosmological time, see~\cite[proof of Proposition~3.1]{AGH98}.

\emph{Neighboring settings.} Braun~\cite{Bra26}, Proposition~5.1, constructs local $p$-harmonic temporal functions on small balls for every $p<1$ and leaves global existence open. For Born--Infeld type equations in Minkowski space, De Filippis and Mingione exclude light segments under the Dirichlet hypotheses of~\cite[Theorem~1.5]{DFM26}; for the whole-space problem at the critical exponent they obtain all finite local moments of the boost~\cite[Theorem~1.7]{DFM26}. In globally hyperbolic spacetimes of dimension $2+1$, Maniscalco and Mari construct a solution without light segments~\cite[Theorem~1.6(i)]{MM25}; see~\cite[Theorem~1.11(i)]{BIMM24} for the flat case, discussed in~\cite[Remark~1.7]{MM25}. Earlier, Bartnik--Simon~\cite{BS82}, Theorem~3.2, and Bartnik~\cite{Bar88}, Theorem~3.8 and Corollary~3.9, showed under their hypotheses that a light segment extends to the boundary. Our proofs do not depend on these works, and we claim no priority over them. The weight $\rho$ is equivalent to the metric $\rho^{2/D}g$ by~\cite{ArtA}, equation~(2.1).

\section{Sharp regularity for Lipschitz densities}\label{sec:lipschitz}
The bound of Section~\ref{sec:Q1} uses only first derivatives of $\ln\rho$. We pass to the limit and obtain the regularity of $\tau^*$ when $\ln\rho$ is only Lipschitz, with a modulus of continuity for the gradient that some densities attain. Section~\ref{sec:rough} shows what is lost for rougher densities, and motivates Part~II.

For Lipschitz data we obtain $W^{2,s}$ and $C^{1,\alpha}$ regularity (Theorem~\ref{thm:L}); for smoother data, $\tau^*$ is one derivative smoother than $\ln\rho$ (Corollary~\ref{cor:Lhigher}). The modulus of continuity $d\log(e/d)$ of the gradient holds up to the faces (Theorem~\ref{thm:M}) and is attained, in the interior and on the faces (Propositions~\ref{prop:O} and~\ref{prop:Of}). For a density that is only bounded, the gradient need not be bounded (Proposition~\ref{prop:rough}(c)). The approximation method follows Bartnik~\cite{Bar88}, Theorem~4.3, which treats one hypersurface of prescribed mean curvature under the rough metric hypothesis (RM) and the mean curvature structure conditions (MCSC) there. For prescribed mean curvature in Minkowski space, see also the gradient and $W^{2,q}$ estimates of~\cite{BI23} and the second-order $L^2$ estimates of~\cite{BIMM24}.

\subsection{Approximation by smooth data}\label{sec:Lset}

Let \(\Sigma\) be a closed \((D-1)\)-manifold, \(D\ge2\) (if \(\Sigma\) is not connected, everything below is applied on each component of \(\mathcal Z\) and the solutions are glued; the normalization of \(\rho_k\) stays global, a constant factor on a component does not change the equation there, and the calibration Lemma~\ref{lem:CalL} applies on each component with its two traces), \(\eta_0\in(0,1]\), \(\mathcal Z=[0,1]\times\Sigma\) with coordinate \(t\). Let \(g\) be a Lorentzian metric of signature \((+,-,\dots,-)\) of class \(C^{1,1}\) on \(\mathcal Z_{\eta_0}=[-\eta_0,1+\eta_0]\times\Sigma\), such that \(\partial_t\) and \(dt\) are future timelike on \(\mathcal Z\). Let \(\rho=e^r\) with \(r\in W^{1,\infty}(\mathcal Z)\) and \(\int_{\mathcal Z}\rho\,d\mathrm{vol}_g=1\). The faces are \(\Sigma_i=\{t=i\}\). This is the adapted cylinder of Section~\ref{sec:found} (Lemma~\ref{lem:Tadapt} produces it in setting (G)), with a metric that is only \(C^{1,1}\) and a density with Lipschitz logarithm.

\textbf{The list \(\mathfrak L\).}

\begin{itemize}
\item
  \(D\) and \(\eta_0\).
\item
  A fixed finite atlas of \(\Sigma\), with a partition of unity subordinate to it, and a fixed Riemannian metric \(\sigma_*\) on \(\Sigma\).
\item
  \(\|g\|_{C^{1,1}(\mathcal Z_{\eta_0})}\) and \(\|g^{-1}\|_{L^\infty(\mathcal Z_{\eta_0})}\), in that atlas.
\item
  Positive lower bounds for \(g(\partial_t,\partial_t)\) and \(g^{-1}(dt,dt)\) on \(\mathcal Z\).
\item
  \(\|r\|_{W^{1,\infty}(\mathcal Z)}\).
\end{itemize}

``\(C(\mathfrak L)\)'' means a constant depending only on these. Since \(\mathfrak L\) bounds the components of \(g,g^{-1}\) and their first derivatives, and the set of matrices satisfying these bounds with the two margins is compact, the reference metrics \(h=2X^\flat\otimes X^\flat-g\) and \(dt^2+\sigma_*\) are uniformly equivalent, and \(\|\Gamma\|_\infty+\|\partial\Gamma\|_\infty+\|\mathrm{Rm}\|_\infty\le C(\mathfrak L)\); also \(e^{-\|r\|_\infty}\le\rho\le e^{\|r\|_\infty}\).

\textbf{Collar.} By the first-derivative bounds, the two margins persist, halved, on \(\mathcal Z_\eta=[-\eta,1+\eta]\times\Sigma\) for some \(\eta=\eta(\mathfrak L)\in(0,\eta_0]\).

\textbf{Approximation.}

\begin{itemize}
\item
  Extend \(r\) to \([-1,2]\times\Sigma\) by even reflection across \(t=0\) and \(t=1\). The extension is Lipschitz with the same constant.
\item
  Mollify \(g\) and \(r\) chart by chart with the fixed partition of unity, at radius \(<\eta/4\). On \(\mathcal Z_{\eta/2}\) this gives \(g_k\to g\) in \(C^{1,\beta}\) for every \(\beta<1\), with \(\|g_k\|_{C^{1,1}}\le C(\mathfrak L)\), since \(\partial^2(g*\eta_\epsilon)=(\partial^2g)*\eta_\epsilon\) with \(\partial^2g\in L^\infty\) and the partition of unity costs a constant of the atlas.
\item
  Likewise \(r_k^0\to r\) uniformly, with \(\|r_k^0\|_{W^{1,\infty}}\le C(\mathfrak L)\).
\item
  Normalize: \(r_k=r_k^0-\ln\int_{\mathcal Z}e^{r_k^0}d\mathrm{vol}_{g_k}\). The subtracted constant tends to \(0\) and does not change derivatives.
\item
  For \(k\) large, \((g_k,\rho_k)\) satisfies (L) with a list \(\mathfrak L_k\le\mathfrak L'(\mathfrak L)\), with \(\eta_0\) replaced by \(\eta/2\). All constants below depend on \(\mathfrak L'(\mathfrak L)\), hence on \(\mathfrak L\).
\end{itemize}

\textbf{Global hyperbolicity of the approximants.} Let \(\varphi(t)\) be smooth, equal to \(1\) on \([-\eta/8,1+\eta/8]\) and supported in \((-\eta/4,1+\eta/4)\). On \(\mathbb R\times\Sigma\) put \(\bar g_k=\varphi g_k+(1-\varphi)(a\,dt^2-\sigma_*)\), with \(a>0\) fixed. The exterior metric does not depend on the data.

\begin{itemize}
\item
  \emph{The extension is Lorentzian and \(dt\) stays timelike.} A convex combination of two metrics for which \(g(\partial_t,\partial_t)>0\) and \(g\) is negative definite on \(\ker dt\) has the same two properties. Write \(g=\begin{pmatrix}a&b^T\\b&-C\end{pmatrix}\) with \(a>0\) and \(C>0\). The form is then Lorentzian, and \(g^{-1}(dt,dt)=(a+b^TC^{-1}b)^{-1}>0\) by the Schur complement.
\item
  \emph{The levels of \(t\) are Cauchy.} The cones satisfy \(|\dot x|_{\sigma_*}\le C|\dot t|\). A causal curve with \(t\) bounded along it therefore has a limit and can be extended. So every inextendible causal curve meets every level of \(t\).
\item
  \emph{Conclusion.} The levels of \(t\) are Cauchy surfaces, and \((\mathbb R\times\Sigma,\bar g_k)\) is globally hyperbolic with compact Cauchy surfaces. Hence Theorem~\ref{thm:Q1} (for \(D\ge3\)) and Theorem~\ref{thm:D2} (for \(D=2\)), with \(\Sigma_i=\{t=i\}\) and \(\rho_k\) smooth and positive, give smooth classical solutions \(u_k=\tau^*_k\) on \(\mathcal Z\).
\end{itemize}

\subsection{Uniform bounds}

\begin{proposition}[Uniform a priori bound]\label{prop:U} Let \((g,\rho)\) be smooth and satisfy (L) with list \(\mathfrak L\), \(D\ge2\). Let \(u=\tau^*\) be the smooth classical solution on \(\mathcal Z\) given by Theorem~\ref{thm:Q1} (Theorem~\ref{thm:D2} if \(D=2\)), with \(\Sigma_i=\{t=i\}\). Then \(\sup_{\mathcal Z}v\le\Theta(\mathfrak L)\) and \(f=du(X)\in[f_-(\mathfrak L),f_+(\mathfrak L)]\), with \(f_->0\) and \(X=\nabla t/|dt|\).
\end{proposition}

\begin{proof} Let \(\eta=\eta(\mathfrak L)\) be the width of the collar, \(\mathcal B=\mathcal Z_{\eta/8}\) and \(T=(t+\eta/8)/(1+\eta/4)\). Then \(\mathcal Z=\{a_-\le T\le a_+\}\) with the constants \(a_\pm=(\eta/8+\frac12\pm\frac12)/(1+\eta/4)\), so~\eqref{eq:grus} holds with \(\delta_0=\frac12\) (the faces are levels of \(T\)), and, with \(\Omega=\mathcal Z^\circ=\{a_-<T<a_+\}\) and \(\bar\Omega=\mathcal Z\), \((\mathcal B,T,\Omega,\rho,u)\) is in setting (S) for the globally hyperbolic spacetime \((\mathbb R\times\Sigma,\bar g)\) of the paragraph on global hyperbolicity above, since \(\bar g=g\) on \(\mathcal B\) (there \(\varphi=1\)) and the levels of \(t\) are Cauchy surfaces of \(\bar g\); here \(g\) and \(\rho\) stand for the smooth pair of the statement, and \(u\) is the solution of Theorem~\ref{thm:Q1} (Theorem~\ref{thm:D2} if \(D=2\)) for \((\bar g,\rho)\) on \(\mathcal Z\), which depends only on \(g\) there. The ambient data are bounded by \(C(\mathfrak L)\): \(\mathfrak L\) bounds \(g\), \(g^{-1}\) and the derivatives of \(g\) of order \(\le2\) in the fixed atlas, \(T\) is affine in \(t\), \(N^{\pm1}\) is bounded by the two margins, and \(\rho_\pm\), \(\|d\ln\rho\|_\infty\) by \(\|r\|_{W^{1,\infty}}\). Theorem~\ref{thm:GT} gives \(\sup v\le\Theta(\mathfrak L)\). Lemma~\ref{lem:H} then gives \(f\in[f_-,f_+]\): its constants are \(\Theta\), \(C^1\) bounds of \(g\), \(\rho\) and \(X\), the lower bounds of \(\rho\), \(|X|\) and \(\sqrt{q(dt)}\), and \(b_t\) of Proposition~\ref{prop:comp}(b), all \(C(\mathfrak L)\); the coefficient field of the equation for \(z=1/f\) stays inside a divergence and is never differentiated (\cite{GT01}, Theorems~8.17 and~8.25). \end{proof}

The bound is uniform under smoothing because it uses at most two derivatives of the metric and one of the log density. The second derivatives of the metric and of the time function enter the proof of Theorem~\ref{thm:GT} as follows: \(\mathrm{Ric}\) in Corollary~\ref{cor:CC1} (hence in Lemma~\ref{lem:Pg}), in Lemma~\ref{lem:KK} and in Lemma~\ref{lem:largetilt} (through (CC)); \(\mathrm{Rm}\) in the support function~\eqref{eq:support}; \(\partial\Gamma\) in the first variations of Lemma~\ref{lem:Y}; and the second derivatives of \(T\) (through \(\nabla X\) and \(\pi=\mathcal L_Xg\), in the equation for \(z\) and in \(G:\nabla^2T\) of Lemma~\ref{lem:TMH}). All are bounded by the \(C^{1,1}\) norm of \(g\) and the \(C^2\) norm of \(T\). Everything else involves at most first derivatives of \(g\) and of \(r=\ln\rho\).

\subsection{Calibration for metrics with Lipschitz derivatives}

\begin{lemma}[Calibration for a $C^{1,1}$ metric]\label{lem:CalL} Assume setting (L). Let \(u\in C^1(\mathcal Z)\) have \(du\) future timelike, traces \(0\) and \(1\), and \(\operatorname{div}(\rho A_g(du))=0\) in \(\mathcal D'\), that is \(\partial_i(\sqrt{|\det g|}\rho A^i)=0\) in coordinates. Then \(u\) is the unique maximizer of \(\mathcal S_\rho\) on \(\mathcal M_D\). So Proposition~\ref{prop:Cal} and Theorem~\ref{thm:Uniq}(b) hold in (L). Without assuming that such a $u$ exists, (L) has at most one maximizer, by Lemma~\ref{lem:relabel}.
\end{lemma}

\begin{proof} The three ingredients of the proof of Proposition~\ref{prop:Cal} hold under these hypotheses.

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
    \item
    \emph{Lemma~\ref{lem:BV}(a).} Local \(BV\) follows from constant timelike vectors in charts, which uses only continuity of \(g\). The global bound comes from slicing along \(\partial_t\) in the product coordinates. Each \(s\mapsto\sigma(s,y)\) is non-decreasing because \(\partial_t\) is timelike, and \(|p|_h\le Cp(\partial_t)\) for future causal \(p\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
    \item
    \emph{Gauss--Green (Lemma~\ref{lem:trace}).} Use Anzellotti's formula (Th. 1.9 and Prop. 2.3 in~\cite{Anz83}) for the continuous field \(Y_k=\sqrt{|\det g|}\varphi_k\rho A_g(du)\) on half-balls. Its Euclidean divergence \(\sqrt{|\det g|}\rho\,d\varphi_k(A_g(du))\) is continuous.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
    \item
    \emph{The pointwise inequality.} \eqref{eq:ptdual}, which is \cite[Lemma~5.8]{ArtA}, is algebraic at each point. Equality forces the absolutely continuous gradient, and strict temporality excludes a singular part.\qedhere
\end{enumerate}
\end{itemize}
\end{proof}

For measurable densities on a smooth metric with a continuous calibrating field, see Lemma~\ref{lem:CalRough}. The last step of the proof of Theorem~\ref{thm:L} uses Lemma~\ref{lem:CalL}.

\subsection{Sobolev and H\"older regularity}

\begin{theorem}[Lipschitz data]\label{thm:L} Assume setting (L), \(D\ge2\). Then \(\mathcal S_\rho\) has a unique maximizer \(\tau^*\) on \(\mathcal M_D\), and:

\begin{itemize}
\item
  \(\tau^*\in W^{2,s}(\mathcal Z)\) for every \(s<\infty\), with \(\|\tau^*\|_{W^{2,s}}\le C(\mathfrak L,s)\); hence \(\tau^*\in C^{1,\alpha}(\mathcal Z)\) for every \(\alpha<1\);
\item
  \(d\tau^*\) takes values in the compact subset \(\mathcal K_g=\{p\text{ future},\ q_g(p)\ge c(\mathfrak L),\ |p|\le C(\mathfrak L)\}\) of the open future cone bundle of \(g\);
\item
  \(\tau^*\) solves \(\operatorname{div}(\rho A(d\tau^*))=0\) in \(\mathcal D'\), and almost everywhere in non-divergence form.
\end{itemize}
\end{theorem}

\begin{proof}
We first keep the gradients of the smooth solutions in a common compact part of the timelike cone. This gives uniform elliptic estimates, through step~6. We then pass to the limit in the equation, and identify the maximizer by calibration.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{Approximants.} Take the approximants \((g_k,\rho_k)\) of Section~\ref{sec:Lset} and the solutions \(u_k=\tau^*_k\) of Theorem~\ref{thm:Q1} (Theorem~\ref{thm:D2} if \(D=2\)).
\item
  \emph{Compactness of the gradients.} By Proposition~\ref{prop:U}, \(c_k=f_k/v_k\ge f_-/\Theta\) and \(|du_k|_{h_k}\le\sqrt2f_+\). So the pairs \((g_k(x),du_k(x))\) lie in a fixed compact set \(\hat{\mathcal K}\) of pairs (metric, future timelike covector) with a uniform margin. Since \(g_k\to g\) uniformly, a limit covector lies in the compact \(\mathcal K_g\) of the open cone of \(g\).
\item
  \emph{Elliptic form.} In coordinates the equation is \(\partial_i\mathcal A^i_k(x,du_k)=0\), with \(\mathcal A^i_k(x,p)=\sqrt{|\det g_k|}\rho_kg_k^{ij}p_j/q_k(p)\). Then \[\partial_{p_j}\mathcal A^i_k=-\sqrt{|\det g_k|}\rho_k\,G_p^{ij}/q_k(p)\] is negative definite. Expand and change sign: \(a^{ij}_k(x,p)=-\partial_{p_j}\mathcal A^i_k\) and \(b_k(x,p)=-\partial_{x^i}\mathcal A^i_k\) (contracted), so that \(a^{ij}_k(x,Du_k)D_{ij}u_k+b_k(x,Du_k)=0\).
\item
  \emph{Extension.} The equation is already uniformly elliptic on the gradients of our solutions. We extend the coefficients so that the estimates can be applied without restricting the gradient argument to this compact set; the equation satisfied by each approximant does not change. On the admissible gradients \(\{(x,p):(g_k(x),p)\in\hat{\mathcal K}\}\), \(q_k(p)\ge m\) and \(|p|<R\), with \(m>0\) and \(R\) depending only on \(\mathfrak L\). Fix \(k_0\) such that \(|q_k(p)-q_{k_0}(p)|\le m/8\) for \(|p|\le2R\) and \(k\ge k_0\), and let \(\chi(x,p)\) be the product, on the future cone, of a smooth cut-off of \(q_{k_0}(p)/m\), rising from \(0\) to \(1\) between \(\frac12\) and \(\frac34\), and of a smooth cut-off of \(|p|^2/R^2\), falling from \(1\) to \(0\) between \(1\) and \(4\), extended by \(0\) outside the future cone of \(g_{k_0}\). Then \(0\le\chi\le1\) and, for all \(k\ge k_0\), \(\chi=1\) near the admissible gradients, \(q_k\ge3m/8\) on the support of \(\chi\), and \(D\chi\) is bounded by \(C(\mathfrak L)\), since it involves only first derivatives of \(g_{k_0}\). Put \(a_{\mathrm{ext}}=\chi a_k+(1-\chi)I\) and \(b_{\mathrm{ext}}=\chi b_k\).

  \begin{itemize}
    \item
    \(a_{\mathrm{ext}}\) is uniformly elliptic, being a convex combination of positive matrices on the support of \(\chi\).
  \item
    \(u_k\) still solves the extended equation.
  \item
    The structure quantities of~\cite[(13.26)]{GT01} involve \(|D_xa|\), \(|D_pa|\) and \(|b|\) on a compact set of \((x,p)\). Since \(Da_{\mathrm{ext}}=\chi\,Da_k+(a_k-I)D\chi\), they are bounded by first-order bounds on \(g_k\), \(\rho_k\) and \(g_{k_0}\), by the two fixed cut-off profiles and by the margins \(m\), \(R\), hence by \(C(\mathfrak L)\). No derivative of \(b\) and no second derivative of \(\rho\) is needed.
  \end{itemize}
\item
  \emph{\(C^{1,\beta}\).}~\cite[Theorem~13.7]{GT01}, with the boundary localization (13.41) at the flat faces with constant data, gives \(\|u_k\|_{C^{1,\beta}}\le C(\mathfrak L)\) for some \(\beta>0\).
\item
  \emph{\(W^{2,s}\).} \(a_k(x):=a_{\mathrm{ext}}(x,Du_k(x))\) is uniformly elliptic and uniformly \(C^\beta\), and \(F_k:=-b_{\mathrm{ext}}(x,Du_k)\), so that \(a_k:D^2u_k=F_k\), has \(\|F_k\|_\infty\le C(\mathfrak L)\). Apply~\cite[Theorem~9.13]{GT01}, which is local up to a \(C^{1,1}\) boundary portion, \(1<s<\infty\), to \(u_k-i\) near the face \(\Sigma_i\), and~\cite[Theorem~9.11]{GT01} in interior charts. Sum over a finite shrunken cover. With \(0\le u_k\le1\) this gives \(\|u_k\|_{W^{2,s}}\le C(\mathfrak L,s)\). The case \(s=1\) follows by inclusion.
\item
  \emph{Limit.} Extract diagonally over integer \(s\): \(u_k\to u\) in \(C^{1,\alpha}\) for every \(\alpha<1\) (take \(s>D/(1-\alpha)\)), and weakly in \(W^{2,s}\). The margin of step 2 gives \(\sqrt{|\det g_k|}\rho_kA_{g_k}(du_k)\to\sqrt{|\det g|}\rho A_g(du)\) uniformly. So the equation passes to the limit in \(\mathcal D'\), with \(du(x)\in\mathcal K_g\) for every \(x\) and traces \(0,1\).
\item
  \emph{Non-divergence form.} The non-divergence form holds a.e., by the Sobolev chain rule applied to the limit flux (\(g,\rho\) Lipschitz, \(du\in W^{1,s}\), \(du\) away from the null cone).
\item
  \emph{Identification.} By Lemma~\ref{lem:CalL}, \(u\) is the unique maximizer. Hence \(\tau^*\) exists, equals \(u\), and the whole sequence converges.\qedhere
\end{enumerate}
\end{proof}

\emph{Scope.} Theorem~\ref{thm:L} is stated in setting (L), on a given product cylinder with \(\partial_t\) and \(dt\) timelike. Corollary~\ref{cor:LG} below shows that every region between two smooth compact spacelike Cauchy hypersurfaces \(\Sigma_0,\Sigma_1\) with \(\Sigma_1\subset I^+(\Sigma_0)\) of a \(C^{1,1}\) spacetime is such a cylinder (compactness and strict order are needed: two hyperplanes of Minkowski space bound no such cylinder).

\begin{corollary}[Higher regularity]\label{cor:Lhigher}
Assume setting (L), and let \(k\ge1\) and \(\alpha\in(0,1)\). If \(\ln\rho\in C^{k,\alpha}(\mathcal Z)\) and \(g\in C^{k,\alpha}(\mathcal Z_{\eta_0})\) (for \(k=1\), \(g\in C^{1,1}\) as in (L)), then \(\tau^*\in C^{k+1,\alpha}(\mathcal Z)\), with a norm bounded in terms of \(\mathfrak L\), \(k\), \(\alpha\) and the \(C^{k,\alpha}\) norms of \(g\) and \(\ln\rho\). This is sharp in \(\rho\): on a flat cylinder with \(\rho=\rho(t)\), \(\tau^*(t)=\int_0^t\rho/\int_0^1\rho\), which is exactly one derivative smoother than \(\ln\rho\).
\end{corollary}

\begin{proof}
Run the proof of Theorem~\ref{thm:L} with approximants \((g_n,\rho_n)\) that keep the higher norms: extend \(\ln\rho\) to a \(C^{k,\alpha}\) function on \(\mathcal Z_{\eta_0}\) by a higher-order reflection across the faces, instead of the even reflection (near \(t=0\), \(r(t,y)=\sum_{l=1}^{k+1}c_l\,r(-t/l,y)\) for \(t<0\), with \(\sum_lc_l(-1/l)^m=1\) for \(0\le m\le k\), a Vandermonde system, so that all derivatives of order \(\le k\) match across the face; likewise at \(t=1\)), and mollify as in Section~\ref{sec:Lset}; then \(\|g_n\|_{C^{k,\alpha}}\) and \(\|\ln\rho_n\|_{C^{k,\alpha}}\) are bounded. By step~6 of the proof of Theorem~\ref{thm:L}, \(\|u_n\|_{W^{2,s}}\le C(\mathfrak L,s)\) for every \(s<\infty\); with \(s>D/(1-\alpha)\), Sobolev embedding bounds \(u_n\) in \(C^{1,\alpha}(\mathcal Z)\), and by step~2 of that proof the pairs \((g_n,du_n)\) lie in a compact set \(\hat{\mathcal K}\) of (metric, covector) pairs with a uniform timelike margin. Divide the non-divergence form of its step~3 by the positive factor \(\sqrt{|\det g_n|}\,\rho_n\): it reads \(a_n(x,Du_n):D^2u_n=-b_n(x,Du_n)\), where \(a_n\) depends smoothly on \((g_n,Du_n)\in\hat{\mathcal K}\), and \(b_n\) on \(g_n\), \(\partial g_n\), \(\partial\ln\rho_n\) and \(Du_n\). For \(k=1\) both are bounded in \(C^\alpha(\mathcal Z)\); the interior Schauder estimate (\cite{GT01}, Theorem~6.2) and the local estimate at a flat boundary portion with constant Dirichlet data (\cite{GT01}, Lemma~6.4 and Corollary~6.7, applied to \(u_n-j\) near \(\{t=j\}\)) bound \(u_n\) in \(C^{2,\alpha}(\mathcal Z)\). Induction: if \(u_n\) is bounded in \(C^{m+1,\alpha}\) with \(1\le m<k\), then \(a_n(x,Du_n)\) and \(b_n(x,Du_n)\) are bounded in \(C^{m,\alpha}\). In the interior, differentiate the equation and apply the interior estimate. Near a face, a tangential derivative \(v=\partial_\ell u_n\) vanishes on the face and solves \(a_n:D^2v=-\partial_\ell\bigl(b_n(x,Du_n)\bigr)-\partial_\ell\bigl(a_n(x,Du_n)\bigr):D^2u_n\), whose right-hand side is bounded in \(C^{m-1,\alpha}\); the estimate of order \(m-1\) (the induction hypothesis, for linear equations with \(C^{m-1,\alpha}\) coefficients) bounds \(v\) in \(C^{m+1,\alpha}\) on a slightly smaller half-ball, and the remaining derivative \(\partial_t^{m+2}u_n\) is recovered from \(\partial_{tt}u_n=-\bigl(b_n+\sum_{(i,j)\ne(t,t)}a_n^{ij}\partial_{ij}u_n\bigr)/a_n^{tt}\), \(a_n^{tt}\ge\lambda>0\). This is the argument of the proof of~\cite{GT01}, Theorem~6.19, written with constants on shrinking half-balls; it bounds \(u_n\) in \(C^{m+2,\alpha}(\mathcal Z)\). A uniform \(C^{k+1,\alpha}\) bound passes to the limit \(u=\tau^*\) of step~7 (convergence in \(C^{k+1,\alpha'}\), \(\alpha'<\alpha\), and lower semicontinuity of the H\"older quotients). For the example, \(u=u(t)\) solves \(\partial_t(\rho/u_t)=0\), so \(u_t=\rho/\int_0^1\rho\), and Lemma~\ref{lem:CalL} identifies it with \(\tau^*\); with \(\ln\rho=|t-\frac12|^{k+\alpha}+{\mathrm{const}}\), \(\tau^*\in C^{k+1,\alpha}\) but \(\tau^*\notin C^{k+1,\beta}\) for \(\beta>\alpha\).
\end{proof}

\subsection{The gradient modulus up to the faces}

\begin{theorem}[Modulus of the gradient up to the faces]\label{thm:M} Assume setting (L). There are a constant \(C=C(\mathfrak L)\) and a \(\delta'>0\), bounded below in terms of the atlas and \(\mathfrak L\), such that any two points \(x,y\in\mathcal Z\) with \(d_h(x,y)\le\delta'\) lie in a common Euclidean ball, contained with its closure in one chart \((t,\zeta)\) of the product atlas, and in the coordinates of this chart
\[|\partial\tau^*(x)-\partial\tau^*(y)|\le C\,d\log(e/d),\qquad d=|x-y|\]
(the right-hand side being \(0\) for \(d=0\)).
\end{theorem}

Pairs with \(d_h(x,y)\ge\delta'\) are covered by \(|d\tau^*|\le C\). The bound is stated in balls because it cannot hold in the charts of an arbitrary atlas: in a chart that wraps around, such as a slit annulus, two points with close coordinates on either side of the slit can be far apart on the manifold.

\begin{proof} \emph{Idea.} We freeze the operator at one of the two points. The bounded part of the source costs order $d$ on each intermediate dyadic annulus, which gives the logarithm. In the other part, the oscillation of the coefficients supplies a positive power of the radius; with the $W^{2,s}$ estimate, the sum of those contributions is $O(d)$. At a face we reduce the frozen operator to the Laplacian before reflecting, so that this last gain survives.

\emph{Balls of two sizes.} We find a radius \(\delta\in(0,\frac18)\), finitely many points \(x_i\in\mathcal Z\) and radii \(\delta_i\in\{\delta,\delta/16\}\), with \(\delta\) bounded below in terms of the atlas and \(\mathfrak L\), such that \(\mathcal Z\subset\bigcup_iB(x_i,\delta_i)\), and each \(B(x_i,4\delta_i)\) is a Euclidean ball of one chart \((t,\zeta)\) of the product atlas, contained with its closure in that chart, and either centered on a face \(\{t=j\}\), \(j\in\{0,1\}\), with \(\delta_i=\delta\) (boundary balls), or contained in \(\mathcal Z^\circ\), with \(\delta_i=\delta/16\) (interior balls). We then prove the bound for \(x,y\in B(x_i,2\delta_i)\cap\mathcal Z\). This gives the theorem, with \(\delta'\) a Lebesgue number of the cover for the distance \(d_h\), since the chart distance is comparable to \(d_h\): two points with \(d_h(x,y)\le\delta'\) lie in a common \(B(x_i,2\delta_i)\).

\emph{The cover.} Cover \(\Sigma\) by finitely many relatively compact subcharts \(U'_k\Subset U_k\) of the spatial charts of the atlas, and let \(m>0\) be the minimum, over \(k\), of the Euclidean distance (in the coordinates of \(U_k\)) between the image of \(\overline{U'_k}\) and the complement of the image of \(U_k\). Choose \(\delta>0\) with \(8\delta<\min(m,\text{width of the collar},1)\); then for every \(x\in\mathcal Z\) with \(y(x)\in U'_k\), every ball of radius \(4\delta\) around a point within \(\delta/2\) of \(x\) lies in \((-\eta_0,1+\eta_0)\times U_k\), where the metric is defined; the balls are taken there and then intersected with \(\mathcal Z\), so that a ball centered on a face gives a half-ball. Boundary balls \(B(x_i,\delta)\) with centers on the faces, chosen \(\delta/2\)-dense in each face, cover the layers \(\{t\le\delta/2\}\) and \(\{t\ge1-\delta/2\}\); interior balls \(B(x_i,\delta/16)\) with centers in \(\{\delta/2\le t\le1-\delta/2\}\) cover the rest, and \(B(x_i,\delta/4)\subset\mathcal Z^\circ\) since \(\delta/4<\delta/2\). By compactness finitely many suffice. (A single radius cannot work: an interior ball \(B(x_i,4\delta)\subset\mathcal Z^\circ\) has \(t_i\ge4\delta\), so the level \(\{t=2\delta\}\) would meet no ball \(B(x_i,\delta)\).)

Fix \(i\), and let \(x_0,y\in B(x_i,2\delta_i)\cap\mathcal Z\) with \(|y-x_0|=d\le\delta_i\). We first treat interior balls, then boundary balls.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{The equation.} By Theorem~\ref{thm:L}, \(u=\tau^*\in W^{2,s}\) for all \(s<\infty\). A.e., \(a^{ij}(x)\partial_{ij}u=F\), with \(a^{ij}(x)=a^{ij}(x,du(x))\) in the sign convention of Theorem~\ref{thm:L} step 3. The coefficients \(a^{ij}\) are uniformly elliptic and belong to \(C^\beta\) for every \(\beta<1\): they are Lipschitz in \(x\) through \(g,\rho\), and \(C^\beta\) through \(du\). Also \(F\in L^\infty\).
\item
  \emph{Freezing.} Take a cut-off \(\eta\in C^\infty_c(B(x_0,2\delta_i))\) with \(\eta=1\) on \(B(x_0,\delta_i)\), and put \(w=\eta u\in W^{2,s}\), which has compact support. With \(A_0=a(x_0)\), \[A_0^{ij}\partial_{ij}w=\underbrace{\eta F+2a(D\eta,Du)+u\,a:D^2\eta}_{=:f_1\in L^\infty}+\underbrace{(A_0-a(x))^{ij}\partial_{ij}w}_{=:f_2}.\] Then \(w=\Gamma_{A_0}*(f_1+f_2)\), where \(\Gamma_{A_0}\) is the fundamental solution of the constant-coefficient operator; a linear change of variables reduces it to the Laplacian. In dimension two the additive constant of the logarithm is harmless.
\item
  \emph{The bounded part.} For \(f_1\in L^\infty\), the gradient of the potential has modulus \(C\|f_1\|_\infty d\log(e/d)\). Split at \(|z-x_0|=2d\): outside, \(|\nabla\Gamma(y-z)-\nabla\Gamma(x_0-z)|\le Cd|z-x_0|^{-D}\), and the integral over \(2d\le|z-x_0|\le C\delta_i\) is \(\le Cd\log(e/d)\); inside, the singularities are integrable and contribute \(\le C\|f_1\|_\infty d\).
\item
  \emph{The oscillation part.} \(|f_2(z)|\le C|z-x_0|^\beta|D^2w(z)|\). Fix \(\beta=\frac12\) and \(s=4D>D/\beta\).

  \begin{itemize}
    \item
    On \(B_{2d}(x_0)\): \(\int|z-y|^{1-D}|z-x_0|^\beta|D^2w|\le Cd^\beta\|D^2w\|_s\||\cdot|^{1-D}\|_{L^{s'}(B_{3d})}=Cd^{1+\beta-D/s}\le Cd\). The same bound holds at \(x_0\).
  \item
    Off \(B_{2d}(x_0)\): \(Cd\int|z-x_0|^{\beta-D}|D^2w|\le Cd\|D^2w\|_s\||z|^{\beta-D}\|_{L^{s'}(B_{C\delta_i})}\) (the support of \(w\) lies in \(B(x_0,C\delta_i)\)), which is finite since \((D-\beta)s'<D\).
  \end{itemize}
\item
  \emph{Conclusion.} \(|\nabla w(y)-\nabla w(x_0)|\le C(d\log(e/d)+d)\), and \(w=u\) on \(B(x_0,\delta_i)\). Pairs with \(\delta_i<d\le4\delta_i\) inside \(B(x_i,2\delta_i)\) are covered by the uniform gradient bound.
\item
  \emph{Boundary balls.} Let \(B(x_i,4\delta)\) be centered on the face \(\{t=j\}\) (here \(\delta_i=\delta\)); since \(\delta<\frac18\) it does not meet the other face. Put \(w=\eta\,(u-j)\) with \(\eta\) as in step 2, and \(u\) replaced by \(u-j\) in \(f_1\); then \(w\in W^{2,s}(\mathcal Z)\) by Theorem~\ref{thm:L}, \(w=0\) on the face, and \(w\) vanishes near the rest of the boundary of \(B(x_0,2\delta)\cap\mathcal Z\). Let \(P\) be a linear map with \(PA_0P^{\mathsf T}=I\); in the coordinates \(x'=Px\) the operator \(A_0^{ij}\partial_{ij}\) is the Laplacian, \(\mathcal Z\) becomes a half-space \(H\) near \(x_0'\), with boundary hyperplane \(\Pi\), and \(|P|,|P^{-1}|\le C(\mathfrak L)\) by the uniform ellipticity. Let \(R\) be the Euclidean reflection across \(\Pi\) and \(\tilde w=w\) on \(H\), \(\tilde w=-w\circ R\) on \(RH\). Since \(w\) vanishes on \(\Pi\), so do its tangential derivatives, and the odd extensions of the tangential first derivatives and the even extension of the normal derivative lie in \(W^{1,s}\): \(\tilde w\in W^{2,s}(\mathbb R^D)\), with support in \(B(x_0',C\delta)\) (the reflection fixes the image of the center \(x_i\), which lies on \(\Pi\)) and \(\|D^2\tilde w\|_{L^s(\mathbb R^D)}=2^{1/s}\|D^2w\|_{L^s(H)}\), norms in the coordinates \(x'\). Since \(R\) is an isometry, \(\Delta\tilde w=\tilde f\), where \(\tilde f\) is the odd extension of \(f_1+f_2\). The bounded part is unchanged: \(\|\tilde f_1\|_\infty=\|f_1\|_\infty\). For the oscillation part, if \(z\in RH\) then \(Rz\in H\) and \(|Rz-x_0'|\le|z-x_0'|\), since \(x_0'\in\bar H\); so \(|\tilde f_2(z)|\le C|z-x_0'|^\beta|D^2\tilde w(z)|\) on all of \(\mathbb R^D\). Steps 3--5 apply to \(\tilde w=\Gamma*\tilde f\) word for word, and give the bound for \(x_0,y\), since \(\tilde w=u-j\) on \(B(x_0,\delta)\cap\mathcal Z\) and \(P\) changes distances by bounded factors (for \(d'\asymp d\) small, \(d'\log(e/d')\le Cd\log(e/d)\)).\qedhere
\end{enumerate}
\end{proof}

\begin{corollary}[Lipschitz data on any region]\label{cor:LG}
Let \((M,g)\) be a spacetime with \(g\in C^{1,1}_{\mathrm{loc}}\), \(\Sigma_0,\Sigma_1\) smooth compact spacelike Cauchy hypersurfaces with \(\Sigma_1\subset I^+(\Sigma_0)\), \(\cR\) the closed region between them, and \(\rho=e^r\) with \(r\) Lipschitz on \(\cR\). Then there are a smooth function \(T\) near \(\cR\), with \(T=0\) on \(\Sigma_0\), \(T=1\) on \(\Sigma_1\) and \(dT\) future timelike, and a smooth future timelike field \(V\) with \(dT(V)=1\), whose flow identifies a neighborhood of \(\cR\) with \(\mathcal Z_{\eta_0}=[-\eta_0,1+\eta_0]\times\Sigma_0\) and \(\cR\) with \(\mathcal Z\). In these coordinates setting (L) holds, so Theorems~\ref{thm:L} and~\ref{thm:M} apply to \(\tau^*\) on \(\cR\); Corollary~\ref{cor:Lhigher} applies when, in addition, \(g\in C^{k,\alpha}\) near \(\cR\) and \(r\in C^{k,\alpha}(\cR)\). (Without these, \(\tau^*\) need not be \(C^2\): on a flat cylinder, \(\rho\propto1+|t-\frac12|\) gives \(\partial_t\tau^*\propto1+|t-\frac12|\).)
\end{corollary}

\begin{proof}
We use two smooth metrics with cones wider than those of \(g\). The first provides a global time coordinate and a compact region to work in. Inside that region we choose a second one, close enough to \(g\) to keep both prescribed faces spacelike; a time function adapted to it is also a time function for \(g\).

\emph{A wider smooth metric.} Since \(\Sigma_0\) is a Cauchy hypersurface, \((M,g)\) is globally hyperbolic in the sense of continuous metrics (S\"amann~\cite{Sam16}, Theorem~5.7), and there is a smooth globally hyperbolic metric \(g'\) whose cones are strictly wider than those of \(g\) (\cite{Sam16}, Theorem~4.5). A smooth Cauchy temporal function \(T'\) of \(g'\) (\cite{BeSa05}, Theorem~1.1) has \(g\)-timelike differential and \(g\)-Cauchy levels, since every \(g\)-causal curve is \(g'\)-timelike (\cite{Sam16}, end of \S5; Cauchy is meant in the sense of~\cite{Sam16}, Definition~5.1: met exactly once by every inextendible causal curve). Let \(W\) be a smooth future \(g\)-timelike field on \(M\) (a smoothing of a continuous one), made complete by multiplying it by a positive function. Each orbit of \(W\) is an inextendible \(g\)-timelike curve, so it meets \(\Sigma_0\) and each level of \(T'\) exactly once, and \(dT'(W)>0\); the flow therefore identifies each level of \(T'\) with \(\Sigma_0\), which is compact, and \(\{c_0\le T'\le c_1\}\) with \([c_0,c_1]\times\Sigma_0\). Choose \(c_0<\min_{\Sigma_0\cup\Sigma_1}T'\) and \(c_1>\max_{\Sigma_0\cup\Sigma_1}T'\), and let \(M'=\{c_0<T'<c_1\}\): its closure is compact, and \(\cR\subset M'\), since along each orbit \(\cR\) is the segment between its points on \(\Sigma_0\) and \(\Sigma_1\).

\emph{An intermediate smooth metric.} By Chru\'sciel--Grant~\cite{CG12}, Proposition~1.2, there are smooth metrics \(\hat g\) with cones strictly wider than those of \(g\) and arbitrarily close to \(g\) uniformly on \(\bar M'\). Take \(\hat g\) so close that its cones are strictly narrower than those of \(g'\) on \(\bar M'\) and that \(\Sigma_0,\Sigma_1\) are \(\hat g\)-spacelike. Then \(T'\) is a Cauchy temporal function of \((M',\hat g)\): an inextendible \(\hat g\)-causal curve of \(M'\) is \(g'\)-timelike and can be parametrized by \(T'\). It has no end point at an interior time: on \([c_0,c_1]\times\Sigma_0\) its velocity, normalized by \(dT'=1\), is bounded by compactness, so it would have a limit there and could be extended in \(M'\). So \(T'\) runs over \((c_0,c_1)\) along it. Hence \((M',\hat g)\) is globally hyperbolic. In the coordinates \((T',y)\in(c_0,c_1)\times\Sigma_0\) given by the orbits of \(W\), each \(\Sigma_i\) is a smooth graph \(\{T'=a_i(y)\}\), with \(c_0<a_i<c_1\). Such a graph is \(\hat g\)-Cauchy in \(M'\). Let \(\gamma\) be an inextendible \(\hat g\)-causal curve of \(M'\), parametrized by \(T'\) (which increases strictly along it), so that it is locally Lipschitz and \(T'\) runs over \((c_0,c_1)\). Put \(F_i=T'-a_i(y)\). Along \(\gamma\), \(T'-\max a_i\le F_i\le T'-\min a_i\), so \(F_i\circ\gamma<0\) near \(T'=c_0\) and \(>0\) near \(T'=c_1\). The differential \(dF_i\) is the conormal of the \(\hat g\)-spacelike graph, positive on \(W\), hence future \(\hat g\)-timelike on the graph and, by openness, on a neighborhood \(N_i\) of it. On every interval where \(\gamma\) stays in \(N_i\), \(F_i\circ\gamma\) is absolutely continuous with derivative \(dF_i(\dot\gamma)>0\) a.e., hence strictly increasing. So the zeros of \(F_i\circ\gamma\) are isolated, and at each of them the sign changes from \(-\) to \(+\); two consecutive zeros would force a change from \(+\) to \(-\) in between. So \(\gamma\) meets \(\Sigma_i\) exactly once. (The derivative need not exist at the zero itself: a causal curve may have a corner there.)

\emph{The time function.} Lemma~\ref{lem:Tadapt}, applied in \((M',\hat g)\), gives a smooth \(T\) near \(\cR\) with \(T=0\) on \(\Sigma_0\), \(T=1\) on \(\Sigma_1\) and \(dT\) \(\hat g\)-timelike on \(\cR\), hence on a neighborhood. A covector that is positive on the \(\hat g\)-causal cone is positive on the narrower \(g\)-causal cone, so \(dT\) is \(g\)-timelike. Put \(V=W/dT(W)\), which is smooth, \(g\)-timelike and satisfies \(dT(V)=1\). As in Lemma~\ref{lem:Tadapt}(b), the flow of \(V\) from \(\Sigma_0\) is a diffeomorphism from \([0,1]\times\Sigma_0\) onto \(\cR\) with \(T\) as first coordinate, and by compactness it extends to \([-\eta_0,1+\eta_0]\times\Sigma_0\) for some \(\eta_0>0\).

\emph{Setting (L).} In these coordinates the pulled-back metric is \(C^{1,1}\), \(\partial_t=V\) and \(dt=dT\) are future timelike, the faces are \(\{t=0\}\) and \(\{t=1\}\), and \(r\) is Lipschitz; after normalizing \(\rho\) this is setting (L). If \(g\in C^{k,\alpha}\), so is the pulled-back metric, since the coordinates are smooth.
\end{proof}

\subsection{Optimality of the modulus}\label{sec:Oopt}

\begin{proposition}[The modulus is attained]\label{prop:O} On the flat cylinder \([0,1]\times\mathbb T^{D-1}\), \(g=dt^2-|dx|^2\), \(D\ge2\), there are \(\varepsilon_0>0\) and \(r_1>0\) such that for \(0<\varepsilon\le\varepsilon_0\) there is a density \(\rho\) with \(\ln\rho\in W^{1,\infty}\) and:

\begin{itemize}
\item
  \(\rho\) is smooth off \(\mathcal S=\{x_1=0,\ t\ge\frac12\}\), which is a segment for \(D=2\) and a segment times \(\mathbb T^{D-2}\) for \(D\ge3\);
\item
  \(\tau^*\in W^{2,s}\) for all \(s<\infty\), but \(d\tau^*\) is not Lipschitz. On the axis, for \(|s|\le r_1\), \(\partial_t\tau^*(\frac12+s,0)-1=\varepsilon(2s\log|s|+s)\), where \(s\log|s|\) is given its continuous value \(0\) at \(s=0\); here \(x_1=0\) is taken modulo the period.
\end{itemize}
\end{proposition}

So the uniform modulus \(d\log(e/d)\) of Theorem~\ref{thm:M} on the closed cylinder is attained, by pairs of interior points on the axis, and cannot be improved. The proof is in Appendix~\ref{sec:appmodulus}; the next proposition gives an example on a face.

\begin{proposition}[The modulus is attained on a face]\label{prop:Of} On the flat cylinder of Proposition~\ref{prop:O}, there are $r_1>0$ and $\varepsilon_0>0$ such that for $0<\varepsilon\le\varepsilon_0$ there is a density $\rho$ with $\ln\rho\in W^{1,\infty}$ and, for $|x_1|\le r_1$,
\[
\partial_t\tau^*(0,x)=1+\varepsilon\,x_1\bigl(\log|x_1|-\tfrac23\bigr),\qquad D_x\tau^*(0,x)=0
\]
\textup{(}with value $1$ at $x_1=0$\textup{)}. Moreover $\ln\rho$ is $C^1$ off the set $\{t=0,\ x_1=0\}$.
\end{proposition}

So the normal derivative $\partial_t\tau^*=\sqrt{q(d\tau^*)}$, evaluated along a face, already has the modulus $d\log(1/d)$ exactly, and Theorem~\ref{thm:M} cannot be improved on the face either. The idea is the same as for Proposition~\ref{prop:O}: prescribe the solution, then recover the density by transport along characteristics. The perturbation must now vanish on the face and have normal derivative $x\log|x|$ there. Here $x$ stands for $x_1$ and $R^2=t^2+x^2$, with the origin on the face. The first choice, $tx\log R$, has Laplacian $4tx/R^2$, whose $x$-derivative is $4/t$ on the axis. The characteristic issued from $(0,y)$ stays within $C(|y|+\varepsilon t^2\ln(e/t))$ of the axis, so for $K|y|\le t$, with $K$ fixed and $t$ small, it runs where this derivative is $\ge c/t$: the derivative is not integrable along the characteristic issued from the origin, and its integrals along the neighboring ones are not uniformly bounded. A correction, homogeneous of degree~$2$, removes the obstruction. The proof is also in Appendix~\ref{sec:appmodulus}.

\subsection{Obstructions for rougher densities}\label{sec:rough}

Theorem~\ref{thm:Q1} is global and uses smooth data. We record what fails for local solutions and for rougher densities. An interior estimate that assumes one moment of the tilt is proved in Appendix~\ref{sec:appmoment}.

\begin{proposition}[Limits of tilt and gradient bounds]\label{prop:rough}
(a) \emph{No interior tilt bound from oscillation and geometry alone.} In Minkowski space with $\rho=1$, for $0<\epsilon<1$ let
\[\tilde u_\epsilon=\frac12+\frac{t+(1-\epsilon)x_1}{2\sqrt{1+(1-\epsilon)^2}} .\]
It solves the equation on the unit Euclidean ball $B$ of the chart, and its oscillation on $B$ is exactly $1$, but $v=\cosh\theta=(2\epsilon-\epsilon^2)^{-1/2}\to\infty$ as $\epsilon\to0$, for the tilt with respect to $\partial_t$.

(b) \emph{No $C^1$ regularity for bounded densities.} On the flat cylinder $[0,1]\times\mathbb T^{D-1}$ (torus of volume $|\mathbb T|$) let $\rho=\rho(t)$ be measurable with $0<m\le\rho\le M_0$ and $|\mathbb T|\int_0^1\rho\,dt=1$. Then $\tau^*(t)=\int_0^t\rho/\int_0^1\rho$. If $\rho$ jumps, $\tau^*\in W^{1,\infty}\setminus C^1$. For $0<\alpha<1$, $\rho(t)=c\,(1+|t-\frac12|^\alpha)$ gives $\tau^*\in C^{1,\alpha}\setminus C^{1,\beta}$ for every $\beta>\alpha$.

(c) \emph{No Lipschitz bound for bounded densities in general.} There are a flat cylinder $[-1,1]\times\mathbb T^1$, a measurable density $\rho$ with $0<m\le\rho\le M$, continuous off one interior point and discontinuous there, and its maximizer $\tau^*$, such that $\tau^*\notin W^{1,\infty}_{\mathrm{loc}}$: near that point $|d\tau^*|_{\mathrm{eucl}}\asymp r^{-d}$ for some $0<d<1$, while the tilt stays bounded. Taking products with flat tori gives, in every dimension $D\ge2$, a non-locally-Lipschitz maximizer with bounded tilt and a density bounded above and below; in this product the singular set is a flat subtorus of codimension two.
\end{proposition}

By (a), an interior tilt bound for general classical local solutions must use more: a moment (Proposition~\ref{prop:interior}, for $D\ge3$), or data on two spacelike faces as in Theorem~\ref{thm:Q1}. On a flat slab over a torus, the functions $\tilde u_\epsilon$ are not restrictions of global maximizers with comparable data. Indeed, let $\tau^*$ be such a maximizer, equal to $\tilde u_\epsilon$ on $B$, for a smooth positive normalized density equal to a constant $\rho_0$ on $B$. The total flux of $\rho A(d\tau^*)$ is $1$ (Lemma~\ref{lem:cu5-1}), and its integral curves cross $\{t=0\}$ at most once. The part of the flux through $\{t=0\}\cap B$ is $\rho_0\,dt(A(d\tilde u_\epsilon))=2\rho_0\sqrt{1+(1-\epsilon)^2}/(2\epsilon-\epsilon^2)$ times the volume of the unit ball of $\mathbb R^{D-1}$. So $\rho_0=O(\epsilon)$. By (b), Lipschitz is the best one can say within the class of time-dependent densities (\cite{ArtA}, p.~63, already notes that a H\"older time density can prevent $C^2$ regularity). Part (c) is a Lorentzian, nonlinear and variational analogue of Meyers' example for linear divergence-form equations with bounded measurable coefficients (\cite[\S5]{Mey63}, reproduced in the planar case in~\cite[Example~1]{PS72}).

So for rough densities neither $C^1$ nor a Lipschitz bound holds in general. For smooth data,~\cite{ArtA}, p.~63, reduces interior regularity to two a priori statements: $D\tau^*$ has no singular part, and on every compact set $\nabla\tau^*$ has both a margin inside the cone and an upper bound. In (c) the first statement holds and the margin survives; the upper bound fails. A natural follow-up to Problem~\ref{prob:interior} is which quantitative hypothesis on $\rho$ gives $d\tau^*$ in a compact subset of the cone.

\begin{proof}
(a) The gradient of $\tilde u_\epsilon$ is constant and timelike, with $\tanh\theta=1-\epsilon$.

(b) Put $R_\rho=\int_0^1\rho\,dt$ and $u(t)=R_\rho^{-1}\int_0^t\rho$. Then $X=\rho A(du)=\rho\,u'(t)^{-1}\partial_t=R_\rho\,\partial_t$ is constant, with flux $\int\rho\,du(A(du))=|\mathbb T|R_\rho=1$, and $u'\in[m/M_0,M_0/m]$, so Lemma~\ref{lem:CalRough} (with the Lipschitz admissibility after it) gives $u=\tau^*$.

(c). Minkowski plane $g=dt^2-dx^2$, $0<d<1$ small.

\emph{Local model.} For $t>0$ put $z=x/t$ and $U=t^{1-d}H(z)$. Choose an odd smooth $R(z)$ with $R(z)=dz$ for $|z|\le1$, $R(z)=-d/z$ for $|z|\ge2$, and a convex combination of the two on $1\le|z|\le2$; for $d$ small, $|R|\le k<1$ and $1+zR\ge\frac12$. Define $H>0$, even, by $H(0)=1$ and $H'/H=(1-d)R/(1+zR)$. Then
\[U_t=t^{-d}\bigl((1-d)H-zH'\bigr)=t^{-d}\frac{(1-d)H}{1+zR}>0,\qquad U_x=t^{-d}H',\qquad \frac{U_x}{U_t}=R .\]
So $dU$ is future timelike with tilt $\tanh\theta=|R|\le k$. Here $A(dU)=(U_t,-U_x)^{\mathrm{T}}\!/\bigl(U_t^2(1-R^2)\bigr)=(1,-R)/\bigl(U_t(1-R^2)\bigr)$, so we look for $J=t^dP(z)\,(1,-R(z))$. Then
\[\operatorname{div}J=t^{d-1}\bigl(dP-zP'-(PR)'\bigr)=0\iff(z+R)P'=(d-R')P .\]
Take $P=1$ on $|z|\le1$ and solve on each half-line, keeping $P$ even; $z+R\ne0$ for $z\ne0$ (on $1\le|z|\le2$, $|R|\le\max(d|z|,d/|z|)\le2d<|z|$), so $P$ is smooth and positive. Closed forms:
\begin{itemize}
\item $|z|\le1$: $H=(1+dz^2)^{(1-d)/2}$, $P=1$;
\item $|z|\ge2$: $H=C_1|z|^{-d}$, $P=C_2|z|(z^2-d)^{(d-1)/2}$, since $(\ln P)'=\frac1z+\frac{(d-1)z}{z^2-d}=\frac{d(z^2-1)}{z(z^2-d)}=\frac{d-R'}{z+R}$.
\end{itemize}

Put $\rho_{\mathrm{loc}}=t^dP\,U_t(1-R^2)=P(1-d)H(1-R^2)/(1+zR)$. It depends on $z$ only, is positive, and for $|z|\ge2$ equals $(1-R^2)C_1C_2|z|^{1-d}(z^2-d)^{(d-1)/2}\to C_1C_2$; so it is bounded above and below. By construction $J=\rho_{\mathrm{loc}}A(dU)$.

Extend $U$ oddly in $t$, $J^t$ evenly and $J^x$ oddly. For $|z|\ge2$, $U=C_1t|x|^{-d}$ and $J^t=C_2|x|^d(1-dt^2/x^2)^{(d-1)/2}$, $J^x=(dt/x)\,J^t$ extend smoothly across $t=0$ away from the origin, and the equation holds there. The density $\rho_{\mathrm{loc}}$ is $0$-homogeneous, hence discontinuous exactly at the origin: $\rho_{\mathrm{loc}}(z{=}1)/\rho_{\mathrm{loc}}(0)=(1-d^2)(1+d)^{-(1+d)/2}<1$. At the origin, $U$ is continuous, $|dU|\asymp r^{-d}$ and $|J|\asymp r^{d}\to0$ (Euclidean norms, $r^2=t^2+x^2$). Removing a disc of radius $r\to0$, the boundary terms of $\int J\cdot d\varphi$ are $O(r^{1+d})$, so $\operatorname{div}J=0$ in $\mathcal D'$ across the origin; and $dU\in L^1_{\mathrm{loc}}$ with no singular part. But $U(t,0)=\operatorname{sgn}(t)|t|^{1-d}$, so $U\notin W^{1,\infty}$ near $0$.

\emph{Globalization.} On the cylinder $[-1,1]\times\mathbb T^1$, take a chart near $(0,0)$ and a radial cutoff equal to $1$ on a disc $D_{r_1}$ and $0$ off $D_{2r_1}$; let $W$ interpolate between $U$ on $D_{r_1}$ and $t$ off $D_{2r_1}$, odd in $t$, with $W=\pm1$ on the faces. On the fixed annulus $r_1\le r\le2r_1$ the homogeneous $U$ and its first derivatives converge uniformly to those of $t$ as $d\to0$, so for $d$ small $W$ is smooth off the origin, $W_t>0$, and $|B|\le k<1$ with $B=W_x/W_t$. For $t>0$ solve the continuity equation $\partial_tj-\partial_x(Bj)=0$, which says $\operatorname{div}(j,-Bj)=0$, with smooth periodic positive data at $t=t_0$ equal to the homogeneous flux $t_0^dP(x/t_0)$ on $|x|\le a$, where $t_0<a<r_1/2$. Characteristics have speed $|B|<1$, so on $\{0<t\le t_0,\ |x|\le a-(t_0-t)\}$ the solution is the homogeneous one; elsewhere $B$ is smooth up to $t=0$ and $j$ stays smooth, positive and bounded on compacts avoiding the origin, by integration along characteristics ($\frac{d}{dt}\ln j=\partial_xB$ bounded there). Reflect to $t<0$: $j$ evenly and $Bj$ oddly ($B(0,x)=0$ since $W$ is odd in $t$). Then $J^t$ is even and continuous across $\{t=0\}$, $J$ is $C^1$ on each side, so $\operatorname{div}J=0$ in $\mathcal D'$ across $\{t=0\}$; $\rho$ is continuous there, not necessarily smooth. This gives $J=(j,-Bj)$ continuous on the cylinder, divergence free, vanishing only at the origin. Put $\rho_1=jW_t(1-B^2)$, $u=(W+1)/2$, $\rho=\rho_1/\int\rho_1$. Then $0<m\le\rho\le M$ (the value at the origin is chosen between the essential bounds), $\rho$ is continuous off the origin, and $\rho A(du)$ is a positive constant multiple of $J$.

\emph{Maximality.} $u$ is continuous with $du$ future timelike off the origin, so it is non-decreasing along causal curves avoiding the origin, and along all causal curves by continuity; hence $u\in\cM_D$. It lies in $W^{1,1}$ with traces $0$ and $1$, and $\rho F(du)\in L^1$ because $\ln q(du)=O(\ln(1/r))$ near the origin. Lemma~\ref{lem:CalRough} applies ($X=\rho A(du)$ continuous, divergence free, vanishing only at one point), so $u=\tau^*$.
\end{proof}

\section{Boundary faces in contact}\label{sec:graphs}
The bound of Section~\ref{sec:Q1} does not see the distance between the faces, so they may be allowed to touch. In this section the faces are only Lipschitz and uniformly spacelike, and they may touch along a set of any shape. We show that $\tau^*$ stays smooth inside and that its \emph{tilt} stays bounded, and we determine how its gradient grows where the region becomes thin; the examples proved in Appendix~\ref{sec:gr8} show where the gradient bound fails. This section is not used later.

\subsection{Results and sharp examples}
\paragraph{Setting (Gr).} $(M,g)$ is smooth, connected, globally hyperbolic, of dimension $D\ge2$, with compact Cauchy surfaces; $\mathcal B=\{0\le T\le1\}$ is a fixed compact \emph{ambient slab} between two smooth spacelike Cauchy surfaces, $T$ the adapted time function of Lemma~\ref{lem:Tadapt}, $X=\nabla T/|dT|$, $N=1/|dT|$, and $g=N^2dT^2-\sigma_T$ in the coordinates $(T,y)\in[0,1]\times\Sigma$ given by the flow of $NX$. The density satisfies $\rho\in C^\infty(\mathcal B)$, $\rho>0$. Let $a_-\le a_+$ be two Lipschitz functions on $\Sigma$ with values in $(0,1)$ such that, for some $\delta_0>0$,
\begin{equation*}
N(a_\pm(y),y)\,|da_\pm(y)|_{\sigma^{-1}_{a_\pm(y)}}\le1-\delta_0\quad\text{a.e.}\qquad(\text{uniformly spacelike; this is \eqref{eq:grus} a.e.}),
\end{equation*}
and $\Omega=\{a_-(y)<T<a_+(y)\}\neq\varnothing$. The \emph{contact set} $\{a_-=a_+\}$ may be non-empty, with any shape, and $\Omega$ need not be connected. The region $\Omega$ carries the ambient causal order (it is causally convex, Lemma~\ref{lem:gr1-1}(c)) and the density $\rho/\rho(\Omega)$; $\tau^*$ is the maximizer of $\mathcal S_\rho$ on $\mathcal M_D(\Omega)$. ``Ambient data'' means the ambient data of setting (S) in \S\ref{sec:Q1setting}, with $\rho_\pm$ and $\|d\ln\rho\|_\infty$ taken on $\mathcal B$. The tilt $\theta_X$ is that of Section~\ref{sec:curved}, with respect to $X$.

\emph{Flow-chart data.} The finer statements, on faces of class $C^1$ or $C^{1,\mathrm{Dini}}$ (\S\S\ref{sec:gr7-2}--\ref{sec:gr7-4}), are written in the coordinates $(T,y)$, with $y$ in a fixed finite atlas of $\Sigma$. Their constants may also depend on bounds, in these charts, for $g$, $g^{-1}$ and the first derivatives of $g$, on a common radius of the charts, and on bounds up to order two for the changes of coordinates between them and the ambient atlas. We call these bounds the \emph{flow-chart data}. They are finite for every smooth ambient slab, they involve no quantity of the faces, and, given the ambient data, they are controlled by a $C^3$ bound on $T$, for initial charts induced by the ambient atlas, with a uniform interior radius and uniform bounds up to order two for the changes of coordinates. The ambient data alone do not contain them: they bound $\partial_T\sigma_T$, but the derivatives of $\sigma_T$ in $y$ involve third derivatives of $T$.

\begin{theorem}[Graphs in contact]\label{thm:grG}
In setting (Gr):
\begin{enumerate}
\item $\mathcal S_\rho$ has a unique maximizer $\tau^*$ on $\mathcal M_D(\Omega)$;
\item $\tau^*\in C^\infty(\Omega)$, and on every compact $Q\Subset\Omega$, $d\tau^*$ lies in a compact subset of the open cone $\mathcal C$;
\item \textup{(global tilt bound)} $\sup_\Omega\cosh\theta_X(d\tau^*)\le\Theta$, where $\Theta$ depends only on the ambient data and $\delta_0$, and \emph{not} on the curvature of the faces, nor on a lower bound of $a_+-a_-$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Dini faces]\label{thm:grGp}
If moreover the faces are disjoint \textup{(}$\min(a_+-a_-)>0$\textup{)} and $da_\pm$ have a common Dini modulus $\omega$ \textup{(}$\int_0^1\omega(s)\,ds/s<\infty$\textup{)}, then $d\tau^*$ lies in a compact subset of $\mathcal C$ on all of $\Omega$: $\tau^*$ is globally Lipschitz with a two-sided bound on $\sqrt{q(d\tau^*)}$, and extends continuously by $0$ and $1$ to the faces. The bounds depend only on the ambient data, the flow-chart data, $\delta_0$, $\omega$ and $\min(a_+-a_-)$. Here and below, $\omega(s)$ is the supremum of $|da_\pm(y)-da_\pm(y')|$ over $|y-y'|\le s$ in convex charts of a fixed atlas; it is non-decreasing and continuous, and it is Dini as soon as some modulus of $da_\pm$ is.
\end{theorem}

The examples below are flat and $1+1$ dimensional (they extend to every $D$ by a flat product). They use the corner exponent of Lemma~\ref{lem:gr8-1}: the homogeneous temporal solutions $r^\beta H(\theta)$ with $H$ even and positive, $0<\beta<2$, vanishing on the two sides of the sector $\{t>-m|x|\}$, exist exactly for
\begin{equation}\label{eq:grbeta}
\begin{gathered}
m=m_\beta=\tanh\frac{\pi(1-\beta)}{2\sqrt{1-(1-\beta)^2}},\\[6pt]
\text{equivalently}\quad\beta(m)=1-\frac{2\operatorname{artanh}m}{\sqrt{\pi^2+4\operatorname{artanh}^2m}},
\end{gathered}
\end{equation}
$m\in(-1,1)$, and $\beta(-m)=2-\beta(m)$. The exponent decreases through one as $m$ increases through zero, so the two signs of the slope give opposite failures of the gradient bounds. The expansion at zero used for the last two examples is in Appendix~\ref{sec:gr8}.

\begin{proposition}[Re-entrant corner]\label{prop:grK}
On a flat cylinder $\R\times(\R/\ell\mathbb Z)$, with $\rho$ constant, for every $m\in(0,1)$ there are disjoint uniformly spacelike Lipschitz faces with a single re-entrant corner $t=-m|x|$ such that, for all $0<\beta''<\beta(m)<\beta'<1$,
\[
c_{\beta'}\,t^{\beta'}\le\tau^*(t,0)\le C_{\beta''}\,t^{\beta''}\qquad(0<t<t_0),
\]
i.e.\ $\tau^*(t,0)=t^{\beta(m)+o(1)}$ with $\beta(m)<1$. The tilt is bounded \textup{(}Theorem~\ref{thm:grG}(3)\textup{)} but $|d\tau^*|$ is not.
\end{proposition}

\begin{proposition}[Salient corner]\label{prop:grKp}
On the same cylinder, with a salient corner $t=+m|x|$, $m\in(0,1)$, instead: $\tau^*(t,0)=t^{2-\beta(m)+o(1)}$ with $2-\beta(m)>1$. Hence $d\tau^*\to0$ along a sequence of points tending to the vertex \textup{(}inside the cone\textup{)}, while the tilt stays bounded: the lower bound of Theorem~\ref{thm:grGp} fails for Lipschitz faces.
\end{proposition}

\begin{proposition}[A $C^1$ face without corner]\label{prop:grN}
On the same cylinder, the $C^1$ face $a_-(x)=-|x|/\sqrt{\ln(1/|x|)}$ near $0$ \textup{(}modulus $\omega(s)\asymp1/\sqrt{\ln(1/s)}$, not Dini\textup{)}, disjoint from $t=1$, gives $\sup|d\tau^*|=\infty$ near $(0,0)$: neither contact nor corner is needed.
\end{proposition}

\begin{proposition}[The salient $C^1$ face]\label{prop:grNp}
For the mirror face $a_-(x)=+|x|/\sqrt{\ln(1/|x|)}$, $d\tau^*\to0$ along a sequence tending to $(0,0)$: the lower bound of Theorem~\ref{thm:grGp} also fails for disjoint $C^1$ non-Dini faces.
\end{proposition}

Propositions~\ref{prop:grK}--\ref{prop:grNp} are proved in Appendix~\ref{sec:gr8}.

\begin{proposition}[H\"older traces]\label{prop:grH}
Away from the contact set, $\tau^*$ extends H\"older-continuously to the faces with traces $0$ and $1$.
\end{proposition}

This is standard once Theorem~\ref{thm:grG}(3) gives uniform ellipticity (Section~\ref{sec:gr7-1}). If the contact set is non-empty, $|d\tau^*|$ is unbounded near every point of $\partial\{a_-<a_+\}$, while the tilt stays bounded (Remark~\ref{rem:grcontact}). For $C^{1,\mathrm{Dini}}$ faces the rate is exactly the inverse width of the fiber, $d\tau^*(X)\asymp1/(a_+-a_-)$ (Theorem~\ref{thm:grW}, \S\ref{sec:gr7-3}). For $C^1$ faces, Dini or not, the profile of a thin fiber is moreover asymptotically affine, with a sharp rate (Theorem~\ref{thm:grC1}, \S\ref{sec:gr7-4}). Table~\ref{tab:grfrontier} summarizes where the frontier lies: for faces at positive distance (\(\min w>0\)), Dini is \emph{sufficient} for the global gradient bound, and each weakening below it can fail; we do not claim a characterization.

\begin{table}[ht]
\centering\small\setlength{\belowcaptionskip}{6pt}
\caption{The size of $d\tau^*$ between two uniformly spacelike graphs, setting (Gr). Here $w$ is the width of the fiber, $d$ the height above the lower face, and $|d\tau^*|$ is comparable to $\sqrt{q(d\tau^*)}$. In every case $\tau^*$ is smooth inside and the tilt of $d\tau^*$ is bounded, independently of the distance between the faces (Theorem~\ref{thm:grG}); only the size of $d\tau^*$ changes. For faces with null pieces the tilt bound itself is false in general: in the flat two-dimensional diamond of Section~\ref{sec:Cdiamond}, in the normalized null coordinates $U,V\in(0,1)$, $\tau^*_U/\tau^*_V=e^{\Phi^{-1}(U)^2/2}$ at $V=\frac12$, which is unbounded as $U\to0$.}\label{tab:grfrontier}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{6.4cm}@{}}
\toprule
Faces & At positive distance & In contact\\
\midrule
$C^{1,\mathrm{Dini}}$ & bounded above and below, up to the faces (Thm.~\ref{thm:grGp}) & $\asymp1/w$ on every fiber of positive width, up to the faces (Thm.~\ref{thm:grW})\\\addlinespace[3pt]
$C^1$ & upper bound can fail (Prop.~\ref{prop:grN}); lower bound can fail (Prop.~\ref{prop:grNp}) & $\asymp1/w$ away from the ends of the fibers (Prop.~\ref{prop:grW}(b)); $\tau^*$ asymptotically affine on thin fibers (Thm.~\ref{thm:grC1}, Cor.~\ref{cor:grC1})\\\addlinespace[3pt]
Lipschitz & upper bound can fail at a re-entrant corner (Prop.~\ref{prop:grK}); lower bound can fail at a salient corner (Prop.~\ref{prop:grKp}) & $\asymp1/w$ away from the ends, $\asymp\tau^*/d$ on the lower half of the fiber (Prop.~\ref{prop:grW}(a), (b)); lower bound $c/w$ can fail near the faces (Rem.~\ref{rem:grWlip})\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Strategy.} The faces are approximated from outside by smooth disjoint uniformly spacelike graphs (Lemma~\ref{lem:gr1-1}). On each approximating domain Theorem~\ref{thm:GT} bounds the tilt by a constant that depends only on the ambient data and $\delta_0$; its proof never uses a quantity of the faces other than the slope margin, since the fluxes of \S\ref{sec:Q1K} vanish near the faces and the barrier and the gain are interior estimates. The limit is then identified with $\tau^*$ (\S\ref{sec:gr6}).

\subsection{Approximation by disjoint smooth faces}\label{sec:gr1}
\begin{lemma}\label{lem:gr1-1} (a) There are smooth \(a_{-,j}<a_-\), \(a_{+,j}>a_+\) with values in \((0,1)\), \(a_{\pm,j}\to a_\pm\) uniformly, satisfying the slope condition with \(\delta_0/2\). (b) Each graph \(\{T=a\}\), \(a\) Lipschitz with slope \(\le1-\delta_0/2\) a.e., is a spacelike Cauchy surface of \(M\); there is \(\sigma_0>0\), depending on \(\delta_0\) and the ambient data only, such that along every future causal curve \(\gamma(T)=(T,y(T))\) and every \(T_1<T_2\) with \(|T-a(y(T))|\le\sigma_0\) on \([T_1,T_2]\), \[\bigl(T_2-a(y(T_2))\bigr)-\bigl(T_1-a(y(T_1))\bigr)\ge\tfrac{\delta_0}8(T_2-T_1).\] (c) \(\Omega\) and \(\Omega_j=\{a_{-,j}<T<a_{+,j}\}\) are causally convex; \(\{T\le a_-\}\) is a past set and \(\{T\ge a_+\}\) a future set. \end{lemma}

\begin{proof} (a) In finitely many charts of \(\Sigma\), mollify \(a_\pm\) at scale \(\epsilon\) and glue by a partition of unity \(\psi_i\): \(d(\sum\psi_ia_{\pm}*\eta_\epsilon)=\sum\psi_i\,(da_\pm)*\eta_\epsilon+\sum d\psi_i(a_\pm*\eta_\epsilon-a_\pm)\); the second sum is \(O(\epsilon)\). For each \((T,y)\) the set of allowed covectors \(\{\xi:N|\xi|_{\sigma^{-1}}\le1-\delta_0\}\) is convex, and it varies uniformly continuously with \((T,y)\); the average \((da)*\eta_\epsilon\) at \(y\) is a convex combination of allowed covectors at points \((a(y'),y')\), \(|y'-y|\le\epsilon\), hence allowed at \((a_\epsilon(y),y)\) up to \(o(1)\). Put \(a_{\pm,j}=a_{\pm,\epsilon_j}\pm\bigl(2\|a_{\pm,\epsilon_j}-a_\pm\|_\infty+1/j\bigr)\) with \(\epsilon_j\to0\), for \(j\ge j_0\) large enough that the values stay in \((0,1)\) (the shift is constant, so the slope is unchanged up to the \(o(1)\) coming from the \(T\)-dependence of \(N,\sigma\)).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\item
  \emph{Smooth \(a\) first.} \(\frac d{dT}(T-a(y(T)))=1-da(\dot y)\ge1-N|da|_{\sigma^{-1}_T}\cdot N^{-1}|\dot y|_{\sigma_T}\) and \(|\dot y|_{\sigma_T}\le N\) for causal curves. By the uniform continuity of \(N,\sigma\) in \(T\), \(N(T,y)|da(y)|_{\sigma^{-1}_T}\le1-\delta_0/2+C|T-a(y)|\), which is \(\le1-\delta_0/4\) in the band \(|T-a(y)|\le\sigma_0\); integrate. \emph{Lipschitz \(a\).} The approximation of (a), applied to \(a\), gives smooth \(a_\epsilon\to a\) uniformly with slope \(\le1-\delta_0/4\); the smooth case with \(\delta_0/2\) in place of \(\delta_0\) gives the integrated inequality for \(a_\epsilon\) with constant \(\delta_0/8\) on every interval where \(|T-a_\epsilon(y(T))|\le\sigma_0\), which contains every interval where \(|T-a(y(T))|\le\sigma_0/2\) once \(\|a_\epsilon-a\|_\infty\le\sigma_0/2\); let \(\epsilon\to0\), and rename \(\sigma_0/2\) as \(\sigma_0\). (The chain rule \(\frac d{dT}a(y(T))=da(\dot y)\) is not used for Lipschitz \(a\): the projection of a curve may stay in the non-differentiability set.) An inextendible causal curve crosses \(\mathcal B\) from \(T=0\) to \(T=1\), so it meets the graph; by the integrated inequality, \(T-a(y(T))\) is strictly increasing near each zero, so it meets the graph once.
\item
  By (b), a causal curve that leaves \(\{T\le a_-\}\) upwards never comes back, and likewise a causal curve that has entered \(\{T\ge a_+\}\) never leaves it; so \(\Omega\) and \(\Omega_j\) are causally convex.\qedhere
\end{enumerate}
\end{proof}

Let \(u_j\) be the smooth classical temporal solution on \(\bar\Omega_j\) (Theorem~\ref{thm:Q1} for \(D\ge3\), Theorem~\ref{thm:D2} for \(D=2\); equal to the maximizer by Proposition~\ref{prop:Cal}). Index \(j\) is dropped. Notation is that of Section~\ref{sec:Q1setting} with the ambient \(X,N,h,T\): \(c=\sqrt{q(du)}\), \(n=\nabla u/c\), \(v=g(n,X)\), \(w=\ln v\), \(f=du(X)=cv\), \(\ell=\ln c\), \(l=\ln f\), \(U=\nabla^2u/c\), \(G=2n\otimes n-g^{-1}\), \(W=dw-\alpha\), \(R=dl-\alpha\).

\emph{Convention on constants.} In Sections~\ref{sec:gr1} and~\ref{sec:gr5}, \(C,c\) depend only on the ambient data and \(\delta_0\) (written \(C_{b,k}\) when they depend on the exponents, and \(C(\varepsilon)\) when they depend on a margin \(\varepsilon\) fixed by these data), never on \(j\), on the curvature of the faces or on their separation. This uniformity lets us pass to the limit even where the faces touch. The higher-order interior bounds of Section~\ref{sec:gr6} also depend on higher norms of \(g,\rho\) (see the remark there).

\begin{lemma}\label{lem:gr1-2} (a) On \(\partial\Omega_j\), \(v\le V_0:=\bigl(1-(1-\delta_0/2)^2\bigr)^{-1/2}\). (b) \(\int_{\Omega_j}f\le C\), \(\int_{\Omega_j}\rho A(du)\cdot dT\le\rho(\Omega_j)\le C\) and \(\int_{\Omega_j}1/f\le C\). \end{lemma}

\begin{proof} Lemma~\ref{lem:elem} on \(\Omega_j\), with \(\delta_0/2\); no constant there involves the separation of the faces. \end{proof}

\subsection{The tilt bound for the approximants}\label{sec:gr5}
For each \(j\), the slab \(\mathcal B\), the domain \(\Omega_j\), the density \(\rho\) and the solution \(u_j\) are in setting (S) of \S\ref{sec:Q1setting}, with \(\delta_0/2\) in place of \(\delta_0\) (Lemma~\ref{lem:gr1-1}(a)), and the ambient data do not depend on \(j\). Theorem~\ref{thm:GT} gives \(\sup_{\Omega_j}\cosh\theta_X(du_j)\le\Theta\), with \(\Theta\) depending only on the ambient data and \(\delta_0\): \textbf{this is Theorem~\ref{thm:grG}(3) for the approximants.} In the same way Lemma~\ref{lem:val} gives, for \(\varepsilon\in(0,\sigma_0]\), \(c(\varepsilon)\le u_j\le1-c(\varepsilon)\) on \(\Omega_j^\varepsilon=\{a_{-,j}+\varepsilon\le T\le a_{+,j}-\varepsilon\}\), uniformly in \(j\).

\subsection{Passage to the limit and uniqueness}\label{sec:gr6}
\textbf{Interior compactness.} On a ball \(B\Subset\Omega\), \(v\le\Theta\) makes the divergence-form equation of the proof of Lemma~\ref{lem:H} for \(z=1/du_j(X)\) uniformly elliptic with bounded coefficients; Harnack for positive weak solutions of divergence-form equations with bounded lower-order terms~\cite[Theorem~8.20 and Corollary~8.21]{GT01} and \(\int z,\int1/z\le C\) (Lemma~\ref{lem:gr1-2}(b)) give \(C_B^{-1}\le z\le C_B\) on \(\frac12B\). So \(du_j\) lies in a compact \(\mathcal K_Q\subset\mathcal C\) on each \(Q\Subset\Omega\), the equation is uniformly elliptic there, and De Giorgi--Nash, difference quotients and Schauder give uniform \(C^m(Q)\) bounds. \emph{Remark on constants:} these higher bounds depend also on higher norms of \(g\) and \(\rho\) (already in a flat slab, the density \(1+n^{-2}\sin(nt)\) has bounded \(C^2\) norms but the solution, proportional to its primitive, has unbounded higher derivatives); the convention of Section~\ref{sec:gr1} concerns only the tilt and energy bounds. A diagonal subsequence converges in \(C^\infty_{\mathrm{loc}}(\Omega)\) to \(u\), with \(du\in\mathcal K_Q\) on \(Q\) and \(\cosh\theta\le\Theta\) on \(\Omega\). (\(C^\infty\) also follows from~\cite{Oha26}, Theorem~1.5, with \(p=0\), applied to the conformal metric \(\rho^{2/D}g\), once \(u\) is locally Lipschitz and temporal; that theorem does not replace the a priori bounds.)

\textbf{\(u\) is the maximizer.} Write \(\mathcal S(\zeta;E)=\int_E\rho F(\nabla\zeta)\) (the normalization and the \(\ln\rho\) term are constants on a fixed domain). \emph{Upper bound.} \(F(du_j)^+\le\ln(1+f_j)\), so by Jensen and \(\int f_j\le C\), \(\int_E\rho F(du_j)^+\le C|E|\ln(1+C/|E|)\) for every \(E\). With \(|\Omega_j\setminus\Omega|\to0\) and the \(C^\infty_{\mathrm{loc}}\) convergence on an exhaustion \(Q_k\uparrow\Omega\): \(\limsup_j\mathcal S(u_j;\Omega_j)\le\mathcal S(u;\Omega)\). \emph{Lower bound.} For \(\zeta\in\mathcal M_D(\Omega)\) with \(\mathcal S(\zeta;\Omega)>-\infty\), extend it by \(0\) on \(\{T\le a_-\}\) and by \(1\) on \(\{T\ge a_+\}\setminus\{T\le a_-\}\): by Lemma~\ref{lem:gr1-1}(c) this is non-decreasing along causal curves, through contact points included. The extension is constant in the added layers, where its gradient would give the entropy density \(-\infty\); so we mix in a small amount of \(T\), and let the layers disappear before removing this perturbation. For \(\varepsilon\in(0,\frac12]\), \(\zeta_\varepsilon=(1-\varepsilon)\zeta+\varepsilon T\) is in \(\mathcal M_D(\Omega_j)\); its absolutely continuous gradient is \((1-\varepsilon)\nabla\zeta+\varepsilon dT\) on \(\Omega\) and \(\varepsilon dT\) a.e. on \(\Omega_j\setminus\Omega\) (the graphs are null sets; the jumps across them are singular and do not enter \(\mathcal S\)). By the reverse triangle inequality, \(F(p+p')\ge F(p)\) on the closed cone, so \(F((1-\varepsilon)p+\varepsilon dT)\ge F(p)+\ln(1-\varepsilon)\) on \(\Omega\), and on \(\Omega_j\setminus\Omega\) the integrand is \(\ln\varepsilon+F(dT)\ge-C(1+|\ln\varepsilon|)\). Hence \(\mathcal S(u_j;\Omega_j)\ge\mathcal S(\zeta_\varepsilon;\Omega_j)\ge\mathcal S(\zeta;\Omega)+\rho(\Omega)\ln(1-\varepsilon)-C|\Omega_j\setminus\Omega|(1+|\ln\varepsilon|)\). Let \(j\to\infty\), then \(\varepsilon\to0\). With \(\zeta=T\) this also shows finiteness.

\textbf{Uniqueness.} Lemma~\ref{lem:relabel} applies to \(\mathcal T=\mathcal M_D(\Omega)\) and does not use the connectedness of the domain (so \(\Omega\) disconnected along the contact set is covered). Finiteness on \(\Omega\) follows from \(\int_\Omega|\nabla\zeta|_h\le C\) for \(\zeta\in\mathcal M_D(\Omega)\) and Jensen, since \(\rho\) is bounded. Indeed \(|\xi|_h\le C\,\xi(NX)\) for \(\xi\in\overline{\mathcal C}\) over the compact \(\mathcal B\); in the coordinates \((T,y)\) of (Gr) the volume density is bounded, and \(\zeta\) increases by at most \(1\) along each line of \(NX\), which crosses \(\Omega\) in at most one interval. The function \(T\) has finite entropy. So all subsequential limits coincide with \(\tau^*\), which proves Theorem~\ref{thm:grG}.

\subsection{Traces on Lipschitz faces}\label{sec:gr7}\label{sec:gr7-1}
With \(v\le\Theta\), the equation in non-divergence form \eqref{eq:nondiv} multiplied by \(q(du)\), with the weight, reads \(G_u^{ij}\partial_{ij}u+\beta^i\partial_iu=0\), \(\beta^k=-G^{ij}_u\Gamma^k_{ij}-g^{ik}\partial_i\ln\rho\): uniformly elliptic with bounded drift, independently of \(|du|\). A uniformly spacelike Lipschitz graph has, in the flow coordinates, a uniform exterior cone, for every \(j\). These coordinates are given only for \(0\le T\le1\). Near the two fixed faces of \(\mathcal B\) we use ambient charts that flatten them, and extend the change of coordinates across these faces by reflection; it stays bi-Lipschitz, with a constant \(\ell_0\) that depends only on the ambient data, and \(\Omega_j\) stays on the inner side. Let \(p_j\in\partial\Omega_j\) lie on the lower face of \(\Omega_j\), at distance \(\ge R_0\) from the upper face, and \(R\le R_0\). The point at height \(s\) below \(p_j\) on the axis of the exterior cone is, in the flow coordinates, at distance at least \(s/\sqrt{1+L^2}\) from \(\Omega_j\), with \(L\) the Lipschitz constant of the faces. Its distance to \(p_j\) in the ambient chart is continuous in \(s\) and lies between \(s/\ell_0\) and \(\ell_0 s\), so it equals \(R/4\) for some \(s\ge R/(4\ell_0)\) (\(R_0\) small). For this point \(z\) and \(\sigma=1/(4\ell_0^2\sqrt{1+L^2})\), we have \(|z-p_j|=R/4\) and \(B_{\sigma R}(z)\cap\Omega_j=\varnothing\). No constant depends on the distance from the faces of \(\Omega_j\) to those of \(\mathcal B\). Compare \(u_j\) on \(\Omega_j\cap B_R(p_j)\) with \(\sup_{\Omega_j\cap B_R(p_j)}u_j\cdot\mathsf B\), \[\mathsf B(x)=\frac{(\sigma R)^{-m}-|x-z|^{-m}}{(\sigma R)^{-m}-(3R/4)^{-m}},\] which is \(\ge0\) off \(B_{\sigma R}(z)\) and \(\ge1\) on \(\partial B_R(p_j)\) (there \(|x-z|\ge3R/4\)). For \(m\) large, \((G^{ij}\partial_{ij}+\beta\cdot\partial)|x-z|^{-m}\ge m|x-z|^{-m-2}[(m+2)\lambda_{\min}-D\lambda_{\max}-|x-z|\|\beta\|_\infty]>0\) at small scales, so \(\mathsf B\) is a supersolution; \(u_j=0\le\mathsf B\) on the face. On \(B_{R/4}(p_j)\), \(|x-z|\le R/2\), so \(\mathsf B\le\gamma<1\) there, with \(\gamma\) independent of \(j\) and \(R\). This gives \(\operatorname{osc}_{\Omega_j\cap B_{R/4}(p_j)}u_j\le\gamma\operatorname{osc}_{\Omega_j\cap B_R(p_j)}u_j\), hence a uniform \(C^{0,\alpha}\) modulus up to the face (with the interior Krylov--Safonov estimate); same for \(1-u_j\) at the upper face. In the limit \(\tau^*\) has traces \(0\) and \(1\), Hölder continuous, off the contact set. (Standard: Krylov--Safonov boundary estimate in non-divergence form,~\cite[Corollary~9.28]{GT01} (exterior cone), and the cone barriers of~\cite[p.~93]{Mil67}. Our input is only the uniform ellipticity from Theorem~\ref{thm:grG}(3).)

\subsection{Gradient bounds near Dini faces}\label{sec:gr7-2}
This subsection proves Theorem~\ref{thm:grGp}. Assume the faces disjoint and \(da_\pm\) with Dini modulus \(\omega\). The approximants can be taken with modulus \(C(\omega(Cs)+s)\) (mollification at scale \(\epsilon\) preserves the modulus up to the partition-of-unity term \(Cs\)).

\begin{lemma}[Regularized distance]\label{lem:gr7-1} Let \(a=a_{-,j}\) and \(a_s=a*\eta_s\) (charts and partition of unity, even kernel of mass 1), \(\omega_1(s)=C(\omega(Cs)+s)\), where here and below \(C\) may depend on the flow-chart data. Then, uniformly in \(j\): \(|\partial_sa_s|+|d_ya_s-da|\le C\omega_1(s)\), \(|a_s-a|\le Cs\,\omega_1(s)\), and \(|D^2_{s,y}a_s|\le C\omega_1(s)/s\). Define \(\delta\) near the face by \(T=a_\delta(y)+\delta\). For \(0\le\delta\le d_0\) (\(d_0\) small, uniform in \(j\)): (i) this is a change of variables, \(C^1\) up to \(\delta=0\) with uniform \(C^1\) bounds, and \(d\delta\) is timelike with a uniform margin; (ii) for \(\delta>0\), \(|\nabla^2\delta|\le C(1+\omega_1(\delta)/\delta)\) uniformly; (iii) \(|\operatorname{div}(\rho A(d\delta))|/\rho\le C(1+\omega_1(\delta)/\delta)\) for \(\delta>0\). (For each fixed \(j\), \(\delta\) is moreover \(C^{1,1}\) up to the face, with a constant depending on \(j\); this is not used.) \end{lemma}

\begin{proof} In a chart, \(\partial_sa_s=-\int da(y-sz)\cdot z\,\eta(z)\,dz\), and the contribution of \(da(y)\) vanishes by parity; this gives the first bounds, and \(|a_s-a|\le\int_0^s|\partial_ra_r|dr\). For the second derivatives, differentiate the kernel (whose derivative has zero mean) after subtracting the affine part of \(a\) at scale \(s\). Partition-of-unity and coordinate changes add at most constants, or \(Cs\) to the modulus. \(\partial_T\delta=(1+\partial_sa_\delta)^{-1}\) and \(d_y\delta=-d_ya_\delta/(1+\partial_sa_\delta)\); for \(d_0\) small the denominator lies in \([\frac12,\frac32]\) uniformly in \(j\). \(d\delta\) is \(C\omega_1(\delta)\)-close to the conormal \(dT-da\) of the face at the same \(y\), and comparing the metric at \(T\) and at \(a(y)\) costs \(O(\delta)\), so \(d\delta\) stays in a uniform compact of the timelike cone. A second implicit differentiation gives (ii). \(\operatorname{div}(\rho A(d\delta))\) is affine in \(\nabla^2\delta\), with coefficients bounded on the compact set of admissible \(d\delta\), plus lower-order terms coming from \(\rho\) and the connection; this gives (iii). \end{proof}

\textbf{Barriers.} Here the sign in \(\psi_\pm\) is the sign of the exponent in the derivative: \(\psi_+\) gives the lower barrier and \(\psi_-\) the upper one. For a \(C^2\) increasing \(\psi\) on \((0,d_0]\), \(\operatorname{div}(\rho A(d\psi(\delta)))=\frac1{\psi'}\bigl[\operatorname{div}(\rho A(d\delta))-\rho\frac{\psi''}{\psi'}\bigr]\) (since \(A(\lambda p)=A(p)/\lambda\) and \(d\delta(A(d\delta))=1\)). With \(\psi'_\pm(s)=\exp\bigl(\pm K\int_0^s(1+\omega_1(t)/t)dt\bigr)\), \(\psi_\pm(0)=0\), \(K>C\): \(\psi_+(\delta)\) has \(\operatorname{div}\le0\) (lower barrier, as \((e^{K\delta}-1)\) in Proposition~\ref{prop:comp}) and \(\psi_-(\delta)\) has \(\operatorname{div}\ge0\) (upper barrier), at every point with \(\delta>0\). \textbf{Dini gives \(\psi'_\pm\in[e^{-K\bar\omega},e^{K\bar\omega}]\) on \([0,d_0]\)}, \(\bar\omega=\int_0^{d_0}(1+\omega_1/t)\). The barriers \(\psi_\pm(\delta)\) are \(C^1\) up to the face and \(C^2\) for \(\delta>0\) only.

\emph{Comparison.} We do not apply the statement of Proposition~\ref{prop:comp} (\(u_j\) does not have constant Dirichlet data on \(\{\delta=d_0\}\)) but \textbf{its local proof (Proposition~\ref{prop:comp}(a))}. On \(\{\delta=d_0\}\), which lies in \(\Omega_j^{\varepsilon}\) for some \(\varepsilon=\varepsilon(d_0)\) when \(d_0<\) half the separation, \(c(\varepsilon)\le u_j\le1\) (Lemma~\ref{lem:val}). Let \(w_+=c(\varepsilon)\psi_+(\delta)/\psi_+(d_0)\) and \(w_-=\psi_-(\delta)/\psi_-(d_0)\). For \(\epsilon>0\), \((w_+-u_j-\epsilon)^+\) has compact support in the open collar \(\{0<\delta<d_0\}\) (both functions are continuous up to the face, where \(w_+=u_j=0\), and \(w_+\le u_j\) on \(\{\delta=d_0\}\)); testing the two differential inequalities against it and using \((A(p)-A(p'))\cdot(p-p')<0\) for \(p\ne p'\) in the cone (strict monotonicity of \(-A\), as \(DA=-G/q\)) gives \((w_+-u_j-\epsilon)^+=0\). Only the inequalities for \(\delta>0\) are used. Let \(\epsilon\to0\); same for \(u_j-w_-\). So \(w_+\le u_j\le w_-\) on the collar. Since \(u_j=0=\delta\) on the face, the one-sided difference quotients give a normal derivative of \(u_j\) there in \([c,C]\); \(du_j\) is conormal on the smooth face \(\partial\Omega_j\) and the tilt there is \(\le V_0\), so \(du_j\) lies in a fixed compact of \(\mathcal C\) on \(\partial\Omega_j\), uniformly in \(j\). Same at the upper face for \(1-u_j\) in reversed time.

\textbf{Inside.} The proof of Lemma~\ref{lem:H} (local maximum principle for \(\sigma=\ln f\) and for \(z\) up to the boundary, with the truncated extension used there in the boundary norm,~\cite[Thms~8.17, 8.25]{GT01}%
, which needs no condition on the shape of the boundary; the two integrals it needs are those of Lemma~\ref{lem:gr1-2}), with \(\Theta\) from Theorem~\ref{thm:grG}(3) and the face bounds just obtained, gives \(f_-\le f\le f_+\) on \(\bar\Omega_j\), uniformly. So \(du_j\in\mathcal K\) compact on \(\bar\Omega_j\); extending \(u_j\) by the constants \(0\) and \(1\), the essential gradient is uniformly bounded on \(\mathcal B\), and in the limit \(d\tau^*\in\mathcal K\) a.e. on \(\Omega\).

\emph{Credit.} The method is classical: the regularized distance of~\cite[Theorem~2.1]{Lie85} and the Hopf lemma under an interior Dini condition of~\cite[Theorem~4.1]{Lie85}; for boundary gradient bounds under Dini conditions and the sharpness of Dini, see~\cite{Wid67} and the survey~\cite{AN22}. Only the application to this equation, with constants uniform in the cone, is ours.

\begin{remark}[Contact points]\label{rem:grcontact} Let \(y_0\in\partial\{a_-<a_+\}\cap\{a_-=a_+\}\) (such points exist if the contact set is non-empty, since \(\Sigma\) is connected and \(\Omega\ne\varnothing\)), and \(y_i\to y_0\) with \(a_-(y_i)<a_+(y_i)\). On the vertical line over \(y_i\), \(\tau^*\) goes from \(0\) to \(1\) (Proposition~\ref{prop:grH} at the end points of the segment, which are off contact) over a \(T\)-length \(a_+(y_i)-a_-(y_i)\to0\), so \(\sup|\partial_T\tau^*|\ge1/(a_+(y_i)-a_-(y_i))\to\infty\). The tilt stays \(\le\Theta\). (Interior points of the contact set are not approached by such segments; the statement is about \(\partial\{a_-<a_+\}\).) Proposition~\ref{prop:grW}(b) gives the rate in the middle of the fibers, \(\partial_T\tau^*\asymp1/(a_+-a_-)\), and Theorem~\ref{thm:grW} on the whole fibers for Dini faces.\end{remark}

\subsection{Blow-up of the gradient at contact}\label{sec:gr7-3}
Theorem~\ref{thm:grGp} bounds $d\tau^*$ when the faces are disjoint. When they touch, the gradient must blow up (Remark~\ref{rem:grcontact}), and the natural question is \emph{how fast}. The answer is the width of the fiber: on the vertical line over $y$, $\tau^*$ climbs from $0$ to $1$ over the $T$-length $w(y)=a_+(y)-a_-(y)$, and for $C^{1,\mathrm{Dini}}$ faces it does so at a speed comparable to $1/w(y)$ everywhere on the line, even near contact. For Lipschitz faces the same holds in the middle of the fiber, and near the faces the speed is comparable to $\tau^*/d$ at the lower face and to $(1-\tau^*)/d'$ at the upper face, $d,d'$ the heights above and below. Throughout, $u=\tau^*$, $f=du(X)$, and on the fiber over $y$ with $w(y)>0$ we write $d=T-a_-(y)$ and $d'=a_+(y)-T$ for the heights above the lower face and below the upper face. Since $\partial_T=NX$ in the coordinates of setting~(Gr), $\partial_Tu=Nf$ along the fiber.

\begin{proposition}[Width of the fiber]\label{prop:grW}
In setting \textup{(Gr)}, there are $\alpha\in(0,1)$, $\varepsilon_0\in(0,\frac14)$ and $C\ge1$, depending only on the ambient data and $\delta_0$, such that on every fiber with $w=w(y)>0$:
\begin{enumerate}
\item[(a)] $C^{-1}u/d\le f\le Cu/d$ where $d\le w/2$, and $C^{-1}(1-u)/d'\le f\le C(1-u)/d'$ where $d'\le w/2$;
\item[(b)] $C^{-1}/w\le f\le C/w$ where $d\ge\varepsilon_0w$ and $d'\ge\varepsilon_0w$;
\item[(c)] $u\le C(d/w)^\alpha$ where $d\le w/2$, and $1-u\le C(d'/w)^\alpha$ where $d'\le w/2$; hence $f\le C\,d^{\alpha-1}w^{-\alpha}$ on the lower half of the fiber;
\item[(d)] for $1\le p<1/(1-\alpha)$, $C_p^{-1}w^{1-p}\le\int_{a_-(y)}^{a_+(y)}f(T,y)^p\,dT\le C_pw^{1-p}$, with $C_p$ depending also on $p$.
\end{enumerate}
\end{proposition}

\begin{theorem}[Dini faces in contact]\label{thm:grW}
In setting \textup{(Gr)}, assume that $da_\pm$ have a common Dini modulus $\omega$; the faces may touch. Then there is $C\ge1$, depending only on the ambient data, the flow-chart data, $\delta_0$ and $\omega$, such that
\[
\frac1{C\,w(y)}\le f(T,y)\le\frac C{w(y)}\qquad\text{on all of }\Omega .
\]
Equivalently \textup{(}the tilt being bounded\textup{)}, $|d\tau^*|$ and $\sqrt{q(d\tau^*)}$ are comparable to $1/w$, and $\tau^*(T,y)$ is comparable to $d/w$ on the lower half of each fiber and $1-\tau^*$ to $d'/w$ on the upper half.
\end{theorem}

So, for Dini faces, the gradient blows up at contact exactly like the inverse width and never degenerates: the lower bound on $\sqrt{q(d\tau^*)}$ holds at contact for Dini faces (Table~\ref{tab:grfrontier}). When $\min w>0$ this contains the gradient bounds of Theorem~\ref{thm:grGp}. Remark~\ref{rem:grWlip} shows that for Lipschitz faces in contact the lower bound can fail.

\paragraph{Tools.} By Theorem~\ref{thm:grG}, $u$ is smooth in $\Omega$ with $\cosh\theta_X(du)\le\Theta$. We use three consequences of this bound, all with constants depending only on the ambient data and $\delta_0$; balls and distances are Euclidean, in a fixed finite atlas of $\mathcal B$, and all radii are below a fixed $r_0$ (so that balls lie in a chart). The operators are written in this atlas. The flow coordinates $(T,y)$, in which the fibers are vertical and the faces are $L$-Lipschitz graphs, are bi-Lipschitz to it, with constants and $L$ depending only on the ambient data and $\delta_0$ (\S\ref{sec:Q1Mo}). We use Harnack twice, first to compare values of the time and then to compare speeds; for the second comparison the function that satisfies a divergence-form equation is $1/f$.
\begin{itemize}
\item[(H1)] \emph{Harnack for $u$.} $u$ solves $L_uu=0$ for the linear operator $L_u=G^{ij}_u\partial_{ij}+\beta^i\partial_i$ of \S\ref{sec:gr7-1}, with coefficients frozen at $du$; it is uniformly elliptic with bounded drift. If $B_{2r}(x)\subset\Omega$, then $\sup_{B_r(x)}u\le C\inf_{B_r(x)}u$ (Krylov--Safonov,~\cite[Cor.~9.25]{GT01}).
\item[(H2)] \emph{Harnack for $f$.} By the proof of Lemma~\ref{lem:H}, $z=1/f$ solves $\operatorname{div}(M\,dz+bz)=0$, uniformly elliptic with bounded coefficients. If $B_{4r}(x)\subset\Omega$, then $\sup_{B_r(x)}f\le C\inf_{B_r(x)}f$ \cite[Thm~8.20]{GT01}. By chaining: if a segment of the fiber has length $\ell$ and stays at distance $\ge\eta$ from $\partial\Omega$, then $\max f\le C^{1+\ell/\eta}\min f$ on it (for $\eta\le r_0$).
\item[(H3)] \emph{Decay at a face.} There are $r_1>0$ and $\gamma<1$ such that, for $p$ on the lower face and $0<R\le\min(r_1,\frac12\operatorname{dist}(p,\{T=a_+\}))$,
\[
\sup_{\Omega\cap B_{R/4}(p)}u\le\gamma\sup_{\Omega\cap B_R(p)}u ,
\]
and the same for $1-u$ at the upper face. This is the barrier argument of \S\ref{sec:gr7-1}, applied directly to $u$: the condition on $R$ keeps $B_R(p)$ away from the contact set, so $u$ is continuous on $\overline{\Omega\cap B_R(p)}$ with $u=0$ on the face (Proposition~\ref{prop:grH}); $L_u(M\mathsf B-u)\le0$ with $M=\sup_{\Omega\cap B_R(p)}u$, $M\mathsf B-u\ge0$ on the boundary, and the weak maximum principle~\cite[Thm~3.1]{GT01} applies. Iterating, $u(x)\le\gamma^{-1}(4|x-p|/R)^\alpha\sup_{\Omega\cap B_R(p)}u$ on $\Omega\cap B_R(p)$, with $\alpha=\log_4(1/\gamma)$.
\end{itemize}
Two geometric facts: at a point of the fiber with $d\le d'$, the distance to $\partial\Omega$ is at least $c_0d$, with $c_0\in(0,1)$ depending only on the ambient data and $\delta_0$ (in the flow coordinates the faces are $L$-Lipschitz graphs and the vertical distance to the upper face is $d'\ge d$); and the distance from $p_-=(a_-(y),y)$ to the upper face is at least $c_0w$. We also take $c_0\le r_0$, so that the balls used below lie in one chart. A piece of the fiber of $T$-length $\ell$ has length at most $C_0\ell$, with $C_0\ge1$ of the same kind.

\begin{proof}[Proof of Proposition~\ref{prop:grW}]
The statements at the upper face follow from those at the lower face by reversing time ($1-u$ is the entropic time of the reversed problem, and setting (Gr) is symmetric). Fix $\kappa\le\min(c_0/4,r_1)$ so small that, for $d\le\frac12$, $\Omega\cap B_{\kappa d}(p_-)$ lies in the chronological past of $x=(a_-(y)+d,y)$: this holds for $\kappa$ small depending on the bounds on $g$, since a point of $\Omega\cap B_{\kappa d}(p_-)$ is joined to $x$ by a future timelike curve that first moves vertically and then follows the cone, whose opening is bounded below.

\emph{(a), upper bound.} Let $x$ be at height $d\le w/2$, and $r=c_0d/4$, so $B_{4r}(x)\subset\Omega$. By (H2), $f(x)\le Cf$ on $B_r(x)$; the vertical segment of $T$-length $2r/C'$ centered at $x$ lies in $B_r(x)$, so
\[
\frac{2r}{C'}\min N\,\frac{f(x)}C\le\int Nf\,dT\le\sup_{B_r(x)}u\le Cu(x)
\]
by (H1). Hence $f(x)\le Cu(x)/d$.

\emph{(a), lower bound.} Since $u$ is a causal function on the causally convex $\Omega$, $u\le u(x)$ on $\Omega\cap B_{\kappa d}(p_-)$. The radius $R=\kappa d$ is admissible in (H3) ($\kappa d\le\kappa w/2\le c_0w/2$ and $\kappa d\le r_1$). The point $(a_-(y)+\varepsilon d,y)$ is at distance $\le C_0\varepsilon d$ from $p_-$, so (H3) gives $u(a_-(y)+\varepsilon d,y)\le\gamma^{-1}(4C_0\varepsilon/\kappa)^\alpha u(x)\le\frac12u(x)$ for a fixed small $\varepsilon$. Therefore $\int_{a_-+\varepsilon d}^{a_-+d}Nf\,dT\ge\frac12u(x)$. On this segment the distance to $\partial\Omega$ is at least $c_0\varepsilon d$ and the length is $\le C_0d$, so by (H2) $f\le C_\varepsilon f(x)$ there, and $d\max N\,C_\varepsilon f(x)\ge\frac12u(x)$.

\emph{(b).} At $p_-$ take $R=\kappa w$, admissible since $\kappa w\le c_0w/2$ and $w\le1$. As above, $u(a_-(y)+\varepsilon w,y)\le\gamma^{-1}(4C_0\varepsilon/\kappa)^\alpha\le\frac14$ for $\varepsilon=\varepsilon_0$ small, and $1-u(a_+(y)-\varepsilon_0w,y)\le\frac14$ likewise. So $\frac12\le\int Nf\,dT\le1$ over the middle segment $\{d\ge\varepsilon_0w,\ d'\ge\varepsilon_0w\}$, of length $\le C_0w$ and at distance $\ge c_0\varepsilon_0w$ from $\partial\Omega$. By (H2), $\max f\le C\min f$ on it, and the two bounds on the integral give $c/w\le f\le C/w$.

\emph{(c).} With $R=\kappa w$ in (H3) and $\sup u\le1$: $u(x)\le\gamma^{-1}(4C_0d/(\kappa w))^\alpha$ for $d\le\kappa w/(2C_0)$, since then $|x-p_-|\le C_0d<R$. For $\kappa w/(2C_0)\le d\le w/2$ use $u\le1$ and $d/w\ge\kappa/(2C_0)$. So $u\le C(d/w)^\alpha$ in both cases; combine with (a).

\emph{(d).} By (c) and its mirror image, $\int_{\{d\le w/2\}}f^p\,dT\le C^p w^{-\alpha p}\int_0^{w/2}s^{p(\alpha-1)}ds=C_pw^{1-p}$ since $p(1-\alpha)<1$, and the same on the upper half. The lower bound follows from (b) on the middle segment, of length $(1-2\varepsilon_0)w$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grW}]
By Proposition~\ref{prop:grW}(b) and the symmetry of the problem, it suffices to find $\delta_2>0$ with $c\,d/w\le u\le C\,d/w$ for $d\le\delta_2w$. Indeed, Proposition~\ref{prop:grW}(a) then gives $f\asymp1/w$ for $d\le\delta_2w$; for $\delta_2w\le d\le\varepsilon_0w$ it gives the same from $c\delta_2\le u\le1$; (b) covers the middle, and the upper end follows by reversing time. We take $\delta_2=\delta_1/4$, with $\delta_1$ fixed below.

\emph{Rescaling.} Fix $y_0$ with $w_0=w(y_0)>0$ and a chart of the atlas in which $y_0=0$. Put $\Phi(Z^0,Z')=(a_-(0)+w_0Z^0,\,w_0Z')$, $\tilde g=w_0^{-2}\Phi^*g$, $\tilde\rho=\rho\circ\Phi$, $\tilde u=u\circ\Phi$. Since $A_{\lambda^2g}=A_g$ ($A(p)=p^\sharp/q(p)$) and the divergence of a vector field does not change under a constant rescaling of the metric, $\tilde u$ is the solution for $(\tilde g,\tilde\rho)$ on $\tilde\Omega=\Phi^{-1}(\Omega)$; the components of $\tilde g$ are those of $g$ at $\Phi(Z)$, while $\partial\tilde g=w_0(\partial g)\circ\Phi$ and $d\ln\tilde\rho=w_0(d\ln\rho)\circ\Phi$ in components. The faces become $\tilde a_\pm(Z')=(a_\pm(w_0Z')-a_-(0))/w_0$, with $\tilde a_-(0)=0$, $\tilde a_+(0)=1$, the same slope bounds, and the modulus $\omega(w_0s)\le\omega(s)$ for $d\tilde a_\pm$. The width $\tilde w=\tilde a_+-\tilde a_-$ is $2L$-Lipschitz, so $\tilde w\in[\frac12,\frac32]$ on $\{|Z'|\le\varrho_0\}$, $\varrho_0=\min(r_0/4,1/(4(1+L)))$, $r_0$ the radius of uniformly interior subcharts of the atlas; in particular there is no contact over this disc. The tilt and the bound $\Theta$ are unchanged, and $\tilde f=d\tilde u(\tilde X)=w_0f$, where $\tilde X=w_0\Phi^{-1}_*X$ is the $\tilde g$-unit field. So the operator $\tilde L=L_{\tilde u}$ satisfies $\lambda\le(\tilde G^{ij})\le\lambda_+$ and $|\tilde\beta|\le Cw_0$, with $\lambda,\lambda_+,C$ independent of $y_0$; the bound on $\tilde\beta$ uses the first derivatives of $g$ in the chart $(T,y)$, that is, the flow-chart data.

\emph{Regularized distance.} Let $\tilde a_s=\tilde a_-*\eta_s$ (even kernel of mass $1$) and define $\delta$ by $Z^0=\tilde a_\delta(Z')+\delta$, on $\{|Z'|<\varrho_1\}$, $\varrho_1=\varrho_0/2$, for $0\le\delta\le\delta_1\le\varrho_0/4$. As in the proof of Lemma~\ref{lem:gr7-1} (one chart, no partition of unity): $|\partial_s\tilde a_s|\le C\omega(s)$, $|\tilde a_s-\tilde a_-|\le Cs\,\omega(s)$, $|D^2\tilde a_s|\le C\omega(s)/s$, so that $\partial_{Z^0}\delta\in[\frac12,2]$ if $\omega(\delta_1)$ is small, $|D^2\delta|\le C\omega(\delta)/\delta$, and
\[
|\tilde L\delta|\le CB(\delta),\qquad B(s)=1+\frac{\omega(s)}s,\qquad\tilde G(d\delta,d\delta)\ge\lambda|d\delta|^2\ge\frac\lambda4 .
\]
On $\{Z'=0\}$, $|\delta-Z^0|\le C\delta\,\omega(\delta)$, so $\delta\asymp Z^0$.

\emph{Barriers.} Let $\psi_\pm(0)=0$, $\psi'_\pm(s)=\exp\bigl(\pm K\int_0^sB\bigr)$, so $\psi''_\pm=\pm KB\psi'_\pm$, and
\[
W_-=c_1\bigl(\psi_+(\delta)-|Z'|^2\bigr),\qquad W_+=C_1\bigl(\psi_-(\delta)+|Z'|^2\bigr).
\]
Since $\tilde L\psi(\delta)=\psi'(\delta)\tilde L\delta+\psi''(\delta)\tilde G(d\delta,d\delta)$ and $|\tilde L|Z'|^2|\le C'$,
\[
\tilde LW_-\ge c_1\bigl[\psi'_+(K\lambda/4-C)B-C'\bigr],\qquad\tilde LW_+\le C_1\bigl[-\psi'_-(K\lambda/4-C)B+C'\bigr].
\]
Choose $K$ with $K\lambda/4-C\ge2C'$; then choose $\delta_1\le\varrho_1^2/4$ so small that $K\int_0^{\delta_1}B\le\ln2$, which is possible exactly because $\omega$ is Dini. Then $\psi'_\pm\in[\frac12,2]$ on $[0,\delta_1]$, $\psi_\pm(s)\in[s/2,2s]$, $\tilde LW_-\ge0$ and $\tilde LW_+\le0$ on the collar $U=\{0<\delta<\delta_1,\ |Z'|<\varrho_1\}$.

\emph{Comparison.} On $\{\delta=\delta_1,\ |Z'|\le\varrho_1\}$, the height above the lower face lies in $[\delta_1/2,2\delta_1]$ and the width in $[\frac12,\frac32]$; integrating $\partial_Tu=Nf$ between the relative heights $\varepsilon_0$ and $2\varepsilon_0$ gives $\tilde u\ge c\varepsilon_0$ at the latter, since $u\ge0$, $N$ is bounded below, and Proposition~\ref{prop:grW}(b) gives $f\ge C^{-1}/w$ on this interval of length $\varepsilon_0w$; then a Harnack chain (H1) along the fiber down to height $\delta_1/2$, of length bounded in terms of $\delta_1$, gives $\tilde u\ge c_2$ on the top of the collar, with $c_2$ depending on $\delta_1$. Take $c_1=c_2/(2\delta_1)$ and $C_1=\max(2/\delta_1,\varrho_1^{-2})$. On the face $\{\delta=0\}$, $W_-\le0=\tilde u\le W_+$; on the sides $|Z'|=\varrho_1$, $W_-\le c_1(2\delta_1-\varrho_1^2)<0<\tilde u$ and $W_+\ge C_1\varrho_1^2\ge1>\tilde u$; on the top, $W_-\le2c_1\delta_1=c_2\le\tilde u$ and $W_+\ge C_1\delta_1/2\ge1$. All functions are continuous on $\bar U$ ($\tilde u$ by Proposition~\ref{prop:grH}, no contact over the disc) and $C^2$ in $U$, and $\tilde L(W_--\tilde u)\ge0\ge\tilde L(W_+-\tilde u)$. The weak maximum principle~\cite[Thm~3.1]{GT01} gives $W_-\le\tilde u\le W_+$ in $U$. On $Z'=0$: $c_1\delta\le\tilde u\le C_1\delta$, and $\delta\in[Z^0/2,2Z^0]$, so $u\asymp d/w_0$ for $d\le\delta_1w_0/4$ on the fiber over $y_0$, with constants independent of $y_0$.
\end{proof}

\begin{remark}[Lipschitz faces in contact]\label{rem:grWlip}
Without Dini the lower bound of Theorem~\ref{thm:grW} can fail at contact. On the flat cylinder of length $1$ with $\rho=1$, take $E=\{0\}\cup\{2^{-j}:j\ge3\}$, $a_-=\frac12+m\operatorname{dist}(x,E)$ and $a_+=\frac12+c\operatorname{dist}(x,0)$, $0<m<c<1$. The only contact point is $x=0$. At $x_j=2^{-j}$ the lower face is the salient corner $t-\frac12=m|x-x_j|$ at a positive distance from the upper face, and the local upper comparison in the proof of Proposition~\ref{prop:grKp} gives $u(\frac12+t,x_j)\le C_jt^{\beta''}$ with $\beta''>1$. By Proposition~\ref{prop:grW}(a), $f(\frac12+t,x_j)\le C\,C_jt^{\beta''-1}$, so there are points $(\frac12+t_j,x_j)$ with $t_j<2^{-j}$ and $f<1/j$, which tend to the contact point, while $\sup f=\infty$ near it (Remark~\ref{rem:grcontact}).
\end{remark}

\emph{Credit.} Harnack chains, boundary decay and the Dini barrier are classical (see the credit at the end of \S\ref{sec:gr7-2}). Two points are specific to this problem. First, $z=1/f$, $f=du(X)$, solves a linear uniformly elliptic equation with bounded coefficients once the tilt is bounded (Lemma~\ref{lem:H}); so Harnack for $z$ gives Harnack for $f$ by inversion, and (H2) is available at every scale. Second, the problem is invariant under rescaling, which reduces contact to fibers of width $1$.

\subsection{Affine limits on thin fibers}\label{sec:gr7-4}
Theorem~\ref{thm:grW} gives the size of $d\tau^*$ near contact. For $C^1$ faces, Dini or not, more is true: seen at the scale of its width, to leading order a thin fiber does not remember anything of the problem except its two end points, and $\tau^*$ climbs \emph{linearly} from $0$ to $1$. We also identify the first correction, which shows that the rate is sharp.

Let $a_\pm\in C^1(\Sigma)$ and let $\omega$ be a common modulus of continuity of $da_\pm$ in the charts of the atlas, that is $\omega(s)=\sup|da_\pm(y)-da_\pm(y')|$ over $|y-y'|\le s$. We take the charts, and the smaller charts in which fibers are centered, to be convex; then $\omega(ks)\le k\,\omega(s)$ for integers $k\ge1$. For a fiber with $w=w(y)>0$, let $p=dT-da_-(y)$, a covector at the lower end point $(a_-(y),y)$, conormal to the lower face there, and
\[
c(y)=\frac{\langle p,dw(y)\rangle}{\langle p,p\rangle},\qquad \epsilon(y)=w+|dw(y)|^2+\omega(w),
\]
with $\langle\cdot,\cdot\rangle=g^{-1}$ at that point. Since $p$ is uniformly timelike, $|c|\le C|dw|$. Below, $du$ is taken at height $s$ and $p$ at the lower end point; covectors at two points of a fiber are compared through their components in the chart $(T,y)$ adapted to the fiber, and $|\cdot|$ is the coordinate norm.

\begin{theorem}[Thin fibers between $C^1$ faces]\label{thm:grC1}
In setting \textup{(Gr)} with $a_\pm\in C^1(\Sigma)$, on every fiber with $w=w(y)>0$, at the point $(a_-(y)+sw,y)$:
\begin{enumerate}
\item[(a)] $\bigl|u-s+c\,s(1-s)\bigr|\le C\epsilon(y)$ for $0\le s\le1$;
\item[(b)] $\bigl|w\,du-(1-(1-2s)c)\,p+s\,dw\bigr|\le C_\eta\,\epsilon(y)$ for $\eta\le s\le1-\eta$, $0<\eta<\frac12$;
\item[(c)] if $\omega$ is Dini, then up to both faces, for $0<s<1$,
\[
|w\,du-p|\le C'\Bigl(w+|dw(y)|+\int_0^w\frac{\omega(\sigma)}\sigma\,d\sigma\Bigr).
\]
\end{enumerate}
Here $C$ depends only on the ambient data, the flow-chart data and $\delta_0$, $C_\eta$ also on $\eta$, and $C'$ also on $\omega$.
\end{theorem}

In particular $|u-s|\le C(w+|dw|+\omega(w))$ on the whole fiber, and $w\,du=p+O_\eta(w+|dw|+\omega(w))$ away from its ends. These errors are controlled by the width alone.

\begin{corollary}[Uniform affine limit at contact]\label{cor:grC1}
$|dw(y)|\le C(\sqrt w+\omega(\sqrt w))$, with $C$ as in Theorem~\textup{\ref{thm:grC1}(a)}. Hence, uniformly over all fibers of width $w$,
\[
\sup_{0\le s\le1}|u(a_-(y)+sw,y)-s|\le C\bigl(\sqrt w+\omega(\sqrt w)\bigr)\longrightarrow0\qquad(w\to0).
\]
For $C^{1,1}$ faces the rate is $O(\sqrt w)$, and the exponent $\frac12$ is optimal.
\end{corollary}

\begin{proof}
Let $r\le r_0$ and move from $y$ by $r$ in the direction $-\nabla w$ of the chart: $0\le w-r|dw(y)|+2r\,\omega(r)$, so $|dw(y)|\le w/r+2\omega(r)$. Take $r=\sqrt w$ if $\sqrt w\le r_0$; otherwise the bound is trivial. For the optimality, on the flat cylinder with $\rho$ constant let $0<m<1$ and, near $x=0$, $a_-=\frac12+mx$, $a_+=a_-+x^2$, both extended smoothly with $a_+>a_-$ for $x\ne0$ and uniformly spacelike. There $p=dt-m\,dx$, $dw=2x\,dx$ and $c=2mx/(1-m^2)$, so Theorem~\ref{thm:grC1}(a) at $s=\frac12$, $x>0$, gives $u=\frac12-\frac{m}{2(1-m^2)}\sqrt w+O(w)$.
\end{proof}

The correction $c\,s(1-s)$ comes from measuring heights along the lines of $X$: it vanishes when $dw$ is orthogonal to the conormal $p$. By Propositions~\ref{prop:grN} and~\ref{prop:grNp}, the gradient statement cannot be extended to the ends of the fibers for general $C^1$ faces, already for disjoint ones. (For Proposition~\ref{prop:grNp}, translate its lower face so that it takes values in $(0,1)$ and let $a_+=a_-+h$ with $h\downarrow0$. Then $w=h$, $dw=0$ and $\omega$ is fixed, and the local comparison of that proof, in a disc of radius less than $h/4$, still gives $du\to0$ along a sequence tending to the vertex; there $|w\,du-p|\to|p|>0$, although $h+\omega(h)\to0$.) Statement (c) says that Dini is again enough.

\begin{proof}[Proof of Theorem~\ref{thm:grC1}(a)]
\emph{Idea.} After dilation by $1/w$ the two faces are hyperplanes up to a small error which grows quadratically with the distance to the fiber. We compare $u$ with an explicit first-order model of the solution between hyperplanes, on a region that is large in the dilated picture; the quadratic growth is absorbed by a quadratic barrier.

If $\epsilon(y)\ge\epsilon_1$ for a fixed $\epsilon_1>0$, (a) is trivial, so we assume $\epsilon=\epsilon(y)\le\epsilon_1$, with $\epsilon_1$ small, chosen below. Constants $C$, $\lambda$ depend only on the ambient data, the flow-chart data and $\delta_0$.

\emph{Rescaling.} Use the map $\Phi$ and the notation of the proof of Theorem~\ref{thm:grW}, with $y=0$ in the chart and $w_0=w(y)$. The dilated solution $\tilde u$ satisfies $\tilde L\tilde u=0$, $\tilde L=\tilde G^{ij}(Z,d\tilde u)\partial_{ij}+\tilde\beta^i\partial_i$, where $\tilde G\ge\lambda$, $|\tilde\beta|\le Cw_0$, and $\tilde G(Z,\xi)=2n\otimes n-\tilde g^{-1}$, $n=\xi^\sharp/\sqrt{q(\xi)}$, is homogeneous of degree $0$ in $\xi$. Let
\[
\mathsf P=Z^0-da_-(0)\cdot Z',\qquad\mathsf Q=dw(0)\cdot Z',
\]
so $d\mathsf P=p$; write $\mathsf q=d\mathsf Q$, so $|\mathsf q|=|dw(0)|\le\sqrt\epsilon$. By the mean value theorem and $\omega(w_0|Z'|)\le(1+|Z'|)\omega(w_0)$,
\begin{equation}\label{eq:grC1f}
\begin{aligned}
\mathsf P&=O\bigl(\epsilon(1+|Z'|^2)\bigr)&&\text{on the lower face},\\
\mathsf P&=1+\mathsf Q+O\bigl(\epsilon(1+|Z'|^2)\bigr)&&\text{on the upper face}.
\end{aligned}
\end{equation}
We work on $V=\{Z\in\tilde\Omega:|Z'|<\kappa/\sqrt\epsilon\}$. Its physical radius is $w_0\kappa/\sqrt\epsilon\le\kappa\sqrt{w_0}$, so $V$ lies over the chart for $\kappa$ small. On $V$, $|\mathsf Q|\le\kappa$, and by \eqref{eq:grC1f}, if $\kappa$ and then $\epsilon_1$ are small, all widths lie in $[\frac12,\frac32]$ and $-\frac12\le\mathsf P\le\frac32$. We fix $\kappa$, and take $\epsilon_1\le\kappa^2$.

\emph{The model.} Let $c=c(y)$ and
\[
\mathsf U=\mathsf P-\mathsf Q\mathsf P-c\,\mathsf P(1-\mathsf P).
\]
Let $G_0=\tilde G(0,p)$, the coefficients at the lower end point and at $p$. From $n=p^\sharp/\sqrt{\langle p,p\rangle}$ one gets $G_0(p,p)=\langle p,p\rangle$ and $G_0(p,\mathsf q)=\langle p,\mathsf q\rangle$, hence
\[
G_0^{ij}\partial_{ij}\mathsf U=-2G_0(p,\mathsf q)+2c\,G_0(p,p)=0 .
\]
So $c$ is exactly the constant that makes $\mathsf U$, the first-order model, a solution of the frozen equation; it takes the values $0$ and $1$ on the two approximating hyperplanes up to quadratic errors. Moreover $|D^2\mathsf U|\le C|\mathsf q|$ and $|d\mathsf U-p|\le C|\mathsf q|(1+|Z'|)\le C(\sqrt{\epsilon_1}+\kappa)$, which is small. By \eqref{eq:grC1f}, $\mathsf U=O(\epsilon(1+|Z'|^2))$ on the lower face, and on the upper face, using $(1+\mathsf Q)(1-\mathsf Q)=1-\mathsf Q^2$ and $|c\,\mathsf Q|\le C|\mathsf q|^2|Z'|$,
\[
\mathsf U=1-\mathsf Q^2+c\,\mathsf P\,\mathsf Q+O\bigl(\epsilon(1+|Z'|^2)\bigr)=1+O\bigl(\epsilon(1+|Z'|^2)\bigr).
\]
Thus $v=\tilde u-\mathsf U$ satisfies $|v|\le C\epsilon(1+|Z'|^2)$ on both faces.

\emph{The equation for $v$.} We have $\tilde Lv=-(\tilde G(Z,d\tilde u)-G_0)^{ij}\partial_{ij}\mathsf U-\tilde\beta\cdot d\mathsf U$. Both $d\tilde u$ and $d\mathsf U$ have bounded tilt and $|d\mathsf U|\ge C^{-1}$. As $\tilde G$ is homogeneous of degree $0$ and smooth in the open cone, and $\bigl|\xi/|\xi|-\xi'/|\xi'|\bigr|\le2|\xi-\xi'|/|\xi'|$,
\[
|\tilde G(Z,d\tilde u)-\tilde G(Z,d\mathsf U)|\le C|dv|,\qquad|\tilde G(Z,d\mathsf U)-G_0|\le C(w_0+|\mathsf q|)(1+|Z'|).
\]
(No lower bound on $|d\tilde u|$ is needed.) Multiplying by $|D^2\mathsf U|\le C|\mathsf q|$, and writing the term bounded by $C|\mathsf q||dv|$ as $e\cdot dv$ with a bounded measurable field $e$, $|e|\le C|\mathsf q|$, we get
\begin{equation}\label{eq:grC1v}
L'v=h,\qquad L'=\tilde L+e\cdot\partial,\qquad|h|\le C\epsilon(1+|Z'|),
\end{equation}
where the drift of $L'$ is at most $C(w_0+|\mathsf q|)\le C\sqrt\epsilon$.

\emph{Barrier.} Let $\mathsf g=1+(1+\mathsf P)(2-\mathsf P)$. On $V$, $1\le\mathsf g\le4$, $|d\mathsf g|\le C$, and $\mathsf g$ has second derivative $-2$ in $\mathsf P$. Put $\mathsf B=A\epsilon\,(K+|Z'|^2)\,\mathsf g$. Since $\tilde G(p,p)\ge\lambda|p|^2\ge\lambda$ and $|L'\mathsf P|\le C\sqrt\epsilon$,
\[
\frac{L'\mathsf B}{A\epsilon}\le C(1+\sqrt\epsilon|Z'|)+C|Z'|+(K+|Z'|^2)(C\sqrt\epsilon-2\lambda)\le-\tfrac\lambda2(K+|Z'|^2)
\]
for $K$ large, then $\epsilon_1$ small: the concavity in $\mathsf P$ beats the growth in $Z'$. So for $A$ large, $L'\mathsf B\le-|h|$ in $V$, $\mathsf B\ge|v|$ on the two faces, and on the side $|Z'|=\kappa/\sqrt\epsilon$, where $|v|\le C$ and $\mathsf B\ge A\kappa^2$, also $\mathsf B\ge|v|$. As there is no contact over $\bar V$, $v$ is continuous on $\bar V$ (Proposition~\ref{prop:grH}) and smooth inside. The weak maximum principle~\cite[Thm~3.1]{GT01} gives
\begin{equation}\label{eq:grC1b}
|\tilde u-\mathsf U|\le C\epsilon(1+|Z'|^2)\qquad\text{on }V.
\end{equation}
On $Z'=0$ we have $\mathsf P=s$ and $\mathsf U=s-c\,s(1-s)$, which is (a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grC1}(b)]
Proposition~\ref{prop:grW}(a),(b) and Harnack chains (H2) give $C_\eta^{-1}\le wf\le C_\eta$ at relative heights in $[\eta/2,1-\eta/2]$. So the statement is trivial if $\epsilon\ge\epsilon_1$. Otherwise let $B$ be the ball of radius $c_0\eta$ centered at $Z=(s,0)$, with $c_0$ small. The same bounds on the neighboring fibers show that $d\tilde u$ stays in a compact subset of the cone on $B$, depending on $\eta$. The equation $\partial_i(\sqrt{|\tilde g|}\,\tilde\rho\,A^i(Z,d\tilde u))=0$ is then uniformly elliptic on $B$; differentiating it, the De Giorgi--Nash theorem~\cite[Thm~8.24]{GT01} bounds a H\"older norm of $d\tilde u$ on $\frac12B$ by $C_\eta$. So the second-order coefficients of $L'$ in \eqref{eq:grC1v} have a uniform modulus of continuity, and the interior $W^{2,m}$ estimate~\cite[Thm~9.11]{GT01}, with $m>D$, gives by \eqref{eq:grC1b}
\[
|dv(s,0)|\le C_\eta\bigl(\sup_{\frac12B}|v|+\sup_{\frac12B}|h|\bigr)\le C_\eta\,\epsilon .
\]
Finally $d\mathsf U=(1-(1-2s)c)\,p-s\,\mathsf q$ at $(s,0)$, and the components of $d\tilde u$ are those of $w\,du$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grC1}(c)]
Let $\epsilon_D=w+|dw(y)|+\int_0^w\omega(\sigma)\,d\sigma/\sigma$. If $\epsilon_D$ is not small, use Theorem~\ref{thm:grW}. Since $\omega(w)\le2\omega(w/2)\le\frac2{\ln2}\int_{w/2}^w\omega(\sigma)d\sigma/\sigma$, we have $\omega(w)+\epsilon(y)\le C\epsilon_D$, and \eqref{eq:grC1b} gives $|\tilde u-\mathsf P|\le C\epsilon_D$ for $|Z'|\le1$. We improve this near the lower face to an estimate proportional to the height.

\emph{Barriers.} Let $\delta$ be the regularized distance of the proof of Theorem~\ref{thm:grW}. The rescaled face has modulus $\tilde\omega(\sigma)=\omega(w_0\sigma)$, and $\tilde\omega(1)\le C\epsilon_D$ is small, so $\delta$ is defined on $\mathcal V=\{0<\delta<\frac14,\ |Z'|<\frac12\}\subset\tilde\Omega$, with
\[
|\tilde L\delta|\le C_1b(\delta),\quad b(\sigma)=w_0+\frac{\tilde\omega(\sigma)}\sigma,\quad\int_0^{1/4}b\le\epsilon_D,\quad\tilde G(d\delta,d\delta)\ge\frac\lambda4,\quad|\delta-\mathsf P|\le C\epsilon_D .
\]
Let $\psi_\pm(0)=0$, $\psi_\pm'(\sigma)=\exp(\pm k\int_0^\sigma b)$ with $k=12C_1/\lambda$, so that $|\psi_\pm(\sigma)-\sigma|\le C\epsilon_D\sigma$, and let
\[
W_\pm=\psi_\mp(\delta)\pm\mu\bigl[|Z'|^2+N_B(\delta-\delta^2)\bigr],\qquad\mu=A'\epsilon_D .
\]
With $|\tilde L|Z'|^2|\le C_2$ and $N_B=2C_2/\lambda$,
\[
\tilde LW_+\le-\psi_-'(\delta)\Bigl(\frac{k\lambda}4-C_1\Bigr)b+\mu\Bigl[C_2+N_B\Bigl(C_1b-\frac\lambda2\Bigr)\Bigr]\le(-C_1+\mu N_BC_1)\,b\le0
\]
once $\psi'_-\ge\frac12$ and $\mu N_B\le1$; likewise $\tilde LW_-\ge0$. On the face, $W_-\le0=\tilde u\le W_+$. On $|Z'|=\frac12$ the bracket is at least $\frac14$ and on $\delta=\frac14$ it is at least $\frac3{16}N_B$, while $|\tilde u-\psi_\mp(\delta)|\le C\epsilon_D$; so $W_-\le\tilde u\le W_+$ there if $A'$ is large. By the maximum principle,
\begin{equation}\label{eq:grC1d}
|\tilde u-\delta|\le C\epsilon_D(\delta+|Z'|^2)\qquad\text{on }\mathcal V.
\end{equation}

\emph{Gradient.} Let $x$ lie on $Z'=0$ with $d=\delta(x)\le\frac18$, and let $\ell$ be the affine function with $\ell(x)=d$, $d\ell=d\delta(x)$. On the ball $B'$ of radius $c_0d$ about $x$, $|D^2\delta|\le C\tilde\omega(d)/d$ gives $|\delta-\ell|\le C\epsilon_Dd$, so $|\tilde u-\ell|\le C\epsilon_Dd$ by \eqref{eq:grC1d}, and $|\tilde L(\tilde u-\ell)|=|\tilde\beta\cdot d\ell|\le Cw_0$. By Theorem~\ref{thm:grW}, $d\tilde u$ stays in a fixed compact subset of the cone on $B'$. Dividing $\tilde u-\ell$ by $d$ keeps the error of order $\epsilon_D$, and its gradient in the coordinates rescaled by $d$ is exactly the gradient difference that we need. After dilating $B'$ to unit size, the argument of (b) gives $|d\tilde u(x)-d\delta(x)|\le C\epsilon_D$. Since $d\delta(x)=(dZ^0-d\tilde a_\delta)/(1+\partial_\sigma\tilde a_\sigma|_{\sigma=\delta})=p+O(\tilde\omega(d))$, this proves (c) on the part of the fiber near the lower face. Reversing time gives $w\,du=dT-da_+(y)+O(\epsilon_D)=p+O(\epsilon_D)$ near the upper face, and (b) covers the middle.
\end{proof}

\emph{Credit.} Between two nearly touching perfect conductors the leading term of the gradient, the difference of the two boundary values divided by the width, and the comparison function $(T-a_-)/w$ are classical; see~\cite{CLX20} for $C^{1,\alpha}$ inclusions,~\cite{CS18} for a Finsler $p$-Laplacian, and the survey~\cite{DY26}. For the $p$-Laplacian, $p>1$, and $C^{1,\gamma}$ inclusions whose gap, less its minimum, is bounded below by a multiple of $|x'|^{1+\gamma}$ (their condition~(1.12)), touching ones included,~\cite[Proposition~2.3(ii)]{DX26} gives this leading term of the gradient in the neck wherever the gap is positive, up to the faces, with a quantified remainder. What is specific here is the Lorentzian operator, for which uniform ellipticity comes from Theorem~\ref{thm:grG}(3); contact along an arbitrary set; faces that are only $C^1$, or $C^{1,\mathrm{Dini}}$ for the statement up to the faces; and the explicit first correction, with the sharp rate it gives.

\clearpage
\part{Densities bounded above and below}
\section{Duality with causal currents}\label{sec:current}
For a density that is only measurable, the equation may fail, and we replace it by a dual problem. Its unknown is a causal current: a flow of mass along causal curves with free endpoint measures. When $\rho>0$ almost everywhere, optimality forces almost every arc to run from the lower face to the upper one (Proposition~\ref{prop:cu5-3}). We show that a maximizer is always carried by a family of causal trajectories along which it is the time parameter (Theorem~\ref{thm:cuR}), that the associated causal current solves the dual problem (Theorem~\ref{thm:cuD}), and that its deficit of entropy against a competitor of finite entropy is a sum of three non-negative terms read along the trajectories (Theorem~\ref{thm:cuK}). As consequences, the maximizer is unique $\mu$-almost everywhere for every $\rho\ge0$ (Corollary~\ref{cor:cu6-2}) and depends on the density in a stable way (Theorem~\ref{thm:dstab}); an exact criterion for two densities to have the same leaves is in Appendix~\ref{sec:cu7}.

The singular part $S$ of the optimal current, its \emph{defect}, separates the variational problem from the weak Euler--Lagrange equation: if $\rho>0$ almost everywhere, the equation holds exactly when $S=0$ (Proposition~\ref{prop:cu5-2}). The defect is introduced in \S\ref{sec:cu5} and studied in Sections~\ref{sec:cu5bis} and~\ref{sec:cuone}. The rest of Part~II rests on this section, which works in full generality: the geometry of setting (G), a measurable density $\rho\ge0$ of finite entropy, and a BV maximizer.

Throughout, $\mathcal R=J^+(\Sigma_0)\cap J^-(\Sigma_1)$ is as in setting (G), and $\mu=\rho\,d\mathrm{vol}_g$ is a probability with $\rho\ge0$ measurable and $\rho|\ln\rho|\in L^1$ (conventions: $0\ln0=0$, and $\mathcal F(U)=\int F(\nabla U)\,d\mu$ is an integral against $\mu$, so no product $0\cdot(-\infty)$ occurs). Let $s$ be a maximizer of $\mathcal S_\rho$ on $\mathcal M_D$ (it exists by Lemma~\ref{lem:cu1-0} and is unique $\mu$-a.e.\ by Corollary~\ref{cor:cu6-2}), $p=\nabla s$ and $A=A(p)=p^\sharp/q(p)$. At this stage $A$ is needed only $\mu$-almost everywhere, and finiteness of the entropy puts $p$ in the open cone there; after Lemma~\ref{lem:cu1-1} we fix a Borel set $G$ of full $\mu$-measure on which these formulas hold pointwise.

\subsection{Envelopes and monotone representatives}\label{sec:env}
Functions of $\cM_D$ are defined up to null sets. For $\tau\in\cM_D$ and $y\in\cR^\circ$, the upper and lower \emph{envelopes} of $\tau$ are
\[
\tau^+(y)=\lim_{t\to0}\operatorname*{ess\,sup}_{B_t(y)}\tau,\qquad\tau_-(y)=\lim_{t\to0}\operatorname*{ess\,inf}_{B_t(y)}\tau .
\]
For $\tau\in\cM_D$ and $y\in\cR^\circ$, a small ball $B\subset B_t(y)$ with $\bar B\subset I^-(y)$ gives $\tau(y)\ge\sup_B\tau\ge\operatorname{ess\,inf}_{B_t(y)}\tau$, so $\tau_-\le\tau\le\tau^+$ \emph{everywhere} in $\cR^\circ$ (the \emph{envelope inequality}); since $\bar B\subset I^-(z)$ for $z$ near $y$, also $\tau_-(y)\ge\operatorname{ess\,sup}_B\tau$, and symmetrically in the future. We call this the ball bound. Recall three facts: the polar $\sigma=dD\tau/d|D\tau|$ is a future causal covector $|D\tau|$-a.e.; $F(\nabla\tau^*)\in L^1(\rho\,d\mathrm{vol}_g)$ since $\cS_\rho[\tau^*]>-\infty$, hence $F(\nabla\tau^*)\in L^1_{\mathrm{loc}}(O,d\mathrm{vol}_g)$ on every open set $O$ where $\rho$ is bounded below; $F$ is strictly concave on $\mathcal C$, with $D^2(\ln q)_p[\xi,\xi]=-2a^2+2q(\eta)/q(p)$ for $\xi=ap+\eta$, $\eta\perp_gp$.

\begin{lemma}[Flat points]\label{lem:Dif}
Let $g$ be continuous, let $\rho>0$ almost everywhere, and let $\tau^*$ be a maximizer with finite value of $\cS_\rho$; $\nabla\tau^*$ is the density of the absolutely continuous part of $D\tau^*$ in charts. For almost every $x\in\cR^\circ$, $p_0=\nabla\tau^*(x)\in\mathcal C$ and $\sup_{|y-x|\le r}|\tau^{*\pm}(y)-\tau^*(x)-p_0(y-x)|=o(r)$. In particular $\tau^*$ is differentiable in the ordinary sense almost everywhere.
\end{lemma}

\begin{proof}
By the Calder\'on--Zygmund theorem and the estimate in its proof (\cite{AFP00}, Theorem~3.83, applied on balls of radius $2r$), $w_r(y)=(\tau^*(x+ry)-\tau^*(x))/r\to\ell(y)=p_0\cdot y$ in $L^1(B_2)$ for a.e.\ $x$, and $p_0\in\mathcal C$ a.e. Let $e$ be future timelike for $g(x)$ and $c_g\ge2$ such that the closed Euclidean ball $\bar B(c_ge,1)$ lies in the open future cone of $g(x)$. For $|y|\le1$ and small $s$, $B_s(y-c_gse)\subset I^-(y)$ for the rescaled metric, and the ball bound gives $w_r^\pm(y)\ge\ell(y)-(c_g|e|+1)s|p_0|-\|w_r-\ell\|_{L^1(B_2)}/|B_s|$. Take $s=s_r\to0$ with $\|w_r-\ell\|_{L^1}s_r^{-D}\to0$; the upper bound is symmetric, and the envelope inequality passes from the envelopes to $\tau^*$.
\end{proof}

\subsection{First variation}\label{sec:cu1}

Notation as in Section~\ref{sec:found}: \(\mathcal C\) is the open future cone of covectors, \(q(p)=g^{-1}(p,p)\), \(F=\frac12\ln q\) (\(-\infty\) off \(\mathcal C\)), and \(|Y|=\sqrt{g(Y,Y)}\) for future causal \(Y\). We use the adapted time \(T\) of Lemma~\ref{lem:Tadapt}, and \(h\) is a fixed Riemannian metric near \(\bar{\mathcal R}\). We use the pointwise duality \eqref{eq:ptdual}: \(F(p)\le p(Y)-1-\ln|Y|\) for \(p\in\overline{\mathcal C}\) and future timelike \(Y\), with equality if and only if \(Y=A(p)\). To avoid two norms, \(h:=\iota^*\mathrm{eucl}\) for the embedding \(\iota\) of Lemma~\ref{lem:cu2-2}; all masses, lengths and ``constant speed'' refer to \(h\).

\begin{lemma}[Representatives]\label{lem:cu1-1} Let \(U\in\mathcal M_D\). Put \(\bar U=U^+\) on \(\mathcal R^\circ\), with the upper envelope of \S\ref{sec:env}. There \(U^+(x)=\lim_{t\to0}\operatorname{ess\,sup}_{B_t(x)}U\); it equals \(\inf\{U(z):z\in I^+(x)\cap\mathcal R^\circ\}\) for a monotone representative. In particular \(U^+\) does not depend on the monotone representative, \(\bar U=0\) on \(\Sigma_0\) and \(\bar U=1\) on \(\Sigma_1\). Then \(\bar U\) is Borel (upper semicontinuous on \(\mathcal R^\circ\)), non-decreasing along every future causal curve in \(\bar{\mathcal R}\), and equal to \(U\) a.e. There is a Borel set \(G_U\subset\mathcal R^\circ\) of full volume where \(\bar U\) is differentiable in the ordinary sense, with differential \(\nabla U\in\overline{\mathcal C}\). \end{lemma}

\begin{proof}\emph{The formula for \(U^+\).} For \(z\gg x\) and small \(t\), \(B_t(x)\subset I^-(z)\), so \(U^+(x)\le U(z)\). Conversely, \(B_t(x)\) contains a ball inside \(I^+(x)\), so \(\operatorname{ess\,sup}_{B_t(x)}U\ge\operatorname{ess\,inf}_{I^+(x)}U=\inf_{I^+(x)}U\); the last equality holds because, for \(z\in I^+(x)\), \(U\le U(z)\) on the non-empty open set \(I^+(x)\cap I^-(z)\). Upper semicontinuity: if \(U(z)<c\) for some \(z\gg x\), then \(z\gg x'\) for \(x'\) near \(x\). Monotonicity: \(x\le y\) gives \(I^+(y)\subset I^+(x)\), and the faces are acausal. The a.e. equality and the a.e. differentiability come from the proof of Lemma~\ref{lem:Dif}. That proof uses only \(U\in BV\), its monotonicity and Calder\'on--Zygmund; maximality enters only through \(p_0\in\mathcal C\). It gives the \(o(r)\) bound for both envelopes, so \(\bar U\) is differentiable at a.e. \(x\) with differential \(\nabla U(x)\), which lies in \(\overline{\mathcal C}\) (polar of \(DU\), Lemma~\ref{lem:BV}). Take \(G_U\) to be the complement of a Borel null set that contains the bad points. We fix a Borel version of \(\nabla U\) equal to the ordinary differential at every point of \(G_U\); this matters because currents may charge volume-null sets. \end{proof}

Write \(\bar s\), and \(G\subset G_s\cap\{\rho>0\}\cap\{p\in\mathcal C\}\) for a Borel set of full \(\mu\)-measure. Here \(p\in\mathcal C\) \(\mu\)-a.e. because \(\mathcal F(s)>-\infty\). On \(G\), \(p(A)=1\) and \(A\) is future timelike.

\begin{lemma}[First variation]\label{lem:cu1-2} For every \(U\in\mathcal M_D\), \(\int\nabla U(A)\,d\mu\le1\) (the integrand is \(\ge0\)). In particular \(\int|A|_h\,d\mu<\infty\). \end{lemma}

\begin{proof}\(s_t=(1-t)s+tU\in\mathcal M_D\) and \(\nabla s_t=(1-t)p+t\nabla U\). For \(P\in\mathcal C\) and \(w\in\overline{\mathcal C}\), \(q(P+w)\ge q(P)\), so \(F(\nabla s_t)\ge F(p)+\ln(1-t)\). The quotient \((F(\nabla s_t)-F(p))/t\) is therefore \(\ge\ln(1-t)/t\ge-2\) for \(t\le\frac12\), and it tends to \(\nabla U(A)-1\) pointwise. Fatou, with \(\mathcal S_\rho[s_t]\le\mathcal S_\rho[s]\) (the \(\ln\rho\) terms cancel), gives the inequality. Take \(U=T\), and use \(dT(Y)\ge c|Y|_h\) for future causal \(Y\) on \(\bar{\mathcal R}\). \end{proof}

\subsection{The optimal current}\label{sec:cu2}

\begin{definition}\label{def:cuJ} \(\mathscr J\) is the set of finite \(T M\)-valued Radon measures \(J\) on \(\bar{\mathcal R}\) whose polar is future causal \(|J|\)-a.e., and such that for probabilities \(\pi_\pm\) on \(\bar{\mathcal R}\), \[\textstyle\int d\phi(dJ)=\int\phi\,d\pi_+-\int\phi\,d\pi_-\qquad(\phi\in C^\infty\text{ near }\bar{\mathcal R}).\] Write \(J=b_J\mu+J^\perp\) (Lebesgue decomposition relative to \(\mu\)). \(J\) is \emph{optimal} if \(b_J=A\) \(\mu\)-a.e. \end{definition}

\begin{proposition}\label{prop:cu2-1} There is an optimal current. \end{proposition}

\begin{proof}\emph{What has to be shown.} Optimal means here that the density of \(J\) with respect to \(\mu\) is \(A\); the variational meaning comes in \S\ref{sec:cu4}. We first construct \(J\) with \(J-A\mu\) future causal, which leaves open the possibility of extra absolutely continuous mass. The saturation argument in the proof of Theorem~\ref{thm:cuR}(a), which starts from precisely this weaker condition, excludes it. Lemmas~\ref{lem:cu2-2} and~\ref{lem:cu2-3} hold for every \(J\in\mathscr J\), so the argument is not circular.

\emph{Construction.} Let \(E=C(\bar{\mathcal R};T^*M)\oplus C(\bar{\mathcal R})^2\). Its cone \(P\) consists of the sections with values in the closed future cone \(\overline{\mathcal C}\), together with two non-negative functions. \(F_0=\{(d\phi,\phi-a,b-\phi)\}\) is a subspace, with \(\phi\) smooth near \(\bar{\mathcal R}\) and \(a,b\in\mathbb R\). On it put \(L=b-a-\int d\phi(A)\,d\mu\); it is well defined, since the sum of the last two components is \(b-a\). \emph{Positivity on \(F_0\cap P\):} \(d\phi\in\overline{\mathcal C}\) on \(\bar{\mathcal R}\) makes \(\phi\) non-decreasing along causal curves of \(\bar{\mathcal R}\), and \(a\le\phi\le b\). If \(b>a\), Lemma~\ref{lem:cu1-2} for \(U=(\phi-a)/(b-a)\in\mathcal M_D\) gives \(L\ge0\). If \(b=a\), then \(\phi\equiv a\) on \(\bar{\mathcal R}\), so \(d\phi=0\) there and \(L=0\). \emph{Interior point:} \(e=(dT,T+1,2-T)\in F_0\) is interior to \(P\). The functional \(\mathfrak p(z)=\inf\{L(y):y\in F_0,\ y\ge z\}\) is finite (take \(y=\lambda e\), and use the bound \(L(y)\ge-\lambda L(e)\) when \(y\ge-\lambda e\)), sublinear, and equal to \(L\) on \(F_0\). A Hahn--Banach extension \(\Lambda\le\mathfrak p\) is positive (\(\Lambda(-z)\le\mathfrak p(-z)\le0\) for \(z\ge0\)), hence bounded. By Riesz, \(\Lambda=(\tilde S,\pi_1,\pi_2)\): \(\tilde S\) is a \(TM\)-valued measure with polar in the dual cone (future causal vectors), and \(\pi_i\ge0\). Testing \(\phi=0\) gives \(\pi_1(\bar{\mathcal R})=\pi_2(\bar{\mathcal R})=1\), and \(a=b=0\) gives \(J:=A\mu+\tilde S\in\mathscr J\) with \(\pi_+=\pi_2\), \(\pi_-=\pi_1\). The saturation chain in the proof of Theorem~\ref{thm:cuR}(a) uses only \(J\in\mathscr J\) and \(J-A\mu\) future causal; it gives \(|\tilde S|(G)=0\), so \(b_J=A\). \end{proof}

\begin{lemma}[Acyclic decomposition]\label{lem:cu2-2} Every \(J\in\mathscr J\) is, after a smooth embedding \(\iota\) of a neighborhood of \(\bar{\mathcal R}\) into \(\mathbb R^N\), an acyclic normal 1-current. Let \(\Theta\) be the Borel space of injective Lipschitz curves \(\gamma:[0,1]\to\bar{\mathcal R}\) of constant Euclidean speed. There is a finite measure \(\eta\) on \(\Theta\) such that:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item \(J=\int\llbracket \gamma\rrbracket{}\,d\eta\) and \(|J|=\int\gamma_\#(|\dot\gamma|\,dr)\,d\eta\);
\item with \(\mathrm{end}_i(\gamma)=\gamma(i)\) for \(i=0,1\), \((\mathrm{end}_1)_\#\eta=(\partial J)^+\) and \((\mathrm{end}_0)_\#\eta=(\partial J)^-\), hence \(\eta(\Theta)\le1\);
\item \(\dot\gamma(r)=|\dot\gamma(r)|\,e_J(\gamma(r))\) for a.e. \(r\) and \(\eta\)-a.e. \(\gamma\), where \(e_J\) is the polar.
\end{enumerate}
So \(\eta\)-a.e. \(\gamma\) is future causal. \end{lemma}

\begin{proof}Normality: \(\iota_\#J\) has finite mass and boundary \(\pi_+-\pi_-\). \emph{Acyclicity:} let \(C\le\iota_\#J\) be a cycle (\(M(C)+M(\iota_\#J-C)=M(\iota_\#J)\), \(\partial C=0\)). The inequality \(|\iota_\#J|\le|C|+|\iota_\#J-C|\) holds as measures and the total masses agree, so it is an equality of measures. Strict convexity of the Euclidean norm then gives \(C=e_J|C|\), with \(|C|\le|J|\) supported in \(\iota(\bar{\mathcal R})\). Take \(\tilde T\) a compactly supported smooth extension of \(T\circ\iota^{-1}\): then \(0=\partial C(\tilde T)=\int dT(e_J)\,d|C|\). Since \(dT(e_J)>0\), \(C=0\). \emph{Decomposition:}~\cite[Thm.~C]{Smi93} (as restated after Definition~4.4 of~\cite{PS12}), or~\cite[Thm.~5.1]{PS12} for Ambrosio--Kirchheim currents; see also~\cite{ST17}. It gives \(\iota_\#J=T_\eta\), with \(M(T_\eta)=\int\ell\,d\eta\), \(\eta(1)=(\partial J)^+\), \(\eta(0)=(\partial J)^-\), and \(\eta\)-a.e. curve an arc. Since \(|J|\le\int\gamma_\#(|\dot\gamma|dr)\,d\eta\) and the total masses agree, the measures agree. Then \[\textstyle\iint\langle e_J(\gamma),\dot\gamma\rangle\,dr\,d\eta=\int\langle e_J,dJ\rangle=M(J)=\iint|\dot\gamma|\,dr\,d\eta,\] which forces \(\dot\gamma=|\dot\gamma|e_J(\gamma)\) a.e. (\(e_J\) is defined off a \(|J|\)-null set, which \(\eta\)-a.e. curve meets in an \(r\)-null set). The curves lie in \(\operatorname{supp}|J|\subset\iota(\bar{\mathcal R})\); pull them back by \(\iota\). \emph{Parametrized curves.} In~\cite[\S2.1]{PS12} one works with curves modulo reparametrization. Choose for each the constant-speed representative on \([0,1]\). Lengths of subarcs are Borel (suprema over rational subdivisions), so this choice is a Borel map into the Polish space \(C([0,1];\mathbb R^N)\), onto the Borel set of injective Lipschitz curves of constant speed. Velocities are taken as limits of Borel difference quotients, with a fixed value where the limit fails. This does not change \(\llbracket \gamma\rrbracket{}\). The measurability of the passage from curves modulo reparametrization to these representatives is checked at the end of the proof.

\emph{Borel forms.} \(\int\gamma_\#(\dot\gamma\,dr)\,d\eta\) is a finite vector measure that agrees with \(J\) on continuous forms (by the decomposition), hence on bounded Borel forms. Non-negative unbounded integrands follow by monotone convergence. All tests below (\(e_J\), \(\mathbf 1_G\,p\), \(\mathbf 1_{G_U}\nabla U\)) are of this kind.

\emph{Measurability of the representatives.} The set \(\mathcal A\) of injective Lipschitz constant-speed arcs is Borel in \(C([0,1];\mathbb R^N)\) (Lipschitz bound; injectivity via \(\min_{|r-r'|\ge1/n}|\gamma(r)-\gamma(r')|>0\); constant speed via \(\ell(\gamma|_{[0,r]})=r\ell(\gamma)\) for rational \(r\)). For each \(n\), the paths in the embedded compact set with Lipschitz constant \(\le n\) form a compact set \(K_n\), and the projection of \(K_n\) to curves modulo reparametrization is continuous (the distance of~\cite{PS12} on the quotient is at most the uniform one), with compact metrizable image. It is injective on the Borel set \(\mathcal A\cap K_n\), so by the Lusin--Souslin theorem~\cite[Thm.~15.1]{Kec95} it has there a Borel image and a Borel inverse; take the union over \(n\). \end{proof}

\begin{lemma}[Flux bound]\label{lem:cu2-3} For \(J\in\mathscr J\) and \(U\in\mathcal M_D\): \(\int_{G_U}\nabla U(dJ)\le\eta(\Theta)\le1\), and so \(\int\nabla U(b_J)\,d\mu\le1\). \end{lemma}

\begin{proof}At \(r\) with \(\gamma(r)\in G_U\), the chain rule gives \((\bar U\circ\gamma)'(r)=\nabla U(\dot\gamma(r))\). So \[\textstyle\int_{G_U}\nabla U(dJ)=\iint\mathbf 1_{G_U}(\gamma)(\bar U\circ\gamma)'\,dr\,d\eta\le\int(\bar U(\gamma(1))-\bar U(\gamma(0)))\,d\eta\le\eta(\Theta),\] using that \(\int f'\le f(1)-f(0)\) for monotone \(f\). On \(G_U\), \(\nabla U(dJ^\perp)\ge0\), and \(\mu(G_U^c)=0\). \end{proof}

\subsection{Trajectories parametrized by the entropic time}\label{sec:cu3}

The next theorem says that an optimal current is a family of causal trajectories for which the entropic time is a clock: along almost every trajectory it increases continuously from $0$ to $1$, and it stands still for a positive duration only on the parts carried by the singular part $S$. We record the first point $X_\gamma(h)$ at which the trajectory $\gamma$ reaches the level $h$, so an interior plateau produces a jump of $X_\gamma$. A trajectory and a level drawn independently then give a point of law $\mu$.

\emph{Idea.} A trajectory cannot gain more than one unit of time in total. On the other hand $p(A)=1$ on $G$, so $\int p(A)\,d\mu=1$: on average the trajectories must gain a full unit, and must gain it where they carry the absolutely continuous part $A\mu$. Every inequality in between is therefore an equality.

\begin{theorem}\label{thm:cuR} Let \(s\) be a maximizer and \(J\in\mathscr J\) with \(S:=J-A\mu\) a future causal measure (for instance \(J\) optimal, \(S=J^\perp\); or the current of Proposition~\ref{prop:cu2-1}), and \(\eta\) from Lemma~\ref{lem:cu2-2}. Then:

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \(\eta\) is a probability \(\Pi\). We have \((\partial J)^\pm=\pi_\pm\) and \(\pi_+\perp\pi_-\), and \(|S|(G)=0\): \(S\) is a future causal measure concentrated on the \(\mu\)-null set \(G^c\).
\item
  For \(\Pi\)-a.e. \(\gamma\), \(f_\gamma=\bar s\circ\gamma\) is absolutely continuous, \(f_\gamma(0)=0\), \(f_\gamma(1)=1\), and \(f_\gamma'=\mathbf 1_G(\gamma)\,p(\dot\gamma)\) a.e. Moreover \(A\mu=\int\gamma_\#(\mathbf 1_G(\gamma)\dot\gamma\,dr)\,d\Pi\) and \(S=\int\gamma_\#(\mathbf 1_{G^c}(\gamma)\dot\gamma\,dr)\,d\Pi\).
\item
  Let \(r_\gamma(h)=\min\{r:f_\gamma(r)\ge h\}\) and \(X_\gamma(h)=\gamma(r_\gamma(h))\), for \(h\in(0,1]\). This is jointly Borel on a Borel set of full \(\Pi\)-measure of good arcs, defined by the Borel conditions that \(\gamma\) is causal, \(f_\gamma(0)=0\), \(f_\gamma(1)=1\) and \(\int_0^1\mathbf 1_G(\gamma)\,p(\dot\gamma)\,dr=1\), since there \(\{r_\gamma(h)\le r_0\}=\{f_\gamma(r_0)\ge h\}\); it is extended by a convention elsewhere. Then \[\textstyle\int b\,d\mu=\iint_0^1 b(X_\gamma(h))\,dh\,d\Pi(\gamma)\quad(b\ge0\text{ Borel}),\qquad\bar s(X_\gamma(h))=h .\]
\item
  For \(\Pi\)-a.e. \(\gamma\) the following holds. The map \(h\mapsto X_\gamma(h)\) is non-decreasing for the causal order and of bounded variation. For a.e. \(h\), \(X_\gamma\) is differentiable at \(h\) with \(X_\gamma'(h)=A(X_\gamma(h))\). If \(|\{r:\gamma(r)\in G^c\}|=0\), then \(X_\gamma\) is absolutely continuous. Conversely, if this set has positive measure and \(f_\gamma\) has no plateau at either end (for instance if \(\rho>0\) a.e., by Proposition~\ref{prop:cu5-3}(a)), then \(X_\gamma\) is not absolutely continuous. 
\end{enumerate}
\end{theorem}

The arcs of Theorem~\ref{thm:cuR} play the role of the transport rays of Feldman and McCann~\cite[Definition~5]{FM02}; for Lorentzian graphs see~\cite{DFM26}, \S5.

\begin{proof}(a)--(b) Saturation. By Lemma~\ref{lem:cu2-2} for \(J\), and the chain rule on \(G\), \[\textstyle 1=\int_G p(A)\,d\mu\le\int_Gp(dJ)=\iint\mathbf 1_G(\gamma)\,f_\gamma'\,dr\,d\eta\le\int(f_\gamma(1)-f_\gamma(0))\,d\eta\le\eta(\Theta)\le1 .\] The first inequality is \(\int_Gp(dS)\ge0\), since \(p\) is timelike on \(G\) and \(S\) is future causal. It does not use \(S\perp\mu\), which is a conclusion: this is what makes Proposition~\ref{prop:cu2-1} non-circular. All the inequalities are therefore equalities. This gives three facts.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item \(\int_Gp(dS)=0\), absolutely continuous and singular parts of \(S\) included. Since \(p\) is timelike on \(G\) and \(S\) is causal, \(|S|(G)=0\), and \(S\perp\mu\). (The chain also works with \(G'=G_s\cap\{p\in\mathcal C\}\), so \(S\) does not charge \(G'\), even where \(\rho\) vanishes.)
\item \(\eta(\Theta)=1=\|(\partial J)^+\|\). Since \((\partial J)^+\le\pi_+\), the two coincide; so do \((\partial J)^-\) and \(\pi_-\), and they are mutually singular.
\item \(\int(f_\gamma(1)-f_\gamma(0)-\int\mathbf 1_G(\gamma)f_\gamma')\,d\eta=0\), with a non-negative integrand. So for \(\eta\)-a.e. \(\gamma\), \(f_\gamma(0)=0\), \(f_\gamma(1)=1\), and the total increase of \(f_\gamma\) equals \(\int\mathbf 1_G f'_\gamma\).
\end{enumerate}
A monotone \(f\) with \(\int f'=f(1)-f(0)\) is absolutely continuous, and then \(f'=0\) a.e. off \(\{\gamma\in G\}\).

The two formulas follow from \(|J|=\int\gamma_\#(|\dot\gamma|dr)\,d\eta\) and \(\dot\gamma=|\dot\gamma|e_J\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{2}
\item
  \(\int b\,d\mu=\int_Gb\,p(A)\,d\mu=\int_Gb\,p(dJ)\) (since \(S(G)=0\)) \(=\iint b(\gamma)f'_\gamma\,dr\,d\Pi\). For an absolutely continuous non-decreasing \(f\) from \([0,1]\) onto \([0,1]\), \(f_\#(f'dr)=\mathrm{Leb}\), and \(r(f(r))=r\) for \(f'dr\)-a.e. \(r\) (the points inside flat intervals carry no \(f'dr\)-mass). Hence \(\int g f'\,dr=\int_0^1g(r(h))\,dh\). Finally \(f(r(h))=h\) by continuity.
\item
  Monotone: \(r_\gamma\) is non-decreasing and \(\gamma\) is causal. Bounded variation: \(T\circ X_\gamma\) is monotone and \(|\dot\gamma|_h\le C\,(T\circ\gamma)'\). The bad times \(N_\gamma\) are those where \(\gamma\) is not differentiable, or \(\gamma(r)\notin G\), or \(f'_\gamma(r)\) does not exist or vanishes. We also put into \(N_\gamma\) the times where \(\dot\gamma(r)\ne|\dot\gamma(r)|e_J(\gamma(r))\) (null by Lemma~\ref{lem:cu2-2}), and those where \(\gamma(r)\) lies in the \(|J|\)-null subset of \(G\) on which \(e_J\ne A/|A|_{\mathrm{eucl}}\). They form a set whose image \(f_\gamma(N_\gamma)\) is Lebesgue-null: on the first part by Lusin (N), on the rest because \(|f(E)|\le\int_Ef'=0\) when \(f'=0\) on \(E\) or \(E\subset\{\gamma\notin G\}\). For \(h\notin f(N_\gamma)\), with \(h\) not the value of a flat interval (countably many), \(r=r_\gamma(h)\) is a good time, \(r_\gamma\) is continuous at \(h\), and \(r_\gamma(h')-r=(h'-h)/f'(r)+o(h'-h)\). So \(X'_\gamma(h)=\dot\gamma(r)/f'(r)=\dot\gamma(r)/p(\dot\gamma(r))\). On \(G\), \(e_J=A/|A|_{\mathrm{eucl}}\), \(|J|\)-a.e., because \(J|_G=A\mu|_G\); hence \(\dot\gamma(r)\parallel A\) and \(X'=A\) since \(p(A)=1\).
\end{enumerate}

AC criterion. If \(|\{\gamma\in G^c\}|=0\), then \(f'>0\) a.e. and \(f\) is strictly increasing, so its inverse \(r_\gamma\) is absolutely continuous (an absolutely continuous strictly increasing function has an absolutely continuous inverse if and only if \(f'>0\) a.e.). Then \(X=\gamma\circ r_\gamma\) is absolutely continuous. Conversely, let \(E=\{r:\gamma(r)\in G^c\}\) have positive measure, with no plateau of \(f\) at \(0\) or \(1\). If \(f\) has an interior plateau, \(r_\gamma\) jumps there, and so does \(X\). If \(f\) has no plateau, it is strictly increasing, \(r_\gamma(f(r))=r\) for all \(r\), and \(X(f(E))=\gamma(E)\) has positive length while \(|f(E)|\le\int_Ef'=0\); so \(X\) is not absolutely continuous. (The hypothesis on terminal plateaus is needed: for \(\rho=\mathbf 1_{[0,1]}\) on \([0,2]\times\mathbb T^1\), \(s=\min(t,1)\), the vertical current is optimal, \(X_x(h)=(h,x)\) is absolutely continuous, yet \(S=\mathbf 1_{(1,2)}\partial_t\,dt\,dx\ne0\).) \end{proof}

\begin{remark}[What is canonical]\label{rem:cu3-1} \(\Pi\) and \(X\) may depend on the choice of \(J\) and of the decomposition, and even for a fixed \(\Pi\) the arc need not be determined by the point \(X_\gamma(h)\): in Example~\ref{ex:cu5-5} with \(D=2\), cross the gap from \((1,y)\) to \((\frac32,0)\) and then to \((2,z)\), along straight lines, with \(y\) and \(z\) independent and uniform on \([-\frac12,\frac12)\). With the left-inverse convention, \(h\mapsto X_\gamma(h)\) and \(h\mapsto\mu_h\) are left-continuous on \((0,1]\); we put \(X_\gamma(0)=\gamma(0)\). The leaf laws \(\mu_h=(e_h)_\#\Pi\) do not depend on these choices for \(h\in(0,1]\): two such families agree for almost every level by Proposition~\ref{prop:cu5-6}(a), hence, by left continuity, at every \(h\in(0,1]\), the limit of an increasing sequence of levels of agreement. This argument has no such sequence at zero, and at \(h=0\) the laws can depend on the choices, if \(\rho\) vanishes somewhere: for \(\rho=\mathbf 1_{[1,2]}\) on \([0,2]\times\mathbb T^1\), \(s=(t-1)_+\), both \(\partial_t\,dt\,dx\) and \(\mathbf 1_{[1,2]}\partial_t\,dt\,dx\) are optimal, with \(\mu_0=\delta_0\otimes dx\) and \(\delta_1\otimes dx\). If \(\rho>0\) a.e., there is no initial plateau and the laws are canonical on \([0,1]\). \end{remark}

\subsection{Strong duality}\label{sec:cu4}

Put \(\mathfrak D(J)=\int\ln|b_J|_g\,d\mu\in[-\infty,\infty)\), with \(\ln|b|=-\infty\) where \(b\) is not future timelike; \((\ln|b_J|)^+\le|b_J|_h+C\) is integrable.

\begin{theorem}\label{thm:cuD} (i) \emph{Weak duality:} \(\mathcal F(U)+\mathfrak D(J)\le0\) for all \(U\in\mathcal M_D\) and \(J\in\mathscr J\). (ii) \emph{Strong duality:} \(\mathcal F(s)+\mathfrak D(J)=0\) for every optimal \(J\). Both suprema are maxima. (iii) \(J\in\mathscr J\) maximizes \(\mathfrak D\) if and only if \(b_J=A\) \(\mu\)-a.e., i.e.~if and only if it is optimal. (iv) \emph{Calibration in BV:} \(\tau\in\mathcal M_D\) with \(\nabla\tau\in\mathcal C\) \(\mu\)-a.e. is a maximizer if and only if some \(J\in\mathscr J\) has \(b_J=A(\nabla\tau)\) \(\mu\)-a.e. (Then \(\mathcal F(\tau)=-\mathfrak D(J)>-\infty\) automatically.) (v) If \(X\in C^0(\bar{\mathcal R})\) is future causal and divergence-free in \(\mathcal D'(\mathcal R^\circ)\), with flux \(1\) through \(\Sigma_0\), then \(X\,d\mathrm{vol}\in\mathscr J\), with \(\pi_\pm\) the flux measures of Proposition~\ref{prop:Cal}. In particular the maximality statements of Proposition~\ref{prop:Cal} and Lemma~\ref{lem:CalRough} follow from (iv)--(v); their uniqueness statements come from Theorem~\ref{thm:Exist} (or Corollary~\ref{cor:cu6-2}), not from (iv). \end{theorem}

\begin{proof}(i) If \(\mathfrak D(J)=-\infty\) there is nothing to prove. Otherwise \(b_J\) is timelike \(\mu\)-a.e., and \eqref{eq:ptdual} with \(Y=b_J\) and Lemma~\ref{lem:cu2-3} give \(\mathcal F(U)\le\int\nabla U(b_J)\,d\mu-1-\mathfrak D(J)\le-\mathfrak D(J)\). (ii) \(|A(p)|=q(p)^{-1/2}\), so \(\ln|A|=-F(p)\). (iii) If \(\mathfrak D(J)=-\mathcal F(s)\), the chain in (i) with \(U=s\) is an equality, so \eqref{eq:ptdual} is an equality \(\mu\)-a.e., and its equality case gives \(b_J=A\). (iv) ``If'': \(\mathfrak D(J)=-\mathcal F(\tau)\), and (i) gives \(\mathcal F(U)\le\mathcal F(\tau)\). ``Only if'': apply Proposition~\ref{prop:cu2-1} to the maximizer \(\tau\) itself (its proof works for any maximizer, so uniqueness is not used here). (v) Gauss--Green for smooth \(\phi\) and continuous \(X\) (Lemma~\ref{lem:trace} and the proof of Proposition~\ref{prop:Cal}). The flux through \(\Sigma_1\) is then also \(1\). For Lemma~\ref{lem:CalRough}, \(X\) is causal a.e. and continuous, hence causal everywhere. \end{proof}

\emph{Comparison with \eqref{eq:ptdual} and Theorem~\ref{thm:Exist}.} Theorem~\ref{thm:Exist} uses \eqref{eq:ptdual} pointwise, for upper semicontinuity. Theorem~\ref{thm:cuD} is the global dual problem behind it: a concave maximization over causal currents with free probability endpoints, whose value is \(\max_{J\in\mathscr J}\mathfrak D(J)=-\mathcal F(s)=-\mathcal S_\rho[s]-\frac1D\int\rho\ln\rho\,d\mathrm{vol}_g\), whose optimizer is unique in its \(\mu\)-absolutely continuous part, and whose optimal currents carry Theorem~\ref{thm:cuR}. Headrick and Hubeny~\cite[\S4.1, (4.9)]{HH18} equate the infimum of the flux over future directed divergence-free timelike fields of norm at least $1$ with the supremum of the volumes of homologous slices (min flow--max cut). A special case gives a continuum version of Dilworth's theorem~\cite[\S4.4]{HH18}. On the square, for every density of finite entropy, a strong duality with a conjugate stream function is Theorem~9.5 of~\cite{ArtA}. Kantorovich duality for Lorentzian cost functions is studied by McCann~\cite[\S4]{McC20}, Kell and Suhr~\cite{KeSu20}, Mondino and Suhr~\cite{MoSu22} and Metsch~\cite[Theorem~1.3]{Met24}, who proves local semiconvexity of weak Kantorovich potentials on globally hyperbolic spacetimes. There the two marginals are prescribed and the potentials are conjugate for the cost. Here the endpoint measures are not prescribed; what is prescribed is the interior occupation \(\mu\); if \(\rho>0\) a.e., optimality forces them onto the faces (Proposition~\ref{prop:cu5-3}). If \(\rho\) vanishes somewhere this can fail: in the example at the end of the proof of Theorem~\ref{thm:cuR}, \(\mathbf 1_{[0,1]}\partial_t\,dt\,dx\) is also optimal and ends on the interior section \(t=1\). In the language of Section~\ref{sec:cu5}, the value of the dual objective at an optimal current is \(\int_0^1\!\int\ln|v_h|\,d\mu_h\,dh\), computed on its trajectories: \(\mu_h\) is the law of their position at the level \(h\), \(\int_0^1\mu_h\,dh=\mu\), and their velocity is \(v_h=A\) \(\mu_h\)-a.e.\ for a.e.\ \(h\). This is the logarithmic (\(p=0\)) endpoint of the actions of the Lorentzian Benamou--Brenier formula of~\cite[Thm.~3.17]{GRZ26}, which treats \(0\ne p<1\) with prescribed compactly supported endpoint measures: after renormalization, \((z^p-1)/p\to\ln z\). The logarithmic cost itself is not new: \cite[Example~2.10]{OSC26} treats it, with the case \(p=0\). What is specific here is the duality with prescribed interior occupation \(\mu\), free endpoints and BV calibration. We do not claim convergence of the optimization problems as \(p\to0\).

\subsection{Entropy deficit and stability}\label{sec:cu6}

We write $D_{\mathrm{KL}}$ for relative entropy and $\mathrm{MI}$ for mutual information, the relative entropy of a joint law with respect to the product of its marginals. In the next theorem it measures how much the law of the competitor's value varies from arc to arc.

\begin{theorem}[Deficit identity]\label{thm:cuK} Let \(U\in\mathcal M_D\) with \(\mathcal F(U)>-\infty\), \(I(U)=\mathcal S_\rho[\tau^*]-\mathcal S_\rho[U]\in[0,\infty)\), and \(\theta_U\) the hyperbolic angle between \(\nabla U\) and \(p\) (defined \(\mu\)-a.e.). Let \(J\) be optimal with its decomposition, \(\Gamma\sim\Pi\), \(H\sim\mathrm{Leb}[0,1]\) independent, \(Z=X_\Gamma(H)\) (so \(Z\sim\mu\)) and \(V=\bar U(Z)\). Then \[I(U)=D_{\mathrm{KL}}(\mathrm{Law}(V)\Vert\mathrm{Leb}_{[0,1]})+\mathrm{MI}(V;\Gamma)+\int\ln\cosh\theta_U\,d\mu,\] all three terms in \([0,\infty)\), and \(\mathrm{Law}(V)=U_\#\mu\). \end{theorem}

\begin{proof}Put \(z=\nabla U(A)>0\) \(\mu\)-a.e. Then \(\ln z=F(\nabla U)-F(p)+\ln\cosh\theta_U\), so \(I(U)=\int\ln\cosh\theta_U-\int\ln z\). Since \(\ln z\le z-1\) and \(\int z\le1\) (Lemma~\ref{lem:cu1-2}), \((\ln z)^+\) is integrable; and \((\ln z)^-\le(F(\nabla U)-F(p))^-\) since \(\ln\cosh\theta_U\ge0\), which is integrable by the two energy bounds. Along \(\Pi\)-a.e. arc, \(f_U(h)=\bar U(X_\gamma(h))\) is non-decreasing on \((0,1]\), with \(f_U'(h)=z(X_\gamma(h))>0\) for a.e. \(h\). This is the chain rule at a.e. \(h\): \(X_\gamma(h)\in G_U\) for a.e. \(h\), because \(\mu(G_U^c)=0\) and by Theorem~\ref{thm:cuR}(c); \(r_\gamma\) is continuous at \(h\); and \(\gamma\) and \(\bar U\) are differentiable at the relevant points. The change of variables along an arc must allow for jumps of \(f\), so we first check that \(f(h)\) avoids each fixed Lebesgue-null set for almost every \(h\). For a non-decreasing \(f\) on \([0,1]\) with \(f'>0\) a.e., \(f_\#\mathrm{Leb}\ll\mathrm{Leb}\), since \(\int_Ef'\le|f(E)|^*\) for monotone \(f\); \(f\) is strictly increasing, so its distribution function \(G_f\) satisfies \(G_f(f(h))=h\), and \(G_f'(f(h))f'(h)=1\) a.e.; hence \(D_{\mathrm{KL}}(f_\#\mathrm{Leb}\Vert\mathrm{Leb})=-\int_0^1\ln f'\).

So \(-\int\ln z\,d\mu=\int D_{\mathrm{KL}}(\mathrm{Law}(V\mid\Gamma=\gamma)\Vert\mathrm{Leb})\,d\Pi\), and the chain rule of relative entropy gives the marginal term plus the mutual information. Each term is finite because their sum is. \end{proof}

\begin{theorem}[Stability along trajectories]\label{thm:cuStab}
Let $U$, $I(U)$ and $\theta_U$ be as in Theorem~\ref{thm:cuK}, and $f^U_\gamma(h)=\bar U(X_\gamma(h))$. Then
\[
I(U)-\int\ln\cosh\theta_U\,d\mu=\int I_1(f^U_\gamma)\,d\Pi(\gamma),\quad I_1(g):=-\int_0^1\ln g'=D_{\mathrm{KL}}(g_\#\mathrm{Leb}\Vert\mathrm{Leb}),
\]
and:
(a) $I(U)\ge2\int\sup_{0<h\le1}|f^U_\gamma(h)-h|^2\,d\Pi+\int\ln\cosh\theta_U\,d\mu\ge2\Vert U-\tau^*\Vert^2_{L^2(\mu)}+\int\ln\cosh\theta_U\,d\mu$;
(b) $I(U)\ge J_0(\Vert U-\tau^*\Vert_{L^1(\mu)})+\int\ln\cosh\theta_U\,d\mu$, where $J_0$ is the Legendre transform of $c(a)=\ln\frac{\sinh(a/2)}{a/2}$ (\cite{ArtA}, Theorem~11.1 and Lemma~C.1), and $J_0(d)\ge6d^2$;
(c) for $a>0$, $U=g_a\circ\tau^*$ and $U=\check g_a\circ\tau^*$, with $g_a(x)=a^{-1}\ln(1+(e^a-1)x)$ and $\check g_a(x)=1-g_a(1-x)$, give equality in (b), with $\theta_U=0$ and $\Vert U-\tau^*\Vert_{L^1(\mu)}=c'(a)$; hence $\inf\{I(U):\Vert U-\tau^*\Vert_{L^1(\mu)}\ge\kappa\}=J_0(\kappa)$ for $\kappa\in[0,\frac12)$, for every $\rho\ge0$ of finite entropy;
(d) $I(U)\ge D_{\mathrm{KL}}(U_\#\mu\Vert\mathrm{Leb})+\int\ln\cosh\theta_U\,d\mu$, so $\Vert U_\#\mu-\mathrm{Leb}\Vert_{TV}\le\sqrt{2I(U)}$ by Pinsker.
\end{theorem}

Part (d) controls only the law of $U$; (a)--(b) control $U-\tau^*$ itself. Part (c) gives in the present setting the exact profile that~\cite{ArtA}, Theorem~11.1, proves in its settings by a test-function argument; here the proof goes arc by arc.

\begin{proof}
The identity is the proof of Theorem~\ref{thm:cuK}: $f=f^U_\gamma$ is strictly increasing with $f'>0$ a.e., and $-\int\ln z\,d\mu=\int I_1(f^U_\gamma)\,d\Pi$.
(a) Let $\nu=f_\#\mathrm{Leb}$. Since $f$ is strictly increasing, $\nu([0,f(h)])=h$ while $\mathrm{Leb}([0,f(h)])=f(h)$, so Pinsker's inequality gives $|f(h)-h|\le(I_1(f)/2)^{1/2}$. The supremum over $h$ equals that over rational $h$ ($f$ is monotone), hence is Borel in $\gamma$. Integrate in $\Pi$: since $\bar U=U$ and $\bar s=\tau^*$ $\mu$-a.e.\ and $\bar s(X_\gamma(h))=h$, the occupation formula gives $\iint|f^U_\gamma(h)-h|^2\,dh\,d\Pi=\Vert U-\tau^*\Vert^2_{L^2(\mu)}$.
(b) By~\cite{ArtA}, Lemma~C.1, $I_1(g)\ge J_0(W(g))$ for every non-decreasing $g:(0,1)\to[0,1]$, with $W(g)=\int_0^1|g(x)-x|\,dx$. $J_0$ is convex and non-decreasing, so Jensen gives $\int I_1(f^U_\gamma)\,d\Pi\ge J_0(\int W(f^U_\gamma)\,d\Pi)$, and $\int W(f^U_\gamma)\,d\Pi=\Vert U-\tau^*\Vert_{L^1(\mu)}$ as in (a).
(c) $g_a$ is smooth and increasing on $[0,1]$, with $g_a(0)=0$, $g_a(1)=1$ and $g_a'\ge(1-e^{-a})/a>0$. So $U=g_a\circ\tau^*\in\mathcal M_D$, $\bar U=g_a\circ\bar s$, $\nabla U=g_a'(\bar s)\,p$ on $G_s$, $\theta_U=0$ and $\mathcal F(U)=\mathcal F(\tau^*)+\int\ln g_a'(\bar s)\,d\mu>-\infty$. Then $f^U_\gamma=g_a$, so $I(U)=I_1(g_a)=J_0(c'(a))$ (\cite{ArtA}, Lemma~C.1(e)) and $\Vert U-\tau^*\Vert_{L^1(\mu)}=W(g_a)=c'(a)$; $\check g_a$ has the same properties. Since $c'$ maps $(0,\infty)$ onto $(0,\frac12)$, (b) and these examples give the infimum.
(d) is the chain rule of relative entropy, as in Theorem~\ref{thm:cuK}.
\end{proof}

\begin{corollary}[Uniqueness for \(\rho\ge0\)]\label{cor:cu6-2} Any two maximizers agree \(\mu\)-a.e., even when \(\rho\) vanishes on a set of positive measure. \end{corollary}

\begin{proof} This is Lemma~\ref{lem:relabel}(b) for $\mathcal T=\mathcal M_D$ and the probability $\mu$. (Theorem~\ref{thm:cuStab}(a) with $I(U)=0$ gives it again.)
\end{proof}

\paragraph{Stability in the density.} How much does the entropic time move when the density changes? In this paragraph and in Theorem~\ref{thm:dstab}, $p$ and $q$ denote two probability densities, and no longer the gradient and the quadratic form. Test the entropy of $p$ with the time of $q$. The first variation at $\tau_q$ costs at most the relative entropy of $p$ with respect to $q$, and Theorem~\ref{thm:cuStab} turns this cost into a distance. Comparing the two times along the trajectories of Theorem~\ref{thm:cuR} gives more: a bound by the Hellinger distance, with the best constant. No bound on the densities is needed.

For probability densities $p,q\ge0$ with respect to $d\mathrm{vol}_g$, of finite entropy, let $\tau_p,\tau_q$ be the maximizers of $\mathcal S_p,\mathcal S_q$ on $\mathcal M_D$. They are defined $p$- and $q$-almost everywhere only; the statements below hold for every choice of the maximizers in $\mathcal M_D$. Write $D_{\mathrm{KL}}(p\Vert q)=\int p\ln(p/q)\,d\mathrm{vol}_g$, and let $\theta$ be the hyperbolic angle between $\nabla\tau_p$ and $\nabla\tau_q$, which is defined $p$-a.e.\ if $p\ll q$.

\begin{theorem}[Stability in the density]\label{thm:dstab}
Fix the geometry of setting (G), and let $p,q$ be probability densities of finite entropy.

(a) If $D_{\mathrm{KL}}(p\Vert q)<\infty$, then $\mathcal S_p[\tau_q]>-\infty$ and
\begin{equation}\label{eq:dstab}
\mathcal S_p[\tau_p]-\mathcal S_p[\tau_q]+\int p\ln\cosh\theta\,d\mathrm{vol}_g\le D_{\mathrm{KL}}(p\Vert q).
\end{equation}
Consequently
\[
\begin{aligned}
2\Vert\tau_p-\tau_q\Vert_{L^2(p)}^2+2\int p\ln\cosh\theta&\le D_{\mathrm{KL}}(p\Vert q),\\
J_0\bigl(\Vert\tau_p-\tau_q\Vert_{L^1(p)}\bigr)+2\int p\ln\cosh\theta&\le D_{\mathrm{KL}}(p\Vert q),
\end{aligned}
\]
with $J_0$ as in Theorem~\ref{thm:cuStab}. The second bound is sharp: for every $p$ and every $\kappa\in(0,\frac12)$ there is $q$ with $\Vert\tau_p-\tau_q\Vert_{L^1(p)}=\kappa$ and $D_{\mathrm{KL}}(p\Vert q)=J_0(\kappa)$.

(b) For all $p,q$, with $\omega=\frac12(p+q)$,
\[
\Vert\tau_p-\tau_q\Vert^2_{L^2(\omega)}\le\frac4{\pi^2}\int(\sqrt p-\sqrt q)^2\,d\mathrm{vol}_g\le\frac4{\pi^2}\Vert p-q\Vert_{L^1}.
\]
The constant in the first inequality is optimal, for every $p$.
\end{theorem}

So if $p_n\to p$ in $L^1$, then $\tau_{p_n}\to\tau_p$ in $L^2(p)$, with a rate, even if the entropies of the $p_n$ are unbounded and the $p_n$ vanish on large sets. Under two density bounds and for $D\le4$ the convergence is uniform (Corollary~\ref{cor:dstabunif}).

\begin{proof}[Proof of Theorem~\ref{thm:dstab}]
We compare the two maximizers through their relative entropy and use the deficit bound of Theorem~\ref{thm:cuStab}.

(a) Let $A=A(\nabla\tau_q)$, defined $q$-a.e., and $z=\nabla\tau_p(A)\ge0$. Lemma~\ref{lem:cu1-2} for the density $q$ and the competitor $\tau_p$ gives $\int zq\le1$. Since $p\ll q$, both gradients are timelike $p$-a.e., so $z>0$ $p$-a.e. By Jensen's inequality on $\{p>0\}$,
\begin{equation}\label{eq:dstabJ}
\int p\ln z=\int p\ln\frac{zq}p+\int p\ln\frac pq\le\ln\int_{\{p>0\}}zq+D_{\mathrm{KL}}(p\Vert q)\le D_{\mathrm{KL}}(p\Vert q).
\end{equation}
Here $(\ln\frac{zq}p)^+\le\frac{zq}p$ and $\ln\frac pq$ are in $L^1(p)$, so $(\ln z)^+\in L^1(p)$. On the other hand, $p$-a.e.,
\[
\ln z=F(\nabla\tau_p)-F(\nabla\tau_q)+\ln\cosh\theta .
\]
Now $F(\nabla\tau_p)\in L^1(p)$ because $\mathcal S_p[\tau_p]$ is finite, $F(\nabla\tau_q)^+\in L^1(p)$ by the proof of Lemma~\ref{lem:BV}(b), and $F(\nabla\tau_q)^-\le(\ln z)^++|F(\nabla\tau_p)|$ because $\ln\cosh\theta\ge0$. So every term is in $L^1(p)$, and integrating gives~\eqref{eq:dstab}. Theorem~\ref{thm:cuStab}(a),(b), for the density $p$ and $U=\tau_q$, bounds $\mathcal S_p[\tau_p]-\mathcal S_p[\tau_q]$ from below; its angle $\theta_U$ is $\theta$.

\emph{Sharpness.} With $g_a$ and $c$ as in Theorem~\ref{thm:cuStab}, choose $a>0$ with $c'(a)=\kappa$ and put $q=g_a'(\tau_p)\,p$. It is a probability since $\tau_p$ has uniform law under $p$, and its entropy is finite since $g_a'$ is bounded above and below by positive constants. Let $J$ be an optimal current for $p$. By homogeneity $A(\nabla(g_a\circ\tau_p))\,q=A(\nabla\tau_p)\,p$, so $J$ calibrates $g_a\circ\tau_p$ for $q$; by Theorem~\ref{thm:cuD}(iv) and Lemma~\ref{lem:relabel}(b), $\tau_q=g_a\circ\tau_p$ $q$-a.e. This argument works for every increasing $C^1$ diffeomorphism of $[0,1]$ in place of $g_a$. Finally $D_{\mathrm{KL}}(p\Vert q)=-\int_0^1\ln g_a'=J_0(\kappa)$ and $\Vert\tau_p-\tau_q\Vert_{L^1(p)}=\int_0^1|g_a(x)-x|\,dx=\kappa$, as in the proof of Theorem~\ref{thm:cuStab}(c).

(b) \emph{A one-dimensional inequality.} Here $\mathcal S_p[\tau_q]$ may be $-\infty$, so we need an estimate for a monotone function that may jump. Completing its graph gives a Lipschitz displacement from the diagonal with zero boundary values, and Poincar\'e's inequality supplies the factor $\pi^2$. For every non-decreasing $f:(0,1)\to[0,1]$,
\begin{equation}\label{eq:dstab1d}
\int_0^1(f(h)-h)^2\,dh\le\frac8{\pi^2}\Bigl(1-\int_0^1\sqrt{f'(h)}\,dh\Bigr).
\end{equation}
Complete the graph of $f$ by vertical segments at its jumps and at the ends, so that it joins $(0,0)$ to $(1,1)$, and parametrize it by $t=\frac12(h+y)$, $t\in[0,1]$. This gives non-decreasing $2$-Lipschitz functions $h(t)$, $y(t)$ with $h'+y'=2$. Let $d=y-h$, a Lipschitz function with $d(0)=d(1)=0$. Then $\int_0^1(f-h)^2dh=\int_0^1d^2h'\,dt=\int_0^1d^2\,dt$, because $1-h'=\frac12d'$ and $\int d^2d'\,dt=0$. For almost every $t$ with $h'(t)>0$, $f'(h(t))=y'(t)/h'(t)$, so
\[
\int_0^1\sqrt{f'}\,dh=\int_0^1\sqrt{h'y'}\,dt=\int_0^1\sqrt{1-\tfrac14d'^2}\,dt\le1-\tfrac18\int_0^1d'^2\,dt\le1-\tfrac{\pi^2}8\int_0^1d^2\,dt ,
\]
the last step being Poincar\'e's inequality for functions vanishing at both ends.

\emph{Along the trajectories.} Let $m=\nabla\tau_q(A(\nabla\tau_p))\ge0$, defined $p$-a.e. Take the arcs $X_\gamma$ and the probability $\Pi$ of Theorem~\ref{thm:cuR} for the density $p$, and put $f_\gamma(h)=\bar\tau_q(X_\gamma(h))$, a non-decreasing function. By Theorem~\ref{thm:cuR}(c),(d) and Lemma~\ref{lem:cu1-1}, for $\Pi$-a.e.\ $\gamma$ and a.e.\ $h$, $X_\gamma$ is differentiable at $h$ with derivative $A(\nabla\tau_p)$, and $\bar\tau_q$ is differentiable at $X_\gamma(h)$ with differential $\nabla\tau_q$. So $f_\gamma'(h)=m(X_\gamma(h))$. Apply~\eqref{eq:dstab1d} to $f_\gamma$ and integrate in $\Pi$; the occupation formula of Theorem~\ref{thm:cuR}(c) gives
\begin{equation}\label{eq:dstabhalf}
\int p\,|\tau_p-\tau_q|^2\le\frac8{\pi^2}\Bigl(1-\int p\sqrt m\Bigr).
\end{equation}

\emph{Symmetrization.} Let $n=\nabla\tau_p(A(\nabla\tau_q))$, defined $q$-a.e. On $\{p>0\}\cap\{q>0\}$ both gradients are timelike and $mn=\cosh^2\theta\ge1$, so $p\sqrt m+q\sqrt n\ge2\sqrt{pq}$. Add~\eqref{eq:dstabhalf} and the same inequality with $p$ and $q$ exchanged, and divide by $2$:
\[
\Vert\tau_p-\tau_q\Vert_{L^2(\omega)}^2\le\frac4{\pi^2}\Bigl(2-2\int\sqrt{pq}\Bigr)=\frac4{\pi^2}\int(\sqrt p-\sqrt q)^2 .
\]
The last inequality of~(b) is $(\sqrt p-\sqrt q)^2\le|p-q|$.

\emph{Optimality.} Let $g(t)=t+\varepsilon\sin\pi t$, $0<\varepsilon<1/\pi$, and $q=g'(\tau_p)\,p$. As in~(a), $\tau_q=g\circ\tau_p$. Since $\tau_p$ has uniform law under $p$, the left side is $\int_0^1\varepsilon^2\sin^2(\pi t)\,(1+\frac{\varepsilon\pi}2\cos\pi t)\,dt=\frac{\varepsilon^2}2$, and $\int(\sqrt p-\sqrt q)^2=\int_0^1(\sqrt{1+\varepsilon\pi\cos\pi t}-1)^2dt=\frac{\pi^2\varepsilon^2}8+O(\varepsilon^3)$. The ratio tends to $4/\pi^2$.
\end{proof}

\begin{remark}
(1) The step \eqref{eq:dstabJ} is the classical bound for logarithmic utilities: the growth rate lost by optimizing for the wrong law is at most the relative entropy (\cite[Theorem~1]{BC88}). On the square, for reference densities with an explicit maximizer, an entropy deficit identity is in~\cite{ArtA}, Theorem~10.4. What is specific here is the passage from the entropy deficit to the distance between the two times. (2) Part (a) contains the bound $2\int\sigma\ln\cosh\theta\le D_{\mathrm{KL}}(\sigma\Vert\rho)$ of Proposition~\ref{prop:cu6-4} and removes its hypothesis $c\le\sigma/\rho\le C$. (3) Two measures as in setting (Supp) of \S\ref{sec:suppvar} have a common compact host (Lemma~\ref{lem:suppH}, applied to the union of the supports). Extend the two times to isotone functions on the host; the theorem holds for every choice of the extensions.
\end{remark}

\subsection{The defect and the weak equation}\label{sec:cu5}

\begin{lemma}[Traces of causal divergence-free measures]\label{lem:cu5-1} Let \(Y\) be a finite \(TM\)-valued measure on \(\bar{\mathcal R}\) with future causal polar, \(|Y|(\partial\mathcal R)=0\) and \(\int d\phi(dY)=0\) for all \(\phi\in C^\infty_c(\mathcal R^\circ)\). Then \(c:=\int dT(dY)\ge0\), and there are probabilities \(\nu_0\) on \(\Sigma_0\) and \(\nu_1\) on \(\Sigma_1\) with \(\int d\phi(dY)=c(\int\phi\,d\nu_1-\int\phi\,d\nu_0)\) for all \(\phi\) smooth near \(\bar{\mathcal R}\). If \(c>0\), then \(Y/c\in\mathscr J\); if \(c=0\), then \(Y=0\). \end{lemma}

\begin{proof}\(\beta=dT(dY)\ge0\), and \(\lambda=T_\#\beta\) has no atoms at \(0,1\). For \(\psi\in C^\infty_c(0,1)\), \(\int\psi'\,d\lambda=\int d(\psi\circ T)(dY)=0\), so \(\lambda=c\,\mathrm{Leb}\). Disintegrate \(\beta=\int\beta_t\,dt\), with \(\beta_t\) of mass \(c\) on \(\{T=t\}\), and put \(g_\phi(t)=\int\phi\,d\beta_t\). Testing with \(\psi(T)\phi\) gives \(g_\phi'=T_\#(d\phi(dY))\) in \(\mathcal D'(0,1)\), a finite measure. So \(g_\phi\in BV(0,1)\), and \(\int d\phi(dY)=g_\phi(1^-)-g_\phi(0^+)\). Fix a countable family \((\phi_j)\) of smooth functions, dense in \(C(\bar{\mathcal R})\), and the full-measure set of \(t\) that are Lebesgue points of every \(g_{\phi_j}\). Since \(|\int(\phi-\tilde\phi)\,d\beta_t|\le c\|\phi-\tilde\phi\|_\infty\), weak limits of \(\beta_{t_k}\) as \(t_k\to0\) along this set exist and are unique: they are determined by \(g_\phi(0^+)\) for every \(\phi\). This gives \(c\nu_0\), supported on \(\Sigma_0\) because \(T=t\) on the support of \(\beta_t\); likewise \(c\nu_1\). If \(c=0\), then \(dT(e_Y)>0\) forces \(Y=0\). \end{proof}

\begin{proposition}[\(\rho>0\) a.e.]\label{prop:cu5-3} (a) \(0<\bar s<1\) on \(\mathcal R^\circ\). Hence \(\Pi\)-a.e. arc goes from \(\Sigma_0\) to \(\Sigma_1\), and \(\pi_-\) lives on \(\Sigma_0\), \(\pi_+\) on \(\Sigma_1\). (b) For \(\Pi\)-a.e. \(\gamma\), let \([r_1,r_2]\), \(r_1<r_2\), be a maximal interval on which \(f_\gamma\) is constant; these intervals are exactly the jumps of \(X_\gamma\). Then \(\gamma|_{[r_1,r_2]}\) is a null pregeodesic contained in a level set of \(\bar s\). In words, the trajectories \(X_\gamma\) jump only along light rays, while \(\bar s\) stays constant on the ray. \end{proposition}

\begin{proof}(a) By Theorem~\ref{thm:cuR}(c), \(\bar s_\#\mu=\mathrm{Leb}\). If \(x\in\mathcal R^\circ\cup\Sigma_1\), the open set \(I^-(x)\cap\mathcal R^\circ\) has positive volume, hence positive \(\mu\)-mass, and \(\bar s\le\bar s(x)\) on it. So \(\bar s(x)>0\); symmetrically \(\bar s<1\) on \(\mathcal R^\circ\cup\Sigma_0\). Combine with Theorem~\ref{thm:cuR}(b). (b) Suppose \(x\ll y\) are two points of the segment. The open set \(W=I^+(x)\cap I^-(y)\) lies in \(\mathcal R\) (causal convexity), and \(\bar s\) is constant on it. Then \(\nabla s=0\) on \(W\), which has positive \(\mu\)-mass: a contradiction with \(p\in\mathcal C\) \(\mu\)-a.e. A causal curve with no chronologically related points is a null pregeodesic (\cite[Thm.~2.22]{Min19}; for piecewise \(C^1\) curves~\cite[Ch.~10]{ONe83}).

\end{proof}

\begin{proposition}[Vanishing defect and weak Euler--Lagrange equation]\label{prop:cu5-2} Assume \(\rho>0\) a.e. The following are equivalent: (i) some optimal current has \(S=0\); (ii) every optimal current has \(S=0\); (iii) \(A\mu\in\mathscr J\); (iv) \(\operatorname{div}(\rho A(\nabla\tau^*))=0\) in \(\mathcal D'(\mathcal R^\circ)\); (v) for some (equivalently, every) optimal current and decomposition, \(X_\gamma\) is absolutely continuous for \(\Pi\)-a.e. \(\gamma\). \end{proposition}

\begin{proof}The key step is to deduce (ii) from (iv): if the divergence-free part \(A\mu\) carried a flux \(c_A<1\), scaling it to unit flux would improve the dual objective by \(-\ln c_A\); so it carries the whole flux, and nothing is left for the defect.

Since an optimal current exists (Theorem~\ref{thm:cuD}), (ii) implies (i). If (i) holds, then \(J=A\mu\), which is (iii). If (iii) holds, so does (iv), because \(\pi_\pm\) live on the faces by Proposition~\ref{prop:cu5-3}(a). Assume (iv), and let \(J\) be optimal. By Proposition~\ref{prop:cu5-3}(a), \(J\) is divergence-free in \(\mathcal R^\circ\), and so are \(A\mu\) (by (iv)) and \(S=J-A\mu\). None of them charges the faces: \(\mu\) is absolutely continuous, and a causal arc meets an acausal face at a single time. Lemma~\ref{lem:cu5-1} gives \(c_J=\int dT(dJ)=1\), \(c_A\) and \(c_S=1-c_A\ge0\). If \(c_A>0\), then \(A\mu/c_A\in\mathscr J\) and Theorem~\ref{thm:cuD}(i) gives \(\mathfrak D(A\mu/c_A)=\mathfrak D(J)-\ln c_A\le\mathfrak D(J)\), so \(c_A\ge1\) (and \(c_A=0\) is impossible, since \(dT(A)>0\) \(\mu\)-a.e.). Hence \(c_S=0\) and \(S=0\) by Lemma~\ref{lem:cu5-1}. Finally, (ii) and (v) are equivalent by Theorem~\ref{thm:cuR}(b),(d), since \(|S|=\int\gamma_\#(\mathbf 1_{G^c}(\gamma)|\dot\gamma|dr)\,d\Pi\). \end{proof}

\begin{remark}[\(\rho\ge0\)]\label{rem:cu5-2p} For every \(\rho\ge0\), (iv) implies (ii). Indeed \(A\mu\) does not charge the faces, so Lemma~\ref{lem:cu5-1} gives \(c_A>0\) and \(A\mu/c_A\in\mathscr J\); for an optimal \(J\), \(c_A\le c_J=\int dT(dJ)\le1\), and duality forces \(c_A\ge1\); so \(\int dT(dS)=0\) and \(S=0\). Conversely, (ii) implies (iv) for every \(\rho\ge0\). By (ii), \(J=A\mu\) for some optimal \(J\), with boundary \(\pi_+-\pi_-\). Let \(H\) be the current obtained by integrating the pieces of the orbits of the flow of Lemma~\ref{lem:Tadapt} from \(\Sigma_0\) to \(z\) in \(d\pi_-(z)\), and from \(z\) to \(\Sigma_1\) in \(d\pi_+(z)\). It is future causal and \(J+H\in\mathscr J\); by Theorem~\ref{thm:cuR}(a), \(H\) is singular with respect to \(\mu\), so \(J+H\) is optimal, and (ii) gives \(H=0\). Hence \(\int T\,d\pi_-+\int(1-T)\,d\pi_+=\int dT(dH)=0\): \(\pi_\pm\) live on the faces, which is (iv). What fails when \(\rho\) may vanish is (i)\(\Rightarrow\)(iv): for \(\rho=\mathbf 1_{[0,1]}\) on \([0,2]\times\mathbb T^1\), \(J_0=\mathbf 1_{[0,1]}\partial_t\,dt\,dx\) is optimal with \(S=0\), but \(\operatorname{div}(A\mu)=-\delta_1\otimes dx\) in the interior (and (ii) fails, since \(\partial_t\,dt\,dx\) is optimal too). \end{remark}

\begin{proposition}[Local criterion]\label{prop:cu5-4} Let \(W\subset\mathcal R^\circ\) be open, and suppose that on each compact \(K\subset W\), \(\tau^*\) is Lipschitz with \(\nabla\tau^*\) a.e. in a compact subset of \(\mathcal C|_K\). Then \(|S|(W)=0\). Consequently \(S\) is carried by the closed set \(Z\) of points with no such neighborhood. If \(Z\) meets every injective Lipschitz causal curve in a set of times of measure zero (for instance, \(Z\) is contained in a countable union of points and smooth spacelike hypersurfaces), then \(S=0\). \end{proposition}

\begin{proof}On a small convex neighborhood \(K\), \(\tau^*-\varepsilon T\) still has a.e. gradient in a compact subset of the cone, so it is non-decreasing along causal curves inside \(\operatorname{int}K\) (local form of the remark after Lemma~\ref{lem:CalRough}: the face conditions there only serve to keep values in \([0,1]\)). Hence \(f'_\gamma(r)\ge\varepsilon(T\circ\gamma)'(r)>0\) for a.e. \(r\) with \(\gamma(r)\in\operatorname{int}K\). Cover \(W\) by countably many such interiors. Since \(f'_\gamma=0\) a.e. on \(\{\gamma\in G^c\}\), the arcs spend zero time in \(\operatorname{int}K\cap G^c\), and \(|S|(\operatorname{int}K)=0\); the countable cover gives \(|S|(W)=0\). Moreover \(|S|(\partial\mathcal R)=0\) by Theorem~\ref{thm:cuR}(b), since an injective causal arc meets an acausal face at most once. For the last claim, a causal curve meets a spacelike hypersurface at isolated times, and arcs are injective. \end{proof}

The following cases satisfy the hypothesis with \(Z=\emptyset\): Theorem~\ref{thm:Q1}, Theorem~\ref{thm:D2}, Proposition~\ref{prop:rough}(b). Proposition~\ref{prop:rough}(c) has \(Z\) equal to one point in \(D=2\); in its products for \(D\ge3\), \(Z\) is a flat subtorus of codimension two inside \(\{t=0\}\), still in a spacelike hypersurface. In all of them \(S=0\), consistently with Proposition~\ref{prop:cu5-2}(iv). In Theorem~\ref{thm:L} the metric is only \(C^{1,1}\), outside the setting of this section, but \(S=0\) there too, directly: \(\tau^*\) is \(C^1\) with timelike differential, so testing an optimal \(J\) with smooth functions \(C^1\)-close to \(\tau^*\) gives \(1\ge\int d\tau^*(dJ)=1+\int d\tau^*(dS)\).

\begin{remark}[The set $Z$ can have positive volume]\label{rem:cu5-10} The set \(Z\) of Proposition~\ref{prop:cu5-4} need not be Lebesgue-null. On the flat cylinder \([0,1]\times\mathbb T^{D-1}\) with \(|\mathbb T^{D-1}|=1\), let \(\rho(t)=c(1+\sum_n2^{-n}|t-t_n|^{-1/4})\) with \((t_n)\) dense in \((0,1)\) and \(c\) such that \(\int\rho=1\). Then \(s(t)=\int_0^t\rho\) is calibrated by the vertical current \(\partial_t\,d\mathrm{vol}\), is Lipschitz on no open interval, and has \(S=0\). What holds is that \(S\) is carried by the \(\mu\)-null set \(G^c\), and, if \(\rho>0\) a.e., by the volume-null set \(G^c\cap Z\). \end{remark}

\begin{example}[The frontier]\label{ex:cu5-5} Take the flat cylinder \([0,3]\times\mathbb T^{D-1}\), with \(|\mathbb T^{D-1}|=1\), and \(\rho=\frac12\) on \(([0,1]\cup[2,3])\times\mathbb T\), \(\rho=0\) on the gap. Let \(s=t/2\) on \([0,1]\), \(s=\frac12\) on \([1,2]\) and \(s=(t-1)/2\) on \([2,3]\). Then \(J=\partial_t\,d\mathrm{vol}\in\mathscr J\) and \(b_J=2\partial_t=A(\frac12dt)\) on \(\operatorname{supp}\mu\), so \(s\) is the maximizer by Theorem~\ref{thm:cuD}(iv). Every optimal current \(J'\) has \(J'_{\mathrm{ac}}=\partial_t\,d\mathrm{vol}\) on the two layers. The positive and negative parts of the boundary of \(J'_{\mathrm{ac}}=A\mu\) each have mass \(2\), so \(A\mu\notin\mathscr J\), and \(S\ne0\) for every optimal current. For \(J=\partial_t\,d\mathrm{vol}\), \(S=\partial_t\,d\mathrm{vol}\) on the gap, which is timelike. The direction is not forced: for a unit \(e\in\mathbb R^{D-1}\), \(J'=A\mu+(\partial_t+e\cdot\partial_y)\mathbf 1_{[1,2]\times\mathbb T}\,d\mathrm{vol}\) has the same boundary (by periodicity), the same a.c. part, hence is optimal, and its defect is null; its arcs cross the gap along light rays. For the vertical current each \(X_\gamma\) jumps from \((1,y)\) to \((2,y)\) at \(h=\frac12\); for \(J'\), from \((1,y)\) to \((2,y+e)\) modulo the lattice. With density \(\varepsilon>0\) on the gap (renormalized, and after rescaling \(t\)), Proposition~\ref{prop:rough}(b) gives a constant flux and \(S=0\). The defect appears only in the limit. A timelike defect does not need an open vacuum: with a fat Cantor set \(E\subset(0,1)\) (closed, empty interior, positive measure), \(\rho=\mathbf 1_{E^c}/(1-|E|)\) and \(s(t)=\int_0^t\rho\), the vertical current calibrates \(s\) and its defect is \(\mathbf 1_E\partial_t\,dt\,dx\). Here \(\rho\) has full support but vanishes on a set of positive measure; so the arcs have no plateau, and Proposition~\ref{prop:cu5-3}(b), whose proof uses only that \(\rho\) has full support, is not contradicted: it concerns the jumps of \(X_\gamma\), and here \(X_\gamma\) has a singular continuous part and no jump. \end{example}

\begin{proposition}[Leaf laws]\label{prop:cu5-6} Let \(\mu_h=(e_h)_\#\Pi\), with \(e_h(\gamma)=X_\gamma(h)\). (a) \(\mu=\int_0^1\mu_h\,dh\) and \(\mu_h(\{\bar s=h\})=1\). So \((\mu_h)\) is the disintegration of \(\mu\) along \(\tau^*\), and for a.e. \(h\) it is independent of \(J\) and of \(\Pi\). (b) For \(h_1<h_2\), \((e_{h_1},e_{h_2})_\#\Pi\) is a causal coupling: \(\mu_{h_1}\preceq\mu_{h_2}\) in the order of~\cite[Definition~2]{EM17}. (c) For every \(\phi\) smooth near \(\bar{\mathcal R}\) with \(d\phi\in\overline{\mathcal C}\) on \(\bar{\mathcal R}\), \(m_\phi(h)=\int\phi\,d\mu_h\) is non-decreasing, and \(D_hm_\phi\ge(\int d\phi(A)\,d\mu_h)\,dh\) as measures on \((0,1)\). This is the causal continuity inequality of~\cite[Def.~3.1]{GRZ26} in its distributional form (\cite[Remark~3.2]{GRZ26}); the two forms of the inequality are equivalent, but the two forms of equality are not (to have a Borel causal field on a closed interval, extend \(A\) off \(G\) by a smooth future timelike field and use \(X_\gamma(0)=\gamma(0)\)). If \(\rho>0\) a.e., then for \(\phi=T\) equality as measures holds if and only if \(S=0\). \end{proposition}

\begin{proof}(a) Theorem~\ref{thm:cuR}(c), and uniqueness of disintegrations. (b) \(X_\gamma\) is causally non-decreasing. (c) \(h\mapsto\phi(X_\gamma(h))\) is non-decreasing with a.e. derivative \(d\phi(A)(X_\gamma(h))\) (Theorem~\ref{thm:cuR}(d)). Its distributional derivative is at least its absolutely continuous part; integrate in \(\Pi\). For \(\phi=T\), the singular part of \(T\circ X_\gamma=(T\circ\gamma)\circ r_\gamma\) vanishes if and only if \(r_\gamma\) is absolutely continuous (\(T\circ\gamma\) is bi-Lipschitz increasing), if and only if \(X_\gamma\) is absolutely continuous; then use Theorem~\ref{thm:cuR}(b),(d) with Proposition~\ref{prop:cu5-3}(a). The \(\Pi\)-average of these singular parts is a non-negative measure, so its vanishing forces them to vanish \(\Pi\)-a.s. \end{proof}

In (c) the measures cannot be replaced by their densities, even when $\rho>0$ almost everywhere. For the densities of Theorem~\ref{thm:cu5-7}, a mass $\frac13$ of trajectories jumps from $P$ to $Q$ at $h=\frac12$ (Proposition~\ref{prop:cu57X}(b)). This gives $D_hm_T$ an atom of mass $\frac13(T(Q)-T(P))$ at $h=\frac12$, and equality still holds for almost every $h$, because $S$ is carried by $\{\tau^*=\frac12\}$. The same effect is explicit when $\rho$ vanishes on a layer: in Example~\ref{ex:cu5-5} with \(J=\partial_t\,d\mathrm{vol}\) and \(T=t/3\), \(m_T(h)=2h/3\) for \(h\le\frac12\) and \((2h+1)/3\) after, so equality holds a.e.\ while \(S\ne0\); the jump at \(h=\frac12\) is seen only as a measure. Without \(\rho>0\) a.e.\ the equivalence fails even as measures (example in the proof of Theorem~\ref{thm:cuR}(d), with \(T=t/2\)).

\section{Sobolev regularity under two density bounds}\label{sec:RP}
We prove the Sobolev part of Theorem~\ref{mthm:Ccrit}. Two bounds on the density place the gradient of $\tau^*$ in $L^{1+\varepsilon}$ for some $\varepsilon>0$ (Theorem~\ref{thm:bvW}), and examples built by convex integration show that the gain has the right order in the contrast $M/m$, and that the critical exponent fails near every point for a typical density (Section~\ref{sec:bvsharp}). Sections~\ref{sec:bvsharp} and~\ref{sec:bvexp} concern this gain only; the proof of the weak equation resumes in Section~\ref{sec:cu5bis}.

Throughout this section $\tau^*$ denotes a maximizer of $\cS_\rho$ over $\cM_D$, of finite value. In the setting of Theorem~\ref{thm:Exist} it exists and is unique. We use the class $\cM_D$ without boundary condition, the absolutely continuous gradient $\nabla\tau$ of $D\tau$, $F(p)=\frac12\ln q(p)$ ($=-\infty$ off the open future cone $\mathcal C$), and the envelopes of \S\ref{sec:env}.

\subsection{Null directions of the singular part}

\begin{lemma}[Null singular part]\label{lem:Snull}
Let $O\subset\cR^\circ$ be open, $g$ continuous and $0<m\le\rho\le M<\infty$ on $O$. For $|D^s\tau^*|$-almost every $x\in O$ the polar $\nu=\sigma(x)$ is null: $q(\nu)=0$. In particular the approximate normal of the jump set is null $\mathcal H^{D-1}$-a.e.: $\tau^*$ jumps only across null (characteristic) pieces, never across a spacelike piece, even locally; and the Cantor part is carried by null directions as well.
\end{lemma}

\begin{proof}
Let $\lambda_0$ be the total variation measure $|D\tau^*|$. For $|D^s\tau^*|$-almost every $x$ the following hold: (a) $\lambda_0(B_r(x))/r^D\to\infty$ and (b) $|D^a\tau^*|(B_r(x))/\lambda_0(B_r(x))\to0$ (Besicovitch differentiation,~\cite{AFP00}, Theorem~2.22); (c) $x$ is a $\lambda_0$-Lebesgue point of $\sigma$; (d) there are $r_k\to0$ with $\lambda_0(B_{2r_k})\le2^{D+1}\lambda_0(B_{r_k})$, since otherwise $\lambda_0(B_{2^{-k}})\le C2^{-(D+1)k}$, against (a). Put $\varepsilon_k=\lambda_0(B_{r_k})/r_k^{D-1}$, $m_k=\frac1{|B_{2r_k}|}\int_{B_{2r_k}}\tau^*$ and $w_k(y)=(\tau^*(x+r_ky)-m_k)/\varepsilon_k$ on $B_2$. Then $|Dw_k|(B_1)=1$, $|Dw_k|(B_2)\le2^{D+1}$, $\|\nabla w_k\|_{L^1(B_2)}\to0$ by (b) and (d), and $Dw_k-\nu|Dw_k|\to0$ in total variation by (c). By Poincar\'e and compactness in $BV$, along a subsequence $w_k\to w$ in $L^1(B_2)$ with $Dw=\nu\lambda$, $\lambda\ge0$, $\lambda(\bar B_1)\ge1$. Hence $w=h(\nu\cdot y)$ with $h$ non-decreasing and not constant on $B_{3/2}$, and $g(x+r_k\cdot)\to g(x)$ uniformly.

Suppose $\nu$ is timelike. In coordinates adapted to $\nu$ the limiting profile depends on time alone. We build a competitor that bends down at the sides of a cylinder, through a term $-|z|^2/4$, so that it modifies $w_k$ only inside; it must still rise above $w_k$ on a set of fixed positive volume. Since $\nabla w_k$ tends to zero in $L^1$, Jensen's inequality then gives a strict gain of entropy. A fixed linear map sends $g(x)$ to $\eta$ and $\nu$ to a positive multiple of $dT$; after a translation and a dilation, the cylinder $C=(-1,1)\times B_1^{D-1}$ lies in the image of $B_{3/2}$, $w=h(T)$, and there are continuity points $a<0<b$ of $h$ with $b-a<1/16$ and $\alpha=h(a)<\beta=h(b)$. Put $\varepsilon=(\beta-\alpha)/8$, fix $\delta_0\in(0,1/32)$, $L_0=h(-1+\delta_0/4)-\varepsilon$, $\alpha'=\alpha+2\varepsilon$, $\kappa=\varepsilon/4$, choose $K$ with $K\min\bigl(a+1-2\delta_0,\frac14(1-2\delta_0)^2-(b-a+\delta_0)\bigr)>\alpha'-L_0+1$ (both terms of the minimum are at least $0.12$), $\delta_1=\varepsilon/(4K)$ and $\zeta=2\sqrt{\delta_1}\le\frac12$. The ball bound for $w_k$ and the metric $g_k$, with balls of radius $c\delta_0$ ($c\delta_1$ for the third bound) in the past or future cones, and the $L^1$ convergence give, for $k$ large: $w_k\ge L_0$ on $C'=\{|T|<1-\delta_0,|z|<1-\delta_0\}$; $w_k\ge\beta-\varepsilon$ on $C'\cap\{T\ge b+\delta_0\}$; $w_k\le\alpha+\varepsilon$ on $\{T\le a-\delta_1,|z|\le\frac12\}$. Let
\[
\psi=\min\bigl(\alpha'+K(T-|z|^2/4-a),\ \beta-3\varepsilon+\kappa(T+1)\bigr).
\]
Both branches have future timelike gradients for $g_k$, uniformly in $k$ large, so $\psi$ is non-decreasing. The three bounds give $\psi<w_k$ on $C'\setminus K'$, $K'=\{|T|\le1-2\delta_0,|z|\le1-2\delta_0\}$: where $T\ge b+\delta_0$, $\psi\le\beta-\frac52\varepsilon<\beta-\varepsilon\le w_k$ by the second branch; elsewhere either $T<-1+2\delta_0$ or $|z|>1-2\delta_0$, and $\psi<L_0-1<w_k$ by the first branch and the choice of $K$. Also $\psi>\alpha+\varepsilon\ge w_k$ on $Q=\{a-2\delta_1<T<a-\delta_1,|z|<\zeta\}$, a set of positive measure independent of $k$. In the original coordinates, $\tilde\tau=\max(\tau^*,m_k+\varepsilon_k\psi)$ on the image of $C'$ and $\tilde\tau=\tau^*$ elsewhere is locally non-decreasing, hence in $\cM_D$ (values in $[0,1]$ because $\psi<\beta-\varepsilon\le w_k$ where $T\ge b+\delta_0$). Since $F(\lambda p)=\ln\lambda+F(p)$,
\[
\cS_\rho[\tilde\tau]-\cS_\rho[\tau^*]=r_k^D\int_{M_k}\bigl(F_{g_k}(\nabla\psi)-F_{g_k}(\nabla w_k)\bigr)\,d\hat\mu,\qquad M_k=\{w_k<\psi\}\cap C'\supset Q,
\]
with $\hat\mu$ of density between two positive constants. The first term is bounded below, and by Jensen $\int_{M_k}\ln|\nabla w_k|\,d\hat\mu\le\hat\mu(M_k)\ln(\hat M\|\nabla w_k\|_{L^1}/\hat\mu(M_k))\to-\infty$. So $\tilde\tau$ beats $\tau^*$ for $k$ large, a contradiction. Since $\nu$ is causal, it is null.
\end{proof}

This argument cannot be extended to null directions. On a null plane wave $h(\nu\cdot y)$ the null generator $k$ is tangent to the level sets, and if a non-decreasing $\psi$ exceeds $w$ at $p$, it does so on all of $p+\R_+k$. No competitor $\max(w,\psi)$ or $\min(w,\psi)$ localizes on a null plane wave, in the same way as for the light rays of Bartnik and Simon~\cite{BS82} on weakly spacelike maximal surfaces. A local argument of this kind cannot go further, and the next subsection uses a global comparison.

\subsection{Higher integrability of the gradient}\label{sec:bv}

Two bounds on the density exclude a singular part, in every dimension and with no regularity of $\rho$. The idea is that the maximizer cannot afford to rise slowly next to a place where it rises fast: reading its values slightly later, at a linear price $L$ per unit of delay, would then improve it. The first variation of the entropy turns this into a reverse inequality for the vertical slope, and F.~Riesz's rising sun lemma and Gehring's absorption argument do the rest.

In this subsection we keep setting (G), except that $\rho$ is only measurable, with $0<m\le\rho\le M$ almost everywhere and $\int_\cR\rho\,d\mathrm{vol}_g=1$. Then $\rho|\ln\rho|\in L^1$, and $\tau^*$ is the maximizer of Theorem~\ref{thm:Exist}. We use the coordinates $(t,x)\in[0,1]\times\Sigma_0$ of Lemma~\ref{lem:Tadapt}, in which $g=N^2(dt^2-k_t)$ with $k_t$ a smooth family of Riemannian metrics and $d\mathrm{vol}_g=J\,dt\,dx$, $J$ smooth and positive. Here $h$ is a fixed Riemannian metric near $\cR$. There is $C_1$ with $|\xi|_h\le C_1\xi(\partial_t)$ on the closed future cone, and $C_0$ with $|\partial_t\ln|v|_{k_t}|\le C_0$.

\begin{theorem}[Two density bounds give a Sobolev maximizer]\label{thm:bvW}
Let $\Lambda=M/m$ and $\varepsilon=1/(3\sqrt\Lambda)$. Then $\tau^*\in W^{1,1+\varepsilon}$ on $\cR$ in the coordinates $(t,x)$, and
\[
\int_\cR|d\tau^*|_h^{1+\varepsilon}\,d\mathrm{vol}_g\le28\,C_1^{1+\varepsilon}L_*^{\varepsilon}e^{K_1}(\max J)\,|\Sigma_0|_{dx},
\]
with $K_1$ and $L_*$ the constants~\eqref{eq:bvK1}, which depend only on the geometry. More generally $\tau^*\in W^{1,p}$ for every $p>1$ such that
\begin{equation}\label{eq:bvcond}
p^2(1+\Lambda)<(1+\sqrt\Lambda)^2,\qquad\text{that is,}\qquad p<\frac{1+\sqrt\Lambda}{\sqrt{1+\Lambda}} .
\end{equation}
This bound is $1+\Lambda^{-1/2}+O(\Lambda^{-1})$ as $\Lambda\to\infty$. In particular $D^s\tau^*=0$, and the Sobolev traces of $\tau^*$ are $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$. The admissible exponents depend on the density only through $M/m$, and on nothing else; as $\Lambda\to\infty$ the order $\Lambda^{-1/2}$ of $p-1$ is optimal (Corollary~\ref{cor:bvsOrder}).
\end{theorem}

\begin{corollary}\label{cor:bvJ}
(a) In this setting the set of points of $\cR^\circ$ where $\tau^*$ is discontinuous is $\mathcal H^{D-1}$-negligible, for any non-decreasing representative; under the two bounds (B) of Section~\ref{sec:cuthr} it is even $\mathcal H^{D-1-2\varepsilon}$-negligible (Theorem~\ref{thm:thrH} for $D\ge3$; for $D=2$ it is empty, Theorem~\ref{thm:thr}(a)). (b) Let $g=\Omega^2g_0$, with $g_0$ as in setting (G) and $\Omega$ measurable, $0<\Omega_{\min}\le\Omega\le\Omega_{\max}$. Then $\cS^g_\rho=\cS^{g_0}_{\rho\Omega^D}$ on $\cM_D$, its unique maximizer is that of $\cS^{g_0}_{\rho\Omega^D}$, and it lies in $W^{1,1+\varepsilon}$ with $\varepsilon$ depending on $(m/M)(\Omega_{\min}/\Omega_{\max})^D$.
\end{corollary}

\begin{proof}
(a) By Theorem~\ref{thm:bvW}, $|D\tau^*|=|\nabla\tau^*|\,d\mathrm{vol}$. Every non-decreasing representative lies between the envelopes, so it is discontinuous at $x\in\cR^\circ$ if and only if $\tau^{*+}(x)>\tau^*_-(x)$. For a compact $K\subset\cR^\circ$ and $\gamma>0$, let $E_{\gamma,K}=\{x\in K:\tau^{*+}-\tau^*_-\ge\gamma\}$. Slicing along short timelike segments from $I^-(x)$ to $I^+(x)$ gives $|D\tau^*|(B_r(x))\ge c_K\gamma r^{D-1}$ at each of its points for small $r$. The density theorem for measures gives $\mathcal H^{D-1}(E_{\gamma,K})\le C(c_K\gamma)^{-1}|D\tau^*|(U)$ for every open $U\supset E_{\gamma,K}$; so $E_{\gamma,K}$ is Lebesgue-null, $|D\tau^*|(E_{\gamma,K})=0$, and outer regularity gives $\mathcal H^{D-1}(E_{\gamma,K})=0$. (b) $q_g=\Omega^{-2}q_{g_0}$ gives $F_g(p)-\frac1D\ln\rho=F_{g_0}(p)-\frac1D\ln(\rho\Omega^D)$ and $\rho\,d\mathrm{vol}_g=\rho\Omega^D\,d\mathrm{vol}_{g_0}$; apply Theorem~\ref{thm:Exist} and Theorem~\ref{thm:bvW} to $(g_0,\rho\Omega^D)$.
\end{proof}

\begin{remark}[Regularity of the metric]\label{rem:bvJ}
The proof below uses $g$ only through the splitting $g=N^2(dt^2-k_t)$ with $N$, $k_t$, $\partial_tN$, $\partial_tk_t$ continuous on a compact slab on which $dt$ is timelike, faces included. For $g\in C^2$ and spacelike faces, the flow of $\nabla t/q(dt)$ gives such a chart.
\end{remark}

The proof uses one comparison. Shift each vertical line toward the future by a small amount that vanishes at its lower end, and allow the time $\tau^*$ to read its values there at a price $l$ per unit of the shift parameter. Let ${\mathsf g}=\zeta f$ be the vertical slope $f$ of $\tau^*$ multiplied by the weight $\zeta$ that gives the size of the shift, and $E_l$ the set where this pays. The first variation says that the $\rho$-weighted harmonic mean of ${\mathsf g}$ on $E_l$ is at least $l/2$; the rising sun lemma says that its integral there is at most about $l$ times the volume of $E_{(1-\delta)l}$, for a small $\delta$. For $N>0$ let $H$ be the smaller of $N$ and of the largest price at which some shift pays, so that $E_l=\{H>l\}$ for $l<N$. Integrated over the prices $l\le N$ against $l^{p-1}dl$, the two facts become, up to lower-order terms,
\[
\int\frac{H^{p+1}}{\mathsf g}\,\rho\le2\,\frac{p+1}p\int H^p\rho,\qquad \int{\mathsf g}H^{p-1}\lesssim\frac{p-1}p\int H^p .
\]
By the inequality of arithmetic and geometric means, the first one bounds $\int H^p$ by $\int{\mathsf g}H^{p-1}$ times a constant of order $\sqrt\Lambda$. When $(p-1)\sqrt\Lambda$ is small, the second one is then possible only if the two integrals stay bounded as $N\to\infty$. The same comparison, read in the reversed time, sees the lower ends.

\paragraph{The cone inequality and the first variation.} Write $p=\nabla\tau^*=f\,dt+p_x$ for the absolutely continuous part. Since $\cS_\rho[\tau^*]>-\infty$ and $\rho>0$, $p$ is future timelike almost everywhere: $f>|p_x|$, the norm being dual to $k_t$. For a future causal covector $\sigma=\sigma_tdt+\sigma_x$,
\begin{equation}\label{eq:bvcone}
\sigma(A(p))\ge\frac{\sigma_t}{f+|p_x|}\ge\frac{\sigma_t}{2f},
\end{equation}
since $A(p)=(f\partial_t-k_t^{-1}p_x)/(f^2-|p_x|^2)$ and $|\sigma_x|\le\sigma_t$. The first variation (Lemma~\ref{lem:cu1-2}, whose proof uses only Section~\ref{sec:found}) gives
\begin{equation}\label{eq:bvfv}
\int\nabla U(A(p))\,d\mu\le1=\int p(A(p))\,d\mu\qquad(U\in\cM_D).
\end{equation}

\paragraph{Shifts.} On the slab, keep in mind the weight $\zeta_+(t)=te^{K_1t}$: a point at height $t$ can use the value at $t+r\zeta_+(t)$ at the cost $lr$. The shift fixes the lower face, and stretches the time coordinate enough to preserve causality. Because the weight vanishes at the lower end, this comparison alone cannot detect an atom there; we shall repeat it with time reversed. We give the conditions for a general weight, for use in Proposition~\ref{prop:bvregions}, and check this particular weight in the proof of Theorem~\ref{thm:bvW}. Let $C_J$ bound $|\partial_t\ln J|$ and fix
\begin{equation}\label{eq:bvK1}
\begin{gathered}
K_1\ge\max(2,8C_0e^{C_0}),\qquad r_1=\frac{e^{-K_1}}{2C_0+2K_1},\\
L_*=\max\Bigl(50(1+K_1)e^{K_1},\frac2{r_1},150\,C_Je^{K_1}\Bigr),
\end{gathered}
\end{equation}
so that $r_1e^{K_1}\le\frac14$ and $C_0r_1e^{K_1}\le\frac12$. Consider a domain fibered over a base $B\subset\Sigma_0$ by vertical intervals $(a_x,b_x)$ of length $w(x)\le1$, together with the representative $s$ of $\tau^*$ that is non-decreasing along future causal curves, vertically right-continuous on $(a_x,b_x)$, equal to $0$ at levels $t\le a_x$ and to $1$ at levels $t\ge b_x$ (in the slab, that of Lemma~\ref{lem:cu1-1}). Let $\nu_x$ be the distributional derivative of $t\mapsto s(t,x)$ on $\mathbb R$, so extended by constants: a probability on $[a_x,b_x]$ whose atoms at $a_x$ and $b_x$ are the trace defects, with absolutely continuous part $f(\cdot,x)\,dt$ for almost every $x$~\cite[Thms.~3.107--3.108]{AFP00}, and singular part $\nu_x^s$, end atoms included. Thus $\nu_x((t,v])=s(v,x)-s(t,x)$ for $a_x<t<v\le b_x$.

\emph{Time reversal.} Replacing $t$ by $1-t$ and $\tau^*$ by $1-\tau^*$, we reverse the metric, the density, the domain and the time orientation as well, and take for $s$ the right-continuous representative of the reversed class. It may differ from $1-s(1-t,x)$ at the jumps, but the two agree almost everywhere. So on almost every fiber the extensions by constants have the same distributional derivative: $\nu_x$ is reflected, end atoms included.

A Borel function $\zeta>0$ on the domain is an \emph{admissible weight} if on each fiber it is increasing and Lipschitz in $t$, with $\zeta(a_x^+,x)=0$, $\zeta\le e^{K_1}$ and $|\partial_t\zeta|\le\ell_x$, and if $s\circ\Phi_r^\zeta$, $\Phi_r^\zeta(t,x)=(t+r\zeta(t,x),x)$, is non-decreasing along future causal curves for $0\le r\le r_1$. We extend $\zeta$ to $a_x$ by $0$ and to $b_x$ by continuity. For $l>0$ put
\[
V_l^\zeta=\sup_{0\le r\le r_1}\{s\circ\Phi_r^\zeta-lr\},\qquad E_l^\zeta=\{V_l^\zeta>s\},\qquad {\mathsf g}=\zeta f,\qquad\eta_x=\zeta(\cdot,x)\,\nu_x .
\]
Since $r\mapsto s(t+r\zeta,x)$ is right-continuous for $t$ in the open fiber, the supremum may be taken over the rationals and $r_1$; so $V_l^\zeta$ is Borel, lies in $\cM_D$, and $s\le V_l^\zeta$. The sets $E_l^\zeta$ decrease in $l$. We write $|\cdot|_V$ for the volume $d\mathrm{vol}_g$.

\begin{lemma}[Variation]\label{lem:bvGehr}
Let $\zeta$ be an admissible weight and $l>0$. (a) At almost every point of $E_l^\zeta$, $\partial_tV_l^\zeta\ge l/\zeta$. (b) For any positive density $\rho$ as in Theorem~\ref{thm:Exist},
\begin{equation}\label{eq:bvvar}
\int_{E_l^\zeta}\Bigl(\frac l{\mathsf g}-2\Bigr)\rho\,d\mathrm{vol}_g\le0 .
\end{equation}
If moreover $m\le\rho\le M$, then $|E_l^\zeta|_V\le(1+\Lambda)\,|\{{\mathsf g}>l/4\}|_V$.
\end{lemma}

\begin{proof}
(a) At a point where $s$ is vertically continuous, $V=V_l^\zeta$ is vertically differentiable and $V(t)>s(t)$, a maximizing sequence $r_i$ stays $\ge\delta>0$. For small $h>0$, $r_i'=(r_i\zeta(t)-h)/\zeta(t+h)$ reaches the same point $t+r_i\zeta(t)$ from $t+h$, $0\le r_i'\le r_i$, and $r_i-r_i'\ge h/\zeta(t+h)$ since $\zeta$ increases on the fiber. So $V(t+h)-V(t)\ge lh/\zeta(t+h)$. (b) Let $U=V_l^\zeta$ and $E=E_l^\zeta$. Off $E$, $U=s$, so $\nabla U=p$ a.e.\ there (\cite{ArtA}, Lemma~5.2), and \eqref{eq:bvfv} gives $\int_E(\nabla U(A(p))-1)\,d\mu\le0$. By \eqref{eq:bvcone} and (a), $\nabla U(A(p))\ge l/(2{\mathsf g})$ a.e.\ on $E$; this is~\eqref{eq:bvvar}. Under two bounds, $\int_E(\frac l{\mathsf g}-2)_+\le\Lambda\int_E(2-\frac l{\mathsf g})_+$ by~\eqref{eq:bvvar}. On $\{{\mathsf g}\le l/4\}$, $\frac l{\mathsf g}-2\ge2$, and $(2-\frac l{\mathsf g})_+\le2$ vanishes off $\{{\mathsf g}>l/2\}$; so $|E\cap\{{\mathsf g}\le l/4\}|_V\le\Lambda|\{{\mathsf g}>l/2\}|_V$, which gives the last claim.
\end{proof}

\begin{lemma}[Rising sun]\label{lem:bvsun}
Let $\zeta$ be an admissible weight. For almost every $x$, with $\eta_x^s$ the singular part of $\eta_x$, for every $\delta\in(0,\frac12]$ and every $l>\max(\ell_x/\delta,2/r_1)$,
\begin{equation}\label{eq:bvsuneq}
\int J\,d\eta_x^s+\int\one_{E_l^\zeta}(t,x)\,{\mathsf g}\,J\,dt\le e^{C_Je^{K_1}/l}\;l\int\one_{E_{(1-\delta)l}^\zeta}(t,x)\,J\,dt .
\end{equation}
For every $l>0$, ${\mathsf g}\le l$ almost everywhere off $E_l^\zeta$.
\end{lemma}

\begin{proof}
Fix $x$, drop it from the notation, and let $(a,b)=(a_x,b_x)$, $G(t)=\eta((a,t])-l(t-a)$ on $[a,b]$, and
\[
O=\{t\in(a,b):G(v)>G(t)\text{ for some }v\in(t,b]\}.
\]
$G$ is right-continuous and has only upward jumps, so it is upper semicontinuous, and $O$ is open.

\emph{Components.} For $a<v\le b$, $\eta((a,v])\le\zeta(v)\le\ell_x(v-a)<l(v-a)$, so $G(v)<G(a)$: like the points of $(a,b)\setminus O$, the point $a$ satisfies $G(v)\le G(a)$ for all $v>a$. Let $(\alpha,\beta)$ be a component of $O$. Then $G(\beta)\le G(\alpha)$. For $t\in(\alpha,\beta)$ let $y$ be a maximum point of $G$ on $[t,b]$. Since $t\in O$, $G(y)>G(t)$, and $y\notin O$, so $y\ge\beta$; if $y>\beta$ then $\beta\in(a,b)\setminus O$ and $G(\beta)\ge G(y)$. Hence $G(t)<G(\beta)$, and $t\downarrow\alpha$ gives $G(\alpha)\le G(\beta)$. Thus $\eta((\alpha,\beta])=l(\beta-\alpha)$, and $l(\beta-\alpha)\le\zeta(b)\le e^{K_1}$.

\emph{Outside the components.} Let $O'$ be the union of the disjoint intervals $(\alpha,\beta]$ and $P=(a,b]\setminus O'$. Including the right endpoint leaves the length unchanged and retains any atom at $\beta$ in the identity $\eta((\alpha,\beta])=l(\beta-\alpha)$. If $\eta(\{v\})>0$, then $G(t)<G(v)$ for $t<v$ close to $v$, so $v\in O'$: $\eta$ has no atom in $P$. If an open interval $W$ meets $P$, let $t_n\in P\cap W$ decrease to $\inf(P\cap W)$ (or be equal to it). If $t_n<b$, then $t_n\notin O$ gives $\eta(P\cap(t_n,\sup W))\le l|W|$; if $t_n=b$, this set does not meet $[a,b]$. As $P$ carries no atom, $\eta(P\cap W)\le l|W|$ in the limit. Covering a Borel subset of $P$ by open intervals, $\eta|_P\le l\,dt|_P$. So $\eta|_P$ is absolutely continuous, with density ${\mathsf g}\le l$, and $\eta^s$ is carried by $O'$. As $J$ varies on a component by a factor at most $e^{C_J(\beta-\alpha)}\le e^{C_Je^{K_1}/l}$,
\[
\int J\,d\eta^s+\int_O{\mathsf g}J\,dt=\sum\int_{(\alpha,\beta]}J\,d\eta\le e^{C_Je^{K_1}/l}\,l\int_OJ\,dt .
\]

\emph{Comparison of the sets.} We claim that $(E_l^\zeta)_x\subset O\subset(E_{(1-\delta)l}^\zeta)_x$, which gives~\eqref{eq:bvsuneq}. If $t\in E_l^\zeta$, there is $r\in(0,r_1]$ with $s(t+r\zeta(t))-s(t)>lr$; with $v=\min(t+r\zeta(t),b)$, $\eta((t,v])\ge\zeta(t)(s(v)-s(t))>lr\zeta(t)\ge l(v-t)$, so $t\in O$. Conversely, let $t\in O$ and $v\in(t,b]$ with $\eta((t,v])>l(v-t)$. As $\zeta\le\zeta(t)+\ell_x(v-t)$ on $(t,v]$ and $\nu$ is a probability, $\eta((t,v])\le\zeta(t)(s(v)-s(t))+\ell_x(v-t)$, so with $r=(v-t)/\zeta(t)$, $s(v)-s(t)>(l-\ell_x)r\ge(1-\delta)lr$. In particular $r<1/((1-\delta)l)\le2/l\le r_1$, and $V_{(1-\delta)l}^\zeta(t)\ge s(v)-(1-\delta)lr>s(t)$. \emph{Last claim.} Let $l>0$, and let $t$ be a point where $s$ is differentiable in $t$ with derivative $f(t)$ and ${\mathsf g}(t)>l$: letting $r\downarrow0$ in $(s(t+r\zeta(t))-s(t))/r\to {\mathsf g}(t)$ gives $t\in E_l^\zeta$.
\end{proof}

\begin{lemma}[Absorption]\label{lem:bvabs}
Let $m\le\rho\le M$ and let $\zeta$ be an admissible weight. (a) If $x\mapsto L_x$ is a Borel function with $L_x\ge\max(50\ell_x,2/r_1,150\,C_Je^{K_1})$ and $0<e\le1/(3\sqrt\Lambda)$, then
\[
\int(\zeta f)^{1+e}\,d\mathrm{vol}_g\le11\,e^{K_1}(\max J)\int_BL_x^{e}\,dx .
\]
(b) If $B$ has finite measure, $p>1$ satisfies~\eqref{eq:bvcond} and $\int_B\ell_x^{p-1}dx<\infty$, then $\zeta f\in L^p$.
\end{lemma}

\begin{proof}
In (a) we may assume that the right side is finite, and then $B$ has finite measure, since $L_x\ge2/r_1$. Let $F_\zeta=\sup_{0<r\le r_1}(s\circ\Phi_r^\zeta-s)/r$, so that $E_l^\zeta=\{F_\zeta>l\}$, and $F_\zeta\ge {\mathsf g}$ a.e.\ by the last claim of Lemma~\ref{lem:bvsun}. Fix $p>1$ and $N>0$, and let $H=\min(F_\zeta,N)$. Integrals are for $d\mathrm{vol}_g$. As $H\le N$ and ${\mathsf g}\in L^1$, $\int H^p$ and $\int {\mathsf g}H^{p-1}$ are finite.

\emph{First variation.} Integrate~\eqref{eq:bvvar} against $l^{p-1}dl$ over $(0,N)$ and divide by $\sqrt{mM}$. With $\theta=\rho/\sqrt{mM}$,
\begin{equation}\label{eq:bvabsV}
\frac1{p+1}\int\theta\,\frac{H^{p+1}}{\mathsf g}\le\frac2p\int\theta H^p<\infty .
\end{equation}
At almost every point, the inequality of arithmetic and geometric means gives
\[
(1+\theta)H^p\le\frac{p\,\theta}{2(p+1)}\,\frac{H^{p+1}}{\mathsf g}+\frac{p+1}{2p}\,\frac{(1+\theta)^2}\theta\,{\mathsf g}H^{p-1},\qquad \frac{(1+\theta)^2}\theta\le\frac{(1+\sqrt\Lambda)^2}{\sqrt\Lambda},
\]
because $\Lambda^{-1/2}\le\theta\le\Lambda^{1/2}$ and $\theta+1/\theta$ is largest at the two ends. Integrate. By~\eqref{eq:bvabsV} the first term on the right is at most $\int\theta H^p$, which we subtract:
\begin{equation}\label{eq:bvabsA}
\int H^p\le\frac{p+1}p\,c_\Lambda\int {\mathsf g}H^{p-1},\qquad c_\Lambda=\frac{(1+\sqrt\Lambda)^2}{2\sqrt\Lambda} .
\end{equation}

\emph{Rising sun.} Let $0<\delta\le\frac12$ and let $L_x\ge\max(\ell_x/\delta,2/r_1)$ be Borel. Write $\int {\mathsf g}H^{p-1}=(p-1)\int_0^Nl^{p-2}\int_{E_l^\zeta}{\mathsf g}\,dl$, and split according to whether $l\le L_x$ or $l>L_x$ on the fiber. A fiber carries at most $\int {\mathsf g}J\,dt\le e^{K_1}\max J$, so the first part is at most $\mathsf R=e^{K_1}(\max J)\int_BL_x^{p-1}dx$. For the second, use~\eqref{eq:bvsuneq} and the change of variables $l\mapsto l/(1-\delta)$:
\begin{equation}\label{eq:bvabsB}
\int {\mathsf g}H^{p-1}\le\mathsf R+\frac{p-1}p\,q\int H^p,\qquad q=(1-\delta)^{-p}\sup_xe^{C_Je^{K_1}/L_x} .
\end{equation}

\emph{Conclusion.} By~\eqref{eq:bvabsA} and~\eqref{eq:bvabsB}, if $(1-p^{-2})c_\Lambda q<1$ and $\mathsf R<\infty$, then
\[
\int {\mathsf g}H^{p-1}\le\frac{\mathsf R}{1-(1-p^{-2})c_\Lambda q}
\]
for every $N$, and $\int {\mathsf g}^p\le\liminf_{N\to\infty}\int {\mathsf g}H^{p-1}$ has the same bound.

(b) As $(1+\sqrt\Lambda)^2-2\sqrt\Lambda=1+\Lambda$, the condition $(1-p^{-2})c_\Lambda<1$ is exactly~\eqref{eq:bvcond}. Take $L_x=\ell_x/\delta+L$. For $\delta$ small and $L$ large, $q$ is as close to $1$ as we like, and $\mathsf R<\infty$.

(a) Let $p=1+e$ and $\lambda=\sqrt\Lambda\ge1$. As $1-p^{-2}$ increases with $e\le1/(3\lambda)$,
\[
(1-p^{-2})c_\Lambda\le\frac{6\lambda+1}{(3\lambda+1)^2}\cdot\frac{(1+\lambda)^2}{2\lambda}\le\frac78,
\]
since $7\lambda(3\lambda+1)^2-4(6\lambda+1)(1+\lambda)^2=(\lambda-1)(39\lambda^2+29\lambda+4)\ge0$. With $\delta=\frac1{50}$, $p\le\frac43$ and $C_Je^{K_1}/L_x\le\frac1{150}$, $q\le1.035$. So $(1-p^{-2})c_\Lambda q\le0.906$, and the factor of $\mathsf R$ is less than $11$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bvW}]
\emph{The weight.} In the slab, $a_x=0$, $b_x=1$, and $\zeta_+=e^{K_1t}t$ is an admissible weight with $\ell_x=(1+K_1)e^{K_1}$: along a future causal curve parametrized by $t$, $(\zeta_+)'=e^{K_1t}(1+K_1t)\ge K_1\zeta_+$, so $t'=t+r\zeta_+$ has $\dot t'\ge(1+K_1r\zeta_+)\dot t$, while $|\dot x|_{k_{t'}}\le e^{C_0r\zeta_+}\dot t\le(1+2C_0r\zeta_+)\dot t$ since $C_0r\zeta_+\le\frac12$; as $2C_0\le K_1$, images of causal curves are causal, and beyond the face $t=1$ the value is $1$.

\emph{No singular part.} Integrate~\eqref{eq:bvsuneq}, $\delta=\frac12$, in $x$; the singular term is measurable in $x$, since $x\mapsto\nu_x$ is a Borel kernel (determined by the one-sided limits of $s$ at rational levels) and the absolutely continuous part is the integral of a Borel version of $f$. By Lemma~\ref{lem:bvGehr}(b) the right side is at most $C\,l\,|\{{\mathsf g}>l/8\}|_V$, which tends to $0$ as $l\to\infty$ because ${\mathsf g}\in L^1$. So $\zeta_+\nu_x^s=0$ for almost every $x$, and $\nu_x^s$ is carried by the lower end. Time reversal preserves the setting and turns the weight into $\zeta_-=e^{K_1(1-t)}(1-t)$. So $\nu_x^s$ is also carried by the upper end, and $\nu_x^s=0$ for almost every $x$: almost every vertical slice is absolutely continuous, with no atoms at the ends. By Fubini, $D_t\tau^*=f\,dt\,dx$ in the interior, and $|D^s\tau^*|_h\le C_1D^s\tau^*(\partial_t)=0$. The vertical limits $0$ and $1$ are the Sobolev traces.

\emph{Integrability.} Lemma~\ref{lem:bvabs}(a) with $L_x=L_*$ gives
\[
\int(\zeta_\pm f)^{1+\varepsilon}d\mathrm{vol}_g\le11L_*^\varepsilon e^{K_1}(\max J)|\Sigma_0|_{dx}.
\]
Since $\zeta_++\zeta_-\ge t+(1-t)=1$,
\[
|d\tau^*|_h^{1+\varepsilon}\le C_1^{1+\varepsilon}f^{1+\varepsilon}\le C_1^{1+\varepsilon}2^\varepsilon\bigl((\zeta_+f)^{1+\varepsilon}+(\zeta_-f)^{1+\varepsilon}\bigr),
\]
and $2\cdot11\cdot2^{1/3}<28$. Part (b) of the lemma gives the exponents~\eqref{eq:bvcond}.
\end{proof}

\begin{remark}[Sources]\label{rem:bvconst}
The covering step is a version of Riesz's rising sun argument~\cite{Rie32} that allows atoms, and the absorption is a layer-cake form of Gehring's lemma~\cite{Geh73}, whose reverse inequality is supplied here by the variational problem.
\end{remark}

The theorem does not give the weak Euler--Lagrange equation: under one bound the examples of Theorem~\ref{thm:cu5-7} have $D^s\tau^*=0$ and a non-zero defect. Under two bounds the defect vanishes by Theorem~\ref{thm:cu5-9}, by a different argument.

\subsection{Causally convex regions}
\paragraph{Regions.} The argument localizes to causally convex regions. The one-sided shift needs no thickness condition for a local gain; a global gain needs one.

\begin{proposition}\label{prop:bvregions}
Let $(\mathscr M,g)$ be smooth and globally hyperbolic, $\cR\subset\mathscr M$ a non-empty causally convex open set with compact closure, $\rho$ measurable with $0<m\le\rho\le M$ on $\cR$, $\int_\cR\rho=1$, and $\tau^*$ the maximizer of Theorem~\ref{thm:suppE} for $\mu=\rho\,d\mathrm{vol}_g|_\cR$. Fix an orthogonal splitting $\mathscr M\cong\mathbb R\times\Sigma$~\cite[Theorem~1.1]{BeSa05}; let $B$ be the projection of $\cR$ on $\Sigma$, and for $x\in B$ let $(a_x,b_x)$ be the vertical fiber of $\cR$ over $x$, of length $w(x)$. Let $\Lambda=M/m$ and $\varepsilon=1/(3\sqrt\Lambda)$.
(a) $\tau^*\in W^{1,1}(\cR)$, and on almost every fiber $t\mapsto\tau^*(t,x)$ is absolutely continuous and strictly increasing from $0$ to $1$.
(b) If $\int_Bw^{-\varepsilon_0}dx<\infty$ for some $\varepsilon_0>0$, then $\tau^*\in W^{1,1+\varepsilon'}(\cR)$ with $\varepsilon'=\min(\varepsilon_0,\varepsilon)$. More generally $\tau^*\in W^{1,p}(\cR)$ for every $p$ satisfying~\eqref{eq:bvcond} with $\int_Bw^{1-p}dx<\infty$.
(c) Without any condition on $w$, $\int_\cR(w\,\partial_t\tau^*)^{1+\varepsilon}d\mathrm{vol}_g<\infty$. In particular $\tau^*\in W^{1,1+\varepsilon}_{\mathrm{loc}}(\cR)$, with a bound on a compact set $K\subset\cR$ that depends on $K$ only through $\min_Kw$. The same holds with $1+\varepsilon$ replaced by any $p$ satisfying~\eqref{eq:bvcond}.
\end{proposition}

For the flat diamond $\{|t|+|x|<1\}$, $w(x)=2(1-|x|)$ and $\int(1-|x|)^{-a}dx<\infty$ for every $a<1$, so (b) holds. The condition is necessary for a global gain at the exponent $\varepsilon$: once (a) holds, Hölder's inequality on a fiber gives $w(x)^{-\varepsilon}\le\int_{a_x}^{b_x}f^{1+\varepsilon}dt$. Part (c) does not give (b) by itself: integral bounds on $wf$ and on $w^{-\varepsilon}$ allow the derivative to concentrate on short fibers. The proof of (b) therefore uses a weight normalized by the length of the fiber.

\begin{lemma}\label{lem:bvLip}
Rescale $t$ so that $t(\bar\cR)\subset(\frac14,\frac34)$ and take the constants $C_0,C_1,C_J,J$ on $[0,1]\times P'$, for a compact neighborhood $P'$ of the projection of $\bar\cR$. (a) The functions $x\mapsto a_x$ and $x\mapsto b_x$ are locally Lipschitz on $B$, and their graphs are achronal. (b) Let $\gamma(t)=(t,x(t))$, $t\in[t_1,t_2]$, be a future causal curve in $\cR$, $u(t)=t-a_{x(t)}$ and $v(t)=b_{x(t)}-t$. Then $u$ and $v$ are absolutely continuous, $u'\ge1-e^{C_0u}\ge-C_0ue^{C_0u}$ and $v'\le e^{C_0v}-1\le C_0ve^{C_0v}$ almost everywhere.
\end{lemma}

\begin{proof}
(b), assuming (a). Fix $t$ and $\delta\in(0,u(t))$, and let $\sigma(r)=(\ell(r),x(t+r))$, $0\le r\le h$, with $\ell(0)=a_{x(t)}+\delta$ and $\ell'=e^{C_0D}$, $D(r)=t+r-\ell(r)$. Then $D'=1-e^{C_0D}$ and $D(0)>0$; as $D=0$ is a stationary solution, $0\le D\le u(t)$. Since $|\dot x(t+r)|_{k_{t+r}}\le1$, $|\dot x(t+r)|_{k_{\ell(r)}}\le e^{C_0D(r)}=\ell'(r)$, so $\sigma$ is future causal. Its endpoint lies at level $\ell(h)\le t+h$ below $\gamma(t+h)$, so $\sigma(h)\in J^+(\sigma(0))\cap J^-(\gamma(t+h))\subset\cR$ by causal convexity. Hence $a_{x(t+h)}<\ell(h)\le a_{x(t)}+\delta+he^{C_0u(t)}$, and $\delta\to0$ gives $a_{x(t+h)}-a_{x(t)}\le he^{C_0u(t)}$. By (a) and the bounded spatial speed of $\gamma$, $a\circ x$ is Lipschitz, and $u'\ge1-e^{C_0u}\ge-C_0ue^{C_0u}$ follows, since $e^y-1\le ye^y$. Time reversal gives the statement for $v$.
(a) Fix $x_0\in B$ and $t_c\in(a_{x_0},b_{x_0})$. As $\cR$ is open and $a$ is upper semicontinuous, there are a neighborhood $W$ of $x_0$, geodesically convex for $k_{t_c}$, and $\eta>0$ with $\{t_c\}\times W\subset\cR$ and $a<t_c-2\eta$ on $W$. For $x_1,x_2\in W$ joined by a unit-speed $k_{t_c}$-geodesic of length $d\le\eta e^{-C_0}$, the curve $r\mapsto(a_{x_1}+\delta+e^{C_0}r,x(r))$ is future causal and ends below $(t_c,x_2)\in\cR$ for $\delta\le\eta$; causal convexity gives $a_{x_2}<a_{x_1}+\delta+e^{C_0}d$. Exchanging $x_1$ and $x_2$, $a$ is Lipschitz near $x_0$; time reversal treats $b$. If $(a_{x_1},x_1)\ll(a_{x_2},x_2)$, then $(a_{x_1}+\delta,x_1)\ll(a_{x_2},x_2)\preceq(a_{x_2}+\delta,x_2)$ for small $\delta>0$, and a causal curve between these two points of $\cR$ would pass through $(a_{x_2},x_2)\notin\cR$, contradicting causal convexity. So the graph of $a$ is achronal, and likewise that of $b$.
\end{proof}

On $\cR$ let $s(z)=\inf\{\tau^*(z'):z'\in I^+(z)\cap\cR\}$, and $s=0$ at levels $t\le a_x$, $s=1$ at levels $t\ge b_x$. As in Lemma~\ref{lem:cu1-1}, whose proof uses only that $\cR$ is open and the local cones, $s$ does not depend on the monotone representative, is Borel, equals $\tau^*$ almost everywhere and is non-decreasing along future causal curves of $\cR$; it is vertically right-continuous because $I^+((t,x))=\bigcup_{t'>t}I^+((t',x))$. Once Proposition~\ref{prop:bvregions}(a) is proved, on almost every fiber $s$ is a right-continuous monotone function equal almost everywhere to an absolutely continuous one, hence equal to it on the whole open fiber.

\begin{lemma}\label{lem:bvweights}
With $K_1$ and $r_1$ as in~\eqref{eq:bvK1}, the weights
\[
\zeta_+=e^{K_1t}(t-a_x),\qquad\hat\zeta_+=e^{K_1t}\,\frac{t-a_x}{w(x)}
\]
are admissible weights, with $\ell_x=(1+K_1)e^{K_1}$ and $\ell_x=(1+K_1)e^{K_1}/w(x)$ respectively; and so are, after the time reversal $t\mapsto1-t$, $s\mapsto1-s$, the weights $\zeta_-=e^{K_1(1-t)}(b_x-t)$ and $\hat\zeta_-=e^{K_1(1-t)}(b_x-t)/w(x)$.
\end{lemma}

\begin{proof}
The fiber properties are clear ($t-a_x\le w\le1$). Let $\gamma$ be a future causal curve in $\cR$, parametrized by $t$, $C=C_0e^{C_0}$, and $u,v$ as in Lemma~\ref{lem:bvLip}, so that $u'\ge-Cu$ and $v'\le Cv$; along $\gamma$, $w=u+v$. Then $(\zeta_+\circ\gamma)'=e^{K_1t}(K_1u+u')\ge(K_1-C)\zeta_+$, and $(u/w)'=(u'v-uv')/w^2\ge-2Cuv/w^2\ge-2Cu/w$, so $(\hat\zeta_+\circ\gamma)'\ge(K_1-2C)\hat\zeta_+$. In both cases the derivative is at least $\frac34K_1\zeta$, since $K_1\ge8C$. The shifted time $t'=t+r\zeta$ satisfies $\dot t'\ge1+\frac34K_1r\zeta$ and $|\dot x|_{k_{t'}}\le e^{C_0r\zeta}\le1+2C_0r\zeta$, because $C_0r\zeta\le C_0r_1e^{K_1}\le\frac12$; as $2C_0\le\frac34K_1$, the image curve is causal. It stays at levels in $(0,1)$ because $r\zeta\le\frac14$. If $z_1\preceq z_2$ in $\cR$ and $\Phi^\zeta_rz_2$ is at or above the top of its fiber, $s(\Phi^\zeta_rz_2)=1$. Otherwise $\Phi_r^\zeta z_2\in\cR$; if $\Phi_r^\zeta z_1$ were at or above the top of its fiber, the vertical segment from $z_1$ to $\Phi_r^\zeta z_1$ followed by the image of a causal curve from $z_1$ to $z_2$ would be a causal curve between two points of $\cR$ leaving $\cR$. In the remaining case both images lie in $\cR$, on a causal curve, and $s\circ\Phi^\zeta_rz_1\le s\circ\Phi^\zeta_rz_2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bvregions}]
Competitors on $\cR$ are restrictions of ambient isotone functions (by the sup-extension and causal convexity), so Lemma~\ref{lem:supp0}, Lemma~\ref{lem:suppQ} and the first variation hold on $\cR$. By Lemma~\ref{lem:bvweights}, $\zeta_\pm$ and $\hat\zeta_\pm$ are admissible weights, and Lemmas~\ref{lem:bvGehr}--\ref{lem:bvabs} apply to them.
(a) For $\zeta_\pm$ the constants $\ell_x$ do not depend on $x$, and the paragraph ``No singular part'' in the proof of Theorem~\ref{thm:bvW} applies verbatim: $\zeta_+\nu_x^s=\zeta_-\nu_x^s=0$, so $\nu_x^s=0$ for almost every $x$. Strict monotonicity comes from $f>0$ a.e.
(c) Lemma~\ref{lem:bvabs}(a) with $L_x=L_*$ gives $\int(\zeta_\pm f)^{1+\varepsilon}d\mathrm{vol}_g\le11L_*^\varepsilon e^{K_1}(\max J)|B|_{dx}$, and Lemma~\ref{lem:bvabs}(b) treats the exponents~\eqref{eq:bvcond}. Since $e^{K_1t},e^{K_1(1-t)}\ge1$, $\zeta_++\zeta_-\ge w$, so $wf\le\zeta_+f+\zeta_-f$. On a compact set $K\subset\cR$, $w\ge\min_Kw>0$, and $|d\tau^*|_h\le C_1f$.
(b) The function $w=b-a$ is continuous on $B$ by Lemma~\ref{lem:bvLip}(a), and $w\le1$, so $L_x=L_*/w(x)$ is a Borel admissible threshold for $\hat\zeta_\pm$ in Lemma~\ref{lem:bvabs}(a). With the exponent $\varepsilon'\le\varepsilon$, it gives $\int(\hat\zeta_\pm f)^{1+\varepsilon'}d\mathrm{vol}_g\le11L_*^{\varepsilon'}e^{K_1}(\max J)\int_Bw^{-\varepsilon'}dx<\infty$. Since $\hat\zeta_++\hat\zeta_-\ge\bigl((t-a_x)+(b_x-t)\bigr)/w=1$, $f\in L^{1+\varepsilon'}(\cR)$, and $|d\tau^*|_h\le C_1f$ concludes. For $p$ as in~\eqref{eq:bvcond} with $\int_Bw^{1-p}dx<\infty$, Lemma~\ref{lem:bvabs}(b) applies to $\hat\zeta_\pm$ in the same way.
\end{proof}

\subsection{The optimal order of the exponent}\label{sec:bvsharp}

\begin{theorem}[Sharpness]\label{thm:bvsSharp}
Let $\Lambda>1$ and $p_0=(\sqrt\Lambda+1)/(\sqrt\Lambda-1)$. On the flat cylinder $\mathcal C_{1/2}=[0,\frac12]\times(\mathbb R/\frac12\mathbb Z)$, $g=dt^2-dx^2$, there are a measurable density $\rho$ with $\int\rho=1$ and $\operatorname{ess\,sup}\rho\le\Lambda\operatorname{ess\,inf}\rho$, and a point $z_0$ in the interior, such that $\tau^*$ is continuous, $\tau^*\in W^{1,1}$, and $\int_U|d\tau^*|^{p_0}=\infty$ for every neighborhood $U$ of $z_0$; so $\tau^*\notin W^{1,p}(U)$ for every $p\ge p_0$. The same holds on $\mathcal C_{1/2}\times\mathbb T^{D-2}$, with a flat torus of volume one, for every $D\ge3$, with $\tau^*$ independent of the torus variable.
\end{theorem}

\begin{corollary}[The order of the sharp exponent]\label{cor:bvsOrder}
For $\Lambda>1$ let $p^*(\Lambda)$ be the supremum of the $p\ge1$ such that $\tau^*\in W^{1,p}_{\mathrm{loc}}$ for every density of contrast at most $\Lambda$ on the cylinders of Theorem~\ref{thm:bvsSharp}. Then
\begin{gather*}
\frac{1+\sqrt\Lambda}{\sqrt{1+\Lambda}}\le p^*(\Lambda)\le\frac{\sqrt\Lambda+1}{\sqrt\Lambda-1}=1+\frac2{\sqrt\Lambda-1},\\
1\le\liminf_{\Lambda\to\infty}\sqrt\Lambda\,(p^*(\Lambda)-1)\le\limsup_{\Lambda\to\infty}\sqrt\Lambda\,(p^*(\Lambda)-1)\le2 ,
\end{gather*}
and if $p^*(\Lambda)=(\sqrt\Lambda+1)/(\sqrt\Lambda-1)$, the supremum is not attained. The lower bounds hold in every geometry of setting (G) (Theorem~\ref{thm:bvW}).
\end{corollary}

So $p^*(\Lambda)-1$ is of order $\Lambda^{-1/2}$. The proof of Theorem~\ref{thm:bvsSharp} is by convex integration. In null coordinates a candidate time $s$ and a stream function $y$ of a candidate current are calibrated when their Jacobian lies in a quadric and the current has the right boundary values; the density is then read off the Jacobian. The quadric contains rank-one segments along which the density moves linearly, and a staircase laminate climbs along them. Its exponent is computed exactly (Lemma~\ref{lem:bvsExp}), and the realization of finite laminates by Astala, Faraco and Székelyhidi~\cite{AFS08} and the in-approximation theorem of Müller and Šverák~\cite{MS03} yield an exact Lipschitz solution on each square. Gluing these solutions gives a continuous $W^{1,1}$ map whose gradient fails to belong to $L^{p_0}$ near $z_0$. The method is that of~\cite{AFS08} for elliptic equations, and the exponents correspond. For $\operatorname{div}(\sigma\nabla u)=0$ in the plane with $K^{-1}\le\sigma\le K$, of contrast $\Lambda=K^2$, the critical exponent is $2K/(K-1)=p_0+1$ (\cite{AFS08}, Theorems~1.1 and~1.2): it exceeds the natural exponent $2$ by $2/(\sqrt\Lambda-1)$, exactly as $p_0$ exceeds $1$. For related planar conductivity results, see~\cite{Far03,LN97}. For staircase laminates, see~\cite[Theorem~4.3]{KMSX24} and the restricted construction in~\cite[Theorem~1.3 and \S4]{BKMSV26}.

\paragraph{Calibrated pairs.} On $\mathcal C_{1/2}$ use $u=t+x$, $v=t-x$ on the universal cover. For a pair $(s,y)$ write
\[
Z=D_{u,v}(s,y)=\begin{pmatrix}s_u&s_v\\y_u&y_v\end{pmatrix}=\begin{pmatrix}a&b\\c&-d\end{pmatrix},\qquad F(Z)=ad-bc,
\]
and let $\mathcal K=\{Z:a,b,c,d>0,\ F(Z)=0\}$, $w(Z)=ad=bc$ on $\mathcal K$, and $\mathcal K_I=\{Z\in\mathcal K:w(Z)\in I\}$. On $\mathcal K$, $(c,d)=q(a,b)$ with $q>0$ and $w=qab$; we write $Z(a,b,q)$ for this matrix. The calibration constraint is $F(Z)=0$, and $F$ is not the determinant: $\det Z=-ad-bc$, which is $-2w$ on $\mathcal K$. Changing variables from $(t,x)$ to $(u,v)$ contributes a further factor $-2$.

\begin{lemma}\label{lem:bvsAlg}
For $Z\in\mathcal K$ and $ds=a\,du+b\,dv$: (i) $q_g(ds)=4ab$ and $A(ds)=(2b\,\partial_u+2a\,\partial_v)/(4ab)$; (ii) $Y=y_x\partial_t-y_t\partial_x=2d\,\partial_u+2c\,\partial_v=4w\,A(ds)$, a future timelike field; (iii) $\det D_{t,x}(s,y)=4w$; (iv) $|D_{t,x}s|\le2s_t$ and $|D_{t,x}y|\le2y_x$.
\end{lemma}

\begin{proof}
$g=du\,dv$, so $q(\alpha\,du+\beta\,dv)=4\alpha\beta$ and $(\alpha\,du+\beta\,dv)^\sharp=2\beta\,\partial_u+2\alpha\,\partial_v$. With $\partial_t=\partial_u+\partial_v$, $\partial_x=\partial_u-\partial_v$: $s_t=a+b$, $s_x=a-b$, $y_t=c-d$, $y_x=c+d$, which give (ii)--(iv), using $w=ad=bc$ in (ii).
\end{proof}

\begin{lemma}[Calibration]\label{lem:bvsCal}
Let $w_0>0$ and let $(s,y)$ be continuous on $\mathcal C_{1/2}$ ($y$ on the cover, with $y-2w_0x$ periodic), with $s,y\in W^{1,1}_{\mathrm{loc}}$, $Dy\in L^1$, $Z=D_{u,v}(s,y)\in\mathcal K$ a.e., $s=0$ on $\{t=0\}$ and $s=1$ on $\{t=\frac12\}$. Suppose that $\int\det D_{t,x}(s,y)\,dt\,dx=w_0$ and that $\rho=4w/w_0$ satisfies $\rho|\ln\rho|\in L^1$. Then $\rho$ is a probability density, $\rho>0$ a.e., and $s=\tau^*$ for $\rho$. If $Z\in\mathcal K_{[w_-,w_+]}$ a.e., then $\operatorname{ess\,sup}\rho/\operatorname{ess\,inf}\rho\le w_+/w_-$.
\end{lemma}

\begin{proof}
$\int\rho=1$ by Lemma~\ref{lem:bvsAlg}(iii), and $\rho>0$ a.e. On almost every vertical line $s$ is locally absolutely continuous, with $s_t\ge0$ and the prescribed end values, so $\int s_t\,dt=1$. By Lemma~\ref{lem:bvsAlg}(iv), $Ds\in L^1$, and the extension of $s$ by $0$ and $1$ beyond the faces is in $W^{1,1}_{\mathrm{loc}}$, with gradient in the closed future cone. Mollifications of this extension are non-decreasing along causal curves and converge locally uniformly to it, so $s\in\cM_D$, and $\nabla s\in\mathcal C$ a.e. Let $\hat Y=Y\,dt\,dx/w_0$ with $Y$ as in Lemma~\ref{lem:bvsAlg}(ii): a finite measure ($Dy\in L^1$) with future timelike polar. It is divergence-free in the interior, by $\partial_ty_x=\partial_xy_t$ in $\mathcal D'$ (the derivatives of $y$ are periodic), it does not charge the boundary, and $\int dT(d\hat Y)=\frac2{w_0}\int y_x\,dt\,dx=1$ for $T=2t$, since $\int y_x\,dx=w_0$ at almost every level, because $y-2w_0x$ is periodic. By Lemma~\ref{lem:cu5-1}, $\hat Y\in\mathscr J$. Its density with respect to $\mu=\rho\,dt\,dx$ is $Y/(w_0\rho)=A(ds)$, so $s$ is a maximizer by Theorem~\ref{thm:cuD}(iv); neither result assumes a bound on $\rho$. Theorem~\ref{thm:Exist} gives uniqueness.
\end{proof}

\paragraph{The staircase.} Each atom $Z$ below has a matrix weight $w(Z)$, which determines the density in Lemma~\ref{lem:bvsCal}, and a mass in the laminate; the fractions $\theta_1$ and $\theta_2$ split the mass. Along a segment on which $a$ varies with $b,q$ fixed, $Z$ changes by a multiple of $(1,q)^T\otimes(1,0)$; along a segment on which $q$ varies with $a,b$ fixed, by a multiple of $(0,1)^T\otimes(a,-b)$. Both are rank-one segments inside $\mathcal K$, along which $w$ is affine. Fix $k>1$, $w_0>0$, $w_\pm=k^{\pm1}w_0$, and $1<\lambda<k$. From $P_i=Z(\lambda^i,1,w_0\lambda^{-i})$, of weight $w_0$, one \emph{step} splits $P_i$ along the first family into $Z(\lambda^i/k,1,w_0\lambda^{-i})$ (weight $w_-$, terminal) and $Q_i=Z(\lambda^{i+1},1,w_0\lambda^{-i})$, with mass fractions $1-\theta_1$ and $\theta_1=(k-1)/(\lambda k-1)$; then splits $Q_i$ along the second family into $P_{i+1}$ and $T_i=Z(\lambda^{i+1},1,w_+\lambda^{-i-1})$ (weight $w_+$, terminal), with mass fractions $\theta_2=(k-\lambda)/(k-1)$ and $1-\theta_2=(\lambda-1)/(k-1)$. After $N$ steps from $P_0$ we get a laminate of finite order~\cite[\S2]{AFS08} with barycenter $P_0$, supported in $\mathcal K_{[w_-,w_+]}$, which assigns mass $\theta^i\theta_1(1-\theta_2)$ to $T_i$, whose entry $s_u$ is $\lambda^{i+1}$, where
\[
\theta=\theta_k(\lambda)=\theta_1\theta_2=\frac{k-\lambda}{k\lambda-1}.
\]

At each step the continuing mass is multiplied by $\theta$ and the gradient scale by $\lambda$. At the critical exponent $p_0$ we need $\theta\lambda^{p_0}$ to stay close to one through many steps: for $\lambda=1+h$ we shall use about $h^{-3}$ steps. This explains the cubic remainder in the next lemma, and it lets us add the contributions of the terminal atoms of all the steps.

\begin{lemma}\label{lem:bvsExp}
Let $p_k=(k+1)/(k-1)$ and $H_k(\lambda)=\ln\theta_k(\lambda)+p_k\ln\lambda$. Then $H_k(1)=H_k'(1)=H_k''(1)=0$ and $H_k'''(1)=-2k(k+1)/(k-1)^3$. In particular $-\ln\theta_k(\lambda)/\ln\lambda\to p_k$ as $\lambda\downarrow1$, and for every compact $[k_1,k_2]\subset(1,\infty)$ there are $h_1>0$ and $C$ with $|H_k(1+h)|\le Ch^3$ for $k\in[k_1,k_2]$ and $0<h\le h_1$.
\end{lemma}

\begin{proof}
With $x=h/(k-1)$, $H_k(1+h)=\ln(1-x)-\ln(1+kx)+p_k\ln(1+h)$. The coefficients of $h$ and $h^2$ are $-(1+k)/(k-1)+p_k=0$ and $\frac{k^2-1}{2(k-1)^2}-\frac{p_k}2=0$; that of $h^3$ is $\frac13\bigl[-\frac{1+k^3}{(k-1)^3}+p_k\bigr]=-\frac{k(k+1)}{3(k-1)^3}$. $H$ is smooth on $[k_1,k_2]\times[0,h_1]$ for $h_1<k_1-1$, and Taylor's formula gives the bound.
\end{proof}

The geometric mean $w_0=\sqrt{w_-w_+}$ is the best center: with general $w_0\in(w_-,w_+)$ the limit is $w_0/(w_0-w_-)+w_0/(w_+-w_0)$, minimal at $w_0=\sqrt{w_-w_+}$.

\begin{lemma}\label{lem:bvsInapprox}
Let $P\in\mathcal K$ and $\eta>0$ with $\bar B(P,2\eta)\subset\{a,b,c,d>0\}$, and $\mathcal K_P=\{F=0\}\cap\bar B(P,\eta)\subset\mathcal K$. There is $\delta_1>0$ such that for every bounded open $\Omega\subset\R^2$, every Lipschitz map $\psi:\Omega\to\R^2$ of class $C^1$ with $|D\psi-P|<\eta/2$ and $|F(D\psi)|<\delta_1$, and every continuous $\epsilon:\Omega\to(0,\infty)$, there is a Lipschitz map $\varphi$ on $\Omega$ with $|\varphi-\psi|<\epsilon$ and $D\varphi\in\mathcal K_P$ a.e. In particular this holds for $\psi(x)=Zx+b_0$ with $|Z-P|<\eta/2$ and $|F(Z)|<\delta_1$.
\end{lemma}

\begin{proof}
Choose $\vartheta_0>0$ with $b+a\vartheta\ge c_P$ and $d-c\vartheta\ge c_P>0$ on $\bar B(P,\eta)$ for $|\vartheta|\le\vartheta_0$. For $Z\in\bar B(P,\eta)$ with $F(Z)\ne0$ let $\vartheta=\vartheta_0\operatorname{sign}F(Z)$, $r=(b+a\vartheta,d-c\vartheta)$ and $B=r\otimes(1,\vartheta)$, a rank-one matrix with $DF(Z)[B]=0$ and $F(B)=-2\vartheta r_1r_2$. As $F$ is quadratic, $F(Z\pm\sigma B)=0$ for $\sigma^2=F(Z)/(2\vartheta r_1r_2)>0$, and $|\sigma B|\le C_P|F(Z)|^{1/2}$. Let $U_i=\{Z:|Z-P|<\eta(1-2^{-i}),\ |F(Z)|<\delta_i\}$ with $C_P\delta_i^{1/2}<\eta2^{-i-1}$. Then $Z=\frac12(Z+\sigma B)+\frac12(Z-\sigma B)$ with both matrices in $U_{i+1}$, so $U_i\subset U_{i+1}^{rc}$, and $\sup_{U_i}\operatorname{dist}(\cdot,\mathcal K_P)\to0$. This is an in-approximation of the compact set $\mathcal K_P$, and~\cite[Thm.~3.2]{MS03}, applied to $\psi$ with the tolerance $\min(\epsilon,\operatorname{dist}(\cdot,\partial\Omega))$, gives $\varphi$. Then $h=\varphi-\psi$ has bounded gradient and $|h|\le\operatorname{dist}(\cdot,\partial\Omega)$, so $|h(z)-h(z')|\le C|z-z'|$, also when the segment leaves $\Omega$ (consider the first exit points), and $\varphi$ is Lipschitz.
\end{proof}

\begin{lemma}[One square]\label{lem:bvsSquare}
Let $Q\subset\R^2$ be an open square, $\nu$ a laminate of finite order supported in $\mathcal K_{[w_-,w_+]}$, with barycenter $P_0$, distinct atoms $A_i$ and weights $\alpha_i$, and $\kappa\in(0,\frac14]$. There is a Lipschitz map $\varphi=(s,y)$ on $\bar Q$ with $\varphi(x)=P_0x$ on $\partial Q$ and $D\varphi\in\mathcal K$ a.e., and there are disjoint sets $Q^i\subset Q$ of measure $\alpha_i|Q|$, which cover almost all of $Q$, such that a.e.\ on $Q^i$, $s_u\ge s_u(A_i)/2$ and $(1-\kappa)w(A_i)\le w(D\varphi)\le(1+\kappa)w(A_i)$. In particular $D\varphi\in\mathcal K_{[(1-\kappa)w_-,(1+\kappa)w_+]}$ a.e., and $\int_Qs_u^p\ge2^{-p}|Q|\sum_i\alpha_is_u(A_i)^p$ for $p\ge1$.
\end{lemma}

\begin{proof}
For a single atom take $\varphi(x)=P_0x$ and $Q^1=Q$. Otherwise choose $\eta>0$ with $\bar B(A_i,2\eta)\subset\{a,b,c,d>0\}$, $w\in[(1-\kappa)w(A_i),(1+\kappa)w(A_i)]$ on $\mathcal K\cap\bar B(A_i,\eta)$ and $\eta\le\min_is_u(A_i)/2$, let $\delta_1(A_i)$ be as in Lemma~\ref{lem:bvsInapprox}, and choose $\delta<\min_{i\ne j}|A_i-A_j|/2$ with $\delta<\eta/2$ and $|F|<\min_i\delta_1(A_i)$ on $B(A_i,\delta)$. By~\cite[Prop.~2.3]{AFS08} there is a piecewise affine Lipschitz $f$ on $Q$ with $f=P_0x$ on $\partial Q$, $|\{|\nabla f-A_i|<\delta\}|=\alpha_i|Q|$ and $\operatorname{dist}(\nabla f,\operatorname{spt}\nu)<\delta$ a.e. On each of the disjoint open cells $\Omega_k$ where $f$ is affine, with gradient $Z_k$ close to $A_{i(k)}$, Lemma~\ref{lem:bvsInapprox} with $\epsilon_k(x)=\min(\operatorname{dist}(x,\partial\Omega_k),2^{-k})$ gives $\varphi_k$; let $\varphi=\varphi_k$ on $\Omega_k$ and $h=\varphi-f$. Then $|h(z)|\le\operatorname{dist}(z,\partial\Omega_k)\le\operatorname{dist}(z,\partial Q)$ on $\Omega_k$. For $z,z'$ in the cells, $|h(z)-h(z')|$ is bounded by the gradient bound if $[z,z']$ lies in one cell, and by $2|z-z'|$ otherwise (consider the first exit points along the segment). So $h$ is Lipschitz, extends to $\bar Q$ and vanishes on $\partial Q$; $\varphi=f+h$ has the stated properties, $Q^i$ being the union of the cells of $A_i$: there $s_u\ge s_u(A_i)-\eta\ge s_u(A_i)/2$, and the bounds on $w$ hold by the choice of $\eta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bvsSharp}]
Let $k_0=\sqrt\Lambda$, so $p_0=p_{k_0}$, and take $w_0=1$, background $(2t,2x)$, of Jacobian $P_0=Z(1,1,1)$. For small $h>0$ put $k=k_0-h^2$, $\lambda=1+h$, $N=\lfloor h^{-3}\rfloor$, $\kappa=\min(\frac14,h^2/k_0)$, and let $\nu_h$ be the staircase with $N$ steps; for $h$ small, $\lambda<k$, $k\ge(k_0+1)/2$ and $\theta_1\ge\frac12$. Then $(1+\kappa)w_+\le(1+h^2/k_0)k\le k_0$ and $(1-\kappa)w_-\ge(k_0-h^2)/(k_0k)=1/k_0$, so Lemma~\ref{lem:bvsSquare} gives $w\in[1/k_0,k_0]$. By Lemma~\ref{lem:bvsExp}, and since $p_k-p_0=2h^2/((k-1)(k_0-1))$,
\[
\ln(\lambda^{p_0}\theta)=(p_0-p_k)\ln\lambda+H_k(\lambda)\ge-C''h^3,
\]
so $(\lambda^{p_0}\theta)^i\ge e^{-C''}$ for $i<N$, and Lemma~\ref{lem:bvsSquare} restricted to the atoms $T_i$ gives, on a square $Q$,
\[
\int_Qs_u^{p_0}\ge2^{-p_0}|Q|\sum_{i<N}\theta^i\theta_1(1-\theta_2)\lambda^{(i+1)p_0}\ge c_0h^{-2}|Q|,
\]
with $c_0>0$ depending only on $\Lambda$.
Fix $z_0$ in the interior and disjoint open squares $Q_j$ with sides along the null directions and $\bar Q_j$ inside the interior of $\mathcal C_{1/2}\cap B(z_0,2^{-j})$. On $Q_j$ choose $h_j$ with $c_0h_j^{-2}|Q_j|\ge1$ and apply Lemma~\ref{lem:bvsSquare} to $\nu_{h_j}$ and to the affine map equal to $(2t,2x)$; let $(s,y)=(2t,2x)$ outside $\bigcup Q_j$. On $Q_j$, $\int s_t=2|Q_j|$ and $\int y_x=2|Q_j|$ (the end values on vertical and horizontal segments are affine), so $\int_{Q_j}|D(s,y)|\le8|Q_j|$ by Lemma~\ref{lem:bvsAlg}(iv). The maps $\varphi_n$ obtained by modifying only $Q_1,\dots,Q_n$ are Lipschitz, and their differences, extended by zero, have zero trace and $W^{1,1}$ norms summable in $n$; so $(s,y)\in W^{1,1}$ (for $y$, in the form $y-2x$), with no singular part where the squares accumulate. Monotonicity on vertical and horizontal segments gives $|s-2t|\le2\operatorname{diam}Q_j$ and $|y-2x|\le2\operatorname{diam}Q_j$ on $Q_j$, so $(s,y)$ is continuous. The determinant is a null Lagrangian for Lipschitz maps with affine boundary values, so $\int_{Q_j}\det D(s,y)=4|Q_j|$ and $\int\det D(s,y)=1=w_0$. Lemma~\ref{lem:bvsCal} applies: $\rho=4w$ has contrast at most $k_0^2=\Lambda$, and $s=\tau^*$. Every neighborhood $U$ of $z_0$ contains $Q_j$ for $j$ large, and $|Ds|\ge s_t\ge s_u$, so $\int_U|Ds|^{p_0}\ge\sum_{j\ge j_U}\int_{Q_j}s_u^{p_0}=\infty$.
On $\mathcal C_{1/2}\times\mathbb T^{D-2}$ take $\tau(t,x,z)=s(t,x)$, $\tilde\rho=\rho\otimes1$ and the current $\hat Y\otimes\mathrm{vol}_{\mathbb T^{D-2}}$: it has the same mass and flux, no transverse component and zero divergence, and $b=A(d\tau)$; Theorem~\ref{thm:cuD}(iv) and Theorem~\ref{thm:Exist} apply on the product and give $\tau=\tau^*$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bvsOrder}]
The lower bounds are Theorem~\ref{thm:bvW}; the upper bounds and the non-attainment Theorem~\ref{thm:bvsSharp}. The two asymptotic constants differ by a factor $2$.
\end{proof}

\begin{remark}\label{rem:bvsDense}
For $p>p_0$ a single staircase with fixed $\lambda$ suffices, using only the top atom. Every open subset of a square $Q_j$ is a Lipschitz region of the final map, so the bad points accumulate only at $z_0$. The next theorem shows that, for a typical density, they fill the whole region.
\end{remark}

\begin{theorem}[The critical exponent fails for typical densities]\label{thm:bvsTyp}
Let $\Lambda>1$ and $p_0=(\sqrt\Lambda+1)/(\sqrt\Lambda-1)$, and let
\[
\mathcal X_\Lambda=\Bigl\{\rho\in L^1(\mathcal C_{1/2}):\ 4\Lambda^{-1/2}\le\rho\le4\Lambda^{1/2}\ \text{a.e.},\ \int\rho=1\Bigr\},
\]
with the $L^1$ distance, for which it is complete. There is a dense $G_\delta$ subset of $\mathcal X_\Lambda$ such that, for every $\rho$ in it, $\int_U|d\tau^*|^{p_0}=\infty$ for \emph{every} non-empty open set $U\subset\mathcal C_{1/2}$. The same densities, taken constant in the torus variable, have this property on $\mathcal C_{1/2}\times\mathbb T^{D-2}$, $D\ge3$.
\end{theorem}

For all these densities $\tau^*$ is continuous (Theorem~\ref{thm:thr}(a)), and its gradient is locally integrable to a power larger than one (Theorem~\ref{thm:bvW}). So for a typical density in the sense of Baire the critical exponent $p_0$ fails near every point, and not only at one exceptional point.
For linear equations $\operatorname{div}(\sigma\nabla u)=0$ in the plane, Astala, Faraco and Sz\'ekelyhidi~\cite[Theorem~1.2]{AFS08} construct a coefficient with the corresponding property in every disk, by a Baire category argument in a space of solutions. Here the category argument is in the space of densities; this is possible because $\tau^*$ is unique and depends continuously on $\rho$.

\emph{Idea.} The set of densities for which the integral over a given $U$ is larger than a given number is open, by the stability of $\tau^*$. It is also dense: near any density there is a smooth one that equals $4$ near a point of $U$. There the calibrated pair is almost affine, with matrix weight one. We make it exactly affine on a small disc, and put one staircase inside this disc. Baire's theorem then gives all the sets $U$ at the same time.

\begin{proof}
Let $k_0=\sqrt\Lambda$. The area of $\mathcal C_{1/2}$ is $\frac14$, so $4\in\mathcal X_\Lambda$, and $\mathcal X_\Lambda$ is closed in $L^1$. Let $(U_i)$ be a countable family of open discs with closure in the interior of $\mathcal C_{1/2}$, such that every non-empty open subset of $\mathcal C_{1/2}$ contains one of them, and
\[
\mathcal O_{i,m}=\Bigl\{\rho\in\mathcal X_\Lambda:\ \int_{U_i}|d\tau^*_\rho|^{p_0}>m\Bigr\},\qquad i,m\ge1 .
\]
We show that each $\mathcal O_{i,m}$ is open and dense. The intersection of these sets is then the required set, by Baire's theorem.

\emph{Open.} Let $\rho_n\to\rho$ in $\mathcal X_\Lambda$ with $\int_{U_i}|d\tau^*_{\rho_n}|^{p_0}\le m$. By Theorem~\ref{thm:dstab}(b) and the lower bound on the densities, $\tau^*_{\rho_n}\to\tau^*_\rho$ in $L^2$. The gradients are bounded in $L^{p_0}(U_i)$ and $p_0>1$; so a subsequence converges weakly there, the limit is $d\tau^*_\rho$, and $\int_{U_i}|d\tau^*_\rho|^{p_0}\le m$.

\emph{A good dense set.} Let $\rho\in\mathcal X_\Lambda$ and $\epsilon>0$. A convex combination with the constant $4$, followed by a mollification after reflection at the two faces, gives a smooth $\rho_1\in\mathcal X_\Lambda$ with $4/k_0<\min\rho_1\le\max\rho_1<4k_0$ and $\|\rho_1-\rho\|_{L^1}<\epsilon$. Replace $\rho_1$ by $4+(1-\chi)(\rho_1-4)$, with a cut-off $\chi$ equal to $1$ near a point $z_1\in U_i$ and supported in a small disc, and restore the mass by adding a small multiple of a fixed smooth function supported away from this disc. So we may assume in addition that $\rho_1=4$ near $z_1$. Let $s=\tau^*_{\rho_1}$. By Theorem~\ref{thm:D2}, $s$ is smooth with timelike gradient up to the faces. The current $Y=\rho_1A(ds)$ is divergence-free, and its flux is $\int\operatorname{div}(sY)=\int\rho_1=1$, because $ds(Y)=\rho_1$ and $s$ is $0$ and $1$ on the faces. So on the universal cover there is a smooth $y$ with $\rho_1A(ds)=y_x\partial_t-y_t\partial_x$, and $y-2x$ is periodic. By Lemma~\ref{lem:bvsAlg}(ii), $D_{u,v}(s,y)\in\mathcal K$, with $w=\rho_1/4$.

\emph{An affine disc.} Take $z_1$ as origin of the coordinates $z=(u,v)$. Let $P=D_{u,v}(s,y)(0)=Z(\alpha,\beta,1/(\alpha\beta))$, $\alpha=s_u(0)$, $\beta=s_v(0)$; its weight is $1$ since $\rho_1(z_1)=4$. For small $R$ let $\ell(z)=(s,y)(0)+Pz$ and $\psi=\ell+\chi_1(|z|/R)\,\bigl((s,y)-\ell\bigr)$, where $\chi_1$ is smooth, $0$ on $[0,\frac12]$ and $1$ near $[1,\infty)$. Then $\psi=\ell$ for $|z|\le R/2$, $\psi=(s,y)$ near $|z|=R$, and $|D\psi-P|\le CR$ on $\{|z|<R\}$. Fix $\eta>0$ so small that Lemma~\ref{lem:bvsInapprox} applies at $P$ and $w\in(1/k_0,k_0)$ on $\mathcal K\cap\bar B(P,\eta)$. For $R$ small, $|D\psi-P|<\eta/2$ and $|F(D\psi)|<\delta_1$ on the annulus $\Omega=\{R/2<|z|<R\}$, on which $\psi$ is smooth up to the boundary. The lemma, with $\epsilon(z)=\operatorname{dist}(z,\partial\Omega)$, gives a Lipschitz map on $\Omega$ with gradient in $\mathcal K\cap\bar B(P,\eta)$ a.e., whose distance to $\psi$ at $z$ is less than $\operatorname{dist}(z,\partial\Omega)$. Extended by $\psi=\ell$ inside and by $(s,y)$ outside, it is a Lipschitz map $\psi_1$, by the argument used for $\varphi$ in the proof of Lemma~\ref{lem:bvsSquare}.

\emph{One staircase.} Let $Q'$ be a rectangle in $\{|z|<R/2\}$ whose image under $(u,v)\mapsto(\alpha u,\beta v)$ is a square $Q$. For small $h$ let $(s_0,y_0)$ be the map of Lemma~\ref{lem:bvsSquare} on $Q$ for the staircase $\nu_h$ of the proof of Theorem~\ref{thm:bvsSharp}. It equals $P_0z'$ on $\partial Q$, $P_0=Z(1,1,1)$; its weight lies in $[1/k_0,k_0]$, and $\int_Q|\partial_us_0|^{p_0}\ge c_0h^{-2}|Q|$. On $Q'$ replace $\psi_1$ by
\[
(s,y)(0)+\Bigl(s_0(\alpha u,\beta v),\ \tfrac1{\alpha\beta}\,y_0(\alpha u,\beta v)\Bigr).
\]
This has the boundary values of $\ell$. In the notation $(a,b,c,d)$ of the Jacobian, $a$ and $b$ are multiplied by $\alpha$ and $\beta$, and $c$ and $d$ by $1/\beta$ and $1/\alpha$; so $ad$ and $bc$ do not change, the Jacobian stays in $\mathcal K$, and the weight is that of $(s_0,y_0)$. Call the resulting map $(\tilde s,\tilde y)$. Since $\alpha,\beta$ and $Q'$ are fixed before $h$, $\int_{Q'}|d\tilde s|^{p_0}>m$ for $h$ small.

\emph{The new pair is calibrated.} $(\tilde s,\tilde y)$ is Lipschitz, its Jacobian is in $\mathcal K$ a.e., and it equals $(s,y)$ outside a small disc. The determinant is a null Lagrangian, so $\int\det D_{t,x}(\tilde s,\tilde y)=\int\det D_{t,x}(s,y)=\int\rho_1=1$. By Lemma~\ref{lem:bvsCal} with $w_0=1$, $\tilde\rho=4w(D(\tilde s,\tilde y))$ is a probability density and $\tilde s=\tau^*_{\tilde\rho}$. The weight lies in $[1/k_0,k_0]$ everywhere, so $\tilde\rho\in\mathcal X_\Lambda$; and $\tilde\rho\in\mathcal O_{i,m}$. Finally $\|\tilde\rho-\rho_1\|_{L^1}\le4k_0\cdot\pi R^2$, which is as small as we want.

On the product with a torus, $\tau^*$ does not depend on the torus variable, as in the proof of Theorem~\ref{thm:bvsSharp}, and every non-empty open set contains a product $U_i\times V$.
\end{proof}

\subsection{Exponential moments of the density}\label{sec:bvexp}
What remains if the density is not bounded on both sides? The comparison above involves the contrast only through its square root. If the density has exponential moments, then at the slope level $l$ one may discard the points where the contrast exceeds a power of $\ln l$. A bounded contrast gives a power of integrability by Gehring's argument; a contrast that grows with the level gives less. If $b(l)$ is the square root of the contrast at level $l$, and if $b$ varies slowly, the argument excludes a singular part as long as $\int^\infty dl/(l\,b(l))$ diverges (Remark~\ref{rem:bvsScope}), and it suggests a gain $\varphi$ with $\varphi'/\varphi=c/(l\,b(l))$. For the exponential moments below, where $b(l)$ is a power of $\ln l$, both statements are true, and no better gain is guaranteed. For $\beta,\gamma\in(0,\infty]$ and $\alpha>0$ consider the condition
\begin{equation}\label{eq:bvsMom}
\int_\cR\bigl(e^{\alpha\rho^\beta}+e^{\alpha\rho^{-\gamma}}\bigr)\,d\mathrm{vol}_g<\infty,\qquad \chi=\frac12\Bigl(\frac1\beta+\frac1\gamma\Bigr),
\end{equation}
where $1/\infty=0$, and $\beta=\infty$ (respectively $\gamma=\infty$) means that the first (second) term is replaced by the condition $\rho\in L^\infty$ (respectively $1/\rho\in L^\infty$). So $\chi=0$ is the case of two bounds; $\gamma=\infty$, $\beta=\frac12$ is a lower bound with a moment $\int e^{\alpha\sqrt\rho}$.

\begin{theorem}[Two exponential moments]\label{thm:bvsOne}
Keep the geometry of setting (G). Let $\rho>0$ be measurable with $\int\rho\,d\mathrm{vol}_g=1$ and~\eqref{eq:bvsMom}, and suppose
\[
\frac1\beta+\frac1\gamma\le2 .
\]
Then $\tau^*\in W^{1,1}(\cR^\circ)$, $D^s\tau^*=0$, and the Sobolev traces of $\tau^*$ are $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$. Moreover there is $c>0$, depending only on the geometry, on $\alpha,\beta,\gamma$, on the value of the moments~\eqref{eq:bvsMom} and, when $\beta=\infty$ (respectively $\gamma=\infty$), on $\|\rho\|_\infty$ (respectively $\|1/\rho\|_\infty$), with
\[
\int_\cR|d\tau^*|_h\,\omega_c(|d\tau^*|_h)\,d\mathrm{vol}_g<\infty,\qquad
\omega_c(y)=\begin{cases}\exp\bigl(c\,(\ln(e+y))^{1-\chi}\bigr)&(\chi<1),\\ (\ln(e+y))^c&(\chi=1).\end{cases}
\]
\end{theorem}

So a lower bound with $\int e^{\alpha\sqrt\rho}<\infty$, an upper bound with $\int e^{\alpha/\sqrt\rho}<\infty$, or $\int(e^{\alpha\rho}+e^{\alpha/\rho})<\infty$ exclude the jump part $D^j\tau^*$ and the Cantor part $D^c\tau^*$ of the derivative. This is not continuity: already under two bounds, in dimension $D\ge5$, the upper and lower envelopes of $\tau^*$ can differ along a null segment, a set too small to carry a part of $D\tau^*$ (Theorem~\ref{thm:thr}(b)). The theorem says nothing about the defect of Section~\ref{sec:cu5} (Problem~\ref{prob:bv}(c)). The form of the gain is sharp, though not the constant $c$, and $2$ is the exact threshold for a gain valid for all densities with these moments:

\begin{theorem}[Sharpness of the threshold and of the gain]\label{thm:bvsNoGain}
In each of the following cases there are a density $\rho$ on the cylinder $\mathcal C_{1/2}$ of Theorem~\ref{thm:bvsSharp} and a point $z_0$ in its interior such that $\tau^*\in C^0\cap W^{1,1}$ and, for every neighborhood $U$ of $z_0$, the stated integral over $U$ is infinite. Products with tori give every $D$.
(a) Let $0<\chi\le1$ and $\alpha>0$: \eqref{eq:bvsMom} holds, and $\int_U|d\tau^*|\,\omega_C(|d\tau^*|)=\infty$ for some $C=C(\alpha,\beta,\gamma)$.
(b) Let $\frac1\beta+\frac1\gamma>2$, $\alpha>0$, and let $\omega:[0,\infty)\to[0,\infty)$ be non-decreasing and unbounded: \eqref{eq:bvsMom} holds, and $\int_U|d\tau^*|\,\omega(|d\tau^*|)=\infty$.
(c) Let $\Psi:[0,\infty)\to[0,\infty)$ be non-decreasing: $\rho\ge\frac34$ and $\int\Psi(\rho)<\infty$ (respectively $\rho\le20$ and $\int\Psi(1/\rho)<\infty$), and $\int_U|d\tau^*|^{1+\varepsilon}=\infty$ for every $\varepsilon>0$.
\end{theorem}

In (b) the function $\omega$ is fixed first and the density depends on it: a single $\tau^*\in W^{1,1}$ always has some superlinear integrability of its own, but none is guaranteed by the moments. A fortiori, one bound and finite polynomial moments of every order guarantee none: take $\gamma=\infty$, $\beta<\frac12$ in (b) for a lower bound, and $\beta=\infty$, $\gamma<\frac12$ for an upper bound. In the examples of (b) the maximizer is still in $W^{1,1}$; whether $D^s\tau^*\ne0$ can occur there is open (Problem~\ref{prob:bv}). Under one bound alone, $\tau^*$ can jump (Theorems~\ref{thm:cuJump} and~\ref{thm:cuJumpLow}).

A similar mechanism is known for mappings of finite distortion $K$: if $e^{\lambda K}$ is integrable, the differential gains a power of a logarithm over its natural integrability, which is itself logarithmically below $L^n$~\cite{FKZ04}; for more general integrability conditions on $K$, under structural assumptions, the borderline is the divergence of an integral like $\int^\infty dl/(l\,b(l))$~\cite[(1.8)]{CK09}. The step ``Gain'' below is close to~\cite[Lemma~3.1]{CK09}, a Gehring lemma with slow improvement. The square root of the contrast plays here the role of $K$. Exponentials of the square root of a one-sided degeneracy also appear in the continuity theory of planar degenerate elliptic equations~\cite{OZ07}.

\begin{lemma}\label{lem:bvsOneSlope}
Let $\rho$ be as in Theorem~\ref{thm:Exist}, $\zeta$ an admissible weight, $l>0$, $\mathsf U,\mathsf V\ge1$ and $b=\sqrt{\mathsf U\mathsf V}$. Then
\[
|E_l^\zeta|_V\le\bigl|\{{\mathsf g}>\tfrac l{4b}\}\bigr|_V+b\,\bigl|\{{\mathsf g}>\tfrac l2\}\bigr|_V+\bigl|\{\rho<\tfrac1{\mathsf V}\}\bigr|_V+\frac{\mathsf V}b\int_{\{\rho>\mathsf U\}}\rho\,d\mathrm{vol}_g .
\]
\end{lemma}

\begin{proof}
On $G=E_l^\zeta\cap\{{\mathsf g}\le\frac l{4b}\}\cap\{\rho\ge\frac1{\mathsf V}\}$, $(\frac l{\mathsf g}-2)\rho\ge(4b-2)/\mathsf V\ge2b/\mathsf V$. The negative part of $\frac l{\mathsf g}-2$ is at most $2$ and lives on $\{{\mathsf g}>l/2\}$. So~\eqref{eq:bvvar} gives $\frac{2b}{\mathsf V}|G|_V\le2\int_{\{{\mathsf g}>l/2\}}\rho\le2\,\mathsf U\,|\{{\mathsf g}>l/2\}|_V+2\int_{\{\rho>\mathsf U\}}\rho$, and $\mathsf U\mathsf V/b=b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bvsOne}]
By~\eqref{eq:bvsMom} $\rho|\ln\rho|\in L^1$, so Theorem~\ref{thm:Exist} applies, and the adapted time $t$, whose gradient is uniformly timelike, is a competitor of finite entropy, so $\nabla\tau^*$ is future timelike a.e. Let $\zeta=\zeta_+$ be the weight of the slab; Lemma~\ref{lem:bvGehr}(a), \eqref{eq:bvvar} and Lemma~\ref{lem:bvsun} do not use the bounds on $\rho$. $C$ denotes constants independent of $l$, $N$ and $c$.

\emph{Level inequality.} In Lemma~\ref{lem:bvsOneSlope} take $\mathsf U=(\frac3\alpha\ln l)^{1/\beta}$ if $\beta<\infty$ and $\mathsf U=\max(1,\|\rho\|_\infty)$ if $\beta=\infty$; $\mathsf V=(\frac3\alpha\ln l)^{1/\gamma}$ if $\gamma<\infty$ and $\mathsf V=\max(1,\|1/\rho\|_\infty)$ if $\gamma=\infty$. Then $b(l)=b_0(\ln l)^\chi$. By Chebyshev's inequality $|\{\rho<1/\mathsf V\}|_V\le Cl^{-3}$, and $\int_{\{\rho>\mathsf U\}}\rho\le C\,\mathsf Ul^{-3}$ for $l$ large, because $xe^{-\alpha x^\beta}$ decreases for large $x$. Let $\sigma=\int\!\int J\,d\eta_x^s\,dx$. This singular mass does not depend on the level. Apply Lemma~\ref{lem:bvsun} with $\delta=\frac12$ at the level $2l$, so that the set on the right of~\eqref{eq:bvsuneq} is $E_l^\zeta$; on the left, $E_{2l}^\zeta$ contains $\{{\mathsf g}>2l\}$ up to a null set, by the last claim of that lemma. With Lemma~\ref{lem:bvsOneSlope} this gives, for $l\ge l_1$,
\begin{equation}\label{eq:bvsLevel}
\frac{\sigma}l+\frac1l\int_{\{{\mathsf g}>2l\}}{\mathsf g}\,d\mathrm{vol}_g\le4|E_l^\zeta|_V\le4\bigl|\{{\mathsf g}>\tfrac l{4b(l)}\}\bigr|_V+4b(l)\bigl|\{{\mathsf g}>\tfrac l2\}\bigr|_V+Cl^{-2} .
\end{equation}
We take $l_1$ so large that also $b\ge1$, $l\,b'(l)\le\frac12b(l)$ and $b(l)\le2\,b(\max(l_1,l/(4b(l))))$ for $l\ge l_1$.

\emph{No singular part.} Integrate~\eqref{eq:bvsLevel} against $dl/b(l)$ on $(l_1,\infty)$. With $y=l/(4b(l))$, $dy\ge dl/(8b(l))$, so the first two terms on the right contribute at most $32\|{\mathsf g}\|_{L^1}$ and $8\|{\mathsf g}\|_{L^1}$. The right side is finite, while $\int^\infty dl/(l\,b(l))=\infty$ since $\chi\le1$. Hence $\sigma=0$. As in the proof of Theorem~\ref{thm:bvW}, the reversed weight $\zeta_-$ then gives $\nu_x^s=0$ for almost every $x$, and the statements on $D^s\tau^*$ and the traces.

\emph{Gain.} For $0<c\le\frac14$ let $\varphi(l)=\exp\bigl(c\int_{l_1}^ldl'/(l'b(l'))\bigr)$ for $l\ge l_1$ and $\varphi=1$ on $[0,l_1]$, so that $\varphi'=c\varphi/(l\,b)$ on $(l_1,\infty)$ and $\varphi(l)\le\max(1,l)^{1/4}$. For $N>l_1$ let $I_N=\int {\mathsf g}\,\varphi(\min({\mathsf g},N))\,d\mathrm{vol}_g\le\varphi(N)\|{\mathsf g}\|_{L^1}$. Integrate~\eqref{eq:bvsLevel} against $\varphi(l)\,dl/b(l)$ on $(l_1,N)$. As $\varphi(l)\le2\varphi(l/2)$, the left side is
\[
\frac1c\int_{l_1}^N\varphi'(l)\int_{\{{\mathsf g}>2l\}}{\mathsf g}\,d\mathrm{vol}_g\,dl=\frac1c\int {\mathsf g}\bigl(\varphi(\min(\tfrac {\mathsf g}2,N))-1\bigr)d\mathrm{vol}_g\ge\frac1c\Bigl(\frac{I_N}2-\|{\mathsf g}\|_{L^1}\Bigr).
\]
On the right, with $y=l/(4b(l))\le l\le N$, $\ln(\varphi(l)/\varphi(y))\le c\ln(4b(l))/b(\max(l_1,y))\le2c\ln(4b(l))/b(l)\le2\ln4$, since $\ln(4b)/b\le\ln4$ for $b\ge1$. So the first term is at most $C\int_0^N|\{{\mathsf g}>y\}|_V\varphi(y)\,dy\le CI_N$; the second is at most $C I_N$ in the same way, and the last at most $C$. Altogether $\frac1{2c}I_N\le CI_N+C+\frac1c\|{\mathsf g}\|_{L^1}$ with $C$ independent of $c$ and $N$. For $c$ small, $I_N$ is bounded, and $\int {\mathsf g}\,\varphi({\mathsf g})<\infty$. By the formula for $b$, $\varphi\ge C^{-1}\omega_{c'}$ for some $c'>0$. The same holds for $\zeta_-f$. Since $|d\tau^*|_h\le C_1f\le2C_1\max(\zeta_+f,\zeta_-f)$ and $\omega_{c'}(Cy)\le C'\omega_{c'}(y)$, the theorem follows.
\end{proof}

\begin{remark}\label{rem:bvsScope}
The proof of $D^s\tau^*=0$ uses the moments only through the level inequality. It applies whenever there are thresholds $\mathsf U(l),\mathsf V(l)$ whose geometric mean $b(l)\ge1$ is locally absolutely continuous with $l\,b'(l)\le\frac12b(l)$ for large $l$, for which the last two terms of Lemma~\ref{lem:bvsOneSlope} are integrable against $dl/b(l)$ and $\int^\infty dl/(l\,b(l))=\infty$. (For the gain it suffices that these terms are also integrable against $\varphi(l)\,dl/b(l)$: since $l\,b'\le\frac12b$, $\varphi(l)$ is at most a constant times $\varphi(l/(4b(l)))$.) For instance a lower bound and $\int\exp\bigl(\alpha\sqrt\rho/\ln(e+\rho)\bigr)<\infty$ suffice for $D^s\tau^*=0$, with $b(l)$ of order $\ln l\,\ln\ln l$.
\end{remark}

\paragraph{Staircases with a moving center.} For Theorem~\ref{thm:bvsNoGain} we let the two extreme weights of the staircase of Section~\ref{sec:bvsharp} spread as it climbs. Doubling the slope then costs a factor $2$ in measure, up to a relative loss of the order of the inverse square root of the contrast at that step.

\begin{lemma}\label{lem:bvsVar}
Let $u_n>v_n>0$ $(n\ge n_0)$, with $(u_n)$ non-decreasing and $(v_n)$ non-increasing, $w_n=\sqrt{u_nv_n}$, $\vartheta_n=\sqrt{v_n/u_n}$, and suppose $\vartheta_n\le\frac14$ and $w_{n+1}<2w_n$. For every $N>n_0$ there is a laminate of finite order with barycenter $Z(1,1,w_{n_0})$ and distinct atoms in $\mathcal K$: for $n_0\le n<N$ two atoms, of weights $w=v_n$ and $w=u_n$, with total mass at most $2^{n_0-n}$; and one atom $P_N=Z(2^{N-n_0},1,2^{n_0-N}w_N)$, of weight $w_N$ and of mass between $2^{n_0-N}\exp\bigl(-4\sum_{n_0\le n<N}\vartheta_n\bigr)$ and $2^{n_0-N}$.
\end{lemma}

\begin{proof}
Let $A_n=2^{n-n_0}$ and $P_n=Z(A_n,1,w_n/A_n)$, of weight $w_n$. Split $P_n$ along the first family into $Z(\vartheta_nA_n,1,w_n/A_n)$, of weight $\vartheta_nw_n=v_n$, terminal, and $Q_n=Z(2A_n,1,w_n/A_n)$, of weight $2w_n$, which receives the fraction $\theta_1=(1-\vartheta_n)/(2-\vartheta_n)$. Then split $Q_n$ along the second family into $P_{n+1}$ and $Z(2A_n,1,u_n/(2A_n))$, of weight $u_n$, terminal; since $w_n/u_n=\vartheta_n$, $w_{n+1}<2w_n<u_n$, and $P_{n+1}$ receives the fraction $\theta_2=(u_n-2w_n)/(u_n-w_{n+1})\in(0,1)$. The segments lie in $\mathcal K$. Now $2\theta_1<1$ and $2\theta_1\theta_2\ge(1-\vartheta_n)(1-2\vartheta_n)\ge e^{-4\vartheta_n}$ for $0\le\vartheta_n\le\frac14$, by concavity of the logarithm of the left side and its value $\ln\frac38>-1$ at $\frac14$. The atoms are distinct: the terminal weights satisfy $v_n<u_m$ for all $n,m$; the entries $s_u$ of those of weight $u_n$ differ; two atoms of weights $v_n,v_m$, $n<m$, have entries $q$ in the ratio $w_m2^{n-m}/w_n<1$; and $P_N$ has the entry $s_u=2^{N-n_0}$, larger than that of every other atom except the one of weight $u_{N-1}>w_N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bvsNoGain}]
\emph{Construction.} The sequences $u_n,v_n$ must meet two requirements: the series $S$ below has to control the moments of the density independently of the stopping indices $N_j$, and the top atom has to carry enough of the gradient for each square to contribute at least one, however small its area. Let $(u_n)$, $(v_n)$ be as in Lemma~\ref{lem:bvsVar}, and $\Psi_1,\Psi_2\ge0$ non-decreasing with
\[
S=\sum_{n\ge n_0}2^{n_0-n}\Bigl[\Psi_1\Bigl(\frac{5u_n}{w_{n_0}}\Bigr)+\Psi_2\Bigl(\frac{w_{n_0}}{3v_n}\Bigr)\Bigr]<\infty .
\]
Fix $z_0$ and squares $Q_j$, with $|Q_j|\le2^{-j}$, as in the proof of Theorem~\ref{thm:bvsSharp}, and integers $N_j>n_0$. On $Q_j$ apply Lemma~\ref{lem:bvsSquare}, $\kappa=\frac14$, to the laminate of Lemma~\ref{lem:bvsVar} with $N=N_j$; outside $\bigcup Q_j$ let $(s,y)=(2t,2w_{n_0}x)$, whose Jacobian is $Z(1,1,w_{n_0})$. As in that proof, with $w_0=w_{n_0}$: $\int_{Q_j}|D(s,y)|\le4(1+w_0)|Q_j|$, a bound that uses no bound on $w$; $(s,y)$ is continuous and in $W^{1,1}$; and the determinants are positive with integral $w_0$. The density $\rho=4w/w_0$ is $4$ outside the squares, and on the cells of the two atoms of index $n$ it lies between $3v_n/w_0$ and $5u_n/w_0$; so it does, with $n=N_j$, on those of $P_{N_j}$, as $v_n\le w_n\le u_n$. Hence
\[
\int_{Q_j}\bigl(\Psi_1(\rho)+\Psi_2(1/\rho)\bigr)\le S\,|Q_j| ,
\]
and $\int(\Psi_1(\rho)+\Psi_2(1/\rho))<\infty$. In each case below this implies $\rho|\ln\rho|\in L^1$, and Lemma~\ref{lem:bvsCal} gives $s=\tau^*$. Finally, the atom $P_{N_j}$ gives, for $\omega\ge0$ non-decreasing,
\begin{equation*}
\int_{Q_j}|d\tau^*|\,\omega(|d\tau^*|)\ge\frac{|Q_j|}2\exp\Bigl(-4\sum_{n_0\le n<N_j}\vartheta_n\Bigr)\,\omega\bigl(2^{N_j-n_0-1}\bigr).
\end{equation*}
If the product of the last two factors is unbounded in $N_j$, we choose $N_j$ so that the right side is at least $1$; since $Q_j\subset U$ for large $j$, the integral over $U$ is infinite. Products with tori are treated as in Theorem~\ref{thm:bvsSharp}.

\emph{(a), (b).} Let $u_n=4(n/n_0)^{1/\beta}$ and $v_n=\frac14(n/n_0)^{-1/\gamma}$. Then $\vartheta_n=\frac14(n/n_0)^{-\chi}\le\frac14$, $w_{n_0}=1$, and $w_{n+1}<2w_n$ for $n_0$ large. Take $\Psi_1(y)=e^{\alpha y^\beta}$ and $\Psi_2(y)=e^{\alpha y^\gamma}$, omitted when the exponent is infinite, in which case $u_n=4$ (respectively $v_n=\frac14$) and $\rho$ is bounded on that side. The terms of $S$ are $2^{n_0-n}\bigl(e^{\alpha20^\beta n/n_0}+e^{\alpha(4/3)^\gamma n/n_0}\bigr)$, with only the terms whose exponent is finite. So $S<\infty$ if $n_0\ln2>\alpha20^\beta$ when $\beta<\infty$ and $n_0\ln2>\alpha(\frac43)^\gamma$ when $\gamma<\infty$; $n_0$ is chosen before the $N_j$. If $\chi>1$, $\sum\vartheta_n<\infty$ and $\omega$ is unbounded: this is (b). If $\chi=1$, the sum is at most $C'(1+\ln N_j)$, and if $\chi<1$ at most $C'N_j^{1-\chi}$, with $C'=C'(\beta,\gamma,\alpha)$; for $C$ large, $\omega_C(2^{N_j-n_0-1})$ grows faster than the exponential of $4$ times this sum: this is (a).

\emph{(c).} Run the construction with $\max(\Psi(y),y^2)$ in place of $\Psi(y)$: the moment bound for this larger function implies the one requested. We keep the notation $\Psi$ for it. Let $n_0=0$, $u_0=16$ and $u_{n+1}=2u_n$ if $\Psi(\frac52u_n)\le2^{(n+1)/2}$, $u_{n+1}=u_n$ otherwise; then $u_n\to\infty$ and $\Psi(\frac54u_n)\le\Psi(20)+2^{n/2}$. For the lower bound take $v_n=1$ and $\Psi_1=\Psi$, $\Psi_2=0$: $w_0=4$, $w_{n+1}\le\sqrt2\,w_n$, $\rho\ge\frac34$. For the upper bound take $1$ and $1/u_n$ in place of $u_n$ and $v_n$, and $\Psi_1=0$, $\Psi_2=\Psi$: $w_0=\frac14$, $\rho\le20$, $1/\rho\le u_n/12$. In both cases $\vartheta_n=u_n^{-1/2}\to0$, so $\sum_{n<N}\vartheta_n=o(N)$, and $2^{\varepsilon N}e^{-o(N)}\to\infty$ for every $\varepsilon>0$. Choose $N_j$ so that the right side above is at least $1$ for $\omega(y)=y^{1/j}$. For $j\ge1/\varepsilon$, $\int_{Q_j}|d\tau^*|^{1+\varepsilon}\ge\int_{Q_j}|d\tau^*|^{1+1/j}-|Q_j|$, and the sum over $j$ diverges.
\end{proof}

\section{Two density bounds remove the defect}\label{sec:cu5bis}
For a density that is positive almost everywhere, Section~\ref{sec:current} reduced the weak equation to the absence of a singular part in the optimal current. We prove that two density bounds exclude it, in every dimension. Local two-sided bounds imply the weak equation on the open set where they hold (Corollary~\ref{cor:cuLEL}); a defect can still cross that set (Theorem~\ref{thm:cuLcounter}).

\subsection{Statement and idea of the proof}

\begin{theorem}[Two-sided bounds suffice]\label{thm:cu5-9}
Keep the geometry of setting (G), in any dimension $D\ge2$, and let $\rho$ be a measurable probability density with $0<c\le\rho\le C<\infty$ almost everywhere. Then every optimal current has $S=0$, that is $J=A(d\tau^*)\mu$, and $\tau^*$ solves the weak Euler--Lagrange equation
\[
\operatorname{div}\bigl(\rho A(d\tau^*)\bigr)=0\qquad\text{in }\mathcal D'(\mathcal R^\circ).
\]
\end{theorem}

Together with Theorem~\ref{thm:cu5-7} of the next section, this settles the question raised by Proposition~\ref{prop:cu5-2}: one density bound, from above or from below, does not exclude a defect, two bounds do. The statement concerns the current only; it says nothing about the singular part $D^s\tau^*$ of the gradient. Light segments can obstruct weak solvability in the Born--Infeld problem~\cite[Theorem~1.9 and Corollary~1.10]{BIMM24}. They also occur in weak solutions (\cite[Theorem~1.7(ii)]{BIMM24}, \cite[Theorem~1.4]{DFM26}).

\paragraph{Idea of the proof.} Parametrize each trajectory of Theorem~\ref{thm:cuR} by the level $h$ of $\tau^*$, and look at its adapted time $\varphi_\gamma(h)=T(X_\gamma(h))$. Its absolutely continuous part integrates to $\int dT(A)\,d\mu$, its total increase is $1$, and the difference is $\int dT(dS)$. So $S=0$ as soon as the difference quotients of $\varphi_\gamma$ are uniformly integrable. A large quotient means that the trajectory gains a lot of time $T$ while $\tau^*$ gains little. We cannot follow the trajectory itself, which may cross others and concentrate. Instead, from its starting point we draw an \emph{auxiliary} causal geodesic. At a fixed later time we allow any endpoint in a coordinate box at which the lower envelope of $\tau^*$ does not exceed a given level, and we minimize a smooth cost over all these endpoints. Since $\tau^*$ grows at rate at least $1/(2B)$ along any causal curve, at the points of a set of full volume, with $B=dT(A)$, the geodesic must spend a fixed fraction of its time where $B$ is large. Starts at the same time share the same target, and the minimization is the Lorentzian analogue of a nearest-point projection; so the auxiliary geodesics cannot be compressed at intermediate times (Mather's shortening principle). The two density bounds turn this into a comparison of $\mu$-masses, and the integrability of $B$ closes the argument.

\paragraph{Notation.} $s=\bar\tau^*$ is the representative of Lemma~\ref{lem:cu1-1}, $p=\nabla s$, $A=A(p)$, $T$ the adapted time of Lemma~\ref{lem:Tadapt}. Put
\[
B:=dT(A)\ \ \mu\text{-a.e.},\qquad\text{so that}\qquad\int B\,d\mu\le1
\]
by Lemma~\ref{lem:cu1-2} applied to $U=T\in\mathcal M_D$. We also use the lower representative
\begin{equation}\label{eq:cusminus}
s_-(z)=\sup\{s(w):w\in\mathcal R^\circ,\ w\ll z\}\qquad(z\in\bar{\mathcal R},\ \sup\emptyset=0).
\end{equation}

\begin{lemma}[Lower representative]\label{lem:cu5-9s}
(a) $s_-$ is lower semicontinuous on $\bar{\mathcal R}$ and non-decreasing for the causal order; $s_-\le s$ on $\mathcal R^\circ$. (b) On $\mathcal R^\circ$, $s_-$ is the lower envelope $\tau^*_-$ of \S\ref{sec:env}. (c) There is a Borel set $G_*\subset\mathcal R^\circ$ of full volume on which $s_-=s$, $s_-$ is differentiable in the ordinary sense, and its differential is $p\in\mathcal C$.
\end{lemma}

\begin{proof}
(a) $s_-$ is the supremum of the functions $s(w)\mathbf 1_{I^+(w)}$, which are lower semicontinuous ($I^+(w)$ is open, $s(w)\ge0$). If $z\preceq z'$ and $w\ll z$, then $w\ll z'$, so $s_-$ is non-decreasing. For $w\ll z$ in $\mathcal R^\circ$, $s(w)\le s(z)$ by monotonicity of $s$.
(b) Let $z\in\mathcal R^\circ$. If $w\ll z$, then $B_t(z)\subset I^+(w)$ for small $t$, and $s(w)=\inf_{I^+(w)}\tau^*\le\operatorname{ess\,inf}_{B_t(z)}\tau^*$ (Lemma~\ref{lem:cu1-1}); hence $s_-(z)\le\tau^*_-(z)$. Conversely, let $t$ be so small that $B_t(z)\subset\mathcal R^\circ$, and choose a ball $B'\subset B_t(z)\cap I^-(z)$; since $s=\tau^*$ a.e., there is $w\in B'$ with $s(w)=\tau^*(w)\ge\operatorname{ess\,inf}_{B_t(z)}\tau^*$, so $s_-(z)\ge\operatorname{ess\,inf}_{B_t(z)}\tau^*$, and $t\to0$ gives $s_-(z)\ge\tau^*_-(z)$.
(c) By Lemma~\ref{lem:Dif}, at almost every $x\in\mathcal R^\circ$ both envelopes $\tau^{*\pm}$ are differentiable at $x$ with differential $\nabla\tau^*(x)\in\mathcal C$ and common value $\tau^*(x)$. By (b) and Lemma~\ref{lem:cu1-1}, these envelopes are $s_-$ and $s$. Take for $G_*$ a Borel subset of full volume of this set, contained in the set $G$ of Theorem~\ref{thm:cuR} (which has full volume, since $\mu$ and $\mathrm{vol}$ are equivalent); then the differential of $s_-$ on $G_*$ is the Borel version of $p$ used in Theorem~\ref{thm:cuR}(d).
\end{proof}

Since $\mu\ll\mathrm{vol}$, $\mu(\mathcal R^\circ\setminus G_*)=0$, and by Theorem~\ref{thm:cuR}(c) we have, for $\Pi\otimes dh$-almost every $(\gamma,h)$,
\begin{equation}\label{eq:cuXgood}
X_\gamma(h)\in G_*,\qquad s_-(X_\gamma(h))=s(X_\gamma(h))=h .
\end{equation}
On $G_*$ we fix the Borel version $B=dT(A(p))\in(0,\infty)$, and we put $B=1$ off $G_*$; this changes nothing below, since $G_*^c$ is $\mu$-null.

\paragraph{Adapted coordinates.} Let $V=\nabla T/q(dT)$ be the field of Lemma~\ref{lem:Tadapt}; its flow, defined near $\bar{\mathcal R}$, gives coordinates $(t,y)$, $t=T$, in which $g=N^2dt^2-\sigma_t$ with $N^2=1/q(dT)$ (since $V$ is $g$-orthogonal to the levels of $T$). Put $g_0=N^{-2}g=dt^2-k_t$. The conformal factor changes neither the cones, nor the causal order, nor $A$: $g_0^{-1}=N^2g^{-1}$, so $p^{\sharp_0}=N^2p^\sharp$, $q_0(p)=N^2q(p)$ and $A_{g_0}(p)=A_g(p)$; nor $\mu$, which we keep. With $q_0$ the quadratic form of $g_0^{-1}$, $B=p_t/q_0(p)$ with $q_0(p)=p_t^2-|p_y|^2_{k_t^{-1}}$. If $p\in\mathcal C$ and $Z=\partial_t+v$ is $g_0$-causal ($|v|_{k_t}\le1$), then
\begin{equation}\label{eq:curate}
p(Z)\ge p_t-|p_y|_{k_t^{-1}}=\frac{q_0(p)}{p_t+|p_y|_{k_t^{-1}}}=\frac{p_t}{p_t+|p_y|_{k_t^{-1}}}\cdot\frac1B\ \ge\ \frac1{2B}.
\end{equation}
In words: along any causal curve parametrized by $T$, $\tau^*$ grows at rate at least $1/(2B)$ at points of $G_*$.

\subsection{Compression along auxiliary geodesics}

The metric $g$ of setting (G) is smooth on the ambient spacetime $M$, and so are $T$, $N$ and $g_0$ near $\bar{\mathcal R}$; all the geometric facts below (convex normal neighborhoods, smoothness of the world function and of the geodesic flow) use this. The flow coordinates are extended slightly beyond the faces, where $dT$ stays timelike. Our aim is to keep the middle portions of two selected geodesics apart: condition (B3) below gives the separation for straight interpolation between the endpoints, and (B4) makes the error of geodesic interpolation at most half of it. Fix the following data, which exist by compactness of $\bar{\mathcal R}$. A finite cover of $\bar{\mathcal R}$ by $N_c$ closed coordinate boxes $Q_1,\dots,Q_{N_c}$ (products of a time interval and a spatial cube, in the coordinates $(t,x)$ of a chart of $\Sigma_0$, composed with a linear change of $x$), and for each $i$ two larger closed boxes $Q_i\Subset\operatorname{int}Q_i'\Subset\operatorname{int}Q_i''$, convex in the coordinates, with $Q_i''$ contained in a $g_0$-convex normal neighborhood $\mathcal N_i$ of the ambient spacetime; and constants $\ell_0\in(0,\frac12]$, $A_0$, $0<m_0\le M_0$, such that:
\begin{enumerate}
\item[(B1)] $|dx/dt|\le A_0$ along every $g_0$-causal curve in $Q_i''$, and every future causal curve that starts in $Q_i$ and has $t$-duration at most $\ell_0$ stays in $Q_i'$ (first exit time);
\item[(B2)] the density of $\mu$ with respect to $dt\,dx$ lies in $[m_0,M_0]$ on $Q_i'\cap\mathcal R$ (this is where the two bounds on $\rho$ enter);
\item[(B3)] the cost $\mathfrak c(y,z)=-\frac12(g_0)_y(\exp_y^{-1}z,\exp_y^{-1}z)$, which is smooth on $\mathcal N_i\times\mathcal N_i$ (it is minus Synge's world function), satisfies $\|\partial_x\partial_w\mathfrak c+\mathrm{Id}\|\le\frac14$ for $y=(t,x)\in Q_i$, $z=(t',w)\in Q_i'$, $0<t'-t\le\ell_0$;
\item[(B4)] the bound \eqref{eq:cuR1} below holds with $2C_1\ell_0\le c_*/2$, where $c_*=\sqrt{3/8}/4$.
\end{enumerate}
\emph{Order of the choices.} (1) For each point of $\bar{\mathcal R}$ take $\mathcal N$, normalize $k_t=\mathrm{Id}$ at the point by a linear change of $x$, and take boxes $Q\Subset Q'\Subset Q''\subset\mathcal N$ of diameter so small that (B3) holds for \emph{all} pairs $y\in Q$, $z\in Q'$, not only near the diagonal: this is needed because the competitor $w'$ in the proof of Lemma~\ref{lem:cu5-9a} may be far from $x$. It is possible because the mixed Hessian of Synge's world function $\sigma$ on the diagonal is $-g_0$, so that $\partial_x\partial_w\mathfrak c=-\partial_x\partial_w\sigma$ equals $-k_t=-\mathrm{Id}$ at the point, and is continuous on $\mathcal N\times\mathcal N$. Extract a finite cover, and fix $A_0$, $m_0$, $M_0$. (2) Take $\ell_0$ so small that the $\ell_0$-future of $Q_i$ stays in $Q_i'$ (time margin $\ell_0$, space margin $A_0\ell_0$), and that the implicit function of \eqref{eq:cuR1} exists. (3) Let $C_1$ bound $\|\partial_xR_1\|+\|\partial_uR_1\|$ (the only part of the $C^1$ norm used below) on the compact convex set $\{(t,x)\in Q_i,\ |u|\le A_0,\ \theta\in[\frac14,\frac34],\ 0\le\ell\le\ell_0\}$. (4) Decrease $\ell_0$ until (B4) holds: $C_1$ does not increase, and (1)--(2) remain true.

For a closed set $K\subset\bar{\mathcal R}$, $0<\ell\le\ell_0$ and a start $y=(t,x)\in Q_i$ with $t+\ell\le1$, let $K_y=\{w:(t+\ell,w)\in K\cap Q_i'\}$, a compact set depending only on $t$. When $K_y\neq\emptyset$, choose
\begin{equation}\label{eq:cuargmin}
w(y)\in\operatorname{argmin}_{w\in K_y}\mathfrak c\bigl(y,(t+\ell,w)\bigr).
\end{equation}
On the compact domain $D_i=\{y\in Q_i\cap\bar{\mathcal R}:T(y)+\ell\le1,\ K_y\ne\emptyset\}$ (a projection of the compact graph), the correspondence $y\mapsto K_y$ has non-empty compact values in a fixed cube and a closed graph, hence is weakly measurable (for an open $O$, $\{y:K_y\cap O\ne\emptyset\}$ is a countable union of projections of compact sets), and $\mathfrak c$ is continuous; by the measurable maximum theorem (\cite{AB06}, Theorem~18.19) the choice \eqref{eq:cuargmin} can be made Borel in $y$. Let $\Gamma_y$ be the $g_0$-geodesic from $y$ to $(t+\ell,w(y))$ in $\mathcal N_i$.

If $y$ has a causal future point in $K$ at time $t+\ell$, then by (B1) this point lies in $Q_i'$, the causal curve joining them stays in the convex set $\mathcal N_i$, so $\exp_y^{-1}$ of the point is causal (\cite{Min15}, Theorem~6, applied to $-g_0$ in his signature convention, which covers absolutely continuous causal curves; the causal relation of $g_0$ is that of $g$) and the minimum in \eqref{eq:cuargmin} is $\le0$. Then $\exp_y^{-1}(t+\ell,w(y))$ is causal, and future directed since its endpoint is later; so $\Gamma_y$ is a future causal curve, $t$ is strictly increasing along it, and by (B1) $|w(y)-x|\le A_0\ell$. Since $\mathcal R=J^+(\Sigma_0)\cap J^-(\Sigma_1)$ is causally convex and both ends of $\Gamma_y$ lie in $\bar{\mathcal R}$, $\Gamma_y\subset\bar{\mathcal R}$. Parametrize $\Gamma_y$ by $t$ and write $P_\theta(y)$ for its point at time $t+\theta\ell$.

\begin{lemma}[Compression]\label{lem:cu5-9a}
Let $E\subset Q_i\cap\bar{\mathcal R}$ be a Borel set of starts that have a causal future point in $K$ at time $t+\ell$, and $\theta\in[\frac14,\frac34]$. For every Borel set $H$,
\begin{equation}\label{eq:cucomp}
\mu\{y\in E:P_\theta(y)\in H\}\le C_0\,\mu(H),\qquad C_0=\frac{M_0}{m_0}\Bigl(\frac2{c_*}\Bigr)^{D-1}.
\end{equation}
The map $(y,\theta)\mapsto P_\theta(y)$ is Borel.
\end{lemma}

\begin{proof}
\emph{Monotonicity of the selection.} Fix $t$, two starts $y=(t,x)$, $y'=(t,x')$ in $E$, and write $w=w(y)$, $w'=w(y')$. Both minimize over the \emph{same} compact set $K_y=K_{y'}$, so $w'$ is a competitor for $y$ and $w$ for $y'$:
\[
\mathfrak c(x,w)+\mathfrak c(x',w')\le\mathfrak c(x,w')+\mathfrak c(x',w),
\]
where we drop $t$ and $t+\ell$ from the notation. With $a=x-x'$, $b=w-w'$, the left side minus the right side is $\int_0^1\!\int_0^1\partial_x\partial_w\mathfrak c(x'+\sigma' a,w'+\varsigma b)[a,b]\,d\sigma'\,d\varsigma$ (the segments stay in the convex boxes), so (B3) gives
\begin{equation}\label{eq:cumono}
a\cdot b\ \ge\ -\tfrac14|a||b| .
\end{equation}
In flat space, $\mathfrak c=\frac12|w-x|^2-\frac12\ell^2$ and $w$ is a nearest point of $K_y$: \eqref{eq:cumono} with $0$ in place of $-\frac14$ is the monotonicity of nearest-point projections, valid even for non-convex targets and multivalued projections. Note that $\mathfrak c(x,w')$ is used even when $(t+\ell,w')$ is not causally reachable from $y$: minimizing over the whole section with a smooth cost, rather than over the reachable points with an infinite cost elsewhere, is what makes \eqref{eq:cumono} available.

\emph{Interpolation.} Write $w=x+\ell u$. In the convex neighborhood, $\exp_y(r\exp_y^{-1}z)=y+r(z-y)+Q(y,z,r)$ with $Q$ smooth and vanishing to second order at $z=y$; with $z-y=\ell(1,u)$ this is $y+r\ell(1,u)+\ell^2R(y,u,r,\ell)$, $R$ smooth up to $\ell=0$. Solving $r+\ell R^0=\theta$ for $r$ (implicit functions, $\ell\le\ell_0$ small; the solution is the unique parameter at time $t+\theta\ell$, as $t$ is strictly increasing along $\Gamma_y$) and inserting in the spatial component gives
\begin{equation}\label{eq:cuR1}
P^{\mathrm{sp}}_\theta(y)=(1-\theta)x+\theta w+\ell^2R_1(t,x,u,\theta,\ell),\qquad\|\partial_xR_1\|+\|\partial_uR_1\|\le C_1,
\end{equation}
on the compact convex parameter set of step (3) above, for all $(x,u)$ in it, whether or not they come from a selection. Then
\[
\bigl|(1-\theta)a+\theta b\bigr|^2\ge\alpha^2+\beta^2-\tfrac12\alpha\beta\ge\tfrac38(\alpha+\beta)^2,\qquad\alpha=(1-\theta)|a|,\ \beta=\theta|b|,
\]
by \eqref{eq:cumono}, so $|(1-\theta)a+\theta b|\ge\sqrt{3/8}\,(\alpha+\beta)\ge c_*(|a|+|b|)$ for $\theta\in[\frac14,\frac34]$. The remainders differ by at most $\ell^2C_1(|a|+|u-u'|)\le2C_1\ell(|a|+|b|)$ (as $|u-u'|\le(|a|+|b|)/\ell$ and $\ell\le1$), which is $\le\frac{c_*}2(|a|+|b|)$ by (B4). Hence
\[
\bigl|P^{\mathrm{sp}}_\theta(y)-P^{\mathrm{sp}}_\theta(y')\bigr|\ \ge\ \tfrac{c_*}2\,|x-x'| :
\]
at fixed $t$, $x\mapsto P^{\mathrm{sp}}_\theta(t,x)$ is injective on $E_t=\{x:(t,x)\in E\}$, with a $(2/c_*)$-Lipschitz inverse on its image.

\emph{Measure.} A Lipschitz map with constant $L$ multiplies the Lebesgue outer measure in $\mathbb R^{D-1}$ by at most $L^{D-1}$. With $H_\tau=\{x:(\tau,x)\in H\}$,
\[
\begin{aligned}
\mu\{y\in E:P_\theta(y)\in H\}&\le M_0\int\bigl|\{x\in E_t:P^{\mathrm{sp}}_\theta(t,x)\in H_{t+\theta\ell}\}\bigr|\,dt\\
&\le M_0\Bigl(\frac2{c_*}\Bigr)^{D-1}\int\bigl|(H\cap Q_i'\cap\bar{\mathcal R})_{t+\theta\ell}\bigr|\,dt\le C_0\,\mu(H),
\end{aligned}
\]
using (B2) twice (all points $P_\theta(y)$ lie in $Q_i'\cap\bar{\mathcal R}$, by (B1) and causal convexity) and the fact that the time of $P_\theta(y)$ is $t+\theta\ell$, a shift of Jacobian one. Measurability follows from that of $w(\cdot)$ and the smoothness of the geodesic flow and of the implicit function.
\end{proof}

Lemma~\ref{lem:cu5-9a} is a local form of Mather's shortening principle (\cite{Vil09}, Chapter~8): intermediate points of minimizing curves with monotone endpoint pairs control the endpoints. The additional ingredient is the choice of a common target, which produces the monotone pairs without any transport problem.

\subsection{A ceiling for the levels}

For $0\le a<b\le1$ and $0<\ell\le\ell_0$ put $W_{a,b}=\{a\le s_-\le b\}$ and
\[
E_{a,b,\ell}=\bigl\{y\in W_{a,b}:\ T(y)+\ell\le1,\ \exists z\succeq y,\ T(z)=T(y)+\ell,\ s_-(z)\le b\bigr\}.
\]
It is Borel: $s_-$ is lower semicontinuous, so $K=\{s_-\le b\}$ is closed, the causal relation of $\bar{\mathcal R}$ is closed (global hyperbolicity), and the last condition defines the projection of a compact set.

\begin{lemma}[Level ceiling]\label{lem:cu5-9b}
For $0<\ell\le\ell_0$,
\begin{equation}\label{eq:cuceiling}
\mu(E_{a,b,\ell})\ \le\ 2N_cC_0\ \mu\Bigl(W_{a,b}\cap\Bigl\{B\ge\frac{\ell}{8(b-a)}\Bigr\}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:cu5-9a} with $K=\{s_-\le b\}$ and $E=E_{a,b,\ell}\cap Q_i$. For $y\in E$, the geodesic $\Gamma_y$ is future causal from $y$, where $s_-\ge a$, to a point of $K$, and lies in $\bar{\mathcal R}$ by causal convexity; by monotonicity (Lemma~\ref{lem:cu5-9s}(a)) all its points lie in $W_{a,b}$. Since $\mu(G_*^c\cap\mathcal R^\circ)=0$, \eqref{eq:cucomp} with $H=G_*^c$ and Fubini in $\theta$ show that for $\mu$-a.e.\ $y\in E$, $P_\theta(y)\in G_*$ for a.e.\ $\theta\in[\frac14,\frac34]$. (This is what we cannot say along a given curve, such as a trajectory of $J$.) At such $\theta$, $s_-$ is differentiable at $P_\theta(y)$ and $\theta\mapsto P_\theta(y)$ is smooth, so by \eqref{eq:curate}
\[
\frac{d}{d\theta}s_-(P_\theta(y))=\ell\,p(\partial_t\Gamma_y)\ \ge\ \frac{\ell}{2B(P_\theta(y))}.
\]
The function $\theta\mapsto s_-(P_\theta(y))$ is non-decreasing with total increase at most $b-a$, and the integral of the derivative of a monotone function is at most its increase (singular part or not). Hence
\[
\int_{1/4}^{3/4}\frac{\ell\,d\theta}{2B(P_\theta(y))}\le b-a,
\]
so the set of $\theta\in[\frac14,\frac34]$ where $B(P_\theta(y))<\ell/[8(b-a)]$ has length at most $\frac14$, and its complement in $[\frac14,\frac34]$ has length at least $\frac14$. With $H=W_{a,b}\cap\{B\ge\ell/[8(b-a)]\}$, integrating over $E$ and using \eqref{eq:cucomp},
\[
\tfrac14\,\mu(E)\le\int_{1/4}^{3/4}\mu\{y\in E:P_\theta(y)\in H\}\,d\theta\le\tfrac12\,C_0\,\mu(H).
\]
Summing over the $N_c$ boxes gives \eqref{eq:cuceiling}.
\end{proof}

\subsection{Uniform integrability along trajectories}

Let $J$ be optimal, with the decomposition $\Pi$ and the trajectories $X_\gamma$ of Theorem~\ref{thm:cuR}, and put $\varphi_\gamma(h)=T(X_\gamma(h))$, $h\in(0,1]$. For $\Pi$-a.e.\ $\gamma$:
\begin{itemize}
\item $\varphi_\gamma$ is non-decreasing (Theorem~\ref{thm:cuR}(d)), and $\varphi_\gamma'(h)=dT(X_\gamma'(h))=B(X_\gamma(h))$ for a.e.\ $h$, since $X_\gamma'=A(X_\gamma)$ a.e.;
\item $\varphi_\gamma(0^+)=0$ and $\varphi_\gamma(1^-)=1$. Indeed $\gamma$ runs from $\Sigma_0$ to $\Sigma_1$ (Proposition~\ref{prop:cu5-3}(a)), $T\circ\gamma$ is strictly increasing, so $\gamma(r)\in\mathcal R^\circ$ for $0<r<1$, where $0<s<1$ (Proposition~\ref{prop:cu5-3}(a)). Hence $r_\gamma(h)\to0$ as $h\downarrow0$, and $r_\gamma(h)\to1$ as $h\uparrow1$ (a limit $r^*<1$ would give $r_\gamma(h)\le r^*$, hence $s(\gamma(r^*))\ge h$, for all $h<1$, by monotonicity of $s\circ\gamma$). Also $r_\gamma(h')<1$ for $h'<1$, so the points used below are interior.
\end{itemize}
For $0<\delta<\frac12$ put $D_\delta(\gamma,h)=\delta^{-1}(\varphi_\gamma(h+\delta)-\varphi_\gamma(h))$ for $0<h<1-\delta$, and $D_\delta=0$ otherwise.

\emph{Tail bound.} We claim that for all $\lambda>0$,
\begin{equation}\label{eq:cutail}
(\Pi\otimes dh)\{D_\delta>\lambda\}\ \le\ 6N_cC_0\ \mu\Bigl\{B\ge\frac{\ell_0\lambda}{16}\Bigr\}.
\end{equation}
If $\lambda\delta\ge1$ the left side vanishes, since $0\le\varphi_\gamma\le1$. Otherwise put $\ell=\ell_0\lambda\delta\in(0,\ell_0)$. Let $D_\delta(\gamma,h)>\lambda$ with $h\in[j\delta,(j+1)\delta)$, and $y=X_\gamma(h)$, which satisfies \eqref{eq:cuXgood} outside a null set of $(\gamma,h)$. The arc $\gamma$ runs continuously from $y$ to $X_\gamma(h+\delta)$ and gains more than $\lambda\delta\ge\ell$ in $T$ (this is where the continuous arc, and not the possibly jumping $X_\gamma$, is used), so it passes through a point $z\succeq y$ with $T(z)=T(y)+\ell$, and $s_-(z)\le s(z)\le s(X_\gamma(h+\delta))=h+\delta$ by monotonicity of $s$ along $\gamma$. So $y\in E_j:=E_{j\delta,b_j,\ell}$, where $b_j=\min(1,(j+2)\delta)$. Since the law of $X_\gamma(h)$ under $\Pi\otimes dh$ is $\mu$ (Theorem~\ref{thm:cuR}(c)),
\[
(\Pi\otimes dh)\{D_\delta>\lambda\}\le\sum_j\mu(E_j)\le2N_cC_0\sum_j\mu\Bigl(W_{j\delta,b_j}\cap\Bigl\{B\ge\frac{\ell_0\lambda}{16}\Bigr\}\Bigr)
\]
by \eqref{eq:cuceiling}, as $b_j-j\delta\le2\delta$. Each point lies in at most three of the sets $W_{j\delta,b_j}$, which gives \eqref{eq:cutail}.

\emph{Uniform integrability.} The right side $\psi(\lambda)$ of \eqref{eq:cutail} is non-increasing, and $\int_0^\infty\psi=6N_cC_0(16/\ell_0)\int B\,d\mu<\infty$. Hence $R\psi(R)\le2\int_{R/2}^R\psi\to0$, and
\[
\iint D_\delta\mathbf 1_{\{D_\delta>R\}}\,dh\,d\Pi\ \le\ R\,\psi(R)+\int_R^\infty\psi(\lambda)\,d\lambda\ \xrightarrow[R\to\infty]{}\ 0
\]
uniformly in $\delta$. For a.e.\ $\gamma$ and a.e.\ $h$, $D_\delta(\gamma,h)\to\varphi_\gamma'(h)=B(X_\gamma(h))$ (a monotone function is differentiable a.e.). By Vitali's theorem on the probability space $(\Pi\otimes dh)$, along any sequence $\delta\to0$,
\[
\iint D_\delta\,dh\,d\Pi\ \longrightarrow\ \iint_0^1B(X_\gamma(h))\,dh\,d\Pi=\int B\,d\mu .
\]

\emph{Telescoping.} For $\Pi$-a.e.\ $\gamma$, $\int_0^{1-\delta}D_\delta\,dh=\delta^{-1}\int_{1-\delta}^1\varphi_\gamma-\delta^{-1}\int_0^\delta\varphi_\gamma\to\varphi_\gamma(1^-)-\varphi_\gamma(0^+)=1$, with values in $[0,1]$. By dominated convergence the left side above tends to $1$. Therefore $\int B\,d\mu=1$.

\emph{Conclusion.} The boundary measures of $J$ live on the faces (Proposition~\ref{prop:cu5-3}(a)), so $\int dT(dJ)=\int T\,d\pi_+-\int T\,d\pi_-=1$. Since $J=A\mu+S$, $\int dT(dS)=1-\int B\,d\mu=0$. The polar of $S$ is future causal and $dT$ is uniformly timelike on $\bar{\mathcal R}$, so $dT(dS)\ge c_T\,|S|$ and $S=0$. The weak equation follows from Proposition~\ref{prop:cu5-2}. \qed

\subsection{Local balance of the defect}\label{sec:cuLocal}

The proof of Theorem~\ref{thm:cu5-9} uses the two bounds only at the starting points of the auxiliary geodesics and at their intermediate points (Remark~\ref{rem:cu5-9}(a)). We now localize it. For a plateau at an interior level, the two one-sided limits of $X_\gamma$ are its two endpoints, so we localize the tail estimate at each end in turn. This rules out endpoints in $O$, while a plateau may still cross $O$. The setting is that of Section~\ref{sec:current}: the geometry of (G) and a measurable probability density $\rho\ge0$ with $\rho|\ln\rho|\in L^1$. Let $O\subset\mathcal R^\circ$ be open. We say that $\rho$ is \emph{locally two-sided bounded on $O$} if for every compact $K\subset O$ there are $0<m_K\le M_K<\infty$ with $m_K\le\rho\le M_K$ a.e.\ on $K$. No bound and no positivity is assumed outside $O$. We write $B=dT(A(p))$ on the set $G$ of Theorem~\ref{thm:cuR}, and $B=1$ off $G$.

Notation: $J$ is optimal, with $\Pi$, $f_\gamma=\bar s\circ\gamma$, $r_\gamma$, $X_\gamma$ as in Theorem~\ref{thm:cuR}, and $\varphi_\gamma(h)=T(X_\gamma(h))$, $D_\delta$ as in the proof of Theorem~\ref{thm:cu5-9}. The arcs have constant speed (Lemma~\ref{lem:cu2-2}), so $(T\circ\gamma)'>0$ a.e. Since $X_\gamma$ is left-continuous ($r_\gamma(h)=\min\{f_\gamma\ge h\}$), $\varphi_\gamma$ is left-continuous and non-decreasing, and we write $d\varphi_\gamma$ for its Lebesgue--Stieltjes measure on $(0,1)$, so $d\varphi_\gamma([h,h'))=\varphi_\gamma(h')-\varphi_\gamma(h)$. The right limits are $X_\gamma(k+)=\gamma(r_\gamma(k+))$, $r_\gamma(k+)=\max\{f_\gamma\le k\}$. A \emph{plateau} of $\gamma$ is a maximal interval $[r_1,r_2]$, $r_1<r_2$, on which $f_\gamma$ is constant; its value $k$ is its \emph{level}. For $k\in(0,1)$, $X_\gamma(k)=\gamma(r_1)$ and $X_\gamma(k+)=\gamma(r_2)$: plateaus at levels in $(0,1)$ are exactly the jumps of $X_\gamma$ on $(0,1)$. Plateaus at levels $0$ and $1$ are not seen by $X_\gamma$ on $(0,1)$ (the example at the end of the proof of Theorem~\ref{thm:cuR} has one at level $1$, that of Remark~\ref{rem:cu5-9}(a) one at level $0$).

\begin{lemma}[Local tails]\label{lem:cuLtail}
Let $\rho$ be locally two-sided bounded on $O$ and $K\subset O$ compact. There are $N$, $C_0$, $\ell_0>0$, depending on $K$, such that for $0<\delta<\frac12$ and $\lambda>0$, both $(\Pi\otimes dh)\{X_\gamma(h)\in K,\ D_\delta>\lambda\}$ and $(\Pi\otimes dh)\{X_\gamma(h+\delta)\in K,\ D_\delta>\lambda\}$ are at most
\[
6NC_0\,\mu\Bigl(O\cap\Bigl\{B\ge\frac{\ell_0\lambda}{16}\Bigr\}\Bigr).
\]
\end{lemma}

\begin{proof}
\emph{Boxes.} Choose the data (B1)--(B4) only for finitely many boxes $Q_1,\dots,Q_N$ covering $K$, with $Q_i''\subset O$, and with (B1) for future \emph{and} past causal curves (both follow from $|dx/dt|\le A_0$). (B2) holds with $m_0=m_{K'}\min_i\inf_{Q_i'}v_i$, $M_0=M_{K'}\max_i\sup_{Q_i'}v_i$, where $K'=\bigcup_iQ_i'$ and $d\mathrm{vol}=v_i\,dt\,dx$ on $Q_i'$. In step (1) of the order of the choices, (B3) holds for all pairs in $Q_i\times Q_i'$, hence also for past pairs, since $\mathfrak c$ is symmetric; in step (3), $C_1$ also bounds the remainder for geodesics run backwards, and step (4) makes (B4) hold for both orientations. On $O$, $\mu$ and the volume are equivalent, so $G\cap O$ has full volume in $O$. At a point $x$ of $G\cap O$, $\bar s$ is differentiable with differential $p\in\mathcal C$; so is $s_-$. Indeed, let $e$ be a constant future timelike vector in a chart at $x$; for $z$ near $x$, $z\ne x$, the point $z-|z-x|^2e$ is in $I^-(z)$, so $\bar s(z-|z-x|^2e)\le s_-(z)\le\bar s(z)$, both sides have the same first-order expansion at $x$, and $s_-(x)=\bar s(x)$ by letting $w\ll x$ tend to $x$. This gives a Borel set $G_*^O\subset G\cap O$ of full volume in $O$ with the properties of Lemma~\ref{lem:cu5-9s}(c), without any positivity outside $O$, and \eqref{eq:cuXgood} holds for $\Pi\otimes dh$-a.e.\ $(\gamma,h)$ with $X_\gamma(h)\in O$. Lemmas~\ref{lem:cu5-9a} and~\ref{lem:cu5-9b} hold for starts in $K$, with every set $H$ inside $K'$: their proofs use only (B1)--(B4) and the fact that $\mu(K'\setminus G_*^O)=0$.

\emph{Forward tail.} This is the proof of \eqref{eq:cutail} with starts $y=X_\gamma(h)\in K\cap Q_i$: the point $z\succeq y$ with $T(z)=T(y)+\ell$ lies in $Q_i'\subset O$ by (B1), Lemma~\ref{lem:cu5-9b} bounds $\mu(E_{j\delta,b_j,\ell}\cap Q_i)$ by $2C_0\,\mu(Q_i'\cap W_{j\delta,b_j}\cap\{B\ge\ell/(16\delta)\})$, and the sum over $i$ and $j$ gives the bound $6NC_0\,\mu(O\cap\{B\ge\ell_0\lambda/16\})$.

\emph{Backward tail.} Reverse time, with $\bar s$ in place of $s_-$. For $0\le a<b\le1$ put $W^+_{a,b}=\{a\le\bar s\le b\}$ and $K^+_{a,i}=\{\bar s\ge a\}\cap Q_i'$, which is compact since $\bar s$ is upper semicontinuous on $\mathcal R^\circ$ (Lemma~\ref{lem:cu1-1}). For $y=(t,x)\in Q_i$ let $K_y=\{w:(t-\ell,w)\in K^+_{a,i}\}$, choose $w(y)\in\operatorname{argmin}_{K_y}\mathfrak c(y,(t-\ell,\cdot))$ Borel on $\{K_y\ne\emptyset\}$ as in \eqref{eq:cuargmin}, and let $\Gamma_y$ be the $g_0$-geodesic from $y$ to $(t-\ell,w(y))$, with $P_\theta(y)$ its point at time $t-\ell+\theta\ell$. Let
\[
E'_i=\{y\in Q_i\cap W^+_{a,b}:T(y)\ge\ell,\ \exists z\in Q_i',\ z\preceq y,\ T(z)=T(y)-\ell,\ \bar s(z)\ge a\},
\]
a Borel set (projection of a compact set, intersected with $W^+_{a,b}$). For $y\in E'_i$ the minimum is $\le0$ and $\Gamma_y$ is past causal. Lemma~\ref{lem:cu5-9a} holds verbatim: the selection minimizes over the same compact section at fixed $t$; and since the fraction traveled from $y$ is $1-\theta$, the expansion of \eqref{eq:cuR1} reads $P^{\mathrm{sp}}_\theta(y)=\theta x+(1-\theta)w+\ell^2\tilde R_1$, with weights exchanged and the same constants ($[\frac14,\frac34]$ is invariant under $\theta\mapsto1-\theta$). As in Lemma~\ref{lem:cu5-9b}, $\theta\mapsto\bar s(P_\theta(y))$ is non-decreasing from a value $\ge a$ to a value $\le b$, with derivative $\ge\ell/(2B)$ at points of $G_*^O$, so $\mu(E'_i)\le2C_0\,\mu(Q_i'\cap W^+_{a,b}\cap\{B\ge\ell/(8(b-a))\})$. Finally, if $D_\delta>\lambda$, $h\in[j\delta,(j+1)\delta)$ and $y'=X_\gamma(h+\delta)\in K\cap Q_i$, the arc passes through $z'\preceq y'$ with $T(z')=T(y')-\ell$, $z'\in Q_i'$ by (B1), and $\bar s(z')\ge\bar s(X_\gamma(h))=h\ge j\delta$; so $y'\in E'_i$ with $a=j\delta$, $b=b_j$. The law of $X_\gamma(h+\delta)$ under $\mathbf 1_{h<1-\delta}\,dh\,d\Pi$ is at most $\mu$, and the sum over $i$, $j$ concludes.
\end{proof}

\begin{theorem}[Local balance]\label{thm:cuLbal}
Let $\rho$ be locally two-sided bounded on an open set $O\subset\mathcal R^\circ$. For every optimal current, every decomposition and every $\chi\in C_c(O)$,
\[
\int\chi B\,d\mu=\iint_{(0,1)}\chi(X_\gamma(k))\,d\varphi_\gamma(k)\,d\Pi(\gamma)=\iint_{(0,1)}\chi(X_\gamma(k+))\,d\varphi_\gamma(k)\,d\Pi(\gamma).
\]
\end{theorem}

\begin{proof}
We may take $\chi\ge0$; let $K=\operatorname{supp}\chi$. By Lemma~\ref{lem:cuLtail}, the families $\chi(X_\gamma(h))D_\delta$ and $\chi(X_\gamma(h+\delta))D_\delta$ are uniformly integrable on $\Pi\otimes dh$, as in the proof of Theorem~\ref{thm:cu5-9} ($\int B\,d\mu\le1$). For a.e.\ $(\gamma,h)$ both tend to $\chi(X_\gamma(h))B(X_\gamma(h))$ ($X_\gamma$ has countably many jumps), so by Vitali and the occupation formula their integrals tend to $\int\chi B\,d\mu$. On the other hand $\varphi_\gamma(h+\delta)-\varphi_\gamma(h)=d\varphi_\gamma([h,h+\delta))$, and Fubini gives
\[
\int_0^{1-\delta}\chi(X_\gamma(h))D_\delta\,dh=\int_{(0,1)}\Bigl[\frac1\delta\int_{\max(0,k-\delta)}^{\min(k,1-\delta)}\chi(X_\gamma(h))\,dh\Bigr]d\varphi_\gamma(k),
\]
where the bracket tends to $\chi(X_\gamma(k))$ by left-continuity and is bounded by $\|\chi\|_\infty$; the second family gives the bracket $\frac1\delta\int_{\max(\delta,k)}^{\min(k+\delta,1)}\chi(X_\gamma(h'))\,dh'\to\chi(X_\gamma(k+))$. Dominated convergence, with $d\varphi_\gamma((0,1))\le1$, concludes. (All these integrals are measurable in $\gamma$: $d\varphi_\gamma([h,h'))$ is a Borel function of $\gamma$ for rational $h<h'$, by Theorem~\ref{thm:cuR}(c), hence $\gamma\mapsto d\varphi_\gamma$ is a kernel by a monotone class argument, and $X_\gamma(k+)=\lim_nX_\gamma(k+(1-k)/n)$.)
\end{proof}

For $\Pi$-a.e.\ $\gamma$, the singular part of $d\varphi_\gamma$ on $(0,1)$ is the image of the time spent off $G$ at interior levels:
\begin{equation}\label{eq:cuLsing}
\begin{aligned}
d\varphi_\gamma&=(f_\gamma)_\#\bigl((T\circ\gamma)'\,dr\llcorner f_\gamma^{-1}(0,1)\bigr),\\
d\varphi^s_\gamma&=(f_\gamma)_\#\bigl(\mathbf 1_{G^c}(\gamma)(T\circ\gamma)'\,dr\llcorner f_\gamma^{-1}(0,1)\bigr).
\end{aligned}
\end{equation}
Indeed both sides of the first identity give $(0,k]$ the mass $\varphi_\gamma(k+)-\varphi_\gamma(0+)$; on $G$, $(T\circ\gamma)'=B(\gamma)f_\gamma'$ (Theorem~\ref{thm:cuR}(b),(d)), whose image is $B(X_\gamma(k))\,dk$ by the change of variables of Theorem~\ref{thm:cuR}(c); and on $G^c$, $f_\gamma'=0$ a.e., so the image is singular.

\begin{corollary}[Structure of the defect in $O$]\label{cor:cuLstruct}
In the setting of Theorem~\ref{thm:cuLbal}, for $\Pi$-a.e.\ $\gamma$:
(a) $0<\bar s<1$ on $O$; so $\gamma(0),\gamma(1)\notin O$ and the points of $\gamma$ in $O$ have levels in $(0,1)$;
(b) no plateau at a level in $(0,1)$ has an endpoint in $O$;
(c) off plateaus, $|\{r:\gamma(r)\in O\setminus G\}|=0$.
Hence $S\llcorner O$ is carried by the plateau segments at levels in $(0,1)$ whose two endpoints lie outside $O$, and each such segment that meets $O$ is a null pregeodesic on which $\bar s$ is constant.
\end{corollary}

\begin{proof}
(a) If $z\in O$ and $\bar s(z)=0$, then $\bar s\le0$ on the open set $I^-(z)\cap O$, of positive $\mu$-mass, against $\bar s_\#\mu=\mathrm{Leb}$; similarly for $\bar s(z)=1$. (b)--(c) Subtracting from Theorem~\ref{thm:cuLbal} its absolutely continuous part, which is $\int\chi B\,d\mu$, gives $\iint\chi(X_\gamma(k))\,d\varphi^s_\gamma\,d\Pi=0=\iint\chi(X_\gamma(k+))\,d\varphi^s_\gamma\,d\Pi$; letting $\chi\uparrow\mathbf 1_O$ and using \eqref{eq:cuLsing}, for $\Pi$-a.e.\ $\gamma$,
\[
\int_{f_\gamma^{-1}(0,1)}\mathbf 1_{G^c}(\gamma)\,\mathbf 1_O(\gamma(r_s))\,(T\circ\gamma)'\,dr=0=\int_{f_\gamma^{-1}(0,1)}\mathbf 1_{G^c}(\gamma)\,\mathbf 1_O(\gamma(r_e))\,(T\circ\gamma)'\,dr,
\]
where $r_s(r)$, $r_e(r)$ are the start and the end of the plateau containing $r$ (both equal to $r$ off plateaus). On a plateau, $\gamma\notin G$ a.e.\ (on $G$, $f_\gamma'=p(\dot\gamma)>0$), and $(T\circ\gamma)'>0$ a.e.; so a plateau at an interior level with an endpoint in $O$ would contribute a positive amount. This is (b), and (c) is the same identity off plateaus. By Theorem~\ref{thm:cuR}(b) and $|\dot\gamma|_h\le C(T\circ\gamma)'$, the defect left in $O$ lies on plateaus at interior levels with both ends outside $O$.
\emph{Null segments.} Let $[r_1,r_2]$ be such a plateau, at level $k$, and $Z=\gamma(r_Z)\in O$. If $Z\ll Y$ for another point $Y$ of the plateau, then $I^+(Z)\cap I^-(Y)\cap O$ is a non-empty open set on which $k\le\bar s\le k$, so $\mu\{\bar s=k\}>0$, a contradiction; likewise if $Y\ll Z$. So $\gamma|_{[r_1,r_Z]}$ and $\gamma|_{[r_Z,r_2]}$ join points that are not chronologically related, and are null pregeodesics (\cite{Min19}, Theorem~2.22). Applying this to $r'<r_Z<r''$ with $\gamma(r'),\gamma(r'')\in O$ shows that there is no corner at $Z$.
\end{proof}

\begin{corollary}[The weak equation is local]\label{cor:cuLEL}
In the setting of Theorem~\ref{thm:cuLbal}, $\operatorname{div}(\rho A(d\tau^*))=0$ in $\mathcal D'(O)$.
\end{corollary}

\begin{proof}
Let $\zeta\in C^1_c(O)$. By Corollary~\ref{cor:cuLstruct}(a), $\int d\zeta(dJ)=\int(\zeta(\gamma(1))-\zeta(\gamma(0)))\,d\Pi=0$. In $\int d\zeta(dS)=\iint\mathbf 1_{G^c}(\gamma)(\zeta\circ\gamma)'\,dr\,d\Pi$, the contributions off plateaus vanish by Corollary~\ref{cor:cuLstruct}(c) and $|(\zeta\circ\gamma)'|\le C(T\circ\gamma)'$; no plateau has an end in $O$; and on a plateau $[r_1,r_2]$ with both ends outside $O$, $\gamma\in G^c$ a.e., so the contribution is $\zeta(\gamma(r_2))-\zeta(\gamma(r_1))=0$. Hence $\int d\zeta(A)\,d\mu=\int d\zeta(dJ)-\int d\zeta(dS)=0$.
\end{proof}

\begin{theorem}[Causally convex carriers]\label{thm:cuLconv}
Let $\Omega\subset\mathcal R^\circ$ be open and causally convex, with $\mu(\bar{\mathcal R}\setminus\Omega)=0$, and let $\rho$ be locally two-sided bounded on $\Omega$. Then $|S|(\Omega)=0$ for every optimal current, and $\operatorname{div}(\rho A(d\tau^*))=0$ in $\mathcal D'(\Omega)$.
\end{theorem}

\begin{proof}
Since $\mu(\bar{\mathcal R}\setminus\Omega)=0$, for $\Pi$-a.e.\ $\gamma$ the set $H_\gamma=\{h:X_\gamma(h)\in\Omega\}$ has full measure (occupation formula). If $f_\gamma(r)=k\in(0,1)$, choose $h_1<k<h_2$ in $H_\gamma$: then $r_\gamma(h_1)\le r\le r_\gamma(h_2)$, and $\gamma(r)\in\Omega$ by causal convexity. So every point of $\gamma$ at an interior level lies in $\Omega$, and by Corollary~\ref{cor:cuLstruct}(b) (with $O=\Omega$) $\gamma$ has no plateau at an interior level. By Corollary~\ref{cor:cuLstruct}(a),(c), $\int_\Omega dT(dS)=\iint\mathbf 1_\Omega(\gamma)\mathbf 1_{G^c}(\gamma)(T\circ\gamma)'\,dr\,d\Pi=0$, hence $|S|(\Omega)=0$ since $dT(dS)\ge c_T|S|$. The equation is Corollary~\ref{cor:cuLEL}.
\end{proof}

The hypothesis $\mu(\bar{\mathcal R}\setminus\Omega)=0$ cannot be dropped, even for a small causal diamond $\Omega$ on which $\rho$ is continuous and positive (Theorem~\ref{thm:cuLcounter}(b)). Nor can causal convexity: in Theorem~\ref{thm:cu5-7} (density bounded below), $\Omega=\mathcal R^\circ\setminus\{P,Q\}$ carries all the mass, $\rho$ is locally two-sided bounded on it, and $|S|(\Omega)>0$.

\begin{corollary}[Theorem~\ref{thm:cu5-9} under local bounds]\label{cor:cuLloc}
If $\rho$ is locally two-sided bounded on $\mathcal R^\circ$, then every optimal current has $S=0$, and $\tau^*$ solves the weak Euler--Lagrange equation in $\mathcal D'(\mathcal R^\circ)$. This covers every density that is continuous and positive on $\mathcal R^\circ$, with any behavior at the faces compatible with finite entropy, for instance $\rho\propto T^\alpha(1-T)^\beta$ with $\alpha,\beta>-1$.
\end{corollary}

\begin{proof}
$\mathcal R^\circ$ is causally convex and $\mu(\partial\mathcal R)=0$, so $|S|(\mathcal R^\circ)=0$ by Theorem~\ref{thm:cuLconv}. The faces are acausal, so an arc meets them only at its endpoints, and $|S|(\partial\mathcal R)=0$ by Theorem~\ref{thm:cuR}(b). As $\rho>0$ a.e., Proposition~\ref{prop:cu5-2} gives the equation.
\end{proof}

\begin{remark}[One exceptional point is not enough]\label{rem:cuLpoint}
If $\rho$ is locally two-sided bounded on $\mathcal R^\circ\setminus\{P\}$ for a point $P\in\mathcal R^\circ$, then still $S=0$. Apply Corollary~\ref{cor:cuLstruct} with $O=\mathcal R^\circ\setminus\{P\}$. A plateau at an interior level has both ends outside $O$; ends on $\partial\mathcal R$ are $\gamma(0)$ or $\gamma(1)$, at levels $0$ and $1$; so both ends would be $P$, impossible for an injective arc. A terminal plateau avoids $O$ by (a) and meets $\partial\mathcal R$ only at an endpoint, so it would lie in $\{P\}$. Off plateaus there is no defect time in $O$, an arc of constant speed spends no time at $P$, and $|S|(\partial\mathcal R)=0$. So Corollary~\ref{cor:cuLloc} is sharp in two directions: two interior points where $\rho$ is unbounded, causally but not chronologically related ($P\preceq Q$ along the null front of Theorem~\ref{thm:cu5-7}), or an interior open set where $\rho$ vanishes (Example~\ref{ex:cu5-5}), each allow a defect.
\end{remark}

\begin{remark}[Where the bounds enter, and what the proof does not give]\label{rem:cu5-9}
(a) The density bounds are used only through $M_0/m_0$ in \eqref{eq:cucomp}: the upper bound at the starts, the lower bound at the intermediate points. Each bound alone fails (Theorem~\ref{thm:cu5-7}), and the proof shows why: the compression of starts into intermediate points is controlled in volume, not in $\mu$-mass. Any hypothesis that keeps $\rho>0$ a.e.\ and finite entropy and gives \eqref{eq:cucomp} suffices. Positivity cannot be dropped. On the flat cylinder $[0,1]\times\mathbb T^1$, $g=dt^2-dx^2$, $|\mathbb T^1|=1$, $T=t$, take $\rho=2\cdot\mathbf 1_{[1/2,1]}$ and $s=(2t-1)_+$. Then $A(ds)=\frac12\partial_t$ on $\operatorname{supp}\mu$, so $J=\partial_t\,dt\,dx\in\mathscr J$ has $b_J=A$ $\mu$-a.e., and $s$ is the maximizer and $J$ is optimal by Theorem~\ref{thm:cuD}(iv). Its defect is $S=\mathbf 1_{[0,1/2)}\partial_t\,dt\,dx\ne0$, carried where $s=0$. Yet \eqref{eq:cucomp} holds: $\mu$-a.e.\ start has $t\ge\frac12$, so all intermediate points lie where the density is $2$, and flat monotonicity gives $|P^{\mathrm{sp}}_\theta(x)-P^{\mathrm{sp}}_\theta(x')|\ge(1-\theta)|x-x'|\ge\frac14|x-x'|$, whence \eqref{eq:cucomp} with $C_0=4$. The proof fails at $\varphi_\gamma(0^+)=\frac12$ (here $X_x(h)=(\frac{1+h}2,x)$ and $\int B\,d\mu=\frac12$).
(b) The proof uses no smooth approximation of $\tau^*$ and no regularity theory for the equation.
\end{remark}

\section{One density bound: defects and jumps}\label{sec:cuone}
By Theorem~\ref{thm:cu5-9}, two density bounds give $S=0$. We now keep only one of them. The weak equation can then fail, and $\tau^*$ can jump even when the equation holds; the two accidents occur separately. Recall that, for $\rho>0$ almost everywhere, the weak equation is equivalent to $S=0$ (Proposition~\ref{prop:cu5-2}). Theorem~\ref{thm:cu5-7} gives a defect for a maximizer that lies in every $W^{1,p}$, $p<\infty$; Theorems~\ref{thm:cuJump} and~\ref{thm:cuJumpLow} exhibit jumps with zero defect, under an upper bound alone and under a lower bound alone, respectively. Figure~\ref{fig:twofailures} compares a defect without a jump with a jump without a defect. Each example is an explicit density, with the current that certifies it. The last subsection returns to the local question raised by Corollary~\ref{cor:cuLEL}: two bounds on an open set only do not exclude a defect there.

\subsection{A defect under one bound}

One might expect $S=0$ as soon as $\rho>0$ almost everywhere. This is false, and a positive lower bound on the density does not help. For the Born--Infeld equation such a failure is known: Byeon, Ikoma, Malchiodi and Mari~\cite{BIMM24}, Theorem~1.9 and Corollary~1.10, give in dimension $m\ge3$ minimizers with a light segment that do not solve their equation. There the source contains two point masses, at the ends of the segment; here the boundary data and the density are the only data, and the two masses appear in the equation.

\begin{theorem}[The weak Euler--Lagrange equation can fail]\label{thm:cu5-7} On the flat cylinder \(\mathcal R=[-\frac54,\frac74]\times(\mathbb R/\mathbb Z)\), \(g=dt^2-dx^2\), there is a probability density \(\rho\) with \[\rho\ge c_0>0\ \text{a.e.},\qquad \rho\in L^p\ (1\le p<2),\] whose maximizer satisfies \(\tau^*\in C^0(\bar{\mathcal R})\cap\bigcap_{p<\infty}W^{1,p}\) and \(D^s\tau^*=0\), and yet, for \(P=(0,0)\) and \(Q=(\frac12,\frac12)\), \[\operatorname{div}\big(\rho A(d\tau^*)\big)=\tfrac13(\delta_Q-\delta_P)\quad\text{in }\mathcal D'(\mathcal R^\circ).\] There is also a density with \(0<\rho\le C\) a.e. (and essential infimum \(0\)) that has a Lipschitz maximizer with the same divergence.
\end{theorem}

Here \(\langle\operatorname{div}j,\varphi\rangle=-\int d\varphi(j)\). Each of the two examples keeps one bound only.

\begin{proposition}[Complements to Theorem~\ref{thm:cu5-7}]\label{prop:cu57X} Let \(\rho\) be either density of the theorem, and let \(\gamma_\pm(t)=(t,\pm t)\), \(0\le t\le\frac12\): two null segments from \(P\) to \(Q\), on which \(\tau^*=\frac12\).

(a) \emph{Optimal currents.} The currents \(J_c=A(d\tau^*)\mu+c\llbracket \gamma_-\rrbracket{}+(\frac13-c)\llbracket \gamma_+\rrbracket{}\), \(c\in[0,\frac13]\), are all optimal (same boundary, \(b_{J_c}=A\)); so the optimal current is not unique. The intrinsic object is the distribution \(\operatorname{div}(\rho A(d\tau^*))=-\operatorname{div}S\), the same for all \(J_c\). For \(D=2\) there are no other optimal currents (Proposition~\ref{prop:cu57K}).

(b) \emph{Trajectories.} For \(D=2\) and every optimal current, mass \(\frac13\) of trajectories goes from \(P\) to \(Q\) along the front, and jumps from \(P\) to \(Q\) when parametrized by \(\tau^*\); the split (\(c\), \(\frac13-c\)) between the segments depends on \(J_c\).

(c) \emph{Higher dimension.} Both examples lift to every \(D\ge2\) by a product with a flat torus of volume one: the defect becomes \(S\otimes\mathrm{vol}_{\mathbb T^{D-2}}\), carried by two null strips of dimension \(D-1\), and \(\operatorname{div}(\rho A)=\frac13(\delta_Q-\delta_P)\otimes\mathrm{vol}_{\mathbb T^{D-2}}\).
\end{proposition}

\begin{figure}[t]\centering

\caption{\textbf{Two ways to fail under a single density bound, both along null segments.} Time runs upwards and light rays have slope $\pm1$. Solid: level sets of $\tau^*$; dashed: integral curves of the current $\rho A(d\tau^*)$; heavy: null segments. (a) Theorem~\ref{thm:cu5-7}, density bounded below; $x=\pm\frac12$ are identified and the collars are omitted. The function $\tau^*$ is continuous and equals $\frac12$ on both segments. Each dashed line stands for a bundle of integral curves of mass $\frac1{12}$: eight bundles reach $P$, four leave it, and the missing mass $\frac13$ runs along $\gamma_-\cup\gamma_+$ to $Q$. This is the defect, $\operatorname{div}(\rho A(d\tau^*))=\frac13(\delta_Q-\delta_P)$. (b) Theorem~\ref{thm:cuJump} with $c=\frac14$, density bounded above and vanishing on $\Gamma$ (Theorem~\ref{thm:cuJumpLow} gives a similar jump with a density bounded below); only the strip $|x-t|\le\frac12$ is shown. The function $\tau^*$ jumps from $c$ to $1-c$ across $\Gamma$. The integral curves pass close to $\Gamma$ and stay on their respective sides: no mass is lost, and the weak equation holds. In (b) the dashed lines are chosen for legibility and do not stand for equal masses. The coordinate arrows apply to both panels, which are computed from the formulas of the proofs.}\label{fig:twofailures}\end{figure}

\paragraph{The construction.} We build a time $s$ and a stream function $y$ together, and read the density last. In dimension two the rotated derivative $(D_xy,-D_ty)$ is divergence-free for every $y$. On smooth patches where $dy\ne0$ its integral curves are connected components of level sets of $y$, and its flux is the increment of $y$; across a jump of $y$ it is read as a current. Off the front we want it to be parallel to $(ds)^\sharp$, which in null coordinates is the identity $s_uy_w+s_wy_u=0$; the density is then $4s_wy_u$, up to a constant. We want $s$ to be constant on $\Gamma$ and continuous across it, and $y$ to jump there: the jump of $y$ is a flux that runs along the light rays without using any time, and this is the defect. Below, $y$ increases by $6$ over one period and jumps by $1$ across each of the two segments, which gives the mass $\frac16+\frac16=\frac13$. The pair $(\theta,y)$ is given by explicit formulas in three sectors that match on their interfaces, and $s=-f(\theta)$; changing the scalar function $f$ chooses which bound on the density survives.

We work on the universal cover in \(x\) and use null coordinates \(u=t+x\), \(w=t-x\); the region is \(\mathcal R=[-\frac54,\frac74]\times(\mathbb R/\mathbb Z)\), the front is \(\Gamma=\{t=d(x)\}\), \(d(x)=\operatorname{dist}(x,\mathbb Z)\), the union of \(\gamma_-(t)=(t,-t)\) and \(\gamma_+(t)=(t,t)\), \(0\le t\le\frac12\), from \(P=(0,0)\) to \(Q=(\frac12,\frac12)\equiv(\frac12,-\frac12)\).

\paragraph{Half-cell.} On \(\Delta=\{-\frac12\le x\le0,\ -\frac14\le t<-x\}\) (so \(u<0\)) put \(U=-u\), \(L=\ln(1/U)\), \(V=1-w\), \(z=w/u\), \(h(z)=1/(1-2z)\), \(B(z)=e^{\arctan 2z}\), and \(s=-f(\theta)\), with \((\theta,y)\) given by

\begin{itemize}
\item
  sector I (\(w\ge0\)): \(\theta=UV\), \(y=-2-1/(1+\ln(V/U))\);
\item
  sector II (\(w<0\), \(0<z<\frac12\)): \(\theta=UB(z)\), \(y=-2-1/(L+h(z))\);
\item
  sector III (\(\frac12\le z\le1\)): \(\theta=e^{\pi/4}\sqrt{2uw}=e^{\pi/4}U\sqrt{2z}\), \(y=4(z-1)\);
\end{itemize}

and either \(f=f_1\), \(f_1(r)=r(3+\ln(1/r))^2\) (lower bound on \(\rho\)), or \(f=f_2\), \(f_2(r)=r^2\) (upper bound). The three sectors cover \(\Delta\): \(w\ge u\) is \(x\le0\).

\begin{lemma}[Sectors]\label{lem:cu57S} In each sector, a.e., \[\theta_u<0,\quad\theta_w<0,\quad y_u>0>y_w,\quad \theta_uy_w+\theta_wy_u=0,\] and \(0<\theta\le\theta_{\max}<0.78\) on \(\Delta\). Moreover \(\theta\) and \(y\) are continuous on \(\Delta\), with \(y=-3\) on \(x=-\frac12\) and \(y=0\) on \(x=0\).
\end{lemma}

\begin{proof} Sector I: \(\theta_u=-V\), \(\theta_w=-U\); with \(\ell'=1+\ln(V/U)\), \(y_u=1/(U\ell'^2)\), \(y_w=-1/(V\ell'^2)\), so \(\theta_uy_w+\theta_wy_u=1/\ell'^2-1/\ell'^2=0\). Here \(V-U=1+2x\ge0\), so \(\ell'\ge1\). Sector II: \(z_u=-z/u=z/U\), \(z_w=1/u=-1/U\), \(B'=2B/(1+4z^2)\). Then \(\theta_u=-B+UB'z_u=-B\,(1-2z+4z^2)/(1+4z^2)<0\) and \(\theta_w=UB'z_w=-B'<0\); \(y_u=(1+zh')/(U(L+h)^2)>0\), \(y_w=-h'/(U(L+h)^2)<0\), and \begin{align*}
\theta_uy_w+\theta_wy_u&=\frac{B}{(1+4z^2)U(L+h)^2}\big[(1-2z+4z^2)h'-2(1+zh')\big]\\
&=\frac{B\,[(1-2z)^2h'-2]}{(1+4z^2)U(L+h)^2}=0,
\end{align*} since \(h'=2/(1-2z)^2\). Here \(t=u(1+z)/2\ge-\frac14\) gives \(U\le1/(2(1+z))\le\frac12\), so \(L\ge\ln2\) and \(L+h>0\). Sector III: with \(c_*=e^{\pi/4}\), \(\theta_u=c_*w/\sqrt{2uw}<0\), \(\theta_w=c_*u/\sqrt{2uw}<0\), \(y_u=-4w/u^2>0\), \(y_w=4/u<0\), and \(\theta_uy_w+\theta_wy_u=\frac{4c_*}{\sqrt{2uw}}\big(\frac wu-\frac wu\big)=0\). Bound on \(\theta\): in I, \(\theta=UV\le U\le\frac34\); in II and III, \(U\le1/(2(1+z))\) gives \(\theta\le B(z)/(2(1+z))\), resp. \(\theta\le c_*\sqrt{2z}/(2(1+z))\), both increasing in \(z\), with maxima \(c_*/3<0.732\) at \(z=\frac12\) and \(c_*\sqrt2/4<0.776\) at \(z=1\). Traces: on \(w=0\), \(\theta_{\mathrm{I}}=U=\theta_{\mathrm{II}}\) and \(y_{\mathrm{I}}=-2-1/(1+L)=y_{\mathrm{II}}\); on \(z=\frac12\), \(\theta_{\mathrm{II}}=Uc_*=\theta_{\mathrm{III}}\) and \(y_{\mathrm{II}}\to-2=y_{\mathrm{III}}\) (as \(h\to+\infty\)); on \(x=0\), \(z=1\) and \(y=0\); on \(x=-\frac12\), \(V=U\) and \(y=-3\).
\end{proof}

\paragraph{Extension.} Extend \((s,y)\) to the cover of \(\{-\frac14\le t\le\frac34\}\) by: spatial reflection, \(s(t,-x)=s(t,x)\), \(y(t,-x)=-y(t,x)\); periodicity, \(s(t,x+1)=s(t,x)\), \(y(t,x+1)=y(t,x)+6\); and above the front the point reflection \(\sigma(t,x)=(\frac12-t,-\frac12-x)\): \(s=-s\circ\sigma\), \(y=-3-y\circ\sigma\). Reflection \(x\mapsto-x\) exchanges \(u\) and \(w\), and with \(s\) even and \(y\) odd the relation \(s_uy_w+s_wy_u=0\) and the signs are preserved; \(\sigma\) reverses both null coordinates, and \(-s\circ\sigma\), \(-3-y\circ\sigma\) again satisfy them. By Lemma~\ref{lem:cu57S} the pieces match continuously across \(x\in\frac12\mathbb Z\) and across the sector lines, and the only discontinuities of \(y\) are across \(\Gamma\). Since \(f'>0\) on \((0,0.78]\), \(s_u=-f'(\theta)\theta_u>0\) and \(s_w>0\): \(ds\) is future timelike off \(\Gamma\), and on \(\Gamma\) (\(\theta=0\)) \(s=0\).

We still need constant values of \(s\) on the faces. In a collar we interpolate \(s\) first, then choose a coordinate \(Z\) with \(s_tZ_t=s_xZ_x\). Composing \(Z\) with an increasing function preserves this identity and lets us match the trace of \(y\).

\begin{lemma}[Collar]\label{lem:cu57C} Let \(t_b=-\frac14\), \(s_0=s(t_b,\cdot)\), \(y_0=y(t_b,\cdot)\). Then \(s_0\) is \(1\)-periodic and Lipschitz, \(y_0(x+1)=y_0(x)+6\) and \(0<c_0\le y_0'\le C_0\) a.e. Choose \(M>\max|s|\) with \(H:=M+s_0>2\|s_0'\|_\infty+1\), and on \(t_b-1\le t\le t_b\) put \[r=1+t-t_b,\quad \xi=x+t-t_b,\quad K'=1/H,\quad P_0=K-1/H,\quad Y=y_0\circ P_0^{-1},\] \[s=-M+r\,H(\xi),\qquad y=Y\big(K(\xi)-r/H(\xi)\big).\] Then: (i) \(s=-M\) on the face \(t=t_b-1\), and \((s,y)=(s_0,y_0)\) on \(t=t_b\); (ii) \(s\) is \(1\)-periodic and \(y(t,x+1)=y(t,x)+6\); (iii) a.e., \(s_ty_t=s_xy_x\), \[\rho_0:=s_ty_x-s_xy_t=Y'\Big(1+\frac{2rH'}{H}\Big)\in[c_1,C_1],\qquad s_t>|s_x|,\quad y_x>|y_t|,\] with \(0<c_1\le C_1<\infty\); (iv) \(s\) and \(y\) are Lipschitz.
\end{lemma}

\begin{proof} Trace bounds: at \(t=-\frac14\) one has \(U\in[\frac14,\frac34]\) and \(V\ge\frac34\) on \(\Delta\), so \(\theta\) is bounded away from \(0\) and \(s_0\) is piecewise smooth and continuous, hence Lipschitz. For \(y_0\): in I, \(y_x=y_u-y_w=1/(U\ell'^2)+1/(V\ell'^2)\) with \(1\le\ell'\le1+\ln4\); in II, \(y_x=(1+zh'+h')/(U(L+h)^2)\), bounded above and below on \(z\in[0,\frac12)\) since \(h'/h^2=2\); in III, \(y_x=4z_x=-8t/u^2=2/u^2\). So \(c_0\le y_0'\le C_0\) on \(\Delta\cap\{t=t_b\}\), and by oddness and periodicity everywhere. (i)--(ii): at \(r=1\), \(\xi=x\), \(s=-M+H=s_0\) and \(y=Y(P_0(x))=y_0(x)\); at \(r=0\), \(s=-M\). \(H\) is periodic, \(K(\xi+1)=K(\xi)+\kappa\) with \(\kappa=\int_0^1H^{-1}\), so \(P_0(\xi+1)=P_0(\xi)+\kappa\) and \(Y(q+\kappa)=Y(q)+6\). (iii): \(\partial_t=\partial_r+\partial_\xi\), \(\partial_x=\partial_\xi\), so \((s_t,s_x)=(H+rH',rH')\); with \(Z=K-r/H\), \((Z_t,Z_x)=(rH'/H^2,(H+rH')/H^2)\), whence \((y_t,y_x)=Y'(Z)\,(rH',H+rH')/H^2\) a.e. (the chain rule holds a.e.\ although \(Y\) is only Lipschitz: \(Z_x\ge c>0\), because \(H>2|H'|+1\), so at fixed \(t\) the preimage under \(Z\) of a null set is null). Then \(s_ty_t-s_xy_x=0\) and \(s_ty_x-s_xy_t=Y'[(H+rH')^2-(rH')^2]/H^2=Y'(1+2rH'/H)\). Since \(H>2|H'|+1\): \(1+2rH'/H\in[1/(2\|s_0'\|_\infty+1),2]\), \(s_t-|s_x|\ge H-2|H'|>0\), \(y_x-|y_t|\ge Y'(H-2|H'|)/H^2>0\); and \(P_0'=(H+H')/H^2\in[c,C]\) gives \(Y'=y_0'\circ P_0^{-1}/P_0'\circ P_0^{-1}\in[c,C]\). (iv) follows from the formulas. Finally \(q(ds)=s_t^2-s_x^2=H(H+2rH')\in[c,C]\) on the collar.
\end{proof}

Finally reflect the collar to the top by \(\sigma\) (\(t\in[\frac34,\frac74]\), \(s=M\) on the top face). This defines \(s\) and \(y\) on the whole cover of \(\mathcal R\).

\begin{proof}[Proof of Theorem~\ref{thm:cu5-7} and Proposition~\ref{prop:cu57X}] The proof is by calibration (Theorem~\ref{thm:cuD}(iv)).

\emph{Step 0: regularity on the cylinder.} The bounds in each sector used here are those of Steps 2 and 3, which involve only the pointwise formulas on each piece. Write \(y=6x+\tilde y\) with \(\tilde y\) \(1\)-periodic. The function \(y\) is defined on the universal cover only; we show that \(\tilde y\) is BV and \(s\) is Sobolev on the cylinder, and \(Dy:=6\,dx+D\tilde y\) is a measure there. On each of the finitely many pieces (sectors, their images under the reflections, the collars), bounded by Lipschitz curves, \(y\) is \(W^{1,1}\): in I, at fixed \(V\), \(\int_0^V\frac{dU}{U(1+\ln(V/U))^2}=1\) and \(|y_w|\le y_u\) (as \(U\le V\)); in II, \(y_u\le2/U\) by the bound of Step 2 and \(|y_w|=2h^2/(U(L+h)^2)\le2/U\); in III, \(y_u=4z/U\), \(|y_w|=4/U\); and the volume element is \(\frac12U\,dU\,dz\) in II--III; the collars are Lipschitz (Lemma~\ref{lem:cu57C}). (\(y\) is \emph{not} globally Lipschitz off \(\Gamma\): in I the sum \(|y_u|+|y_w|\) is \((U^{-1}+V^{-1})/(1+\ln(V/U))^2\), and \(|dy|\le C/U\) in II--III; it is locally Lipschitz on \(\bar{\mathcal R}\setminus\Gamma\).) The traces of adjacent pieces agree on every interface except \(\Gamma\) (Lemma~\ref{lem:cu57S}, reflections, Lemma~\ref{lem:cu57C}), and the vertices are \(\mathcal H^1\)-null, so by the gluing formula for BV functions on Lipschitz pieces~\cite[Thm.~3.84]{AFP00}, \(Dy=\nabla y\,dt\,dx+[y]\,\nu\,\mathcal H^1\llcorner\Gamma\) with \(\nabla y\in L^1\). Likewise \(s\) is continuous across all interfaces, including \(\Gamma\) (where \(s=0\)), and \(W^{1,p}\) on each piece (Step 3), hence \(W^{1,p}\) on the cylinder with no jump part.

\emph{Step 1: the current.} Let \(J_0=(D_xy,-D_ty)\) (components \((J^t,J^x)\)), a finite measure by Step 0. For \(\phi\in C^\infty_c(\mathcal R^\circ)\), \(\int d\phi(dJ_0)=\int(\phi_tD_xy-\phi_xD_ty)=0\) (commuting derivatives in \(\mathcal D'\); the term \(6\,dx\) contributes \(\int6\phi_t=0\)): \(J_0\) is divergence-free in \(\mathcal R^\circ\). Its absolutely continuous part is \(j_0=(y_x,-y_t)\); by \(s_ty_t=s_xy_x\) it is parallel to \((ds)^\sharp=(s_t,-s_x)\), it is future timelike (\(y_x>|y_t|\), from \(y_u>0>y_w\) in the sectors and from Lemma~\ref{lem:cu57C}), and \[j_0=\rho_0A(ds),\qquad \rho_0:=ds(j_0)=s_ty_x-s_xy_t=4s_wy_u>0 .\] \emph{Step 2: densities.} In the sectors \(\rho_0=4f'(\theta)(-\theta_w)y_u\).
\begin{itemize}
\item Sector I: \(\rho_0=4f'(UV)/\ell'^2\). For \(f_1\), \(f_1'(r)=(3+\ln\frac1r)(1+\ln\frac1r)\) and with \(\ell=\ln(1/(UV))\ge\ln(1/U)\ge\ell'-1\), \(\rho_0=4(3+\ell)(1+\ell)/\ell'^2\in[4,4(3+\ell)(1+\ell)]\). For \(f_2\), \(\rho_0=8UV/\ell'^2\in(0,8]\).
\item Sector II: \(\rho_0=8Bf'(\theta)\,(1+zh')/((1+4z^2)\,U(L+h)^2)\), with \(B\in[1,e^{\pi/4}]\) and \(zh'=2zh^2\). Since \((L+h)^2\le(1+L)^2h^2\) (\(h\ge1\)) and \((1+2zh^2)/h^2=(1-2z)^2+2z\ge\frac12\) on \([0,\frac12)\), we get \(\frac{1+zh'}{(L+h)^2}\ge\frac{1}{2(1+L)^2}\); and \((1+2zh^2)\le2h^2\le2(L+h)^2\) gives \(\frac{1+zh'}{(L+h)^2}\le2\). For \(f_1\), \(f_1'(\theta)\asymp(1+L)^2\) (because \(\ln\frac1\theta\in[\max(L-\frac\pi4,\ln\frac1{0.78}),L]\) and \(L\ge\ln2\)), hence \(c/U\le\rho_0\le C(1+L)^2/U\). For \(f_2\), \(f_2'(\theta)=2UB\), hence \(0<\rho_0\le C\).
\item Sector III: \(\rho_0=16c_*f'(\theta)\sqrt{z/2}\,/U\) with \(z\in[\frac12,1]\): for \(f_1\), \(c(1+L)^2/U\le\rho_0\le C(1+L)^2/U\); for \(f_2\), \(\rho_0=32e^{\pi/2}z\in[16e^{\pi/2},32e^{\pi/2}]\).
\item Collar: \(\rho_0\in[c_1,C_1]\) (Lemma~\ref{lem:cu57C}).
\end{itemize}

In II--III the volume is \(dt\,dx=\frac12U\,dU\,dz\) and in I it is \(\frac12dU\,dV\). Hence, for \(f_1\): \(\rho_0\ge c>0\) everywhere, and \(\rho_0\in L^p\) exactly for \(p<2\) (the lower bound \(c/U\) in II already fails for \(p=2\)). For \(f_2\): \(0<\rho_0\le C\).

\emph{Step 3: regularity of \(s\).} \(|d\theta|\) is bounded in every sector (from the formulas of Lemma~\ref{lem:cu57S}) and \(|ds|\le f'(\theta)|d\theta|\). For \(f_1\), \(f_1'(\theta)\le C(1+\ln\frac1\theta)^2\) with \(\theta\ge cUV\), so \(|ds|\in L^r\) for all \(r<\infty\) (not \(r=\infty\)); \(s\) is continuous (\(\theta\) is, and \(\theta\to0\) on \(\Gamma\)). For \(f_2\), \(|ds|\le2\theta|d\theta|\) is bounded: \(s\) is Lipschitz. In both cases \(q(ds)=4s_us_w=4f'(\theta)^2\theta_u\theta_w\) with \(\theta_u\theta_w=UV\) (I), \(\ge c\) (II), \(=c_*^2/2\) (III), while on the collar \(q(ds)=H(H+2rH')\in[c,C]\) (Lemma~\ref{lem:cu57C}), so \(|\ln q(ds)|\le C(1+\ln\frac1U+\ln\frac1V)\), which is integrable against \(\rho_0\) (in II--III: \(\int(1+L)^3U^{-1}\,U\,dU<\infty\)). Thus \(\int F(ds)\,\rho_0<\infty\) and \(\rho_0|\ln\rho_0|\in L^1\).

\emph{Step 4: normalization.} Put \(\tau=(s+M)/(2M)\), \(J=J_0/6\), \(\rho=\rho_0/(12M)\). Then \(\tau=0\) on the bottom face, \(1\) on the top face, \(\tau=\frac12\) on \(\Gamma\), \(A(d\tau)=2M\,A(ds)\), so \(J^{\mathrm{ac}}=\rho A(d\tau)\). \emph{Boundary terms.} For \(\phi\) smooth, \(\phi_t\,D_xy-\phi_x\,D_ty=D_x(y\phi_t)-D_t(y\phi_x)\). By a partition of unity on the circle we may take \(\phi\) supported over an arc, on which a branch of \(y\) is fixed; \(D_xy\) and \(D_ty\) do not depend on the branch. Then integration over \(\mathcal R\) leaves only the terms \(-\int y\,\phi_x\,dx\) on the top face and \(+\int y\,\phi_x\,dx\) on the bottom face, where the trace of \(y\) is Lipschitz (Lemma~\ref{lem:cu57C}). Integrating by parts along the faces, \(\int d\phi(dJ)=\int\phi\,d\pi_+-\int\phi\,d\pi_-\), where \(\pi_\pm=\frac16y'\,dx\) and \(y'\) is the derivative of the trace of \(y\) along the face. It is positive and \(y\) grows by \(6\) over a period, so \(\pi_\pm\) are probabilities.

\emph{Step 5: defect and mass.} By Step 0 the singular part of \(J_0\) is its jump part on \(\Gamma\). The traces of \(y\) on \(\Gamma\) are (from Lemma~\ref{lem:cu57S} and the reflections): on \(\gamma_-\) (\(u=0\)), \(-2\) below and \(-1\) above; on \(\gamma_+\) (\(w=0\)), \(2\) below and \(1\) above. With the unit normal \(\nu\) pointing upward, the jump part of \(J_0\) is \([y](\nu_x,-\nu_t)\mathcal H^1\llcorner\Gamma\); for \(\gamma_-\), \(\nu=(1,1)/\sqrt2\), \([y]=1\), giving \((1,-1)/\sqrt2\,\mathcal H^1=\llbracket\gamma_-\rrbracket\); for \(\gamma_+\), \(\nu=(1,-1)/\sqrt2\), \([y]=-1\), giving \((1,1)/\sqrt2\,\mathcal H^1=\llbracket\gamma_+\rrbracket\). So \(S_0=\llbracket\gamma_-\rrbracket+\llbracket\gamma_+\rrbracket\), both future null, and \(J=A(d\tau)\mu+\frac16\llbracket\gamma_-\rrbracket+\frac16\llbracket\gamma_+\rrbracket=J_{1/6}\). With \(\langle\operatorname{div}j,\varphi\rangle=-\int d\varphi(j)\), \(\operatorname{div}\llbracket\gamma_\pm\rrbracket=\delta_P-\delta_Q\), so \(\operatorname{div}(\rho A(d\tau))=-\operatorname{div}S=\frac13(\delta_Q-\delta_P)\) in \(\mathcal D'(\mathcal R^\circ)\). To recover the total mass we would like to test the boundary identity with \(\tau\); we first flatten \(\tau\) near its middle level, which gives a Lipschitz test function whose differential vanishes near the whole defect. The mass of \(\mu\) is \(1\): \(\mu(\mathcal R)=\int d\tau(\rho A(d\tau))\,d\mathrm{vol}\), and testing the boundary identity with \(\tau_\epsilon=\frac12+\operatorname{sgn}(\tau-\frac12)(|\tau-\frac12|-\epsilon)_+\), which is Lipschitz, equal to \(\frac12\) on a neighborhood of \(\Gamma\) (so \(S\) does not see it) and to \(\epsilon\), \(1-\epsilon\) on the faces: approximating \(\tau_\epsilon\) by mollifications of small radius (still equal to \(\frac12\) near \(\Gamma\), after extending \(\tau_\epsilon\) constantly beyond the faces), and using that \(j\) is locally bounded on \(\bar{\mathcal R}\setminus\Gamma\) (dominated convergence), \(\int_{\{|\tau-\frac12|>\epsilon\}}d\tau(J^{\mathrm{ac}})=1-2\epsilon\), and monotone convergence gives \(\int d\tau(J^{\mathrm{ac}})=1\).

\emph{Step 6: optimality and uniqueness.} \(\tau\) is continuous with \(d\tau\) future timelike a.e.; extended constantly beyond the faces (traces \(0\) and \(1\)), its mollifications on the flat cylinder have gradients in the closed future cone (a convex cone) and converge locally uniformly, so \(\tau\) is non-decreasing along causal curves: \(\tau\in\mathcal M_D\). \(J\in\mathscr J\) (Step 4, polar future causal) and \(b_J=A(\nabla\tau)\) \(\mu\)-a.e., since \(S\perp\mu\). By Theorem~\ref{thm:cuD}(iv), \(\tau\) is a maximizer; as \(\rho>0\) a.e. (so \(\mu\) and the volume are equivalent), it is the maximizer \(\tau^*\) (Theorem~\ref{thm:Exist}, Corollary~\ref{cor:cu6-2}). The regularity claims of the theorem are Step 3 (\(D^s\tau^*=0\) because \(\tau^*\in W^{1,1}\)).

\emph{Step 7: trajectories (\(D=2\)).} We use here Proposition~\ref{prop:cu57K} below, whose proof uses only Steps 0--6. Along a causal curve \(t-d(x(t))\) is non-decreasing, so every arc meets \(\Gamma\) in a closed (possibly degenerate) interval, with first and last contact points \(E\preceq F\). For every optimal current, \(J\llcorner\{t<d(x)\}=A\mu\llcorner\{t<d(x)\}\) (the defect lives on \(\Gamma\), Proposition~\ref{prop:cu57K}), and it equals \(\int\llbracket\gamma|_{[0,r_E]}\rrbracket\,d\Pi\) without cancellation, by the monotonicity of \(t-d(x(t))\). Its boundary on \(\Gamma\) is therefore the law of \(E\). Orient \(\Gamma\) by \(x\) increasing; the flux of \(j_0\) leaving the lower region through \(\Gamma\) is the distributional \(x\)-derivative of the lower trace \(y^-\) of \(y\): as in Step 4, for \(\phi\) supported over an arc, integration over \(\{t<d(x)\}\) leaves on \(\Gamma\) the term \(-\int y^-(x)\,\frac d{dx}\phi(d(x),x)\,dx\). For the flux entering the upper region it is the derivative of the upper trace. Over one period the lower trace \(y^-\) equals \(-2\) on \(\gamma_-\), \(2\) on \(\gamma_+\), \(4\) on the next translate of \(\gamma_-\) (period \(6\)): it is constant on the open segments and jumps by \(4\) at \(P\) and by \(2\) at \(Q\). So \(\mathrm{Law}(E)=(4\delta_P+2\delta_Q)/6\). The upper trace equals \(-1\), \(1\), \(5\): jumps \(2\) at \(P\) and \(4\) at \(Q\), so \(\mathrm{Law}(F)=(2\delta_P+4\delta_Q)/6\). Since \(F=P\) forces \(E=P\), \(\Pi(E=P,F=Q)=\frac46-\frac26=\frac13\), for every optimal current and every decomposition. For \(J_c\) the defect \(c\llbracket\gamma_-\rrbracket+(\frac13-c)\llbracket\gamma_+\rrbracket\) is the only part of \(J_c\) on \(\Gamma\); an arc with \(E=P\), \(F=Q\) runs along a whole generator, of time length \(\frac12\), and the time-mass of the defect on \(\gamma_-\), resp. \(\gamma_+\), is \(c/2\), resp. \((\frac13-c)/2\); so these arcs follow \(\gamma_-\) with mass \(c\) and \(\gamma_+\) with mass \(\frac13-c\). Along such an arc \(\tau^*=\frac12\) between \(E\) and \(F\), and only there, since \(\{\tau^*=\frac12\}=\Gamma\). So \(X_\gamma(\frac12)=P\) and \(X_\gamma(\frac12+)=Q\) (Proposition~\ref{prop:cu5-3}(b)): this is the jump of the trajectory parametrized by \(\tau^*\) stated in Proposition~\ref{prop:cu57X}(b). For \(D\ge3\) only the defect and the divergence are lifted (Step 8); the trajectory statements are for \(D=2\).

\emph{Step 8: products.} For \(D\ge3\), take \(\rho\otimes1\), \(\tau\otimes1\) and \(J\otimes\mathrm{vol}_{\mathbb T^{D-2}}\) on \(\mathcal R\times\mathbb T^{D-2}\) (torus of volume one). The projection to \(\mathcal R\) of a causal curve is causal, so \(\tau\otimes1\in\mathcal M_D\); by Fubini on test functions, \(D(\tau\otimes1)=(D\tau\otimes\mathrm{vol},0)\) and the boundary measures are \(\pi_\pm\otimes\mathrm{vol}\). \(\nabla\tau\) has no torus component, so \(A\) and \(b_J\) are the lifted ones and Theorem~\ref{thm:cuD}(iv) applies again; the defect is \(S\otimes\mathrm{vol}\), carried by two null strips of dimension \(D-1\).
\end{proof}

\begin{proposition}[All optimal currents]\label{prop:cu57K} For \(D=2\), the optimal currents of Theorem~\ref{thm:cu5-7} are exactly \(J_c=A(d\tau^*)\mu+c\llbracket\gamma_-\rrbracket+(\frac13-c)\llbracket\gamma_+\rrbracket\), \(0\le c\le\frac13\).
\end{proposition}

\begin{proof} Each \(J_c\) is optimal: \(J_c-J_{1/6}=(c-\frac16)(\llbracket\gamma_-\rrbracket-\llbracket\gamma_+\rrbracket)\) has no boundary (both segments go from \(P\) to \(Q\)) and is singular to \(\mu\), so \(J_c\) has the same boundary measures as \(J_{1/6}\) and \(b_{J_c}=A(d\tau^*)\) \(\mu\)-a.e.; and its defect \(S_c=c\llbracket\gamma_-\rrbracket+(\frac13-c)\llbracket\gamma_+\rrbracket\) is future causal because both coefficients are \(\ge0\) (the difference itself is not future when \(c\ne\frac16\)). Hence \(J_c\in\mathscr J\) is optimal. Conversely let \(J'\) be optimal, \(S'=J'-A\mu\). By Theorem~\ref{thm:cuR}(a), \(S'\) is a finite future causal measure with \(|S'|(G)=0\). By Proposition~\ref{prop:cu5-4}, \(|S'|(W)=0\) on the open set \(W=\mathcal R^\circ\setminus\Gamma\): there \(\tau^*\) is locally Lipschitz with \(\nabla\tau^*\) in a compact subset of the open cone on each compact of \(W\): on such a compact \(\theta\ge c>0\), \(|d\theta|\le C\) and \(q(ds)=4f'(\theta)^2\theta_u\theta_w\ge c'\) (Lemma~\ref{lem:cu57S}, Lemma~\ref{lem:cu57C}), on both sides of the sector lines and of \(x\in\frac12\mathbb Z\), where \(ds\) may be discontinuous. So \(S'\) is carried by \(\Gamma\). \(|S'|(\partial\mathcal R)=0\) (as in the proof of Proposition~\ref{prop:cu5-2}). By Proposition~\ref{prop:cu5-3}(a), \(J'\) is divergence-free in \(\mathcal R^\circ\), so \(\operatorname{div}S'=-\operatorname{div}(A\mu)=\frac13(\delta_P-\delta_Q)\) there. \emph{On the open segments.} Near an interior point of \(\gamma_\pm\) use affine coordinates \((a,n)\) with \(\gamma_\pm=\{n=0\}\), \(a=t\) (future-oriented) and write \(S'=(S^a,S^n)\), measures on \(\{n=0\}\). Testing with \(\phi=\chi(a)n\psi(n)\), \(\psi=1\) near \(0\), gives \(\int\chi\,dS^n=0\), so \(S^n=0\); testing with \(\phi=\chi(a)\psi(n)\) gives \(\int\chi'\,dS^a=0\), so \(S^a=\theta_\pm\,da\) with \(\theta_\pm\) constant on the segment, and \(\theta_\pm\ge0\) since the polar is future causal. \emph{No atoms at \(P,Q\).} Suppose \(S'(\{P\})=v\). For \(\psi\in C^\infty_c(B_1)\) with \(\psi(0)=0\) put \(\phi_\epsilon(y)=\epsilon\psi((y-P)/\epsilon)\). Each segment issuing from \(P\) contributes \(\theta_\pm[\phi_\epsilon(\text{exit})-\phi_\epsilon(P)]=0\), so \(\int d\phi_\epsilon(dS')=d\psi(0)(v)\), while \(\langle\operatorname{div}S',\phi_\epsilon\rangle=\frac13\phi_\epsilon(P)=0\). Hence \(d\psi(0)(v)=0\) for all such \(\psi\), and \(v=0\); the same at \(Q\). \emph{Conclusion.} \(S'=\theta_-\llbracket\gamma_-\rrbracket+\theta_+\llbracket\gamma_+\rrbracket\), \(\operatorname{div}S'=(\theta_-+\theta_+)(\delta_P-\delta_Q)\), hence \(\theta_-+\theta_+=\frac13\).
\end{proof}

\subsection{Jumps without defect}

\begin{theorem}[A jump without defect]\label{thm:cuJump} Let \(\mathcal R=[0,1]\times(\mathbb R/L\mathbb Z)\) with \(g=dt^2-dx^2\), \(L\ge8\), and \(\Gamma=\{x=t,\ 0\le t\le1\}\), a null segment from face to face. For every \(c\in(0,\frac12)\) there is a probability density \(\rho\in C^\infty(\bar{\mathcal R})\), which vanishes exactly on \(\Gamma\), together with all its derivatives, such that:
\begin{enumerate}
\item[1.] \(\tau^*\) is smooth on \(\bar{\mathcal R}\setminus\Gamma\), with \(d\tau^*\) future timelike there;
\item[2.] \(\tau^*\) jumps across \(\Gamma\): at every interior point of \(\Gamma\) its limits are \(c\) from the past side and \(1-c\) from the future side, so \(D^s\tau^*=D^j\tau^*=(1-2c)\,\nu\,\mathcal H^1\llcorner\Gamma\ne0\) with \(\nu\) null, \(D^c\tau^*=0\), and \(\tau^*\notin W^{1,1}\);
\item[3.] the optimal current is unique, equal to \(\rho A(d\tau^*)\,d\mathrm{vol}\): \(S=0\), and \(\operatorname{div}(\rho A(d\tau^*))=0\) in \(\mathcal D'(\mathcal R^\circ)\).
\end{enumerate}
\end{theorem}

For \(D\ge3\) the product with a flat torus \(\mathbb T^{D-2}\) of volume one has the same properties, with a jump across a null strip of dimension \(D-1\).

So with an upper bound only, the two failures, a defect and a jump, are independent: Theorem~\ref{thm:cu5-7} (second density) has a defect and no jump, Theorem~\ref{thm:cuJump} a jump and no defect. Neither contradicts Lemma~\ref{lem:Snull} or Theorem~\ref{thm:bvW}, which need a lower bound near the jump.

\emph{Idea.} Make \(\tau^*\) jump across a light ray by a profile whose gradient lines run alongside the ray without ever reaching it; then put all the mass of the density on these lines, with weights that vanish on the lines that come close to the ray. The current is then the flow of these lines, divergence-free with no singular part, and calibration (Theorem~\ref{thm:cuD}(iv)) does the rest.

\begin{proof} Write \(r=x-t\), \(v=t+x\), \(u=t-x=-r\) near \(\Gamma\) (so \(v=2t+r\)). \(u\) and \(v\) increase along future causal curves, \(dW\) is future timelike if and only if \(W_u>0\) and \(W_v>0\), and \(r\) is non-increasing along future causal curves. The future side of \(\Gamma\) is \(\{r<0\}\).

\emph{Step 1: the profile on the past side.} We want \(rv\) to stay constant along a flow line that approaches the ray, so we choose a profile that depends on \(r/v\). The correction with \(\beta\) enforces the value on the top face and vanishes for \(v\le2\). Let \(\beta(z)=e^{1-1/z}\) for \(z>0\), \(\beta=0\) for \(z\le0\) (smooth, non-decreasing, \(\beta(1)=1\), \(\sup_{(0,1]}\beta'=4/e\)), and for \(0<r\le1\), \(0\le t\le1\), \[P=c\Big(1-\frac rv\Big)=\frac{2ct}{2t+r},\qquad z=\frac{v-2}r=1-\frac{2(1-t)}r,\qquad W_+=P+(1-P)\beta(z).\] Then \(W_+=0\) on \(t=0\) (\(P=0\), \(z<0\)) and \(W_+=1\) on \(t=1\) (\(z=1\)). With \(P_u=c/v\), \(P_v=cr/v^2\), \(z_u=z/r\), \(z_v=1/r\): \[W_{+,u}=P_u(1-\beta)+(1-P)\beta'(z)\tfrac zr,\qquad W_{+,v}=P_v(1-\beta)+(1-P)\beta'(z)\tfrac1r .\] Both are \(>0\): for \(t<1\), \(\beta<1\) and the first terms are positive; at \(t=1\), \(\beta'(1)=1\) and both equal \((1-P)/r>0\). Where \(r<2(1-t)\), \(z<0\) and \(W_+=P\); hence \(W_+\to c\) as \(r\downarrow0\), locally uniformly in \(t\in(0,1)\) (at the corners the limit depends on the path: e.g.~\(W_+=2c/3\) on \(r=t\downarrow0\), and \(W_+\) goes from \(c\) to \(1\) in \(r\ge2(1-t)\) near \((1,1)\)).

\emph{Step 2: the ring \(\frac12\le r\le1\).} Let \(\psi(t)=(e^{Kt}-1)/(e^K-1)\), \(\eta(r)\) smooth non-increasing, \(1\) on \(r\le\frac12\), \(0\) on \(r\ge1\), and \(W=\eta W_++(1-\eta)\psi\) for \(0<r\le1\), \(W=\psi\) for \(r\ge1\). We claim \(\psi\le W_+\) on the ring for \(K\ge12\ln\max(3/c,2)\). Indeed \(W_+\ge P\ge\frac{2c}3t\) and \(1-W_+\le1-\beta(z)\le\frac4e(1-z)\le\frac{16}e(1-t)\le6(1-t)\) there. By convexity, \(\psi(t)\le\psi(\frac{11}{12})\frac{t}{11/12}\le\frac{12}{11}e^{-K/12}t\le\frac{2c}3t\) on \([0,\frac{11}{12}]\); and \(1-\psi\) is concave and vanishes at \(1\), so on \([\frac{11}{12},1]\), \(1-\psi(t)\ge12(1-\psi(\frac{11}{12}))(1-t)\ge6(1-t)\). Then \[W_u=\eta W_{+,u}+\tfrac12(1-\eta)\psi'+(-\eta'(r))(W_+-\psi)>0,\qquad W_v=\eta W_{+,v}+\tfrac12(1-\eta)\psi'>0,\] and \(W=0\), \(1\) on the faces. (\(\eta\) depends on \(r\) only and \(r_v=0\), so \(W_v\) has no \(\eta'\) term; in \(W_u\) the term \(-\eta'(r)(W_+-\psi)\ge0\) comes from \(r_u=-1\).)

\emph{Step 3: the future side.} With \(\sigma(t,x)=(1-t,1-x)\) (so \(r\circ\sigma=-r\); \(\sigma\) reverses the time orientation and fixes \(\Gamma\)), put \(W=1-W\circ\sigma\) on \(-1\le r<0\), and \(W=\tilde\psi(t):=1-\psi(1-t)\) for \(r\le-1\). \(W\) is smooth with future timelike differential there, \(0\) and \(1\) on the faces, and \(W\to1-c\) as \(r\uparrow0\).

\emph{Step 4: closing the circle.} On the cover, the region far from \(\Gamma\) is \(1\le r\le L-1\), with \(W=\psi(t)\) near \(r=1\) and \(W=\tilde\psi(t)\) near \(r=L-1\) (the lift of \(r\le-1\)). Both \(\psi\) and \(\tilde\psi\) are smooth increasing bijections of \([0,1]\) with positive derivative, so their inverses are smooth. Let \(\vartheta(x)\) be smooth, \(1\) for \(x\le2\), \(0\) for \(x\ge L-1\), non-increasing, with \(\|\vartheta'\|_\infty<1\) (possible since \(L-3\ge5>1\)); in particular \(0\le\vartheta\le1\). Extend \(\vartheta\) by these constants and define \(W\) there implicitly by \[T(W(t,x),x)=t,\qquad T(h,x)=\vartheta(x)\psi^{-1}(h)+(1-\vartheta(x))\tilde\psi^{-1}(h).\] Since \(T_h>0\), \(T(0,x)=0\), \(T(1,x)=1\), \(W\) is smooth with values in \([0,1]\), \(0\) and \(1\) on the faces, \(W=\psi\) for \(x\le2\) (hence for \(r\in[1,2-t]\)) and \(W=\tilde\psi\) for \(x\ge L-1\). Moreover \(W_t=1/T_h>0\) and \(|W_x|=|T_x|/T_h=|\vartheta'|\,|\psi^{-1}-\tilde\psi^{-1}|/T_h<W_t\), because \(|\psi^{-1}-\tilde\psi^{-1}|\le1\). So \(dW\) is future timelike there, for every \(c\) and every \(L\ge8\); \(K=K(c)\) enters only through \(\psi\). On the open segment \(\Gamma\) put \(W=\frac12\) (any fixed value in \([c,1-c]\) would do), and let \(W=0\) and \(W=1\) at its endpoints on the two faces.

\emph{Step 5: \(W\in\mathcal M_D\).} Off \(\Gamma\), \(W\) is smooth with future timelike differential, hence non-decreasing along causal curves that avoid \(\Gamma\). Lift to the cover so that \(r=0\) at a contact point; the variation of \(r\) along a causal curve in \([0,1]\times\mathbb R\) is at most \(2<L\), so the curve meets only this lift of \(\Gamma\), and \(r\) is non-increasing along it: it is first in \(\{r>0\}\), then on \(\Gamma\) (a closed interval of times, possibly empty), then in \(\{r<0\}\). Before, \(W\le c\) (non-decreasing, with limit \(c\) at an interior first contact point by Step 1; at the corners the face values \(0\), \(1\) give monotonicity without path-independent one-sided limits); on \(\Gamma\), \(W=\frac12\); after, \(W\ge1-c\). So \(W\) is non-decreasing along every causal curve.

\emph{Step 6: the flow lines avoid \(\Gamma\).} Let \(X(t,y)\) solve \(\partial_tX=-W_x/W_t\), \(X(0,y)=y\), \(y\ne0\). Off \(\Gamma\) the field is smooth, with \(|\partial_tX|<1\); in null coordinates \(du/dt=2W_v/W_t>0\) and \(dv/dt=2W_u/W_t>0\). So the solution exists up to \(t=1\) unless it leaves every compact of \(\bar{\mathcal R}\setminus\Gamma\) at some \(t_*\le1\); since \(X\) is \(1\)-Lipschitz in \(t\), it then has a limit on \(\Gamma\). We exclude this. \emph{Past side, forward.} Suppose a line starting at \(r(0)=y>0\) tends to \(\Gamma\) as \(t\uparrow t_*\) (\(t_*>0\)). Then \(r\to0\) and \(v=2t+r\to2t_*\le2\); as \(v\) is strictly increasing, \(v<2t_*\le2\) before \(t_*\), so on a terminal interval \(0<r<\frac12\) and \(v<2\), i.e.~\(z<0\) and \(W=P\) (Step 1). There \(du/dv=W_v/W_u=r/v\), i.e.~\(\frac d{dv}(rv)=0\): \(rv\) is a positive constant on that interval, while \(rv\to0\cdot2t_*=0\). Contradiction. \emph{Future side, forward.} \(r\) is non-increasing along future causal curves, so a line with \(r(0)<0\) keeps \(r\le r(0)<0\). \emph{Backward lines} (needed for surjectivity). On the past side \(r\) increases backwards. On \(-\frac12\le r<0\), since \(W=1-W\circ\sigma\), the backward lines are the \(\sigma\)-images of forward lines of the past side, which avoid \(\Gamma\) by the first case; for \(r\le-\frac12\), \(r\) cannot reach \(0\) before passing through \(-\frac12\). Hence \(\Phi(t,y)=(t,X(t,y))\) is a diffeomorphism from \([0,1]\times((\mathbb R/L\mathbb Z)\setminus\{0\})\) onto \(\bar{\mathcal R}\setminus\Gamma\) (smooth dependence and uniqueness for the ODE), with Jacobian \(J_y=\partial_yX=\exp\int_0^t\partial_x(-W_x/W_t)(s,X(s,y))\,ds>0\), and for every compact \(K\subset(\mathbb R/L\mathbb Z)\setminus\{0\}\) the set \(\Phi([0,1]\times K)\) is compact and disjoint from \(\Gamma\).

\emph{Step 7: the density and the current.} Let \(H_y(t)=W(t,X(t,y))\), so \(H_y'=q(dW)/W_t>0\), \(H_y(0)=0\), \(H_y(1)=1\). For \(a\in C^\infty_c((\mathbb R/L\mathbb Z)\setminus\{0\})\), \(a\ge0\), put \(\rho_a=(aH_y'/J_y)\circ\Phi^{-1}\) and \(j_a=\Phi_\#(a(y)(1,\partial_tX)\,dt\,dy)\), whose density is \((a/J_y)(1,\partial_tX)\circ\Phi^{-1}\). Since \((1,\partial_tX)=(W_t,-W_x)/W_t=(q(dW)/W_t)A(dW)\), we get \(j_a=\rho_aA(dW)\), and by Fubini along the lines \[\int d\phi(dj_a)=\int a(y)\big[\phi(1,X(1,y))-\phi(0,y)\big]dy,\qquad\int\rho_a=\int a .\] Take a countable, locally finite smooth partition of unity \((\chi_n)\) of \((\mathbb R/L\mathbb Z)\setminus\{0\}\) subordinate to a cover by relatively compact open subsets of \((\mathbb R/L\mathbb Z)\setminus\{0\}\), so that each \(\chi_n\in C^\infty_c((\mathbb R/L\mathbb Z)\setminus\{0\})\), and extend each \(\rho_{\chi_n}\), \(j_{\chi_n}\) by zero near \(\Gamma\); \(\varepsilon_n=2^{-n}/(1+\|\rho_{\chi_n}\|_{C^n(\bar{\mathcal R})})\), and \(\rho=Z^{-1}\sum\varepsilon_n\rho_{\chi_n}\), \(j=Z^{-1}\sum\varepsilon_nj_{\chi_n}\), \(Z=\sum\varepsilon_n\int\chi_n\). Each \(\rho_{\chi_n}\) vanishes near \(\Gamma\), the series converges in every \(C^k(\bar{\mathcal R})\), so \(\rho\in C^\infty(\bar{\mathcal R})\) vanishes on \(\Gamma\) with all its derivatives, and \(\rho>0\) off \(\Gamma\). \(j=\rho A(dW)\) converges in total variation (\(\|j_{\chi_n}\|_{\mathrm{TV}}\le\sqrt2\int\chi_n\)), and \(J=j\,dt\,dx\in\mathscr J\) with \(\pi_-=a\,dy\) on \(\Sigma_0\), \(\pi_+=X(1,\cdot)_\#(a\,dy)\) on \(\Sigma_1\), \(a=Z^{-1}\sum\varepsilon_n\chi_n\).

\emph{Step 8: calibration.} \(\mu=\rho\,dt\,dx\) is a probability with \(\rho|\ln\rho|\in L^1\), \(\nabla W\in\mathcal C\) off \(\Gamma\), and \(J\ll\mu\) with \(b_J=A(\nabla W)\) \(\mu\)-a.e. By Theorem~\ref{thm:cuD}(iv), \(W\) is a maximizer; \(\rho>0\) a.e., so \(\tau^*=W\) (Theorem~\ref{thm:Exist}, Corollary~\ref{cor:cu6-2}). Since \(A\mu=J\in\mathscr J\), Proposition~\ref{prop:cu5-2} gives \(S=0\) for every optimal current, hence \(J=A\mu\) is the only one, and the weak equation holds. \(\tau^*\) is BV (Lemma~\ref{lem:BV}); off \(\Gamma\), \(D\tau^*=\nabla\tau^*\,dt\,dx\) with \(\nabla\tau^*\in L^1\) (\(|\nabla P|\lesssim1/v\) near \((0,0)\) and \(|\nabla W_+|\le C(1+\beta'(z)/r)\) near \((1,1)\), where \(\beta'(z)\ne0\) only on a band of time width \(r/2\) and \(\beta'\le4/e\)); on \(\Gamma\) (\(\sigma\)-finite for \(\mathcal H^1\), so not charged by \(D^c\),~\cite[Proposition~3.92(c)]{AFP00}) the jump is \(D^jW=(1-2c)\,\nu\,\mathcal H^1\llcorner\Gamma\) with the future-oriented normal \(\nu=(dt-dx)/\sqrt2\), a null covector. For \(D\ge3\) argue as in Step 8 of the proof of Theorem~\ref{thm:cu5-7}: the jump part is \(D^jW\otimes\mathrm{vol}\), and the lifted current is \(A\mu\), so Proposition~\ref{prop:cu5-2} in dimension \(D\) gives again \(S=0\) and the uniqueness of the optimal current.
\end{proof}

\paragraph{A jump under a lower bound.} An upper bound on $\rho$ does not exclude a jump. Neither does a lower bound, even if $\rho$ is also bounded above on every compact subset of the interior.

\begin{theorem}[A jump without an upper bound]\label{thm:cuJumpLow}
Let $\mathcal R$, $L\ge8$, $\Gamma$ and $c\in(0,\frac12)$ be as in Theorem~\ref{thm:cuJump}. There is a probability density $\rho\in C^\infty(\bar{\mathcal R}\setminus\Gamma)$ with
\[
\begin{gathered}
\rho\ge m>0,\qquad \rho\in L^p\iff p<\tfrac85\ \ (1\le p\le\infty),\\
\rho\ \text{bounded on every compact subset of }\mathcal R^\circ ,
\end{gathered}
\]
for which conclusions 1--3 of Theorem~\ref{thm:cuJump} hold: $\tau^*$ is smooth with timelike differential off $\Gamma$, it jumps from $c$ to $1-c$ across $\Gamma$ (so the jump part $D^j\tau^*$ is not zero, and at every interior point of $\Gamma$ the lower and upper envelopes of $\tau^*$ are $c$ and $1-c$), and $\rho A(d\tau^*)\,d\mathrm{vol}$ is the only optimal current, so that $S=0$. Moreover there is $\kappa>0$ such that, near each interior point of $\Gamma$,
\begin{equation}\label{eq:jlrho}
\begin{aligned}
\rho&=\kappa\,(t+x)^{-1/2}&&\text{on the past side of }\Gamma,\\
\rho&=\kappa\,(2-t-x)^{-1/2}&&\text{on the future side of }\Gamma .
\end{aligned}
\end{equation}
On the null set $\Gamma$ we put $\rho=\kappa$. In particular $\rho$ is continuous and positive at the midpoint $(\frac12,\frac12)$ of $\Gamma$, where $\tau^*$ jumps. The product with a flat torus $\mathbb T^{D-2}$ of volume one gives the same for every $D\ge3$.
\end{theorem}

So regularity under two density bounds is not a local matter. By Corollary~\ref{cor:cuLloc}, two bounds on each compact subset of $\mathcal R^\circ$ give $S=0$; they give neither $\tau^*\in W^{1,1}$ nor continuity, not even at a point where the contrast of $\rho$ on small balls tends to $1$. Hence the global bounds in Theorem~\ref{thm:bvW}, and those in Theorems~\ref{thm:thr}(a) and~\ref{thm:thrK} below, cannot be replaced by bounds near the point considered. In the example $\rho$ is unbounded only at the two ends of $\Gamma$. This is consistent with Theorem~\ref{thm:bvsOne}: here $\int e^{b\sqrt\rho}=\infty$ for every $b>0$.

\emph{Idea.} We keep the construction of Theorem~\ref{thm:cuJump} and make the profile steeper at the ray: $\tau^*=c\,(1-(r/v)^{1/4})$ instead of $c\,(1-r/v)$. Up to $v=2$ the trajectories are still the hyperbolas $rv=y^2$, and the density generated by a unit weight on the labels is $c/(2\sqrt{yv})$. The weight $\sqrt y$ cancels the singularity in $y$, while the component of the current normal to the ray still tends to zero at its interior points. What remains is to follow the trajectories into the corner $(1,1)$, where the levels must rise from $c$ to $1$.

\begin{proof}
We use the notation $r=x-t$, $v=t+x$, $u=-r$, $\beta$, $z=(v-2)/r$, $\sigma$, $\Phi(t,y)=(t,X(t,y))$ of the proof of Theorem~\ref{thm:cuJump}, and put $\xi=r/v\in(0,1]$. Constants $C$, $c_1>0$ depend only on $c$, not on the weight $w$ of Step 2.

\emph{Step 1: the function $W$.} In Step 1 there, replace $P$ by
\[
P=c\,(1-\xi^{1/4}),\qquad P_u=\frac{c\,\xi^{1/4}}{4r}>0,\qquad P_v=\frac{c\,\xi^{1/4}}{4v}>0,
\]
and keep $W_+=P+(1-P)\beta(z)$. Again $P=0$ on $t=0$, $W_+=1$ on $t=1$, both null derivatives of $W_+$ are positive, and $W_+\to c$ as $r\downarrow0$, locally uniformly in $t\in(0,1)$. In Step 2 the only change is the lower bound of $P$ on the ring: by concavity $1-\xi^{1/4}\ge\frac14(1-\xi)$, so $W_+\ge P\ge\frac c6t$, and $\psi\le W_+$ holds there if $K\ge12\ln(12/c)$. Steps 3--5 are unchanged. Step 6 uses the profile only through $P_v/P_u=r/v$, which still holds. So $W\in\mathcal M_D$ has the traces $c$ and $1-c$ on $\Gamma$, and $\Phi$ is a diffeomorphism from $[0,1]\times((\mathbb R/L\mathbb Z)\setminus\{0\})$ onto $\bar{\mathcal R}\setminus\Gamma$. Put $J=\partial_yX>0$ and $h=W\circ\Phi$; then
\begin{equation}\label{eq:jlht}
h_t=\frac{4W_uW_v}{W_u+W_v}>0,\qquad\int_0^1h_t(t,y)\,dt=1 .
\end{equation}

\emph{Step 2: the density.} Let $0<\eta_0\le\frac14$, to be fixed in Step 4. Let $w$ be a smooth, positive, integrable function on $(\mathbb R/L\mathbb Z)\setminus\{0\}$ with $w(y)=\sqrt y$ for $0<y<\eta_0$, and such that $w\,dy$ on $(1-X(1,\eta_0),0)$ is the image of $\sqrt y\,dy$ on $(0,\eta_0)$ under the diffeomorphism $f(y)=1-X(1,y)$, that is $w(f(y))\,J(1,y)=\sqrt y$. Such $w$ exist: $f(y)=-r(1,y)\in[-y,0)$ and $f'=-J(1,\cdot)<0$, so the two intervals $(0,\eta_0)$ and $(f(\eta_0),0)$ are disjoint and end at $0$; $w\,dy$ gives each of them the mass $\frac23\eta_0^{3/2}$; and the two prescriptions extend smoothly and positively a little beyond $\eta_0$ and $f(\eta_0)$, where cut-offs join them. Put
\[
\rho_0=\Big(\frac{w\,h_t}{J}\Big)\circ\Phi^{-1},\qquad Z=\int w,\qquad\rho=\rho_0/Z .
\]
As in Step 7 there, $j=\rho A(dW)$ has the density $Z^{-1}(w/J)(1,\partial_tX)\circ\Phi^{-1}$. By Fubini along the trajectories $\int\rho=1$, the total variation of $j$ is at most $\sqrt2$, and
\[
\int d\phi(j)\,dt\,dx=\frac1Z\int w(y)\big[\phi(1,X(1,y))-\phi(0,y)\big]dy
\]
for all smooth $\phi$, so $j\,dt\,dx\in\mathscr J$. The function $\rho$ is smooth and positive on $\bar{\mathcal R}\setminus\Gamma$. Let $\mathcal N=\Phi([0,1]\times(0,\eta_0))$. On $\sigma(\mathcal N)$ the trajectories, reversed in time, are the images by $\sigma$ of those in $\mathcal N$, with the same weights and with $h$ replaced by $1-h$; hence $\rho\circ\sigma=\rho$ on $\mathcal N$. Since $r>0$ on the compact curve $\Phi([0,1]\times\{\eta_0\})$, the set $\mathcal N\cup\Gamma\cup\sigma(\mathcal N)$ is a neighborhood of $\Gamma$ in $\bar{\mathcal R}$, and $\rho$ lies between two positive constants outside it. It remains to study $\rho_0$ on $\mathcal N$. There $r\le y<\frac14$, so $W=W_+$.

\emph{Step 3: the part $v\le2$.} Here $z\le0$, $W=P$ and $rv=y^2$, that is $X^2=t^2+y^2$, whence $J=y/X=2y/(r+v)$. By~\eqref{eq:jlht}, $h_t=c\,\xi^{1/4}/(r+v)$, and $\xi=y^2/v^2$. So
\[
\frac{h_t}J=\frac{c}{2\sqrt{yv}},\qquad\rho_0=\frac c2\,v^{-1/2} .
\]
Each interior point of $\Gamma$ has a neighborhood whose past side lies in this part. With the symmetry $\sigma$, which maps $v$ to $2-v$, this is~\eqref{eq:jlrho} with $\kappa=c/(2Z)$.

\emph{Step 4: the part $v\ge2$.} Along a trajectory $v$ increases and $r$ decreases, so $z$ increases, from $0$ at $v=2$ to $1$ at $t=1$. We use $z$ as parameter and write $r=R(z,y)$, $v=2+zR$; $R_0:=R(0,y)=y^2/2$. Put
\[
\begin{gathered}
A_0=\tfrac c4\,\xi^{1/4}(1-\beta(z)),\qquad B_0=(1-P)\beta'(z),\\
W_u=\frac{A_0+zB_0}r,\qquad W_v=\frac{\xi A_0+B_0}r,\qquad F=\frac{W_v}{W_u}.
\end{gathered}
\]
Since $z\xi=(v-2)/v\le1$, we have $zF\le1$. From $dr=-F\,dv$ and $dv=r\,dz+z\,dr$,
\begin{equation}\label{eq:jlR}
R_z=-R\,G,\qquad G=\frac F{1+zF}=\frac{\xi A_0+B_0}{(1+z\xi)A_0+2zB_0}\le\frac1{2z}.
\end{equation}

Differentiating~\eqref{eq:jlR} with respect to $y$ compares neighboring trajectories at the same $z$; we call this derivative $Y$. The density formula requires their separation $J$ at the same time $t$, and (c) converts $Y$ back to $J$.

\emph{(a) The derivative at fixed $z$.} Let $0<z<1$ and $\Lambda=r\partial_r\ln$ at fixed $z$. Then $\Lambda\xi=1-z\xi\in[0,1]$, $\Lambda A_0=\frac14(1-z\xi)$ and $\Lambda B_0=\frac14(1-z\xi)\,\frac{c\xi^{1/4}}{1-c+c\xi^{1/4}}$ both lie in $[0,\frac14]$, and $\Lambda(1+z\xi)\le z\xi\le\frac14$. On a sum of positive functions $\Lambda$ is a weighted mean of its values on the terms. So for the numerator of $G$ it lies in $[0,\frac54]$, for the denominator in $[0,\frac12]$, and, by continuity also at $z=0$ and $z=1$,
\[
\tfrac12G\le\partial_r(rG)\le\tfrac94G .
\]
Now $Y:=\partial_yR|_z$ satisfies $Y_z=-\partial_r(rG)\,Y$ and $Y(0,y)=y$, while $\int_0^zG=\ln(R_0/R)$ along the trajectory. Hence
\begin{equation}\label{eq:jlY}
y\,(R/R_0)^{9/4}\le Y\le y\,(R/R_0)^{1/2}=\sqrt{2R}.
\end{equation}

\emph{(b) The trajectories do not come too close to $\Gamma$.} Put $\ell=\ln(1/y)$ and $z_*=1/\ell$, so that $\beta(z_*)=ey$. We claim that, if $\eta_0$ is small,
\begin{equation}\label{eq:jlRlow}
R\ge\tfrac14\,y^2\ell^{-1/2},\qquad\text{hence}\qquad Y\ge c_1\,y\,\ell^{-9/8}\ \text{ by~\eqref{eq:jlY}.}
\end{equation}
We take $\eta_0\le e^{-2}$, so $z_*\le\frac12$. As long as $z\le z_*$ and $R\ge R_0/2$, we have $\xi^{1/4}\ge c_1\sqrt y$ and $1-\beta\ge c_1$, so $G\le\xi+B_0/A_0\le C(y^2+\beta'(z)/\sqrt y)$. The integral of $G$ over this range is at most $C(y^2+\beta(z_*)/\sqrt y)\le C\sqrt y<\ln2$, so $R>R_0/2$ up to $z=z_*$. For $z\ge z_*$, \eqref{eq:jlR} gives $R(z,y)\ge R(z_*,y)\sqrt{z_*/z}\ge\frac14y^2\ell^{-1/2}$.

\emph{(c) Back to fixed $t$.} Here $t=1-\frac12(1-z)R$, so $t_z=\frac12R\,(1+(1-z)G)$ and $\partial_yt|_z=-\frac12(1-z)Y$. Since $x=t+r$,
\[
J=\partial_yr|_t=Y-R_z\,\frac{\partial_yt|_z}{t_z}=\frac Y{1+(1-z)G}=\frac{1+zF}{1+F}\,Y,\quad
\rho_0=\sqrt y\,\frac{h_t}J=\frac{4\sqrt y\,W_v}{(1+zF)\,Y},
\]
because $h_t=4W_v/(1+F)$. Here $1\le1+zF\le2$, and $c_1r^{1/4}\le W_v\le C/r$: for the lower bound use $\xi A_0/r$ if $z\le\frac12$, and $B_0/r$ if $z\ge\frac12$. With $Y\le\sqrt{2R}$ and $R\le R_0=\frac12y^2$, and then with (b),
\[
\rho_0\ge c_1\sqrt y\,R^{-1/4}\ge c_1',\qquad \rho_0\le\frac{C\sqrt y}{R\,Y}\le C\,y^{-5/2}\ell^{13/8}.
\]

\emph{Step 5: conclusion.} By Steps 2--4, $\rho\ge m>0$, and $\rho$ is bounded on compact subsets of $\mathcal R^\circ$ (the closure of the part $v\ge2$ of $\mathcal N$ meets $\Gamma$ only at $(1,1)$). On $\mathcal N$, $\rho_0\le C\,y^{-5/2}\ell^{13/8}$ in both parts, since $v\ge y$ in the first. So, by~\eqref{eq:jlht},
\[
\begin{aligned}
\int_{\mathcal N}\rho_0^p\,dt\,dx&=\int_0^{\eta_0}\!\!\int_0^1\rho_0^{p-1}\sqrt y\,h_t\,dt\,dy\\
&\le C\int_0^{\eta_0}y^{\frac12-\frac52(p-1)}\big(\ln\tfrac1y\big)^{\frac{13}8(p-1)}dy<\infty\qquad(1\le p<\tfrac85).
\end{aligned}
\]
Conversely, let $E_\delta=\{0<r<\delta,\ v\ge2,\ t\le1\}$, a set of area $\delta^2/4$. If $y\le\sqrt\delta$ and $\delta$ is small, the trajectory of label $y$ stays in $E_\delta$ after $v=2$, and climbs there from a level $\le c$ to $1$. So
\begin{equation}\label{eq:jlmass}
\int_{E_\delta}\rho\,dt\,dx\ge\frac{1-c}Z\int_0^{\sqrt\delta}\!\sqrt y\,dy=\frac{2(1-c)}{3Z}\,\delta^{3/4}.
\end{equation}
If $\rho\in L^{8/5}$, H\"older's inequality bounds the left side by $\|\rho\|_{L^{8/5}(E_\delta)}(\delta^2/4)^{3/8}=o(\delta^{3/4})$, a contradiction. So, for $1\le p\le\infty$, $\rho\in L^p$ if and only if $p<\frac85$. In particular $\rho\ln\rho\in L^1$. Step 8 of the proof of Theorem~\ref{thm:cuJump} now applies to $\mu=\rho\,dt\,dx$ and $j$: $W$ is calibrated by $j\,dt\,dx$ (Theorem~\ref{thm:cuD}(iv)), so $\tau^*=W$, and conclusions 1--3 hold, as well as the extension to products. (That $D\tau^*$ is a finite measure is Lemma~\ref{lem:BV}; off $\Gamma$ it is $\nabla W\,dt\,dx$.) Finally, near the corner $(0,0)$, $\rho=\kappa v^{-1/2}$ on $\{0<r\le v\}$, and $\int e^{b\sqrt\rho}\ge c_1\int_0^{\epsilon}\exp(b\sqrt\kappa\,v^{-1/4})\,v\,dv=\infty$ for every $b>0$.
\end{proof}

\emph{Remark (where the two bounds fail).} In the tube $\{0<r<\delta\}$ on the past side of $\Gamma$, a bounded density has mass $O(\delta)$. Here, by~\eqref{eq:jlmass}, the tube has mass at least of order $\delta^{3/4}$, and this mass lies at the corner $(1,1)$, where the levels climb from $c$ to $1$. This excess is what the count of trajectories in the proof of Theorem~\ref{thm:thr}(a) forbids under two bounds.

\textbf{Consequence.} The current formulation carries strictly more information than the weak Euler--Lagrange equation: Theorems~\ref{thm:cuR} and~\ref{thm:cuD} hold for every admissible density, while the weak Euler--Lagrange equation can fail even under \(\rho\ge c>0\), or under \(0<\rho\le C\). Regularity of the time (\(D^s\tau^*=0\), \(\tau^*\in W^{1,p}\)) and regularity of the current are distinct questions.

\subsection{A defect created outside a region}

In Theorem~\ref{thm:cu5-7} the defect can be moved from $\gamma_-$ to $\gamma_+$, so that a given small neighborhood of an interior point of $\gamma_-$ is free of defect for some optimal current. This is an accident of that example. On the double cover in $x$ the front becomes a zigzag of four null edges, and the divergence of $\rho A(d\tau^*)$ fixes only the total weight arriving at each vertex. The weights can then change only by $(+c,-c,+c,-c)$ around the zigzag. If one edge is given a larger weight than the opposite one, their difference is the same for all optimal currents, and the heavy edge can never be emptied. The weights are changed without changing $\tau^*$, by a reparametrization of the stream function $y$.

\paragraph{The example.} Let $\mathcal R_2=[-\frac54,\frac74]\times(\mathbb R/2\mathbb Z)$ with $g=dt^2-dx^2$, and let $s$, $y$, $\rho_0$, $M$ be the functions and the constant of the construction in the proof of Theorem~\ref{thm:cu5-7}, for $f=f_1$, now read with period $2$: $s(t,x+2)=s(t,x)$ and $y(t,x+2)=y(t,x)+12$. Fix a smooth $12$-periodic $\chi\ge0$ with $\int_0^{12}\chi=1$ and support in $(1,2)+12\mathbb Z$, and let $\Phi(0)=0$, $\Phi'=1+\chi$, so that $\Phi(y+12)=\Phi(y)+13$. Put
\begin{equation}\label{eq:cycdef}
\tau=\frac{s+M}{2M},\qquad \rho=\frac{\Phi'(y)\,\rho_0}{26M}.
\end{equation}
The front $\Gamma=\{t=\operatorname{dist}(x,\mathbb Z)\}$ consists of four null segments $e_0,\dots,e_3$, where $e_j$ lies over $\frac j2\le x\le\frac{j+1}2$ and is oriented to the future. They join the past vertices $P_0=(0,0)$, $P_1=(0,1)$ to the future vertices $Q_0=(\frac12,\frac12)$, $Q_1=(\frac12,\frac32)$.

\begin{theorem}[A defect that no optimal current removes]\label{thm:cuLcounter}
(a) The function $\rho$ of \eqref{eq:cycdef} is a probability density on $\mathcal R_2$, with $\rho\ge c_0>0$ a.e.\ and $\rho\in L^p$ for $p<2$; its maximizer is $\tau^*=\tau$, which is continuous. The optimal currents are exactly
\begin{equation}\label{eq:cycJ}
A(d\tau^*)\mu+\tfrac1{13}\big((1+c)\llbracket e_0\rrbracket+(2-c)\llbracket e_1\rrbracket+c\,\llbracket e_2\rrbracket+(2-c)\llbracket e_3\rrbracket\big),\qquad 0\le c\le2 .
\end{equation}
(b) Let $m$ be an interior point of $e_0$ and $O=I^+(m-r\partial_t)\cap I^-(m+r\partial_t)$. For $r$ small, $\bar O$ lies in a convex normal neighborhood, $\rho$ has a version on $\bar O$ that is continuous and positive, and $\operatorname{div}(\rho A(d\tau^*))=0$ in $\mathcal D'(O)$; yet every optimal current has $S\llcorner O\ge\frac1{13}\llbracket e_0\rrbracket\llcorner O\ne0$ (the difference is a non-negative multiple of $\llbracket e_0\rrbracket\llcorner O$).
(c) Let $D\ge3$, let $\mathbb T^{D-2}$ be a flat torus of volume one, and take the density $\rho\otimes1$ on $\mathcal R_2\times\mathbb T^{D-2}$. Its maximizer is $\tau\otimes1$, and the optimal currents are the currents \eqref{eq:cycJ} with $\llbracket e_j\rrbracket\otimes\mathrm{vol}$ in place of $\llbracket e_j\rrbracket$ and with $c$ any measurable function $\mathbb T^{D-2}\to[0,2]$. The conclusions of (b) hold for the small diamonds centered on $e_0^\circ\times\mathbb T^{D-2}$ ($e_0^\circ$ the open edge), with $S\llcorner O=\frac1{13}(\llbracket e_0\rrbracket\otimes(1+c)\,\mathrm{vol})\llcorner O\ne0$, whose density along the generators is at least that of $\frac1{13}\llbracket e_0\rrbracket\otimes\mathrm{vol}$.
\end{theorem}

So two bounds on an arbitrarily small causal diamond, even with a continuous density there, do not imply $S=0$ in the diamond, although the weak equation holds there (in this example by direct computation, in general by Corollary~\ref{cor:cuLEL}): the defect crosses the diamond, and its origin is outside.

\begin{proof}
We first construct one optimal current and then use the balance equations at the vertices to describe all possible fluxes.

\emph{(a) The density and one optimal current.} Put $Y=\Phi(y)$ and $J=\frac1{13}(D_xY,-D_tY)$. Since $\Phi$ is smooth with $1\le\Phi'\le1+\max\chi$, Steps 0--5 of the proof of Theorem~\ref{thm:cu5-7} apply with $Y$ in place of $y$, with the following changes. The function $Y-\frac{13}2x$ is $2$-periodic and BV, so $J$ is a finite measure, divergence-free in $\mathcal R_2^\circ$, with flux $1$ through each face (the boundary terms of Steps 4 and 7 there are computed, as there, with test functions supported over an arc of the circle). Its absolutely continuous part is $\frac1{13}\Phi'(y)\rho_0A(ds)=\rho A(d\tau)$, because $A(d\tau)=2MA(ds)$. The bounds $\rho\ge c_0$ and $\rho\in L^p$ ($p<2$) and the entropy bounds follow from those for $\rho_0$. Its singular part is the jump part on $\Gamma$. The traces (below, above) of $y$ on $\gamma_+$ are $(2,1)$ and on $\gamma_-$ they are $(-2,-1)$; adding $6$ for each period, on $e_0,e_1,e_2,e_3$ they are
\[(2,1),\quad(4,5),\quad(8,7),\quad(10,11).\]
Modulo $12$, the interval between the two traces contains the support of $\chi$ for $e_0$ and does not meet it for the other edges, so $|[Y]|=2,1,1,1$, and, with the signs computed in Step 5 there, the singular part of $J$ is $\frac1{13}\sum_ja_j\llbracket e_j\rrbracket$ with $a=(2,1,1,1)$, a future causal measure. The mass of $\rho$ is $1$ by the test functions $\tau_\epsilon$ of that step, which are constant near $\Gamma$. Hence $J\in\mathscr J$, $b_J=A(\nabla\tau)$ $\mu$-a.e., and Step 6 there gives $\tau^*=\tau$ and the optimality of $J$, which is \eqref{eq:cycJ} for $c=1$.

\emph{(a) and (c): all optimal currents.} Let $D\ge2$, $\mathbb T=\mathbb T^{D-2}$ (a point if $D=2$), and take $\rho\otimes1$ on $\mathcal R_2\times\mathbb T$. As in Step 8 there, $\tau\otimes1$ is the maximizer and $J\otimes\mathrm{vol}$ is optimal. Let $J'$ be any optimal current and $S'=J'-A\mu$, a finite future causal measure. As in the proof of Proposition~\ref{prop:cu57K}, Proposition~\ref{prop:cu5-4} shows that $S'$ is carried by $\Gamma\times\mathbb T$ in the interior, $|S'|$ does not charge the faces, and $\operatorname{div}S'=\operatorname{div}(S_J\otimes\mathrm{vol})$ there, where $S_J=\frac1{13}\sum_ja_j\llbracket e_j\rrbracket$.

\emph{On an open edge.} Near an interior point of $e_j$ let $n\in\{t-x,t+x\}$ be the null coordinate (up to a constant) that vanishes on $e_j$, $\alpha=t$ the parameter along $e_j$, and $z\in\mathbb T$. Testing $\operatorname{div}S'=0$ with $\zeta(\alpha,z)\,n\,\psi(n)$, $\psi=1$ near $0$, gives $dn(S')=0$. The covector $dn$ is null and future, so a future causal vector $e$ with $dn(e)=0$ is a multiple of the generator $\partial_\alpha$ of $e_j$; in particular $S'$ has no component along $\mathbb T$. Testing then with $\zeta(\alpha,z)\psi(n)$ shows that the coefficient does not depend on $\alpha$. So on the open edge $S'=\frac1{13}\llbracket e_j\rrbracket\otimes\nu_j$ with a finite measure $\nu_j\ge0$ on $\mathbb T$.

\emph{At a vertex $Z$.} Let $\psi\in C_c^\infty(B_1)$, $\psi(0)=0$, $\zeta\in C^\infty(\mathbb T)$ and $\phi_\epsilon=\epsilon\,\psi((\cdot-Z)/\epsilon)\zeta(z)$. Since $\phi_\epsilon=0$ on $\{Z\}\times\mathbb T$ and at the other vertices, and the edges contribute only the end values of $\phi_\epsilon$, both $\langle\operatorname{div}S',\phi_\epsilon\rangle$ and the contribution of the open edges vanish. As $\epsilon\to0$ the contribution of $\{Z\}\times\mathbb T$ tends to $\int\zeta\,d\psi(0)(dS')$, which is therefore $0$. So the $(t,x)$-components of $S'\llcorner(\{Z\}\times\mathbb T)$ vanish, and, being future causal, this measure is $0$.

\emph{The cycle.} Comparing $\operatorname{div}S'$ with $\operatorname{div}(S_J\otimes\mathrm{vol})$ on functions $\phi(t,x)\zeta(z)$ near each vertex gives, with indices modulo $4$, $\nu_{j-1}+\nu_j=(a_{j-1}+a_j)\,\mathrm{vol}$, that is
\begin{equation}\label{eq:cyc}
\begin{gathered}
\nu_3+\nu_0=\nu_0+\nu_1=3\,\mathrm{vol},\qquad \nu_1+\nu_2=\nu_2+\nu_3=2\,\mathrm{vol},\\
\text{hence}\quad \nu_0-\nu_2=\mathrm{vol}.
\end{gathered}
\end{equation}
Since $\nu_1,\nu_2\ge0$, we have $0\le\nu_2\le2\,\mathrm{vol}$, so $\nu_2=c\,\mathrm{vol}$ with $c$ measurable and $0\le c\le2$, and $(\nu_0,\nu_1,\nu_2,\nu_3)=(1+c,2-c,c,2-c)\,\mathrm{vol}$; for $D=2$, $c$ is a number. This gives the lower bound in (b) and (c). Conversely, for each such $c$ the measure $S'=\frac1{13}\sum_j\llbracket e_j\rrbracket\otimes\nu_j$ is future causal and has the divergence of $S_J\otimes\mathrm{vol}$ (the generators do not differentiate $c$), so $A\mu+S'$ is optimal by Theorem~\ref{thm:cuD}(iii).

\emph{(b) The density near $m$.} We use the notation of the construction in the proof of Theorem~\ref{thm:cu5-7}. For $r$ small, the part of $\bar O$ below $e_0$ lies in the image of the open sector~I under $x\mapsto-x$ and the part above in the image of the latter under a point reflection. In sector~I put $\ell'=1+\ln(V/U)\ge1$. Below $e_0$, $y=2+1/\ell'>2$, and above, $y=1-1/\ell'<1$, with $0\le y\le3$ in both cases. So $y\notin\operatorname{supp}\chi$ on $\bar O\setminus e_0$ and $26M\rho=\rho_0$ there. By Step 2 of that proof, with $\beta=\ln\frac1V$ and $\ln\frac1{UV}=\ell'-1+2\beta$,
\begin{equation}\label{eq:cuLI}
\rho_0=\frac{4(\ell'+2+2\beta)(\ell'+2\beta)}{\ell'^2}\in\big[4,4(3+2\beta)^2\big].
\end{equation}
At $m$ one of the coordinates $U$, $V$ tends to $0$, namely $U$ (since $U\le V$), and $V$ stays in a compact subset of $(0,1)$; so $\ell'\to\infty$ and $\rho_0\to4$ uniformly at $e_0\cap\bar O$. This gives the continuous version. By \eqref{eq:cycJ}, and by the description of $S'$ on an open edge for $D\ge3$, the defect of each optimal current is divergence-free in $O$; so $\operatorname{div}(\rho A(d\tau^*))=0$ there. Finally $O$ meets $e_0$ in a segment, and for $D\ge3$ it contains $\sigma\times B$ with $\sigma\subset e_0$ a segment and $B\subset\mathbb T$ open, on which $S'\ge\frac1{13}\llbracket\sigma\rrbracket\otimes\mathrm{vol}$ in the sense of the statement; the density and the equation do not involve $\mathbb T$.
\end{proof}

\section{The dimension threshold for continuity}\label{sec:cuthr}
Under two density bounds the defect vanishes (Theorem~\ref{thm:cu5-9}) and $\tau^*$ is Sobolev (Theorem~\ref{thm:bvW}), but neither fact makes $\tau^*$ continuous. We show that a discontinuity must fill a null segment, that the flux around such a segment is too large in dimension at most four, and that in every dimension $D\ge5$ there is a density satisfying both bounds for which the maximizer is discontinuous along a null segment.

Throughout, we keep setting (G) with a measurable density satisfying
\begin{equation*}\label{eq:thrB}
0<m\le\rho\le M\quad\text{a.e.},\tag{B}
\end{equation*}
$\tau^*$ is the maximizer of Theorem~\ref{thm:Exist}, $\tau^{*+}\ge\tau^*_-$ are its envelopes (\S\ref{sec:env}), $\mu=\rho\,d\mathrm{vol}_g$ and $k=D-2$.

\subsection{Results and the count of annuli}
\begin{theorem}[The dimension threshold]\label{thm:thr}
(a) If $D\le4$, then under \eqref{eq:thrB} the envelopes coincide in $\cR^\circ$: $\tau^*$ has a continuous representative on $\bar\cR$, equal to $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$, and it is H\"older continuous on $\bar\cR$, with exponent and constant depending only on the geometry and on $M/m$ (for $D=3,4$ this is Theorem~\ref{thm:thrHol}).
(b) If $D\ge5$, there are a flat slab $[-2,2]\times\mathbb T^{D-1}$ and a density satisfying \eqref{eq:thrB}, smooth off a flat cylinder of codimension $D-2$, whose maximizer is essentially discontinuous along an interior null segment. This maximizer belongs to $W^{1,1}$ and solves the weak Euler--Lagrange equation, and its optimal current $\rho A(d\tau^*)$ is bounded.
\end{theorem}

So two density bounds alone guarantee the continuity of the entropic time exactly in dimensions $D\le4$. The example of (b) has $S=0$: the obstruction to classical regularity under \eqref{eq:thrB} is not the defect. It complements Proposition~\ref{prop:rough}(c) (bounded densities, no Lipschitz bound, all $D$) with a stronger failure that appears only from $D=5$.

\begin{proposition}[Critical integrability]\label{prop:thrL}
Let $D\ge3$ and assume \eqref{eq:thrB}. If $\tau^*\in W^{1,1}_{\mathrm{loc}}(\cR^\circ)$ and $|d\tau^*|\in L^{D/2,q}_{\mathrm{loc}}$ for some $q<\infty$ (a Lorentz space; for instance $\tau^*\in W^{1,D/2}_{\mathrm{loc}}$), then $\tau^*$ is continuous in $\cR^\circ$. This is sharp for $D\ge5$: the maximizers of Theorem~\ref{thm:thr}(b) have $|d\tau^*|\in L^{D/2,\infty}\setminus\bigcup_{q<\infty}L^{D/2,q}$, and $\tau^*\in W^{1,p}$ exactly for $p<D/2$.
\end{proposition}

The same structure, a criterion in a Lorentz space of finite second index and a counterexample at the weak endpoint, appears for spacelike graphs of prescribed mean curvature in De Filippis and Mingione~\cite{DFM26}, Theorems~1.1 and~1.4 (there the index $n-1$ bears on the datum, here $D/2$ bears on $|d\tau^*|$).

\begin{lemma}[Faces]\label{lem:thrF}
In every dimension, under \eqref{eq:thrB}, $\tau^*(x)\le(T(x)/r_0)^\alpha$ and $1-\tau^*(x)\le((1-T(x))/r_0)^\alpha$, with $\alpha,r_0>0$ depending only on the geometry and on $M/m$, $T$ the adapted time of Lemma~\ref{lem:Tadapt}.
\end{lemma}

\paragraph{Why $D=5$.} A discontinuity of $\tau^*$ forces a light ray $\gamma$ along which the two envelopes of $\tau^*$ stay apart, so that they bracket every intermediate level (Proposition~\ref{prop:thrN} below). Near $\gamma$, at null distance $\delta$, the natural box has transverse radius $\sqrt\delta$: points at transverse distance $\lambda\sqrt\delta$ are chronologically ordered with the ray at a longitudinal shift $\lambda^2$. The trajectories of the optimal current that reach the box must cross the jump inside a tube of volume $\delta^{1+k/2}$, which bounds their flux by $C\delta^{2+k/2}$. Cauchy--Schwarz, on the other hand, forces a flux at least $c\,\lambda^{k-2}\delta^{2+k/2}$ through each annulus $|\theta|\sim\lambda\sqrt\delta$, for $\delta$ small depending on $\lambda$, because the values cannot grow across it by more than $O(\lambda^2)$. For $k\le2$ the annuli add up to a contradiction ($\lambda^{-1}$ for $k=1$, a logarithm for $k=2$); for $k\ge3$ the series $\sum\lambda_j^{k-2}$ converges (Figure~\ref{fig:whyfive}). The example shows that the convergent case is not an artifact: a density oscillating in $\ln|z|-V\ln|v|$ near the paraboloid $|v|\asymp|z|^2$ pushes exactly the flux that this count allows.

\begin{figure}[t]\centering
\begin{tikzpicture}[x=3.05cm,y=1.5cm]
  \foreach \l/\g in {1/28,.5/18,.25/9}{
    \fill[black!\g] (\l/2,1) rectangle (\l,2) (-\l/2,1) rectangle (-\l,2);}
  \foreach \l in {1,.5,.25}{
    \draw[Clev,line width=.6pt,samples=60,domain=0:{min(2.3,1.45/(1.21*\l*\l))},smooth,variable=\v]
       plot ({1.1*\l*sqrt(\v)},\v) plot ({-1.1*\l*sqrt(\v)},\v);}
  \draw[face] (-1,1) rectangle (1,2);
  \draw[ax] (-1.3,0)--(1.42,0) node[below]{$\theta/\sqrt\delta$};
  \draw[ax] (0,0)--(0,2.75) node[left]{$v/\delta$};
  \draw (1,.04)--(1,-.04) node[below]{$1$} (.5,.04)--(.5,-.04) node[below]{$\frac12$} (.25,.04)--(.25,-.04) node[below]{$\frac14$};
  \foreach \y in {1,2}\node[hal,left=1pt] at (0,\y){$\y$};
  \fill (0,0) circle(1.6pt) node[below left]{$\gamma$};
  \node[font=\scriptsize] at (-.84,1.5){$\lambda{=}1$};\node[font=\scriptsize] at (-.43,1.5){$\frac12$};\node[font=\scriptsize] at (-.19,1.5){$\frac14$};
  \node[Clev!80!black,right,font=\scriptsize] at (.78,.42){$\partial I^+(\gamma(u-A\lambda^2))$};
  \node at (0,-.85){(a) section of the tube at fixed $u$};
\end{tikzpicture}\hfill
\begin{tikzpicture}[x=.6cm,y=.5cm]
  \draw[ax] (.4,0)--(7,0);\node[below] at (3.6,-.75){number $j$ of dyadic annuli};
  \draw[ax] (.5,0)--(.5,8.6) node[above right,inner sep=1pt]{forced flux $/\,\delta^{2+k/2}$};
  \foreach \j in {1,...,6}\draw (\j,0)--++(0,-.12) node[below]{$\j$};
  \draw[line width=.8pt,dash pattern=on 5pt off 2pt] (.5,4.6)--(6.6,4.6);
  \node[right] at (6.6,4.6){\eqref{eq:thr4.3}};
  \draw[Ctraj,line width=.8pt] plot[mark=square*,mark size=1.6pt] coordinates{(1,1)(2,3)(3,7)};
  \draw[Clev,line width=.8pt] plot[mark=*,mark size=1.6pt] coordinates{(1,1)(2,2)(3,3)(4,4)(5,5)(6,6)};
  \draw[line width=.8pt] plot[mark=triangle*,mark size=2.2pt] coordinates{(1,1)(2,1.5)(3,1.75)(4,1.875)(5,1.9375)(6,1.96875)};
  \node[Ctraj,right] at (3.1,7.2){$D=3$};\node[Clev!80!black,right] at (6.1,6.2){$D=4$};\node[right] at (6.1,1.97){$D=5$};
  \node at (3.6,-2.55){(b) the count};
\end{tikzpicture}
\caption{\textbf{Why the threshold is $D=5$.} (a) Section, at fixed $u$, of the tube around a null segment $\gamma$ along which $\tau^*$ would jump; $v$ is the null distance and $\theta\in\mathbb R^k$, $k=D-2$, the transverse variable (a line through $0$ is shown). The annulus $|\theta|\sim\lambda\sqrt\delta$ of the box $\delta<v<2\delta$ lies in the future of $\gamma(u-A\lambda^2)$, whose boundary is the parabola drawn, for $\lambda=1,\frac12,\frac14$. So, on average in $u$, $\tau^*$ varies by at most $O(\lambda^2)$ across it, and Cauchy--Schwarz forces a flux at least $c\lambda^{k-2}\delta^{2+k/2}$ through it, once $\delta$ is small enough, depending on $\lambda$. (b) Sum of these forced fluxes over $\lambda=1,\frac12,\frac14,\dots$, with the constant $c$ set to $1$. The volume of the box allows at most $C\delta^{2+k/2}$ in total (dashed line, \eqref{eq:thr4.3}). For $D=3$ and $D=4$ a finite number of annuli exceeds any such bound, once $\delta$ is small; for $D=5$ the sum stays bounded. Schematic: the parabolas are those of the flat model, and the height of the dashed line is arbitrary. For $D\ge5$ the picture removes the obstruction only; the jump is proved by the example of Theorem~\ref{thm:thr}(b).}\label{fig:whyfive}\end{figure}

\paragraph{Tools.}

\begin{itemize}
\item
  \emph{Trajectories and occupation} (Theorem~\ref{thm:cuR}). For an optimal current \(J\) with decomposition \(\Pi\) into causal arcs: \(J=\int\gamma_\#(\dot\gamma\,dr)\,d\Pi\), and for every Borel \(b\ge0\), \begin{equation}\int b\,d\mu=\int\!\!\int_0^1 b(X_\gamma(h))\,dh\,d\Pi(\gamma),\qquad \bar s(X_\gamma(h))=h,\label{eq:thr1.1}\end{equation} with \(h\mapsto X_\gamma(h)\) non-decreasing for the causal order. Under (B), \(\rho>0\) a.e., so a.e. arc runs from \(\Sigma_0\) to \(\Sigma_1\) (Proposition~\ref{prop:cu5-3}(a)). Here and in Section~\ref{sec:cuhol}, ``every arc'' means every arc of a fixed Borel set of full \(\Pi\)-measure on which the statements of Theorem~\ref{thm:cuR}(b),(c) and Propositions~\ref{prop:cu5-3} and~\ref{prop:cu5-2} hold.
\item
  \emph{Calibration in BV} (Theorem~\ref{thm:cuD}(iv)) and \emph{traces of causal divergence-free measures} (Lemma~\ref{lem:cu5-1}).
\item
  \emph{Envelopes.} \(\tau^*_-(x)=\sup\{\bar s(y):y\ll x\}\) and \(\tau^{*+}(x)=\inf\{\bar s(y):y\gg x\}\); the first is lower, the second upper semicontinuous, both are non-decreasing along causal curves, and every monotone representative lies between them. They coincide with the envelopes of \S\ref{sec:env} (ess inf and ess sup over shrinking balls; ball bounds of Lemma~\ref{lem:Dif} and Lemma~\ref{lem:cu1-1}); in particular \(\tau^{*+}=\bar s\) of Lemma~\ref{lem:cu1-1}. For \(x\ll y\), \(\tau^{*+}(x)\le\tau^*_-(y)\) (insert a point strictly between).
\end{itemize}

The consequence of \eqref{eq:thr1.1} used everywhere below is the \textbf{crossing inequality}: if \(E\) is a \(\Pi\)-measurable set of arcs (meeting a given open or compact set is a Borel condition on curves) and every arc of \(E\) spends a set of levels of length at least \(\ell\) inside a Borel set \(B\), then \begin{equation}\ell\,\Pi(E)\le\mu(B).\label{eq:thr1.2}\end{equation} Conversely, if every level \(h\) at which \(X_\gamma(h)\in W\) lies in an interval of length \(\ell'\) and only arcs of \(E\) visit \(W\), then \(\mu(W)\le\ell'\,\Pi(E)\) (an arc that does not meet \(W\) has no level there, since \(X_\gamma(h)\in\gamma\)).

\subsection{Continuity at the faces}

\begin{proof}[Proof of Lemma~\ref{lem:thrF}] Cover \(\Sigma_0\) by finitely many adapted charts \((t,x)\), \(t=T\). There are \(0<b_1<b_2\) such that every curve with \(|dx/dt|<b_1\) is timelike and every causal curve has \(|dx/dt|\le b_2\). For \(p_r=(r,x)\), \(p_{4r}=(4r,x)\) put \(W=I^+(p_r)\cap I^-(p_{4r})\) and \(B=J^-(p_{4r})\cap\mathcal R\). Then \(\mu(W)\ge c_1r^D\) (a cylinder \(2r<t<3r\), \(|x'-x|<b_1r\) lies in \(W\)) and \(\mu(B)\le c_2r^D\) (first exit time), with \(c_1/c_2\) depending only on \(b_1,b_2\), the chart and \(M/m\). Every arc that reaches \(W\) must spend the earlier levels in the larger past set \(B\). The mass of \(W\) bounds the probability of these arcs from below and the mass of \(B\) bounds it from above; eliminating this probability turns the ratio of volumes into a contraction from one scale to the next. Write \(h=\tau^{*+}(p_r)\), \(H=\tau^{*}_-(p_{4r})\) and let \(E\) be the arcs meeting \(W\). Every \(Y\in W\) has \(h\le\bar s(Y)\le H\) (see the tools above). So every arc of \(E\) spends all levels in \((0,h)\) inside \(B\) before entering \(W\), and its levels inside \(W\) lie in \([h,H]\). By \eqref{eq:thr1.2}, \(h\,\Pi(E)\le\mu(B)\) and \(\mu(W)\le(H-h)\Pi(E)\), with \(\Pi(E)>0\) since \(\mu(W)>0\); so, with \(\kappa=1+c_1/c_2\), \[\tau^{*+}(p_r)\le\kappa^{-1}\tau^*_-(p_{4r})\le\kappa^{-1}\tau^{*+}(p_{4r}).\] Let \(R\) be a scale up to which the geometric estimate holds uniformly (finite cover by sub-charts). For \(r\le R\) let \(n\ge1\) be the first integer with \(4^nr>R\); iterating \(n-1\) times and using \(\tau^{*+}\le1\) gives \(\tau^{*+}(p_r)\le\kappa^{-(n-1)}\le(4r/R)^{\alpha}\), \(\alpha=\log_4\kappa\). This is the first bound with \(r_0=R/4\); reversing time gives the second.
\end{proof}

\subsection{Reduction to a light ray}

At a jump at $P$, the arcs that visit a small diamond above $P$ spend very few levels there, while before entering it they must cross a fixed interval of levels above an intermediate level graph. By~\eqref{eq:thr1.2} the region of this crossing would have to be much larger than the diamond. The next lemma prevents this unless the graph contains a light ray through $P$.

\begin{lemma}[Thin diamonds]\label{lem:thrG} Let \(\Gamma\) be a local achronal graph through \(P\) that contains no null segment having \(P\) in its interior. Then there are points \(q_j\to P\), all in \(I^+(P)\) or all in \(I^-(P)\), and \(C<\infty\) with (in the first case) \[\mathrm{vol}\big(J^-(q_j)\cap J^+(\Gamma)\big)\le C\,\mathrm{vol}\big(I^+(P)\cap I^-(q_j)\big),\] where \(J^+(\Gamma)\) is the local closed region above \(\Gamma\), reached from \(q_j\) backwards without crossing \(\Gamma\).
\end{lemma}

\emph{Idea.} In normal coordinates at \(P\), write \(\Gamma=\{t=T(x)\}\), \(|T(x)|\le|x|\). The two functions \(R_\pm(h)=\max\{|x|:|x|\pm T(x)\le h\}\) measure how far \(\Gamma\) stays within \(h\) of the past and future light cones of \(P\), respectively. If both stayed bounded below as \(h\to0\), \(\Gamma\) would contain a future and a past null ray from \(P\), which achronality forces to be one null segment through \(P\). So, after reversing time if needed, \(R=2R_+(h)\to0\) along a sequence. Choose \(q=(\lambda(R+h),\lambda Re)\) with \(e\) the direction where \(\Gamma\) comes within \(O(h)\) of the future cone at radius \(R/2\), and \(\lambda>0\) small. The region of the statement is then contained in the box \[|x_\parallel|\le R,\qquad|t-x_\parallel|\le C_\lambda h,\qquad|x_\perp|\le C_\lambda\sqrt{Rh},\] of volume \(\le C(Rh)^{D/2}\), while \(I^+(P)\cap I^-(q)\) contains a box of the same shape and volume \(\ge c(Rh)^{D/2}\).

\begin{proof} \textbf{Chart and scales.} Work in orthonormal normal coordinates \((t,x)\) centered at \(P\), in a box inside a convex normal neighborhood, with \(dt\) timelike and timelike verticals; shrink it so that \(\Gamma=\{t=T(x)\}\) on \(|x|\le r_*\), \(T(0)=0\). For \(F,Z\) in this neighborhood let \(\mathcal D(F,Z)=g_F(\exp_F^{-1}Z,\exp_F^{-1}Z)\), twice the world function. Radial geodesics from \(P\) are straight lines and \(\mathcal D(P,F)=\eta(F,F)\) exactly (Gauss lemma), so achronality gives \(|T(x)|\le|x|\). Put \[R_+(h)=\max\{|x|\le r_*:|x|+T(x)\le h\},\quad R_-(h)=\max\{|x|\le r_*:|x|-T(x)\le h\}.\] Both are \(\ge h/2\). Their minimum tends to \(0\) as \(h\to0\): otherwise, by compactness, \(\Gamma\) reaches a past null ray and a future null ray of the cone of \(P\) at positive distance; both segments lie in \(\Gamma\) (an intermediate point strictly above or below would make two points of \(\Gamma\) chronologically related, by the deformation property of causal curves), and they are the two halves of one null geodesic (a broken null curve is deformable to a timelike one), against the hypothesis. Reversing time if needed, choose \(h\downarrow0\) with \(R_+(h)\le R_-(h)\) and put \(R=2R_+(h)\to0\); then \(h\le R\).

\textbf{A point of \(\Gamma\) near the future cone.} Let \(x'=r'e\) realize \(R_-(h)\), \(r'\ge R/2\). We claim \[P_*=(R/2+\sigma,(R/2)e)\in\Gamma\quad\text{with}\quad -C_*h\le\sigma\le0.\] If \(r'=R/2\) this is the definition. If \(r'>R/2\) and \(T((R/2)e)<R/2-C_*h\), consider \(c(s)=(s-H(s),se)\), \(R/2\le s\le r'\), \(H(s)=C_*h\,e^{-K(s-R/2)}\). On the unshifted ray, \(g((1,e),(1,e))=0\) and \(g((1,e),\partial_t)\ge\frac12\) in the box; the shifted velocity is \((1,e)+KH\partial_t\), the shift of the base point costs at most \(CH(1+KH)^2\) and the gain is at least \(KH\). For \(K>4C+1\), \(C_*>e^{Kr_*}\) and \(h\) small, \(c\) is future timelike. Its origin lies strictly above \(\Gamma\) (above \(T((R/2)e)\)) and its end \((r'-H(r'),r'e)\) on or below \(\Gamma\) (as \(T(x')\ge r'-h\ge r'-H(r')\)), against achronality.

\textbf{World function.} For \(F=(t,x_\parallel e+w)\), \(w\perp e\), \(y=t-x_\parallel\), \(Z=(b+\delta,be)\) and \(|F|+|Z|\le CR\), \begin{equation}|\mathcal D(F,Z)-\eta(F-Z,F-Z)|\le CR^2\big(y^2+|w|^2+\delta^2\big).\label{eq:thr3.1}\end{equation} Indeed the geodesic from \(F\) to \(Z\) on \([0,1]\) stays at distance \(O(R)\) from \(P\) with speed \(O(R)\); Christoffel symbols are \(O(R)\), so its acceleration is \(O(R^3)\), its velocity is \(Z-F+O(R^3)\) and \(g=\eta+O(R^2)\): the remainder is smooth with Hessian \(O(R^2)\). It vanishes with its first differential on the pairs \(F=x_\parallel(1,e)\), \(Z=b(1,e)\) (one radial null geodesic, Gauss lemma at both ends), and Taylor's formula around such a pair gives \eqref{eq:thr3.1}.

\textbf{The point \(q\) and the graph.} Fix \(\lambda\in(0,1/8]\) and put \(q=(\lambda(R+h),\lambda Re)\), so \(\mathcal D(P,q)=\lambda^2(2Rh+h^2)>0\). For \(E=(T(x),x)\in\Gamma\) with \(|x|\le R\), put \(a=|x|^2-T(x)^2\ge0\) and \(y=T(x)-x_\parallel\); then \(|w|^2\le a+2R|y|\), \(|y|\le2R\), and for \(Z=P_*\) (i.e.~\(b=R/2\), \(\delta=\sigma\)) or \(Z=q\) (\(b=\lambda R\), \(\delta=\lambda h\)), by \eqref{eq:thr3.1} and a direct expansion, \begin{equation}\mathcal D(E,Z)=-a-2by+2\delta(b-T(x))+\delta^2+\mathcal E,\qquad|\mathcal E|\le CR^2(a+R|y|+h^2).\label{eq:thr3.1p}\end{equation} Achronality gives \(\mathcal D(E,P_*)\le0\); when \(y<0\) this yields \(R|y|\le C(a+Rh)\) after absorbing \(CR^3|y|\) (constants independent of \(\lambda\)). If moreover \(E\in J^-(q)\), then \(\mathcal D(E,q)\ge0\). For \(y<0\) insert the bound on \(R|y|\) and absorb \(C(\lambda+R^2)a\); for \(y\ge0\) the term \(-2\lambda Ry\) absorbs \(CR^3y\) once \(CR^2\le\lambda\). In both cases \begin{equation}a\le C_0(\lambda+R^2)\,Rh .\label{eq:thr3.1pp}\end{equation} Choose \(\lambda\) with \(C_0\lambda<1/4\), and \(R\) small with \(C_0R^2<1/4\).

\textbf{First passage.} No point \(E\in\Gamma\cap J^-(q)\) has \(|x|=R\). If \(T(x)\ge0\), then \(T(x)\le t(q)\le2\lambda R\) and \(a\ge(1-4\lambda^2)R^2>Rh/2\), against \eqref{eq:thr3.1pp}. If \(T(x)<0\), then \(R+T(x)=a/(R-T(x))\le a/R<h\), against \(R_+(h)=R/2\). If \(F\) lies above \(\Gamma\) in \(J^-(q)\), its vertical projection \(E\) onto \(\Gamma\) lies in \(J^-(q)\); so no such \(F\) has \(|x|=R\) either. Hence a causal curve followed backwards from \(q\) on the upper side of \(\Gamma\) never reaches \(|x|=R\), and, since \(-R\le T(x)\le t\le t(q)\) before that, it never leaves the chart: the region \(J^-(q)\cap J^+(\Gamma)\) of the statement lies in \(\{|x|<R\}\).

\textbf{Thickness.} Let \(F=(t,x)\) be in that region, \(a=|x|^2-t^2\), \(y=t-x_\parallel\). From the graph bound at the projection and \(t\ge T(x)\), \(y\ge-Ch\). Also \(a\ge-3\lambda^2Rh\): if \(a<0\) then \(t>|x|\), \(P\ll F\preceq q\), and the reverse triangle inequality in the convex chart gives \(-a=\mathcal D(P,F)\le\mathcal D(P,q)\). Now \eqref{eq:thr3.1p} for \(F\) and \(q\) holds with error \(CR^2(|a|+R|y|+h^2)\), and \(\mathcal D(F,q)\ge0\). If \(y>0\), absorbing as before gives \(y\le C_\lambda h\) and \(a\le C_\lambda Rh\); if \(y\le0\), then \(|y|\le Ch\) and the same inequality gives \(a\le C_\lambda Rh\). Finally \(|w|^2=a+y(t+x_\parallel)\le C_\lambda Rh\). Thus the region lies in the box \[|x_\parallel|\le R,\qquad|t-x_\parallel|\le C_\lambda h,\qquad|w|\le C_\lambda\sqrt{Rh},\] of volume \(\le C_\lambda(Rh)^{D/2}\).

\textbf{The diamond.} For \(\epsilon>0\) small, \(I^+(P)\cap I^-(q)\) contains the box \(\lambda R/3<x_\parallel<2\lambda R/3\), \(\lambda h/3<t-x_\parallel<2\lambda h/3\), \(|w|<\epsilon\lambda\sqrt{Rh}\): there \(\eta(F,F)\) and \(\eta(q-F,q-F)\) are \(\ge(2/9-\epsilon^2)\lambda^2Rh\), the error in \(\mathcal D(F,q)\) is \(O_\lambda(R^3h)\) by \eqref{eq:thr3.1}, and the time differences have the right signs. Its volume is \(\ge c_\lambda(Rh)^{D/2}\), the volume density being bounded above and below. This proves the lemma with \(q_j=q\) for the sequence \(h_j\downarrow0\).
\end{proof}

\begin{proposition}[A jump lives on a light ray]\label{prop:thrN} Under (B), in any dimension, if \(\tau^{*+}(P)>\tau^*_-(P)\) at \(P\in\mathcal R^\circ\), then there are a null geodesic segment \(\gamma:I_0=(-\ell,\ell)\to\mathcal R^\circ\) with \(\gamma(0)=P\) and numbers \(a<b\) with \begin{equation}\tau^*_-(\gamma(u))<a<b<\tau^{*+}(\gamma(u))\qquad(u\in I_0),\label{eq:thr3.2}\end{equation} that is, on the whole segment.
\end{proposition}

Compare De Filippis and Mingione~\cite{DFM26}, Theorem~1.11, where integrability of the boost of a graph excludes light segments outside a set of controlled Hausdorff dimension.

\begin{proof} Fix \(a\) strictly between the envelopes at \(P\) and let \(\Gamma_a\) be the boundary of the interior of \(\{\bar s>a\}\). In a chart box around \(P\) that is taller than wide, it is a local achronal graph through \(P\): \(I^+(Z)\subset\{\bar s>a\}\) for every \(Z\) with \(\bar s(Z)>a\), so the interior contains \(I^+(P)\) near \(P\), its complement contains \(I^-(P)\), and every vertical meets \(\Gamma_a\) exactly once. Suppose \(\Gamma_a\) contains no null segment with \(P\) in its interior, and take \(q_j\to P\) from Lemma~\ref{lem:thrG}, say in \(I^+(P)\). On \(W_j=I^+(P)\cap I^-(q_j)\) the values of \(\bar s\) lie in \([\tau^{*+}(P),\tau^{*+}(q_j)]\). Let \(E_j\) be the arcs meeting \(W_j\). Each of them crosses all levels of \((a,\tau^{*+}(P))\) in \(J^-(q_j)\cap J^+(\Gamma_a)\) before entering \(W_j\). By \eqref{eq:thr1.2} and (B), \begin{align*}
(\tau^{*+}(P)-a)\,\Pi(E_j)&\le\mu\big(J^-(q_j)\cap J^+(\Gamma_a)\big)\le C\,\tfrac Mm\,\mu(W_j)\\
&\le C\,\tfrac Mm\,(\tau^{*+}(q_j)-\tau^{*+}(P))\,\Pi(E_j).
\end{align*} Upper semicontinuity of \(\tau^{*+}\) makes the right-hand factor tend to \(0\), a contradiction since \(\Pi(E_j)>0\) (because \(\mu(W_j)>0\)). The past case uses \(\tau^*_-\). So each \(\Gamma_a\) contains a null segment through \(P\). For \(a_1<a_2\) in the gap, \(\Gamma_{a_2}\) lies above \(\Gamma_{a_1}\) and below the future cone of \(P\), so a short future null piece of \(\Gamma_{a_1}\) from \(P\) lies on \(\Gamma_{a_2}\), and achronality forces the same direction; symmetrically for a short past piece of \(\Gamma_{a_2}\). So the future piece of \(\Gamma_{a_1}\) from \(P\) lies on \(\Gamma_{a_2}\), the past piece of \(\Gamma_{a_2}\) lies on \(\Gamma_{a_1}\), and both lie on one null geodesic \(\gamma\) through \(P\), which we parametrize on \((-\ell,\ell)\) with \(\gamma(0)=P\). On \(\Gamma_{a_1}\), \(\tau^*_-\le a_1\): if \(y\ll Z\) with \(\bar s(y)>a_1\), then \(I^+(y)\subset\operatorname{int}\{\bar s>a_1\}\) contains \(Z\). On \(\Gamma_{a_2}\), \(\tau^{*+}\ge a_2\): if \(z\gg Z\), \(I^-(z)\) meets \(\operatorname{int}\{\bar s>a_2\}\). Hence \(\tau^*_-\le a_1<a_2\le\tau^{*+}\) at every point of \(\gamma\), and choosing \(a<b\) strictly between \(a_1\) and \(a_2\) gives \eqref{eq:thr3.2}.
\end{proof}

This is the only place where the geometry of a discontinuity enters. It uses (B) through \(\mu\asymp\mathrm{vol}\); it does not use the weak equation nor \(S=0\).

\subsection{Continuity up to dimension four}

\begin{proof}[Proof of Theorem~\ref{thm:thr}(a), continuity] Suppose \eqref{eq:thr3.2} holds. Choose on \(\gamma\), in the future order, a short closed interval \(I\subset I_0\) and two points \(q_1,q_2\in\gamma(I_0)\) after it, all in one convex normal neighborhood; \(I\) is taken close to \(q_1\) and so short that the shifted points \(\gamma(u-A\lambda_0^2)\) used below still lie in \(\gamma(I_0)\).

The points \(q_1\) and \(q_2\) have different roles: the optical coordinates are centered at \(q_1\), and the extra segment up to \(q_2\) excludes conjugacy to \(q_1\) when we extend the chart backwards in Step 2.

\emph{Optical coordinates.} Let \(q(v)\) be a short future timelike curve with \(q(0)=q_1\) and put \(\Psi(u,v,\theta)=\exp_{q(v)}(-u\,L(v,\theta))\), \(L\) a past null direction normalized by a frame along \(q\), \(\theta\in\mathbb R^k\) an angular chart around the direction of \(\gamma\). Then \(\gamma(u)=\Psi(u,0,0)\) (with this convention \(\gamma(I)\) corresponds to \(u<0\)), \(\partial_u\) is future null, \(dv\) is a future null covector, \(g_{uu}=g_{u\theta}=0\) and \(g(\partial_u,\partial_v)>0\) is constant on each generator (Gauss lemma). Since \(\partial_v=q'(0)\) is future timelike at \(q_1\), shrinking the neighborhood (taking \(I\) close to \(q_1\)) makes \(\partial_v\) future timelike, with \(g_{vv}\ge c>0\), on \(\Psi(I'\times[0,2\delta_0]\times\{|\theta|\le\lambda_0\sqrt{\delta_0}\})\), where \(I'\supset I\) is a slightly larger closed interval of the same kind. The constants are chosen in this order: \(I'\) (which fixes \(c\) and the bound \(C\) on the terms in \(|\theta|^2\), that is on \(-g_{\theta\theta}\) and \(2g_{v\theta}^2/g_{vv}\)), then \(A>C/(2c)\), then \(\lambda_0\) so small that \(u-A\lambda_0^2\in I'\) for all \(u\in I\); so every affine segment of Step 1, from \(\Psi(u-A\lambda^2,0,0)\) to \(\Psi(u,v,\theta)\), lies in this domain. All boxes below are taken with \(\delta\le\delta_0\). Near \(I\) the Jacobian of \(\Psi\) is bounded above and below. Put \begin{align*}
\mathcal B_\delta&=\{u\in I,\ \delta<v<2\delta,\ |\theta|<\lambda_0\sqrt\delta\},\\
D_{\delta,\lambda}&=\{u\in I,\ \delta<v<2\delta,\ \tfrac12\lambda\sqrt\delta<|\theta|<\lambda\sqrt\delta\}.
\end{align*}

\emph{Step 1: the shift \(\lambda^2\).} There are \(A,\lambda_0>0\) such that for \(0<\lambda\le\lambda_0\), \(\delta\le v\le2\delta\), \(|\theta|\le\lambda\sqrt\delta\), \begin{equation}\gamma(u-A\lambda^2)\ll\Psi(u,v,\theta).\label{eq:thr4.1}\end{equation} Indeed the affine segment in coordinates has velocity \(A\lambda^2\partial_u+v\partial_v+\theta^i\partial_{\theta^i}\); \(g_{uu}=g_{u\theta}=0\), \(g_{uv}\ge c\), \(g_{vv}>0\), and the mixed term is absorbed by \(2|g_{v\theta}v\theta|\le\frac12g_{vv}v^2+C|\theta|^2\); so its square is at least \(2cA\lambda^2v-C|\theta|^2\ge(2cA-C)\lambda^2\delta>0\) for \(A>C/(2c)\), and \(dv>0\) makes it future directed. Hence \(\bar s\ge\tau^{*+}(\gamma(u-A\lambda^2))>b\) on \(\mathcal B_\delta\).

\emph{Step 2: few arcs reach the box.} A visiting arc must cross the whole level interval \((a,b)\) before it reaches the box. We confine that earlier part of every such arc to one thin tube and apply the crossing inequality there; this is why the chart must extend backwards beyond the box. Let \(E_\delta\) be the arcs meeting \(\mathcal B_\delta\). Then \begin{equation}\Pi(E_\delta)\le C\delta^{1+k/2}.\label{eq:thr4.2}\end{equation} An arc of \(E_\delta\) passing \(Y\in\mathcal B_\delta\) has, for \(a<h<b\), its point \(Z=X_\gamma(h)\) before \(Y\), and \(Z\notin I^-(q_2)\) since \(\tau^*_-(q_2)<a\). Limits of such sub-arcs \(Z\to Y\) as \(\delta\to0\) are causal curves from a point outside \(I^-(q_2)\) to \(\gamma(\bar I)\); appending \(\gamma\) up to \(q_2\) gives an achronal curve, hence a piece of the past extension of \(\gamma\). Continue this extension to \(\Sigma_0\), and let \(K\) be the part of it, up to the end of \(\gamma(\bar I)\), that lies outside the open set \(I^-(q_2)\). It is a compact segment, and it contains all these limits. No point of \(K\) is conjugate to \(q_1\) (the ray stays achronal up to \(q_2\), strictly beyond \(q_1\)), so \(\Psi\) is a local diffeomorphism near \(K\), injective on \(K\), hence (compactness) a chart on a tube \(\mathcal T\) around \(K\). If, along \(\delta_j\to0\), some sub-arc left \(\mathcal T\), a limit of these sub-arcs (parametrized by \(T\), with uniformly bounded normalized velocities) would be a limit curve as above not contained in \(K\), a contradiction; so all these sub-arcs lie in \(\mathcal T\) for small \(\delta\). There \(v(Z)\ge0\) (otherwise \(Z\preceq q(v(Z))\ll q_1\)), so \(0\le v\le2\delta\) along the sub-arc, and for causal \(H\) with \(dT(H)=1\), \(|d\theta(H)|^2\le C\,dv(H)\); by Cauchy--Schwarz over a time interval of length \(\le1\), \(|\theta(Z)-\theta(Y)|\le C\sqrt\delta\). So every arc of \(E_\delta\) spends the levels \((a,b)\) in \(\{0\le v\le2\delta,|\theta|\le C\sqrt\delta\}\), of \(\mu\)-mass \(\le C\delta^{1+k/2}\), and \eqref{eq:thr1.2} gives \eqref{eq:thr4.2}.

\emph{Step 3: flux upper bound.} Let \(O\) be a causally convex neighborhood of the boxes inside the chart. For each arc, \(\gamma^{-1}(O)\) is an interval on which \(v\circ\gamma\) is non-decreasing, so, even if the arc leaves the angular window and comes back, \[\int_{\gamma^{-1}(\mathcal B_\delta)}(v\circ\gamma)'\,dr\le\int_{\gamma^{-1}(O)}\mathbf 1_{(\delta,2\delta)}(v\circ\gamma)\,(v\circ\gamma)'\,dr\le\delta .\] With \(J=\int\gamma_\#(\dot\gamma\,dr)\,d\Pi\) and \eqref{eq:thr4.2}, \begin{equation}\int_{\mathcal B_\delta}dv(dJ)\le\delta\,\Pi(E_\delta)\le C\delta^{2+k/2}.\label{eq:thr4.3}\end{equation}

\emph{Step 4: flux lower bound in an annulus.} In~\eqref{eq:thr4.3} the extra factor \(\delta\) is the total range of \(v\) available to a visiting arc. For \(k\ge1\) fix \(\lambda\) before sending \(\delta\) to zero. The angular volume of the annulus is of order \((\lambda\sqrt\delta)^k\); divided by it, the vertical variation of \(\tau^*\) is at most of order \(\lambda^2\), because two integrals of \(B\) over translated intervals cancel on their overlap. Cauchy--Schwarz bounds the flux from below by the squared volume divided by this variation, which leaves \(\lambda^{k-2}\) in units of \(\delta^{2+k/2}\).

Let \(S=\tau^{*+}\circ\Psi\); since \(\partial_v\) is future timelike on the boxes, \(S\) is non-decreasing on verticals and \(p(\partial_v)>0\) for future timelike \(p\). Let \(B(u)=\tau^{*+}(\gamma(u))\), a bounded non-decreasing function. Integrating \(\partial_vS\) (absolutely continuous part) on verticals, using \eqref{eq:thr4.1} at \(v=\delta\) and upper semicontinuity at \(v=2\delta\) (\(\limsup S(u,2\delta,\lambda\sqrt\delta\xi)\le B(u)\), reverse Fatou), \begin{equation}\limsup_{\delta\to0}\frac{1}{(\lambda\sqrt\delta)^k}\int_{D_{\delta,\lambda}}\partial_vS\le C\int_I\big(B(u)-B(u-A\lambda^2)\big)du\le C'\lambda^2.\label{eq:thr4.4}\end{equation} For \(p=d\tau^*\) timelike, \(dv(A(p))\ge c_0/p(\partial_v)\) near \(I\) (\(c_0=\frac12\) when \(dv(\partial_v)=1\)) (in an orthonormal frame adapted to \(\partial_v\), \(q(p)\le2p_0(p_0-|\vec p|)\) and \(g^{-1}(dv,p)\ge c(p_0-|\vec p|)\)). The singular part of \(J\) is causal, so it only adds to \(dv(dJ)\). By (B) and Cauchy--Schwarz, \begin{equation}\int_{\Psi(D_{\delta,\lambda})}dv(dJ)\ \ge\ c\,\frac{|D_{\delta,\lambda}|^2}{\int_{D_{\delta,\lambda}}\partial_vS}\ \ge\ c'\lambda^{k-2}\,\delta^{2+k/2}\label{eq:thr4.5}\end{equation} for \(\delta\) small depending on \(\lambda\), with \(c'\) independent of \(\lambda\).

\emph{Step 5: counting.} For \(k=1\) (\(D=3\)), one \(\lambda<c'/C\) contradicts \eqref{eq:thr4.3}. For \(k=2\) (\(D=4\)), \(N>C/c'\) disjoint annuli \(\lambda_j=2^{-j}\lambda_0\), and \(\delta\) small for all of them, contradict \eqref{eq:thr4.3}. For \(k=0\) (\(D=2\)) there is no angle, and \(D_{\delta,\lambda}\) is replaced by \(I\times(\delta,2\delta)\): \eqref{eq:thr4.1} holds with any shift \(\varepsilon>0\) in place of \(A\lambda^2\), so the left side of \eqref{eq:thr4.4} is \(o(1)\) and \eqref{eq:thr4.5} gives a flux \(\gg\delta^2\), again contradicting \eqref{eq:thr4.3}. Hence \eqref{eq:thr3.2} is impossible, the envelopes coincide in \(\mathcal R^\circ\), and \(\tau^*\) is continuous there; Lemma~\ref{lem:thrF} gives continuity up to the faces.
\end{proof}

For \(k\ge3\), \(\sum_j\lambda_j^{k-2}<\infty\) and the argument stops. The example of Theorem~\ref{thm:thr}(b) shows that it must.

\paragraph{H\"older continuity in dimension two (Theorem~\ref{thm:thr}(a)).}

\emph{Idea.} In null coordinates \(u=t+x\), \(v=t-x\) of the conformal cover, levels are graphs that meet every null line. Instead of doubling a square, double only the null width \(U\) and follow the two branches of a middle level: at each doubling one of two averages grows by a fixed factor, and the \emph{product} of the two averages ignores which branch is active.

\emph{Global null coordinates.} Pass to the universal cover \(\tilde{\mathcal R}\) of the slab. Each of the two null foliations is transverse to the faces; label each leaf by its intersection with the lift of \(\Sigma_0\), in its order. This gives global null coordinates \((u,v)\) with \(g=\Omega^2du\,dv\), and \(\Omega^{\pm1}\) bounded on a compact fundamental domain, hence everywhere by periodicity. Lift each arc from its starting point in a fixed half-open period of the lift of \(\Sigma_0\), and sum the resulting measure over the deck translates. Causal arcs have bounded speed in the adapted time, so only finitely many translates contain arcs that meet a given compact box, and \eqref{eq:thr1.1} and the current identities hold on compact boxes. Extend \(s\) by \(0\) before \(\Sigma_0\) and by \(1\) after \(\Sigma_1\) (still monotone), so that the null segments used at the end may leave the slab.

\begin{proof}[Proof of Theorem~\ref{thm:thr}(a), H\"older part] Put \(d\mu=(w/2)\,du\,dv\), \(m\le w\le M\) (constants of the chart included). In dimension 2, \(S=0\) (Theorem~\ref{thm:cu5-9}) and the arcs of Theorem~\ref{thm:cuR} give the current densities \(j^u=w/(4s_u)\), \(j^v=w/(4s_v)\) and, on the simply connected cover, a potential \(y\) with \(-y_v=j^u\), \(y_u=j^v\): \(y\) is non-decreasing in \(u\), non-increasing in \(v\), and \(s_u(-y_v)=s_vy_u=w/4\) a.e., where \(s=\tau^*\) (continuous by the first part of the proof). Take two points \((\pm r,0)\), \(d=s(r,0)-s(-r,0)>0\), a level \(a\) in the middle third of \([s(-r,0),s(r,0)]\), and for \(U\ge r\) the smallest heights \(V_\mp(U)>0\) with \(s(-U,V_-(U))=a=s(U,-V_+(U))\). Put \[P(U)=\int_0^1\big[s(U,tV_-(U))-a\big]dt,\qquad Q(U)=\int_0^1\big[a-s(-U,-tV_+(U))\big]dt,\] both non-decreasing in \(U\) and in \([d/3,1]\). Let \(V=V_-(2U)\), \(W=V_+(2U)\), \(B=[-2U,2U]\times[-W,V]\), assume \(V\ge W\), and \(R=[U,2U]\times[0,V]\). An arc that visits \(R\) at a level \(h>a\) stays in \(B\) between the levels \(a\) and \(h\), since \(s\le a\) on the two sides of \(B\) through which it can enter. So \((h-a)^2=2\int_a^h(t-a)\,dt\le2\int_0^1\mathbf 1_B(X_\gamma(t))\,(t-a)_+\,dt\). Integrate this along each arc with respect to its increment in \(u\) during its visits to \(R\), and then over the arcs. On the left this gives the \(u\)-component of the current, of density \(-y_v\). On the right the total increment is at most \(U\) per arc, and \eqref{eq:thr1.1} converts the remaining integral over the levels into an integral against \(\mu\): \[\int_R(s-a)^2(-y_v)\,du\,dv\le2U\int_B(s-a)_+\,d\mu\le8MU^2V\,P(2U).\] By monotonicity \(\int_R(s-a)\ge UV\,P(U)\) and \(\int_Rs_u\le V\,[P(2U)-P(U)]\). Cauchy--Schwarz with \(s_u(-y_v)=w/4\ge m/4\) gives \[[P(2U)-P(U)]\,P(2U)\ge\frac m{32M}P(U)^2,\] and the case \(W\ge V\) gives the same for \(Q\). With \(\lambda=\tfrac12\big(1+\sqrt{1+m/(8M)}\big)>1\), in all cases \(P(2U)Q(2U)\ge\lambda P(U)Q(U)\). The boxes stay interior while \(4U\le c_0d^{1/\alpha}\): by Lemma~\ref{lem:thrF} the level \(a\) is at distance \(\ge c_0d^{1/\alpha}\) from the faces, and every horizontal line \(\{v=c\}\), \(-W\le c\le V\), meets the level \(a\) between \(u=-2U\) and \(u=2U\), so every point of \(B\) is within coordinate distance \(4U\) of the level; no bound on \(V/U\) is needed. Since \(PQ\le1\), iterating gives \(d\le3\sqrt\lambda\,(r/r_*)^\beta\) with \(\beta=\ln\lambda/(2\ln2)\) and \(r_*=c_0d^{1/\alpha}/4\), i.e.~\(|s(r,0)-s(-r,0)|\le Cr^\theta\), \(\theta=\alpha\beta/(\alpha+\beta)\). The other null family is symmetric; two moves join any two points.
\end{proof}

\emph{Remark.} The proof does not extend to \(D\ge3\): the two vertices no longer bound the past of the whole box, and transverse coordinates spread at the scale \(\sqrt{UV}\). Uniform H\"older bounds for \(D=3,4\) are proved by a different argument in Theorem~\ref{thm:thrHol}.

\paragraph{Critical integrability (Proposition~\ref{prop:thrL}).}

\begin{proof}[Proof of Proposition~\ref{prop:thrL}] If \(\tau^*\) is discontinuous, \eqref{eq:thr3.2} holds. \emph{Null Fermi coordinates.} Take along \(\gamma\) a parallel frame \((L,\mathsf n,E_i)\) with \(L=\dot\gamma\), \(g(L,\mathsf n)=1\), \(g(\mathsf n,\mathsf n)=1\), \(g(E_i,E_j)=-\delta_{ij}\), the other products \(0\), and \((u,v,z)\mapsto\exp_{\gamma(u)}(v\,\mathsf n+z^iE_i)\). On \(\gamma\) the metric is \(2\,du\,dv+dv^2-|dz|^2\) and its first derivatives vanish, so \(g=2\,du\,dv+dv^2-|dz|^2+O(v^2+|z|^2)\). The segment from \(\gamma(u-A)\) to \((u,\delta,z)\) has velocity \((A,\delta,z)\) and square \(\ge2A\delta+\delta^2-|z|^2-C(\delta^2+|z|^2)(A^2+\delta^2+|z|^2)>0\) for a fixed small \(A\), \(|z|\le c\sqrt\delta\) with \(c\) small, and \(\delta\) small. So for a short closed \(I\subset I_0\): \(\gamma(u-A)\ll(u,v,z)\) for \(\delta\le v\le2\delta\) and, symmetrically, \((u,v,z)\ll\gamma(u+A)\) for \(-2\delta\le v\le-\delta\). Hence \(\tau^*>b\) a.e. on the first open set and \(\tau^*<a\) a.e. on the second. On a.e. vertical the \(W^{1,1}\) representative is absolutely continuous, so (by continuity on the vertical, the strict inequalities a.e. becoming wide ones) it is \(\ge b\) on \(v\in(\delta,2\delta)\) and \(\le a\) on \(v\in(-2\delta,-\delta)\), and its variation there is at least \(b-a\). With \(U_\delta=I\times[-2\delta,2\delta]\times\{|z|\le c\sqrt\delta\}\), \[|U_\delta|\asymp\delta^{D/2},\qquad\int_{U_\delta}|d\tau^*|\ge c_1(b-a)\,\delta^{D/2-1}.\] But for \(F=|d\tau^*|\in L^{p,q}\), \(p=D/2>1\), \(1\le q<\infty\) (the case \(0<q<1\) reduces to \(q=1\) since \(L^{p,q}\subset L^{p,1}\)): \(\int_UF\le\int_0^{|U|}F^*\le C_{p,q}|U|^{1-1/p}\big(\int_0^{|U|}[t^{1/p}F^*(t)]^q\tfrac{dt}t\big)^{1/q}=o(|U|^{1-1/p})\) as \(|U|\to0\) (H\"older in \(dt/t\)), a contradiction.
\end{proof}

The sharpness stated in Proposition~\ref{prop:thrL} is step~6 of the proof of Theorem~\ref{thm:thr}(b), at the end of this section.

\subsection{The size of the discontinuity set}
Let \(\operatorname{Disc}\tau^*=\{x\in\mathcal R^\circ:\tau^{*+}(x)>\tau^*_-(x)\}\), the set where every monotone representative is discontinuous (\S\ref{sec:env}). Under (B) it is empty for \(D\le4\) (Theorem~\ref{thm:thr}(a)) and \(\mathcal H^{D-1}\)-null in general (Corollary~\ref{cor:bvJ}(a)). Hausdorff measures are taken for an auxiliary Riemannian metric; the statements do not depend on it.

\begin{theorem}[Size of the discontinuity set]\label{thm:thrH} Assume (B), \(D\ge3\), and \(|d\tau^*|\in L^p_{\mathrm{loc}}(\mathcal R^\circ)\) for some \(1\le p<D/2\). Then \[\mathcal H^{D+1-2p}(\operatorname{Disc}\tau^*)=0 .\] In particular, by Theorem~\ref{thm:bvW} (\(p=1+\varepsilon\), after decreasing \(\varepsilon\) so that \(0<\varepsilon<\frac D2-1\)), \(\mathcal H^{D-1-2\varepsilon}(\operatorname{Disc}\tau^*)=0\) under (B) alone. (For \(|d\tau^*|\in L^{D/2,q}_{\mathrm{loc}}\), \(q<\infty\), the set is empty: Proposition~\ref{prop:thrL}.)
\end{theorem}

\begin{corollary}\label{cor:thrH} (i) Every point of \(\operatorname{Disc}\tau^*\) is an interior point of a null geodesic segment contained in \(\operatorname{Disc}\tau^*\); so \(\operatorname{Disc}\tau^*\) is either empty or of Hausdorff dimension \(\ge1\). (ii) For \(5\le D'\le D\), the product of the example of Theorem~\ref{thm:thr}(b) in dimension \(D'\) with a flat torus \(\mathbb T^{D-D'}\) of volume one satisfies (B), has \(|d\tau^*|\in L^p\) for every \(p<D'/2\), and \[\dim_{\mathcal H}\operatorname{Disc}\tau^*=D+1-D'.\] So the exponent of Theorem~\ref{thm:thrH} is attained in the limit \(p\uparrow D'/2\), and every integer dimension \(1,\dots,D-4\) occurs.
\end{corollary}

\emph{Idea.} A discontinuity point sits on a light ray along which the envelopes stay apart (Proposition~\ref{prop:thrN}). In null Fermi coordinates around the ray, \(\tau^*\) climbs by a fixed amount across a box of length \(r\), null thickness \(r^2\) and transverse radius \(r\): this is the box of Proposition~\ref{prop:thrL} with \(\delta=r^2\), whose longitudinal interval is shortened to length \(2r\) so that it fits in a ball of radius \(Cr\). Its volume is \(r^{D+1}\) and the climb costs \(\int|d\tau^*|\gtrsim r^{D-1}\); Hölder turns this into \(\int|d\tau^*|^p\gtrsim r^{D+1-2p}\), and the density theorem for \(L^1\) functions concludes. The structure, and the use of the density theorem, follow De Filippis and Mingione's proof of their Theorem 1.11 (light segments of spacelike graphs, exponent \(n-q/2\))~\cite[\S7]{DFM26}; here the box is anisotropic in three ways (along, across in the null direction, and transversally), which is why the exponent is \(D+1-2p\) and not \(D-p\). (Their Theorem 1.11 has two ranges: \(\mathcal H^{n-q/2}\)-null light segments for \(1\le q<n-1\), no light segments for \(q\ge n-1\).)

\begin{proof}[Proof of Theorem~\ref{thm:thrH}] Fix \(P\in\operatorname{Disc}\tau^*\). \emph{Step 1.} By Proposition~\ref{prop:thrN} there are a null geodesic segment \(\gamma:(-\ell,\ell)\to\mathcal R^\circ\) with \(\gamma(0)=P\) and \(a<b\) with \eqref{eq:thr3.2}. \emph{Step 2.} Take null Fermi coordinates \((u,v,z)\in\mathbb R\times\mathbb R\times\mathbb R^{D-2}\) along \(\gamma\) as in the proof of Proposition~\ref{prop:thrL}: \(g=2\,du\,dv+dv^2-|dz|^2+O(v^2+|z|^2)\). As there, there are \(A>0\), \(c_0>0\), \(\delta_0>0\) (depending on \(P\)) with \(2A<\ell\) such that for \(|u|\le A\), \(0<\delta\le\delta_0\) and \(|z|\le c_0\sqrt\delta\): \(\gamma(u-A)\ll(u,v,z)\) when \(\delta\le v\le2\delta\), and \((u,v,z)\ll\gamma(u+A)\) when \(-2\delta\le v\le-\delta\). Since \(x\ll y\) implies \(\tau^{*+}(x)\le\tau^*_-(y)\), every monotone representative is \(>b\) on the first set and \(<a\) on the second. \emph{Step 3.} For \(0<\varrho\le\min(A,\sqrt{\delta_0})\) let \(Q_\varrho=\{|u|<\varrho,\ |v|<2\varrho^2,\ |z|<c_0\varrho\}\) (\(\delta=\varrho^2\)). By Theorem~\ref{thm:bvW}, \(\tau^*\in W^{1,1}_{\mathrm{loc}}\), so on a.e. line \(\{(u,\cdot,z)\}\) it is absolutely continuous; it is \(\ge b\) on \(v\in(\varrho^2,2\varrho^2)\) and \(\le a\) on \(v\in(-2\varrho^2,-\varrho^2)\), so \(\int|\partial_v\tau^*|\,dv\ge b-a\). Integrating in \((u,z)\) and comparing the chart with the Riemannian metric, \begin{gather*}
\int_{Q_\varrho}|d\tau^*|\,d\mathrm{vol}\ge c_1(b-a)\,\varrho^{1+(D-2)}=c_1(b-a)\,\varrho^{D-1},\\
\mathrm{vol}(Q_\varrho)\le C_1\varrho^{1+2+(D-2)}=C_1\varrho^{D+1}.
\end{gather*} By Hölder, \(\int_{Q_\varrho}|d\tau^*|^p\ge\big(\int_{Q_\varrho}|d\tau^*|\big)^p\mathrm{vol}(Q_\varrho)^{1-p}\ge c_2\,\varrho^{p(D-1)-(p-1)(D+1)}=c_2\,\varrho^{D+1-2p}\), and \(Q_\varrho\subset B_{C_2\varrho}(P)\). Hence \[\limsup_{\varrho\to0}\varrho^{-(D+1-2p)}\int_{B_\varrho(P)}|d\tau^*|^p>0 .\] \emph{Step 4.} Put \(s=D+1-2p\); \(1\le p<D/2\) gives \(1<s\le D-1<D\). For \(F\in L^1_{\mathrm{loc}}(\mathbb R^D)\) and \(0\le s<D\), the set \(\{x:\limsup_{\varrho\to0}\varrho^{-s}\int_{B_\varrho(x)}|F|>0\}\) is \(\mathcal H^s\)-null (\cite[\S2.4.3]{EG15}; \cite[2.10.19(3)]{Fed69}). Apply it with \(F=|d\tau^*|^p\) in countably many charts covering \(\mathcal R^\circ\), on which the Riemannian and Euclidean balls and Hausdorff measures are comparable. By Step 3, \(\operatorname{Disc}\tau^*\) is contained in that set.
\end{proof}

The constants of Steps 2--3 depend on \(P\); the density theorem needs no uniformity.

\begin{proof}[Proof of Corollary~\ref{cor:thrH}] (i) Step 1: every point of \(\gamma(-\ell,\ell)\) lies in \(\operatorname{Disc}\tau^*\). (ii) Let \((\rho',\tau',J')\) be the example of Theorem~\ref{thm:thr}(b) on \([-2,2]\times\mathbb T^{D'-1}\) and put \(\rho=\rho'\otimes1\), \(\tau=\tau'\otimes1\), \(J=J'\otimes\mathrm{vol}_{\mathbb T^{D-D'}}\) on \([-2,2]\times\mathbb T^{D-1}\). As in Step 8 of the proof of Theorem~\ref{thm:cu5-7}, \(J\in\mathscr J\) and \(b_J=A(\nabla\tau)\), so \(\tau=\tau^*\) by Theorem~\ref{thm:cuD}(iv) and Theorem~\ref{thm:Exist}; (B) holds; \(|d\tau|\in L^p\) for \(p<D'/2\) (Proposition~\ref{prop:thrL}). The envelopes of a function that does not depend on the torus variable are the lifted envelopes (essential suprema over products of small balls), so \(\operatorname{Disc}\tau\supset\gamma'\times\mathbb T^{D-D'}\), where \(\gamma'\) is the null segment of the example, and \(\dim_{\mathcal H}\operatorname{Disc}\tau\ge1+(D-D')\). Theorem~\ref{thm:thrH} with \(p<D'/2\) gives \(\dim_{\mathcal H}\le D+1-2p\) for every such \(p\), hence \(\le D+1-D'\).
\end{proof}

We do not expect Theorem~\ref{thm:thrH} to be optimal. Heuristically, summing the annulus count of Theorem~\ref{thm:thr}(a) over a family of rays \(\gamma\times K\) would exclude \(\dim K\ge D-4\), that is, total dimension \(D-3\) or more. This would need a bound on how often one trajectory is counted in the tubes of different rays, which we do not have; see Problem~\ref{prob:thr}(c).

\subsection{A jump in every dimension above four}

\textbf{Coordinates.} On \([-2,2]_t\times(\mathbb R/32\mathbb Z)^{k+1}_{x,z}\), \(k=D-2\ge3\), \(g=dt^2-dx^2-|dz|^2\), \(u=(t+x)/\sqrt2\), \(v=(t-x)/\sqrt2\), so \(g=2\,du\,dv-|dz|^2\). In the central chart, \(r=|z|\), \(a=v/r\), and for a function of \((u,v,r)\) with \(p=(p_u,p_v,p_r)\): \[q(p)=2p_up_v-p_r^2,\qquad p^\sharp=(p_v,p_u,-p_r),\qquad \operatorname{div}X=\partial_uX^u+\partial_vX^v+\big(\partial_r+\tfrac{k-1}r\big)X^r.\]

\paragraph{An exactly balanced oscillating profile.}

\emph{Idea.} The ansatz \(f=u-(r^2/v)\,b\) with \(b\) constant has a current that leaks radially outwards, which no density bounded on both sides can compensate at all scales. Let \(b\) oscillate in the variable \(\tau=\ln r-V\ln|v|\): a short steep descent of \(b\) reverses the radial current, and the exponent \(V\) is tuned so that over one period the transported density comes back to itself.

Fix \(b_*>0\) small and a smooth \(1\)-periodic \(b\) with \begin{equation}b_*\le b\le b_*+b_*^2,\qquad -4\le b'\le b_*^2,\qquad\min b'=-4\label{eq:thr7.1}\end{equation} (e.g.~\(b'=b_*^2-(4+b_*^2)\psi\) with \(\psi\) a periodized bump of maximum \(1\) and mean \(b_*^2/(4+b_*^2)\)). Put \(C=2b+b'\), \(c_*=\min C\) (so \(c_*\le 2b_*+2b_*^2-4\)), and \[I(V)=\int_0^1\frac{2+(k-2)C}{C-V}\,d\tau\qquad(V<c_*).\]

\begin{lemma}\label{lem:thrP} \(I\) has exactly one zero \(V\in(-5,c_*)\). With it, \[\mathcal H(\tau)=\frac1{C-V}\exp\Big(-\int_0^\tau\frac{2+(k-2)C}{C-V}\Big)\] is smooth, \(1\)-periodic, bounded above and below by positive constants, and solves \(((C-V)\mathcal H)'+(2+(k-2)C)\mathcal H=0\).
\end{lemma}

\begin{proof} \(I(-5)>0\) for \(b_*\) small: the integrand is \(\ge1/6\) where \(b'\ge-1/(k-2)\) and \(\ge-4(k-2)\) on the complement, of measure \(\le(k-2)b_*^2\) (mean of \(b'\) is \(0\)). Writing \(I(V)=(k-2)+[2+(k-2)V]\langle(C-V)^{-1}\rangle\), the bracket is negative near \(c_*\) and \(\langle(C-V)^{-1}\rangle\to\infty\) as \(V\uparrow c_*\) because \(C-c_*=O(|\tau-\tau_0|^2)\) at a minimum. At any zero, \(I'=(k-2)\big(\langle Q\rangle-\langle Q^2\rangle/\langle Q\rangle\big)<0\) with \(Q=(C-V)^{-1}\) non-constant, so the zero is unique. \(I(V)=0\) is exactly the periodicity of \(\mathcal H\).
\end{proof}

\textbf{Identity.} With \(T_b=b+Vb'\), \(G_0=a^2\mathcal H(\tau)\) and \(f_*=u-(r^2/v)\,b(\tau)\): \[(\partial_uf_*,\partial_vf_*,\partial_rf_*)=\big(1,\ T_b/a^2,\ -C/a\big),\quad a^2q(df_*)=2T_b-C^2,\quad\operatorname{div}\big(G_0(df_*)^\sharp\big)=0,\] for both signs of \(v\) (direct computation). Moreover \begin{equation}T_b\ge\tfrac12b_*,\qquad C^2\le\tfrac65T_b,\label{eq:thrTb}\end{equation} so \(G_0\,q(df_*)\) is bounded above and below. To prove \eqref{eq:thrTb} for \(b_*\le\frac1{10}\), recall that \(V<0\) and \(4-3b_*\le|V|<5\). If \(b'\ge0\), then \(b'\le b_*^2\), so \(T_b\ge b_*-5b_*^2\ge\frac12b_*\) and \(0\le C\le2b_*+3b_*^2\), whence \(C^2\le\frac35b_*\le\frac65T_b\). If \(b'=-\beta<0\), then \(T_b\ge b_*+(4-3b_*)\beta\). For \(\beta\le2b\) we have \(0\le C\le2b\), so \(C^2\le4b^2\le\frac65b_*\le\frac65T_b\); for \(\beta>2b\) we have \(|C|\le\beta\le4\), so \(C^2\le4\beta\le\frac65T_b\). The factor \((k-1)/r\) of the divergence is where the dimension enters: the radial balance needs \(2+(k-2)C\) to take both signs, which is impossible with this profile for \(k=2\).

\paragraph{The function.}

The shapes \(\beta,\varphi_0,h\) below are fixed before the small parameter \(b_*\); the function \(F_0\) and the constant \(d\) then scale with \(b_*\). We use an even smooth cut-off \(\beta\) with values in \([0,1]\), non-decreasing on \([0,\infty)\) (\(0\) on \(|s|\le\frac12\), \(1\) on \(|s|\ge1\)), \(\chi(s)=1-\beta(s/2)\); an odd smooth \(F_0\) with \(F_0'=b_*\varphi_0>0\), \(\varphi_0=1\) on \(|y|\le\frac14\), \(\varphi_0=y^{-2}\) on \(|y|\ge\frac12\), so that \(F_0(y)=\mathrm{sgn}(y)\,d-b_*/y\) for \(|y|\ge\frac12\) with \(d=b_*\int_0^\infty\varphi_0\in[2b_*,10b_*]\); a smooth \(h\ge0\), \(h\not\equiv0\), supported in \((-\frac14,\frac14)\) and positive exactly on an interval, with \(\|h\|_\infty\le2^{-12}\), \(\|h'\|_\infty\le10^{-6}\). Put \begin{gather*}
\lambda=h(u)/r,\qquad y=h(u)\,v/r^2=\lambda a,\qquad e=\mathrm{sgn}\,v,\\
p_0=1+e\,d\,h'(u),\qquad \tilde b=b_*+\beta(y)\big(p_0b(\tau)-b_*\big).
\end{gather*} The variable \(a\) locates a point relative to the cone and \(y\) locates it within the parabolic layer (Figure~\ref{fig:coretails} shows the regions at fixed \(u\)). The two formulas below meet at \(|y|=\frac12\); the transition up to \(|y|=1\) still belongs to the core when \(|a|\le1\). \[f_{\mathrm{loc}}=\begin{cases}u+v+h(u)\big[e d+\chi(a)\big(F_0(y)-ed\big)\big],&|y|\le\frac12,\\[2pt] u+v+e\,d\,h(u)-\chi(a)\,\dfrac{r^2}{v}\,\tilde b,&|y|\ge\frac12,\end{cases}\] \[f=u+v+\chi(16r)\chi(4v)\,(f_{\mathrm{loc}}-u-v),\qquad s=\frac{f+2\sqrt2}{4\sqrt2}.\] The two formulas agree to all orders at \(|y|=\frac12\); the first is smooth across \(v=0\) for \(r>0\) (\(\chi(a)=1\) near \(a=0\)). The perturbation is supported in \(|u|<\frac14\), \(r<\frac18\), \(|v|<\frac12\); near the faces \(s=(t+2)/4\).

\emph{Geometry of the construction.} Outside the double cone \(|v|\le2r\) around the null line \(\{z=0,v=0\}\), \(f=u+v+\chi(16r)\chi(4v)\,\mathrm{sgn}(v)\,d\,h(u)\), that is \(u+v+\mathrm{sgn}(v)\,d\,h(u)\) where the outer cut-offs equal \(1\): a jump of height \(2dh(u)\) across \(v=0\), smoothed inside the cone, at the parabolic scale \(|v|\sim r^2/h\) near the axis (``core'' \(|a|\le1\), \(|y|\le1\)) and by the oscillating profile in the two ``tails'' \(|a|\le1\), \(|y|\ge1\), where \(f=u+v+edh-p_0(r^2/v)\,b(\tau)\). The factor \(p_0\) in the tails is needed: the two edges of the layer are \(u+edh(u)\), of \(u\)-derivative \(p_0\). Figure~\ref{fig:coretails} shows these regions. The curves of Figure~\ref{fig:meet}(b) lie in the core, where \(F_0(y)=b_*y\): at fixed \(u\) with \(h=h(u)>0\) and for \(|\kappa|\le\frac14\), the level \(\{f=u+\kappa b_*h\}\) is \(v=\kappa b_*h\,r^2/(r^2+b_*h^2)\) near the axis; it reaches \(\{r=0,v=0\}\) for every such \(\kappa\).

\begin{figure}[t]\centering
\begin{tikzpicture}[x=3.1cm,y=1.5cm]
  \foreach \s in {1,-1}{
   \begin{scope}[yscale=\s]
    \fill[black!16] (0,0)--(1.25,1.25)--(1.25,2.5)--cycle;
    \fill[Clev!30] (0,0)--plot[domain=0:1,samples=40,variable=\r](\r,\r*\r)--(1.25,1.25)--(1.25,0)--cycle;
    \begin{scope}\clip (0,0)--plot[domain=0:1,samples=40,variable=\r](\r,\r*\r)--cycle;
     \foreach \j in {0,...,22}\draw[aux,samples=50,domain=.02:1,variable=\r]
        plot (\r,{exp(-(\j/4.5))*exp(-ln(\r)/4.5)});\end{scope}
    \draw[face] (0,0)--(1.25,1.25) (0,0)--(1.25,2.5);
    \draw[Clev,line width=.8pt] plot[domain=0:1,samples=40,variable=\r](\r,\r*\r);
   \end{scope}}
  \draw[ax] (0,-2.75)--(0,2.8) node[left]{$v$};\draw[ax] (0,0)--(1.5,0) node[below]{$r=|z|$};
  \draw[front] (0,-.045)--(0,.045);
  \draw[traj,-{Stealth[length=4pt]},line width=.8pt] plot[smooth] coordinates{(.68,-2.6)(.68,-1.36)(.65,-.8)(.59,-.4)(.55,0)(.59,.4)(.65,.8)(.68,1.36)(.68,2.6)};
  \node at (.22,2.2){exterior};\node at (.22,-2.2){exterior};
  \node[right] at (1.27,1.9){ring};\node[right] at (1.27,-1.9){ring};
  \node at (.98,.32){core};
  \draw (1,.06)--(1,-.06) node[below]{$h(u)$};
  \draw[aux] (.4,.27)--(1.38,.98) node[right,black]{tail ($b$ oscillates)};
  \node[right,Clev!80!black] at (1.27,.62){$|v|=r^2/h$};
  \draw[aux] (.93,.865)--(1.27,.66);
  \node[right] at (1.27,1.3){$|v|=r$};\node[right] at (1.27,2.5){$|v|=2r$};
  \node[left] at (-.05,1.5){$f=u+v+d\,h(u)$};\node[left] at (-.05,-1.5){$f=u+v-d\,h(u)$};
  \draw[{Stealth[length=4pt]}-{Stealth[length=4pt]}] (-.1,-1.2)--node[left]{jump $2d\,h(u)$ at $r=0$}(-.1,1.2);
\end{tikzpicture}
\caption{\textbf{The discontinuous example for $D\ge5$, near the null line $\{r=0,\ v=0\}$ at fixed $u$.} Fix $u$ with $h(u)>0$ and use $h(u)$ as the unit of length. Outside the cone $|v|=2r$, the function $f$ of \S\ref{sec:cuthr} equals $u+v\pm d\,h(u)$: it jumps by $2d\,h(u)$ across the axis point. In the core the jump is smoothed at the parabolic scale $|v|\sim r^2/h$. In the tails the profile $b$ oscillates; it is constant on the thin curves $\ln r-V\ln|v|=\mathrm{const}$ (drawn for $V=-4.5$; in the construction $V$ is the root given by Lemma~\ref{lem:thrP}, in $(-5,c_*)$). The rings only join the pieces. Dashed: projection of a characteristic to the $(r,v)$ plane, which crosses all the regions and avoids the axis (Lemma~\ref{lem:thrT}). The curves bounding the regions are exact, with different scales on the two axes; the characteristic is only sketched.}\label{fig:coretails}\end{figure}

\emph{Partition used below} (in this order of priority): exterior \(|a|\ge2\); rings \(1\le|a|\le2\), which contain \(\operatorname{supp}\chi'\); core \(|a|\le1\), \(|y|\le1\); tails \(|a|\le1\), \(|y|\ge1\). In the core and the tails \(\chi\equiv1\) and \(\chi'\equiv0\), so the terms carrying \(\chi'\) (for instance \((h'/r)\chi'R_0\) in \(\partial_up_v\), which is not \(O(\lambda/r)\) near the zeros of \(h\)) occur only in the rings, where they are bounded by \(C/r\) and integrated with the first estimate of \eqref{eq:thr7.2}, never with the factor \(\lambda\) of the core.

\emph{What has to be checked.} The function \(f\) is explicit, but the density is defined by transport: along each integral curve of \((df)^\sharp\) we solve \(\operatorname{div}(G(df)^\sharp)=0\) with \(G=1\) on \(\Sigma_0\), and the density is \(G\,q(df)\), up to a constant factor. Two things could go wrong near the axis \(r=0\). A curve could run into the axis, where \(f\) is singular; Lemma~\ref{lem:thrT} excludes this. And \(G\,q(df)\) could drift to \(0\) or to \(\infty\) along curves that come very close to the axis. To exclude this, we use that a curve crosses the regions of Figure~\ref{fig:coretails} in a fixed order, each at most once, and compare \(G\) in each region with an explicit multiplier. The delicate regions are the tails, where a curve can cross arbitrarily many periods of the profile; there the multiplier is \(a^2\mathcal H(\tau)\), which stays balanced because \(\mathcal H\) is periodic, and this is what the exponent \(V\) of Lemma~\ref{lem:thrP} was chosen for.

\paragraph{Causality.}

\begin{lemma}\label{lem:thrE} For \(b_*\) small: \(\frac9{10}\le p_u\le\frac{11}{10}\), \(\frac12\le p_v\le C(1+r^{-2})\), \(c\,p_v\le q(df)\le C\,p_v\) everywhere off the axis \(\Sigma=\{z=0\}\), and \(-a\,p_r\le\frac1{10}\) on \(|a|\le2\).
\end{lemma}

\begin{proof} We first differentiate the local formula, before the outer cut-offs \(\chi(16r)\chi(4v)\), whose derivatives are treated at the end. Exact gradients in the two regions: for \(|y|\le\frac12\) (with \(R_0=F_0(y)-ed\), so \(\chi'R_0\ge0\)) \[p_u=1+h'\big[ed+\chi(R_0+yF_0')\big],\quad p_v=1+\chi\lambda^2F_0'+\lambda\chi'R_0,\quad p_r=-\lambda\big[2\chi yF_0'+a\chi'R_0\big];\] for \(|y|\ge\frac12\), with \(\Delta=p_0b-b_*=O(b_*^2)\), \(T=\tilde b-y\beta'\Delta+V\beta p_0b'\), \(C_1=2\tilde b-2y\beta'\Delta+\beta p_0b'\), \begin{gather*}
p_u=p_0-\chi\big[\beta\,\partial_up_0\,(h/y)\,b+\beta'h'\Delta\big],\\
p_v=1+a^{-2}\big[\chi T-a\chi'\tilde b\big],\qquad p_r=-a^{-1}\big[\chi C_1-a\chi'\tilde b\big].
\end{gather*} With \(M_b=-\beta p_0b'\in[-2b_*^2,4+O(b_*)]\): \(T=b_*+O(b_*^2)+|V|M_b\), \(C_1=2b_*+O(b_*^2)-M_b\), hence \(b_*/2\le T\le25\), \(C_1^2\le\frac65T\), \(C_1\le Cb_*\); with \((x+y)^2\le\frac{11}{10}x^2+11y^2\) and \(1\le|a|\le2\) on \(\operatorname{supp}\chi'\), \(p_r^2\le\frac75p_v\). In \(|y|\le\frac12\), \(p_r^2\le Cb_*\,p_v\) (where \(\chi\) is not small, \(|\chi'|^2\le C\chi\) gives \(p_r^2\le Cb_*\chi\lambda^2F_0'\); where \(\chi\) is small, the term \(a\chi'R_0\) is \(O(b_*)\) and \(p_v\ge1\)) and \(-ap_r=O(b_*)\). The bounds on \(p_u\) use \(\|h'\|_\infty\) and \(\|h''\|_\infty\) (through \(\partial_up_0=e\,d\,h''\)), absorbed because \(h\) is fixed before \(b_*\). In the tails and rings the derivatives are \emph{not} small (\(p_v-1=p_0T_b/a^2\) is unbounded as \(a\to0\) at fixed \(u\)); only the weighted bounds above are used there. In the exterior \(|a|\ge2\) the perturbation is \(\chi(16r)\chi(4v)\,e\,d\,h(u)\); on the supports of the derivatives of the outer cut-offs, either \(r\ge\frac1{16}\), where \(|y|\le256\|h\|_\infty|v|\le\frac1{32}\) and the first formula applies, or \(|v|\ge\frac14\) and \(r\le\frac18\), where \(|a|\ge2\); there the formula is not oscillating and its first derivatives are \(O(b_*)\).
\end{proof}

\paragraph{Characteristics never reach the axis.}

Along an integral curve of \((df)^\sharp\), \(v\) increases (\(dv((df)^\sharp)=p_u>0\)); with a dot for \(d/dv\), \[\dot u=\frac{p_v}{p_u},\quad\dot r=-\frac{p_r}{p_u},\quad\dot a=\frac1r\Big(1+\frac{ap_r}{p_u}\Big)\ge\frac1{2r}\ (|a|\le2),\quad\dot y=\frac\lambda r\Big(1+\frac{2ap_r}{p_u}\Big)+\frac{h'ap_v}{rp_u}.\] In the tails \(\dot y\ge\lambda/(2r)\); in the core \(\dot y\ge\lambda/(2r)-C/r\). Hence the regions are crossed in the fixed order \(a<-2\), \(-2\le a\le-1\), (tail \(y\le-1\)), (core), (tail \(y\ge1\)), \(1\le a\le2\), \(a>2\), each at most once, and on every passage \begin{equation}\int_{|a|\le2}\frac{dv}r\le8,\qquad\int_{\mathrm{core}}\frac\lambda r\,dv\le C.\label{eq:thr7.2}\end{equation}
Indeed \(1/r\le2\dot a\) on \(|a|\le2\); and in the core \(\lambda/r\le2\dot y+2C/r\), where \(y\) changes by at most two and the first estimate controls the last term.

\begin{lemma}\label{lem:thrT} Every characteristic off \(\Sigma\) extends to both faces without meeting \(\Sigma\). 
\end{lemma}
\begin{proof} Where \(|a|>2\), \(p_r=0\) near the axis. In the rings and the core \(|\dot r/r|\le C/r\), resp. \(C\lambda/r\), integrable by \eqref{eq:thr7.2}. In a tail, \(|\dot r/r|\le C\lambda/r\le2C\dot y\) and \(y\) is monotone with bounded variation on the approach to \(v=0\) (approaching from \(v>0\) means going back in time, where \(y\ge1\) decreases; from \(v<0\), \(y\le-1\) increases). So \(\ln r\) stays bounded on the approach to \(v=0\). Going away from \(v=0\) the conclusion is immediate, since \(|a|\le1\) forces \(r\ge|v|\ge|v_{\mathrm{entry}}|\). The boundaries \(y=\pm1\) are crossed in one direction only, because the tail bound \(\dot y\ge\lambda/(2r)\) holds up to \(|y|=1\) (there \(|a|p_v\le C\lambda\) and \(\|h'\|_\infty\le10^{-6}\)). Off \(\Sigma\) the field is smooth and transverse to the slices \(\{t={\mathrm{const}}\}\), so the characteristic extends to both faces.
\end{proof}

\paragraph{The density and the uniform transport bound.}

Let \(G>0\) solve \(\operatorname{div}(G\,(df)^\sharp)=0\) off \(\Sigma\) with \(G=1\) on \(\Sigma_0\), i.e.~\(\frac{d}{dv}\ln G=-\square_gf/p_u\) along characteristics (Lemma~\ref{lem:thrT} makes this a global smooth definition off \(\Sigma\)). \textbf{Claim:} \(c\le G\,q(df)\le C\) off \(\Sigma\), uniformly. In each region choose a positive reference multiplier \(G_{\mathrm{ref}}\) with \(G_{\mathrm{ref}}q(df)\asymp1\); then \[\frac{d}{dv}\ln\frac G{G_{\mathrm{ref}}}=-\frac{\operatorname{div}(G_{\mathrm{ref}}(df)^\sharp)}{G_{\mathrm{ref}}\,p_u},\] and it suffices that the right side has integral bounded on every passage (the number of regions is at most seven; the references are never glued into a current). On each passage this integral bounds the change of \(\ln(G/G_{\mathrm{ref}})\), and at a change of region the two references have bounded ratio, since both are comparable to \(1/q(df)\) there.
\begin{itemize}
\item \emph{Exterior} \(|a|\ge2\): \(G_{\mathrm{ref}}=1\). Near the axis the formula does not depend on \(r\) and \(\square_gf=0\) where the outer cut-offs equal \(1\); on their supports the derivatives involved are bounded and the passage has bounded length.
\item \emph{Rings} \(1\le|a|\le2\): \(G_{\mathrm{ref}}=1\). The derivatives of the fixed profiles are bounded (with constants depending on the profile), \(\lambda\) is bounded where \(\beta'\ne0\), and the derivatives of \(a,\tau\) in \(r\) are \(O(1/r)\), so \(|\square_gf|\le C(1+1/r)\); the first bound of \eqref{eq:thr7.2}.
\item \emph{Core:} \(G_{\mathrm{ref}}=(1+\lambda^2)^{-1}\), since \(p_v\asymp1+\lambda^2\); \(|\partial_up_v|+|\partial_rp_r|+|p_r|/r\le C\lambda/r\) and, from \(\dot\lambda=(h'p_v+\lambda p_r)/(rp_u)\), \(|\frac d{dv}\ln G_{\mathrm{ref}}|=\frac{2\lambda}{1+\lambda^2}\big|\frac{h'p_v+\lambda p_r}{rp_u}\big|\le C\lambda/r\) (this also covers the zones where \(h\) vanishes); in the transition \(\frac12\le|y|\le1\), \(1/|a|\asymp\lambda\) and \(\lambda^2\le\|h\|_\infty\lambda/r\), so the profile terms are again \(\le C\lambda/r\). The second bound of \eqref{eq:thr7.2} concludes.
\item \emph{Tails:} \(G_{\mathrm{ref}}=G_0=a^2\mathcal H(\tau)\). Here \[\operatorname{div}(G_0(df)^\sharp)=p_0\big[\partial_vG_0+(\partial_r+\tfrac{k-1}r)(G_0C/a)\big]+\partial_up_0\Big[G_0\frac{T_b}{a^2}-\partial_v\big(G_0\tfrac{r^2}vb\big)\Big],\] whose first bracket vanishes by Lemma~\ref{lem:thrP}. The second bracket divided by \(G_0\) equals \(a^{-2}V\big(2b'+b\,\mathcal H'/\mathcal H\big)\), where \(\mathcal H'/\mathcal H=-(C'+2+(k-2)C)/(C-V)\) is bounded (by a large constant depending on the profile); so the residue is \(O(a^{-2})=O(\dot u)\), since \(\dot u=p_v/p_u\ge cb_*/a^2\) in the tails; and \(u\) moves by at most \(4\sqrt2\) along a causal curve in the slab.
\end{itemize}

\paragraph{Conclusion (Theorem~\ref{thm:thr}(b)).}

\begin{proof}[Proof of Theorem~\ref{thm:thr}(b)]Put \(w=G\,q(df)\), \(\rho=w/\int w\), \(J=\rho A(ds)\,d\mathrm{vol}=(4\sqrt2/\!\int w)\,G\,(df)^\sharp\,d\mathrm{vol}\). 1. \emph{Bounds:} \(c\le\rho\le C\) (by the transport bound); \(|J|\le C\); \(|ds|\le C(1+r^{-2})\) (Lemma~\ref{lem:thrE}). 2. \emph{Removing the axis:} with a cut-off at distance \(\varepsilon\) from \(\Sigma\), the errors in \(\operatorname{div}J\) and in the distributional derivative of \(s\) are \(O(\varepsilon^{k-1})\), and \(r^{-2}\) is locally integrable in codimension \(k\ge3\) (in fact \(\int|ds|<\infty\) for every \(k\), the core having thickness \(\sim r^2/h\); the dimension enters the construction only through Lemma~\ref{lem:thrP}). So \(s\in W^{1,1}\), \(D^ss=0\), \(\operatorname{div}J=0\) in \(\mathcal D'(\mathcal R^\circ)\), and the entropy is finite (\(|\ln q|\le C+2|\ln r|\)). 3. \emph{Admissibility:} \(s\in\mathcal M_D\). Off \(\Sigma\) the gradient is future timelike. A causal curve with endpoints off \(\Sigma\) is a limit of small translates in \(z\) that avoid \(\Sigma\) (the \(z\)-image of a Lipschitz curve is \(\mathcal L^k\)-null, \(k\ge2\)), so \(s\) is ordered at such endpoints. On \(\Sigma\) put \(s(x)=\sup\{s(y):y\ll x,\ y\notin\Sigma\}\) (and \(0\), \(1\) on the faces); this is a monotone representative with values in \([0,1]\). 4. \emph{Optimality:} by Lemma~\ref{lem:cu5-1}, \(J/c\in\mathscr J\) with \(c=\int dT(dJ)\); take \(T=(t+2)/4\). Then \(s=T\) near the faces, so \(s-T\in W^{1,1}\) has compact support in \(\mathcal R^\circ\) and is a limit in \(W^{1,1}\) of functions of \(C^\infty_c(\mathcal R^\circ)\). As \(J\) is bounded and \(\operatorname{div}J=0\), \(\int ds(J)=\int dT(J)=c\); and \(ds(J)=\rho\,d\mathrm{vol}\), so \(c=1\). So \(J\in\mathscr J\) with \(b_J=A(ds)\) \(\mu\)-a.e., and Theorem~\ref{thm:cuD}(iv) makes \(s\) the maximizer: \(s=\tau^*\) (Theorem~\ref{thm:Exist}). By Proposition~\ref{prop:cu5-2}, \(S=0\) and the weak Euler--Lagrange equation holds. 5. \emph{Jump:} at \((u_0,0,0)\) with \(h(u_0)>0\), along \(v\to0^\pm\) with \(r/|v|\to0\) (so \(\chi(a)=0\)), \(f\to u_0\pm d\,h(u_0)\), at points of continuity off \(\Sigma\). So every neighborhood contains sets of positive measure where \(s\) is close to each limit: \(\tau^{*+}-\tau^*_-\ge 2dh(u_0)/(4\sqrt2)\) on the null segment \(\{z=0,\,v=0,\,h(u)>0\}\). 6. \emph{Sharp integrability (Proposition~\ref{prop:thrL}):} \(|ds|\le C\big(1+h^2r^2/(r^4+h^2v^2)\big)\). For large \(L\) this forces both \(r\le Ch/\sqrt L\) and \(|v|\le Cr/\sqrt L\) where \(|ds|>L\); the second restriction contributes a factor \(r/\sqrt L\) to the radial volume element \(r^{k-1}dr\). So \(|\{|ds|>L\}|\le CL^{-1/2}\int du\int_0^{Ch/\sqrt L}r^k\,dr\le C'L^{-D/2}\), and on \(u\in I_h\), a compact interval where \(h\ge h_0>0\), with \(|v|<cr^2\) (core, \(|y|\le\frac14\), \(\chi=1\)), \(p_v=1+b_*h^2/r^2\ge b_*h_0^2/r^2\) gives the matching lower bound \(|\{|ds|>L\}|\ge cL^{-D/2}\). Hence \(|ds|\in L^{D/2,\infty}\setminus\bigcup_{q<\infty}L^{D/2,q}\) and \(s\in W^{1,p}\) if and only if \(p<D/2\).
\end{proof}

\section{H\"older bounds and local density contrast}\label{sec:cuhol}
The annulus count of Section~\ref{sec:cuthr} gives qualitative continuity in dimensions three and four; in dimensions five and higher its sum converges and it gives nothing. We make it quantitative for $D=3,4$, which gives a uniform H\"older bound, and we show that for $D\ge5$ a jump needs a definite local contrast of the density. In particular $\tau^*$ is continuous in every dimension when $\rho$ is continuous and positive. The setting is that of Section~\ref{sec:cuthr}: (G) and \eqref{eq:thrB}.

\subsection{Results and the role of the contrast}
\begin{theorem}[Uniform H\"older bound]\label{thm:thrHol}
Let $D\in\{3,4\}$. There are $\beta>0$ and $C<\infty$, depending only on the geometry of $(\cR,g)$ and on $M/m$, such that for every density satisfying \eqref{eq:thrB} the maximizer satisfies
\[|\tau^*(X)-\tau^*(Y)|\le C\,\mathrm{dist}(X,Y)^\beta\qquad(X,Y\in\bar\cR),\]
where $\mathrm{dist}$ is a fixed auxiliary Riemannian distance.
\end{theorem}

Since $\int\rho\,d\mathrm{vol}_g=1$, we have $m\le1/\mathrm{vol}(\cR)\le M$, so a dependence on $(m,M)$ is a dependence on $M/m$ and the geometry. With Theorem~\ref{thm:thr}(a) for $D=2$, the entropic time is uniformly H\"older under two density bounds in every dimension $D\le4$, while for $D\ge5$ it need not be continuous (Theorem~\ref{thm:thr}(b)). The exponent is not explicit, the proof being by contradiction; for $D=4$ it is a genuine power, not only a logarithmic modulus.

For $D\ge5$ put
\[\kappa_D=\Big(\frac{2\sqrt{D-1}}{D}\Big)^{1/2}\in(0,1),\qquad K(D)=\Big(\frac{1+\kappa_D}{1-\kappa_D}\Big)^2 .\]

\begin{theorem}[Continuity below a local contrast]\label{thm:thrK}
Let $D\ge5$, assume \eqref{eq:thrB}, and let $X_0\in\cR^\circ$ have a neighborhood $U$ on which $m_U\le\rho\le M_U$ a.e.\ with
\begin{equation}\label{eq:Kcond}
\Big(\frac{\sqrt{M_U}-\sqrt{m_U}}{\sqrt{M_U}+\sqrt{m_U}}\Big)^2<\kappa_D^2,
\quad\text{that is,}\quad
\frac{M_U}{m_U}<K(D).
\end{equation}
Then $\tau^{*+}(X_0)=\tau^*_-(X_0)$: the maximizer is continuous at $X_0$.
\end{theorem}

\begin{corollary}[Continuous densities]\label{cor:thrC}
Let $\rho$ be continuous and strictly positive on $\bar\cR$. Then, in every dimension, $\tau^*$ has a continuous representative on $\bar\cR$, equal to $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$. For $D\ge5$ the same holds under \eqref{eq:thrB} if \eqref{eq:Kcond} holds near every interior point, in particular if $M/m<K(D)$.
\end{corollary}

\begin{proof}
A continuous positive density on the compact set $\bar\cR$ satisfies \eqref{eq:thrB}, and its contrast on small balls tends to $1$. For $D\ge5$ Theorem~\ref{thm:thrK} applies at every interior point and Lemma~\ref{lem:thrF} gives the faces; for $D\le4$ use Theorem~\ref{thm:thr}(a).
\end{proof}

So the jumps of Theorem~\ref{thm:thr}(b) need a density that is itself discontinuous. More precisely, let $\Lambda_\rho(X)=\lim_{r\to0}\operatorname{ess\,sup}_{B_r(X)}\rho/\operatorname{ess\,inf}_{B_r(X)}\rho$. For $D\ge5$ and under \eqref{eq:thrB}, $\operatorname{Disc}\tau^*$ is contained in $\{\Lambda_\rho\ge K(D)\}$, which is relatively closed in $\cR^\circ$ since $\Lambda_\rho$ is upper semicontinuous; and through each point of $\operatorname{Disc}\tau^*$ this set contains a null segment (Corollary~\ref{cor:thrH}(i)).

We have $K(5)=(\sqrt5+2)^4\approx322$, $K(6)\approx186$, $K(8)\approx94$, $K(20)\approx24$, and $K(D)=1+4\sqrt2\,D^{-1/4}+O(D^{-1/2})$. Let $K_{\mathrm{disc}}(D)$ be the supremum of the $\kappa\ge1$ such that, for every geometry (G) and every density with \eqref{eq:thrB} and $M/m<\kappa$, the maximizer is continuous (so $K_{\mathrm{disc}}(D)=+\infty$ for $D\le4$). Then
\[K(D)\le K_{\mathrm{disc}}(D)\le\frac{\operatorname{ess\,sup}\rho_{\mathrm{ex}}}{\operatorname{ess\,inf}\rho_{\mathrm{ex}}}<\infty\qquad(D\ge5),\]
where $\rho_{\mathrm{ex}}$ is the density of the example of Theorem~\ref{thm:thr}(b); its contrast is finite but we do not compute it.

\paragraph{Why the two results differ.} Both exploit a light ray along which levels pile up, exactly in Theorem~\ref{thm:thrK} (Proposition~\ref{prop:thrN}) and approximately in Theorem~\ref{thm:thrHol}. Theorem~\ref{thm:thrHol} is the quantitative form of the annulus count of Theorem~\ref{thm:thr}(a): an oscillation that does not decay over many scales produces, at some band of scales, an \emph{approximate} jump along a light ray, and the count then contradicts the flux bound; this works exactly when the annuli diverge, $k\le2$. Theorem~\ref{thm:thrK} replaces the plain flux by a test function that depends on the level and concentrates at a contact point of a majorant of the jump. Two averages are then compared, up to errors that vanish in successive limits. The trajectories give $\mathbb E(\rho X)\le\mathbb E\rho$, where $X$ measures the current across the test function, and an integration by parts gives $\mathbb E(1/X)\le1-2\sqrt{D-1}/D$. Such a gap below $1$ forces $\rho$ to vary by a definite factor near the contact point. The contrast enters quantitatively only in this last step, and only near the point; this is why the condition on the contrast is local. The rest of the proof uses the two bounds~\eqref{eq:thrB} on the whole region: Theorem~\ref{thm:thrK} is not a statement for densities that are bounded above and below only near the point, and Theorem~\ref{thm:cuJumpLow} shows that such a statement would be false.

\paragraph{Tools.} Besides the occupation formula \eqref{eq:thr1.1}, the crossing inequality \eqref{eq:thr1.2} and the world-function estimate \eqref{eq:thr3.1}, we use Lemma~\ref{lem:thrF}, whose exponent we denote by $\alpha_F$; Theorem~\ref{thm:cu5-9}: under \eqref{eq:thrB}, $S=0$, so the optimal current is $J=A(d\tau^*)\mu$, almost every arc is absolutely continuous in its level parameter, and $J=\int\gamma_\#(\dot\gamma\,dr)\,d\Pi$; the invariance of $A(p)=p^\sharp/q(p)$ under constant conformal changes of $g$ and $A(\lambda p)=\lambda^{-1}A(p)$; and time reversal: reversing the time orientation and replacing $\tau^*$ by $1-\tau^*$ exchanges the faces and maps maximizers to maximizers, so every statement below has a time-reversed twin.

\paragraph{Preliminaries.}

Two elementary facts, for \(s\) a continuous maximizer under (B) (so \(D\le4\) in the proof of Theorem~\ref{thm:thrHol}), extended by \(0\) before \(\Sigma_0\) and \(1\) after \(\Sigma_1\) to a slightly larger slab \(\cR_{\mathrm{ext}}\) (the extension is continuous by Lemma~\ref{lem:thrF} and non-decreasing along causal curves):

\textbf{Strict monotonicity.} If \(x\ll y\) in \(\cR^\circ\) then \(s(x)<s(y)\). \emph{Proof.} \(W=I^+(x)\cap I^-(y)\cap\cR^\circ\) is open and non-empty, so \(\mu(W)>0\); the arcs visiting \(W\) have their levels there in \([s(x),s(y)]\), so \(0<\mu(W)\le(s(y)-s(x))\Pi(E)\). \(\square\)

\textbf{Level graphs.} Fix \(r_*>0\) (chosen below). For \(P\in\cR^\circ\) and \(a=s(P)\), in orthonormal normal coordinates at \(P\) on the convex normal ball of radius \(20r_*\), with \(dt\) timelike and timelike verticals, the set \(\Gamma=\{s=a\}\) is a graph \(t=T(x)\) over \(|x|\le10r_*\), achronal, with \(|T(x)|\le|x|\), and \(\{s>a\}=\{t>T(x)\}\) in the chart. \emph{Proof.} Radial geodesics from \(P\) are straight lines, so \(I^\pm(P)=\{\pm t>|x|\}\) in the chart. For \(Z\gg P\): if \(Z\in\cR^\circ\), \(s(Z)>a\) by strict monotonicity; otherwise \(Z\) lies beyond \(\Sigma_1\) and \(s(Z)=1>a\). Symmetrically \(s<a\) on \(I^-(P)\). On each vertical, \(s\) is continuous and non-decreasing, constant (\(0\) or \(1\)) outside \(\cR^\circ\) and strictly increasing inside, so it takes the value \(a\in(0,1)\) exactly once. Achronality follows from strict monotonicity. \(\square\)

\subsection{Reduction to many scales}

\emph{Plan of the proof of Theorem~\ref{thm:thrHol}.} If the H\"older bound fails, there are maximizers \(s\), scales \(r\) and factors \(K\to\infty\) such that the oscillation \(d\) found at scale \(r\) is still at least one quarter of the oscillation at scale \(Kr\) (the negation of Proposition~\ref{prop:holR}). We reach a contradiction in three steps.
\begin{itemize}
\item[1.] \emph{The level graph follows a light ray.} Let \(\Gamma\) be the level graph through a point \(P\) in the middle of the oscillation, and let \(R(h)\) measure how far \(\Gamma\) stays within height \(h\) of the light cones of \(P\). Each time \(h\) and \(R(h)\) both grow by a fixed large factor, the count of trajectories through a thin diamond forces the available level to grow by a factor \(1+\kappa\) (Lemma~\ref{lem:holjumps}). It cannot exceed \(4d\), so this happens a bounded number of times. Hence \(R(h)\) is constant, up to a factor two, over a long band of heights (Lemma~\ref{lem:holband}), and there \(\Gamma\) stays close to one light ray.
\item[2.] \emph{An approximate jump.} On boxes at null distance \(\delta\) from this ray, \(s\) exceeds the level of \(\Gamma\) by at least \(d/2\), for many dyadic values of \(\delta\), and few trajectories enter these boxes (Lemmas~\ref{lem:holval} and~\ref{lem:holtube}).
\item[3.] \emph{The annulus count.} At one of these scales the count of Theorem~\ref{thm:thr}(a) applies: the flux forced through the annuli exceeds the flux that the tube allows, as soon as \(k=D-2\le2\).
\end{itemize}

Fix once and for all an auxiliary Riemannian distance on \(\cR_{\mathrm{ext}}\) and a small \(r_*>0\) such that, for every \(P\in\bar{\cR}\): the normal ball of radius \(20r_*\) is convex normal, inside \(\cR_{\mathrm{ext}}\), the metric there is \(\eta+O(|X|^2)\) with uniform \(C^3\) bounds, \eqref{eq:thr3.1} holds with a uniform constant, and (strong causality and compactness) every causal diamond \(J^+(p)\cap J^-(p')\) with \(p,p'\) in the ball of radius \(6r_*\) lies in the ball of radius \(20r_*\). Orthonormal frames are taken from a fixed smooth family (first vector the unit normal to the adapted time), so that all chart bounds are uniform; \(C_g\) denotes a geometric constant comparing the auxiliary distance with normal coordinates.

The constants chosen below depend only on the geometry and on \(M/m\), never on the index \(j\) of the sequence; the order in which they are chosen is summarized at the end of the next subsection but one.

Let \(\mathfrak F\) be the set of maximizers for all densities satisfying (B), and \[\omega(r)=\sup_{s\in\mathfrak F}\ \sup_{\mathrm{dist}(X,Y)\le r}|s(X)-s(Y)|\in[0,1].\]

\begin{proposition}[Oscillation dichotomy]\label{prop:holR} Let \(D\in\{3,4\}\). There are \(K>1\), \(C_F\) and \(r_{\mathrm{in}}>0\) such that for every \(r\le r_{\mathrm{in}}\): \(\omega(r)\le C_F(Kr)^{\alpha_F}\) or \(\omega(Kr)>2\omega(r)\).
\end{proposition}

\begin{proof}[Proof that Proposition~\ref{prop:holR} implies Theorem~\ref{thm:thrHol}] Put \(r_n=K^{-n}r_{\mathrm{in}}\) for \(n\ge0\), and \[\beta=\min(\alpha_F,\log2/\log K).\] Proposition~\ref{prop:holR} at \(r=r_n\) gives \(\omega(r_n)\le\max(C_Fr_{n-1}^{\alpha_F},\omega(r_{n-1})/2)\). By induction, \[\omega(r_n)\le\max_{0\le i<n}\max(C_F r_{\mathrm{in}}^{\alpha_F},1)\,K^{-i\alpha_F}2^{-(n-1-i)}\le C K^{-n\beta},\] since \(2^{-1}\le K^{-\beta}\) and \(K^{-\alpha_F}\le K^{-\beta}\). As \(\omega\) is non-decreasing, \(\omega(r)\le C'r^\beta\) for all \(r\). 
\end{proof}

\emph{Beginning of the proof of Proposition~\ref{prop:holR}, by contradiction.} If the dichotomy fails, the oscillation stays within a fixed factor of its initial size across an arbitrarily large range of scales (\eqref{eq:hol2.1} below), and it is too large to come from the proximity of a face (\eqref{eq:hol2.2}). Precisely, suppose Proposition~\ref{prop:holR} fails. Then there are \(K_j\to\infty\), \(C_j\to\infty\) and \(r_j\to0\) with \(K_jr_j\to0\), maximizers \(s_j\in\mathfrak F\) (densities \(\rho_j\)) and points with \(\mathrm{dist}(X_j,Y_j)\le r_j\), \(d_j:=s_j(X_j)-s_j(Y_j)\ge\omega(r_j)/2>0\), such that \begin{equation}\mathrm{dist}(Z,Z')\le K_jr_j\ \Longrightarrow\ |s_j(Z)-s_j(Z')|\le4d_j,\label{eq:hol2.1}\end{equation} \begin{equation}d_j\ge\tfrac12C_j(K_jr_j)^{\alpha_F}.\label{eq:hol2.2}\end{equation} We drop the index \(j\) when harmless and derive a contradiction for \(j\) large. Put \(a=(s(X)+s(Y))/2\) and choose, on a curve of length \(\le Cr\) from \(Y\) to \(X\), a point \(P\) with \(s(P)=a\). Since \(a\in[d/2,1-d/2]\), Lemma~\ref{lem:thrF} and \eqref{eq:hol2.2} give \begin{equation}\mathrm{dist}(P,\partial\cR)\ge c\,d^{1/\alpha_F}\ge M_jK_jr_j,\qquad M_j\to\infty.\label{eq:hol2.3}\end{equation} Work in the normal chart at \(P\) and let \(\Gamma=\{s=a\}\), the graph of \(T\), be the level graph of \(P\) (see the preliminaries above). For a fixed large \(C_*\), the point \(X_+=(C_*r,0)\) satisfies \(X\ll X_+\), hence \(s(X_+)\ge a+d/2\); symmetrically \(X_-=(-C_*r,0)\) has \(s(X_-)\le a-d/2\).

\subsection{The level graph and approximate light rays}
\paragraph{The level graph: ranges, branches, angles, margins.}

For \(0<h\le r_*\) put \begin{gather*}\ell^f(h)=\max\{|x|\le r_*: |x|-T(x)\le h\},\quad \ell^p(h)=\max\{|x|\le r_*: |x|+T(x)\le h\},\\ R(h)=\min(\ell^f,\ell^p).\end{gather*} (\(\ell^f\) measures how far \(\Gamma\) stays within \(h\) of the future cone of \(P\), \(\ell^p\) of the past cone.) Both are non-decreasing and \(\ge h/2\) (take \(|x|=h/2\)).

\begin{lemma}[Branches]\label{lem:holB} For every \(C_1\ge1\) there are \(C_B(C_1)\) and \(h_0>0\) such that for \(0<h\le h_0\): (b) if \(T(r'e)\ge r'-C_1h\) for some \(r'\le r_*\) and a unit vector \(e\), then \(L-C_B(C_1)h\le T(Le)\le L\) for \(0\le L\le r'\); (a) in particular, if \(x'=r'e\) realizes \(\ell^f(h)\) (so \(T(r'e)\ge r'-h\)), this holds with \(C_B:=C_B(1)\). Symmetrically for \(\ell^p\) and the past cone. Below, all heights satisfy \(h\le K_jr_j\to0\), so \(h\le h_0\) for \(j\) large.
\end{lemma}

\begin{proof} This is the translation argument of the proof of Lemma~\ref{lem:thrG} (``A point of \(\Gamma\) near the future cone''), run from any \(L\in[0,r']\) instead of \(R/2\). Suppose \(T(Le)<L-C_Bh\) and let \(c(\sigma)=(\sigma-H(\sigma),\sigma e)\), \(L\le\sigma\le r'\), \(H(\sigma)=C_Bh\,e^{-K_B(\sigma-L)}\) (the constant \(K_B\) is unrelated to the \(K\) of Proposition~\ref{prop:holR}). The Lorentzian square of \(c'\) gains at least \(K_BH\) while the change of base point costs at most \(CH(1+K_BH)^2\); so \(c\) is future timelike once \(K_B\) is large (geometric) and \(K_BC_Bh_0\) is small. With \(C_B(C_1)=C_1e^{K_Br_*}\), \(c\) starts strictly above \(\Gamma\) (at height \(L-C_Bh>T(Le)\)) and ends at height \(r'-C_Bhe^{-K_B(r'-L)}\le r'-C_1h\le T(r'e)\), on or below \(\Gamma\), against achronality. The upper bound is \(|T(x)|\le|x|\).
\end{proof}

\begin{lemma}[Angles]\label{lem:holA} Let \(0<h_1\le h_2\le r_*\) and \(0<\rho_1\le\rho_2\le r_*\) with \(\rho_1\le R(h_1)\) and \(\rho_2\le\ell^f(h_2)\). Let \(e_1\) (resp. \(e_2\)) be the direction of a realizer of \(\ell^f(h_1)\) (resp. \(\ell^f(h_2)\)). Then \[\rho_1|e_1-e_2|^2\le C_Ah_2 .\]
\end{lemma}

\begin{proof} Let \(e^-\) be the direction of a realizer of \(\ell^p(h_1)\ge\rho_1\). By Lemma~\ref{lem:holB} the graph contains \(G=(-\rho_1+\sigma_1,\rho_1e^-)\), \(F_i=(\rho_i-\sigma_i',\rho_ie_i)\) with \(0\le\sigma_1\le C_Bh_1\), \(0\le\sigma_i'\le C_Bh_i\). For \(F=F_2\) the flat square is \[\eta(F-G,F-G)=(\rho_1+\rho_2-\sigma_1-\sigma_2')^2-|\rho_2e_2-\rho_1e^-|^2\ge\rho_1\rho_2|e_2+e^-|^2-8C_B\rho_2h_2,\] using \(2\rho_1\rho_2(1+e_2\cdot e^-)=\rho_1\rho_2|e_2+e^-|^2\) and \(2(\rho_1+\rho_2)(\sigma_1+\sigma_2')\le8C_B\rho_2h_2\). Apply \eqref{eq:thr3.1} with \(Z=F_2\) (\(b=\rho_2\), \(\delta=-\sigma_2'\), direction \(e_2\)) and the point \(G\): \(y_G=-\rho_1(1+e^-\cdot e_2)+\sigma_1\), so \(|y_G|\le\frac12\rho_1|e_2+e^-|^2+C_Bh_1\), and \(|w_G|^2=\rho_1^2(1-(e^-\cdot e_2)^2)\le\rho_1^2|e_2+e^-|^2\). Achronality gives \(\mathcal D(G,F_2)\le0\), hence \[\rho_1\rho_2|e_2+e^-|^2\le C\rho_2h_2+C\rho_2^2\big(\rho_1^2|e_2+e^-|^2+h_2^2\big),\] and, since \(C\rho_2\rho_1\le Cr_*^2\le\frac12\), \(\rho_1|e_2+e^-|^2\le Ch_2\). The same computation with \(F_1\) and \(h_1\) gives \(\rho_1|e_1+e^-|^2\le Ch_1\le Ch_2\). The triangle inequality concludes.
\end{proof}

\begin{lemma}[Margin]\label{lem:holM} For \(j\) large and every \(h\in[r_j,K_jr_j]\): \(\mathrm{dist}(P,\partial\cR)\ge c_M R(h)\), with \(c_M>0\) geometric.
\end{lemma}

\begin{proof} If \(R(h)\ge C'h\) (\(C'\) large), Lemma~\ref{lem:holB} gives points of \(\Gamma\) at \((\pm R-O(h),R e_\pm)\), with \(s=a\in(0,1)\), hence in \(\cR^\circ\). As \(dT_{\mathrm{adapted}}\) is uniformly timelike, the adapted time increases by \(\ge cR-Ch\ge cR/2\) from \(P\) to the future point and decreases likewise to the past one; so \(P\) is at adapted-time distance \(\ge cR/2\) from both faces. If \(R(h)<C'h\), \eqref{eq:hol2.3} gives \(\mathrm{dist}(P,\partial\cR)\ge M_jK_jr_j\ge M_jh\ge(M_j/C')R(h)\).
\end{proof}

\paragraph{A thin diamond with two parameters.}

In the next lemma \(R\) denotes twice the past range \(\ell^p(h)\). It equals \(2R(h)\) when \(\ell^p(h)\le\ell^f(h)\), as in Lemma~\ref{lem:holcomp}.

\begin{lemma}[A thin diamond with two parameters]\label{lem:holG} Let \(0<h\le h_0\) with \(R:=2\ell^p(h)\le r_*/2\). Let \(e\) be a unit vector and \(\rho_*\in[R/4,R/2]\) with \(T(\rho_*e)\ge\rho_*-C_Bh\). Let \(0<\lambda\le\eta_0\le\eta_*\), where \(\eta_*\) is geometric, and assume \(CR^2\le\lambda\). Put \[q=(\lambda R+\eta_0h,\ \lambda Re),\qquad p=\tfrac13q,\qquad W=I^+(p)\cap I^-(q),\] \[\mathcal U_q=\{F:\ s>a\text{ on some future causal curve from }F\text{ to }q,\text{ except possibly at }F\}.\] Then (i) \(\mathcal U_q\subset\{|x|<R,\ |t-x\cdot e|\le C_\lambda h,\ |x-(x\cdot e)e|\le C_\lambda\sqrt{Rh}\}\), a box of volume \(\le C_\lambda(Rh)^{D/2}\); (ii) \(W\) contains a box of volume \(\ge c_{\lambda,\eta_0}(Rh)^{D/2}\), and \(W\) lies within distance \(C_g(\lambda+\eta_0)R\le2C_g\eta_0R\) of \(P\); (iii) if \(\lambda R\le\rho_*\) and \(Ch\le K_jr_j\), then \(s(q)\le a+4d\).
\end{lemma}

\emph{Idea.} This is Lemma~\ref{lem:thrG} with the vertex \(q\) shifted in time by \(\eta_0h\) instead of \(\lambda h\). Keeping \(\lambda\ll\eta_0\) is what makes two such diamonds at different scales comparable (Lemma~\ref{lem:holcomp}).

\begin{proof} (i) \emph{Graph points.} Let \(E=(T(x),x)\in\Gamma\cap J^-(q)\), \(|x|\le R\), and put \(a_E=|x|^2-T^2\ge0\), \(y=T-x\cdot e\), \(w=x-(x\cdot e)e\), so \(|w|^2=a_E+y(T+x\cdot e)\le a_E+2R|y|\). With \(P_*=(\rho_*-\sigma,\rho_*e)\), \(0\le\sigma\le C_Bh\), a direct expansion and \eqref{eq:thr3.1} give \eqref{eq:thr3.1p}: \[\mathcal D(E,Z)=-a_E-2by+2\delta(b-T)+\delta^2+\mathcal E,\quad|\mathcal E|\le CR^2(a_E+R|y|+h^2),\] for \(Z=P_*\) (\(b=\rho_*\), \(\delta=-\sigma\)) and \(Z=q\) (\(b=\lambda R\), \(\delta=\eta_0h\)). Achronality, \(\mathcal D(E,P_*)\le0\), gives for \(y<0\): \(2\rho_*|y|\le a_E+4C_BRh+|\mathcal E|\), hence (as \(\rho_*\ge R/4\)) \(R|y|\le C_y(a_E+Rh)\), with \(C_y\) independent of \(\lambda,\eta_0\). Causality, \(\mathcal D(E,q)\ge0\), gives \(a_E+2\lambda Ry\le4\eta_0Rh+\eta_0^2h^2+|\mathcal E|\) (note \(|\lambda R-T|\le2R\) and \(h\le R\)). If \(y\ge0\), since \(CR^3\le\lambda R\) the terms in \(y\) have the good sign and \(a_E(1-CR^2)\le(5\eta_0+CR^2)Rh\). If \(y<0\), insert \(R|y|\le C_y(a_E+Rh)\): \(a_E(1-2\lambda C_y-CR^2)\le(2\lambda C_y+5\eta_0+CR^2)Rh\). In both cases \begin{equation}a_E\le C_0(\eta_0+R^2)Rh\le Rh/4\label{eq:hol4.1}\end{equation} once \(C_0\eta_*\le1/8\) and \(C_0r_*^2\le1/8\).

\emph{First passage.} Follow a curve of the definition of \(\mathcal U_q\) backwards from \(q\) (\(|x(q)|=\lambda R<R\)). Suppose it reaches \(|x|=R\) while in the chart, first at \(F'\). Then \(s(F')\ge a\) and \(F'\) lies on or above \(\Gamma\), so its vertical projection \(E\in\Gamma\) satisfies \(E\preceq F'\preceq q\). If \(T(x)\ge0\): \(t\) is a time function in the chart, so \(T\le t(q)=\lambda R+\eta_0h\le(\lambda+\eta_0)R\le2\eta_0R\) and \(a_E\ge R^2(1-4\eta_0^2)>Rh/4\), against \eqref{eq:hol4.1}. If \(T(x)<0\): \(R+T=a_E/(R-T)\le a_E/R<h\), against the definition of \(\ell^p(h)=R/2\) (every \(|x|>R/2\) has \(|x|+T(x)>h\)). Before reaching \(|x|=R\) the curve satisfies \(-R\le T(x)\le t\le t(q)\), so it stays in the chart. Hence \(\mathcal U_q\subset\{|x|<R\}\).

\emph{Thickness.} Let \(F=(t,x)\in\mathcal U_q\), \(a_F=|x|^2-t^2\), \(y_F=t-x\cdot e\). Since \(t\ge T(x)\), \(y_F\ge y_E\ge-C_y(a_E+Rh)/R\ge-Ch\). If \(a_F<0\) then \(P\ll F\preceq q\) and the reverse triangle inequality in the convex chart (Gauss lemma at \(P\)) gives \(-a_F\le\mathcal D(P,q)=2\lambda\eta_0Rh+\eta_0^2h^2\). The expansion of \(\mathcal D(F,q)\) holds for every \(F\) with the error \(CR^2(|a_F|+R|y_F|+h^2)\) (same derivation, \(|w_F|^2\le|a_F|+2R|y_F|\)), and \(\mathcal D(F,q)\ge0\) gives \(a_F+2\lambda Ry_F\le5\eta_0Rh+CR^2(|a_F|+R|y_F|+h^2)\). If \(y_F>0\): \(a_F+(2\lambda-CR^2)Ry_F\le5\eta_0Rh+CR^2|a_F|+CR^2h^2\); when \(a_F\ge0\) absorb \(CR^2a_F\) on the left, when \(a_F<0\) use \(|a_F|\le\mathcal D(P,q)\le3\eta_0Rh\); either way \(a_F\le C\eta_0Rh\) and \(y_F\le C_\lambda h\). If \(y_F\le0\): \(|y_F|\le Ch\) by the first bound, and the same inequality gives \(a_F\le C_\lambda Rh\). Finally \(|w_F|^2\le|a_F|+2R|y_F|\le C_\lambda Rh\). In the coordinates \((x\cdot e,\,t-x\cdot e,\,w)\) (unit Jacobian) the box has volume \(\le C_\lambda(Rh)^{D/2}\).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\setcounter{enumi}{1}
\item
  For \(F\) with \(x\cdot e\in(\lambda R/2,2\lambda R/3)\), \(t-x\cdot e\in(\eta_0h/2,2\eta_0h/3)\), \(|w|<c_*\sqrt{\lambda\eta_0Rh}\): writing \(\eta(V,V)=\Delta y^2+2\Delta y\,\Delta x_\parallel-|\Delta w|^2\) for \(V=(\Delta x_\parallel+\Delta y,\Delta x_\parallel e+\Delta w)\), we get \(\eta(q-F)\ge2\frac{\eta_0h}3\frac{\lambda R}3-c_*^2\lambda\eta_0Rh\) and \(\eta(F-p)\ge2\frac{\eta_0h}6\frac{\lambda R}6-c_*^2\lambda\eta_0Rh\), both \(\ge c\lambda\eta_0Rh\) for \(c_*\) small; by \eqref{eq:thr3.1} (with \(Z=q\), resp. \(Z=p\), both of the form \((b+\delta,be)\)) the errors are \(O(R^2h^2+R^2c_*^2\lambda\eta_0Rh)\ll\lambda\eta_0Rh\) for \(r_*\) small. So the box lies in \(W\); its volume is \(\ge c(\lambda R)(\eta_0h)(\lambda\eta_0Rh)^{k/2}\). Finally \(|p|,|q|\le C_g(\lambda+\eta_0)R\) in normal coordinates (Euclidean norm of the coordinates; \(h\le R\)) and causal curves from \(p\) to \(q\) have bounded coordinate speed, so \(W\subset J^+(p)\cap J^-(q)\) lies within distance \(C_g(\lambda+\eta_0)R\) of \(P\).
\item
  By Lemma~\ref{lem:holB}(b) with \(r'=\rho_*\) and \(C_1=C_B\) (the hypothesis \(T(\rho_*e)\ge\rho_*-C_Bh\); \(e\) need not realize a range), and \(\lambda R\le\rho_*\), the graph point \((T(\lambda Re),\lambda Re)\) has \(T\in[\lambda R-C_B'h,\lambda R]\), \(C_B'=C_B(C_B)\); it lies on the vertical of \(q\) at distance \(\le C_g(\eta_0+C_B')h\), so \eqref{eq:hol2.1} gives \(s(q)\le a+4d\) when \(C_g(\eta_0+C_B')h\le K_jr_j\).\qedhere
\end{enumerate}
\end{proof}

\paragraph{Few changes of range.}

\begin{lemma}[Comparison of two diamonds]\label{lem:holcomp} Let \(h_{i-1}<h_i\) with \(h_i\ge Bh_{i-1}\), \(\ell^p(h_\iota)\le\ell^f(h_\iota)\) and \(R_\iota:=2\ell^p(h_\iota)\le r_*/2\) for \(\iota=i-1,i\), and \(R_i\ge BR_{i-1}\). Let \(e_\iota\) be the direction of a realizer of \(\ell^f(h_\iota)\) and \(q_\iota,p_\iota\) the points of Lemma~\ref{lem:holG} for \((h_\iota,R_\iota,e_\iota,\rho_*=R_\iota/2)\). If \(\lambda C_A\le\eta_0/100\) and \(B\ge100\), then \(q_{i-1}\ll p_i\).
\end{lemma}

\begin{proof} Lemma~\ref{lem:holA} with \(\rho_1=R_{i-1}/2=R(h_{i-1})\), \(\rho_2=R_i/2\le\ell^f(h_i)\) gives \(R_{i-1}|e_{i-1}-e_i|^2\le2C_Ah_i\). In the frame of \(e_i\), \(q_{i-1}\) has \(x_\parallel=\lambda R_{i-1}\cos\phi\), \(y=\lambda R_{i-1}(1-\cos\phi)+\eta_0h_{i-1}\le(\lambda C_A+\eta_0/B)h_i\) and \(|w|^2=\lambda^2R_{i-1}^2\sin^2\phi\le2\lambda^2C_AR_ih_i/B\), where \(1-\cos\phi=\frac12|e_{i-1}-e_i|^2\). Against \(p_i\) (\(x_\parallel=\lambda R_i/3\), \(y=\eta_0h_i/3\)): \(\Delta x_\parallel\ge\lambda R_i(\frac13-\frac1B)\ge\lambda R_i/4\), \(\Delta y\ge\eta_0h_i/4\), so \(\eta(p_i-q_{i-1})\ge\frac18\lambda\eta_0R_ih_i-2\lambda^2C_AR_ih_i/B>\frac1{16}\lambda\eta_0R_ih_i\). The error of \eqref{eq:thr3.1} (\(Z=p_i\), \(F=q_{i-1}\)) is \(O(R_i^2(h_i^2+\lambda^2R_ih_i/B))\), negligible for \(r_*\) small.
\end{proof}

\begin{lemma}[Few changes of range]\label{lem:holjumps} Let \(h_1<\dots<h_N\) in \([K_j^{1/4}r_j,K_j^{3/4}r_j]\) satisfy the hypotheses of Lemma~\ref{lem:holcomp} for each consecutive pair. Then, for \(j\) large, \((1+\kappa)^{N}\le8\), with \(\kappa=c\,m/(C M)>0\) depending only on the geometry and on \(M/m\).
\end{lemma}

\begin{proof} Put \(b_0=d/2\) and \(b_i=s(q_i)-a\le4d\) (Lemma~\ref{lem:holG}(iii); \(Ch_i\le CK^{3/4}r\le Kr\)). The point \(X_+=(C_*r,0)\) satisfies \(X_+\ll p_1\): by \eqref{eq:thr3.1} with \(Z=p_1\), \(\eta(p_1-X_+)\ge2\frac{\lambda R_1}3(\frac{\eta_0h_1}3-C_*r)>0\) since \(h_1\ge K^{1/4}r\gg r\). So \(s(p_1)\ge a+b_0\), and by Lemma~\ref{lem:holcomp}, \(s(p_i)\ge s(q_{i-1})=a+b_{i-1}\). By Lemma~\ref{lem:holG}(ii) and Lemma~\ref{lem:holM} (\(C_g(\lambda+\eta_0)R_i\le2C_g\eta_0R_i\le c_MR_i/2=c_MR(h_i)\), as \(\eta_0\le c_M/(4C_g)\)), \(W_i\subset\cR^\circ\) and \(\mu(W_i)\ge m\,c(R_ih_i)^{D/2}\). Let \(E_i\) be the arcs visiting \(W_i\). Their levels in \(W_i\) lie in \([a+b_{i-1},a+b_i]\). Each arc of \(E_i\), before its visit at \(Y\in W_i\), crosses every level \(h'\in(a,a+b_{i-1})\) at \(X(h')\); the arc from \(X(h')\) to \(Y\), followed by a timelike curve from \(Y\) to \(q_i\) inside \(I^+(Y)\cap I^-(q_i)\), has \(s\ge h'>a\), so \(X(h')\in\mathcal U_{q_i}\). By the crossing inequality and Lemma~\ref{lem:holG}(i) (\(\mathcal Q_i\) the Borel box of Lemma~\ref{lem:holG}(i) containing \(\mathcal U_{q_i}\), which avoids any measurability question about \(\mathcal U_{q_i}\)), \[b_{i-1}\Pi(E_i)\le\mu(\mathcal Q_i)\le MC(R_ih_i)^{D/2},\qquad mc(R_ih_i)^{D/2}\le\mu(W_i)\le(b_i-b_{i-1})\Pi(E_i).\] So \(b_i\ge(1+\kappa)b_{i-1}\) and \((1+\kappa)^Nd/2\le b_N\le4d\).
\end{proof}

We shall select scales twice. Here we find a long interval of heights \(h\), spanning many dyadic scales, on which \(R(h)\) stays within a factor of two; this gives one length with which to normalize the geometry. At the end of the proof of Proposition~\ref{prop:holR} the remaining freedom in the thickness \(\delta\) makes the extra term \(\Phi(\delta)\) of~\eqref{eq:hol6.3} small, and only then can we repeat the annulus count of Section~\ref{sec:cuthr}.

\begin{lemma}[Many heights in one dyadic range]\label{lem:holband} For \(j\) large there are \(R_0>0\) and \(h_-<h_+\) in \([K_j^{1/4}r_j,K_j^{3/4}r_j]\) with \(h_+/h_-\to\infty\) such that, after possibly reversing time: (a) \(R_0\le R(h)<2R_0\) for \(h\in[h_-,h_+]\); (b) \(\ell^p(h)<2R_0\) for \(h\le h_+\); (c) for a unit vector \(e\), \(u-C_Bh_-\le T(ue)\le u\) for \(0\le u\le R_0\).
\end{lemma}

\begin{proof} Consider the dyadic scales \(h=2^{-i}\) in \([K^{1/4}r,K^{3/4}r]\); there are \(L_j\ge\frac12\log_2K_j-1\to\infty\) of them. Group them by the dyadic band \([2^\nu,2^{\nu+1})\) containing \(R(h)\); as \(R\) is non-decreasing, each band holds consecutive scales. \emph{Claim:} at most \(N_b:=b^2(2N_*+3)\) bands with \(2^{\nu+1}\le r_*/4\) are occupied, where \(N_*=\log8/\log(1+\kappa)\) and \(b=\lceil\log_2B\rceil+1\). Otherwise, pick one scale in each of more than \(N_b/b\) occupied bands spaced by at least \(b\), then keep every \(b\)-th of the selected scales (more than \(2N_*+2\) remain): consecutive selected scales have both \(R\)-ratio and \(h\)-ratio \(\ge B\). At least half of them (more than \(N_*\)) have the same sign of \(\ell^p-\ell^f\); if it is \(\ell^p>\ell^f\), use the time-reversed twin of Lemmas~\ref{lem:holcomp}--\ref{lem:holjumps} (roles of \(X_+\) and \(X_-\) exchanged); so we may assume \(\ell^p\le\ell^f\) there, \(R_i=2\ell^p(h_i)=2R(h_i)\le r_*/2\), and the \(R\)-ratio of \(R_i\) is still \(\ge B\). Lemma~\ref{lem:holjumps} bounds their number by \(N_*\), which bounds the number of occupied bands. Bands above \(r_*/4\) are at most \(3\). So some band holds \(\ge L_j/(N_b+3)\) consecutive dyadic scales; let \(h_-<h_+\) be its first and last, \(R_0=2^\nu\). Then (a) holds and \(h_+/h_-\ge2^{L_j/(N_b+3)-1}\to\infty\). At \(h_+\), if \(\ell^f(h_+)<\ell^p(h_+)\), reverse time; then \(\ell^p(h_+)=R(h_+)<2R_0\), and (b) follows by monotonicity. For (c), \(\ell^f(h_-)\ge R(h_-)\ge R_0\); apply Lemma~\ref{lem:holB} to a realizer.
\end{proof}

So the graph stays within \(C_Bh_-\) below the exact null geodesic \(\gamma(u)=(u,ue)\), \(0\le u\le R_0\) (radial from \(P\)), while its past branch is short at every height up to \(h_+\).

\subsection{Forced flux through a thin tube}

\emph{Normalization.} Put \(\epsilon_-=h_-/R_0\), \(\epsilon_+=h_+/R_0\) (so \(\epsilon_+\le4\) since \(R_0>R(h_+)/2\ge h_+/4\), and \(\epsilon_+/\epsilon_-\to\infty\)), \(S=(s-a)/d\), and divide normal coordinates by \(R_0\) (\(g'=R_0^{-2}g\)). Then \(\mu'=R_0^{-D}\mu=\rho\,d\mathrm{vol}_{g'}\), \(\Pi'=dR_0^{-D}\Pi\) and \(J'=\int\gamma_\#(\dot\gamma'\,dr)\,d\Pi'\) (\(\dot\gamma'\) in normalized coordinates) satisfy the occupation identity for \(S\), \(\int b\,d\mu'=\int\!\int b(X_\gamma(H))\,dH\,d\Pi'\), the crossing inequality, and \(J'=A_{g'}(dS)\mu'\) (by the conformal invariance and homogeneity of \(A\)). (In the occupation formula put \(h=a+dH\): the element of level contributes the factor \(d\) in \(\Pi'\), and the rescaling of the volume contributes \(R_0^{-D}\) to both measures. At the normalized level \(H\) we read the original trajectory at \(a+dH\).) Two cases, after extraction: \textbf{(I)} \(R_0\to0\) (then \(g'\to\eta\) in \(C^3\) on the normalized ball of radius \(10\)); \textbf{(II)} \(R_0\to R_\infty\in(0,r_*]\) (so \(R_0\ge R_\infty/2\) along the subsequence).

\emph{Optical chart.} Fix \(u_1=\lambda/2\), the curve \(q(v)=\gamma(u_1)+v\,\partial_t\) (normalized normal coordinates; timelike), and smooth past null vectors \(L(v,\theta)\) at \(q(v)\), \(\theta\in\mathbb R^k\) small, with \(L(0,0)=-\gamma'(u_1)\), chosen by the same rule in all charts; put \(\Psi(u,v,\theta)=\exp_{q(v)}((u_1-u)L(v,\theta))\), so \(\gamma(u)=\Psi(u,0,0)\). As in Theorem~\ref{thm:thr}(a) (Step 1 of its proof): \(\partial_u\) is future null, \(g_{uu}=g_{u\theta}=0\) (Gauss lemma at \(q(v)\)), \(dv\) is a future null covector (the level sets of \(v\) are the past cones of \(q(v)\)), \(g_{uv}\ge c\); and near \(\gamma([u_1/8,3u_1/4])\), \(\partial_v\) is future timelike with \(dv(\partial_v)=1\), \(g_{vv}\ge c\). In the flat model \(\Psi_0(u,v,\theta)=(u+v,\,ue+(u_1-u)(e-n(\theta)))\), with the angular parametrization \(n(\theta)=(1-\frac12|\theta|^2)e+\theta\sqrt{1-|\theta|^2/4}\) (\(\theta\perp e\)), a unit vector with \(1-e\cdot n(\theta)=\frac12|\theta|^2\) exactly. Along \(\gamma\), \(d\Psi(\partial_\theta)\) are Jacobi fields orthogonal to \(\gamma'\) and, by the generalized Gauss lemma at \(P\) (\(g_X(X,\cdot)=\eta(X,\cdot)\)), \(\eta(\gamma',\cdot)=dy\) with \(y=t-x\cdot e\); hence \begin{equation}\label{eq:hol6.1}
\begin{gathered}
y\circ\Psi=v(1+O(\vartheta))-\tfrac12(u_1-u)|\theta|^2(1+O(\vartheta))+O(v^2+v|\theta|),\\
|w\circ\Psi|\le C(|\theta|+|v|),
\end{gathered}
\end{equation} where \(\vartheta\to0\) with \(R_0\) in case (I) and with \(r_*\) in case (II).

\emph{Boxes.} For \(I=[u_1/4,u_1/2]\), \(I'=[u_1/8,3u_1/4]\), \(0<\lambda'\le\lambda_0\) and admissible \(\delta\in[C_-\epsilon_-,\delta_+]\), \(\delta_+:=\min(\epsilon_+/C_+,\delta_0)\), with \(C_-\ge1\), \(C_+\ge C_2\) and \(\delta_0\) fixed in Lemma~\ref{lem:holtube} (the number of admissible dyadic scales still tends to infinity, since \(\epsilon_-\to0\) and \(\epsilon_+/\epsilon_-\to\infty\)): \begin{align*}
\mathcal B_\delta&=\{u\in I,\ \delta<v<2\delta,\ |\theta|<\lambda_0\sqrt\delta\},\\
D_{\delta,\lambda'}&=\{u\in I,\ \delta<v<2\delta,\ \tfrac12\lambda'\sqrt\delta<|\theta|<\lambda'\sqrt\delta\}.
\end{align*} All points involved lie within normalized distance \(C_g(u_1+O(\sqrt\delta))<c_M\) of \(P\) once \(\delta_0\) is chosen (as \(u_1=\lambda/2\le c_M/(8C_g)\)), hence in \(\cR^\circ\) by Lemma~\ref{lem:holM} (\(R(h)\ge R_0\) in the band).

\begin{lemma}[Values on the boxes]\label{lem:holval} (a) For \(u\in I'\), \(\delta/2\le v\le4\delta\), \(|\theta|\le\lambda_0\sqrt\delta\): \(\frac12\le S\le4\). (b) For \(0<\lambda'\le\lambda_0\), \(\delta\le v\le2\delta\), \(|\theta|\le\lambda'\sqrt\delta\), \(u\in I\): \[S(u-A\lambda'^2,\delta/2,0)\le S(u,v,\theta)\le S(u+A\lambda'^2,4\delta,0).\]
\end{lemma}

\begin{proof} (a) Upper: \(Y=\Psi(u,v,\theta)\in J^-(q(v))\) by definition of the chart, so \(S(Y)\le S(q(v))\). The point \(q(v)\) lies on the vertical of \(\gamma(u_1)\), and by Lemma~\ref{lem:holband}(c) the graph point \(E_1=(T(u_1e),u_1e)\) is within \(C_B\epsilon_-\) below \(\gamma(u_1)\) (normalized units). So \(\mathrm{dist}(q(v),E_1)\le C_gR_0(4\delta+C_B\epsilon_-)\le C(h_+/C_++h_-)\le K_jr_j\) for \(j\) large (\(h_\pm\le K_j^{3/4}r_j\)), and \eqref{eq:hol2.1} gives \(S(q(v))\le4\). (The distance from \(Y\) to the graph point below \(\gamma(u)\) is of order \(R_0\sqrt\delta\) when \(|\theta|\asymp\sqrt\delta\), which is why we go through the vertex \(q(v)\).) Lower: write \(F=Y\) for the same point in the normal coordinates at \(P\). By \eqref{eq:hol6.1}, \(y\ge\delta/4\) and \(|w|^2\le C(\lambda_0^2\delta+\delta^2)\) for \(\lambda_0\) small; with \(Z=X_+=(\epsilon_0,0)\), \(\epsilon_0=C_*r/R_0\ll\epsilon_-\le\delta\) (form \((b+\delta,be)\) with \(b=0\)), \(\eta(F-X_+)\ge2x_\parallel(y-\epsilon_0)-|w|^2\ge\frac{u_1}8\frac\delta8-C\lambda_0^2\delta-C\delta^2>0\) for \(\delta\le\delta_0\) small, and the error of \eqref{eq:thr3.1} is \(O(R_0^2(\lambda_0^2\delta+\delta^2))\) in normalized units, also negligible. So \(F\gg X_+\) and \(S(F)\ge\frac12\). (b) The affine segment from \((u-A\lambda'^2,\delta/2,0)\) to \((u,v,\theta)\) has velocity \(V=(A\lambda'^2,v-\delta/2,\theta)\); since \(g_{uu}=g_{u\theta}=0\), \(g(V,V)\ge2cA\lambda'^2\frac\delta2-C|\theta|^2>0\) for \(A>C/c\) (absorb \(2|g_{v\theta}(v-\delta/2)\theta|\le\frac12g_{vv}(v-\delta/2)^2+C|\theta|^2\), and \(g_{\theta\theta}\ge-C\)); \(dv(V)>0\) makes it future directed. Same for the upper comparison with \(V=(A\lambda'^2,4\delta-v,-\theta)\).
\end{proof}

\begin{lemma}[Tube]\label{lem:holtube} For \(j\) large and admissible \(\delta\), every arc visiting \(\mathcal B_\delta\) spends all normalized levels of \((0,\frac12)\) in a Borel set \(\mathcal T_\delta\) with \(\mathrm{vol}'(\mathcal T_\delta)\le C\delta^{1+k/2}\): in case (I), the box \(\mathcal Q_h\) of Lemma~\ref{lem:holG}(i) for \(h=C_2R_0\delta\); in case (II), \[\mathcal T_\delta=\Psi\big(\{-C_v\epsilon_-\le v\le2\delta,\ |\theta|\le C_\theta\sqrt\delta,\ (u,v,\theta)\in U\}\big),\] for a compact \(U\), fixed after extraction, on which \(\Psi\) is a chart with uniform bounds. Hence \(\Pi'(E_\delta)\le2M\,\mathrm{vol}'(\mathcal T_\delta)\le C\delta^{1+k/2}\).
\end{lemma}

\begin{proof} We trace the arc backward from the box and bound its transverse displacement; in the second case we first localize the relevant sub-arcs by compactness. Let an arc visit \(Y\in\mathcal B_\delta\) (\(S(Y)\ge\frac12\) by Lemma~\ref{lem:holval}) and let \(Z=X(h')\), \(S(Z)\in(0,\frac12)\). The sub-arc \(c\) from \(Z\) to \(Y\) has \(s>a\). The rest of this paragraph is needed only in case (II); in case (I) we enclose \(c\) directly in the box of Lemma~\ref{lem:holG}(i). Put \(u_2=(u_1+1)/2\) and let \(E_2=(T(u_2e),u_2e)\in\Gamma\), within \(C_B\epsilon_-\) below \(\gamma(u_2)\). Since \(s(E_2)=a\), no point of \(c\) lies in \(J^-(E_2)\). In the chart, a point with \(v\le-C_v\epsilon_-\) lies in \(J^-(q(v))\subset J^-(q(-C_v\epsilon_-))\) (\(q\) is a timelike curve), and \(q(-C_v\epsilon_-)\ll E_2\) for \(C_v>C_B+1\): by \eqref{eq:thr3.1} with \(Z=E_2\) and \(F=q(-C_v\epsilon_-)\) (\(y_F=-C_v\epsilon_-\), \(w=0\)), \(\eta(E_2-F)=2(u_2-u_1)(C_v\epsilon_--\sigma)+(C_v\epsilon_--\sigma)^2\ge2(u_2-u_1)\epsilon_-\) (\(\sigma\le C_B\epsilon_-\)), while the error is \(O(R_0^2\epsilon_-^2)\). So, as long as \(c\) is in the chart, \(-C_v\epsilon_-\le v\le v(Y)\le2\delta\) (\(v\) is non-decreasing along future causal curves). Parametrize \(c\) by a time function with bounded normalized speeds (the normal time of the rescaled chart in case (I), the adapted time in case (II)). For a future causal \(H\) with bounded components, \(g(H,H)\ge0\), \(g_{uu}=g_{u\theta}=0\) and \(-g_{\theta\theta}\ge c(u_1-u)^2\) give \(|H^\theta|^2\le C\,dv(H)\) and, for past directed \(H\), \(H^u\le C|H^v|\). Along \(c\) backwards from \(Y\), Cauchy--Schwarz gives \(|\theta-\theta(Y)|\le C_\theta'\sqrt{\Delta v}\le C_\theta'\sqrt{3\delta}\) (bounded time length), and \(u\) increases by at most \(C_u\delta\), so \(u_1-u\ge u_1/4\). These constants are fixed on the chart domains below (\(U_{\mathrm{loc}}\) near the boxes, the tube \(U\) in case (II)), and \(C_\theta:=\lambda_0+2C_\theta'\).

\emph{Case (I).} Take \(h=C_2R_0\delta\); as \(C_2\ge1\), \(\delta\ge C_-\epsilon_-\ge\epsilon_-\) and \(\delta\le\epsilon_+/C_+\le\epsilon_+/C_2\), this lies in \([h_-,h_+]\) and \(q_h\) from Lemma~\ref{lem:holG} with \(R=2\ell^p(h)\in[2R_0,4R_0)\) (Lemma~\ref{lem:holband}(a),(b); \(R\le r_*/2\) for \(j\) large), \(\rho_*=R_0\in[R/4,R/2]\) and the direction \(e\) of Lemma~\ref{lem:holband}(c). Then \(Y\ll q_h\): by \eqref{eq:thr3.1} with \(Z=q_h\), \(\eta(q_h-Y)\ge2(\lambda R/R_0-x_\parallel)(\eta_0C_2\delta-y)-|w|^2\ge2\lambda\cdot\frac{\eta_0C_2\delta}2-C\lambda_0^2\delta>0\) for \(C_2\ge6/\eta_0\) (since \(x_\parallel\le u_1=\lambda/2\), \(y\le3\delta\)); in the curved metric the error of \eqref{eq:thr3.1} is \(\le CR_0^2[\lambda_0^2\delta+(1+\eta_0^2C_2^2)\delta^2]=o(\lambda\delta)\) uniformly in admissible \(\delta\), as \(R_0\to0\), and the time differences have the right sign, so \(Y\ll q_h\). So \(c\subset\mathcal U_{q_h}\subset\mathcal Q_h\) (Lemma~\ref{lem:holG}(i)), and the sub-arc \(c\) carries every level of \((0,\frac12)\) above the level of \(Z\). The normalized volume of \(\mathcal Q_h\) is \(\le C_\lambda(Rh)^{D/2}R_0^{-D}\le C(C_2\delta)^{D/2}=C\delta^{1+k/2}\).

\emph{Case (II).} Here \(R_0\to R_\infty\in(0,r_*]\), and \(r_*\) was fixed before the extraction. Extract further so that \(P_j\to P_\infty\), \(e_j\to e_\infty\), the normalized metrics converge, \(\gamma_j\to\gamma_\infty\) and \(E_{2,j}\to\gamma_\infty(u_2)\) (because \(h_-\to0\)). \emph{The family of sub-arcs.} Before fixing the tube and the admissible range, let \(\mathcal C_j\) be the family of all sub-arcs of arcs of the current along which \(S>0\), whose initial point is not in \(J^-(E_{2,j})\) and whose final point lies within normalized distance \(C_{\mathrm{loc}}\sqrt{\epsilon_+}\) of \(\gamma_j(I)\), \(C_{\mathrm{loc}}\) fixed by the local optical domain alone. For every admissible \(\delta\) (whatever \(C_\pm\), \(\delta_0\) are chosen later), the sub-arcs \(c\) of this proof belong to \(\mathcal C_j\) (Lemma~\ref{lem:holval}, \(|\theta|\le\lambda_0\sqrt\delta\)). The construction below uses only \(\mathcal C_j\); it fixes \(U\), then the tube constants \(C_v,C_\theta\), and only then the admissible range. If \(\mathcal C_j\) is empty for \(j\) large there is nothing to prove. \emph{Limits of sub-arcs.} Consider any sequence of sub-arcs \(c_j\in\mathcal C_j\) (from \(Z_j\) to \(Y_j\), with \(Y_j\) within normalized distance \(C_{\mathrm{loc}}\sqrt{\epsilon_+}\) of \(\gamma_j(I)\), \(j\) in a further subsequence). Parametrized by adapted time they are uniformly Lipschitz; by the limit curve theorem a subsequence converges to a causal curve \(c_\infty\) from \(Z_\infty\) to \(\gamma_\infty(\bar u)\), \(\bar u\in\overline I\) (\(\epsilon_+\to0\)). Since \(Z_j\notin J^-(E_{2,j})\) and \(\ll\) is open, \(Z_\infty\notin I^-(\gamma_\infty(u_2))\); so \(c_\infty\) followed by \(\gamma_\infty|_{[\bar u,u_2]}\) is a causal curve from \(Z_\infty\) to \(\gamma_\infty(u_2)\) with \(Z_\infty\notin I^-(\gamma_\infty(u_2))\): an achronal null geodesic, hence \(c_\infty=\gamma_\infty|_{[u_Z,\bar u]}\) for some \(u_Z\le\bar u\) (the limit may reduce to a point; the argument below is unchanged), and \(\gamma_\infty|_{[u_Z,u_2]}\) is achronal. The set of such limits is closed under further limits (diagonal extraction), so \(u^0:=\inf u_Z\) over all such limits is attained. \emph{The segment.} Put \(K_\infty=\gamma_\infty([u^0,3u_1/4])\). It contains every limit, it stays away from the vertex \(\gamma_\infty(u_1)\) of the optical map, and \(\gamma_\infty|_{[u^0,u_2]}\) is achronal with \(u_1\) strictly inside; hence no point of \(K_\infty\) is conjugate to \(\gamma_\infty(u_1)\) (an achronal null geodesic has no conjugate pair before its endpoint). (A longer past extension of \(\gamma_\infty\) need not have this property, e.g.~on a spatial unit sphere at affine separation \(\pi\); this is why \(K_\infty\) is cut at \(u^0\).) So the limit optical map is a local diffeomorphism near \(K_\infty\), injective on \(K_\infty\), hence a chart on a closed tube \(U_\infty\) around it; the maps \(\Psi_j\) converge to it in \(C^1\), so they are charts with uniform bounds on a fixed smaller tube \(U\). \emph{Confinement.} If, along a subsequence, sub-arcs \(c_j\) left \(\Psi_j(U)\), their limit would be a limit as above, contained in \(K_\infty\), against the fact that \(U\) is a neighborhood of \(K_\infty\). So for \(j\) large every sub-arc lies in \(\Psi_j(U)\), and the bounds of the first paragraph hold along it.

In case (II) every \(Z\) lies in \(\mathcal T_\delta\), whose volume is \(\le C(2\delta+C_v\epsilon_-)\delta^{k/2}\le C\delta^{1+k/2}\) (bounded Jacobian; \(\delta\ge C_-\epsilon_-\ge C_v\epsilon_-\)). In both cases the crossing inequality with \(\ell=\frac12\) gives \(\frac12\Pi'(E_\delta)\le\mu'(\mathcal T_\delta)\le M\,\mathrm{vol}'(\mathcal T_\delta)\).
\end{proof}

\emph{Local optical domain (both cases).} The boxes, Lemma~\ref{lem:holval} and the diamond \(O\) below only use \(\Psi\) on \(U_{\mathrm{loc}}=\{u\in[u_1/16,7u_1/8],\ |v|\le v_0,\ |\theta|\le\theta_0\}\), which lies in the normalized ball of radius \(1\) around \(P\) and on which \(\Psi_0\) is a chart; for \(j\) large (case (I)) or on the subsequence (case (II)), \(\Psi\) is \(C^2\)-close to its limit there with uniform bounds; this fixes \(A\) (Lemma~\ref{lem:holval}(b)), then \(\lambda_0\), \(C_\theta'\), \(C_u\), \(C_v\). The diamond \(O\) is fixed next: as the offset \(c\to0\), the diamonds \(O_c\) enter every neighborhood of the null segment \(\gamma([u_1/8,3u_1/4])\), uniformly in \(j\) (otherwise, by the confinement property of the choice of \(r_*\) and bounded causal speeds, a limit causal curve between the limit endpoints would leave that segment, whereas in the normal chart the null segment is their only causal connection); so a fixed small \(c\) gives \(O\subset\Psi(U_{\mathrm{loc}})\) for \(j\) large, and the axial part above \(I\) is strictly inside \(O\); and then \(\delta_0\) is chosen with \(C_\theta\sqrt{3\delta_0}\le\theta_0/2\), \(2\delta_0\le v_0/2\), \(C_u\delta_0\le u_1/16\) and all boxes \(\mathcal B_\delta\), \(D_{\delta,\lambda'}\) (\(\delta\le\delta_0\)) inside \(O\); finally \(C_-\ge\max(1,C_v)\), \(C_+\ge C_2\).

\begin{proof}[Proof of Proposition~\ref{prop:holR}] \emph{Flux upper bound.} Let \(O\) be the causal diamond between \(\gamma(u_1/8)-c\,\partial_t\) and \(\gamma(3u_1/4)+c\,\partial_t\) with \(c\) small: it is causally convex, lies in \(\Psi(U_{\mathrm{loc}})\) (choice of \(r_*\), and \(C^1\)-closeness to the flat diamond) and contains all \(\mathcal B_\delta\), \(\delta\le\delta_0\) (choice of \(\delta_0\) after Lemma~\ref{lem:holtube}). For each arc, \(\gamma^{-1}(O)\) is an interval on which \(v\circ\gamma\) is non-decreasing, so \(\int_{\gamma^{-1}(\mathcal B_\delta)}(v\circ\gamma)'\,dr\le\delta\), and by Lemma~\ref{lem:holtube} \begin{equation}\int_{\mathcal B_\delta}dv(dJ')\le\delta\,\Pi'(E_\delta)\le C_1M\,\delta^{2+k/2}.\label{eq:hol6.2}\end{equation} \emph{Choice of the scale.} \(S\) is non-decreasing on the verticals \(v\mapsto(u,v,0)\) and lies in \([\frac12,4]\) there for \(v\) in the admissible range (Lemma~\ref{lem:holval}(a)). The intervals \([\delta/2,4\delta]\) for \(\delta=8^{-i}\delta_+\), \(\delta\ge C_-\epsilon_-\), have disjoint interiors; there are \(\ge\log_8(\epsilon_+/\epsilon_-)-C\to\infty\) of them, and the sum over them of \(\Phi(\delta)=\int_{I'}[S(u,4\delta,0)-S(u,\delta/2,0)]du\) is \(\le4|I'|\). Choose \(\delta=\delta_j\) with \(\Phi(\delta_j)\to0\).

\emph{Flux lower bound.} On \(D_{\delta,\lambda'}\), integrate \(\partial_vS\) (a.c. part, \(S\) being monotone on verticals) and use Lemma~\ref{lem:holval}(b), then telescope in \(u\) (\(I\pm A\lambda'^2\subset I'\) for \(\lambda_0\) small; no monotonicity in \(u\) is needed, only \(\frac12\le S\le4\)): \[\int_{D_{\delta,\lambda'}}\partial_vS\,du\,dv\,d\theta\le|\mathrm{ann}_{\lambda'}|\Big(\Phi(\delta)+2A\lambda'^2\cdot4\Big),\qquad|\mathrm{ann}_{\lambda'}|=c_k(\lambda'\sqrt\delta)^k.\] For \(p=dS\) timelike, \(dv(A(p))\ge1/(2p(\partial_v))\) (orthonormal frame adapted to \(\partial_v\): \(q(p)\le2p_0(p_0-|\vec p|)\), \(g^{-1}(dv,p)\ge dv_0(p_0-|\vec p|)\), \(dv(\partial_v)=1\)). By (B) and Cauchy--Schwarz, \begin{equation}\int_{D_{\delta,\lambda'}}dv(dJ')\ge\frac m2c\int_{D}\frac{du\,dv\,d\theta}{\partial_vS}\ge c\,m\frac{|D_{\delta,\lambda'}|^2}{\int_D\partial_vS}\ge c_2m\,\frac{\lambda'^k\,\delta^{2+k/2}}{\Phi(\delta)+8A\lambda'^2}.\label{eq:hol6.3}\end{equation} \emph{Counting.} Divide \eqref{eq:hol6.2} and \eqref{eq:hol6.3} by \(\delta^{2+k/2}\) and let \(j\to\infty\) (\(\Phi(\delta_j)\to0\)). \(k=1\): one annulus with \(\lambda'\) fixed and \(c_2m/(8A\lambda')>2C_1M\) has lower limit \(\ge c_2m/(8A\lambda')\), against \eqref{eq:hol6.2}. \(k=2\): \(N>16AC_1M/(c_2m)\) disjoint annuli \(\lambda'_i=2^{-i}\lambda_0\) (fixed number, chosen before \(j\to\infty\)), each with lower limit \(\ge c_2m/(8A)\), contradict \eqref{eq:hol6.2}. This contradicts the negation of Proposition~\ref{prop:holR}. 
\end{proof}

For \(k\ge3\) the series \(\sum\lambda_i'^{k-2}\) converges and the argument stops, as it must (Theorem~\ref{thm:thr}(b)).

\emph{Order of the constants (summary).} The first choices place and order the diamonds in Lemmas~\ref{lem:holG}--\ref{lem:holjumps}; in particular \(C_A\) is the angular constant of Lemma~\ref{lem:holA}. The second group controls the optical chart and the tube. All depend only on the geometry and on \(M/m\), never on \(j\), and are chosen in this order: \(c_M\) (Lemma~\ref{lem:holM}) and \(C_B,h_0\) (Lemma~\ref{lem:holB}); \(\eta_*\le c_M/(4C_g)\) (with the smallness of Lemma~\ref{lem:holG}) and \(\eta_0\le\eta_*\); \(\lambda\) with \(\lambda C_A\le\eta_0/100\) (so \(\lambda\le\eta_0\), as we take \(C_A\ge1\)), and \(u_1=\lambda/2\); \(B\ge100\); \(C_2\ge6/\eta_0\); then \(r_*\) is reduced (in particular \(CR^2\le\lambda\) in Lemma~\ref{lem:holG}, and \(r_*\le h_0\), where \(h_0\) serves in Lemma~\ref{lem:holB} for \(C_1=1\) and \(C_1=C_B\); so that lemma applies to every height \(h\le r_*\)). On the local optical domain (after Lemma~\ref{lem:holtube}): \(A\) (Lemma~\ref{lem:holval}(b)), then \(\lambda_0\) with \(C\lambda_0^2\le u_1/128\) and \(I\pm A\lambda_0^2\subset I'\), the constants \(C_\theta',C_u,C_v\), the diamond \(O\), then \(\delta_0\), \(C_-\), \(C_+\ge C_2\); finally \(j\) is taken large. No constant is chosen in terms of a later one. In case (II) of Lemma~\ref{lem:holtube}, \(r_*\) is fixed before the extraction, and the tube \(U\) of Lemma~\ref{lem:holtube} and the constants of the local optical domain are chosen on the extracted subsequence; this is harmless, since the contradiction is reached along that subsequence.

\subsection{Continuity below a critical contrast}

\begin{proof}[Proof of Theorem~\ref{thm:thrK}] We argue by contradiction. A smooth majorant touches the upper envelope along a null generator, and localized tests at the contact point then force the density contrast to be at least $K(D)$. Let \(s=\tau^{*+}\) (upper representative, Lemma~\ref{lem:cu1-1}). If the envelopes agree at \(X_0\), \(\tau^*\) is continuous there, since one is upper and the other lower semicontinuous. Otherwise \(\tau^{*+}(X_0)>\tau^*_-(X_0)\), and Proposition~\ref{prop:thrN} with \(P=X_0\) gives a null geodesic \(\gamma\) with \(\gamma(0)=X_0\), an open interval \(I_0\ni0\) and \(a<b\) with \(\tau^*_-<a<b<B(u):=s(\gamma(u))\) on \(I_0\). We shorten \(I_0\) so that \(\gamma(\bar I_0)\subset U\); \(B\) is non-decreasing and upper semicontinuous.

\textbf{Step 1: \(B\) is constant on no open interval.} Otherwise, in Step 4 of the proof of Theorem~\ref{thm:thr}(a) (\eqref{eq:thr4.4}) on a subinterval, \(\int_I(B(u)-B(u-A\lambda^2))du=0\) for a fixed small \(\lambda\), so the left side of \eqref{eq:thr4.4} is \(o(1)\) and \eqref{eq:thr4.5} gives a flux \(\gg\delta^{2+k/2}\) in one annulus, against \eqref{eq:thr4.3}, for every \(k\ge1\).

\textbf{Step 2: a smooth contact majorant.} Pick \(u_1<u_2<u_3\) in \(I_0\) with \(B(u_1)<B(u_2)<B(u_3)\). Choose a smooth \(\ell_0\) with \(\ell_0'>0\), \(\ell_0(u_2)-\ell_0(u_1)<B(u_2)-B(u_1)\) and \(\ell_0(u_3)-\ell_0(u_2)>1\ge B(u_3)-B(u_2)\). Then \((\ell_0-B)(u_2)\) is smaller than its values at \(u_1\) and \(u_3\), so the lower semicontinuous function \(\ell_0-B\) attains its minimum on \([u_1,u_3]\) at an interior point \(u_0\). Put \(\ell=\ell_0-\min(\ell_0-B)+(u-u_0)^2\): \(\ell\ge B\) on \([u_1,u_3]\), \(\ell(u_0)=B(u_0)\), \(\ell-B\ge(u-u_0)^2\), hence \(\ell-B\ge c(K)>0\) on every compact \(K\not\ni u_0\), and \(\ell'(u_0)=\ell_0'(u_0)>0\). We work on a closed interval around \(u_0\) inside \((u_1,u_3)\). Divide \(s\), \(\ell\), \(B\) and the envelopes \(\tau^{*\pm}\) by \(\ell'(u_0)\), keeping the names, and multiply \(\Pi\) and \(J\) by it (no change of chart; occupation, crossing inequality and \(J=A(ds)\mu\) are preserved by the homogeneity of \(A\); the levels run over \([0,1/\ell'(u_0)]\) and the trajectories become \(h\mapsto X(\ell'(u_0)h)\)): now \(\ell'(u_0)=1\), and for any \(\sigma>0\) we may shrink the interval so that \(|\ell'-1|\le\sigma\).

\textbf{Step 3: null Fermi coordinates.} Along \(\gamma\) take a parallel frame \((L,\mathsf n,E_i)\), \(L=\gamma'\), \(g(L,\mathsf n)=1\), \(g(\mathsf n,\mathsf n)=1\), \(g(E_i,E_j)=-\delta_{ij}\), the other products \(0\), and \((u,v,z)\mapsto\exp_{\gamma(u)}(v\,\mathsf n+z^iE_i)\). Then \(g=2\,du\,dv+dv^2-|dz|^2+O(v^2+|z|^2)\), \(\sqrt{|\det g|}=1+O(v^2+|z|^2)\) (as in the proof of Proposition~\ref{prop:thrL}), \(\partial_v\) is future timelike. Put \(y=|z|^2/v\). On boxes \(u\in I\), \(\delta<v<2\delta\), \(0\le y\le y_0\), for \(y_0\) and then \(\delta\) small: 1. \(s(u,v,z)\ge B(u-Cy)\): the coordinate segment from \(\gamma(u-Cy)\) has square \(2Cyv+v^2-|z|^2+O(\dots)=(2C-1)|z|^2+v^2+O(\dots)>0\), and \(s\ge\tau^{*+}(x)\) on \(I^+(x)\). 2. \emph{Flux components:} \(\int_{\mathrm{box}}|dJ^u|\le C\delta^{n+1}\), \(\int|dJ^v|\le C\delta^{n+2}\), \(\int|dJ^z|\le C\delta^{n+3/2}\), \(n=k/2\). Indeed the box is covered by a fixed number of optical boxes of Theorem~\ref{thm:thr}(a) at comparable scales (the optical coordinate \(\tilde v=c(u)v+O(|z|^2+v^2)\), \(c>0\), since \(d\tilde v\) and \(dv\) are both proportional to \(g(\gamma',\cdot)\) on \(\gamma\)), each taken in a causally convex neighborhood as there, whose visiting arcs have \(\Pi\)-mass \(O(\delta^{n+1})\) (Step 2 of Theorem~\ref{thm:thr}(a)) and whose variations \emph{during their visits to the box} are \(O(1)\) in \(\tilde u\), \(O(\delta)\) in \(\tilde v\) and \(O(\sqrt\delta)\) in \(\theta\). For \(\tilde v\), which is non-decreasing along arcs in the chart, this is the length of its range on the box, whatever the number of returns; for \(\theta\) it follows from \(|d\theta|^2\le C\,d\tilde v\) and Cauchy--Schwarz over a bounded time. The Fermi \(v\) vanishes on \(\gamma\) with \(dv(\partial_\theta)=0\) there (the cone is orthogonal to \(\gamma'\)), for every \(\tilde u\), so \(\partial_{\tilde u}v=O(|\theta|^2+\tilde v)=O(\delta)\), \(\partial_\theta v=O(\sqrt\delta)\); and \(\partial_{\tilde u}z=O(\sqrt\delta)\). Integrating over the visits, and multiplying by the \(\Pi\)-mass of the visiting arcs, gives the three bounds. 3. \(\frac\varepsilon2\le w:=\ell+\varepsilon-s\le C_\ell\) for \(v\le v^*(\varepsilon)\), \(C_\ell\) fixed by the contact majorant before \(\sigma,\varepsilon,v_*\) (upper semicontinuity of \(s\) at \(\gamma\), \(\ell\ge B\), compactness in \(u\)), and \(w\ge c\) independently of \(\varepsilon\) where \(|u-u_0|\ge c'\).

\textbf{Step 4: a level-dependent test with almost null gradient.} We need two estimates with the same weight. Along the arcs we can estimate the weighted mean of $\rho X$, where $X=\xi(A(ds))$ and $\xi$ is the covector in \eqref{eq:thrKE}. To recover the contrast by Cauchy--Schwarz we also need the mean of $1/X$, and this second estimate dictates the test: we first keep the level $h$ independent of the point, then evaluate at $h=s(x)$. In the flat calculation the condition that $\xi$ be null selects \eqref{eq:thrKr}; a small positive number $\nu$ keeps it timelike. The choice $\lambda_*=\min(w,\lambda_0)$ just before \eqref{eq:thrKab} does two jobs: it makes the term $-G$ in \eqref{eq:thrKid} nonpositive, and it reduces the remaining coefficient to the scalar quantity estimated in (d).

Put $n=k/2$, $\mu_D=\sqrt{D-1}$ and
\[R_D=1-\frac{2\sqrt{D-1}}D=\frac{(\mu_D-1)^2}{D}.\]
From here on $\nu$ is a number in $(0,\frac14]$. Let $\hat y=(1-\nu)y$, and for $y,w>0$ let $r=r(y,w)\in(0,k)$ and $\omega=\omega(y,w)$ be given by
\begin{equation}\label{eq:thrKr}
\frac w{\hat y}=\frac{2(k-r)}{Dr^2},\qquad \omega=\frac{\hat y}{r^2}.
\end{equation}
Explicitly, $r=2k/\big(1+\sqrt{1+2Dkw/\hat y}\big)$. Since $\hat y+w=\omega\,(r^2+2(k-r)/D)$, we have $c(y+w)\le\omega\le C(y+w)$. The functions $r$ and $\omega$ are homogeneous of degree $0$ and $1$ in $(y,w)$. Our test function, a function of the point and of the level $h$, is
\[\psi=v^{-n-1}\varphi(y,w),\qquad \varphi=\omega^{-n}(r+2)^{-k-1},\qquad w=\ell(u)+\varepsilon-h .\]
Differentiating \eqref{eq:thrKr} we obtain
\begin{equation}\label{eq:thrKE}
\begin{gathered}
W:=-\partial_w\varphi=\tfrac D2\,\omega^{-n-1}(r+2)^{-D},\qquad d\psi=v^{-n-1}W\,(dh-\xi),\\
\xi=\ell'du+2\omega\,\frac{dv}v+\frac{2(1-\nu)}r\,\frac{z\cdot dz}v .
\end{gathered}
\end{equation}
Let $g_0=2\,du\,dv-|dz|^2$; this is the flat form used below, and the term $dv^2$ of $g$ (Step 3) is treated as part of the perturbation. For $g_0$ and $\ell'=1$, $g_0^{-1}(\xi,\xi)=4\nu\omega/v$, small compared with $\omega/v$: $\xi$ is timelike but almost null. For $\nu=0$ and $\ell'=1$, the condition $g_0^{-1}(\xi,\xi)=0$ is what determines \eqref{eq:thrKr} among the functions of homogeneity $-n$; the parameter $\nu$ keeps $\xi$ timelike.

Constants $C$ may depend on $\nu$. We use the frame
\[e_1=\partial_u,\qquad e_2=\frac v\omega\,\partial_v,\qquad e_{2+i}=\sqrt{v/\omega}\;\partial_{z_i},\]
in which $\xi$ has components $(\ell',2,2\sqrt{1-\nu}\,z/|z|)$ and $g_0$ is $\frac v\omega$ times the constant form $2x_1x_2-|x'|^2$. In the box, with $w\le C_\ell$ and $\omega\ge c\varepsilon$, the metric $\frac\omega v\,g$ differs from this form by $O((v+y)\omega+(v+y)\sqrt{\omega v}+v/\omega+v+y)$. Given $\sigma$, we take $y_0$ small in terms of $\sigma$ and $C_\ell$, and then $v\le v^*(\varepsilon)$, so that the difference is at most $\sigma$; we also have $|\ell'-1|\le\sigma$ (Step 2). For $\sigma$ small in terms of $\nu$, $\xi$ is future timelike, so $X:=\xi(A(ds))=g^{-1}(\xi,ds)/q(ds)>0$ a.e.

Let $\chi=\chi_1(u)\chi_2(y)\chi_3(v)$ be cut-offs ($\chi_1=1$ near $u_0$; $\chi_2=1$ on $[0,y_0/2]$, supported in $y<y_0$; $\chi_3$ supported in $(v_*,v^*)$, $=1$ on $[2v_*,v^*/2]$, $|v\chi_3'|\le C$), with support in $U$, $d\Xi=\chi\,v^{-n-1}du\,dv\,dz$, $N=\int W\,d\Xi$ and $\mathcal L=\log(v^*/v_*)$. Here and below $w=\ell+\varepsilon-s$ in the arguments of $W$. We write $o(N)$ for a quantity $O_\sigma(\mathcal L)+O_{\sigma,\varepsilon}(1)$, with constants independent of $v_*$; by (a) below, its quotient by $N$ tends to $0$ when $v_*\to0$ and then $\varepsilon\to0$, for fixed $\sigma$ and $\nu$.

\emph{(a) Size: $N\ge c_\sigma\mathcal L\ln(1/\varepsilon)$ for $\varepsilon$ and then $v_*$ small.} With $z=\sqrt v\,\zeta$, $d\Xi=du\,d\zeta\,dv/v$ where $\chi=1$. For $\varepsilon\le u-u_0\le c_\sigma$ and $|\zeta|^2\le(u-u_0)/C$, fact 1 gives $s\ge B(u_0)=\ell(u_0)$, so $w\le3(u-u_0)$, $\omega\le C(u-u_0)$ and $W\ge c(u-u_0)^{-n-1}$. The integral over $\zeta$ is at least $c(u-u_0)^{-1}$; integrate in $u$ and $v$.

\emph{(b) Along the trajectories.} On the support of $\chi$ and at the levels $h=s(x)$ we have $w\ge\varepsilon/2$. We multiply $\psi$ by a smooth cut-off in $w$, equal to $1$ for $w\ge\varepsilon/2$ and to $0$ for $w\le\varepsilon/4$; this changes nothing along the arcs. Then $\chi\psi$ is a smooth function of $u,v,h$ and $z$, except on the axis $\{z=0\}$, where it is Lipschitz in the point and the level ($r$ is a smooth function of $\sqrt y$ by \eqref{eq:thrKr}). Along a.e.\ arc ($S=0$, so arcs are absolutely continuous in the level) $h\mapsto\chi\psi(X(h),h)$ is absolutely continuous and vanishes at both ends, and by \eqref{eq:thr1.1} the axis is met for a null set of levels only. Integrating its derivative over $h$ and $\Pi$, with $J=A(ds)\mu$ and $d\mu=\rho j_g\,du\,dv\,dz$,
\[\int W\rho\,j_g\,X\,d\Xi=\int W\rho\,j_g\,d\Xi+\int\psi\,d\chi(dJ).\]
On each dyadic band in $v$, fact 2 bounds the last term by $C_\sigma$ on $\operatorname{supp}\chi_1'$ and $\operatorname{supp}\chi_2'$, where $\omega\ge c_\sigma$ (use $|dy|\le C(|dv|\,y/v+|dz|\,|z|/v)$), and by $C_{\sigma,\varepsilon}$ on the two terminal bands. As $j_g=1+O(\sigma)$, $\int W\rho X\,d\Xi\le(1+C\sigma)\int W\rho\,d\Xi+o(N)$.

\emph{(c) A linear bound for $1/X$.} We look for the best upper bound of $1/X$ that is linear in $ds$, because such a bound can be integrated by parts. At the critical paraboloid below the loss is exactly a square, and this is where $R_D$ comes from. For a future timelike covector $\xi$ the function
\[\mathcal N_\xi(p)=\frac{g^{-1}(p,p)}{g^{-1}(\xi,p)}\qquad(g^{-1}(\xi,p)>0)\]
is concave and homogeneous of degree one: in an orthonormal frame with first vector along $\xi$ it is $|\xi|^{-1}(p_0-|\vec p|^2/p_0)$. So it lies below its tangent planes: for every $P$ with $g^{-1}(\xi,P)>0$,
\begin{equation}\label{eq:thrKtan}
\mathcal N_\xi(p)\le p(V),\qquad V=d\mathcal N_\xi(P),\quad\text{with equality at }p=P.
\end{equation}
It does not change when $g$ is multiplied by a function, and $1/X=\mathcal N_\xi(ds)$. We choose the tangent plane at
\[P_\lambda=du+\lambda\,\frac{dv}v-2\lambda\,\frac{z\cdot dz}{|z|^2},\]
the differential of $u-\lambda|z|^2/(y_1v)$ at a point where $y=y_1$. These paraboloids are the natural barriers near a light ray, and $\lambda=w$ is the critical value in (d). For $g_0$ and $\ell'=1$ let
\begin{equation}\label{eq:thrKh}
\mathfrak h(\lambda):=\mathcal N_\xi(P_\lambda)=\frac{2\lambda(1-2\lambda/y)}{2\omega+\lambda\,(1+4(1-\nu)/r)},\qquad0\le\lambda\le\frac y2 .
\end{equation}
It is strictly concave (a linear function plus a negative multiple of $1/(c_1+c_2\lambda)$), vanishes at both ends and has one maximum point, $\lambda_0=\frac y2\big(1+\sqrt{1+(1+4(1-\nu)/r)\,y/(4\omega)}\big)^{-1}$. Put $\lambda_*=\min(w,\lambda_0)$ and let $V=a\,\partial_u+b\,v\partial_v+c\,z\cdot\partial_z$ be the vector \eqref{eq:thrKtan} for $g_0$, $\ell'=1$ and $P=P_{\lambda_*}$. The functions $a,b,c$ of $(y,w)$ are continuous and homogeneous of degrees $0,-1,-1$. By \eqref{eq:thrKtan} and its derivative in $\lambda$,
\begin{equation}\label{eq:thrKab}
\beta:=b-2c=\mathfrak h'(\lambda_*)\ge0,\qquad a+w\beta=\mathfrak h(\lambda_*)+(w-\lambda_*)\mathfrak h'(\lambda_*)=\mathfrak h(\lambda_*),
\end{equation}
because either $\lambda_*=w$ or $\mathfrak h'(\lambda_*)=0$. Since $\lambda_*\le\min(w,y)$ and $\omega\ge c(y+w)$, the components $(1,\lambda_*/\omega,-2\lambda_*z/(|z|\sqrt{y\omega}))$ of $P_{\lambda_*}$ in our frame are bounded, and its product with $\xi$ for the constant form is at least $2$. So the components of $V$ are bounded: $|a|+\omega|b|+\sqrt{y\omega}\,|c|\le C$. Now let $g$ be the true metric, and let $T_0=\partial_u+\frac v\omega\,\partial_v$, with components $(1,1,0)$ in our frame. The covectors $p$ that are future causal for $g$ and normalized by $p(T_0)=1$ have components in a fixed compact set, on which the product of $p$ and $\xi$ for the constant form is at least $c_\nu>0$. So on this set $\mathcal N_\xi$ for $\frac\omega vg$ differs by at most $C\sigma$ from the same function for the constant form and $\ell'=1$, for which \eqref{eq:thrKtan} holds. Both sides being homogeneous of degree one in $p$, we get, a.e.\ on the support of $\chi$,
\begin{equation}\label{eq:thrKlin}
\frac1X\le ds(V)+C\sigma\,ds(T_0).
\end{equation}

\emph{(d) The key inequality: $a+w\beta\le R_D+C_0\nu$.} For $\nu=0$ the difference will be a perfect square. By homogeneity take $\hat y=1$, so $y=1/(1-\nu)$, $\omega=r^{-2}$ and $w=2(k-r)/(Dr^2)$. By \eqref{eq:thrKab} we must bound $\mathfrak h(\lambda_*)$. If $\lambda_*=\lambda_0<w$, then $\mathfrak h(\lambda_*)=\max\mathfrak h$. The denominator of \eqref{eq:thrKh} decreases when $r$ increases, so this maximum increases when $w$ decreases. Moreover $\lambda_0-w$ is continuous in $w$, negative at the given $w$ and positive for $w$ small. So $\mathfrak h(\lambda_*)$ is at most the maximum for some $w'<w$ with $\lambda_0=w'$, and in all cases it is enough to bound $\mathfrak h(w)$ for $w\le y/2$. For $\nu=0$, put $j=k-r$, so that $D=r+j+2$ and $\mu_D^2=r+j+1$. Then
\begin{equation}\label{eq:thrKsq}
\begin{aligned}
\mathfrak h(w)&=\frac{2w(1-2w)}{2r^{-2}+w(1+4/r)}=\frac{2j(r^2+jr-2j)}{D\,r\,(r+2j)}\\
&=R_D-\frac{\big((\mu_D-1)r-2j\big)^2}{D\,r\,(r+2j)}\le R_D .
\end{aligned}
\end{equation}
For the last equality, multiply by $Dr(r+2j)$ and use $DR_D=D-2\mu_D$: it says that $\mu_D^2r^2+(r+2j)^2-2\mu_Dr(r+2j)$ is the square of $\mu_Dr-(r+2j)$. For $\nu>0$ the numerator increases by $4\nu w^2$ and the denominator decreases at most by the factor $1-\nu$, so $\mathfrak h(w)\le(R_D+4\nu w)/(1-\nu)$ with $w\le y/2\le1$.

\emph{(e) The mean of $1/X$.} We claim that
\begin{equation}\label{eq:thrKmean}
\int\frac WX\,d\Xi\le(R_D+C_0\nu+C\sigma)\,N+o(N).
\end{equation}
Under \eqref{eq:thrB}, $s\in W^{1,1}_{\mathrm{loc}}(\cR^\circ)$ (Theorem~\ref{thm:bvW}). For $\alpha\in\{a,b,c\}$ put $\Gamma_\alpha(y,w)=\int_w^\infty(W\alpha)(y,w')\,dw'$. If the integrand~$F$ is homogeneous of degree $-q-1$, then $\Gamma_\alpha=y^{-q}\int_{w/y}^\infty F(1,t)\,dt$. As $F$ is continuous, $\Gamma_\alpha$ is $C^1$ on $\{y,w>0\}$, although $\lambda_*$ is only continuous, and
\begin{equation}\label{eq:thrKGam}
|\Gamma_a|\le C\omega^{-n},\qquad|\Gamma_b|\le C\omega^{-n-1},\qquad|\Gamma_c|\le C\,y^{-1/2}\omega^{-n-1/2}.
\end{equation}
As $\partial_w\Gamma_\alpha=-W\alpha$ and $dw=\ell'du-ds$, the chain rule for $\Gamma_\alpha(y,w(x))$, with $v\partial_vy=-y$ and $z\cdot\partial_zy=2y$, gives a.e.
\begin{gather*}
W\,ds(V)=\ell'Wa+\partial_u[\Gamma_a]+v\partial_v[\Gamma_b]+z\cdot\partial_z[\Gamma_c]+y\,\partial_yG,\\
G:=\Gamma_b-2\Gamma_c=\int_w^\infty W\beta\,dw'\ge0,
\end{gather*}
where brackets denote functions of the point $x$ and $\partial_yG$ is the partial derivative at fixed $w$. Multiply by $\chi v^{-n-1}$ and integrate by parts. The powers of $v$ and $z$ give $n\Gamma_b-2n\Gamma_c=nG$. Euler's identity for $G$, of degree $-n-1$, gives $y\partial_yG=-(n+1)G+wW\beta$. So
\begin{equation}\label{eq:thrKid}
\int W\,ds(V)\,d\Xi=\int\big(W(\ell'a+w\beta)-G\big)\,d\Xi+\mathcal E ,
\end{equation}
where $\mathcal E$ contains the derivatives of $\chi$. These computations are made on $\{|z|\ge\eta\}$, where the functions $\Gamma_\alpha$ are $C^1$ with bounded derivatives on the support of $\chi$; for fixed $v_*$ the boundary terms on $\{|z|=\eta\}$ are $O(\eta^{k-1})$ and disappear when $\eta\to0$. In $\mathcal E$, on $\operatorname{supp}\chi_1'\cup\operatorname{supp}\chi_2'$ we have $\omega\ge c_\sigma$ and \eqref{eq:thrKGam} is integrable in $\zeta$ ($k\ge2$), so these terms are $O_\sigma(\mathcal L)$; the two terminal bands give $O_{\sigma,\varepsilon}(1)$. So $\mathcal E=o(N)$. By (d), $G\ge0$ and $|a|\le C$, the integral on the right of \eqref{eq:thrKid} is at most $(R_D+C_0\nu+C\sigma)N$. The same computation with $T_0$ in place of $V$ ($a=1$, $b=1/\omega$, $c=0$) gives $\int W\,ds(T_0)\,d\Xi\le CN+o(N)$, since $w\le C\omega$. With \eqref{eq:thrKlin} this proves \eqref{eq:thrKmean}.

\textbf{Step 5: conclusion.} Let $\mathbb E$ be the mean for the probability $W\,d\Xi/N$. By (b), (e) and the Cauchy--Schwarz inequality for $\sqrt\rho=\sqrt{\rho X}\cdot X^{-1/2}$,
\[(\mathbb E\sqrt\rho)^2\le\mathbb E(\rho X)\,\mathbb E(1/X)\le\big(R_D+C_0\nu+C\sigma+o(1)\big)\,\mathbb E\rho .\]
On the other hand $m_U\le\rho\le M_U$ a.e.\ on the support of $\chi$, and $(\sqrt\rho-\sqrt{m_U})(\sqrt{M_U}-\sqrt\rho)\ge0$ gives $\rho+\sqrt{m_UM_U}\le(\sqrt{m_U}+\sqrt{M_U})\sqrt\rho$, hence
\[\frac{(\mathbb E\sqrt\rho)^2}{\mathbb E\rho}\ge\frac{4\sqrt{m_UM_U}}{(\sqrt{m_U}+\sqrt{M_U})^2}=1-\Big(\frac{\sqrt{M_U}-\sqrt{m_U}}{\sqrt{M_U}+\sqrt{m_U}}\Big)^2 .\]
So the last expression is at most $R_D+C_0\nu+C\sigma+o(1)$. Let $v_*\to0$, $\varepsilon\to0$, $\sigma\to0$ and $\nu\to0$ in this order: it is at most $R_D=1-\kappa_D^2$, against \eqref{eq:Kcond}.
\end{proof}

\begin{remark}\label{rem:thrK}
(i) The two global bounds are used for the structure of the jump (Proposition~\ref{prop:thrN}), in Step 1, in fact 2, and to have $S=0$ and $s\in W^{1,1}_{\mathrm{loc}}$; the value of the contrast enters only in Step 5, and only near $X_0$. (ii) We do not claim that $K(D)$ is optimal. Part of the loss comes from the contact in Step 2, which is known at one point only: with only the lower bound for $N$ used in (a), $-n$ is the critical homogeneity of $\varphi$, for which $N$ exceeds the boundary terms by a logarithm. (iii) The conclusion is qualitative; a H\"older bound under \eqref{eq:Kcond} is not claimed.
\end{remark}

For comparison, see the condition of Cordes~\cite{Cor56} on the dispersion of the coefficients of linear elliptic equations. For discontinuous solutions of degenerate linear elliptic equations, see~\cite{FSSC98,Zho08}; the authors of~\cite{FSSC98} also construct unbounded solutions. Neither enters the proofs above.

\subsection{Uniform stability in low dimensions}\label{sec:unifstab}
We combine the H\"older bound with the stability in the density of Theorem~\ref{thm:dstab}. As there, $\tau_p$ and $\tau_q$ are the maximizers for the densities $p$ and $q$, and $\omega=\frac12(p+q)$.

\begin{corollary}[Uniform stability]\label{cor:dstabunif}
Let $D\le4$ and $\Lambda\ge1$. There are $C<\infty$ and $\beta>0$, depending only on the geometry and on $\Lambda$, such that for any two probability densities $p$ and $q$ with $\operatorname{ess\,sup}\le\Lambda\operatorname{ess\,inf}$,
the continuous representatives of Theorem~\ref{thm:thr}(a) satisfy
\[
\sup_{\bar{\mathcal R}}|\tau_p-\tau_q|\le C\Vert p-q\Vert_{L^1}^{\beta/(2\beta+D)} .
\]
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:dstabunif}]
By Theorem~\ref{thm:thr}(a), $w=\tau_p-\tau_q$ is H\"older continuous on $\bar{\mathcal R}$ with constants $C,\beta$ of the stated type. If $|w|=\delta$ at some point, then $|w|\ge\delta/2$ on a set of volume at least $c\,\delta^{D/\beta}$. Since $\omega$ is bounded below by a constant depending on the geometry and on $\Lambda$, Theorem~\ref{thm:dstab}(b) gives $\delta^{2+D/\beta}\le C\Vert p-q\Vert_{L^1}$.
\end{proof}

\clearpage
\part{Null boundaries}
\section{The causal diamond}\label{sec:Cdiamond}
Here the boundary is null, and the bounds of Part~I degenerate there. We prove that $\tau^*$ is nevertheless smooth inside the diamond, and we compute how all its level sets meet at the corner sphere, with the exact order of the error.

Throughout, $\diamond=\{(t,x)\in\mathbb R^{1,D-1}:|t|+|x|<1\}$ is the causal diamond of Minkowski space with constant density, $\Sigma_c=\{t=0,\ |x|=1\}$ is its corner sphere, and $\tau^*_\diamond$ is its entropic time, which exists and is unique (\cite{ArtA}, Theorem~4.19). Here a \emph{classical temporal solution} is $C^2$ with future timelike differential in the open diamond; boundary limits are imposed only where specified.

\subsection{Interior regularity}
\begin{theorem}[The diamond is classical]\label{thm:Cdiamond}
Let $D\ge3$. The upper semicontinuous representative of $\tau^*_\diamond$ is smooth in $\diamond$ and solves $\operatorname{div}(\nabla\tau/q(\nabla\tau))=0$ classically, and on every compact set $Q\subset\diamond$, the axis included, $\nabla\tau^*_\diamond$ stays in a compact subset $K_Q$ of the open future cone. Moreover $\tau^*_\diamond$ is the only classical temporal solution in $\diamond$ with values in $[0,1]$ that tends to $0$ on the past null boundary and to $1$ on the future null boundary away from the corner sphere.
\end{theorem}

The content of the theorem is the uniform timelike margin of the gradient on compact sets, axis included; once it is known, smoothness also follows from Ohanyan's interior theorem~\cite{Oha26}, Theorem~1.5 (for the logarithmic case $p=0$, Definition~2.5 there), which we credit; for the $p$-d'Alembertian see also~\cite{BGMOS24}. The theorem is about the diamond with null boundary; it does not address Conjecture~7.1 of~\cite{AJ26}, which concerns another setting.

\paragraph{Idea.} We approximate the diamond from outside by smooth regions with spacelike faces in a rotationally symmetric ultrastatic spacetime with compact Cauchy surfaces, flat near the diamond. Theorem~\ref{thm:Q1} makes each approximating solution classical up to the boundary, and the rotational symmetry makes it radial. For a radial solution the tilt $m$ vanishes on the axis, and a maximum principle for $m$ gives a tilt bound on compact subsets of the diamond that is uniform in the approximation; the speed then follows from an interior Harnack inequality for $z=1/\tau_t$.

\paragraph{Notation.} In this subsection $\rho$ is the radius, since the density is constant: $k=D-2$, $\rho=|x|$, $u=t-\rho$, $v=t+\rho$, $s=v-u=2\rho$, $\theta(u,v)=\tau$, $m=\ln(\theta_u/\theta_v)$ (twice the signed radial rapidity of $\nabla\tau$ with respect to $\partial_t$), $\lambda=\sqrt{\theta_u\theta_v}$, so that $q(\nabla\tau)=4\lambda^2$ and $\tau_t=2\lambda\cosh(m/2)$. For a $C^3$ solution with $\theta_u,\theta_v>0$ of an equation $\partial_u(e^r/\theta_u)+\partial_v(e^r/\theta_v)=0$, $m$ solves the closed tilt equation (Lemma~\ref{lem:tilt2})
\begin{equation}\label{eq:Mdiamond}
e^{-m}(m_{uu}-m_u^2+r_um_u-r_{uu})+e^{m}(m_{vv}+m_v^2+r_vm_v+r_{vv})=0,
\end{equation}
and for the radial weight $r=k\ln s$ the zero-order term is $-(2k/s^2)\sinh m$, which pulls $m$ back to $0$.

\paragraph{Approximants.} Let $(S^{D-1},\sigma)$ carry a smooth metric $\sigma=d\rho^2+\phi(\rho)^2d\Omega^2$, $0\le\rho\le\rho_S$, invariant under the rotations fixing the pole $\{\rho=0\}$, with $\phi(\rho)=\rho$ for $\rho\le3$ (a flat ball of radius $3$ capped smoothly; the cap is fixed once and for all, depending only on $D$, so that the constants below depend only on $D$). The static spacetime $M=\R_t\times S^{D-1}$, $g=dt^2-\sigma$, is globally hyperbolic with compact Cauchy surfaces $\{t=c\}$, flat on $\{\rho<3\}$, and invariant under these rotations and under $t\mapsto-t$; the diamond $\diamond=\{|t|+\rho<1\}$ sits in its flat part. For $\varepsilon\in(0,\frac18)$, with $w=\varepsilon/4$, let $F(\rho)=\varepsilon+(1-\varepsilon)w+[1-(1-\varepsilon)\max(\rho,w)]_+$, $f_1=F*\kappa_w$ with $\kappa_w$ an even smooth mollifier supported in $(-w/2,w/2)$ (with $F$ extended evenly to $\rho<0$), and $f_0=-f_1$. Then $f_1$ is constant for $\rho\le w/2$ and for $\rho\ge2$, hence a smooth function on $S^{D-1}$, and (a) $|f_1'|\le1-\varepsilon$; (b) $f_1'\le0$; (c) $f_1(\rho)\ge1-\rho+\varepsilon$ for $\rho\le1$; (d) $f_1\ge\varepsilon$ everywhere, and $f_1\le5\varepsilon/4$ for $\rho\ge1+2\varepsilon$; (e) the region $R_\varepsilon=\{f_0(\rho)<t<f_1(\rho)\}\subset M$ contains $\diamond$, and $|R_\varepsilon\setminus\diamond|\le C_D\varepsilon$; (f) $T_+:=\sup f_1\le1+\varepsilon$. The faces $\Sigma_i=\{t=f_i\}$ are smooth spacelike Cauchy surfaces by (a), with $\Sigma_1\subset I^+(\Sigma_0)$. The functional is $\mathcal S_{R_\varepsilon}(\tau)=\int_{R_\varepsilon}\ln h(d\tau)\,d\mathrm{vol}_g$, where $h(p)=\sqrt{q(p)}$ as in~\cite{ArtA} and only the absolutely continuous part of $d\tau$ enters. Up to the factor $|R_\varepsilon|$ and an additive constant it is $\cS_\rho$ for the uniform density, and on $\diamond$ it is the functional of the diamond.

\begin{lemma}[Classical radial approximants]\label{lem:A1}
For $D\ge3$, the maximizer $\tau_\varepsilon$ of $\mathcal S_{R_\varepsilon}$ on $\mathcal M_D(R_\varepsilon)$ is a classical temporal solution, smooth up to the boundary. It is invariant under the rotations fixing the pole, so on $\{\rho<3\}$ it is radial, $\tau_\varepsilon(t,x)=\theta_\varepsilon(t-|x|,t+|x|)$, and $\tau_\varepsilon(-t,x)=1-\tau_\varepsilon(t,x)$. Its tilt $m_\varepsilon$ is continuous on $\bar R_\varepsilon\cap\{\rho<3\}$, $m_\varepsilon=0$ on the axis $\{\rho=0\}$, and $m_\varepsilon=2\operatorname{artanh}f_i'$ on $\Sigma_i$.
\end{lemma}

\begin{proof}
Theorem~\ref{thm:Q1} applies to $(M,g)$, $\Sigma_0,\Sigma_1$ and the constant density. The isometries of $(M,g)$ that preserve $R_\varepsilon$ and the time orientation preserve $\mathcal S_{R_\varepsilon}$, so the symmetries follow from uniqueness: for such an isometry $\phi$, $\tau_\varepsilon\circ\phi$ is again a classical temporal solution with traces $0,1$, and Theorem~\ref{thm:Uniq}(b) (through Proposition~\ref{prop:Cal}, whose proof uses only a finite atlas of $\bar R_\varepsilon$, not the topology of the Cauchy surfaces) gives $\tau_\varepsilon\circ\phi=\tau_\varepsilon$. The reflection $\varphi:t\mapsto-t$ reverses the time orientation and preserves $R_\varepsilon$, because $f_0=-f_1$; for it, $1-\tau_\varepsilon\circ\varphi$ is a classical temporal solution with traces $0,1$, so $\tau_\varepsilon\circ\varphi=1-\tau_\varepsilon$. A smooth radial function has $\tau_\rho=0$ on the axis, so $\theta_u=\theta_v$ there and $m=0$; since $d\tau_\varepsilon$ is timelike, $\theta_u,\theta_v>0$ up to the axis, and $m$ is continuous. On $\Sigma_i$, $d\tau$ is conormal to $\{t=f_i(\rho)\}$, so $\tau_\rho/\tau_t=-f_i'$ and $m=\ln\frac{1+f_i'}{1-f_i'}$.
\end{proof}

\begin{lemma}[Tilt, uniformly in $\varepsilon$]\label{lem:A2}
Let $u_1,v_1\in(-1,1)$, $a=\max(2,\log_4(2k+1))$, $\beta=a\ln(4/(u-u_1))$ and $\tilde\beta=a\ln(4/(v_1-v))$. For $\varepsilon\le\varepsilon_0=\min((1+u_1)/2,(1-v_1)/2)$, $m_\varepsilon\le\beta$ on $\Omega=\{s>0,\ u>u_1\}\cap R_\varepsilon$ and $m_\varepsilon\ge-\tilde\beta$ on $\{s>0,\ v<v_1\}\cap R_\varepsilon$.
\end{lemma}

\begin{proof}
On $\Omega$, $u\le t\le T_+$, so $d_0=u-u_1\le2$; a point of $\Omega$ with $\rho\ge1+2\varepsilon$ would have $\rho<t-u_1<5\varepsilon/4-u_1<1+2\varepsilon$, so $\Omega\subset\{\rho<2\}$, where $g$ is flat and the radial weight is $r=k\ln s$. On the boundary of $\Omega$: on the axis $m=0\le\beta$ (Lemma~\ref{lem:A1}); on $\{u=u_1\}$, $\beta=+\infty$ while $m$ is bounded; on $\Sigma_1$, $m=2\operatorname{artanh}f_1'\le0\le\beta$ by (b); $\Sigma_0$ does not meet $\{u>u_1\}$, since $u\le-1-\varepsilon$ there by (c), (d). Suppose $W=m-\beta$ has an interior maximum $W_0>0$. There $m>0$, $m_u=\beta'=-a/d_0$, $m_v=0$, $m_{uu}\le\beta''=a/d_0^2$, $m_{vv}\le0$, and~\eqref{eq:Mdiamond} with $r=k\ln s$ gives
\[
0\le e^{-m}\frac a{d_0^2}\Bigl(1-a+\frac{kd_0}s\Bigr)+\frac k{s^2}\bigl(e^{-m}-e^m\bigr).
\]
If $s\ge kd_0/(a-1)$ both terms are $\le0$, the second $<0$. If $s<kd_0/(a-1)$, then $0\le(k/s^2)e^{-m}[as/d_0-(e^{2m}-1)]$, while $as/d_0<ka/(a-1)\le2k$ and $e^{2m}-1>(4/d_0)^{2a}-1\ge4^a-1\ge2k$. Both cases are absurd. The lower bound follows from the symmetry $(u,v,\theta)\mapsto(-v,-u,1-\theta)$ of Lemma~\ref{lem:A1}.
\end{proof}

So for every compact $Q\subset\diamond$ there is $\Theta(Q)$ bounding the rapidity of $\nabla\tau_\varepsilon$ on $Q$, axis included, for $\varepsilon\le\varepsilon_0(Q)$.

\begin{proof}[Proof of Theorem~\ref{thm:Cdiamond}]
\emph{Step 1: the speed is bounded above and below on compact sets.} Fix compact sets $Q\Subset Q'\Subset\diamond$ and $r\in(0,1)$ with $B_{4r}(P)\subset Q'$ for $P\in Q$. Since $\partial_t$ is a Killing field and the density is constant, the proof of Lemma~\ref{lem:H} shows that $z=1/\partial_t\tau_\varepsilon$ solves $\operatorname{div}(\mathbf M\nabla z)=0$ on $Q'$, with $\mathbf M=\cosh^2\vartheta\,\hat g^{-1}$ ($\vartheta$ the rapidity, $\hat g^{-1}=2n\otimes n-g^{-1}$), so $\frac14|\xi|^2\le\xi\cdot\mathbf M\xi\le e^{4\Theta(Q')}|\xi|^2$. The maximality of $\tau_\varepsilon$ against $\zeta=(t+T_+)/(2T_+)$ gives $\int_{R_\varepsilon}\langle A(\nabla\tau_\varepsilon),d\zeta\rangle\le|R_\varepsilon|$, and $\langle A(p),d\zeta\rangle\ge1/(2T_+\sqrt{q(p)})$, so $\|z\|_{L^1(R_\varepsilon)}\le C_D$. The Harnack inequality (\cite{GT01}, Theorem~8.20) gives $\sup_{B_r(P)}z\le H\inf_{B_r(P)}z$ with $H=H(D,\Theta(Q'))$. Hence $z(P)\le H\|z\|_{L^1}/|B_r|$; and the vertical segment $\{x=x_P,\ |t-t_P|\le r/2\}$ lies in $B_r(P)$ with $\int\partial_t\tau_\varepsilon\,dt\le1$ along it, so $z\ge r$ somewhere on it and $z(P)\ge r/H$. With Lemma~\ref{lem:A2}, $\nabla\tau_\varepsilon$ stays in a compact $K_Q$ of the open cone on $Q$, axis included, uniformly in $\varepsilon\le\varepsilon_0(Q')$.

\emph{Step 2: estimates of all orders, uniform in $\varepsilon$.} On $Q$ the equation is uniformly elliptic, with constants depending on $K_Q$ only. The derivatives $\partial_i\tau_\varepsilon$ solve $\operatorname{div}(-DA(\nabla\tau_\varepsilon)\nabla\partial_i\tau_\varepsilon)=0$, where $-DA$ is positive definite (we work on compact sets intermediate between $Q$ and $Q'$, where the same bounds hold), and are $C^\alpha$ by De Giorgi--Nash (\cite{GT01}, Theorem~8.24); then Schauder theory gives bounds on every $C^j(Q)$ norm, uniform in $\varepsilon$ (this is the scheme of~\cite{Oha26}, proof of Theorem~3.1).

\emph{Step 3: a smooth limit $\bar\tau$.} By (e), $\tau_\varepsilon$ restricted to $\diamond$ lies in $\cM_\diamond$. A diagonal subsequence converges in $C^\infty_{\mathrm{loc}}(\diamond)$ to a smooth classical temporal solution $\bar\tau$ with $\nabla\bar\tau\in K_Q$ on each $Q$.

To identify $\bar\tau$ we compare the energies on the varying domains in two directions. For the upper bound we discard a thin layer after controlling its positive contribution by Jensen's inequality. For the lower bound we extend the diamond maximizer and mix in a small multiple of the affine time, which keeps the entropy finite on the added layer.

\emph{Step 4: the entropy does not drop in the limit.} On $\diamond'\Subset\diamond$ the energies converge, and on $A=R_\varepsilon\setminus\diamond'$, Jensen's inequality with $h(d\tau)\le\tau_t$ and $\int_{R_\varepsilon}\partial_t\tau_\varepsilon\le|S^{D-1}|_\sigma$ gives $\int_A\ln h\le|A|\ln(C/|A|)$, small by (e) when $\diamond'$ is close to $\diamond$; so $\limsup\mathcal S_{R_\varepsilon}(\tau_\varepsilon)\le\cS_\diamond(\bar\tau)$. 

\emph{Step 5: $\bar\tau$ is optimal.} Let $\tilde\tau^*(P)=\sup\{\tau^*_\diamond(Q):Q\in\diamond,\ Q\preceq P\}$ ($\sup\varnothing=0$) be the causal extension of $\tau^*_\diamond$ to $R_\varepsilon$. It is Borel, because for the upper semicontinuous representative its superlevel sets $\{\,\cdot>\lambda\}$ are countable unions of causal futures of compact sets, which are closed. It equals $\tau^*_\diamond$ on $\diamond$ for the causal representative: $t-\rho$ and $t+\rho$ are non-decreasing along future causal curves, $\rho$ being $1$-Lipschitz for $\sigma$, so $\diamond=\{t-\rho>-1,\ t+\rho<1\}$ is causally convex in $M$. With $\hat\tau_\varepsilon=(1-\varepsilon)\tilde\tau^*+\varepsilon\zeta$, an element of $\cM_D(R_\varepsilon)$, the reverse triangle inequality on the cone gives a.e.\ $h(d\hat\tau_\varepsilon)\ge(1-\varepsilon)h(d\tilde\tau^*)+\varepsilon h(d\zeta)$, hence $\ln h(d\hat\tau_\varepsilon)\ge\ln h(d\tau^*_\diamond)+\ln(1-\varepsilon)$ on $\diamond$ and $\ln h(d\hat\tau_\varepsilon)\ge\ln(\varepsilon/(2T_+))$ on $R_\varepsilon\setminus\diamond$; with (e), $\mathcal S_{R_\varepsilon}(\hat\tau_\varepsilon)\ge\cS_\diamond(\tau^*_\diamond)-O(\varepsilon|\ln\varepsilon|)$, so $\cS_\diamond(\tau^*_\diamond)\le\liminf\mathcal S_{R_\varepsilon}(\hat\tau_\varepsilon)\le\liminf\mathcal S_{R_\varepsilon}(\tau_\varepsilon)$. So $\bar\tau$ is a maximizer, $\bar\tau=\tau^*_\diamond$ a.e.\ by uniqueness, and since $\bar\tau$ is continuous it is the upper semicontinuous representative; the whole family converges.

\emph{Step 6: uniqueness.} We compare one solution with a small time shift of the other. The maximizer $\tau^*_\diamond$ has traces $0$ and $1$ on the past and future null faces, tips included (\cite[Theorem~10.1(iii)]{ArtA}, (R2) below), so it belongs to the class of solutions considered here. Let $u,v$ be two such solutions, $h\in(0,1)$, $\Omega_h=\{P\in\diamond:P+h\partial_t\in\diamond\}$ and $v_h(P)=v(P+h\partial_t)$. The boundary of $\Omega_h$ avoids the corner sphere, and $\limsup(u-v_h)\le0$ there; for $\eta>0$, $\varphi=(u-v_h-\eta)^+$ has compact support in $\Omega_h$, and testing the difference of the two equations against it gives $\int_{\{u-v_h>\eta\}}\langle A(du)-A(dv_h),du-dv_h\rangle=0$; by strict monotonicity of $-A$ on the cone, $d\varphi=0$ a.e., so $\varphi=0$ (as in Lemma~\ref{lem:Wfull} below). Letting $\eta\downarrow0$ gives $u\le v_h$. Letting $h\downarrow0$ and exchanging $u$ and $v$ gives $u=v$.
\end{proof}

For the next statement recall that the rank of a point in a linear extension is divided by the sample size. A uniform labeling instead assigns to the points real values in $[0,1]$, non-decreasing along the order, uniformly by volume; the two profiles are defined in Section~\ref{sec:sections}.

\begin{corollary}[Uniform concentration of the ranks in the diamond]\label{cor:diamondranks}
Let $D\ge3$, $X_N$ be $N$ independent uniform points of $\diamond$ and $L$ a uniform linear extension of $X_N$. Let $\Sigma_c=\{t=0,\ |x|=1\}$ be the corner sphere. For every compact $K\subset\bar\diamond\setminus\Sigma_c$ and $\varepsilon>0$ there is $\theta_K=\theta_K(D,\varepsilon)>0$ such that, almost surely, for all sufficiently large $N$,
\[
\mathbb P\Bigl[\max_{x\in X_N\cap K}\Bigl|\frac{\operatorname{rank}_L(x)}N-\tau^*_\diamond(x)\Bigr|>\varepsilon\Bigm|X_N\Bigr]\le e^{-\theta_KN},
\]
and the same holds for the labels.
\end{corollary}

\begin{proof}
By \cite[Proposition~10.3(a)]{ArtA}, the same bound holds with $\varepsilon$ replaced by $\max_K\bar\jmath+\varepsilon$, where $\bar\jmath$ is the jump $j=\tau^+-\tau^-$ of $\tau^*_\diamond$ along $\partial_t$ (\cite{ArtA}, \S7.2) on $\diamond$, and $0$ on $\partial\diamond$. By Theorem~\ref{thm:Cdiamond}, the upper semicontinuous representative is continuous in $\diamond$, so $j=0$ there and $\max_K\bar\jmath=0$.
\end{proof}

For $D=2$ the maximizer is explicit and continuous in $\diamond$ (\cite[Theorem~10.1]{ArtA}), and the same argument applies. Proposition~10.3(b)--(c)~\cite{ArtA} shows that the statement fails if $K$ is replaced by the trace on $\diamond$ of a neighborhood of a point of the corner sphere $\Sigma_c$ (for part (c), if $D\ge4$).

\subsection{Gaussian bounds, corner profile and null faces}\label{sec:diamondbounds}

Write $n=D-1$, $k=D-2$, $r=|x|$, and
\[
U=\tfrac{1+t-r}2,\qquad V=\tfrac{1+t+r}2\qquad(0<U\le V<1),
\]
so that the past null face is $\{U=0\}$, the future null face $\{V=1\}$, the axis $\{U=V\}$, the slice $\{t=0\}=\{U+V=1\}$ and the corner sphere $\Sigma_c=\{U=0,V=1\}$. Let $\Theta=\Theta_D$ be the radial profile, $\tau^*_\diamond(t,x)=\Theta(U,V)$, and
\[
G(x,y)=\Phi\Bigl(\frac{\Phi^{-1}(x)+\Phi^{-1}(y)}{\sqrt2}\Bigr),
\]
the maximizer of the uniform square (\cite[Theorem~8.2]{ArtA}); for $D=2$, $\Theta_2=G$ (\cite[Theorem~10.1]{ArtA}). Theorems~\ref{thm:sandwich}--\ref{thm:faceA} concern $D\ge3$; Theorem~\ref{thm:monot} holds for $D\ge2$.

\begin{theorem}[Gaussian sandwich]\label{thm:sandwich}
On $\{t\le0\}$, axis included,
\[
G\bigl(1-(1-U)^n,\,V^n\bigr)\ \le\ \Theta_D(U,V)\ \le\ G(U,V),
\]
and on $\{t\ge0\}$ both inequalities are reversed. In particular $\Theta_D\ge G(U,V^n)$ on $\{t\le0\}$ and $\Theta_D\le G\bigl(1-(1-U)^n,V\bigr)$ on $\{t\ge0\}$.
\end{theorem}

For $D=2$ the two bounds coincide with $\Theta_2$, and on $\{t=0\}$ all three functions equal $\frac12$. The bound $G(1-(1-U)^n,V^n)$ is the Gaussian combination of the two variables $1-(1-U)^n$ and $V^n$, which time reversal exchanges up to complements: $(A,B)\mapsto(1-B,1-A)$. The two bounds give the upper estimate $O(1/L)$ of the error at the corner sphere, whose exact order needs one more barrier (Theorem~\ref{thm:diamondrate}), and they bound the face constant from below by $\ln(D-1)$ (Theorem~\ref{thm:faceA}).

\begin{theorem}[Universal corner profile]\label{thm:corner}
Let interior points approach $\Sigma_c$, with $a=U\to0$, $b=1-V\to0$ and $L=\ln(1/\max(a,b))$. If $\ln(a/b)/\sqrt L\to z\in[-\infty,+\infty]$, then $\tau^*_\diamond\to\Phi(z/2)$. The limit does not depend on $D$: it is the corner profile of dimension $1+1$.
\end{theorem}

\begin{corollary}[Level sets at the corner]\label{cor:levels}
For every $h\in(0,1)$, the level set $\{\tau^*_\diamond=h\}$ accumulates at every point of $\Sigma_c$, and along any sequence of its points tending to $\Sigma_c$, $\ln(a/b)=(2\Phi^{-1}(h)+o(1))\sqrt L$.
\end{corollary}

Figure~\ref{fig:corner} shows the level sets at the scale of Corollary~\ref{cor:levels}.

\begin{figure}[t]\centering

\caption{\textbf{The corner of the diamond at its own scale.} The levels of Figure~\ref{fig:meet}(a) near $\Sigma_c$, with $U=(1+t-r)/2$, $V=(1+t+r)/2$, $r=|x|$ and $L=\ln\bigl(1/\max(U,1-V)\bigr)$; the corner is at infinity on the right. Thick curves: level sets $\{\tau^*=h\}$ for $D=2$. For $D=4$ each level set lies in the shaded band between this curve and the thin one, by Theorem~\ref{thm:sandwich}; the bands are proved bounds, not a numerical solution. The levels separate linearly in $\sqrt L$, with limit slopes $2\Phi^{-1}(h)$ that do not depend on $D$ (Corollary~\ref{cor:levels}).}\label{fig:corner}\end{figure}

We now approach the open past face, keeping $V$ in a compact subset of $(0,1)$, with $L=\ln(1/U)$ from here on. Three theorems describe $\ln\tau^*_\diamond$ there with increasing precision, by three different methods: Theorem~\ref{thm:face} gives explicit bounds, Theorem~\ref{thm:faceFprime} determines the logarithmic term up to a bounded remainder, and Theorem~\ref{thm:faceA} proves that this remainder has a limit independent of $V$.

\begin{theorem}[The null face]\label{thm:face}
Let $K\subset(0,1)$ be compact, $V\in K$, $L=\ln(1/U)\to\infty$ and $c=\Phi^{-1}(V^{\,n})$. Uniformly in $V\in K$,
\[
\begin{aligned}
-\tfrac14\ln L-\tfrac14\ln\pi-\tfrac{c^2}4+o(1)\ &\le\ \ln\tau^*_\diamond+\frac L2-c\sqrt{L/2}\\
&\le\ \tfrac12\ln n+\tfrac12\ln\frac{\sqrt2\,(1-V^n)}{\varphi(c)}+\tfrac12-\tfrac{c^2}4-\tfrac14\ln\pi+o(1),
\end{aligned}
\]
with $\varphi=\Phi'$. In particular $\ln\tau^*_\diamond=-\frac L2+\Phi^{-1}(V^{D-1})\sqrt{L/2}+O_{D,K}(\ln L)$, so $\tau^*_\diamond=U^{1/2+o(1)}$, and the second term distinguishes the dimensions.
\end{theorem}

\begin{theorem}[The null face to $O(1)$]\label{thm:faceFprime}
Let $D\ge3$, $K$, $L$ and $c$ be as in Theorem~\ref{thm:face}. There is $C_D<\infty$, depending only on $D$, such that uniformly in $V\in K$, as $U\downarrow0$,
\[
\begin{gathered}
\ln\tau^*_\diamond=-\frac L2+c\sqrt{\frac L2}-\frac14\ln L-\frac14\ln\pi-\frac{c^2}4+R_D(U,V),\\
\tfrac12\ln(D-1)+o(1)\le R_D\le\tfrac12C_D+o(1).
\end{gathered}
\]
Equivalently, $\sqrt{D-1}\,(1+o(1))\le\tau^*_\diamond/G(U,V^{D-1})\le e^{C_D/2}(1+o(1))$.
\end{theorem}

Theorem~\ref{thm:faceFprime} closes the window of Theorem~\ref{thm:face} asymptotically, and shows that the weaker barrier $G(U,V^{D-1})$ does not give the true remainder. The lower constant is explicit; the upper one is not, since the proof needs $C_D=3X_0^2$ with $X_0=X_0(D)$ large. If the remainders are neglected, the upper bound of Theorem~\ref{thm:face} is the smaller one as long as $\ln L$ is below $2C_D$ up to a constant; the asymptotic estimates give no effective threshold.

\begin{theorem}[The face constant]\label{thm:faceA}
Let $D\ge3$. There is a number $A_D\in[\ln(D-1),C_D]$ such that, for every compact $K\subset(0,1)$,
\[
\sup_{V\in K}\Bigl|\ln\frac{\tau^*_\diamond}{G(U,V^{D-1})}-\frac{A_D}2\Bigr|\longrightarrow0\qquad(U\downarrow0).
\]
Equivalently, in Theorem~\ref{thm:faceFprime}, $R_D(U,V)=\frac12A_D+o(1)$ uniformly on $K$.
\end{theorem}

The remainder of Theorem~\ref{thm:faceFprime} therefore converges, and its limit does not depend on the position $V$ along the face. The mechanism is visible in Gaussian coordinates $X=-\Phi^{-1}(U)$, $y=\Phi^{-1}(V^{D-1})$: to leading order the correction $w$ to the Gaussian profile solves $Xw_X+yw_y-w_{yy}=0$, an Ornstein--Uhlenbeck equation in $y$ with time $\ln X$, whose solutions relax to a constant. The proof replaces this linear picture, which is not available for the fully nonlinear equation, by an energy on Gaussian slices that converges.

\begin{theorem}[Monotonicity]\label{thm:monot}
Let $D\ge2$. For $t<0$ and $0<r<1+t$: (a) $\partial_r\tau^*_D<0$; (b) $\tau^*_{D+1}(t,r)<\tau^*_D(t,r)$, and $\tau^*_{D+1}\le\tau^*_D$ on the axis. Both inequalities reverse for $t>0$; on $t=0$ all profiles equal $\frac12$.
\end{theorem}

Theorem~\ref{thm:monot}(b), applied from $D=2$, gives back the upper bound of Theorem~\ref{thm:sandwich}; the proof of Theorem~\ref{thm:sandwich} does not use it.

\begin{remark}[Comparison with~\cite{ArtA}]\label{rem:diamondA}
\cite[Theorem~10.1(iii)]{ArtA} proves that $\tau^*_\diamond\to0$ at the past face, and its proof gives a polynomial rate on compact parts of the face; the theorems above give the exact coefficients of $L$, $\sqrt L$ and $\ln L$ in $\ln\tau^*_\diamond$, and leave only the value of the constant $A_D$ unknown (Section~\ref{sec:open}).
\end{remark}

\paragraph{Inputs and notation for the proofs.}
(R1) Theorem~\ref{thm:Cdiamond}, $D\ge3$: $\tau^*_\diamond$ is $C^\infty$ in $\diamond$, solves $\operatorname{div}a(d\tau)=0$ classically, where $a(p)=A(p)=p^\sharp/q(p)$, and $\nabla\tau^*_\diamond$ lies in a compact subset of the open future cone on every compact subset of $\diamond$, axis included.
(R2) \cite[Theorem~10.1(iii)]{ArtA}: for every $v_2<1$, $\sup_{v\le v_2}\theta(u,v)\to0$ as $u\downarrow-1$, and symmetrically at the future face (in $u=2U-1$, $v=2V-1$); in particular $\Theta\to0$ at the past null face uniformly on $\{V\le1-\eta\}$, tip included.
(R3) $\tau^*_\diamond(-t,x)=1-\tau^*_\diamond(t,x)$: almost everywhere by~\cite[Theorem~10.1(i)]{ArtA}, hence everywhere by continuity.
(R4) Proof of Theorem~10.1(iii)~\cite{ArtA}: for $r>0$ and radial smooth $w=W(U,V)$ with $W_U,W_V>0$, $\operatorname{div}a(dw)=\frac1{2r^k}\mathcal L_kW$, where
\[
\mathcal L_kW=\partial_U\frac{(V-U)^k}{W_U}+\partial_V\frac{(V-U)^k}{W_V}.
\]
(R5) $\ln h$ is strictly concave on the open future cone, so $\langle a(p)-a(q),p-q\rangle<0$ for $p\ne q$ in the open cone.
With $\Theta(U,V)=\tau^*_\diamond(U+V-1,(V-U)e_1)$, $\Theta_U=\tau_t-\tau_r$ and $\Theta_V=\tau_t+\tau_r$; both are continuous and positive up to and across the axis, locally uniformly, by (R1). Since $\tau^*_\diamond$ increases in $t$, $\Theta\le\frac12$ on $\{t\le0\}$, with equality on $\{t=0\}$; $\mathcal L_k\Theta=0$ classically on $\{U<V\}$ by (R4).

\paragraph{Comparison.}

\begin{lemma}[Comparison in the reduced variables]\label{lem:Wred} Let $k\ge1$ and $\Omega\subset\{0<U<V<1\}$ be open, connected and non-empty. Put $\partial^*\Omega=\overline{\partial\Omega\setminus\{U=V\}}$ (the closure of the part of the boundary off the diagonal, which is the true boundary: the open pieces of the diagonal do not belong to it, their end points do) and $E=\bar\Omega\setminus\partial^*\Omega=\Omega\cup\Delta_\Omega$, $\Delta_\Omega=E\cap\{U=V\}$. Let $W,Z\in C^1(E)\cap C^2(\Omega)$ with $W_U,W_V,Z_U,Z_V>0$, bounded and bounded away from $0$ on every compact subset of $E$. Assume $\mathcal L_kW\ge0\ge\mathcal L_kZ$ in $\Omega$ and $\limsup_{\Omega\ni P\to P_0}(Z-W)(P)\le0$ for every $P_0\in\partial^*\Omega$. Then $Z\le W$ on $E$.
\end{lemma}

\begin{proof} Fix $\epsilon>0$ and $\zeta_\epsilon=(Z-W-\epsilon)^+$ on $E$. The set $F_\epsilon=\{P\in E:(Z-W)(P)\ge\epsilon\}$ is closed in $E$; a sequence of $F_\epsilon$ has a limit point in the compact $\bar\Omega$, which cannot lie in $\partial^*\Omega$ (values on $\Delta_\Omega$ are limits of values in $\Omega$, so the limsup hypothesis would be violated); hence $F_\epsilon$ is compact and at positive distance $\delta_0$ from $\partial^*\Omega$. On $F_\epsilon$ the gradients of $W,Z$ are bounded, so $\zeta_\epsilon$ is locally Lipschitz on $E$ with bounded gradient, and vanishes on $E\setminus F_\epsilon$.
For $\eta>0$, let $H_\eta=\{V-U>\eta\}$ and extend $\Psi_X:=\zeta_\epsilon\,(V-U)^k\hat F_X$, $\hat F_X=(1/X_U,1/X_V)$, $X\in\{W,Z\}$, by $0$ to $H_\eta\setminus\Omega$. Since $\operatorname{supp}\zeta_\epsilon\cap\bar H_\eta\subset F_\epsilon\cap\bar H_\eta$ is a compact subset of $\Omega$ (points of $\partial\Omega$ in $\bar H_\eta$ lie in $\partial^*\Omega$), the extension is Lipschitz with compact support in $\bar H_\eta$, and the divergence theorem in the half-plane $H_\eta$ gives
\[
\int_{\Omega\cap H_\eta}\zeta_\epsilon\,\mathcal L_kX+\int_{\Omega\cap H_\eta}(V-U)^k\hat F_X\cdot\nabla\zeta_\epsilon=\int_{\{V-U=\eta\}}\Psi_X\cdot\nu\,d\sigma=O(\eta^k),
\]
because $\hat F_X$ and $\zeta_\epsilon$ are bounded on $F_\epsilon$ and the segment has bounded length. The first integral is $\ge0$ for $X=W$ and $\le0$ for $X=Z$ for every $\eta$; the second converges as $\eta\downarrow0$ by dominated convergence. Hence
\[
\int_\Omega(V-U)^k\hat F_W\cdot\nabla\zeta_\epsilon\le0\le\int_\Omega(V-U)^k\hat F_Z\cdot\nabla\zeta_\epsilon .
\]
On $\{\zeta_\epsilon>0\}$, $\nabla\zeta_\epsilon=\nabla Z-\nabla W$ a.e., and $(\frac1p-\frac1q)(p-q)=-\frac{(p-q)^2}{pq}$ gives
\[
\begin{aligned}
0&\le\int_\Omega(V-U)^k(\hat F_Z-\hat F_W)\cdot\nabla\zeta_\epsilon\\
&=-\int_{\{\zeta_\epsilon>0\}}(V-U)^k\Bigl[\frac{(Z_U-W_U)^2}{Z_UW_U}+\frac{(Z_V-W_V)^2}{Z_VW_V}\Bigr]\le0 .
\end{aligned}
\]
So $\nabla Z=\nabla W$ a.e. on $\{\zeta_\epsilon>0\}$, i.e. $\nabla\zeta_\epsilon=0$ a.e. on $\Omega$; $\zeta_\epsilon$ is locally Lipschitz on the connected open set $\Omega$, hence constant there, and it vanishes near $\partial^*\Omega\ne\emptyset$ (a non-empty bounded open subset of the open half-plane has boundary points off the diagonal). So $\zeta_\epsilon\equiv0$ on $\Omega$, and on $E$ by continuity. Let $\epsilon\downarrow0$.
\end{proof}

\emph{Remarks.} (i) In $D$ dimensions the axis has codimension $D-1\ge2$; a radial function with a kink there ($W_U\ne W_V$ on the axis, as for $G(U,V^n)$) has no singular divergence on it, and in the reduced variables this is the factor $\eta^k\to0$. No condition $W_U=W_V$ on the axis is needed. (ii) The solution $\Theta$ is used in Lemma~\ref{lem:Wred} only on sets whose closure is a compact subset of $\diamond$, or through the limsup hypothesis at the null faces, where only (R2) is used.

\begin{lemma}[Comparison in full space]\label{lem:Wfull} Let $D\ge2$, $\Omega\subset\diamond$ open and bounded, $u,v\in C^1(\Omega)$ weak solutions of $\operatorname{div}a(d\cdot)=0$ in $\Omega$ with gradients in a compact subset of the open future cone on each compact subset of $\Omega$, and $\limsup(u-v)\le0$ at every point of $\partial\Omega$. Then $u\le v$ in $\Omega$.
\end{lemma}

\begin{proof} As above with $\zeta_\epsilon=(u-v-\epsilon)^+$, which has compact support in $\Omega$ and is Lipschitz: the weak equations give $\int\langle a(\nabla u)-a(\nabla v),\nabla\zeta_\epsilon\rangle=0$, and (R5) forces $\nabla\zeta_\epsilon=0$ a.e., so $\zeta_\epsilon$ is constant on each component of $\Omega$ and vanishes near its boundary.
\end{proof}

\textbf{Time translation.} For $W$ defined on a set $S$ and $h\in\mathbb R$, put $W^{(h)}(U,V)=W(U+\frac h2,V+\frac h2)$ (translation $t\mapsto t+h$ at fixed $r$). Since $V-U$ is unchanged, $\mathcal L_kW^{(h)}(U,V)=(\mathcal L_kW)(U+\frac h2,V+\frac h2)$. This is how the corner sphere, where $\Theta$ has no limit, is avoided.

\paragraph{Signs.}

For $W=G(A(U),B(V))$ with $A',B'>0$, using the flat equation $\partial_x(1/G_x)+\partial_y(1/G_y)=0$ of $G$,
\[
\frac{\mathcal L_kW}{(V-U)^k}=-\frac{A''}{A'W_U}-\frac{B''}{B'W_V}+\frac{k}{V-U}\Bigl(\frac1{W_V}-\frac1{W_U}\Bigr).\tag{V}
\]
With $I(y)=\varphi(\Phi^{-1}(y))$: $G_x(x,y)=\varphi(s)/(\sqrt2\,I(x))$, $G_y=\varphi(s)/(\sqrt2\,I(y))$, $s=(\Phi^{-1}x+\Phi^{-1}y)/\sqrt2$.

\textbf{(S1) $G(U,V)$ is a supersolution on $\{U<V,\ U+V\le1\}$, strictly for $k\ge1$ on $\{U<V,\ U+V<1\}$.} With $A=U$, $B=V$, (V) reduces to $\frac{k}{V-U}(1/W_V-1/W_U)$, whose sign is that of $I(V)-I(U)$ (for $k=0$ the operator vanishes identically and $G$ is an exact solution). Since $I(y)=I(1-y)$ is strictly increasing on $(0,\frac12]$ and $U\le\min(V,1-V)$, with equality only on the axis or on $t=0$, $I(U)\le I(V)$, strictly on $\{U<V,U+V<1\}$.

\textbf{(S2) The function $\psi$.} Put $\psi(q)=I(e^{-q})/e^{-q}$ for $q>0$. With $z=\Phi^{-1}(e^{-q})$, $\psi=\lambda(z):=\varphi(z)/\Phi(z)$, $dq/dz=-\lambda$, $\lambda'=-\lambda(z+\lambda)$, hence
\[
\begin{gathered}
\psi'(q)=\delta(z):=z+\lambda(z)=\mathbb E[z-X\mid X\le z]>0,\\ \psi''(q)=-\frac{1-\lambda\delta}{\lambda}=-\frac{\operatorname{Var}(X\mid X\le z)}{\lambda}<0,
\end{gathered}
\]
$X$ standard normal. Also $\psi(0^+)=I(1)=0$, so $\psi$ is increasing and concave with $\psi(0)=0$. We need slightly more than concavity: the elasticity of $\psi$ is monotone. For the lower barrier in (S2$'$) we shall compare the ratio $\psi(nq_2)/\psi(nq_1)$ with its value at $n=1$; the logarithmic derivative of this ratio in $n$ is controlled by the elasticity. Part (b) of the next lemma will also give the corner rate in \S\ref{sec:diamondrate}.

\begin{lemma}\label{lem:psiE}
$E(q)=q\psi'(q)/\psi(q)$ is strictly decreasing on $(0,\infty)$, and $0<1-E(q)<\frac1{1+z^2}$ when $z=\Phi^{-1}(e^{-q})\ge0$. Consequently, for $n\ge1$: (a) if $0<q_1<q_2$, then $\psi(nq_2)/\psi(nq_1)\le\psi(q_2)/\psi(q_1)$, strictly for $n>1$; (b) if $z_n=\Phi^{-1}(e^{-nq})\ge0$, then $1\le n\psi(q)/\psi(nq)\le n^{1/(1+z_n^2)}$.
\end{lemma}

\begin{proof}
Let $m=\mathbb E[(z-X)^2\mid X\le z]$. Integration by parts gives $m=1+z\delta$, and $m-\delta^2=1-\lambda\delta=\operatorname{Var}(X\mid X\le z)>0$. Hence $\delta'=m-\delta^2$ and $\delta m'=\delta^2+(m-1)(m-\delta^2)$.

\emph{Step 1: $S:=m(m+1)-\delta^2(m+2)>0$ for all $z$.} As $z\to-\infty$, the expansion $\delta=w^{-1}(1-2w^{-2}+10w^{-4}-74w^{-6}+O(w^{-8}))$, $w=-z$, gives $S=4w^{-6}+O(w^{-8})>0$. At a zero of $S$, $\delta^2=\frac{m(m+1)}{m+2}$, and the formulas for $\delta',m'$ give $\delta S'=\frac{2m^3}{(m+2)^2}>0$. At the first zero one would have $S'\le0$; so there is none.

\emph{Step 2: $q>\lambda\delta/m$.} Let $P(z)=q-\lambda\delta/m$, $q=-\ln\Phi(z)$. Then $P'=-\lambda S/m^2<0$ and $P\to0$ as $z\to+\infty$, so $P>0$.

\emph{Step 3.} Since $E=q\delta/\lambda$, $\frac{d}{dz}\ln E=-\frac\lambda q+\frac{m-\delta^2}\delta+\delta=\frac m\delta-\frac\lambda q>0$ by Step 2, and $q$ decreases in $z$; so $E$ decreases in $q$. By concavity $E<1$. By Step 2, $1-E<\frac{m-\delta^2}m<\frac1m$ (the variance is $1-\lambda\delta<1$), and for $z\ge0$, $m=1+z\delta\ge1+z^2$.

\emph{Consequences.} (a) $\frac{d}{d\ln s}\ln\frac{\psi(sq_2)}{\psi(sq_1)}=E(sq_2)-E(sq_1)<0$. (b) $\ln\frac{n\psi(q)}{\psi(nq)}=\int_1^n(1-E(sq))\frac{ds}s\in\bigl[0,(1-E(nq))\ln n\bigr]$, since $1-E$ is increasing.
\end{proof}

Bounds of this kind on the moments $\delta,m$ of the truncated normal law are classical; Barrow and Cohen~\cite{BC54} prove for instance that $m/\delta^2$ is monotone with values in $(1,2)$.

\textbf{(S2$'$) $W_*(U,V)=G\bigl(1-(1-U)^n,V^n\bigr)$ is a subsolution, $\mathcal L_kW_*\le0$, on $\{0<U<V,\ U+V\le1\}$.} With $A=1-(1-U)^n$ and $B=V^n$, $A''/A'=-k/(1-U)$ and $B''/B'=k/V$, and (V) becomes
\[
\frac{\mathcal L_kW_*}{(V-U)^k}=\frac k{V-U}\Bigl[\frac U{V\,W_{*V}}-\frac{1-V}{(1-U)\,W_{*U}}\Bigr].
\]
Since $I(A)=I(1-A)$, $W_{*U}/W_{*V}=\frac{(1-U)^k}{I((1-U)^n)}\cdot\frac{I(V^n)}{V^k}=\frac{V\,\psi(n\ln\frac1V)}{(1-U)\,\psi(n\ln\frac1{1-U})}$, so the bracket is $\le0$ if and only if
\[
K_n(V)\le K_n(1-U),\qquad K_n(y):=\frac{\psi(n\ln\frac1y)}{1-y}.
\]
For $n=1$, $K_1(y)=\frac{I(y)}{y(1-y)}$ is symmetric about $\frac12$. It is also increasing on $[\frac12,1)$: with $y=\Phi(z)$, $z>0$, $\frac d{dz}\ln K_1=\frac{J(z)}{\Phi(z)\Phi(-z)}$ with $J(z)=\varphi(z)(2\Phi(z)-1)-z\Phi(z)\Phi(-z)$. Here $J(0)=J(\infty)=0$, $J'=2\varphi^2-\Phi(z)\Phi(-z)$ and $J''=\varphi N$ with $N=2\Phi(z)-1-4z\varphi$; as $N(0)=0$, $N(\infty)=1$ and $N'=(4z^2-2)\varphi$, $N$ is first negative, then positive. So $J'$ first decreases, then increases to $J'(\infty)=0$; since $J'(0)=\frac1\pi-\frac14>0$, $J'$ is first positive, then negative, and $J>0$ on $(0,\infty)$. Now $U\le V\le1-U$ gives $|V-\frac12|\le|(1-U)-\frac12|$, hence $K_1(V)\le K_1(1-U)$. For $n>1$, Lemma~\ref{lem:psiE}(a) with $q_1=\ln\frac1{1-U}\le q_2=\ln\frac1V$ (trivially if $q_1=q_2$) gives
\[
\frac{K_n(V)}{K_n(1-U)}=\frac{\psi(nq_2)}{\psi(nq_1)}\cdot\frac U{1-V}\le\frac{\psi(q_2)}{\psi(q_1)}\cdot\frac U{1-V}=\frac{K_1(V)}{K_1(1-U)}\le1 .
\]

\textbf{(S3) The barrier $H_d$ ($D\ge3$, i.e. $k\ge1$; for $D=2$, $H_d=G(U/d,V)$ and $\mathcal L_0H_d=0$, so it is only a weak supersolution and is not used).} For $0<d<\frac12$ define, on $\{0<U<d<V<1\}$,
\begin{gather*}
H_d(U,V)=G\bigl(A_d(U),B_d(V)\bigr),\qquad A_d(U)=1-(1-U/d)^n,\\ B_d(V)=c_d+(1-c_d)V^n,\qquad c_d=\frac{d-d^n}{1-d^n}\in[0,1).
\end{gather*}
Then $A_d''/A_d'=-k/(d-U)$, $B_d''/B_d'=k/V$, and (V) equals
\[
k\Bigl[\frac{V-d}{(d-U)(V-U)}\frac1{W_U}+\frac{U}{V(V-U)}\frac1{W_V}\Bigr]>0 :
\]
$H_d$ is a strict supersolution. Moreover $B_d(d)=d$ for every $n$, $A_d(U)\ge U/d\ge U$ (since $(1-x)^n\le1-x$), and $V^n\le B_d(V)\le V^n+c_d$.

\begin{proof}[Proof of Theorem~\ref{thm:sandwich}]

\emph{Upper bound.} Fix $h\in(0,1)$, $\Omega=\{U>0,\ U<V,\ U+V<1-h\}$ ($t<-h$), $W=G^{(h)}$, $Z=\Theta$. On $\bar\Omega$ the translated points lie in $[\frac h2,1-\frac h2]^2$, so $W$ satisfies the hypotheses of Lemma~\ref{lem:Wred}, and $\mathcal L_kW\ge0$ by (S1) (translated points have $t+h\le0$). $\Theta$ is $C^1$ with positive bounded partials on compact subsets of $E$ (they are compact subsets of $\diamond$). True boundary: on $\{U+V=1-h\}$ (end points on the axis and on the past face included), $W=G(x,1-x)=\frac12\ge\Theta$; on $\{U=0\}$, where $V\le1-h$, $\Theta\to0<G(\frac h2,V+\frac h2)$ uniformly by (R2) (tip included). Lemma~\ref{lem:Wred} gives $\Theta\le G^{(h)}$ on $\{t\le-h\}$, axis included. Letting $h\downarrow0$ at a fixed point, $\Theta\le G$ on $\{t<0\}$; on $t=0$ both equal $\frac12$.

\emph{Lower bound.} For $D=2$, $\Theta_2=G$ and there is nothing to prove; let $D\ge3$. Fix $h\in(0,1)$, $\Omega=\{U>\frac h2,\ U<V,\ U+V<1\}$, $Z=W_*^{(-h)}$, i.e. $Z(U,V)=W_*(U',V')$ with $U'=U-\frac h2$, $V'=V-\frac h2$, and $W=\Theta$. $\bar\Omega$ is a compact subset of $\diamond$ ($U\ge\frac h2$, $V\le1-\frac h2$), so $\Theta$ satisfies the hypotheses; $Z$ is smooth on $E$ with positive partials (there $V'\ge U'>0$), bounded and bounded away from $0$ on compact subsets of $E$, and $\mathcal L_kZ\le0$ by (S2$'$). True boundary: on $\{U=\frac h2\}$, the second argument of $G$ stays $\le(1-h)^n<1$, so $Z\to0\le\Theta$; on $\{U+V=1\}$, $V'=1-h-U'<1-U'$, so $1-(1-U')^n+V'^n<1$ and $Z\le\frac12=\Theta$, because $G(x,y)\le\frac12$ if and only if $x+y\le1$. Lemma~\ref{lem:Wred} gives $Z\le\Theta$ on $E$; let $h\downarrow0$. The form on $\{t\ge0\}$ follows from (R3) and $1-G(x,y)=G(1-y,1-x)$, which exchanges the two arguments of $W_*$; the last statement from $1-(1-U)^n\ge U$ and $V^n\le V$.
\end{proof}

\paragraph{The corner.}

Let $Q(x)=\Phi^{-1}(1-x)=-\Phi^{-1}(x)$, $x\in(0,\frac12)$. The Mills bounds $\frac{y}{1+y^2}\varphi(y)\le1-\Phi(y)\le\frac{\varphi(y)}y$ ($y>0$) give, with $\ell=\ln(1/x)$, $\ell=\frac{Q^2}2+\ln Q+\frac12\ln(2\pi)+\epsilon$, $0\le\epsilon\le\ln(1+Q^{-2})$, hence
\[
Q(x)=\sqrt{2\ell}+O\Bigl(\frac{\ln\ell}{\sqrt\ell}\Bigr)\qquad(x\to0).\tag{Q}
\]

\begin{lemma}\label{lem:Ccorner} If $a_j,b_j\to0^+$, $L_j=\ln(1/\max(a_j,b_j))$ and $\ln(a_j/b_j)/\sqrt{L_j}\to z\in[-\infty,\infty]$, then $G(a_j,1-b_j)\to\Phi(z/2)$.
\end{lemma}

\begin{proof} $G(a,1-b)=\Phi\bigl((Q(b)-Q(a))/\sqrt2\bigr)$. With $\ell_a=\ln(1/a)$, $\ell_b=\ln(1/b)$, $L=\min(\ell_a,\ell_b)\to\infty$ and $\ell_b-\ell_a=\ln(a/b)$; by (Q), $(Q(b)-Q(a))/\sqrt2=\sqrt{\ell_b}-\sqrt{\ell_a}+o(1)$. If $z$ is finite, $|\ell_b-\ell_a|=O(\sqrt L)$, so $\ell_a/\ell_b\to1$ and $\sqrt{\ell_b}-\sqrt{\ell_a}=\frac{\ln(a/b)}{\sqrt{\ell_a}+\sqrt{\ell_b}}\to\frac z2$. If $z=+\infty$ (so $\ell_b>\ell_a=L$ eventually), with $\Delta=\ell_b-\ell_a$: $\sqrt{L+\Delta}-\sqrt L\ge\min\bigl(\Delta/(2\sqrt{2L}),(\sqrt2-1)\sqrt L\bigr)\to\infty$. $z=-\infty$ is symmetric. 
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:corner}] If $t\le0$ ($a\le b$), Theorem~\ref{thm:sandwich} gives $G(a,(1-b)^n)\le\tau^*\le G(a,1-b)$, and $(1-b)^n=1-b'$ with $b\le b'\le nb$. If $t\ge0$, Theorem~\ref{thm:sandwich} gives $G(a,1-b)\le\tau^*\le G(a',1-b)$ with $a'=1-(1-a)^n\in[a,na]$. Replacing $a$ by $a'$ or $b$ by $b'$ changes $\ln(a/b)$ and $L$ by at most $\ln n$, so the hypothesis of Lemma~\ref{lem:Ccorner} holds for all four bounds, along any subsequence of points of either side, and all tend to $\Phi(z/2)$. 
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:levels}] Existence: fix $P_0\in\Sigma_c$ and two real numbers $z_-<2\Phi^{-1}(h)<z_+$. At the spatial direction of $P_0$, for $L$ large and $M=e^{-L}$, the point with $a=Me^{\min(z_\pm,0)\sqrt L}$, $b=Me^{-\max(z_\pm,0)\sqrt L}$ satisfies $\max(a,b)=M$ and $\ln(a/b)=z_\pm\sqrt L$, and by Theorem~\ref{thm:corner}, $\tau^*<h$ at the first family and $>h$ at the second, eventually. Take the two points at the same $M$. The segment joining them, in the coordinates $(a,b)$ at that direction, stays in $\{0<a,b\le M\}$, hence in $\{a+b<1\}\subset\diamond$ for $2M<1$, and within distance $O(M)$ of $P_0$ (it need not have constant $L$). $\tau^*$ is continuous on it, so it takes the value $h$ there; as $M\downarrow0$ these points tend to $P_0$. Asymptotics: let $P_j\to\Sigma_c$ with $\tau^*(P_j)=h$; if $\ln(a_j/b_j)/\sqrt{L_j}\not\to2\Phi^{-1}(h)$, extract a limit $z\ne2\Phi^{-1}(h)$ in $[-\infty,\infty]$; Theorem~\ref{thm:corner} gives $\tau^*(P_j)\to\Phi(z/2)\ne h$, a contradiction. 
\end{proof}

So the level sets reach $\Sigma_c$ with $|\ln(a/b)|=O(\sqrt L)=o(L)$: the two null distances are comparable on the logarithmic scale, and the level only enters through the correction $2\Phi^{-1}(h)\sqrt L$. This is the picture of $D=2$ (\cite{ArtA}, Fig.~3(a)), now for every $D$. The high-dimensional limit of~\cite[Theorem~10.6]{ArtA} lives at scale $1/D$ near $\Sigma_c$; Theorem~\ref{thm:corner} holds at fixed $D$, and the two statements are independent.

\begin{proof}[Proof of Theorem~\ref{thm:face}]

Fix $K=[\kappa_0,\kappa_1]\subset(0,1)$ and $V\in K$; $c=\Phi^{-1}(V^n)$ ranges over a compact set and $\varphi(c)$ is bounded below. All $o(1)$ below are uniform on $K$ as $L\to\infty$. For $x\to+\infty$, $\ln\Phi(-x)=-\frac{x^2}2-\ln x-\frac12\ln(2\pi)+o(1)$ (Mills).

\textbf{Barrier.} For fixed $d\in(0,\frac12)$, $\Theta\le H_d$ on $\{U<d<V,\ U+V<1\}$. Proof: for $h\in(0,2d)$ apply Lemma~\ref{lem:Wred} to $W=H_d^{(h)}$, $Z=\Theta$ on $\Omega=\{U>0,\ U+\frac h2<d<V+\frac h2,\ U+V<1-h\}$ (an intersection of half-planes, convex, disjoint from the axis; $\mathcal L_kW\ge0$ by (S3) at the translated point). True boundary: $\{U=0\}$: $\Theta\to0<W$ by (R2) ($V\le1-h$); $\{V+\frac h2=d\}$: $W=G(A_d(U+\frac h2),d)\ge G(U+\frac h2,V+\frac h2)\ge G(U,V)\ge\Theta$ ($A_d\ge\mathrm{id}$, $B_d(d)=d$, monotonicity of $G$, Theorem~\ref{thm:sandwich}); $\{U+\frac h2=d\}$: $W\to G(1,B_d)=1\ge\Theta$ since $B_d\ge d>0$; $\{U+V=1-h\}$: $W\ge\frac12\ge\Theta$, because for $x+y=1$, $A_d(x)+B_d(y)\ge1-(1-x)^n+y^n=1$. Let $h\downarrow0$.  The barrier holds for every fixed $d$; we then choose $d$ depending on the point of evaluation.

\textbf{Lower bound.} $\Theta\ge G(U,V^n)=\Phi(-x)$, $x=(p-c)/\sqrt2$, $p=Q(U)$. From the Mills identity, $L=\frac{p^2}2+\ln p+\frac12\ln2\pi+o(1)$, so $-\frac{p^2}4=-\frac L2+\frac12\ln p+\frac14\ln2\pi+o(1)$, and $p=\sqrt{2L}+o(1)$ by (Q). Then
\begin{align*}
-\frac{x^2}2-\ln x-\tfrac12\ln2\pi&=-\frac{p^2}4+\frac{pc}2-\frac{c^2}4-\ln p+\tfrac12\ln2-\tfrac12\ln2\pi+o(1)\\&=-\frac L2+c\sqrt{L/2}-\frac{c^2}4-\tfrac14\ln L-\tfrac14\ln\pi+o(1),
\end{align*}
using $\frac12\ln p=\frac14\ln2+\frac14\ln L+o(1)$ and $\frac{pc}2=c\sqrt{L/2}+o(1)$.

\textbf{Upper bound.} We take $d=\kappa/\sqrt L$ in the barrier $H_d$. The change of its first argument contributes $-\frac12\ln\kappa$ to the constant term, and the change of its second argument contributes $\kappa a$, with $a$ defined next. The sum is minimal at $\kappa^*=1/(2a)$. Let $a=\frac{1-V^n}{\sqrt2\,\varphi(c)}$, $\kappa=\kappa^*=\frac1{2a}$ (bounded above and below on $K$) and $d=\kappa/\sqrt L$; for $L\ge L_0(D,K)$, $d<\min(\kappa_0,\frac12)$, $U=e^{-L}<d$ and $U+V<1$, so the barrier applies: $\Theta\le\Phi(-x')$, $x'=(p_A-c_B)/\sqrt2$, $p_A=Q(A_d(U))$, $c_B=\Phi^{-1}(B_d(V))$.
\begin{itemize}
\item $A_d(U)=\frac{nU}d(1+O(U/d))$, so $\ell_A:=\ln(1/A_d)=L-\ln n+\ln\kappa-\frac12\ln L+o(1)$, and $p_A=\sqrt{2\ell_A}+o(1)=\sqrt{2L}+o(1)$.
\item $c_d=d+O(d^2)$ ($n\ge2$), so $B_d=V^n+(1-V^n)d+O(d^2)$; on the fixed interval $[\kappa_0^n,\frac{1+\kappa_1^n}2]$, which contains $B_d(V)$ for $L\ge L_0$, $\Phi^{-1}$ is $C^2$, hence $c_B=c+\frac{(1-V^n)d}{\varphi(c)}+O(d^2)$ and $\frac{p_Ac_B}2=\frac{p_Ac}2+\frac{p_A d(1-V^n)}{2\varphi(c)}+o(1)=c\sqrt{L/2}+\kappa a+o(1)$, using $p_Ad=\sqrt2\kappa+o(1)$.
\item As in the lower bound, $-\frac{x'^2}2-\ln x'-\frac12\ln2\pi=-\frac{\ell_A}2+\frac{p_Ac_B}2-\frac{c_B^2}4-\frac14\ln\ell_A-\frac14\ln\pi+o(1)$.
\end{itemize}
Collecting: $\ln\Theta+\frac L2-c\sqrt{L/2}\le\frac12\ln n-\frac12\ln\kappa+\kappa a-\frac{c^2}4-\frac14\ln\pi+o(1)$, and at $\kappa=\kappa^*$, $-\frac12\ln\kappa^*+\kappa^*a=\frac12\ln(2a)+\frac12$. This is the stated upper bound. 

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:faceFprime}, lower bound]
By Theorem~\ref{thm:sandwich}, $\Theta\ge G(A(U),V^n)$ with $A(U)=1-(1-U)^n=nU(1+O(U))$. The lower bound in the proof of Theorem~\ref{thm:face}, with $U$ replaced by $A(U)$, that is, $L$ by $L-\ln n+o(1)$, gives $R_D\ge\frac12\ln n+o(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:faceFprime}, upper bound]
\emph{Gaussian coordinates.} Put $\xi=U$, $\zeta=V^n$, $x=\Phi^{-1}(\xi)=-X$, $y=\Phi^{-1}(\zeta)$ and $m=(1-U/V)^k$. Since $(V-U)^k=V^km$, $W_U=W_\xi$ and $W_V=nV^kW_\zeta$, $\mathcal L_kW=V^k\bigl[\partial_\xi(m/W_\xi)+\partial_\zeta(m/W_\zeta)\bigr]$. For $W=\Phi(H/\sqrt2)$ with $H_x,H_y>0$, using $\partial_\xi=\varphi(x)^{-1}\partial_x$ and $(\ln\varphi)'(x)=-x$,
\[
\frac{\varphi(H/\sqrt2)}{\sqrt2\,m}\Bigl[\partial_\xi\frac m{W_\xi}+\partial_\zeta\frac m{W_\zeta}\Bigr]=H-\frac x{H_x}-\frac y{H_y}-\frac{H_{xx}}{H_x^2}-\frac{H_{yy}}{H_y^2}+\frac{(\ln m)_x}{H_x}+\frac{(\ln m)_y}{H_y}.
\]
With $H=x+y+u(X,y)$, $H_x=1-u_X$, $H_y=1+u_y$, the sign of $\mathcal L_kW$ is that of
\[
\mathcal F=u+\frac{Xu_X}{1-u_X}+\frac{yu_y}{1+u_y}-\frac{u_{XX}}{(1-u_X)^2}-\frac{u_{yy}}{(1+u_y)^2}+\frac{(\ln m)_x}{1-u_X}+\frac{(\ln m)_y}{1+u_y}.
\]
\emph{The correction.} Fix $\mathsf a_0\in(1-n^{-1/2},1)$ and $\mathsf b_0>0$ so small that $f(1)>1-n^{-1/2}$, where $f(s)=\mathsf a_0\int_0^{s_+}\frac{w^3}{\mathsf b_0^3+w^3}dw$. Then $f$ is $C^3$, convex, $f=0$ on $s\le0$, $0\le f'\le\mathsf a_0$, $0\le f''\le C_fs_+^2$ and $f(s)\ge c_fs_+^4$ on $[-1,1]$. For $X_0$ large put $C_*=3X_0^2$, $z=-y/X$ and $u=C_*/X+Xf(z)$ on the sector
\[
S=\{0<U<\Phi(-X_0),\ U^{1/n}<V<1-U\},
\]
where $-X<y<\Phi^{-1}((1-U)^n)<X$, so $z\in[-1,1]$, and $S$ avoids the axis. Then $-u_X=\frac{C_*}{X^2}+zf'-f\ge\frac{C_*}{X^2}$, $u_y=-f'$, $u_{XX}=\frac{2C_*}{X^3}+\frac{z^2f''}X$, $u_{yy}=\frac{f''}X$, so $H_x\ge1$, $H_y\ge1-\mathsf a_0$ and $W_U,W_V>0$. The first three terms of $\mathcal F$ are $\ge2Xf+\frac{C_*^2}{4X^3}$. Next $(\ln m)_y\ge0$, and on $S$, $V-U\ge\frac12U^{1/n}$ for small $U$, so $|(\ln m)_x|=\frac{k\varphi(X)}{V-U}\le C_nXe^{-c_nX^2}$ with $c_n=\frac12(1-\frac1n)>0$. With $B_f=C_f(1+(1-\mathsf a_0)^{-2})$, independent of $X_0$,
\[
\begin{aligned}
\mathcal F\ &\ge\ 2c_fXz_+^4-\frac{B_fz_+^2}X+\frac{C_*^2/4-2C_*}{X^3}-C_nXe^{-c_nX^2}\\
&\ge\ \frac{C_*^2/4-2C_*-B_f^2/(8c_f)}{X^3}-C_nXe^{-c_nX^2}>0
\end{aligned}
\]
for $X\ge X_0=X_0(D)$ large. So $W=\Phi(H/\sqrt2)$ is a strict supersolution on $S$.

\emph{Boundary.} (i) On $V=U^{1/n}$ ($y=-X$), $H=-2X+C_*/X+Xf(1)$ and $\Phi^{-1}(U^{1/n})/X\to-n^{-1/2}$, so $H\ge-X+\Phi^{-1}(V)$ for $X_0$ large, i.e.\ $W\ge G(U,V)\ge\Theta$ (Theorem~\ref{thm:sandwich}). (ii) On $X=X_0$, $H\ge X_0>0$, so $W>\frac12\ge\Theta$. (iii) On $V=1-U$, $f(z)=0$, and with $y_+=\Phi^{-1}((1-U)^n)$, $\frac{1-(1-U)^n}U\to n$ and Mills give $X-y_+=(\ln n+o(1))/X$; hence $H=(C_*-\ln n-o(1))/X>0$ and $W>\frac12=\Theta$.

\emph{Comparison.} For small $h>0$ let $\Omega_h=\{U>0,\ (U+\frac h2,V+\frac h2)\in S\}$, disjoint from the axis, and apply Lemma~\ref{lem:Wred} to $W^{(h)}$ and $Z=\Theta$. At a boundary point whose translate lies on $\partial S$, $W^{(h)}\ge G^{(h)}\ge G\ge\Theta$ by (i)--(iii); on $\{U=0\}$, $\Theta\to0<W^{(h)}$ by (R2). Letting $h\downarrow0$, $\Theta\le W$ on $S$.

\emph{Consequence.} For $V\in K$, $y$ stays bounded, $z\to0$ and $u=C_*/X+O_K(X^{-3})$. With $w=(X-y)/\sqrt2$, $\ln\Phi(-w+\frac u{\sqrt2})-\ln\Phi(-w)=\frac{u(X-y)}2+o(1)=\frac{C_*}2+o(1)$, since $\varphi/\Phi(s)=|s|+O(1/|s|)$ as $s\to-\infty$. Hence $\Theta\le e^{C_*/2+o(1)}G(U,V^n)$, which is the upper bound with $C_D=C_*$.
\end{proof}

The Gaussian barrier is specific to the flat diamond: on a general face, Proposition~\ref{prop:faceF} gives only an upper bound for $\ln\tau^*$, with a coefficient of $\sqrt L$ that is not claimed to be exact.

\begin{proof}[Proof of Theorem~\ref{thm:faceA}]
Let $n=D-1$, $k=D-2$, and use the Gaussian coordinates of the proof of Theorem~\ref{thm:faceFprime}: $U=\Phi(-X)$, $V^n=\Phi(y)$, $\sqrt2\,\Phi^{-1}(\Theta)=-X+y+u(X,y)$, $w=Xu$, $d\gamma=\varphi(y)\,dy$. There $\Theta$ solves $\mathcal F[u]=0$, with $a=1-u_X>0$, $b=1+u_y>0$ by (R1).

\emph{Plan.} The barriers of Theorem~\ref{thm:faceFprime} bound $w$ but leave several possible limits. We use an energy (Step 4) to select a single constant: its dissipation gives a sequence of slices on which $w$ becomes nearly constant in $y$, and the limit of the energy determines the value on these slices. Comparison on the rectangles between them then gives convergence for all large $X$. These rectangles stay away from $\{t=0\}$; the boundary value $\Theta=\frac12$ there enters only through the barriers.

\emph{Step 1 (divergence form and comparison).} Put $P=u_X/(1-u_X)$, $Q=u_y/(1+u_y)$, $e_1=P-u_X=u_X^2/(1-u_X)\ge0$, $e_2=u_y-Q=u_y^2/(1+u_y)\ge0$. Then
\begin{equation}\label{eq:faceA1}
w_X+Xe_1-\partial_XP+yQ-\partial_yQ=r_{\mathrm{err}},\qquad r_{\mathrm{err}}=(\ln m)_X(1+P)-(\ln m)_y(1-Q),
\end{equation}
and $|P|,|u_X|\le e_1+\sqrt{e_1}$, $|Q|,|u_y|\le e_2+\sqrt{e_2}$. The operator $\mathcal F$ has zero-order coefficient $1$ and negative coefficients in front of $u_{XX},u_{yy}$, its other terms depending only on the point and on $(u_X,u_y)$. So on a bounded open set $\Omega$ whose closure is a compact subset of $\{0<U<V,\ U+V<1\}$, a $C^2$ function $\tilde u$ with $1-\tilde u_X>0$, $1+\tilde u_y>0$, $\mathcal F[\tilde u]>0$ and $u\le\tilde u$ on $\partial\Omega$ satisfies $u\le\tilde u$ in $\Omega$ (at a positive interior maximum of $u-\tilde u$, $\mathcal F[u]-\mathcal F[\tilde u]\ge u-\tilde u>0$), and symmetrically for subsolutions.

\emph{Step 2 (bounds on a band).} Let $M=C_D+2$, $R=(2M)^{1/8}$. For $X\ge X_*(D)$ the band $|y|\le RX^{1/4}$ lies in the domains of both barriers of Theorem~\ref{thm:faceFprime}. The lower barrier and Mills' bounds give $w\ge X\bigl[\Phi^{-1}\bigl(1-(1-\Phi(-X))^n\bigr)+X\bigr]\to\ln(D-1)$, and the upper barrier gives $w\le C_D+C\,y_-^4/X^2$. Hence
\begin{equation}\label{eq:faceA3}
\begin{gathered}
0<\tfrac12\ln(D-1)\le w\le M,\\
|(\ln m)_X|+|(\ln m)_y|\le Ce^{-X^2/3}\qquad\text{on }|y|\le RX^{1/4}.
\end{gathered}
\end{equation}

\emph{Step 3 (a global bound on the flux).} We claim $\int_{X_*}^\infty\varphi(X)\int_{|y|\le RX^{1/4}}(1+P)\,d\gamma\,dX<\infty$. The function $\zeta=U^{1/4}$ belongs to $\cM_D(\diamond)$, since $U=\frac12(1+t-r)$ does not decrease along future causal curves, and $d\zeta$ is null. For $\tau_s=(1-s)\tau^*_\diamond+s\zeta$, the reverse triangle inequality gives $\frac12\ln q(d\tau_s)\ge\frac12\ln q(d\tau^*_\diamond)+\ln(1-s)$; maximality and Fatou's lemma give, as in Corollary~\ref{cor:EInt}, $\int_\diamond\rho\,\langle d\tau^*,d\zeta\rangle/q(d\tau^*)\,d\mathrm{vol}\le1$. The integrand is $U^{-3/4}/(8\Theta_U)$ and $d\mathrm{vol}=c_D(V-U)^k\,dU\,dV\,d\sigma$. In Gaussian coordinates $(V-U)^k\,dU\,dV=n^{-1}m\,\varphi(X)\varphi(y)\,dX\,dy$ and $1+P=\varphi(H/\sqrt2)/(\sqrt2\varphi(X)\Theta_U)$ with $H=-X+O(X^{1/4})$ in the band, so $\varphi(H/\sqrt2)/\varphi(X)\le U^{-3/4}$ for $X$ large, and the claim follows. No lower bound on $\Theta_U$ up to the face is needed.

\emph{Step 4 (energy).} Let $h=(1+y^2)^4/X^2$, $v=(w-h)_+$ and $E(X)=\int(\frac12v^2-vP)\,d\gamma$ over the band. On its edges $h\ge R^8=2M>w$, so $v$ vanishes near them. Multiplying \eqref{eq:faceA1} by $v\varphi$ and integrating over $[X_1,X_2]\times\{|y|\le RX^{1/4}\}$ gives
\[
\begin{aligned}
E(X_2)-E(X_1)+\int_{X_1}^{X_2}\!\!\int_{\{w>h\}}\Bigl[&X(1+v)e_1+Xe_2+vh_X\\
&+(u-h_X)P-h_yQ-v\,r_{\mathrm{err}}\Bigr]d\gamma\,dX=0.
\end{aligned}
\]
The coefficients of $|P|$ and $|Q|$ in the last four terms are at most $3M/X+|h_y|+Ce^{-X^2/3}\le X/8$, and Young's inequality, Gaussian moments and \eqref{eq:faceA3} give
\begin{equation}\label{eq:faceA4}
E(X_2)-E(X_1)+\int_{X_1}^{X_2}X\int_{\{w>h\}}\bigl[(v+\tfrac34)e_1+\tfrac34e_2\bigr]d\gamma\,dX\le C\int_{X_1}^{X_2}X^{-3}dX.
\end{equation}
By Step 3, $|P|\le2+P$ and $v\le M$, $\int^\infty\varphi(X)|E(X)|\,dX<\infty$. Since $e_1\ge P-1$, \eqref{eq:faceA4} gives $E'\le X(E+M)+CX^{-3}$, so $e^{-X^2/2}(E+M+1)$ is non-increasing; a negative value would make $\varphi|E|$ non-integrable, hence $E\ge-M-1$. Then $E+C/(2X^2)$ is non-increasing and bounded below, so
\[
E(X)\to E_\infty\in\mathbb R,\qquad \int_{X_*}^\infty X\int_{\{w>h\}}(e_1+e_2)\,d\gamma\,dX<\infty.
\]

\emph{Step 5 (good slices).} The flux bound of Step 3 excluded arbitrarily negative energy in Step 4, so the dissipation is finite. Write its integrand with respect to $dX/X$, as $X^2\int_{\{w>h\}}(e_1+e_2)\,d\gamma$. The interval $[2^j,3\cdot2^{j-1}]$ has logarithmic length $\ln\frac32$, and the integral over it tends to $0$; choose $X_j$ there where the integrand is at most its average. So $X_j^2\int_{\{w>h\}}(e_1+e_2)(X_j,\cdot)\,d\gamma\to0$, and $X_{j+1}/X_j\le3$. For fixed $Y$, $[-Y,Y]\subset\{w>h\}$ at $X_j$ for $j$ large by \eqref{eq:faceA3}, and Cauchy--Schwarz gives $\operatorname{osc}_{[-Y,Y]}w(X_j,\cdot)\le X_j\int_{-Y}^Y|u_y|\to0$, while $\int vP\,d\gamma\to0$. Along a subsequence with $w(X_j,0)\to A$, dominated convergence gives $E_\infty=A^2/2$; since $A>0$ by \eqref{eq:faceA3}, $A=\sqrt{2E_\infty}=:A_D$ is unique, and $w(X_j,\cdot)\to A_D$ locally uniformly. The limits of the two barriers give $\ln(D-1)\le A_D\le C_D$.

\emph{Step 6 (all slices).} Fix $Y\ge1$, $\varepsilon\in(0,1)$, $\kappa=(M+1)/(1+Y^2)$, and on $\Omega_j=(X_j,X_{j+1})\times(-Y,Y)$ let $\tilde u^\pm=B^\pm/X$ with $B^\pm=A_D\pm\varepsilon\pm\kappa(1+y^2+3\ln(X/X_j))$. On the two slices $|w-A_D|\le\varepsilon$ for $j$ large, and on $|y|=Y$, $B^+\ge A_D+M+1>w$ and $B^-<0<w$ by \eqref{eq:faceA3}. Inside, $X\mathcal F[\tilde u^\pm]=XB^\pm_X+yB^\pm_y-B^\pm_{yy}+O_Y(X^{-1})=\pm\kappa(1+2y^2)+O_Y(X^{-1})$. Step 1 gives $\tilde u^-\le u\le\tilde u^+$ on $\Omega_j$, hence $\limsup_X\sup_{|y|\le Y_0}|w-A_D|\le\varepsilon+\kappa(1+Y_0^2+3\ln3)$ for $Y_0<Y$. Letting $Y\to\infty$ and $\varepsilon\to0$, $w\to A_D$ locally uniformly. Finally, with $s=(y-X)/\sqrt2\to-\infty$ and $\varphi(s)/\Phi(s)=|s|+O(|s|^{-1})$, $\ln(\Theta/G(U,V^n))=\ln\Phi(s+w/(\sqrt2X))-\ln\Phi(s)=\frac12w+O_K(X^{-1})\to\frac12A_D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:monot}]

Let $m=\ln(\Theta_U/\Theta_V)$, twice the rapidity of $\nabla\tau^*$; $\partial_r\tau^*<0$ if and only if $m>0$.

\textbf{(a) for $D=2$.} $\Theta_2=G$ and $m=\ln(I(V)/I(U))>0$ on $\{U<V,U+V<1\}$ by (S1).

\textbf{(a) for $D\ge3$, step 1: $\partial_r\tau^*\le0$ on $\{t<0\}$, by reflection.} Fix $\lambda>0$ and let $R_\lambda$ be the reflection of $\mathbb R^{D-1}$ in the hyperplane $\{x_1=\lambda\}$; for $x_1>\lambda$, $|R_\lambda x|^2=|x|^2-4\lambda(x_1-\lambda)<|x|^2$. For $h\in(0,1)$ let $\Omega=\{(t,x)\in\diamond:\ x_1>\lambda,\ t<-h\}$, $u=\tau^*$ and $v_h(t,x)=\tau^*(t+h,R_\lambda x)$. For $(t,x)\in\bar\Omega$, $|t+h|+|R_\lambda x|\le|t|-h+|x|\le1-h$, so the points $(t+h,R_\lambda x)$ fill a compact subset of $\diamond$: by (R1), $v_h$ is smooth on $\bar\Omega$ with gradient in a compact subset of the open cone, and it solves the same equation (isometry invariance of $\operatorname{div}a(d\cdot)=0$). True boundary of $\Omega$: on $\{x_1=\lambda\}$, $R_\lambda x=x$ and $v_h=\tau^*(t+h,x)\ge\tau^*(t,x)$ (monotone in $t$); on $\{t=-h\}$, $v_h=\tau^*(0,\cdot)=\frac12\ge u$; on the past null face $\{|x|=1+t\}$ with $t\le-h$, $x_1\ge\lambda$ (away from the tip and from $\Sigma_c$), $u\to0<v_h$ by (R2). Lemma~\ref{lem:Wfull} gives $u\le v_h$ in $\Omega$; letting $h\downarrow0$, $\tau^*(t,x)\le\tau^*(t,R_\lambda x)$ for $t<0$, $x_1>\lambda$. For $0\le r'<r<1+t$ take $\lambda=\frac{r+r'}2>0$, $x=re_1$: $R_\lambda x=r'e_1$, so $\tau^*(t,r)\le\tau^*(t,r')$. Hence $m\ge0$ on $\{t<0\}$ (and $m=0$ on $t=0$ and on the axis).

\textbf{Step 2: strictness.} In $\{t<0,\ r>0\}\cap\diamond$, with light-cone coordinates $u=t-r$, $v=t+r$, $s=v-u=2r$ and the log-density $R=k\ln s$, $m$ solves \eqref{eq:Mdiamond}
\begin{gather*}
e^{-m}m_{uu}+e^{m}m_{vv}+\beta\cdot\nabla m+\gamma\,m=0,\\ \beta=\bigl(e^{-m}(R_u-m_u),\ e^{m}(R_v+m_v)\bigr),\quad\gamma=-\frac{2k}{s^2}\frac{\sinh m}{m}<0
\end{gather*} (with $\frac{\sinh m}{m}:=1$ at $m=0$, the value used in the strong maximum principle)
a linear elliptic equation in the variables $(u,v)$ with locally bounded coefficients. If $m(P)=0$ at an interior point, $-m\le0$ attains the interior maximum $0$, and the strong maximum principle (\cite{GT01}, Theorem~3.5, $\gamma\le0$, applied on small balls and propagated by connectedness) gives $m\equiv0$ on the connected set $\{t<0,r>0\}\cap\diamond$. Then $\tau^*(t,x)$ depends on $t$ only on $\{t<0\}$, and (R2) at the points $(t,(1+t)e_1)$ forces $\tau^*\equiv0$ there, contradicting $\tau^*=\frac12$ on $t=0$ and continuity. So $m>0$. For $t>0$ use (R3). 

\textbf{(b) Ordering of dimensions, $D\ge2$.} For any $C^2$ $W$ with $W_U,W_V\ne0$, $\mathcal L_{k+1}W=(V-U)\mathcal L_kW+(V-U)^k\bigl(\frac1{W_V}-\frac1{W_U}\bigr)$. For $W=\Theta_D$: $\mathcal L_{k+1}\Theta_D=(V-U)^k(1/\Theta_{D,V}-1/\Theta_{D,U})\ge0$ on $\{t\le0\}$ by (a), $>0$ on $\{t<0,\ r>0\}$. Apply Lemma~\ref{lem:Wred} with exponent $k+1\ge1$, $W=\Theta_D^{(h)}$, $Z=\Theta_{D+1}$ on $\Omega=\{U>0,U<V,U+V<1-h\}$, as in the upper bound of Theorem~\ref{thm:sandwich}: $\Theta_D^{(h)}$ is smooth up to the axis with positive bounded partials on $\bar\Omega$ (translated points in $[\frac h2,1-\frac h2]^2$; (R1) for $D\ge3$, explicit for $D=2$), $W=\frac12\ge\Theta_{D+1}$ on $\{t=-h\}$, and $\Theta_{D+1}\to0<W$ on $\{U=0\}$ by (R2). Let $h\downarrow0$: $\tau_{D+1}\le\tau_D$ on $\{t\le0\}$, axis included. Strictness off the axis: on $\{t<0,r>0\}$, $w:=\Theta_D-\Theta_{D+1}\ge0$ and
\[
\begin{gathered}
\mathcal L_{k+1}\Theta_D-\mathcal L_{k+1}\Theta_{D+1}=-\partial_U(\alpha_1w_U)-\partial_V(\alpha_2w_V),\\
\alpha_1=\frac{(V-U)^{k+1}}{\Theta_{D,U}\Theta_{D+1,U}},\qquad \alpha_2=\frac{(V-U)^{k+1}}{\Theta_{D,V}\Theta_{D+1,V}},
\end{gathered}
\]
smooth and positive. The left side is $>0$. At an interior zero of $w$ (a minimum), $\nabla w=0$, $w_{UU},w_{VV}\ge0$, so the right side equals $-\alpha_1w_{UU}-\alpha_2w_{VV}\le0$, a contradiction.
\end{proof}

\subsection{The exact rate at the corner sphere}\label{sec:diamondrate}

The symmetry $U\leftrightarrow1-V$ fixes the normalization of the two null coordinates at the corner sphere, and the error in Theorem~\ref{thm:corner} can be computed to its exact order.

\begin{theorem}[Exact rate at the corner sphere of the diamond]\label{thm:diamondrate}
In the flat diamond, $D\ge3$, let $a=U$, $b=1-V$, $L=\ln(1/\max(a,b))$.

(a) $\tau^*_\diamond=G(a,1-b)+O(L^{-1})$ at $\Sigma_c$. More precisely, $\displaystyle\limsup_{\to\Sigma_c}\,L\,\bigl|\tau^*_\diamond-G(a,1-b)\bigr|\le\frac{\ln(D-1)}{2\sqrt{2\pi e}}$.

(b) The order $L^{-1}$ is exact: for every $d\ne0$, $\liminf L\,|\tau^*_\diamond-G(a,1-b)|>0$ as the point tends to $\Sigma_c$ with $\Phi^{-1}(1-b)+\Phi^{-1}(a)=d$, that is, along the level set $\{G(a,1-b)=\Phi(d/\sqrt2)\}$.

(c) Let $h\in(0,1)$ be fixed. If $\tau^*_\diamond=h$ at the point $(a,b)$ and $G(a_h,1-b)=h$, then $\ln(a/a_h)=O_h(L^{-1/2})$ as the point tends to $\Sigma_c$.
\end{theorem}

For $D=2$ the error is $0$. By (c), the level sets of $\tau^*_\diamond$ and of $G(a,1-b)$ are asymptotically the same in the ratio of null distances, not only up to a constant factor, as at the edges of Section~\ref{sec:corners} (Theorem~\ref{thm:edgeU}).

\emph{Idea.} In the coordinates $X=-\Phi^{-1}(U)$, $Y=\Phi^{-1}(V)$, both bounds of Theorem~\ref{thm:sandwich} are functions of a difference, $Y-X$ for the upper one and $T(Y)-T(X)$ for the lower one, with the same change of variable $T$ on both sides. As $T'=1+O(Y^{-2})$ on $[Y,X]$, the bounds differ by $O(Y^{-2})=O(L^{-1})$. For (b) we improve the upper bound by a barrier.

\begin{proof}
By time reversal ((R3), which exchanges $a$ and $b$) we may assume $t\le0$, i.e.\ $a\le b$. Let $n=D-1$, $k=D-2$, $X=-\Phi^{-1}(U)$, $Y=\Phi^{-1}(V)$. Then $X\ge Y$, and $Y\to\infty$ at $\Sigma_c$ with $Y^2\sim2L$ by (Q) of Section~\ref{sec:diamondbounds}. Put $s=X-Y\ge0$.

\emph{(a)} Let $T(z)=\Phi^{-1}(\Phi(z)^n)$. Since $1-(1-U)^n=1-\Phi(X)^n=\Phi(-T(X))$ and $V^n=\Phi(T(Y))$, Theorem~\ref{thm:sandwich} reads
\begin{equation}\label{eq:TXTY}
\Phi\Bigl(-\frac{T(X)-T(Y)}{\sqrt2}\Bigr)\le\tau^*_\diamond\le\Phi\Bigl(-\frac{X-Y}{\sqrt2}\Bigr)=G(a,1-b).
\end{equation}
With $q=-\ln\Phi(z)$ one has $T'(z)=n\Phi(z)^{k}\varphi(z)/\varphi(T(z))=n\psi(q)/\psi(nq)$, so Lemma~\ref{lem:psiE}(b) gives $1\le T'(z)\le n^{1/(1+T(z)^2)}$ when $T(z)\ge0$. Hence, for $Y$ large, $s\le T(X)-T(Y)\le(1+\varepsilon)s$ with $\varepsilon=n^{1/(1+T(Y)^2)}-1$. As $\varphi$ decreases on $[0,\infty)$ and $x\varphi(x)\le\varphi(1)=(2\pi e)^{-1/2}$,
\[
0\le G(a,1-b)-\tau^*_\diamond\le\varepsilon\,\frac s{\sqrt2}\,\varphi\Bigl(\frac s{\sqrt2}\Bigr)\le\frac\varepsilon{\sqrt{2\pi e}} .
\]
Finally $T(Y)\sim Y$, because $1-V\le1-V^n\le n(1-V)$, so $\varepsilon\sim\ln n/Y^2\sim\ln n/(2L)$.

\emph{(c)} Let $\sigma=\sqrt2\,|\Phi^{-1}(h)|$. By~\eqref{eq:TXTY}, $s\le\sigma\le T(X)-T(Y)\le(1+\varepsilon)s$, so $0\le\sigma-s\le\varepsilon\sigma=O_h(L^{-1})$, that is, $Y-X=\sqrt2\,\Phi^{-1}(h)+O_h(L^{-1})$. This form is symmetric under time reversal, so it holds for $t\ge0$ too. If $X_h$ corresponds to $a_h$, then $Y-X_h=\sqrt2\,\Phi^{-1}(h)$ and $|X-X_h|=O_h(L^{-1})$. Since $\frac d{dX}\ln\frac1{\Phi(-X)}=O(X)$ and $X^2\sim2L$ along these points, $\ln(a/a_h)=O_h(L^{-1/2})$.

\emph{(b)} We may take $d<0$ (so $t<0$). Write $\sqrt2\,\Phi^{-1}(\Theta)=-X+Y+u(X,Y)$; by Theorem~\ref{thm:sandwich}, $u\le0$, with $u=0$ on $\{X=Y\}=\{t=0\}$. The computation in the proof of Theorem~\ref{thm:faceFprime}, upper bound, now with the coordinates $U=\Phi(-X)$, $V=\Phi(Y)$ and the weight $(V-U)^k$, shows that $u$ solves $\mathcal F[u]=0$, where
\[
\mathcal F[u]=u+\frac{Xu_X}{1-u_X}+\frac{Yu_Y}{1+u_Y}-\frac{u_{XX}}{(1-u_X)^2}-\frac{u_{YY}}{(1+u_Y)^2}+\frac k{V-U}\Bigl(\frac{\varphi(Y)}{1+u_Y}-\frac{\varphi(X)}{1-u_X}\Bigr).
\]

\emph{Step 1 (one slice).} In $\{0<U<V,\ U+V<1\}$, $\mathcal F[0]=\frac{k(\varphi(Y)-\varphi(X))}{V-U}>0$, since $|Y|<X$. So $w=-u\ge0$ satisfies there the linear inequality $w+\beta\cdot\nabla w-\alpha_1w_{XX}-\alpha_2w_{YY}=\mathcal F[0]-\mathcal F[u]>0$, with $\alpha_1=(1-u_X)^{-2}$, $\alpha_2=(1+u_Y)^{-2}$, $\beta_1=\frac{X-k\varphi(X)/(V-U)}{1-u_X}$ and $\beta_2=\frac{Y-k\varphi(Y)/(V-U)}{1+u_Y}$. By (R1), $u$ is smooth up to and across $\{X=Y>0\}$, so the coefficients are continuous there. An interior zero of $w$ would be a minimum and contradict the inequality, so $w>0$. Hopf's lemma (\cite{GT01}, Lemma~3.4) at $\{X=Y\}$, where $w=0$ and the direction $Y$ is transverse, gives $w_Y<0$ there; by compactness there is, for each $X_0>0$, a $\kappa(X_0)>0$ with $u(X_0,Y)\le-\kappa(X_0)(X_0-Y)$ for $\frac23X_0\le Y\le X_0$.

\emph{Step 2 (barrier).} We look for a leading term homogeneous of degree $-1$, so that $1+X\partial_X+Y\partial_Y$ annihilates it. A simple zero at $Y=X$ gives the desired order $X^{-2}$ along each line $X-Y=\mathrm{const}>0$, and a term of degree $-3$ gives the required sign in the interior of the sector. Let $\xi=1-Y/X$, $g(\xi)=\xi(\frac13-\xi)^2e^{8\xi}$ and, for $B,X_0,c>0$,
\[
\hat u=-c\,\Bigl(\frac1X+\frac B{X^3}\Bigr)g(\xi)\qquad\text{on }\mathcal S=\{X>X_0,\ \tfrac23X<Y<X\}.
\]
The function $g(\xi)/X$ is homogeneous of degree $-1$, so it is annihilated by $1+X\partial_X+Y\partial_Y$, and
\[
\hat u+X\hat u_X+Y\hat u_Y-\hat u_{XX}-\hat u_{YY}=\frac c{X^3}\bigl(\ell_B(\xi)+O_B(X^{-2})\bigr),
\]
where $\ell_B=2Bg+2g-4(1-\xi)g'+\bigl(1+(1-\xi)^2\bigr)g''$.
At $\xi=0$, $g=0$, $g'=\frac19$, $g''=\frac49$ and $\ell_B=\frac49$; at $\xi=\frac13$, $g=g'=0$ and $\ell_B=\frac{13}9g''=\frac{26}{27}e^{8/3}$; and $g>0$ in between. So $\ell_B>0$ near both ends for every $B\ge0$, and on the whole of $[0,\frac13]$ once $B$ is large. Fix such a $B$, and $\ell_*>0$ with $\ell_B\ge\ell_*$ on $[0,\frac13]$. The remaining terms of $\mathcal F[\hat u]$ are small. Indeed $\hat u_X,\hat u_Y=O_B(cX^{-2})$ and $\hat u_{XX},\hat u_{YY}=O_B(cX^{-3})$; for $X_0$ large and $c\le1$, $\frac{X\hat u_X}{1-\hat u_X}\ge X\hat u_X$ and $\frac{Y\hat u_Y}{1+\hat u_Y}\ge Y\hat u_Y-O_B(c^2X^{-3})$; the second-order terms change by $O_B(c^2X^{-5})$; and, as $\varphi(Y)\ge\varphi(X)$ and $V-U\ge\frac14$ for $X_0$ large, the weight term is at least $\frac{k\varphi(X)}{V-U}\bigl(\frac1{1+\hat u_Y}-\frac1{1-\hat u_X}\bigr)\ge-O_B(cX^{-2}\varphi(X))$. Hence, with $C_B$ independent of $X_0\ge1$ and $c\le1$,
\[
\mathcal F[\hat u]\ge\frac c{X^3}\Bigl[\ell_*-C_B\bigl(X^{-2}+c+X\varphi(X)\bigr)\Bigr]>0\quad\text{on }\mathcal S
\]
if $X_0$ is large and then $c\le c_0$. Fix $X_0$, and decrease $c$ so that also $\hat u\ge-\kappa(X_0)(X_0-Y)$ on $\{X=X_0\}$.

\emph{Step 3 (comparison).} On $\partial\mathcal S$, $u\le\hat u$: both vanish on $\{Y=X\}$; $\hat u=0\ge u$ on $\{Y=\frac23X\}$; Step~1 applies on $\{X=X_0\}$; and $\hat u\to0$ as $X\to\infty$ while $u\le0$. If $u-\hat u$ were positive somewhere, it would have a positive interior maximum, where $\nabla u=\nabla\hat u$, $u_{XX}\le\hat u_{XX}$ and $u_{YY}\le\hat u_{YY}$, so $0>\mathcal F[u]-\mathcal F[\hat u]\ge u-\hat u>0$, a contradiction. So $u\le\hat u$ on $\mathcal S$. For $X-Y=|d|$ fixed, $\xi=|d|/X$ and $-u\ge\frac cXg(|d|/X)\ge\frac{c|d|}{10X^2}$ for $X$ large. Since also $u\to0$ by (a), $G(a,1-b)-\tau^*_\diamond=\Phi(-\frac{|d|}{\sqrt2})-\Phi(\frac{-|d|+u}{\sqrt2})\sim\frac{|u|}{\sqrt2}\varphi(\frac{|d|}{\sqrt2})$, and $X^2\sim2L$.
\end{proof}

\section{Null edges of curved regions}\label{sec:corners}

Theorem~\ref{thm:corner} identifies the limit of $\tau^*$ at the corner sphere of the flat diamond. In this section we show that the same profile, with explicit upper and lower bounds, appears at every simple null edge of a causally convex region in any globally hyperbolic spacetime, in collars free of tips, for every density that is $C^1$ and positive up to the boundary of the region, and in every dimension; the precise hypotheses are (H) and (T1)--(T5) below. The barriers are local: in double-null coordinates the operator is the flat one plus two first-order terms (Lemma~\ref{lem:dnO}), which exponential reparametrizations absorb with a sign. The comparison (Lemma~\ref{lem:compM}) works directly on the maximizer in BV, with no interior regularity and no boundary values.

\subsection{The universal edge profile}

As in Section~\ref{sec:found}, $\mathcal C$ is the open cone of future timelike covectors, $q(p)=g^{-1}(p,p)$, $F=\frac12\ln q$ on $\overline{\mathcal C}$ and $A(p)=p^\sharp/q(p)$. For a region $R$ let $\cM(R)$ be the functions $R\to[0,1]$ that are non-decreasing along future causal curves, modulo null sets, and
\[
\cS_\rho[\tau]=\int_R\rho\Bigl[F(\nabla\tau)-\tfrac1D\ln\rho\Bigr]d\mathrm{vol}_g .
\]
For $W$ with $dW\in\mathcal C$ put $\mathcal E[W]=\operatorname{div}_g(\rho A(dW))$. Let $G(x,y)=\Phi\bigl((\Phi^{-1}x+\Phi^{-1}y)/\sqrt2\bigr)$ on $(0,1)^2$, extended by $G=1$ if $x\ge1$ or $y\ge1$ (with $x,y>0$) and by $G=0$ if $x\le0$ or $y\le0$, and $Q=-\Phi^{-1}$.

\paragraph{(H)} $(M,g)$ is a smooth, connected, time-oriented, globally hyperbolic spacetime of dimension $D\ge2$; $R\subset M$ is a non-empty causally convex open set with compact closure; $\rho\in C^1(\bar R)$ (extended $C^1$ to a neighborhood), $\rho>0$, $\int_R\rho\,d\mathrm{vol}_g=1$.

Under (H), $\cS_\rho$ has a maximizer $\tau^*$ on $\cM(R)$, unique up to null sets, and $\cS_\rho[\tau^*]>-\infty$. This is Theorem~\ref{thm:suppE} for the measure $\rho\mathbf 1_R\,d\mathrm{vol}_g$, whose entropy is finite: since $R$ is causally convex, $\cM(R)$ consists of the restrictions to $R$ of the functions that are non-decreasing for the ambient causal order. When a neighborhood of $\bar R$ has a conformal diffeomorphism onto an open subset of $\mathbb R^{1,D-1}$ that maps $R$ onto a causally convex set, this is already in~\cite[Theorem~4.19 and equation~(2.1)]{ArtA}, with the density $\rho\,\Omega^D$, $\Omega$ the conformal factor.

Write $\partial^-R=\partial R\cap\partial I^+(R)$ and $\partial^+R=\partial R\cap\partial I^-(R)$ for the past and future boundaries.

\paragraph{(T) Simple null edge with tip-free collars.} $\mathsf E\subset\partial R$ is a compact connected spacelike submanifold of codimension $2$ (a point if $D=2$). The model is the diamond near its corner sphere. The conditions below say that $R$ looks the same near $\mathsf E$: there are two independent null coordinates $U,V$ (T1), in which $R$ is $\{U>0,\ V<1\}$ near $\mathsf E$ (T2); and along each of the two null faces through $\mathsf E$ a thin double-null collar runs from $\mathsf E$ to the other end of the face on $\partial^\mp R$, with no tip and no focal point inside (T3)--(T5). Precisely, there are $d\in(0,\frac12)$, an open set $N\subset M$ and smooth $U,V:N\to\mathbb R$ such that:
\begin{enumerate}
\item[(T1)] $g^{-1}(dU,dU)=g^{-1}(dV,dV)=0$ on $N$, and $dU,dV$ are future directed and linearly independent at every point of $N$;
\item[(T2)] $\bar R\cap N\subset\{U\ge0,\ V\le1\}$, $\mathsf E=\bar R\cap N\cap\{U=0,\ V=1\}$, and near $\mathsf E$, $R$ coincides with $\{U>0,\ V<1\}$;
\item[(T3)] the collars $\Lambda^-=R\cap N\cap\{U<d\}$ and $\Lambda^+=R\cap N\cap\{V>1-d\}$ have compact closures in $N$, and their relative boundaries satisfy $\partial\Lambda^-\subset\{U=d\}\cup\{V=1\}\cup\partial^-R$ and $\partial\Lambda^+\subset\{V=1-d\}\cup\{U=0\}\cup\partial^+R$;
\item[(T4)] $\Lambda^-$ is a past set and $\Lambda^+$ a future set in $R$: a future causal curve in $R$ leaves $\Lambda^-$ only through $\{U=d\}\cup\{V=1\}$ and enters $\Lambda^+$ only through $\{V=1-d\}\cup\{U=0\}$;
\item[(T5)] at every point of $(\partial^-R\cap\bar\Lambda^-)\setminus\mathsf E$, $R$ is locally the epigraph of a Lipschitz function over a spacelike hypersurface, and at every point of $(\partial^+R\cap\bar\Lambda^+)\setminus\mathsf E$ it is locally the hypograph of one.
\end{enumerate}
\emph{Examples.} (a) $D=2$: a simple corner $\{u=u_0,v=v_0\}$ of a causally convex $R\subset\mathbb R^{1,1}$ where a past null segment meets a future null segment, with $U=u-u_0$, $V=v-v_0+1$ and $d$ smaller than the coordinate lengths of both segments (no other part of $\partial R$ is near the corner, by the local form (T2); the other ends lie on $\partial^\mp R$ because $R=\{H<t<G\}$ with $H,G$ $1$-Lipschitz, \cite[Lemma~2.2]{ArtA}). In particular the two mixed corners of the $1+1$ diamond are covered. (b) The truncated diamonds $\{|x|<1-|t|,\ |t|<\frac12\}\subset\mathbb R^{1,D-1}$, with $U=\frac{1+t-r}2$, $V=\frac{1+t+r}2$, $d<\frac14$: on the collars $r>\frac12-2d>0$. \emph{Not covered} for $D\ge3$: faces that end at a tip (diamonds, lenses $J^+(p)\cap J^-(q)$), where the double-null coordinates degenerate. For the flat diamond the conclusion holds anyway, with a better rate (Theorem~\ref{thm:diamondrate}); for curved lenses it is open (Section~\ref{sec:open}).

\begin{theorem}[Universal edge profile]\label{thm:edgeU}
Assume (H) and (T). There are $0<c<C$ and a neighborhood $N_{\mathsf E}$ of $\mathsf E$ such that, with $a=U$ and $b=1-V$, at every point of $R\cap N_{\mathsf E}$ and for every everywhere-monotone representative of $\tau^*$,
\[
G(c\,a,\ 1-C\,b)\ \le\ \tau^*\ \le\ G(C\,a,\ 1-c\,b).
\]
Consequently, with $L=\ln(1/\max(a,b))$, for any functions $a',b'$ with $a'/U$ and $b'/(1-V)$ between two positive constants (on which the error then depends),
\[
\tau^*=G(a',1-b')+O(L^{-1/2})\qquad\text{uniformly as the point tends to }\mathsf E,
\]
and $\tau^*\to\Phi(z/2)$ whenever $\ln(a/b)/\sqrt L\to z\in[-\infty,\infty]$. For every $h\in(0,1)$ the relative front $\partial_R\{\tau^*\le h\}$ accumulates at every point of $\mathsf E$ and lies, near $\mathsf E$, in $\{\ln(a/b)=2\Phi^{-1}(h)\sqrt L+O_h(1)\}$; so do the points where $\tau^*=h$.
\end{theorem}

The limit profile is universal: it depends neither on the boost between the two faces (a boost rescales $U$ and $1-V$ by constants), nor on $\rho$, the curvature, the point of $\mathsf E$ or $D$; only the constants $c,C$ do. Every level $h$ is attained near $\mathsf E$ (Proposition~\ref{prop:edgelevels}); no continuity of $\tau^*$ in $\cR$ is needed, since the fibers give it on almost every timelike line.

\begin{proposition}[Every level is attained at a null edge]\label{prop:edgelevels} Assume (H) and (T). For every \(h\in(0,1)\) and every point \(e\in\mathsf E\) there are points \(z_j\in\cR\), \(z_j\to e\), with \(\tau^*(z_j)=h\), the same points serving for every everywhere-monotone representative of \(\tau^*\). Moreover, on almost every vertical fiber (for an orthogonal splitting) through \(\cR\cap N_{\mathsf E}\), \(\tau^*\) is continuous and strictly increasing from \(0\) to \(1\), so it takes each value exactly once.
\end{proposition}

\begin{proof} Under (H), \(\rho\in C^1(\bar\cR)\) is positive, so \(m\le\rho\le M\) on \(\cR\) for constants \(0<m\le M\). The maximizer \(\tau^*\) is that of Theorem~\ref{thm:suppE} for \(\mu=\rho\,\mathrm{vol}_g|_\cR\), as recalled after (H). So Proposition~\ref{prop:bvregions}(a) applies: for an orthogonal splitting \(M\cong\mathbb R\times\Sigma\), on almost every non-empty fiber \((a_x,b_x)\) the function \(t\mapsto\tau^*(t,x)\) (the \(W^{1,1}\) precise representative) is absolutely continuous and strictly increasing from \(0\) to \(1\).

\emph{Fibers near \(e\).} Let \(e\in\mathsf E\) and \(r>0\) small. By (T1) \(dU,dV\) are future null and independent, and \(\partial_t\) is future timelike, so \(dU(\partial_t)>0\) and \(dV(\partial_t)>0\) on \(N\). By (T2), near \(e\), \(\cR=\{U>0,V<1\}\). Write \(e=(t_e,x_e)\). Since \(dU(\partial_t),dV(\partial_t)>0\), the implicit function theorem gives smooth functions \(a,b\) near \(x_e\) with \(\{U=0\}=\{t=a(x)\}\), \(\{V=1\}=\{t=b(x)\}\) near \(e\) and \(a(x_e)=b(x_e)=t_e\). Near \(e\), \(\cR=\{a(x)<t<b(x)\}\) by (T2), and the set \(\Omega_r=\{x:|x-x_e|<r,\ a(x)<b(x)\}\) is open and non-empty for every small \(r\) (it contains the projection of \(\cR\cap B(e,r')\) for small \(r'\)). For \(x\in\Omega_r\) the vertical segment \((a(x),b(x))\) lies in \(\cR\) and its end points lie on \(\partial\cR\); by causal convexity the fiber of \(\cR\) through \(x\) is one interval, so it is this segment, and both end points are within \(\omega(r)\to0\) of \(e\) (\(a,b\) continuous). \emph{Representatives.} Fix one everywhere-monotone representative \(s\). By Fubini choose \(x\in\Omega_r\) in the full-measure set of good fibers such that \(s\) agrees a.e. on the fiber with the absolutely continuous function \(\tau_x\); a non-decreasing function equal a.e. to a continuous function on an open interval equals it everywhere (at each \(t\) it lies between the essential one-sided limits), so \(s=\tau_x\) on the fiber. If \(\tilde s\) is another everywhere-monotone representative and \(z\) is a point of the fiber, then for small \(\eta>0\) the sets \(I^+(z-\eta\partial_t)\cap I^-(z)\) and \(I^+(z)\cap I^-(z+\eta\partial_t)\) have positive measure, hence contain points where \(s=\tilde s\); monotonicity gives \(s(z-\eta\partial_t)\le\tilde s(z)\le s(z+\eta\partial_t)\), and \(\eta\downarrow0\) (continuity of \(s\) on the fiber) gives \(\tilde s(z)=s(z)\). So every representative equals \(\tau_x\) on the fiber, which takes the value \(h\) at exactly one point \(z(x)\), within \(\omega(r)\) of \(e\). Let \(r\to0\).
\end{proof}

\subsection{Face bounds and optimality of the rate}
\begin{proposition}[Face bound]\label{prop:faceF}
Assume (H), and (T1)--(T5) for the past collar $\Lambda^-$ only. There are $K>0$ and $\kappa=K/(1-e^{-Kd})>1$ such that for every $\eta\in(0,1-V_0)$, $V_0=\min_{\bar\Lambda^-}V$, there is $y_\eta<1$ with
\[
\tau^*\le G\bigl(\min(1,\kappa U),\,y_\eta\bigr)\quad\text{on }\Lambda^-\cap\{V\le1-\eta\};
\]
hence $\ln\tau^*\le-\frac L2+\Phi^{-1}(y_\eta)\sqrt{L/2}-\frac14\ln L+O(1)$ as $L=\ln(1/U)\to\infty$ on that set. Symmetrically for $1-\tau^*$ at the future face.
\end{proposition}

\begin{proposition}[The $\sqrt L$ coefficient is not local]\label{prop:NL}
In $\mathbb R^{1,1}$ with null coordinates, metric $2\,du\,dv$ and density $1$, the regions $(0,1)^2$ and $(0,\frac12)\times(0,2)$ coincide near the face point $(0,\frac12)$, but along $v=\frac12$ their maximizers satisfy $\ln\tau=-\frac L2+c_\bullet\sqrt{L/2}+O(\ln L)$, $L=\ln(1/u)$, with $c_\bullet=0$ and $c_\bullet=\Phi^{-1}(\frac14)\ne0$ respectively.
\end{proposition}

So on an open face the leading term has a local upper bound (Proposition~\ref{prop:faceF}), but the $\sqrt L$ coefficient depends on the whole region. At the edge the two quantiles compensate, and Theorem~\ref{thm:edgeU} is the right statement: on the square along $a=b$, $\tau^*=\frac12$, so no expansion $-\frac L2+O(\sqrt L)$ holds uniformly near $\mathsf E$.

\begin{proposition}[The rate is optimal]\label{prop:rateopt}
On $R=(0,2)\times(0,1)$ with metric $2\,du\,dv$, density $\frac12$ and edge $(0,1)$, $U=u$, $V=v$, one has $\sqrt L\,[\tau^*-G(a,1-a)]\to-\frac{\ln2}{2\sqrt{2\pi}}$ along $a=b\to0$. Hence $O(L^{-1/2})$ in Theorem~\ref{thm:edgeU} cannot be replaced by $o(L^{-1/2})$ for a fixed normalization of $(U,V)$.
\end{proposition}

The rate measures the freedom in rescaling the null coordinates $U$ and $1-V$: $G(\lambda U,V)$ is an exact flat solution on $\{0<\lambda U<1,\ 0<V<1\}$ for every $\lambda>0$. This suggests that there is a continuous positive function $\lambda_{\mathsf E}$ on $\mathsf E$ with $\tau^*=G(\lambda_{\mathsf E}a,1-b)+o(L^{-1/2})$ (Section~\ref{sec:open}).
In the flat diamond $\lambda_{\mathsf E}\equiv1$: on $\{a=b\}$, $G(\lambda a,1-a)-\frac12\sim\frac{\ln\lambda}{2\sqrt{2\pi L}}$ for fixed $\lambda\ne1$, which the error $O(L^{-1})$ of Theorem~\ref{thm:diamondrate}(a) excludes.

\begin{proposition}[A re-entrant tip with positive trace]\label{prop:tipT}
In $\mathbb R^{1,D-1}$, $D\ge3$, with constant density, let $R=\{\max(-r,r-2)<t<1\}$ and $P=(0,0)$. Then $\lim_{t\downarrow0}\tau^*(t,0)>0$, although $P\in\partial^-R$.
\end{proposition}

At $P$ the generators of the past null boundary $\{t=-r\}$ focus at their future end point, and $R$ has no future face there. So (T) cannot be relaxed to let the future end points of the past generators collapse to a point with no future face: the trace of $\tau^*$ is then positive when $D\ge3$. The mechanism is the focusing of the generators (the term $-10k$ in the proof), which is absent for $D=2$. Whether a non-simple edge of codimension $2$ can carry a positive trace, and whether the tip-free part of (T3)--(T5) is necessary, are open (Section~\ref{sec:open}).

\subsection{Inputs}

(BV) Every $\tau\in\cM(R)$ has $D_g\tau$ a measure with values in the closed future cone, so $\langle D^s_g\tau,X\rangle\ge0$ for every future causal field $X$, and $|D_g\tau|(R\cap K')<\infty$ for every compact $K'\subset M$. Indeed, in a chart take a smooth future timelike field $T$: $|D_g\tau|\le C\langle D_g\tau,T\rangle$ there, each flow line of $T$ meets $R$ in an interval (causal convexity), along which $\tau$ varies by at most $1$, and one integrates over the flow lines (as in Lemma~\ref{lem:BV} and the proof of Theorem~4.19~\cite{ArtA}). $\cS_\rho$ only involves the absolutely continuous part $\nabla\tau$; $\cM(R)$ is a lattice, and on $\{\tau=W\}$ the approximate gradients agree a.e.\ (\cite{ArtA}, \S2.3, Lemma~5.2, Theorem~5.3).

(Rev) Reversing the time orientation maps $\cM(R)$ onto itself by $\tau\mapsto1-\tau$ and preserves $\cS_\rho$; $1-\tau^*$ is the maximizer for the reversed orientation; $(U,V)\mapsto(1-V,1-U)$ exchanges the two halves of (T); and $1-G(x,y)=G(1-y,1-x)$ for $0<x,y<1$.

(Conc) $F$ is concave on $\overline{\mathcal C}$, and $F(p')\le F(p)+\langle A(p),p'-p\rangle$ for $p\in\mathcal C$, $p'\in\overline{\mathcal C}$ (reverse Cauchy--Schwarz).

\subsection{Exact barriers in double-null coordinates}

On $N$ put $\gamma=g^{-1}(dU,dV)>0$, $\nabla U=g^{-1}dU$, $\nabla V=g^{-1}dV$ and
\[
X_U=\frac{\rho\nabla U}{2\gamma},\qquad X_V=\frac{\rho\nabla V}{2\gamma},\qquad\alpha=\operatorname{div}X_U,\qquad\beta=\operatorname{div}X_V,
\]
so $X_U,X_V\in C^1$ and $\alpha,\beta$ are continuous.

\begin{lemma}[Double-null identity]\label{lem:dnO}
For $W=W(U,V)$ of class $C^2$ with $W_U,W_V>0$, $dW\in\mathcal C$ and
\[
\mathcal E[W]=\frac\rho2\Bigl[\partial_U\frac1{W_U}+\partial_V\frac1{W_V}\Bigr]+\frac\beta{W_U}+\frac\alpha{W_V}.
\]
\end{lemma}

\begin{proof}
$dW=W_U\,dU+W_V\,dV$ is a positive combination of independent future null covectors, hence future timelike, and $q(dW)=2\gamma W_UW_V$. So $\rho A(dW)=X_U/W_V+X_V/W_U$. By Leibniz, $\operatorname{div}(X_U/W_V)=\alpha/W_V+X_U(1/W_V)$, and for $f=f(U,V)$, $\nabla U(f)=g^{-1}(dU,df)=\gamma f_V$, so $X_U(1/W_V)=\frac\rho2\partial_V(1/W_V)$. The same holds with $U$ and $V$ exchanged.
\end{proof}

In the flat diamond with constant $\rho$, $\alpha=\frac{\rho k}{2r}=-\beta$, which is (R4) of Section~\ref{sec:diamondbounds}. In general the two additional terms depend on the geometry and on the density through $\alpha$ and $\beta$; we offset them by changing each null coordinate separately.

\begin{corollary}[Exact barriers]\label{cor:barB}
Let $N'\subset N$ be compact, $K_0=2\sup_{N'\cap\bar R}(|\alpha|+|\beta|)/\inf_{\bar R}\rho$ and $K>\max(K_0,0)$. For $\mathsf A,\mathsf B\in C^2$ with $\mathsf A',\mathsf B'>0$ and values in $(0,1)$, $W=G(\mathsf A(U),\mathsf B(V))$ satisfies
\[
\mathcal E[W]=\frac1{W_U}\Bigl[\beta-\frac\rho2\frac{\mathsf A''}{\mathsf A'}\Bigr]+\frac1{W_V}\Bigl[\alpha-\frac\rho2\frac{\mathsf B''}{\mathsf B'}\Bigr].
\]
If $\mathsf A''/\mathsf A'\le-K$ and $\mathsf B''/\mathsf B'\le-K$, then $\mathcal E[W]\ge0$ on $N'\cap R$; if both are $\ge K$, $\mathcal E[W]\le0$. Moreover $\mathcal E[sW+c]=\mathcal E[W]/s$ for constants $s>0$, $c$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:dnO} and the flat equation $\partial_x(1/G_x)+\partial_y(1/G_y)=0$ (identity (V) of Section~\ref{sec:diamondbounds} with $k=0$).
\end{proof}

For $K,\ell>0$ and $\beta_0\in(0,1)$ we use
\[
\mathsf a_{K,\ell}(U)=\frac{1-e^{-KU}}{1-e^{-K\ell}},\qquad \mathsf b_{K,\ell,\beta_0}(V)=1-\beta_0\frac{e^{K(1-V)}-1}{e^{K\ell}-1}.
\]
Both have $\mathsf a''/\mathsf a'=\mathsf b''/\mathsf b'=-K$, a class closed under translation of the variable; $\mathsf a(0)=0$, $\mathsf a(\ell)=1$ and $U/\ell\le\mathsf a(U)\le\frac K{1-e^{-K\ell}}U$ on $[0,\ell]$; $\mathsf b$ is increasing, $\mathsf b(1)=1$, $\mathsf b(1-\ell)=1-\beta_0$, and $\frac{\beta_0K}{e^{K\ell}-1}(1-V)\le1-\mathsf b(V)\le\frac{\beta_0}\ell(1-V)$ on $[1-\ell,1]$.

\subsection{Local comparison for BV maximizers}

The competitor changes $\tau^*$ only where $W<1$. We ask for a little more room, up to $1+\eta'$, so that we can cut off the comparison field where the competitor already agrees with $\tau^*$. Item 4 says that the local change preserves the global order.

\begin{lemma}[Local comparison on the BV maximizer]\label{lem:compM}
Assume (H). Let $\mathcal D\subset R$ be open and $W:\mathcal D\to[0,\infty]$ such that, for some $\eta'>0$:
\begin{enumerate}
\item there is a relatively open $\mathcal N\subset\bar{\mathcal D}$ containing the closure of $\{W\le1+\eta'\}$ in $\bar{\mathcal D}$ such that $W$ is finite and $C^2$ on $\mathcal N\cap\mathcal D$, extends $C^2$ to $\mathcal N$, has $dW$ in a compact subset of $\mathcal C$ there, and $\mathcal E[W]\ge0$ on $\mathcal N\cap\mathcal D$;
\item $\{W<1+\eta'\}$ stays at positive distance from $\partial\mathcal D\setminus\partial^-R$;
\item near each point of $\partial^-R\cap\overline{\{W<1+\eta'\}}$, $\mathcal D$ coincides with $R$, which is a Lipschitz epigraph there;
\item $\min(\tau^*,\hat W)\in\cM(R)$, where $\hat W=\min(W,1)$ on $\mathcal D$ and $\hat W=1$ on $R\setminus\mathcal D$.
\end{enumerate}
Then $\tau^*\le W$ a.e.\ on $\mathcal D$.
\end{lemma}

Item 1 forbids $W$ to jump across the boundary of a sublevel set: $W=(u+v)/10$ on $(0,\frac34)^2$, $W=+\infty$ elsewhere, on the uniform square, would otherwise be a counterexample.

\begin{proof}
Let $\tau=\tau^*$ and $\varphi=(\tau-W)^+$ on $\mathcal D$, $\varphi=0$ elsewhere. Since $\tau\le1$, $\varphi=0$ on $\{W\ge1\}$, so $\tilde\tau:=\tau-\varphi=\min(\tau,\hat W)\in\cM(R)$ by 4. On $\{\varphi>0\}$, $\nabla\tilde\tau=\nabla W$ a.e., and on $\{\varphi=0\}$, $\nabla\tilde\tau=\nabla\tau$ a.e.\ (BV). By (Conc),
\[
\cS_\rho[\tilde\tau]-\cS_\rho[\tau]=\int_{\{\varphi>0\}}\rho\,[F(\nabla W)-F(\nabla\tau)]\ \ge\ -\int\langle X,\nabla\varphi\rangle\,d\mathrm{vol}_g,\qquad X=\rho A(dW),
\]
and $\cS_\rho[\tilde\tau]>-\infty$ because $F(\nabla W)$ is bounded where $\varphi>0$. Let $\chi\in C^\infty(\mathbb R)$ with $0\le\chi\le1$, $\chi=1$ on $(-\infty,1]$, $\chi=0$ on $[1+\eta'/2,\infty)$, and $\tilde X=\chi(W)X$, extended by $0$. By 1--2, $\tilde X$ is $C^1$ with compact support in $\bar{\mathcal D}$ away from $\partial\mathcal D\setminus\partial^-R$, and $\tilde X=X$ on $\{\varphi>0\}\subset\{W<1\}$. By (BV), $\varphi$ is BV near $\operatorname{supp}\tilde X$; by 3 and a finite partition of unity, the Gauss--Green formula for BV functions on Lipschitz domains (\cite{AFP00}, \S3.8; \cite{Anz83}) gives
\[
-\int\langle\tilde X,\nabla\varphi\rangle=\int\varphi\operatorname{div}\tilde X+\int\langle\tilde X,D^s_g\varphi\rangle-\int_{\partial^-R}\varphi^{\mathrm{tr}}\,\tilde X\lrcorner\,d\mathrm{vol}_g .
\]
(i) $\operatorname{div}\tilde X=\chi(W)\mathcal E[W]+\chi'(W)\langle dW,X\rangle$; the second term is supported in $\{W>1\}$, where $\varphi=0$, and $\varphi\chi(W)\mathcal E[W]\ge0$. (ii) By the BV chain rule for $t\mapsto t^+$ applied to $\tau-W$, the Cantor part of $D_g\varphi$ is that of $D_g\tau$ restricted to $\{\tau>W\}$, and on the jump set $(\varphi^+-\varphi^-)/(\tau^+-\tau^-)\in[0,1]$; so $D^s_g\varphi$ is a non-negative multiple of $D^s_g\tau$, which is future causal by (BV), and $X$ is future timelike: $\langle\tilde X,D^s_g\varphi\rangle\ge0$. (iii) On $\partial^-R$ the outward conormal is past causal a.e.\ ($\partial^-R$ is a local Lipschitz graph, and causal convexity makes its tangent planes nowhere timelike: past a steeper piece, a causal curve could leave $R$ and enter it again), so the flux density $\tilde X\lrcorner\,d\mathrm{vol}_g$ against the outward orientation is $\le0$, while $\varphi^{\mathrm{tr}}\ge0$: the last term is $\ge0$. Only the sign of the flux matters, so no normalization of the conormal is needed on null pieces. Hence $\cS_\rho[\tilde\tau]\ge\cS_\rho[\tau]$, and uniqueness gives $\tilde\tau=\tau$ a.e.
\end{proof}

\emph{Remarks.} (a) The condition $W\ge0$, contained in item 4, cannot be omitted: on $(0,1)$ with $\tau^*=t$, the function $W=1.2t-0.1$ has $\mathcal E[W]=0$ and $\cS[\min(\tau^*,W)]>\cS[\tau^*]$, but $\min(\tau^*,W)<0$ near $0$. (b) Neither interior regularity of $\tau^*$ nor its boundary values on $\partial^-R$ are used. (c) By (Rev) there is a lower version: $\mathcal E[W]\le0$, $W\le1$, $\{W>-\eta'\}$ away from $\partial\mathcal D\setminus\partial^+R$, a Lipschitz hypograph at $\partial^+R$ and $\max(\tau^*,\check W)\in\cM(R)$ give $\tau^*\ge W$.

\subsection{The rate at the edge}

\begin{lemma}[Rate]\label{lem:rateQ}
For $\Lambda\ge1$ there is $x_\Lambda>0$ such that for $\lambda,\mu\in[\Lambda^{-1},\Lambda]$ and $\max(a,b)\le x_\Lambda$,
\[
|G(\lambda a,1-\mu b)-G(a,1-b)|\le\frac{\ln\Lambda}{2\sqrt\pi}\Bigl(\frac1{Q(\Lambda a)}+\frac1{Q(\Lambda b)}\Bigr)\le\frac{C_\Lambda}{\sqrt L},\qquad L=\ln\frac1{\max(a,b)}.
\]
\end{lemma}

\begin{proof}
$G(x,1-y)=\Phi\bigl((Q(y)-Q(x))/\sqrt2\bigr)$. With $\ell=\ln(1/x)$, $\frac{dQ}{d\ell}=\frac{\Phi(-Q)}{\varphi(Q)}\in\bigl[\frac Q{1+Q^2},\frac1Q\bigr]$ (Mills), and $Q$ decreases in $x$, so $|Q(\lambda x)-Q(x)|\le\ln\Lambda/Q(\Lambda x)$. $\Phi$ is $\frac1{\sqrt{2\pi}}$-Lipschitz and the argument carries a factor $\frac1{\sqrt2}$. Finally $Q(x)\ge\sqrt{\ln(1/x)}$ for small $x$ by (Q) of Section~\ref{sec:diamondbounds}, and $\ln(1/(\Lambda a)),\ln(1/(\Lambda b))\ge L-\ln\Lambda$.
\end{proof}

\paragraph{Fronts.} Fix $h\in(0,1)$, and assume for now the two pointwise bounds in the first display of Theorem~\ref{thm:edgeU}, which are proved in the next subsection without using this paragraph. Then, near $\mathsf E$, $\{\tau^*\le h\}\supset\{G(Ca,1-cb)<h\}$ and $\{\tau^*\le h\}\cap\{G(ca,1-Cb)>h\}=\emptyset$, pointwise for every monotone representative. Both sets accumulate at every point of $\mathsf E$ (Lemma~\ref{lem:Ccorner}, with $z=2\Phi^{-1}(h)\mp1$). The relative front $\partial_R\{\tau^*\le h\}$ separates them along every segment at fixed transverse coordinates, in a chart adapted to (T1)--(T2), joining a point of the first set to a point of the second inside $\{0<a,b\le e^{-L}\}$; so it accumulates at every point of $\mathsf E$, and it lies between the level-$h$ sets of the two bounds. On such a level set, $Q(b')-Q(a')=\sqrt2\,\Phi^{-1}(h)$ with $a'=\lambda a$, $b'=\mu b$. Since $\frac d{d\ell}\bigl[Q(e^{-\ell})-\sqrt{2\ell}\bigr]=O(\ln\ell/\ell^{3/2})$ and $|\ell_b-\ell_a|=O_h(\sqrt L)$ (from (Q)), $Q(b')-Q(a')=\sqrt2(\sqrt{\ell_{b'}}-\sqrt{\ell_{a'}})+O_h(\ln L/L)$, hence $\sqrt{\ell_b}-\sqrt{\ell_a}=\Phi^{-1}(h)+O_h(L^{-1/2})$ and
\[
\ln(a/b)=\ell_b-\ell_a=(\sqrt{\ell_a}+\sqrt{\ell_b})\bigl(\Phi^{-1}(h)+O_h(L^{-1/2})\bigr)=2\Phi^{-1}(h)\sqrt L+O_h(1).
\]
The $O_h(1)$ is not uniform in $h$. A point with $\tau^*=h$ lies on the relative front: an interior point of $\{\tau^*\le h\}$ with $\tau^*=h$ would force, by monotonicity, a plateau on an open part of its strict future, contradicting $q(\nabla\tau^*)>0$ a.e.

\subsection{Proofs of the edge results}

\begin{proof}[Proof of Proposition~\ref{prop:faceF}]
Let $N'=\bar\Lambda^-$, compact in $N$ by (T3), $K>K_0$ as in Corollary~\ref{cor:barB}, $V_0=\min_{N'}V$, $\ell=1-V_0>0$, $\mathsf a=\mathsf a_{K,d}$ and $\mathsf b=\mathsf b_{K,\ell,1/2}$, so that $\mathsf b\in[\frac12,1]$ on $N'$. For $h\in(0,d)$ and $\eta'\in(0,1)$ put
\[
\mathcal D_h=\Lambda^-\cap\{U<d-h,\ V<1-h\},\qquad W_{h,\eta'}=G\bigl(\mathsf a(U+h),\mathsf b(V+h)\bigr)+\eta'\quad\text{on }\mathcal D_h .
\]
We check the hypotheses of Lemma~\ref{lem:compM}. (1) On $\{W\le1+\eta'/2\}$, $G(\mathsf a(U+h),\mathsf b(V+h))\le1-\eta'/2$; since $\mathsf a(U+h)\ge\mathsf a(h)>0$ and $\mathsf b\ge\frac12$, monotonicity of $G$ keeps both arguments in a compact subset of $(0,1)$, where $W$ is $C^2$ with $dW$ in a compact subset of $\mathcal C$ (Lemma~\ref{lem:dnO}) and $\mathcal E[W]\ge0$ (Corollary~\ref{cor:barB}, translation invariance of the class). So item 1 holds with $\eta'/2$ in place of $\eta'$, on a neighborhood of $\{W\le1+\eta'/2\}$ on which the two arguments stay in a slightly larger compact subset of $(0,1)$; we apply Lemma~\ref{lem:compM} with $\eta'/2$. (2) Near the cuts $\{U=d-h\}$ and $\{V=1-h\}$ one argument of $G$ tends to $1$ while the other stays $\ge\min(\mathsf a(h),\frac12)>0$, so $W\to1+\eta'$; by compactness $\{W<1+\eta'/2\}$ stays at positive distance from the cuts, and by (T3) the rest of $\partial\mathcal D_h$ lies in $\partial^-R$. (3) This is (T5). (4) $\hat W$ is continuous on $R$ and non-decreasing along future causal curves: inside $\mathcal D_h$ because $U,V$ and $G$ are non-decreasing; it equals $1$ near the cuts; by (T4) a future causal curve leaves $\Lambda^-$, or $\mathcal D_h$, only through the cuts or $\{U=d\}\cup\{V=1\}$, where $\hat W=1$, and it never enters $\mathcal D_h$ from $R\setminus\mathcal D_h$. So $\min(\tau^*,\hat W)$ is a minimum of two elements of $\cM(R)$.

Lemma~\ref{lem:compM} gives $\tau^*\le W_{h,\eta'}$ a.e.\ on $\mathcal D_h$. Let $\eta'\downarrow0$, then $h\downarrow0$ at fixed points: $\tau^*\le W_0:=G(\mathsf a(U),\mathsf b(V))$ a.e.\ on $\Lambda^-$, and at every point for every monotone representative (for $z\in\Lambda^-$ take $y\to z$ in $I^+(z)$ outside the exceptional set: $\tau^*(z)\le\tau^*(y)\le W_0(y)\to W_0(z)$). On $\{V\le1-\eta\}$, $\mathsf b(V)\le y_\eta:=\mathsf b(1-\eta)<1$ and $\mathsf a(U)\le\min(1,\kappa U)$ with $\kappa=K/(1-e^{-Kd})>1/d>2$. The logarithmic form is the computation of the lower bound in the proof of Theorem~\ref{thm:face}, with $c=\Phi^{-1}(y_\eta)$ and $U$ replaced by $\kappa U$, which changes $L$ by $O(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edgeU}]
\emph{Upper bound.} By (T2), near $\mathsf E$ the set $R$ is $\{U>0,V<1\}$, and there the proof of Proposition~\ref{prop:faceF} gives $\tau^*\le G(\mathsf a_{K,d}(U),\mathsf b_{K,\ell,1/2}(V))$. Near $\mathsf E$, $\mathsf a_{K,d}(U)\le C_1U$ with $C_1=\frac K{1-e^{-Kd}}$ and $\mathsf b_{K,\ell,1/2}(V)\le1-c_1(1-V)$ with $c_1=\frac K{2(e^{K\ell}-1)}$. Since $G$ is non-decreasing in each argument, $\tau^*\le G(C_1U,1-c_1(1-V))$ near $\mathsf E$, at every point.

\emph{Lower bound.} Apply the upper bound to $1-\tau^*$ for the reversed orientation (Rev), with $(U',V')=(1-V,1-U)$ and the collar $\Lambda^+$: $1-\tau^*\le G(C_2(1-V),1-c_2U)=1-G(c_2U,1-C_2(1-V))$.

Take $c=\min(c_1,c_2)$, $C=\max(C_1,C_2)$ and shrink the neighborhood. The rate follows from Lemma~\ref{lem:rateQ} with $\Lambda=\max(C,1/c)$ times the comparability constants of $a',b'$; the limit from Lemma~\ref{lem:Ccorner}; the fronts from the previous subsection.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:NL}]
In null coordinates, $q(d\tau)=2\tau_u\tau_v$ and $d\mathrm{vol}=du\,dv$. The map $\psi(u,v)=(2u,v/2)$ is a Lorentzian isometry preserving area and the product order and maps $R_2=(0,\frac12)\times(0,2)$ onto $R_1=(0,1)^2$; so $\tau_2=\tau_1\circ\psi=G(2u,v/2)$ by \cite[Theorem~8.2]{ArtA}. Near $(0,\frac12)$ both regions are $\{u>0\}$ with the same metric and density. Along $v=\frac12$, the Mills expansion of the proof of Theorem~\ref{thm:face} gives $\ln\tau_1=-\frac L2+\Phi^{-1}(\frac12)\sqrt{L/2}+O(\ln L)$ and $\ln\tau_2=-\frac L2+\Phi^{-1}(\frac14)\sqrt{L/2}+O(\ln L)$ (the factor $2$ in $2u$ changes $L$ by $\ln2$), with $\Phi^{-1}(\frac14)=-0.6744\ldots$
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rateopt}]
(T) holds for small $d$, and by \cite[Theorem~8.2]{ArtA} and the affine map $u\mapsto u/2$, $\tau^*=G(u/2,v)$. Along $u=a=e^{-L}$, $v=1-a$: $G(a,1-a)=\frac12$, while $\tau^*=\Phi\bigl((Q(a)-Q(a/2))/\sqrt2\bigr)$ and $Q(a/2)-Q(a)=\frac{\ln2}{\sqrt{2L}}+o(L^{-1/2})$ by the two-sided Mills bounds. So $\sqrt L\,[\tau^*-G(a,1-a)]\to-\frac{\ln2}{2\sqrt{2\pi}}=-0.1382\ldots$
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tipT}]
Existence and uniqueness: $R=\{h_0<t<1\}$ with $h_0=\max(-r,r-2)$ $1$-Lipschitz is in setting (Convex) of Theorem~4.19~\cite{ArtA}. Near $P$ use $q=t+r$ and $s=t-r$; the past boundary is $\{q=0\}$ for $r<1$. For a radial $W(q,s)$ off the axis, $\operatorname{div}A(dW)$ has the sign of
\[
\mathcal LW=\partial_q\frac1{W_q}+\partial_s\frac1{W_s}+\frac k{q-s}\Bigl(\frac1{W_q}-\frac1{W_s}\Bigr),\qquad k=D-2.
\]
\emph{Idea.} We look for a subsolution $W$ that tends to $1$ on the axis at the tip, although it is negative away from it. The radial term must force $\mathcal LW<0$ where we use $W$. A second constraint comes from the past boundary: its flux has the unfavorable sign here, so the normal component of the comparison field must tend to zero as $q\downarrow0$. The numerical constants below have no meaning in themselves; they are one choice for which $\Psi\,\mathcal LW\le-2$.

\emph{Subsolution.} Let $a_1=\frac1{100}$, $a_2=\frac9{10}$, $p=\frac1{10}$, $\delta=a_2p-a_1=\frac8{100}$, and for $0<q<q_0$, $s\le q$, let $Z=q^{a_2}-s$, $h=q^{a_2}/Z$, $\Psi=q^{-\delta}Z^p$ and $W=1+9q^{a_1}-\Psi$, with $q_0^{1/10}\le10^{-3}$ and $10^{10}q_0^{4/5}+q_0<\frac14$. Since $9a_1=a_2p$ and $q^{a_1}=\Psi h^p$: $W_s=p\Psi/Z>0$ and $W_q=b(h)\Psi/q$ with $b(h)=\delta+a_2p(h^p-h)\ge0.079$ on $\{W\ge0\}$ (for $h\le1$, $b\ge\delta$; on $\{W\ge0\}$, $h<1.01$). Using $qh_q=a_2h(1-h)$ and $q\Psi_q/\Psi=-\delta+a_2ph$,
\[
\begin{aligned}
\Psi\,\mathcal LW&=\frac{1+\delta-a_2ph-a_2h(1-h)b'(h)/b}{b}-\frac{1-p}p+\frac k{q-s}\Bigl(\frac qb-\frac Zp\Bigr)\\
&<17-9-10k\le-2
\end{aligned}
\]
on $\{W\ge0\}$: the first fraction is $<17$ ($b'\ge-a_2p$ and $h(1-h)\le\frac14$ for $h\le1$; the $b'$ term is negative for $h>1$), and $q/b\le(q^{a_2}-q)/p$, $Z=(q-s)+(q^{a_2}-q)$ bound the last term by $-k/p$. On $\{W\ge0\}$, $\Psi\le10$, so $Z\le10^{10}q^{4/5}$ and $2r\le q+10^{10}q^{4/5}<\frac14$: $W<0$ near $\{r=\frac12\}$, and the useful part stays in the chart where $\partial^-R=\{q=0\}$. On the axis $W=1+t^{a_1}[9-(1-t^{1-a_2})^p]\to1$ as $t\downarrow0$. $W$ has a convex radial kink on the axis ($\partial_rW=W_q-W_s>0$), but it is locally Lipschitz with gradient a.e.\ in the open future cone, hence non-decreasing along every future causal curve.

\emph{Comparison.} On $\{q_0/2\le q\le q_0\}\cap\operatorname{supp}W_+$, a compact subset of $R$, $\tau^*\ge c_0>0$: by the uniform law (Theorem~A and \cite[Lemma~5.1]{ArtA}, whose proof applies in (Convex)) and monotonicity, $\tau^*(z)\ge\mu(I^-(z)\cap R)$, which is lower semicontinuous and positive; take a finite cover. Fix $\epsilon_0\in(0,\frac1{10})$ with $\epsilon_0W\le\tau^*$ there, so that $\epsilon_0W<1$, and put $\sigma=\max(\tau^*,\epsilon_0W)$ in the chart $\{0<q<q_0,\ r<\frac12\}$, $\sigma=\tau^*$ elsewhere; $\sigma$ is monotone. With $v=(\epsilon_0W-\tau^*)_+$ and $Y=A(\epsilon_0\,dW)$, concavity of $F$, the BV chain rule ($D^sv$ past causal, $Y$ future timelike, so $\langle Y,D^sv\rangle\le0$) and $\operatorname{div}Y\le0$ give, for a cut-off $\chi$ supported off the axis and in $\{q>\varepsilon\}$,
\[
\int\chi\,[F(\nabla\sigma)-F(\nabla\tau^*)]\ \ge\ -\int v\,\langle Y,d\chi\rangle .
\]
A radial cut-off between $a$ and $2a$ costs $O(a^{D-2})$, uniformly in $\varepsilon$, since $|Y|$ is bounded on $\operatorname{supp}v$ ($1/W_q\le13\,q^{1-a_1}$, $1/W_s=Z/(p\Psi)$); let $a\downarrow0$ first. The cut-off in $q$ between $\varepsilon$ and $2\varepsilon$ costs $O(\varepsilon^{1-a_1})$, because $0<\langle Y,dq\rangle=\frac1{2\epsilon_0W_q}\le C q^{1-a_1}$, the band has volume $O(\varepsilon)$ and $v\le1$. Here the boundary flux has the bad sign, unlike in Lemma~\ref{lem:compM}; it is the vanishing of $\langle Y,dq\rangle$ at $q=0$ that kills it. $|F(\epsilon_0dW)|=O(1+|\ln q|)$ is integrable. Hence $\cS[\sigma]\ge\cS[\tau^*]$, so $\sigma=\tau^*$ a.e.\ by uniqueness, i.e.\ $\tau^*\ge\epsilon_0W$ a.e. The axis is a null set, so we pass to it by monotonicity. Take a representative of $\tau^*$ that is non-decreasing along all causal curves, $z=(t,0)$ with $t$ small, and points $z_j\in I^-(z)$, $z_j\to z$, where the inequality holds. Then $\tau^*(z)\ge\tau^*(z_j)\ge\epsilon_0W(z_j)\to\epsilon_0W(z)$, since $W$ is continuous. As $W(t,0)\to1$, $\lim_{t\downarrow0}\tau^*(t,0)\ge\epsilon_0>0$.
\end{proof}

At the past tip of the flat diamond, by contrast, $\tau^*\to0$ (Theorem~10.1(ii)--(iii)~\cite{ArtA}); lens tips are past end points of generators, not future ones.

\paragraph{Related work.} $G$ is the Ehrhard--Bellman function with parameters $a=b=1/\sqrt2$, whose equation $(1/H_x)_x+(1/H_y)_y=0$ is the case $a^2+b^2=1$ of~\cite{IV15}, (5.5); see also~\cite{Iva19}. Maximizing $\int(\ln\tau_u+\ln\tau_v)$ is minimizing the integral of $-\log(st)$ at $(s,t)=(\tau_u,\tau_v)$. This functional and its Euler--Lagrange equation, in two variables, are in Abrams and Kenyon~\cite{AK17}, (11)--(12); $-\log(st)$ is the ``enharmonic'' surface tension of Kenyon and Prause~\cite{KP22}, who also treat boundary value problems and frontiers of liquid regions.

\clearpage
\part{Random birth orders}
\section{Counting and large deviations on compact regions}\label{sec:sections}
We return to random orders. The probabilistic theorems of~\cite{ArtA} (the entropy count, the concentration of a uniform birth order on $\tau^*$, its fronts, ranks and leaves, and the large deviations) are proved for regions whose spatial sections are tori, or for causally convex regions of Minkowski space. The torus is not essential. It enters the proofs only through global coordinates, at a short and explicit list of places. At each of these steps we replace global coordinates with a local construction: a partition of the section into chart pieces with thin seams, a monotone mollification on manifolds, a piecewise frame and the Riemannian distance of the section. This section states the resulting theorems and explains each replacement; the parts of the proofs of~\cite{ArtA} that are local are used without change. A reader who accepts the statements of Section~\ref{sec:secstate} can go directly to Theorem~\ref{thm:ranksR} and to Section~\ref{sec:support}.

\subsection{The variational principle beyond tori}\label{sec:secstate}

\paragraph{Setting (Slab$_\Sigma$).} $\Sigma$ is a compact connected smooth $(D-1)$-manifold without boundary, $D\ge2$, with a smooth Riemannian metric $h$ (distance $d_h$), and
\[
\cR=\{(t,x)\in\mathbb R\times\Sigma:\ F_0(x)\le t\le F_1(x)\},\qquad F_0<F_1\ \text{of class }C^1.
\]
The metric $g$ is a \emph{continuous} Lorentzian metric on a neighborhood $U_0=\{F_0-m\le t\le F_1+m\}$ of $\bar\cR$, $\partial_t$ is future timelike, the future cones lie in $\{|v_x|_h\le c_g v_t\}$, and the faces $\Sigma_i=\{t=F_i\}$ are spacelike. The density $\rho$ of the sprinkling with respect to $\mathrm{vol}_g$ is continuous and positive on $\bar\cR$ (hypothesis $(H_\rho)$ of~\cite{ArtA}). In setting (G) of Section~\ref{sec:found}, Lemma~\ref{lem:Tadapt} puts every region in this form, with $\Sigma\cong\Sigma_0$ and $F_0=0$, and the intrinsic order is the restriction of the order of $M$.

\paragraph{The causal relation.} For continuous metrics we use the relation of~\cite{ArtA}, \S2.2: $z'\preccurlyeq z$ if $z'=z$ or a locally Lipschitz future causal curve \emph{in $\cR$} joins them. We keep the sign $\preccurlyeq$ for this relation of the region itself, and $\preceq$ for the causal order of $M$; for a causally convex region the first is the restriction of the second. Causal theory for continuous metrics has pathologies (``causal bubbles''~\cite[Example~1.11]{CG12}); they do not affect the counting bounds, which use the relation only through two inclusions, checked on the sets where they are used: on a small cell the relation is contained in the order of a frozen metric with wider cones (lower bound), and on a convex chart block the order of a frozen metric with narrower cones is contained in it (upper bound).

\paragraph{Labels and ranks.} The set $\cM_D$ of monotone profiles and the entropy $\mathcal S_\rho$ are those of Section~\ref{sec:found}. Fix the $N$ points of a sprinkling $X_N$. A \emph{labeling} is a map $\lambda:X_N\to[0,1]$ that is non-decreasing along the causal order; the labelings form a polytope in $[0,1]^N$, and a \emph{uniform labeling} is a uniform point of it. Its labels are almost surely distinct, and sorting the points by their labels gives a uniform linear extension $L$ of $X_N$, that is, a uniform birth order. The \emph{label profile} is the function
\[
\tau_\lambda(z)=\max\{\lambda_y:\ y\in X_N,\ y\preccurlyeq z\}\quad(\max\emptyset=0),
\]
and the \emph{rank profile} $\tau_L$ is defined in the same way from the ranks of the points in $L$, divided by $N$. Both are monotone profiles. In Section~\ref{sec:support} they are written $T_\lambda$ and $T_L$. We write $e(X_N)$ for the number of linear extensions of $X_N$, and $c_D$ for the constant of~\cite{ArtA}, Theorem~4.1, which depends only on $D$.

\paragraph{How the count works.} Fix a smooth profile $\sigma$, and cut the region into small cells on which the metric, the density and $d\sigma$ are almost constant. In one cell, the labelings close to $\sigma$ are counted by a flat model with constant density; this gives the constant $c_D$ and the local value of the entropy. The sum over the cells is $N\mathcal S_\rho[\sigma]$, up to $o(N)$. The supremum over $\sigma$ gives the count, and the comparison of two profiles gives the large deviations.

\begin{theorem}[Variational principle on every compact section]\label{thm:secconc}
In setting (Slab$_\Sigma$), almost surely
\[
\ln e(X_N)=\ln N!-\tfrac1DN\ln N+N\big(c_D+\sup_{\cM_D}\mathcal S_\rho\big)+o(N),
\]
the supremum is finite and attained at exactly one $\tau^*$, and for every $\kappa>0$ there is $\theta>0$ with $P(\|\tau_\lambda-\tau^*\|_{L^1}\ge\kappa\mid X_N)\le e^{-\theta N}$ for $N$ large. The same holds for the rank profile $\tau_L$.
\end{theorem}

The next corollary collects the consequences for the fronts, for their contact with the faces, for the ranks at the sampled points and for the smoothed leaves.

\begin{corollary}[Fronts, ranks and leaves]\label{cor:secfronts}
In setting (Slab$_\Sigma$), with uniform norms, Lipschitz constants and balls taken for $d_h$ on $\Sigma$: the fronts converge uniformly in the level; for each fixed level in $(0,1)$ the contact of the leaf with the faces has measure zero, and the Dirichlet values hold almost everywhere; on a compact subset of the interior, the ranks deviate from $\tau^*$ by at most its largest jump there, up to any $\varepsilon>0$, so that they converge uniformly where $\tau^*$ is continuous; and for scales $\varepsilon_N\to0$ with $N\varepsilon_N^D/\ln N\to\infty$, the smoothed leaves of a sprinkling converge in Hausdorff distance to the leaves of $\tau^*$, uniformly on $[\varepsilon',1-\varepsilon']$, with quenched exponential bounds. More precisely, the following results of~\cite{ArtA} hold in this setting: Corollary~5.4 (fronts), Proposition~5.11 (contact with the faces), Corollary~5.12 (Dirichlet values), Theorem~7.1 (uniform ranks), Corollary~7.2 (structure of the jumps), Lemma~7.3 (uniform modulus), Theorem~7.4 and Corollary~7.5 (convergence of the smoothed leaves).
\end{corollary}

\begin{theorem}[Large deviations]\label{thm:secLDP}
In setting (Slab$_\Sigma$), almost surely the conditional law of $\tau_\lambda$ given $X_N$ satisfies, in $(\cM_D,L^1)$, a large deviation principle with speed $N$ and good rate function $I(\sigma)=\sup\mathcal S_\rho-\mathcal S_\rho[\sigma]$, which vanishes only at $\tau^*$. The rank profile $\tau_L$ satisfies one with rate $I$ on $\{U:U_\#\mu=\mathrm{Leb}_{[0,1]}\}$ and $+\infty$ elsewhere.
\end{theorem}

\begin{corollary}[Uniform concentration up to the boundary]\label{cor:secunif}
In setting (Slab$_\Sigma$), if $\tau^*$ has a continuous representative on $\bar\cR$ with values $0$ on $\Sigma_0$ and $1$ on $\Sigma_1$ (for instance in every classical case of this paper), then for every $a>0$ there is $\theta>0$ with $P(\sup_{\bar\cR}|\tau_\lambda-\tau^*|>a\mid X_N)\le e^{-\theta N}$ almost surely for $N$ large, and likewise for $\tau_L$.
\end{corollary}

For $D=2$ the section is a circle, a torus, so Theorem~\ref{thm:secconc} goes beyond~\cite{ArtA} for $D\ge3$: spherical sections (closed FRW universes, de Sitter space in global slicing, the Einstein static universe), $S^1\times S^2$, lens spaces, hyperbolic manifolds. Corollary~5.4 of~\cite{ArtA} is about fronts, whose convergence is uniform up to the faces with no regularity of $\tau^*$; Corollary~\ref{cor:secunif} controls the label and rank profiles themselves, uniformly up to the faces, when $\tau^*$ is continuous.

\paragraph{Setting (Conv$_S$).} $U=(a,b)\times S$ with $S$ a smooth $(D-1)$-manifold without boundary, compact or not, with a Riemannian metric $h$; $g$ is continuous on $U$, with $\partial_t$ and $dt$ future timelike and a cone bound $\{|v_x|_h\le c_gv_t\}$ on every compact. $\cR\subset U$ is a non-empty open set with compact closure, causally convex in $U$ (curves in $U$ between points of $\cR$ stay in $\cR$), and $\rho$ satisfies $(H_\rho)$ on $\bar\cR$. Every non-empty, open, relatively compact and causally convex region of a smooth globally hyperbolic spacetime is of this form, by the splitting of Bernal and S\'anchez~\cite[Theorem~1.1]{BeSa05}: curved causal diamonds, lenses, regions with partly null boundary, and long diamonds of $\mathbb R\times S^1$. A time function cannot be dropped: the metric $(dt+B(t)\,d\theta)^2-d\theta^2$ with $B=2$ on $|t|<\frac12$ has closed timelike curves inside a causally convex region.

\begin{theorem}[Compact causally convex regions]\label{thm:regions}
In setting (Conv$_S$), the conclusions of~\cite[Theorem~4.19(a)--(c)]{ArtA} hold: the entropy count with $\sup_{\cM_\cR}\mathcal S_\rho$ finite and attained, a unique maximizer $\tau^*_\cR$, exponential concentration of $\tau_\lambda$ on it, and the large deviation principle of Theorem~\ref{thm:secLDP}, for labels and for ranks.
\end{theorem}

For the flat region (Convex) of~\cite{ArtA}, the rank version is Theorem~6.8 there; Theorem~\ref{thm:regions} gives ranks in curved regions. It goes beyond~\cite{ArtA} for $D\ge3$ for metrics that are not conformally flat, and in every dimension for continuous metrics and for regions with no global conformal map onto a causally convex region of Minkowski space, such as the long diamonds of the flat cylinder, which~\cite{ArtA} excludes after Theorem~4.19. The consequences for Al-Jiddah's conjecture are drawn in Section~\ref{sec:AJC}, and the leaves on these regions in \S\ref{sec:secleaves}.

\subsection{Uses of the torus in the companion paper}\label{sec:sectorus}

The rest of the section contains the proofs. The next three subsections, with the uniqueness recalled at the beginning of the fourth, prove Theorem~\ref{thm:secconc}. The fourth proves Corollary~\ref{cor:secfronts}, Theorem~\ref{thm:secLDP} and Corollary~\ref{cor:secunif}, and the last one treats causally convex regions.

In the proofs of~\cite{ArtA} used here (\S\S3--7 there), global coordinates enter only at the places listed in Table~\ref{tab:torus}. Everything else is local: the Minkowski lemmas of \S3 and Lemma~4.3 are used inside one cell, Lemmas~4.10--4.12 inside one block, Remark~2.1 near the faces, Lemmas~5.1--5.2, Corollary~5.12, Theorem~7.1 and Corollary~7.2 along $\partial_t$ or in charts.

\begin{table}[t]\centering\small\setlength{\belowcaptionskip}{6pt}
\caption{Where the proofs of~\cite{ArtA} use the global coordinates of the torus $\mathbb T$, and what replaces them on a compact section $\Sigma$. Here $h$ is the Riemannian metric fixed on $\Sigma$, with volume $\mathrm{vol}_h$ and distance $d_h$. The first line also covers Lemma~6.1 of~\cite{ArtA}, and the small cubes in the proof of its Theorem~6.7(iv) are taken in chart pieces; its calibration~5.9 is replaced by Proposition~\ref{prop:Cal}.}\label{tab:torus}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{4.5cm}>{\raggedright\arraybackslash}p{4.9cm}@{}}
\toprule
Place in~\cite{ArtA} & Use of the torus & Replacement\\
\midrule
Thm 4.4, Steps 2--3 & global coordinates $x_j$ & chart partition (Lemma~\ref{lem:secchart})\\\addlinespace[2pt]
Lemma 4.6, Step 4 & periodic convolution & monotone mollification (Lemma~\ref{lem:secmoll})\\\addlinespace[2pt]
Lemma 4.8, Thm 4.13 & dyadic grid in $(t,x)$ & blocks in chart pieces, seam blocks\\\addlinespace[2pt]
before Lemma 4.8 & global continuous frame & piecewise frame\\\addlinespace[2pt]
Lemma 4.8(a), Prop.\ 4.9, Cor.\ 5.4, Lemma 7.3 & measure, distance of $\mathbb T$ & $\mathrm{vol}_h$, $d_h$\\\addlinespace[2pt]
Prop.\ 5.11, Step 2 & $|x-x_0|$ on the whole layer & $d_h(x,x_0)$\\\addlinespace[2pt]
Lemma 4.8(d), \S4.6 & one frozen comparison metric & one per chart piece\\\addlinespace[2pt]
Thm 6.7, open sets & trigonometric polynomials & polynomials on an embedding $\Sigma\hookrightarrow\mathbb R^m$\\\addlinespace[2pt]
Lemma 6.6 & boxes of side $<L/2$ & boxes in chart pieces\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Partition into charts}

\begin{lemma}[Chart partition]\label{lem:secchart}
There are finitely many normal charts $\phi_i$ of $\Sigma$, closed sets $Q_i$ in their domains, and $s_*>0$ such that: (a) $\Sigma=\bigcup_iQ_i$ with disjoint interiors and $\partial Q_i\subset\Gamma$, a finite union of smooth compact hypersurfaces; (b) chart segments between points of the $s_*$-neighborhood of $Q_i$ stay in the chart domain, where $\phi_i$ is bi-Lipschitz with uniform constants; (c) $\mathrm{vol}_h(N_s(\Gamma))\le C_\Gamma s$ for $s\le s_*$; (d) if $z'\preccurlyeq z$ are joined by a future causal curve $\gamma$ with $t(z)-t(z')<w$, $c_gw<s\le s_*$, $x(z')\in Q_i$ and $d_h(x(z'),\Gamma)\ge s$, then $x(\gamma)$ stays in the interior of $Q_i$, within distance $c_gw$ of $x(z')$.
\end{lemma}

\begin{proof}
Cover $\Sigma$ by finitely many geodesic balls $B_j$ whose doubles are below the injectivity and convexity radii, and put $Q_i=\overline{B_i\setminus\bigcup_{j<i}\bar B_j}$; this gives (a) and (b). (c) is the tube bound for compact smooth hypersurfaces. For (d), parametrize $\gamma$ by $t$; then $x(\gamma)$ is $c_g$-Lipschitz, so its length is less than $c_gw<s$ and it cannot reach $\Gamma$.
\end{proof}

In each chart we rescale the spatial coordinates so that the standard cone $\{|v_x|\le v_t\}$ lies inside the cones of $g$, and we use the grids and constants of~\cite{ArtA} in these coordinates; the chart Jacobians are bounded above and below. The pieces $C_i=\cR\cap(\mathbb R\times Q_i)$ cover $\cR$ with null overlaps.

The seams affect the two counting bounds differently. For the lower bound we delete a thin strip around them, so that the points of one slice that lie over different chart pieces become incomparable. For the upper bound we keep the blocks that meet the seams, and use only that their total mass is small.

\emph{Lower bound (Theorem~4.4 of~\cite{ArtA}).} With the slice thickness $h_N=1/\lceil(\ln N)^5\rceil$ of~\cite{ArtA}, remove in every slice the points within $d_h$-distance $s_0=2c_gh_N/c_\sigma$ of $\Gamma$. Here $\sigma$ is the smooth profile whose levels bound the slices and $c_\sigma>0$ is such that $d\sigma(v)\ge c_\sigma v_t$ for future causal $v$, so that a causal curve inside a slice has duration at most $h_N/c_\sigma$. By Lemma~\ref{lem:secchart}(c) these regions have total mass $O(h_N)$, and removing their points costs $O(Nh_N\ln N)=O(N(\ln N)^{-4})=o(N)$, as in the paragraph ``Removing points'' of~\cite{ArtA}. By Lemma~\ref{lem:secchart}(d) no relation joins two remaining points of one slice lying over different pieces, so the order polytope of the slice is a product over the pieces. Inside each piece, the cells of~\cite{ArtA} are cut by the functions $K\sigma-\phi_i^j$ ($\sigma$ is written $\tau$ there), which are monotone along the causal curves of the chart domain once $Kc_\sigma$ exceeds the supremum of $d\phi_i^j(v)/v_t$ over future causal $v$; the rest of the proof is unchanged, cell by cell.

\emph{Upper bound (Lemma~4.8 and Theorem~4.13 of~\cite{ArtA}).} Blocks are chart cubes meeting a piece $C_i$. A block is interior if three times its cube lies inside $C_i$ and $\cR^\circ$; the other blocks (seam and boundary blocks) are put into type (X) of~\cite{ArtA} with $r_Q=1$ and bounded by Lemma~4.11 there, applied to the part of the cube in $C_i\cap\cR$ with the order of a constant cone contained in the cones of $g$. There are $O(\delta^{1-D})$ such blocks per chart, of total mass $O(\delta)$, so they cost $O(N\delta\ln(1/\delta))$, absorbed in the choice of $\delta$ in~\cite{ArtA}. The window of every block is controlled by the \emph{global} distance $\|\tau_\lambda-\sigma\|_1<\gamma$, so no comparison between a local and a global profile is needed and the bound is uniform over the labelings in the ball. The global bound $|D\sigma|_a(\cR^\circ)\le C_a\mathrm{vol}_h(\Sigma)$, for an auxiliary Riemannian metric $a=dt^2+h$, gives compactness in $L^1$ with no derivative of $g$. The frame field $E(z)$ of~\cite{ArtA} is replaced by a Gram--Schmidt frame on each piece; it is used only pointwise, inside blocks, and in the monotone convergence of the truncated entropies.

\subsection{Monotone mollification}

The approximation Lemma~4.6 of~\cite{ArtA} convolves a monotone function with a periodic kernel. A partition of unity does not work, because $d(\sum_i\chi_iU^i_\delta)$ contains $\sum_i(U^i_\delta-U)\,d\chi_i$, which is large where $U$ jumps. We mollify through an embedding instead.

\begin{lemma}[Monotone mollification]\label{lem:secmoll}
Let $V$ be an open subset of a smooth $D$-manifold with continuous Lorentzian metrics $g,g'$, compatibly time-oriented, $dt$ future timelike for $g'$ for a smooth function $t$, and strictly wider cones: $\mathcal C^+_g(z)\setminus\{0\}\subset\operatorname{int}\mathcal C^+_{g'}(z)$. Let $R''\Subset V$ be compact and $u:V\to[0,1]$ non-decreasing along the future causal curves of $g'$. Then there are smooth $u_\delta$ on $R''$, $0<\delta\le\delta_0$, with (i) $du_\delta(z)$ in the closed dual cone of $g(z)$ for every $z$; (ii) $u_\delta\to u$ almost everywhere and in $L^1(R'')$; (iii) $du_\delta\to\nabla u$ almost everywhere, $\nabla u$ the density of the absolutely continuous part of $Du$.
\end{lemma}

\begin{proof}
Embed $V$ in $\mathbb R^m$, let $\pi$ be the nearest-point retraction of a tubular neighborhood, and put $u_\delta(z)=\int u(\pi(z-\delta y))\varphi(y)\,dy$ for a smooth probability density $\varphi$ supported in the unit ball. (i) By compactness and the strict inclusion of cones, there is $\delta_0$ such that $d\pi_w v$ is future timelike for $g'$ at $\pi(w)$ whenever $v$ is a unit future causal vector of $g$ at $z\in R''$ and $|w-z|\le2\delta_0$. So every curve $s\mapsto\pi(z-\delta y+sv)$ is $g'$-causal, $u$ increases along it, and integrating in $y$ gives $du_\delta(z)(v)\ge0$. (ii) In a local trivialization of the tubular neighborhood, $u_\delta(z)=\int u\,d\mu_{z,\delta}$ with $\mu_{z,\delta}$ a probability measure supported in $B_V(z,C\delta)$ with density at most $C\delta^{-D}$; so $u_\delta(z)\to u(z)$ at every Lebesgue point. (iii) The function $u\circ\pi$ is $BV$ near $R''$, its absolutely continuous part at $w$ is $\nabla u(\pi(w))\circ d\pi_w$, and its singular part satisfies $|D^s(u\circ\pi)|(B(z,\delta))\le C\delta^{m-D}|D^su|(B_V(z,C\delta))$. At a Lebesgue point of $\nabla u$ where $|D^su|(B_V(z,r))=o(r^D)$, which is almost every point~\cite[Thm.~2.22]{AFP00}, the singular contribution to $du_\delta(z)$ is $o(1)$ and the absolutely continuous one tends to $\nabla u(z)$.
\end{proof}

The strict inclusion of cones matters: with only the weak inclusion and no time function, the metrics $g=dr^2+2\,dr\,d\theta+2r^2d\theta^2$ and $g'$ with $2r^2$ replaced by $2(1+j^{-1})r^2$ on $(-a,a)\times S^1$, $a<\frac12$, admit the $g'$-monotone function $\mathbf 1_{\{r>0\}}$, while every smooth function with differential in the dual cones of $g$ is constant, because for $r\ne0$ the circles $r=\mathrm{const}$ are closed timelike curves of $g$ and $dr$ is not causal there: such a function is constant on each circle, its $r$-derivative vanishes for $r\ne0$, and it is continuous at $r=0$. In the proof of Lemma~4.6 of~\cite{ArtA} the lemma is applied with $g'=g+j^{-1}dt^2$, to the supremum extension constructed there, which is monotone for the wider cones. For the existence of smooth time functions, see~\cite[Theorem~1.2]{BeSa05} and Fathi and Siconolfi~\cite{FaSi12}; for approximation results, see Chru\'sciel, Grant and Minguzzi~\cite[Theorem~4.8]{CGM16} and~\cite[Lemma~3.11]{GRZ26}. Lemma~\ref{lem:secmoll} allows $BV$ functions with jumps.

\subsection{Fronts and large deviations}

\emph{Uniqueness} is Lemma~\ref{lem:relabel}, which allows continuous metrics and uses no global coordinates. Its hypotheses hold: monotone profiles are $BV$ with $|D\sigma|_a\le C_aD_t\sigma$, so their total variation is bounded, and the supremum is finite. The lemma also gives $\tau^*_\#\mu=\mathrm{Leb}_{[0,1]}$.

\emph{Fronts and leaves.} The fronts $G_u$ are Lipschitz for $d_h$: the inequality of~\cite{ArtA}, Proposition~4.9, holds in each chart for nearby points, and a local Lipschitz bound is global on the compact length space $\Sigma$. Then $\|G\|_\infty\le C\|G\|_{L^1(\Sigma)}^{1/D}$ for a difference of fronts, with the same exponent as in~\cite{ArtA}. In Proposition~5.11 of~\cite{ArtA}, the competitor uses $\psi=(|x-x_0|-r)_+$ on a whole layer; we use $\psi=(d_h(x,x_0)-r)_+$, which is $1$-Lipschitz, so $T+K\psi$ is still uniformly increasing along causal curves for $K=c_1/(2c_g)$, and the local steps run in a normal chart at $x_0$. The kernel of Theorem~7.4 of~\cite{ArtA} uses a Riemannian metric on a compact neighborhood of $\bar\cR$, equivalent to $dt^2+h$.

\emph{Large deviations.} The proof of Theorem~6.7 of~\cite{ArtA} uses the bounds above and, for open sets, a countable family of smooth profiles dense in $C^1$. Instead of trigonometric polynomials we take polynomials with rational coefficients in $t$ and the coordinates of an embedding $\Sigma\hookrightarrow\mathbb R^m$; multivariate Bernstein approximation of a compactly supported extension gives density in $C^1$. For ranks, the uniform labeling is a uniform linear extension together with an independent vector of order statistics; a Glivenko--Cantelli theorem for past sets (\cite{ArtA}, Lemma~6.6, with boxes in chart pieces) shows that rank profiles have limit points in $\{U_\#\mu=\mathrm{Leb}\}$, and a label ball around $\sigma$ with $\sigma_\#\mu=\mathrm{Leb}$ forces ranks into any neighborhood of $\sigma$. This gives the lower bound for rank profiles near a profile with uniform law. For the upper bound, let $F$ be closed, and intersect $\{\tau_L\in F\}$ with the event that every order statistic is within $\varepsilon$ of its normalized index. This event is independent of $L$ and its probability tends to one, and on it $\|\tau_\lambda-\tau_L\|_\infty\le\varepsilon$. The label upper bound for closed neighborhoods, with the restriction on the limit points of rank profiles, gives the rank upper bound when $\varepsilon\downarrow0$. This proves Theorem~\ref{thm:secLDP}. \emph{Measurability.} The graph of $\preccurlyeq$ is relatively closed in $\cR\times\cR$: parametrize causal curves by $t$; a limit of them is causal, because the cones vary continuously, and it stays in the region. So the indicators $\one_{\{x_i\preccurlyeq x_j\}}$, the profiles $\tau_\lambda$ and $\tau_L$ (maxima of finitely many labels or ranks) and their distances in $L^1$ are Borel functions of the points and the labels.

\begin{proof}[Proof of Corollary~\ref{cor:secunif}]
Let $U$ be monotone with values in $[0,1]$ and $U(z)>\tau^*(z)+a$ at some $z\in\bar\cR$. Let $\omega$ be a modulus of continuity of $\tau^*$ on $\bar\cR$ and $r$ small with $\omega(Cr)\le a/2$. In a rescaled chart, the truncated standard cone $\{z+v:|v_x|\le v_t\le r\}$ lies in $\bar\cR$: it cannot leave through the past face, and it cannot reach the future face, where $\tau^*=1$, since $\tau^*\le\tau^*(z)+a/2<1$ on it. On this cone $U\ge U(z)>\tau^*+a/2$, so $\|U-\tau^*\|_{L^1(\mu)}\ge c\,a\,r^D$. The case $U<\tau^*-a$ uses the past cone. Thus a uniform deviation $a$ forces an $L^1$ deviation $c(a)>0$, and Theorem~\ref{thm:secconc} concludes. For ranks, $\|\tau_\lambda-\tau_L\|_\infty\le a/2$ outside probability $2e^{-Na^2/2}$.
\end{proof}

\subsection{Causally convex regions}

The proof of Theorem~4.19 of~\cite{ArtA} uses the boundary of a Minkowski region only through its structure Lemma~2.2; null boundaries, edges and gradients near the light cone are handled by the uniformity in rapidity of Theorem~4.13 there. The curved version of Lemma~2.2 is local.

\begin{lemma}[Structure of causally convex regions]\label{lem:secstruct}
In setting (Conv$_S$), let $O$ be the projection of $\cR$ to $S$. (a) Each vertical line over $x\in O$ meets $\cR$ in an open interval $(H(x),G(x))$. (b) In every rescaled chart over a convex coordinate ball $B_i$ meeting $O$,
\[
\begin{gathered}
\cR\cap\pi^{-1}(B_i)=\{\hat H_i<t<\hat G_i\},\\
\hat G_i(x)=\sup_{y\in\cR,\,x_y\in B_i}(t_y-|x-x_y|),\qquad
\hat H_i(x)=\inf_{y\in\cR,\,x_y\in B_i}(t_y+|x-x_y|),
\end{gathered}
\]
with $\hat G_i,\hat H_i$ $1$-Lipschitz; so $G,H$ are locally Lipschitz, extend continuously to $\bar O$ with $G=H$ on $\partial O$, and $\partial\cR$ is covered by finitely many Lipschitz graphs. (c) $\mathrm{vol}_a(N_r(\partial\cR))\le C r$ for small $r$, where $a=dt^2+h$. (d) The intrinsic order of $\cR$ is the restriction of the order of $U$.
\end{lemma}

\begin{proof}
(a) Vertical segments are timelike, so causal convexity puts the segment between two points of a vertical line in $\cR$. (b) If $\hat H_i(x)<t<\hat G_i(x)$, there are $y',y\in\cR$ over $B_i$ with $t\ge t_{y'}+|x-x_{y'}|$ and $t\le t_y-|x-x_y|$; the chart segments from $y'$ to $(t,x)$ and from $(t,x)$ to $y$ have directions in the standard cone, which lies in the cones of $g$, and stay in the convex chart set, so $y'\preccurlyeq(t,x)\preccurlyeq y$ and causal convexity gives $(t,x)\in\cR$; the other inclusion is clear. Suprema and infima of $1$-Lipschitz functions are $1$-Lipschitz. (c) A point near $\partial\cR$ lies within $Cr$ of the graph of some $\hat G_i$ or $\hat H_i$ over a slightly smaller ball, and these bands have measure $O(r)$. (d) is causal convexity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:regions}]
We follow the proof of Theorem~4.19 of~\cite{ArtA} with the devices above. \emph{Profiles.} The function $T_0=(t-t_{\min})/(t_{\max}-t_{\min})$ has finite entropy; the bound $|D\sigma|_a\le C_aD_t\sigma$ and Lemma~\ref{lem:secstruct}(a) give $|D\sigma|_a(\cR)\le C_a\mathrm{vol}_h(O)$ and compactness. For upper semicontinuity we use the frame-free integrand $G_\vartheta(z,p)=-\ln(\sqrt{q_{g(z)}(p)}+\vartheta)+p(\partial_t)+C\ge0$ on future causal covectors, $+\infty$ elsewhere, and Reshetnyak's theorem~\cite[Thm.~2.38]{AFP00} for the pair $(dz,D\sigma_n)$ in charts with the perspective integrand $w(z)\,s\,G_\vartheta(z,p/s)$ (here $d(\rho\,\mathrm{vol}_g)=w\,dz$). This integrand is convex, $1$-homogeneous and jointly lower semicontinuous, though not continuous in $z$. On a thin boundary layer no pointwise bound on $q$ is available, but Jensen and the $BV$ bound control the positive part by $C|L|\ln(1+C'/|L|)$, uniformly in $n$. \emph{Approximation.} We follow the proof of Lemma~4.6 of~\cite{ArtA}. Extend $\tau$ by $\hat\tau(z)=\sup\{\tau(w):w\in\cR,\ w\preccurlyeq z\}$, which equals $\tau$ on $\cR$ by causal convexity, and put $f=(1-\varepsilon)\hat\tau+\varepsilon T_0$. By Whitney's theorem~\cite{Whi51}, $f$ agrees with a $C^1$ function on a compact set $K\subset\cR$ of almost full measure. Let $\preccurlyeq_j$ be the causal relation of $g_j=g+j^{-1}dt^2$, with curves in a fixed product compact $R'\subset U$ containing $\bar\cR$ in its interior, so that limits of such curves stay in $U$. For $j$ large, $f$ is non-decreasing on $K$ for $\preccurlyeq_j$. The function $U_j(z)=\sup\{f(w):w\in K,\ w\preccurlyeq_jz\}$ is then non-decreasing for $\preccurlyeq_j$ and equal to $f$ on $K$. Lemma~\ref{lem:secmoll} applies to $u=U_j$ with $g'=g_j$, and Fatou's lemma recovers the entropy as in~\cite{ArtA}. \emph{Bounds.} The lower bound removes, besides the seams, the cells near $\partial\cR$ (mass $O(\ell)$ by Lemma~\ref{lem:secstruct}(c)); the upper bound treats blocks near $\partial\cR$ as seam blocks, the sub-order of the standard cone being contained in the order of $g$ by causal convexity. Uniqueness is as above, and the large deviations as in Theorem~\ref{thm:secLDP}, with boxes covering all but mass $\varepsilon$ in the Glivenko--Cantelli step.
\end{proof}

\paragraph{Uniform ranks.} Theorem~7.1 of~\cite{ArtA} controls the ranks on interior compacts of a toric slab, up to the largest jump of $\tau^*$; its argument gives the version for regions, which we prove here in setting (Conv$_S$). Near faces of zero trace see Proposition~\ref{prop:facelabels}.

\begin{theorem}[Uniform ranks in curved regions]\label{thm:ranksR} In setting (Conv\(_S\)), let \(\tau^*=\tau^*_\cR\) be the maximizer of Theorem~\ref{thm:regions}, fix an everywhere non-decreasing representative, and let \(j(z)=\tau^+(z)-\tau^-(z)\), \(\tau^\pm(z)=\lim_{s\downarrow0}\tau^*(z\pm s\partial_t)\). For every compact \(K\subset\cR\) and \(\varepsilon>0\) there is \(\theta>0\) such that, almost surely, for \(N\) large, \[
\mathbb P\Big[\max_{x\in X_N\cap K}\Big|\frac{\mathrm{rank}_L(x)}N-\tau^*(x)\Big|>\max_Kj+\varepsilon\ \Big|\ X_N\Big]\le e^{-\theta N},
\] and likewise for the labels \(\lambda_x\). If \(\tau^*\) is continuous at every point of \(K\), the ranks converge to \(\tau^*\) uniformly on \(K\), in conditional probability at exponential rate.
\end{theorem}

\begin{proof} We follow the proof of Theorem 7.1 of~\cite{ArtA} and check each ingredient in (Conv\(_S\)). Recall that \(\cR\) is open, so \(K\subset\cR\) compact is at positive distance from \(\partial\cR\), and that \(\partial_t\) is future timelike in \(U\supset\bar\cR\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{Representatives and jumps.} Elements of \(\cM_\cR\) have everywhere non-decreasing representatives (by definition, as in~\cite{ArtA}, \S2). Vertical segments \(s\mapsto z+s\partial_t\) are future timelike, so the limits \(\tau^\pm\) exist and \(\tau^-\le\tau^*\le\tau^+\). Two such representatives agreeing a.e. have the same \(\tau^\pm\) at every point: \(\tau^+(z)=\lim_{s\downarrow0}\operatorname{ess\,inf}_{B(z+s\partial_t,\,r_s)}\tau^*\) for small balls \(B(z+s\partial_t,r_s)\subset I^+(z+\frac s2\partial_t)\cap I^-(z+2s\partial_t)\) (so that the essential infimum lies between \(\tau^*(z+\frac s2\partial_t)\) and \(\tau^*(z+2s\partial_t)\)), and symmetrically.
\item
  \emph{A uniform open relation.} We need small diamonds on both sides of every point of \(K\): their volume will turn an \(L^1\) error into a bound at a sampled point. To make the bound uniform we use an open relation contained in the causal order; its openness also compares the vertical oscillation at moving points with the jump at a limit point. Cover \(K\) by finitely many coordinate balls \(B_1,\dots,B_m\), each convex in its chart, with \(\bar B_i\subset\cR\) compact, and such that the concentric balls \(\frac12B_i\) still cover \(K\); let \(r_0>0\) be a Lebesgue number, so that each point of \(K\) has its chart \(r_0\)-ball inside some \(B_i\). By continuity of \(g\) and compactness there is \(c_->0\) such that in each \(B_i\) the chart cone \(\{|v_x|<c_-v_t\}\) consists of future timelike vectors of \(g\). Write \(y\lhd z\) if \(y,z\) lie in one \(B_i\) and \(|x_z-x_y|<c_-(t_z-t_y)\); the chart segment from \(y\) to \(z\) then stays in the convex ball \(B_i\subset\cR\); then \(y\lhd z\) implies that the chart segment is a future timelike curve in \(\cR\), so \(y\preccurlyeq z\) for the order of (Conv\(_S\)). The relation \(\lhd\) is open.
\item
  \emph{Modulus.} Let \(\omega_K(s)=\sup_{x\in K}[\tau^*(x+s\partial_t)-\tau^*(x-s\partial_t)]\). Then \(\omega_K(s)\downarrow\max_Kj\) as \(s\downarrow0\): \(\omega_K\) is non-decreasing in \(s\); if \(x_n\to x\) in \(K\), \(s_n\to0\), then for every sufficiently small \(t>0\), eventually \(x_n+s_n\partial_t\lhd x+t\partial_t\) and \(x-t\partial_t\lhd x_n-s_n\partial_t\) (openness of \(\lhd\)), so \(\limsup_n[\tau^*(x_n+s_n\partial_t)-\tau^*(x_n-s_n\partial_t)]\le\tau^*(x+t\partial_t)-\tau^*(x-t\partial_t)\to j(x)\). The same argument shows that \(j\) is upper semicontinuous, so \(\max_Kj\) is attained.
\item
  \emph{Narrow diamonds.} For \(x\in K\) and \(s<r_0/2\) let \(B^+(x)=\{z:x\lhd z\lhd x+s\partial_t\}\) and \(B^-(x)=\{z:x-s\partial_t\lhd z\lhd x\}\). They lie in \(\cR\), and \(\mathrm{vol}_g(B^\pm(x))\ge v(s)\ge c\,s^D\) with \(c>0\) uniform on \(K\) (bounded chart Jacobians). With \(\tau_\lambda(z)=\max\{\lambda_y:y\in X_N,\ y\preccurlyeq z\}\) (\cite{ArtA}, \S2.1): if \(z\in B^+(x)\) then \(x\preccurlyeq z\), so \(\tau_\lambda(z)\ge\lambda_x\); if \(z\in B^-(x)\) then every \(y\in X_N\) with \(y\preccurlyeq z\) satisfies \(y\preccurlyeq x\), hence \(\lambda_y\le\lambda_x\) (labels increase along a linear extension), so \(\tau_\lambda(z)\le\lambda_x\). Moreover \(z\preccurlyeq x+s\partial_t\) on \(B^+(x)\) and \(x-s\partial_t\preccurlyeq z\) on \(B^-(x)\) (step 2), so \(\tau^*(z)\le\tau^*(x+s\partial_t)\) on \(B^+(x)\) and \(\tau^*(z)\ge\tau^*(x-s\partial_t)\) on \(B^-(x)\). Writing \(\lambda_x\le\tau_\lambda(z)\le\tau^*(x+s\partial_t)+|\tau_\lambda-\tau^*|(z)\) for \(z\in B^+(x)\), \(\lambda_x\ge\tau_\lambda(z)\ge\tau^*(x-s\partial_t)-|\tau_\lambda-\tau^*|(z)\) for \(z\in B^-(x)\), and averaging in \(z\) over \(B^\pm(x)\) for \(\mathrm{vol}_g\), \[
  \tau^*(x-s\partial_t)-\frac{\|\tau_\lambda-\tau^*\|_{L^1(\mathrm{vol}_g)}}{v(s)}\le\lambda_x\le\tau^*(x+s\partial_t)+\frac{\|\tau_\lambda-\tau^*\|_{L^1(\mathrm{vol}_g)}}{v(s)} .
  \] Hence \(|\lambda_x-\tau^*(x)|\le\omega_K(s)+\|\tau_\lambda-\tau^*\|_1/v(s)\) for all \(x\in X_N\cap K\) (when \(X_N\cap K=\varnothing\) the maximum is \(0\) by convention, as in~\cite{ArtA}).
\item
  \emph{Concentration.} Choose \(s\) with \(\omega_K(s)\le\max_Kj+\varepsilon/4\). Theorem~\ref{thm:regions} gives exponential concentration of \(\tau_\lambda\) on \(\tau^*\) in \(L^1(\mu)\), hence in \(L^1(\mathrm{vol}_g)\) (\(\rho\) is bounded below on \(\bar\cR\) by \((H_\rho)\)), with \(\kappa=\varepsilon v(s)/4\). This gives the bound \(\max_Kj+\varepsilon/2\) for the labels. For ranks, Theorem~\ref{thm:regions} also gives the concentration of \(\tau_L\), and the same argument with \(\tau_L\) in place of \(\tau_\lambda\) applies verbatim (the two inclusions of step 4 hold for \(\tau_L\), which is also non-decreasing along \(\preccurlyeq\) and equals \(\mathrm{rank}_L(x)/N\) at \(x\)); alternatively, the Dvoretzky--Kiefer--Wolfowitz step of~\cite{ArtA} applies unchanged.\qedhere
\end{enumerate}
\end{proof}

\section{General densities and the size of jumps}\label{sec:support}
We extend the counting theorem to every density of finite entropy with compact support, which includes the rough densities of Part~II. We then combine it with Sections~\ref{sec:cuthr} and~\ref{sec:cuhol}, on a slab with two density bounds: the ranks converge uniformly where $\tau^*$ is continuous, and the largest jump of $\tau^*$ is a threshold: at a fixed level below it, conditionally on almost every sequence of points, the probability that some rank deviates by more than this level has exponential rate zero. Near a jump the ranks do not converge uniformly, even in probability (Theorem~\ref{thm:ranksNo}).

In setting (Supp) of \S\ref{sec:suppvar}, a probability measure with a density of finite entropy and compact support, ordered by the causal order of the ambient spacetime, has a unique entropic time, up to sets of measure zero (Theorem~\ref{thm:suppE}). Theorem~\ref{thm:suppC} shows that this time governs counting and large deviations of the sprinkled order, throughout (Supp); regularity of $\tau^*$ plays no role in this. The only input about the host spacetime is hypothesis (H$_\cR$) below, for continuous densities bounded above and below, and it follows from Section~\ref{sec:sections}. The large deviation statements are conditional on the sampled points. Section~\ref{sec:suppstop} shows that compactness, finite entropy and absolute continuity cannot be dropped, and that the ambient and intrinsic orders give different problems.

\subsection{Coupling of two samples}

\emph{Idea.} Let $f$ be a density of finite entropy, and choose a continuous positive density $h$ close to $f$. Couple a cloud $X$ of law $f$ with a cloud $Y$ of law $h$, so that they differ in about $\delta N$ points, $\delta=\frac12\|f-h\|_1$. A labeling of $X$ becomes a labeling of $Y$ if we remove the points that are not in $Y$ and insert the missing ones. The removal and the insertion each contribute a volume factor whose main part is $N^{-\delta N/D}$, and in the comparison these two factors cancel. What is left is at most $e^{\varepsilon N}$, with $\varepsilon\to0$ as $h\to f$. So the asymptotics known for $h$ pass to $f$.

\textbf{Host.} \(\cR=J^+(\Sigma_0)\cap J^-(\Sigma_1)\) is a region of setting (G) of Section~\ref{sec:found} (smooth metric, compact Cauchy surfaces), with the causal order of the ambient (G) spacetime restricted to \(\cR\) (\(\cR\) is causally convex). Fix a smooth embedding of a neighborhood of \(\cR\) in a Euclidean space, its chord distance \(d\), and the adapted function \(s=T\) of Lemma~\ref{lem:Tadapt}. Since \(dT\) is uniformly timelike on \(\cR\), \(dT(v)\ge c_1|v|_{h}\) for causal \(v\), and integration along a causal curve gives \(s(w)-s(z)\ge c\,d(z,w)\) for \(z\preceq w\) in \(\cR\). Also \(\mathrm{vol}(B_d(z,r)\cap\cR)\le C_\cR r^D\) for \(r\le5\) (finite atlas).

\textbf{Hypothesis (H\(_\cR\)).} For every density \(h\) continuous on \(\cR\) with \(\min h>0\), almost surely, the counting formula holds for i.i.d. samples of law \(h\), and the conditional law of the label profile satisfies the LDP in \((\cM_\cR,L^1)\) with speed \(N\) and rate \(S^*(h)-S_h\). (Counting alone: (H\(^0_\cR\)).) If \(\Sigma_0\cong\mathbb T^{D-1}\), \(\cR\) is a region of (Slab) of~\cite{ArtA} (Section~\ref{sec:found}, Lemma~\ref{lem:Tadapt}) and (H\(_\cR\)) is Theorems~4.1 and 6.7 of~\cite{ArtA}. On every (G) host with smooth metric it is Theorems~\ref{thm:secconc} and~\ref{thm:secLDP}.

For a probability density \(f\ge0\) on \(\cR\) with \(\int f|\ln f|<\infty\), \(\mu_f=f\,d\mathrm{vol}\), and a Borel set \(H\subset K_{\mu_f}\), \begin{gather*}
\mathcal F_X(H)=\frac1N\ln\mathrm{vol}\{\lambda\in O(X_N):[T_\lambda]_{\mu_f}\in H\}+\frac{\ln N}D,\\
T_\lambda(z)=\max_{x\in X_N,\ x\preceq z}\lambda_x\quad(\max\emptyset=0).
\end{gather*} For a fixed cloud, \(\lambda\mapsto T_\lambda\) is 1-Lipschitz from the sup norm to the sup norm, so the set in the definition is Borel.

There are two versions of the transfer. Counting alone uses only the comparison of the full labeling volumes. For large deviations we also follow restricted sets of profiles through the coupling.

\begin{theorem}[Transfer from continuous densities]\label{thm:suppT} Assume (H\(_\cR\)). Then for every such \(f\), almost surely, for every closed \(F\) and open \(G\) of \(K_{\mu_f}\), \[\limsup_N\mathcal F_X(F)\le c_D+\sup_FS_f,\qquad\liminf_N\mathcal F_X(G)\ge c_D+\sup_GS_f ;\] equivalently, counting with \(S^*(f)\) and the label LDP in \((K_{\mu_f},L^1(\mu_f))\) with good rate \(S^*(f)-S_f\), vanishing only at \(\tau^*_f\) (Theorem~\ref{thm:suppE}). If only (H\(^0_\cR\)) is assumed, the two bounds hold for \(F=G=K_{\mu_f}\), that is, counting with \(S^*(f)\).
\end{theorem}

\emph{From a smooth (Slab) of~\cite{ArtA} to a (G) host.} A region of (Slab) of~\cite{ArtA} with smooth \(g\) on a neighborhood \(U\) of \(\bar\cR\) is the interior part of a (G) host: choose smooth graphs \(\tilde F_0<F_0\), \(\tilde F_1>F_1\) that are \(C^1\)-close to \(F_0-\varepsilon\), \(F_1+\varepsilon\) (the faces of~\cite{ArtA} are only \(C^1\)), spacelike, with \(\{\tilde F_0\le t\le\tilde F_1\}\subset U\); with a space-time cut-off \(\chi\in C^\infty_c(U)\), \(0\le\chi\le1\), \(\chi=1\) near \(\{\tilde F_0\le t\le\tilde F_1\}\), interpolate the positive lapse, the positive spatial metric and the shift between those of \(g\) and those of a product metric on \(\mathbb R\times\mathbb T^{D-1}\). The lapse and spatial metric stay positive, so \(dt\) is timelike; its levels are compact, hence Cauchy (non-imprisonment in both time directions); every inextendible causal curve crosses each bounded graph \(\tilde F_i\) exactly once. The order on \(\cR\) is kept by causal convexity of \(\cR\) in \(\{\tilde F_0\le t\le\tilde F_1\}\) (same argument for the original \(C^1\) faces). For \(f>0\) a.e., \(L^1(\mu_f)\) and \(L^1(\mathrm{vol})\) induce the same topology on profiles with values in \([0,1]\) (convergence in measure for two equivalent finite measures), so Theorem~\ref{thm:suppT} then holds in the topology of Theorem~6.7 of~\cite{ArtA}.

\emph{Measurable densities.} If \(f>0\) a.e. on \(\cR\), then \(\operatorname{supp}\mu_f=\bar\cR\): apply Theorem~\ref{thm:suppT} on the thickened (G) region \(\cR'=J^+(\Sigma_0')\cap J^-(\Sigma_1')\), \(\Sigma_0'\subset I^-(\Sigma_0)\), \(\Sigma_1'\subset I^+(\Sigma_1)\) (toric if \(\cR\) is), whose order restricts on \(\cR\) to that of \(\cR\); \(\mu_f\) does not charge \(\partial\cR\). This removes continuity and the two-sided bounds from the hypotheses of~\cite[Theorem~4.1]{ArtA} (the counting, with the supremum over $\cM_D$; not its last assertion, that smooth time functions give the same supremum) and Theorem~6.7 of~\cite{ArtA} on toric slabs with a smooth metric (the continuous metrics of (Slab) are not covered here, since Theorem~\ref{thm:suppE} is proved for smooth \(g\)).

\paragraph{Coupling of two clouds.} We transport a set of labelings from one sample to the other: project onto the common points, then fill in the missing coordinates. Two things must be controlled, the volume lost in these operations and the distance between the resulting profiles. The volume is enough for counting; the distance tells which sets of profiles are compared in (C5).

Let \(h\) be a host density as in (H\(_\cR\)), \(a=(f-h)_+\), \(b=(h-f)_+\), \(\delta=\int a=\int b=\frac12\|f-h\|_1\in(0,\frac18)\). Couple index by index, independently across indices: with probability \(1-\delta\) draw one point from \(\min(f,h)/(1-\delta)\) and set \(X_i=Y_i\); otherwise draw \(X_i\sim a/\delta\), \(Y_i\sim b/\delta\) independently. The marginals are \(f\) and \(h\) (\(\min(f,h)+a=f\), \(\min(f,h)+b=h\)); accidental coincidences across indices have probability \(0\). Let \(P\) be the common points, \(A=X_N\setminus P\), \(B=Y_N\setminus P\), \(|A|=|B|=k\), \(k/N\to\delta\) a.s. Given a disagreement at index \(i\), \(X_i\sim a/\delta\), \(Y_i\sim b/\delta\), and the other pairs keep their law.

\textbf{Removal.} For Borel \(H\) let \(\Lambda_H=\{\lambda\in O(X_N):[T_\lambda]\in H\}\), a Borel set, and \(E\subset[0,1]^P\) its projection (analytic, hence measurable for the completed Lebesgue measure). Each fiber lies in a copy of \(O(A)\), so by Fubini \[\mathrm{vol}\,\Lambda_H\le|E|\,\mathrm{vol}\,O(A). \tag{C1}\]

\textbf{Insertion.} Let \(R_z\in\{1/N,\dots,1\}\) be the normalized rank of \(z\) in a fixed linear extension of \(Y_N\), \(d_z=\min(1,\min_{w\in Y_N\setminus z}d(z,w))\), \(\eta\in(0,\frac18)\), \(\gamma=\min(c,1)/4\). For \(u\in E\) let \(U\) be the profile of \(u\) on \(P\) and put, on \(Y_N\), \begin{gather*}
\lambda'_z=(1-3\eta)U(z)+\eta\big(s(z)+R_z+\tfrac12+\xi_z\big),\\
\xi_z=0\ (z\in P),\qquad|\xi_z|\le\gamma(d_z+N^{-1})\ (z\in B).
\end{gather*} Then \(\lambda'\in O(Y_N)\): \(|\xi_z|\le2\gamma\le\frac12\), so the parenthesis is in \([0,3]\) and \(\lambda'_z\in[0,1]\); if \(z\prec w\), \(U(z)\le U(w)\) and \(s(w)+R_w-s(z)-R_z\ge c\,d(z,w)+N^{-1}\ge2(|\xi_z|+|\xi_w|)\) because \(d_z,d_w\le d(z,w)\). The map \(u\mapsto\lambda'|_P\) is affine of slope \(1-3\eta\); over each value, the coordinates on \(B\) range over a product of intervals of lengths \(2\gamma\eta(d_z+N^{-1})\) (their centers depend continuously on \(u\), which does not affect fiber volumes). So the constructed set has volume \[|E|(1-3\eta)^{N-k}(2\gamma\eta)^k\prod_{z\in B}(d_z+N^{-1}). \tag{C2}\]

\textbf{Profiles.} For \(z\in X_N\), \(T_\lambda(z)=\lambda_z\); for \(z\in Y_N\), \(T_{\lambda'}(z)=\lambda'_z\); on \(P\), \(|\lambda_z-\lambda'_z|\le3\eta\). For isotone \(v,w\), \(|v-w|=\int_0^1|1_{v>t}-1_{w>t}|dt\), and the symmetric difference of two future sets is the difference of their union and intersection, two future sets. Let \(\Delta^f_N\) be the measurable majorant of \(\sup_Q|\mu_{f,N}(Q)-\mu_f(Q)|\) over past and future sets \(Q\) of \(\cR\) built in the proof of Lemma~6.6~\cite{ArtA} (countable infimum over finite families of unions of cells), which applies to any absolutely continuous law (``Only the absolute continuity of \(\mu\) is used'',~\cite{ArtA}, p.~71), the boxes being taken in finitely many charts of \(\cR^\circ\) with a constant inner cone (comparisons inside a box are realized by segments, so only the ambient order is used). Then \(\Delta^f_N\to0\) a.s. and \[\begin{aligned}
\|T_\lambda-T_{\lambda'}\|_{L^1(\mu_f)}&\le3\eta+k/N+2\Delta^f_N,\\
\|T_\lambda-T_{\lambda'}\|_{L^1(\mu_h)}&\le3\eta+k/N+2\Delta^h_N.
\end{aligned}\tag{C3}\] (Empirical \(L^1\) distance over \(X_N\): \(3\eta\) on \(P\), at most \(1\) on \(A\); then the error \(2\Delta^f_N\); same over \(Y_N\).)

\paragraph{The two centered costs.} In (C2) the interval for an inserted coordinate has length proportional to $d_z+N^{-1}$. Extracting $N^{-1/D}$ from each of these $k$ factors costs $\frac kD\ln N$ in the logarithm, and this is exactly what the volume of the removed coordinates in (C1) gives back. It remains to estimate the two remainders. For the insertion only the negative part of the logarithm of the rescaled length matters.

Let \(L_z=\ln^-\!\big(N^{1/D}(d_z+N^{-1})\big)\), \(p=1-\frac1D\). Almost surely,
\begin{gather*}\limsup_N\frac{\ln\mathrm{vol}\,O(A)+\frac kD\ln N}N\le C\delta\ln\frac e\delta+C\!\int a\ln^+f,\\
\limsup_N\frac1N\sum_{z\in B}L_z\le C\delta\ln\frac e\delta+C\!\int b\ln^+h, \tag{C4}\end{gather*} with \(C=C(\cR,D)\) independent of \(f,h\); and the same with \((f,a,X)\) and \((h,b,Y)\) exchanged.

\begin{lemma}[Width of a sparse sample]\label{lem:suppW} There are \(C,c>0\) depending on \(\cR\) such that for every \(\Lambda\ge1\) and every random set \(Z\subset\{X_1,\dots,X_N\}\) such that the pairs \((X_i,\mathbf 1_{\{X_i\in Z\}})\), \(i\le N\), are independent and identically distributed, and the law of \(X_i\) on the event of retention has a sub-probability density \(\phi\le\Lambda\) on \(\cR\), \(\mathbb P\big(w(Z)>C(N\Lambda)^p\big)\le C\exp(-c(N\Lambda)^p)\).
\end{lemma}

The number of kept points in a set \(A\) is then binomial with parameters \(N\) and \(\int_A\phi\). An example is \(Z=X_N\cap S\), when the law restricted to \(S\) has density \(\le\Lambda\). Independence of the retention indicators alone would not be enough.

\begin{proof} Cover \(\cR\) by finitely many convex coordinate boxes \(Q_\ell\) of charts in which, after a fixed linear change of coordinates, the standard Minkowski cone lies in the cones of \(g\) (\(d\) comparable to the coordinate distance). An antichain of \(\preceq\) in \(Q_\ell\) is an antichain of the Minkowski order of the box, so it satisfies \(|t-t'|<|x-x'|\) and lies on the graph of a 1-Lipschitz function of \(x\). Put \(\ell_0=(N\Lambda)^{-1/D}\). The spatial grid of mesh \(\ell_0\) has \(m\le C\ell_0^{1-D}\) cells; discretizing the graph at height step \(\ell_0\) gives at most \(C\ell_0^{-1}C_1^m\) configurations (one initial height, then a bounded number of choices along a spanning tree of the grid), each a tube of volume \(\le Cm\ell_0^D\). The number of points of \(Z\) in a tube is binomial with mean \(\le CN\Lambda m\ell_0^D=Cm\); Chernoff, \(\mathbb P(\mathrm{Bin}\ge Km)\le(eC/K)^{Km}\), and a union bound give \(w(Z\cap Q_\ell)\le Km\) outside probability \(\le C\exp(-cm)\), for \(K\) large. Sum over the finitely many boxes; \(m\asymp(N\Lambda)^{p}\).
\end{proof}

\begin{proof}[Proof of (C4)]
\emph{Removal cost.} Split \(A\) into classes \(A_j\), \(j=\min(\lceil\ln^+f\rceil,J_N)\), \(J_N=\lceil\ln N\rceil\), \(k_j=|A_j|\). The points of \(X_N\) in \(\{f\le e^j\}\) have sub-density \(\le e^j\); by Lemma~\ref{lem:suppW} their width is \(\le C(Ne^j)^p\) outside probability \(\le C\exp(-c(Ne^j)^p)\), summable over \(N\ge2\), \(0\le j\le J_N\); for \(j=J_N\) the trivial bound \(N\le(Ne^{J_N})^p\) holds since \(D\ge2\). Dropping all relations between classes and covering each class by chains (\cite{ArtA} proof of Lemma 3.9: \(\ln\mathrm{vol}\,O(Q)\le|Q|(1+\ln(w(Q)/|Q|))\)), and using \(p+\frac1D=1\), \[\ln\mathrm{vol}\,O(A)+\tfrac kD\ln N\le\sum_jk_j\big(C+pj+\ln(N/k_j)\big)\le k\big(C'+\ln(N/k)\big)+C'\sum_jjk_j,\] by \(\sum_j\pi_j\ln(1/\pi_j)\le\sum_jj\pi_j-\ln(1-e^{-1})\) for \(\pi_j=k_j/k\) (relative entropy with respect to the geometric law \((1-e^{-1})e^{-j}\)). With \(Z_i=1_{\{X_i\ne Y_i\}}\lceil\ln^+f(X_i)\rceil\) (i.i.d., integrable), \(\sum_jjk_j=\sum_{i\le N}\min(Z_i,J_N)\), and for every fixed \(L\) and \(N\) large \(\frac1N\sum(Z_i\wedge L)\le\frac1N\sum_jjk_j\le\frac1N\sum Z_i\); the strong law gives \(\frac1N\sum_jjk_j\to\int a\lceil\ln^+f\rceil\le\int a(1+\ln^+f)\).

\emph{Insertion cost.} Let \(M_h(z)=\sup_{0<r\le1}\mu_h(B_d(z,r))/r^D\). Vitali's \(5r\)-lemma and \(\mathrm{vol}(B_d(z,5r))\le Cr^D\) give \(\mathrm{vol}\{M_h>u\}\le C/u\), hence \(\int_\cR\sqrt{1\vee M_h}\le|\cR|+C\) uniformly in \(h\). Given a disagreement at index \(i\) and \(Y_i=z\), the other \(N-1\) points of \(Y\) are i.i.d. \(\mu_h\); for \(t>0\), \(L_z>t\) forces \(d_z<e^{-t}N^{-1/D}\le1\), so \(\mathbb P(L_z>t\mid z)\le\min(1,M_h(z)e^{-Dt})\) and \(\mathbb E[L_z\mid z]\le\frac1D(1+\ln^+M_h(z))\). Hence \(\frac1N\mathbb E\sum_BL_z\le\frac1D\int b(1+\ln^+M_h)\), and with \(G=\sqrt{1\vee M_h}\), by Jensen under \(b/\delta\), \[\int b\ln^+M_h=2\int b\ln G\le2\int b\ln b+2\delta\ln\Big(\delta^{-1}\!\int G\Big)\le2\int b\ln^+h+2\delta\ln\frac C\delta .\] Concentration: \(0\le L_z\le p\ln N\); a point is the \(d\)-nearest neighbor of at most \(\kappa\) points (directions pairwise at angle \(\ge60^\circ\) in the Euclidean embedding), so changing one pair \((X_i,Y_i)\) changes at most \(2\kappa+2\) terms; McDiarmid gives tails \(2\exp(-cu^2N/\ln^2N)\), summable; Borel--Cantelli. The exchanged version is identical (insertion with \(M_f\), removal classes by \(\ln^+h\)).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:suppT}]

Combine (C1)--(C4) with \(\eta=\delta\). The terms \(\pm\frac kD\ln N\) cancel; \(-\frac{N-k}N\ln(1-3\delta)\le6\delta\) and \(-\frac kN\ln(2\gamma\delta)\to\delta\ln\frac1{2\gamma\delta}\). We measure proximity in \(L^1(\mu_f)\) in both directions. A set of profiles for the \(f\)-sample gives a set of host profiles: take a neighborhood, then its preimage under \(\pi\). In the other direction, project the set of host profiles first, then take a neighborhood in the quotient. With \[E(f,h)=C\Big[\delta\ln\frac e\delta+\int(a\ln^+f+b\ln^+h)\Big],\] we get, almost surely, for all Borel \(H\subset K_{\mu_f}\) and Borel \(H'\subset\cM_\cR\) (deterministic inclusions on the a.s. event where (C3)--(C4) hold, in both directions): \[\begin{aligned}
\mathcal F_X(H)&\le\mathcal F^h_Y\big(\tilde H_{7\delta}\big)+E(f,h)+o(1),\\
\mathcal F^h_Y(H')&\le\mathcal F_X\big((H')^{\#}_{7\delta}\big)+E(f,h)+o(1),
\end{aligned}\tag{C5}\] where \(\tilde H_r=\pi^{-1}\{v:\operatorname{dist}_{L^1(\mu_f)}(v,H)\le r\}\subset\cM_\cR\) (closed if \(H\) is, \(\pi\) being continuous), \(\mathcal F^h_Y\) is the analogue for \(Y\) in \(\cM_\cR\), and \((H')^\#_r=\{v\in K_{\mu_f}:\operatorname{dist}_{L^1(\mu_f)}(v,\pi(H'))\le r\}\), a closed set, hence Borel. The first inequality uses the first bound of (C3) (removal of \(A\), insertion of \(B\)); the second uses the exchanged (C4) and the first bound of (C3) for the constructed \(X\)-labelings (removal of \(B\), insertion of \(A\)). The comparison \(\|v\|_{L^1(\mu_f)}\le\|v\|_{L^1(\mu_h)}+\delta\) for \(|v|\le1\) is used only in the open-set step below. Only (C5) for \(H=K_{\mu_f}\), \(H'=\cM_\cR\) is needed under (H\(^0_\cR\)).

\emph{Approximants.} Choose continuous \(h_j\) on \(\cR\) with \(\min h_j>0\), \(h_j\to f\) in \(L^1\) and \(h_j\ln h_j\to f\ln f\) in \(L^1\) (truncate \(f\wedge M\), approximate in \(L^1\) by continuous functions with values in \([0,M]\), mix with \(\epsilon/|\cR|\), normalize, diagonalize). Then \(E(f,h_j)\to0\): \(\delta_j\to0\); \(a_j\ln^+f\le f\ln^+f\) and \(a_j\to0\) in measure (dominated convergence); \(b_j\ln^+h_j\le h_j\ln^+h_j\), a uniformly integrable family, and \(b_j\to0\) in measure (Vitali). Realize all couplings \((X,Y^{(j)})\) on one space with independent auxiliary randomness and intersect the countably many a.s. events; by Fubini the conclusion holds for a.e. sequence \(X\).

\emph{Closed sets.} By (C5) and (H\(_\cR\)) for \(h_j\): \(\limsup_N\mathcal F_X(F)\le c_D+\sup_{\tilde F_{7\delta_j}}S_{h_j}+E(f,h_j)\). Joint upper semicontinuity: take \(V_j\in\tilde F_{7\delta_j}\) with \(S_{h_j}[V_j]\ge\sup_{\tilde F_{7\delta_j}}S_{h_j}-1/j\) and a subsequence realizing the \(\limsup\); a further subsequence converges in \(\cM_\cR\) to \(V\) with \(\pi V\in F\); and \(\limsup S_{h_j}[V_j]\le S_f[\pi V]\) by the proof of Theorem~\ref{thm:Exist} with the augmented measures \((D_gV_j,h_j\,d\mathrm{vol})\rightharpoonup^*(D_gV,f\,d\mathrm{vol})\) (Reshetnyak), \(\int\chi(h_j\ln h_j-h_j)\to\int\chi(f\ln f-f)\), and the collar bound \(\eta_k(\epsilon)\) of Section~\ref{sec:found}, uniform in \(j\) by uniform integrability of \(h_j|\ln h_j|\). Let \(j\to\infty\).

\emph{Open sets.} Let \(\sigma\in G\) with \(S_f[\sigma]>-\infty\), \(\hat\sigma\) an isotone lift on \(\cR\), \(\sigma_\alpha=(1-\alpha)\hat\sigma+\alpha s\). Then \([\sigma_\alpha]\in G\) for small \(\alpha\), and by the reverse triangle inequality on \(\overline{\mathcal C}\), \(F(\nabla\sigma_\alpha)\ge\max\{\ln(1-\alpha)+F(\nabla\hat\sigma),\ \ln\alpha+F(ds)\}\), so \(S_f[\sigma_\alpha]\ge S_f[\sigma]+\ln(1-\alpha)\) and \(F(\nabla\sigma_\alpha)\) is bounded below; Fatou along a subsequence of \((h_j)\) realizing the \(\liminf\) and converging a.e. gives \(\liminf_jS_{h_j}[\sigma_\alpha]\ge S_f[\sigma_\alpha]\). Take \(r>0\) with \(B_{L^1(\mu_f)}([\sigma_\alpha],2r)\subset G\) and \(j\) with \(8\delta_j<r\); the open set \(B'=\{V\in\cM_\cR:\|V-\sigma_\alpha\|_{L^1(\mu_{h_j})}<r/2\}\) satisfies \((B')^\#_{7\delta_j}\subset G\), since \(\|\pi V-[\sigma_\alpha]\|_{L^1(\mu_f)}\le r/2+\delta_j\). By (C5) and the lower bound of (H\(_\cR\)), \(\liminf_N\mathcal F_X(G)\ge c_D+S_{h_j}[\sigma_\alpha]-E(f,h_j)\). Let \(j\to\infty\), then \(\alpha\to0\), and take the sup over \(\sigma\).

\emph{Counting only.} Assume only (H\(^0_\cR\)). By (C5) for \(H=K_{\mu_f}\) and \(H'=\cM_\cR\), \(\limsup_N\mathcal F_X(K_{\mu_f})\le c_D+\sup S_{h_j}+E(f,h_j)\) and \(\liminf_N\mathcal F_X(K_{\mu_f})\ge c_D+\sup S_{h_j}-E(f,h_j)\). The two inequalities above, joint upper semicontinuity and \(\liminf_jS_{h_j}[\sigma_\alpha]\ge S_f[\sigma]+\ln(1-\alpha)\), do not use the large deviations; they give \(\sup S_{h_j}\to S^*(f)\).
\end{proof}

\emph{What is from~\cite{ArtA}.} The strategy ``add or remove points, pay an insertion cost'' is that of Theorem~5.6~\cite{ArtA} (truncation, square, \(D=2\)) and Lemma~4.3 of~\cite{ArtA}. The additional elements are the maximal coupling at the level of profile sets, valid with \(f\) vanishing on open sets; nearest-neighbor insertion controlled by the maximal function (in place of~\cite{ArtA} Lemma A.4, proved there for \(D=2\)); the width stratification by levels of \(f\) (Lemma~\ref{lem:suppW}); the quotient topology.

\subsection{Counting for finite-entropy densities}

\begin{theorem}\label{thm:suppC} In (Supp), almost surely:

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \(\ln e(X_N)=\ln N!-\frac ND\ln N+N\big(c_D+S^*(\mu)\big)+o(N)\), with \(S^*(\mu)=\max_{K_\mu}S_\mu\) finite;
\item
  the conditional law of \([T_\lambda]_\mu\) given \(X_N\) satisfies in \((K_\mu,L^1(\mu))\) the LDP with speed \(N\) and good rate \(I_\mu=S^*(\mu)-S_\mu\), vanishing only at \(\tau^*_\mu\); in particular, for every \(\kappa>0\) there is \(\theta>0\) with \(\mathbb P(\|T_\lambda-\tau^*_\mu\|_{L^1(\mu)}\ge\kappa\mid X_N)\le e^{-\theta N}\) for \(N\) large;
\item
  the rank profile \([T_L]_\mu\) of a uniform linear extension \(L\) satisfies the LDP with rate \(I_\mu(U)\) if \(U_\#\mu=\mathrm{Leb}\) and \(+\infty\) otherwise.
\end{enumerate}

Here (H\(_\cR\)) is used on the (G) host of Lemma~\ref{lem:suppH}, with the normalization of counting used above and the LDP for continuous densities bounded above and below; it holds by Theorems~\ref{thm:secconc} and~\ref{thm:secLDP} (and by~\cite{ArtA} under (Tor)).
\end{theorem}

\begin{proof} Lemma~\ref{lem:suppH} gives a host \(\cR\) of setting (G), \(K\subset\cR^\circ\), the same order on \(K\) and the same metric near \(K\); by Lemma~\ref{lem:supp0}, \(K_\mu\), \(S_\mu\) and the law of the order on \(X_N\) are unchanged. (H\(_\cR\)) holds by Theorems~\ref{thm:secconc} and~\ref{thm:secLDP}. Theorem~\ref{thm:suppT} with \(f=\rho\) extended by \(0\) gives (a) and (b) (goodness: \(K_\mu\) compact, \(S_\mu\) u.s.c.; zero only at \(\tau^*_\mu\) by Theorem~\ref{thm:suppE}). For (c), we compare ranks and labels as in the proof of Theorem~\ref{thm:secLDP}, now in the metric of the sampling law: we work with the \(L^1(\mu)\) distance even where the density vanishes. The proof of Theorem~6.8 of~\cite{ArtA} uses the label LDP, \cite[Lemma~6.5]{ArtA} (no geometry), the Dvoretzky--Kiefer--Wolfowitz inequality~\cite{Mas90}, \(\Delta_N\to0\) (the majorant \(\Delta^f_N\) before (C3)), \(W_1(U_\#\mu,V_\#\mu)\le\|U-V\|_{L^1(\mu)}\) and Markov's inequality \(\mu\{|\tau_\lambda-U|\ge r\}\le\|\tau_\lambda-U\|_{L^1(\mu)}/r\); in the \(L^1(\mu)\) metric the factors \(w_{\max}\) and \(|\cR|\) of~\cite{ArtA} disappear. \(\tau^*_\mu\) is uniform by Theorem~\ref{thm:suppE} (in place of Theorem~6.12(a)~\cite{ArtA}).
\end{proof}

Theorem~\ref{thm:suppC} extends the counting and large deviation theorems of~\cite{ArtA} (Theorems~4.1, 4.2, 6.7 and 6.8 on toric slabs, 4.19(a)--(c) and 6.8 for causally convex regions of Minkowski space, and the counting of Theorem~5.6 in the square) from continuous densities bounded above and below, or with the product bounds of Theorem~5.6, to all densities of finite entropy with compact support. It does not cover the merely continuous metrics allowed there.

\subsection{Uniform convergence of the ranks}\label{sec:ranksB}

We now combine the large deviations with the regularity results of Section~\ref{sec:cuthr}. In dimension $D\le4$ two density bounds suffice for the ranks to converge uniformly up to the faces. Where $\tau^*$ jumps, uniform convergence at exponential rate fails: for the whole region, the largest jump is the exact threshold (Corollary~\ref{cor:ranksthr}).

Let $\cR$ be a slab as in setting (G) and let $\rho$ be a measurable probability density with $0<m\le\rho\le M$ a.e. (hypothesis~(B)). Let $\tau^+$ and $\tau_-$ be the upper and lower envelopes of $\tau^*$, put $\tau^+=\tau_-=0$ on $\Sigma_0$ and $=1$ on $\Sigma_1$, and let $\mathsf j=\tau^+-\tau_-$. By Lemma~\ref{lem:thrF}, $\tau^+$ is upper semicontinuous and $\tau_-$ lower semicontinuous on the whole of $\bar\cR$. As before $T_\lambda$ and $T_L$ are the label and rank profiles; at a point $x\in X_N$ they equal $\lambda_x$ and $\mathrm{rank}_L(x)/N$. For a given configuration $X_N$, $\mathbb P[\,\cdot\mid X_N]$ is the law of the uniform linear extension $L$, or of the uniform labeling $\lambda$, of that finite order; the statements below hold for every configuration in an event of probability one, so no measurability in $X_N$ is needed.

The next theorem controls the whole profile on $K$, including the points outside the sample. In Section~\ref{sec:ranksJ} we obtain a lower bound for the deviation at the sampled points alone; this is why the interior of $K$ appears there.

\begin{theorem}[Uniform ranks under two bounds]\label{thm:ranksB}
Assume (G) and (B), and let $\tau^*$ be any representative with $\tau_-\le\tau^*\le\tau^+$ on $\bar\cR$.

(a) Let $K\subset\bar\cR$ be compact and $\varepsilon>0$. There is $\theta>0$ such that, almost surely, for $N$ large,
\[
\mathbb P\Bigl[\sup_{x\in K}|T_L(x)-\tau^*(x)|>\max_K\mathsf j+\varepsilon\Bigm|X_N\Bigr]\le e^{-\theta N},
\]
and the same holds for $T_\lambda$. In particular the ranks converge to $\tau^*$ uniformly on $K$ if $\tau^*$ is continuous at the points of $K\cap\cR^\circ$.

(b) If $D\le4$, or if $D\ge5$ and $M/m<K(D)$ with $K(D)$ as in Theorem~\ref{thm:thrK}, one can take $K=\bar\cR$, and $\mathsf j=0$. If $D\le4$, there are $c,\beta>0$, depending only on the geometry and on $M/m$, such that almost surely, for all $\varepsilon\in(0,1]$,
\[
\limsup_{N\to\infty}\frac1N\ln\mathbb P\Bigl[\sup_{\bar\cR}|T_L-\tau^*|>\varepsilon\Bigm|X_N\Bigr]\le-c\,\varepsilon^{2+D/\beta}.
\]
\end{theorem}

\begin{proof}
\emph{Idea.} By monotonicity, a deviation at one point of $K$ spreads to a causal cone of fixed size; it therefore has a fixed cost in $L^1$, and the large deviations make it exponentially unlikely.

(a) \emph{A uniform scale.} There is $r>0$, smaller than a constant depending only on the geometry, such that, for all $x\in K$ and $y\in\bar\cR$ with $\operatorname{dist}(x,y)<r$,
\begin{equation}\label{eq:ranksBscale}
\tau^+(y)\le\tau_-(x)+\max_K\mathsf j+\tfrac\varepsilon2,\qquad\tau_-(y)\ge\tau^+(x)-\max_K\mathsf j-\tfrac\varepsilon2 .
\end{equation}
Otherwise there are $x_n,y_n\to x\in K$ violating, say, the first inequality. By semicontinuity $\tau^+(x)\ge\limsup\tau^+(y_n)\ge\liminf\tau_-(x_n)+\max_K\mathsf j+\frac\varepsilon2\ge\tau_-(x)+\max_K\mathsf j+\frac\varepsilon2$, a contradiction. The second inequality is symmetric. In the same way $\mathsf j$ is upper semicontinuous, so the maximum exists.

\emph{A pointwise deviation costs mass.} Let $U:\bar\cR\to[0,1]$ be isotone, and suppose $U(x)>\tau^*(x)+\max_K\mathsf j+\varepsilon$ for some $x\in K$. If $y\in\bar\cR$, $x\preceq y$ and $\operatorname{dist}(x,y)<r$, then $U(y)\ge U(x)>\tau_-(x)+\max_K\mathsf j+\varepsilon\ge\tau^+(y)+\frac\varepsilon2$. In particular no such $y$ lies on $\Sigma_1$, where $\tau^+=1$. So the truncated chart cone of future timelike segments of length less than $c_1r$ issued from $x$ does not cross $\Sigma_1$, and stays in $\bar\cR$. Its volume is at least $c_2r^D$, with $c_2$ depending only on the geometry. Hence
\begin{equation}\label{eq:ranksBmass}
\Vert U-\tau^*\Vert_{L^2(\mu)}^2\ge\kappa:=\tfrac14c_2\,m\,r^D\varepsilon^2 .
\end{equation}
If $U(x)<\tau^*(x)-\max_K\mathsf j-\varepsilon$, use the past cone and $\Sigma_0$.

\emph{Conclusion.} For a given configuration the supremum over $K$ is a measurable function of $\lambda$, or of $L$: $K$ splits into finitely many cells $\{x\in K:\{y\in X_N:y\preceq x\}=Y\}$, $Y\subset X_N$, and on each of them $T_\lambda$ is the constant $\max_Y\lambda$. Since $\rho>0$ a.e., $\operatorname{supp}\mu=\bar\cR$, and Theorem~\ref{thm:suppC}(b),(c) applies. The set of profiles satisfying~\eqref{eq:ranksBmass} is closed in $L^1(\mu)$, and there the rate function is at least $2\kappa$ by Theorem~\ref{thm:cuStab}(a). So the upper bound of the large deviation principle gives (a) with any $\theta<2\kappa$.

(b) Continuity up to the faces is Theorem~\ref{thm:thr}(a), respectively Theorem~\ref{thm:thrK}. For $D\le4$, $\tau^*$ is H\"older continuous with an exponent $\beta$ and a constant depending only on the geometry and on $M/m$; so \eqref{eq:ranksBscale} holds with $r=c_3\varepsilon^{1/\beta}$, $c_3$ small, and $m\ge(m/M)/\mathrm{vol}(\cR)$. The almost sure event is that of Theorem~\ref{thm:suppC}, which does not depend on $\varepsilon$.
\end{proof}

Compared with Theorem~\ref{thm:ranksR}, the density is only measurable, and the faces are included. The next statement shows that the term $\max_K\mathsf j$ cannot be removed in general. It needs no density bound.

\subsection{The largest jump as a threshold}\label{sec:ranksJ}
\begin{proposition}[Below the jump the exponential rate is zero]\label{prop:ranksJ}
Let $(M,g)$ be smooth and globally hyperbolic, let $\cR\subset M$ be open, relatively compact and causally convex, and let $\mu=\rho\,d\mathrm{vol}_g$ be a probability on $\cR$, of finite entropy, with $\rho>0$ a.e.\ on $\cR$ and $\rho=0$ outside. Let $\tau^*$ be an isotone representative of its entropic time (Theorem~\ref{thm:suppE}) and $\mathsf j=\tau^+-\tau_-$ on $\cR$. Let $K\subset\cR$ be a Borel set with $\sup_{K^\circ}\mathsf j>0$, and let $0<a<\sup_{K^\circ}\mathsf j$. Then, almost surely,
\[
\lim_{N\to\infty}\frac1N\ln\mathbb P\Bigl[\max_{x\in X_N\cap K}\Bigl|\frac{\mathrm{rank}_L(x)}N-\tau^*(x)\Bigr|>a\Bigm|X_N\Bigr]=0,
\]
and the same holds for the labels $\lambda_x$.
\end{proposition}

The proposition applies, with $K=\cR$ and a positive largest jump, to the density of Theorem~\ref{thm:thr}(b) in dimension $D\ge5$. The interior $K^\circ$ in the hypothesis matters. Let $P$ be a point with $\mathsf j(P)>0$, and let $B\not\ni P$ be a small compact ball, so close to a face that $\max_B\mathsf j<\mathsf j(P)$ (Lemma~\ref{lem:thrF}). For $K=B\cup\{P\}$, almost surely no sample point is $P$, so the deviations over $X_N\cap K$ are those over $X_N\cap B$, and they already decay exponentially for $a>\max_B\mathsf j$.

The idea is that raising $\tau^*$ to its upper value $\tau^+(P)$ just before a jump point $P$ costs almost nothing. Only the points that lie in the future of some $Q\ll P$ close to $P$, and still have $\tau^*<\tau^+(P)$, must be raised. When $Q\to P$ they shrink to a subset of the light cone of $P$, which has measure zero (Figure~\ref{fig:cheap}).

\begin{figure}[t]\centering
\begin{tikzpicture}[scale=.95]
  \begin{scope}\clip (-3.6,-.35) rectangle (3.6,4.9);
    \fill[black!12] (0,0)--(5,5)--(5,8)--(0,3)--(-5,8)--(-5,5)--cycle;
    \fill[Clev!28] (0,0)--(1.5,1.5)--(0,3)--(-1.5,1.5)--cycle;
    \draw[face] (-5,5)--(0,0)--(5,5) (-5,8)--(0,3)--(5,8);
    \draw[aux,dash pattern=on 2pt off 1.5pt] (-1.5,1.5)--(0,3)--(1.5,1.5);
  \end{scope}
  \draw[fill=white] (0,.95) circle(.3) node{$B$} (0,1.95) circle(.3) node{$B'$};
  \fill (0,0) circle(.055) node[below]{$Q$} (0,3) circle(.055) node[above=3pt]{$P$};
  \node at (0,4.4){$I^+(P)$: $\tau^*\ge b$};
  \node[right] at (3.65,1.9){diamond $I^+(Q)\cap I^-(P)$: $\tau^*\le\tau_-(P)<b$};
  \draw[aux] (3.65,1.9)--(1.0,1.6);
  \node[right] at (3.65,3.9){band $J^+(Q)\setminus I^+(P)$: contains $E_Q$};
  \draw[aux] (3.65,3.9)--(2.6,4.0);
  \draw[ax] (-4.25,-.2)--++(.7,0) node[below]{space};\draw[ax] (-4.25,-.2)--++(0,.7) node[above]{time};
\end{tikzpicture}
\caption{\textbf{Why a deviation below the jump is almost free.} Schematic local section; $P$ is an interior jump point and $b=\tau^+(P)$. The gray and blue regions together form the band. The profile $W_Q$ is $\tau^*$ raised to $b$ on $J^+(Q)$, for a point $Q\ll P$. It differs from $\tau^*$ only on $E_Q=\{x\in J^+(Q):\tau^*(x)<b\}$, which contains the blue diamond and lies in the band. On the diamond $W_Q$ exceeds $\tau^*$ by at least the full jump $b-\tau_-(P)$. The proof uses two balls there, every point of $B$ preceding every point of $B'$. When $Q\to P$ the band shrinks to a part of the light cone of $P$, which has measure zero. The competitor is $W_Q$ mixed with a small proportion $\zeta$ of a smooth temporal function: for any prescribed cost, choose $\zeta$ first, then move $Q$ close enough to $P$. The exponential rate is therefore zero.}\label{fig:cheap}\end{figure}

\begin{proof}
\emph{The competitor.} Fix $P\in K^\circ$ with $\mathsf j(P)>a$ and let $b=\tau^+(P)=\inf\{\tau^*(y):y\in\cR,\ y\gg P\}$. For $Q\in\cR$, $Q\ll P$, put
\[
W_Q=\max\bigl(\tau^*,\,b\,\one_{J^+(Q)}\bigr),\qquad E_Q=\{x\in\cR\cap J^+(Q):\tau^*(x)<b\}.
\]
$W_Q$ is isotone with values in $[0,1]$. Let $Q$ increase to $P$ along a timelike curve. The sets $E_Q$ decrease, and since the causal relation is closed, their intersection lies in $J^+(P)$. It does not meet $I^+(P)$, where $\tau^*\ge b$. So it lies in $J^+(P)\setminus I^+(P)$, which is null, and $\mu(E_Q)\to0$.

Let $T_0$ be a smooth temporal function on $M$ with $0\le T_0\le1$ on $\bar\cR$, let $\zeta\in(0,1)$ and $V=(1-\zeta)W_Q+\zeta T_0$. By locality of approximate gradients (\cite{ArtA}, Lemma~5.2), $\nabla W_Q=\nabla\tau^*$ a.e.\ off $E_Q$ and $\nabla W_Q=0$ a.e.\ on $E_Q$. Since $F(p+p')\ge F(p)$ on $\overline{\mathcal C}$, $F(\nabla V)\ge\ln(1-\zeta)+F(\nabla\tau^*)$ off $E_Q$, and $F(\nabla V)=\ln\zeta+F(dT_0)$ on $E_Q$. Extend $V$ to an isotone function on $M$ by suprema over the past; this changes nothing $\mu$-a.e. The deficit $I_\mu(V)=S^*(\mu)-S_\mu(V)$ therefore satisfies
\begin{equation}\label{eq:jumpcost}
I_\mu(V)\le-\ln(1-\zeta)+\int_{E_Q}\bigl(F(\nabla\tau^*)^++|\ln\zeta|+C\bigr)\,d\mu ,
\end{equation}
and the integral tends to $0$ as $Q\to P$, for fixed $\zeta$.

\emph{Labels.} Fix $\eta>0$ with $\mathsf j(P)-3\eta>a$, and let $\delta>0$. Take $\zeta\in(0,\eta)$ with $-\ln(1-\zeta)<\frac\delta2$, then $Q$ so close to $P$ that $I_\mu(V)<\delta$. The open set $K^\circ\cap I^+(Q)\cap I^-(P)$ is non-empty; choose in it two balls $B,B'$ such that every point of $B$ precedes every point of $B'$. If $\Vert T_\lambda-V\Vert_{L^1(\mu)}<\eta\,\mu(B)$, there is $z\in B$ with $T_\lambda(z)>V(z)-\eta\ge(1-\zeta)b-\eta\ge b-2\eta$. Almost surely $B'$ contains a point $x$ of $X_N$ for $N$ large. Then $z\preceq x\ll P$, so
\[
\lambda_x=T_\lambda(x)\ge T_\lambda(z)>b-2\eta,\qquad\tau^*(x)\le\tau_-(P),
\]
and $\lambda_x-\tau^*(x)>\mathsf j(P)-2\eta>a+\eta$. By the lower bound of Theorem~\ref{thm:suppC}(b) on this open ball, the probability that $|\lambda_x-\tau^*(x)|>a+\eta$ for some $x\in X_N\cap K$ is at least $e^{-N(\delta+o(1))}$. Let $\delta\to0$ along a sequence: this probability has exponential rate zero.

\emph{Ranks.} Given $X_N$, $\lambda_x$ is the order statistic of index $\mathrm{rank}_L(x)$ of $N$ independent uniform variables (\cite{ArtA}, Lemma~6.5). By the Dvoretzky--Kiefer--Wolfowitz inequality~\cite{Mas90}, $\max_x|\lambda_x-\mathrm{rank}_L(x)/N|>\eta$ has probability at most $2e^{-2N\eta^2}$, with $\eta$ fixed. This is negligible, so the rate is also zero for the ranks at the threshold $a$. Countably many values of $a$, $\eta$ and $\delta$ suffice, by monotonicity in $a$, so the almost sure event is common.
\end{proof}

The proposition says that such deviations are not exponentially unlikely. It does not say that they are likely; the next subsection shows that they do not become unlikely either.

\begin{corollary}[The jump is the threshold]\label{cor:ranksthr}
Assume (G) and (B), and let $K\subset\bar\cR$ be compact with $\sup_{K^\circ\cap\cR^\circ}\mathsf j=\max_K\mathsf j=:\mathsf j_K$; for instance $K=\bar\cR$. Almost surely, the probability given $X_N$ that $|\mathrm{rank}_L(x)/N-\tau^*(x)|>a$ for some $x\in X_N\cap K$ decays exponentially if $a>\mathsf j_K$, and has exponential rate zero if $0<a<\mathsf j_K$. The same holds for the labels.
\end{corollary}

\begin{proof}
Combine Theorem~\ref{thm:ranksB}(a) with Proposition~\ref{prop:ranksJ} for the interior $\cR^\circ$, which is causally convex and carries $\mu$. For $K=\bar\cR$ the hypothesis holds because $\mathsf j=0$ on the faces.
\end{proof}

\subsection{No uniform convergence near a jump}\label{sec:ranksNo}

Below the jump the exponential rate is zero. In fact the ranks do not converge uniformly at all near a jump. In this subsection $X_N=\{X_1,\dots,X_N\}$, where $(X_i)_{i\ge1}$ is one sequence of independent points of law $\mu$; $\tau^*$ is any representative with $\tau_-\le\tau^*\le\tau^+$, as in Theorem~\ref{thm:ranksB}; and a maximum over the empty set is $0$.

\begin{theorem}[Near a jump the ranks do not converge uniformly]\label{thm:ranksNo}
Assume (G) and (B). Let $P\in\cR^\circ$ with $\mathsf j(P)>0$, let $K\subset\bar\cR$ be a Borel neighborhood of $P$, and put
\[
D_N=\max_{x\in X_N\cap K}\Bigl|\frac{\mathrm{rank}_L(x)}N-\tau^*(x)\Bigr| .
\]
Let $0<\eta<\frac12\mathsf j(P)$ and $0<\kappa<1-2\eta/\mathsf j(P)$.

(a) There is $c>0$ such that, for all $N$ large, the configuration $X_N$ satisfies $\mathbb P[D_N>\eta\mid X_N]\ge\kappa$ with probability at least $c$. In particular $D_N$ does not tend to $0$ in probability.

(b) Almost surely, $\limsup_{N\to\infty}\mathbb P[D_N>\eta\mid X_N]\ge1-2\eta/\mathsf j(P)$.
\end{theorem}

\begin{corollary}\label{cor:ranksNo}
Assume (G) and (B), and let $O\subset\cR^\circ$ be open. Then $\max_{x\in X_N\cap K}|\mathrm{rank}_L(x)/N-\tau^*(x)|\to0$ in probability for every compact $K\subset O$ if and only if $\tau^*$ is continuous in $O$.
\end{corollary}

\begin{proof}
If $\tau^*$ is continuous in $O$, use Theorem~\ref{thm:ranksB}(a). If not, $\mathsf j(P)>0$ for some $P\in O$; use Theorem~\ref{thm:ranksNo}(a) with a compact neighborhood $K\subset O$ of $P$.
\end{proof}

\emph{Idea.} Let $\gamma$ be the null segment through $P$ on which $\tau^*$ jumps. Just above an early part of $\gamma$, $\tau^*$ takes its upper values; just below a later part, it takes its lower values. Take a point $x$ in the first place and a point $z$ in the second. They are incomparable, and $\tau^*(x)-\tau^*(z)$ is almost the full jump. But almost all the past of $x$ lies in the past of $z$: the exception is a thin tube around $\gamma$, whose mass is of the same order as that of the two small boxes in which we choose $x$ and $z$. At the scale where this mass is $1/N$, there is therefore a positive probability that every sample point before $x$ is also before $z$. Then $x$ can be moved in the order down to the place of $z$, and all places in between are equally likely.

\begin{proof}
\emph{Two boxes and a tube.} Let $\tau_-(P)<a<b<\tau^+(P)$ with $b-a>2\eta$ and $\kappa<1-2\eta/(b-a)$. The proof of Proposition~\ref{prop:thrN} gives \eqref{eq:thr3.2} with these $a,b$ on a null segment $\gamma$ through $P$, which we shorten so that $\gamma\subset K^\circ\cap\cR^\circ$. In the future order along $\gamma$, choose a short closed interval $I$, points $q_1$ and $q_2$, a short closed interval $I'$ and one more piece of $\gamma$, all in one convex normal neighborhood, with $I$ close to $q_1$ and $I'$ close to $q_2$ as in the proof of Theorem~\ref{thm:thr}(a). Let $q_i(v)$ be future timelike curves with $q_i(0)=q_i$, defined for $|v|$ small, and use the optical coordinates $(u,v,\theta)$ with vertex $q_1(v)$. Put $k=D-2$ and
\[
\mathcal B_\delta=\{u\in I,\ \delta<v<2\delta,\ |\theta|<\lambda_0\sqrt\delta\} .
\]
By \eqref{eq:thr4.1}, every $x\in\mathcal B_\delta$ lies in the chronological future of a point of $\gamma$, so $\tau^*(x)\ge b$. Let $\mathcal B'_\delta$ be the same box for the reversed time orientation, around $I'$, with vertex $q_2(-v')$, $\delta<v'<2\delta$. Every $z\in\mathcal B'_\delta$ lies in the chronological past of a point of $\gamma$, so $\tau^*(z)\le a$; moreover $q_2(-3\delta)\ll q_2(-v')\preceq z$. For $\delta$ small both boxes lie in $K$. By (B) their masses are at least $c_0\delta^{1+k/2}$ and at most $C_0\delta^{1+k/2}$. A point $x\in\mathcal B_\delta$ and a point $z\in\mathcal B'_\delta$ are incomparable: $x\preceq z$ would give points $p\ll x\preceq z\ll p'$ of $\gamma$, hence $b\le\tau^+(p)\le\tau_-(p')\le a$, and $z\preceq x$ is excluded by the adapted time, since $I$ comes before $I'$.

We claim that for $\delta$ small there is a Borel set $\mathcal T_\delta$ with
\begin{equation}\label{eq:ranksTube}
\{y\in\bar\cR:\ y\preceq x\ \text{for some}\ x\in\mathcal B_\delta\}\setminus I^-(q_2(-3\delta))\subset\mathcal T_\delta,\qquad\mu(\mathcal T_\delta)\le C_1\delta^{1+k/2}.
\end{equation}
Let $y\preceq x\in\mathcal B_\delta$ with $y\notin I^-(q_2(-3\delta))$. As $\delta\to0$, limits of causal curves from such $y$ to $x$ are causal curves that end on $\gamma(I)$ and start outside $I^-(q_2)$, because the relation $\ll$ is open. As in Step~2 of the proof of Theorem~\ref{thm:thr}(a), these limits lie in the compact segment of the past extension of $\gamma$ outside $I^-(q_2)$, on which no point is conjugate to $q_1$; the optical coordinates extend to a tube around this segment, and for $\delta$ small all the curves in question lie in this tube. We bound $v(y)$ from below. Let $H$ be the velocity of the affinely parametrized null geodesic from $q_1$ to $q_2$ on $[0,1]$. By the first variation formula, for $A'>0$ the derivative at $\delta=0$ of $\sigma(q_1(-A'\delta),q_2(-3\delta))$, where $\sigma(p,q)=\frac12g(\exp_p^{-1}q,\exp_p^{-1}q)$ is the smooth world function of the convex normal neighborhood, is
\[
A'\,g(H(0),\dot q_1(0))-3\,g(H(1),\dot q_2(0)),
\]
and both products are positive. Fix $A'$ so that this number is positive; then $q_1(-A'\delta)\ll q_2(-3\delta)$ for $\delta$ small. If $v(y)<-A'\delta$, then $y\preceq q_1(v(y))\ll q_1(-A'\delta)\ll q_2(-3\delta)$, a contradiction. Since $v$ is non-decreasing along causal curves in the tube, $-A'\delta\le v\le2\delta$ along the curve from $y$ to $x$, and the bound $|d\theta(\dot c)|^2\le C\,dv(\dot c)$ for causal $\dot c$ with $dT(\dot c)=1$ gives $|\theta(y)|\le C\sqrt\delta$ by Cauchy--Schwarz. So \eqref{eq:ranksTube} holds with $\mathcal T_\delta=\{-A'\delta\le v\le2\delta,\ |\theta|\le C\sqrt\delta\}$ in the tube.

\emph{The configuration.} Let $\delta=N^{-2/D}$, so that $\delta^{1+k/2}=1/N$, and $\mathcal S_\delta=\mathcal B_\delta\cup\mathcal B'_\delta\cup\mathcal T_\delta$. Let $A_N$ be the event that $X_N$ has exactly one point $x$ in $\mathcal B_\delta$, exactly one point $z$ in $\mathcal B'_\delta$, and no other point in $\mathcal S_\delta$. The two boxes are disjoint, and
\[
\mathbb P(A_N)=N(N-1)\,\mu(\mathcal B_\delta)\,\mu(\mathcal B'_\delta)\,(1-\mu(\mathcal S_\delta))^{N-2},
\]
which is bounded below by a constant $c>0$ for $N$ large. On $A_N$, every sample point $y\ne x$ with $y\preceq x$ is outside $\mathcal T_\delta$, so $y\ll q_2(-3\delta)\ll z$ by \eqref{eq:ranksTube}.

\emph{Moving one point.} Fix a configuration in $A_N$, remove $x$ from $L$ and condition on the order $L_0$ of the other $N-1$ points. Given $L_0$, the place $n=\mathrm{rank}_L(x)$ is uniform on an integer interval $[n_-,n_+]$, where $n_--1$ is the rank in $L_0$ of the last predecessor of $x$ (or $0$). All predecessors of $x$ precede $z$, so $n_-\le\mathrm{rank}_{L_0}(z)$. If no place gives $D_N\le\eta$, the conditional probability of $D_N>\eta$ is $1$. Otherwise a place $n_*$ with $D_N\le\eta$ gives $\mathrm{rank}_{L_0}(z)\le\mathrm{rank}_L(z)\le(a+\eta)N$ and $n_*\ge(b-\eta)N$. So all integers in $[(a+\eta)N,(b-\eta)N)$ are allowed places, and each of them gives $D_N>\eta$, because $n<(\tau^*(x)-\eta)N$. There are at least $(b-a-2\eta)N-1$ of them. The places with $D_N\le\eta$ are among those with $|n-\tau^*(x)N|\le\eta N$, at most $2\eta N+1$. Hence, for $N$ large,
\[
\mathbb P[D_N>\eta\mid L_0,X_N]\ \ge\ \frac{(b-a-2\eta)N-1}{(b-a)N}\ \ge\ \kappa .
\]
This does not depend on $L_0$, and (a) follows.

\emph{Almost sure version.} Let $N_j=2^{j^2}$ and $\delta_j=N_j^{-2/D}$. Let $A_j'$ be the event that, among the points with index in $(N_{j-1},N_j]$, exactly one lies in $\mathcal B_{\delta_j}$, exactly one in $\mathcal B'_{\delta_j}$ and no other in $\mathcal S_{\delta_j}$. These events are independent, because the blocks of indices are disjoint, with probabilities bounded below. So almost surely infinitely many occur. The probability that one of the first $N_{j-1}$ points lies in $\mathcal S_{\delta_j}$ is at most $CN_{j-1}/N_j$, which is summable. So almost surely $A_{N_j}$ occurs for infinitely many $j$, and $\limsup_N\mathbb P[D_N>\eta\mid X_N]\ge\kappa$. Let $\kappa$ increase to $1-2\eta/\mathsf j(P)$ along a sequence.
\end{proof}

\subsection{Necessity of the hypotheses}\label{sec:suppstop}

Each example below shows what goes wrong when one assumption or one convention of Theorem~\ref{thm:suppC} is dropped. The examples concern different conclusions of the theorem.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \emph{The quotient is necessary for the rate \(I_\mu\).} Flat cylinder \(\mathbb R\times\mathbb T^{D-1}\) of spatial diameter \(<\frac14\), \(\mu\) uniform on \(\{0<t<\frac14\}\). Every point with \(t>\frac12\) is in the future of every point with \(t<\frac14\), so every empirical profile equals \(\max\lambda\) on \(\{\frac12<t<1\}\), and its \(L^1(dt\,dx)\)-distance on \([0,1]\times\mathbb T^{D-1}\) to \(U=t\) is at least \(|\mathbb T^{D-1}|/16\), while \(I_\mu(\pi U)<\infty\). So the lower bound with the rate \(I_\mu\circ\pi\) fails in \(L^1\) of the ambient volume (another ambient principle with another rate is not excluded). Also: two lifts of \(\tau^*_\mu\) may differ on open sets (\cite{ArtA} after Theorem 5.5).
\item
  \emph{Compact support is necessary.} On \([0,1]\times\mathbb R^{D-1}\) (Minkowski), unit spatial cubes \(Q_i\) at mutual distance \(\ge3\), \(p_i\in(0,1)\) with \(\sum p_i=1\), \(\sum p_i\ln(1/p_i)=\infty\), \(\rho=1\) on \((0,p_i)\times Q_i\), \(0\) elsewhere. Then \(\int\rho|\ln\rho|=0\), the blocks are pairwise incomparable (time extent \(\le1<\) spatial gap), \(U=t/p_i\) on block \(i\) is isotone, extends by the supremum, and \(S_\mu[U]=\sum p_i\ln(1/p_i)=+\infty\).
\item
  \emph{Finite entropy is necessary.} With \(a(t)=1/(t\ln^2(1/t))\) on \((0,e^{-1})\): as a temporal density on a flat slab, \(S_\mu=+\infty\) at the cumulative profile (\S2.3 of~\cite{ArtA}). As a density \(a(x_1)\) in a periodic spatial coordinate of a flat slab \([0,1]\times\mathbb T^{D-1}\) of unit spatial volume (\(\int a\ln a=+\infty\)): for every isotone \(U\), \(F(\nabla U)\le\ln\partial_tU\) and \(\int_0^1\partial_tU\,dt\le1\) on almost every vertical line, so by Jensen \(\int\rho F(\nabla U)\le\ln\int\rho\,\partial_tU\le0\), while \(-\frac1D\int\rho\ln\rho=-\infty\): \(S_\mu\equiv-\infty\).
\item
  \emph{Absolute continuity is necessary.} A non-atomic law on a spacelike Cauchy hypersurface gives an antichain, \(e(X_N)=N!\); on a timelike curve, a chain, \(e(X_N)=1\). Neither is \(\ln N!-\frac ND\ln N+O(N)\).
\item
  \emph{Ambient versus intrinsic order.} Let \(\bar D_1,\bar D_2\) be two closed causal diamonds of Minkowski space with \(\bar D_1\subset I^-(x)\) for every \(x\in\bar D_2\), and \(\mu=m_1\mu_1+m_2\mu_2\) with \(\mu_i\) of finite entropy supported in \(\bar D_i\). For the ambient order every point of \(\bar D_1\) precedes every point of \(\bar D_2\), so \(e(X_N)=e(X_N\cap\bar D_1)\,e(X_N\cap\bar D_2)\). For the order with curves confined to \(\bar D_1\cup\bar D_2\) the two diamonds are incomparable, and the count is larger by the factor \(\binom N{n_1}\), \(n_1=|X_N\cap\bar D_1|\), of logarithm \(-N\sum_im_i\ln m_i+o(N)\). The results above concern the ambient order, the natural one for a sprinkling.
\end{enumerate}

\section{Leaves of a random birth order}\label{sec:secleaves}
The boundaries that a random order builds stage by stage converge to the fronts of the sublevel sets of $\tau^*$, which are its level sets when it is smooth with timelike gradient and takes the values $0$ and $1$ on the two faces. We prove this convergence on regions that may have null faces. For the spacelike Cauchy faces of Theorem~\ref{mthm:CQ1}, we deduce the local volume slicing conjectured by Al-Jiddah at constant intensity, and a weighted version for smooth positive densities.

\subsection{Fronts and contact with the faces}

Theorem~\ref{thm:regions} gives the profile; this subsection studies the graphs $\Lambda_h$ of the fronts of its sublevel sets, defined below and called leaves for short. On a slab of setting (G) with two density bounds, each leaf, $0<h<1$, stays away from the two faces, because $\tau^*$ takes the values $0$ and $1$ there continuously (Lemma~\ref{lem:thrF}); in setting (Slab$_\Sigma$) a leaf meets the faces in a set of measure zero (Corollary~\ref{cor:secfronts}). A causally convex region may have null faces and an edge, and a leaf could a priori lie along a face on an open set. We show that it cannot, under either of two hypotheses. The first is the condition (N$\pm$) on the faces, defined below: on an open contact set one could then lower $\tau^*$ on a past set without changing its entropy, against uniqueness. The second is $g\in C^3$ with a positive $C^1$ density near $\bar\cR$; it needs no condition on the faces, because $\tau^*$ has trace $0$ at every point of the past face that has a distinct causal successor on that face, and trace $1$ at every point of the future face that has a distinct causal predecessor there (Theorem~\ref{thm:nulltrace}). This extends to curved regions the trace computed for the flat diamond in~\cite{ArtA}, Theorem~10.1(iii).

\paragraph{Notation.} In setting (Conv$_S$), let $O$ be the projection of $\cR$ to $S$, as in Lemma~\ref{lem:secstruct}, so that $\cR=\{H<t<G\}$ over $O$ with $H=G$ on $\partial O$. The \emph{past face} is $\partial_-\cR=\{(H(x),x):x\in O\}$, the \emph{future face} $\partial_+\cR=\{(G(x),x):x\in O\}$, and the edge $\{(H(x),x):x\in\partial O\}$ belongs to neither. We take $\tau^*=\tau^*_\cR$ in an everywhere non-decreasing representative (\cite{ArtA}, Proposition~4.9). For a past set $B\subset\cR$ its \emph{front} is $G_B(x)=H(x)+\mathcal L^1\{t:(t,x)\in B\}$; $G_h$ is the front of $\{\tau^*\le h\}$, $\Lambda_h$ its graph, and $\mathcal U=\{U\in\cM_\cR:U_\#\mu=\mathrm{Leb}_{[0,1]}\}$. In a chart, $y\lhd z$ means that $z-y$ lies in the interior of a fixed constant cone contained in the cones of $g$. The \emph{past trace} of $\tau^*$ at $P\in\partial_-\cR$ is $a(P)=\inf\{\tau^*(z):z\in\cR,\ P\lhd z\}=\lim_{s\downarrow0}\tau^*(P+s\partial_t)$, and the future trace $b$ on $\partial_+\cR$ is defined dually.

\paragraph{Condition (N$\pm$).} (N$-$) holds at $P\in\partial_-\cR$ if no point of $\bar\cR\setminus\{P\}$ is joined to $P$ by a future causal curve \emph{contained in $\bar\cR$}; (N$+$) at $P\in\partial_+\cR$ is the same with past causal curves. The confinement to $\bar\cR$ is part of the condition; for $g\in C^3$ the confinement of such curves to $\bar\cR$ is automatic (first step of the proof of Theorem~\ref{thm:nulltrace}).

\begin{proposition}[Fronts on curved regions]\label{prop:regfronts}
In setting (Conv$_S$): (a) a vertical section of a past set is empty or an interval starting at $H$, and $G_B$ is $C_\Lambda$-Lipschitz for $d_h$ at a fixed scale $d_0$, uniformly in $B$; in particular so are $G$ and $H$; (b) $G_B$ depends only on the class of $B$ modulo null sets; (c) $\|G_B-G_{B'}\|_\infty\le C|B\triangle B'|^{1/D}$; (d) $\tau^*\in\mathcal U$, and for $U\in\mathcal U$, $V\in\cM_\cR$ and $\kappa=\|V-U\|_{L^1(\mu)}$, $\sup_h\|G^V_h-G^U_h\|_\infty\le C\kappa^{1/(2D)}$.
\end{proposition}

This is Lemma~6.10 of~\cite{ArtA} on curved regions with continuous metric.

\begin{proof}
(a) If $(t,x)\in B$ and $x'$ is at chart distance $d$, the point $(t-d/c',x')$, when it lies above $H(x')$, is joined to $(t,x)$ by a chart segment in the constant cone; it lies below $G(x')$ by causal convexity (otherwise the vertical through $x'$ followed by the segment would leave $\cR$ between two of its points), so it belongs to $B$. This gives $G_B(x')\ge G_B(x)-d/c'$, and symmetry gives the bound; $H$ is the front of $\cR$ for the reversed time orientation. (b) By Fubini, two representatives of $B$ give the same height over almost every base point; both heights are continuous by (a), so they agree everywhere on $O$. (c) If $|G_B-G_{B'}|(x_0)=d$, then $G-H\ge d$ at $x_0$; the Lipschitz extension $(\hat G_i-\hat H_i)_+$ of Lemma~\ref{lem:secstruct} keeps $G-H>d/2$ and $|G_B-G_{B'}|\ge d/2$ on a ball of radius $c\,d$, and Fubini gives $|B\triangle B'|\ge cd^D$. (d) For $\psi\in C[0,1]$ with $\int\psi=0$, $\phi_\delta(u)=\int_0^u(1+\delta\psi)$ is an increasing bijection of $[0,1]$ and, by homogeneity of the Lorentzian norm, $\mathcal S_\rho[\phi_\delta\circ\tau^*]-\mathcal S_\rho[\tau^*]=\int\ln(1+\delta\psi(\tau^*))\,d\mu$; maximality for both signs of $\delta$ gives $\int\psi(\tau^*)d\mu=0$, so $\tau^*\in\mathcal U$ (\cite{ArtA}, Lemma~5.1). For the estimate, $\{U\le h\}\triangle\{V\le h\}\subset\{|U-h|<r\}\cup\{|U-V|\ge r\}$ has $\mu$-measure at most $2r+\kappa/r$; take $r=\sqrt\kappa$ and apply (c).
\end{proof}

With Theorem~\ref{thm:regions} and the comparison of labels with uniform order statistics (\cite{ArtA}, Corollary~5.4), the fronts of $\{\tau_L\le h\}$ converge uniformly in $h$ to $G_h$, with quenched bounds $e^{-\theta N}$.

\begin{proposition}[No open contact]\label{prop:noopen}
In setting (Conv$_S$), let $W\subset O$ be open with (N$-$) at every point of $\partial_-\cR$ over $W$. For every $h\in(0,1)$ the contact set $K^0_h=\{x\in O:G_h(x)=H(x)\}$ has empty interior in $W$. Dually, $K^1_h=\{G_h=G\}$ has empty interior where (N$+$) holds.
\end{proposition}

\begin{proof}
Let $W'\subset W\cap K^0_h$ be open and non-empty. Since the representative is non-decreasing along verticals, $\tau^*>h$ at every point of $\cR$ over $W'$. Fix $x_0\in W'$, $P_0=(H(x_0),x_0)$, $P_j=P_0+s_j\partial_t$ with $s_j\downarrow0$, and $B_j=J^-_U(P_j)\cap\cR$. It is a past set of $\cR$ of positive measure, and by causal convexity its points are joined to $P_j$ by causal curves in $\cR$; by the limit-curve lemma in the compact $\bar\cR$ it is relatively closed. If $B_j$ had points over $S\setminus W'$ for infinitely many $j$, a limit point $z\ne P_0$ would be joined to $P_0$ by a causal curve in $\bar\cR$, against (N$-$). So $B_j$ lies over $W'$ for $j$ large, and $\sigma=\tau^*-\frac h2\one_{B_j}$ belongs to $\cM_\cR$. The function $1-\one_{B_j}$ is non-decreasing along causal curves, hence $BV$ (proof of Theorem~\ref{thm:regions}), and $\nabla\one_{B_j}=0$ almost everywhere (\cite{ArtA}, Lemma~5.2, for $\one_{B_j}$ and $1-\one_{B_j}$), and $\mathcal S_\rho$ depends only on the absolutely continuous part of the gradient (\cite{ArtA}, proof of Theorem~5.3). Hence $\mathcal S_\rho[\sigma]=\mathcal S_\rho[\tau^*]$ with $\sigma\ne\tau^*$ on a set of positive measure, against uniqueness. The dual case adds $\frac{1-h}2\one_{J^+_U(P'_j)\cap\cR}$.
\end{proof}

The argument shows more generally that $\operatorname{ess\,inf}_B\tau^*=0$ on every past set $B\subset\cR$ of positive measure. It rules out interior points of the contact set, which is all that the leaves require. On slabs, the barrier argument of~\cite[Proposition~5.11]{ArtA} proves more: this set has measure zero.

\begin{proposition}[Spacelike faces]\label{prop:spacelikeN}
In setting (Conv$_S$), if $H$ is $C^1$ near $x_0\in O$ and the face $\{t=H\}$ is uniformly spacelike there, i.e.\ $d(t-H)(v)\ge c_1v_t$ for future causal $v$, then (N$-$) holds at $(H(x_0),x_0)$, whatever the edge. The same holds dually for $G$.
\end{proposition}

\begin{proof}
Along a future causal curve in $\bar\cR$ ending at $P_0=(H(x_0),x_0)$, parametrized by $t$, the function $\phi=t-H(\pi_x\gamma)$ is $\ge0$ near the end and has $\phi'\ge c_1$ almost everywhere, while $\phi=0$ at the end; so the curve is constant.
\end{proof}

\begin{lemma}[Uniform modulus]\label{lem:goodmod}
Assume the conclusion of Proposition~\ref{prop:noopen} on all of $O$ for $K^0_{\varepsilon'}$ and $K^1_{1-\varepsilon'}$, and let $\mathrm{Good}(r)=\{x\in O:G_{\varepsilon'}-H\ge r,\ G-G_{1-\varepsilon'}\ge r\}$. Then $\ell(r)=\sup_{x\in O}d_h(x,\mathrm{Good}(r))\to0$ as $r\to0$.
\end{lemma}

\begin{proof}
Otherwise there are $\delta_0>0$, $r_k\downarrow0$ and $x_k\to\bar x\in\bar O$ such that $B(\bar x,\delta_0/4)\cap O\subset K^0_{\varepsilon'}\cup K^1_{1-\varepsilon'}$. The left side is open and non-empty, and the right side is a union of two relatively closed sets (Proposition~\ref{prop:regfronts}(a)) with empty interior, which has empty interior.
\end{proof}

\subsection{Zero trace on null faces}
The case of null faces in Theorem~\ref{thm:regleaves} rests on the following trace theorem.

\begin{theorem}[Zero trace on null generators]\label{thm:nulltrace}
In setting (Conv$_S$), let $g\in C^3$ and $\rho\in C^1$, $\rho>0$, near $\bar\cR$. No regularity of $\tau^*$ is assumed. If $P\ne Q$ lie on $\partial_-\cR$ and a future causal curve contained in $\bar\cR$ goes from $P$ to $Q$, then $a(P)=0$. Dually, if $P\ne Q$ lie on $\partial_+\cR$ and such a curve goes from $Q$ to $P$, then $b(P)=1$.
\end{theorem}

For the flat diamond this is the vanishing on the past null boundary in Theorem~10.1(iii) of~\cite{ArtA}; the barrier below is the barrier used there, $C(u+1+\delta)^{1/4}(1-v+\varepsilon)^{-1}$, written in an optical function of the curved metric.

\begin{proof}
\emph{Idea.} Suppose $a(P)\ge h>0$, and let $L$ be the lowest point of the past face, in the past of $Q$, where the trace $a$ is still at least $h$. Just before $L$ on the same light ray, the trace is smaller than $h$, unless the ray has left $\bar\cR$. We carry this smallness along the ray, through $L$: in a thin tube around the ray, $\tau^*$ stays below an explicit barrier $w$, which is less than $h$ at $L$. This contradicts the choice of $L$. The barrier needs room beyond $L$ on the ray, and the point $Q$ provides it.

\emph{Reduction.} We may assume $g\in C^3(U)$. Let $0\le\chi\le1$ be a smooth cut-off, equal to $1$ near $\bar\cR$ and supported where $g$ is $C^3$, and let $h_S$ be the Riemannian metric of $S$. For $B$ smooth and large enough, the cones of $dt^2-B^2h_S$ lie inside those of $g$, and $\chi g+(1-\chi)(dt^2-B^2h_S)$ is a $C^3$ Lorentzian metric whose cones lie inside those of $g$. The region stays causally convex, and neither the order on $\cR$ nor the causal curves in $\bar\cR$ change; so the hypothesis on $P$ and $Q$ is not affected. From now on $\preceq$, $\ll$ and $J^\pm$, $I^\pm$ refer to the new metric. For $g\in C^3$ the push-up property $J\circ I\cup I\circ J\subset I$ holds. The trace $a$ is upper semicontinuous, so $K_h=\{a\ge h\}$ is relatively closed; suppose $a(P)\ge h>0$. \emph{Confinement.} If $y\in\bar\cR$ and $y\preceq Q\in\partial_-\cR$, every causal curve from $y$ to $Q$ lies in $\bar\cR$: for a point $w$ of the curve and $z\in\cR$ above $Q$, push-up gives $w+s\partial_t\in I^-(z)\cap I^+(\cR)\subset\cR$ for small $s$. Edge points are not in $I^-(\cR)$, and $\partial_-\cR$ is achronal, so $J^-(Q)\cap\bar\cR$ is a compact subset of $\partial_-\cR$. Let $L$ minimize $t$ on $K_h\cap J^-(Q)$; then $L\ne Q$ and $L$ is joined to $Q$ by a null geodesic in $\partial_-\cR$.

The barrier has room at $L$: a short continuation of the generator to the past of $L$ either leaves the closed region or reaches a point with trace below $h$.

\emph{Optical chart.} Fix $Q_1$ on this generator strictly after $L$, in a convex normal neighborhood of $L$, let $c(\cdot)$ be a smooth future timelike curve with $c(0)=Q_1$, and let $\varsigma$ be the optical function whose level $\{\varsigma=\lambda\}$ is the past light cone of $c(\lambda)$: it solves $\Omega(z,c(\varsigma(z)))=0$, with $\Omega$ the world function. Since $g\in C^3$, $\Omega\in C^3$ (its differential is given by the end velocities of geodesics, which are $C^2$), its derivative along $c$ is not zero at $(L,Q_1)$, and $\varsigma\in C^3$. Since $\cR$ misses $I^-(Q_1)$, $\cR\subset\{\varsigma>0\}$ near $L$. The vector field $X=(d\varsigma)^\sharp$ is null and geodesic; transporting a transversal through $L$ by its flow gives coordinates $(\varsigma,s,y)$ with $X=\partial_s$ in the whole chart and the generator as the $s$-axis.

\emph{Barrier.} With $r=s+C|y|^2$, $Z=d-r$, $k=\varsigma/Z$, $w=h'+L_0\varsigma^{1/4}/Z$ and $Y=A(dw)$ on the tube $T=\{0<\varsigma<\varsigma_0,\ s>-d,\ Z>0\}$, with $0<h'<h$, we compute the divergence, with $\alpha=\frac14$ and $\mathsf B=L_0\varsigma^\alpha/Z$, on the part of $T$ where $\Xi$ below is positive; this contains $\{\mathsf B\le2\}$ once $\varsigma_0$ is small. As elsewhere $q(dw)=g^{-1}(dw,dw)$. From $dw=\mathsf B\big(\alpha\frac{d\varsigma}\varsigma+\frac{dr}Z\big)$, $g^{-1}(d\varsigma,d\varsigma)=0$ and $g^{-1}(d\varsigma,dr)=X(r)=1$,
\[
\begin{gathered}
q(dw)=\mathsf B^2\Big(\frac{2\alpha}{\varsigma Z}+\frac{\beta}{Z^2}\Big),\qquad
\beta:=g^{-1}(dr,dr),\qquad \Xi:=1+\frac{\beta k}{2\alpha},\\
Y=\frac1\Xi\Bigl(\frac{Z^2\varsigma^{-\alpha}}{2L_0}X+\frac{Z\varsigma^{1-\alpha}}{2\alpha L_0}\nabla r\Bigr).
\end{gathered}
\]
Since $X(\varsigma)=0$, $X(Z)=-1$, $\nabla r(\varsigma)=1$ and $\nabla r(Z)=-\beta$, the product rule gives the exact identity
\begin{align*}
\mathsf B\,\mathrm{div}_\rho Y={}&\frac1\Xi\Bigl[-1+\frac{1-\alpha}{2\alpha}-\frac{\beta k}{2\alpha}+\frac Z2\,\mathrm{div}_\rho X+\frac \varsigma{2\alpha}\,\mathrm{div}_\rho\nabla r\Bigr]\\
&-\frac1{\Xi^2}\Bigl[\frac Z2X(\Xi)+\frac \varsigma{2\alpha}\nabla r(\Xi)\Bigr].
\end{align*}
Moreover $X(k)=k/Z$ and $\nabla r(k)=(1+\beta k)/Z$, so $ZX(\Xi)$ and $\varsigma\nabla r(\Xi)$ are $O_C(k)$ for $k$ small. Hence
\[
\mathsf B\,\mathrm{div}_\rho Y=\tfrac12+\tfrac Z2\,\mathrm{div}_\rho X+O_C(k)+O_C(\varsigma).
\]
On $\{\mathsf B\le2\}$, $k\le2\varsigma^{1-\alpha}/L_0$ is small with $\varsigma_0$. Choosing, in this order, $d$ (so that $\frac Z2|\mathrm{div}_\rho X|\le\frac14$ and the tube stays away from $\partial_+\cR$ and the edge), the entrance point $M=(0,-d,0)$ and $h'<h$ with $\tau^*<h'$ near $M$ (possible since $a(M)<h$ by minimality of $L$, or $M\notin\bar\cR$), then $C$, $\varsigma_0$ and $L_0$, makes $dw$ future timelike and $\mathrm{div}_\rho Y\ge0$ on $\{\mathsf B\le2\}$, and $\tau^*\le w$ near the artificial boundary $\partial T\cap\cR$. Indeed $Z\le2d$ on $T$. Near $\{\varsigma=\varsigma_0\}$, $w\ge L_0\varsigma_0^{1/4}/(2d)\ge1$ for $L_0$ large. Near $\{s=-d\}$, $Z>0$ gives $C|y|^2<2d$, so for $C$ large and $\varsigma_0$ small one is in the neighborhood of $M$ where $\tau^*<h'\le w$, or outside $\cR$. Near a point of $\cR\cap\{Z=0\}$, $\varsigma$ is bounded below by a positive constant and $w\to\infty$.

\emph{Comparison.} The function $v=(\tau^*-w)_+$ vanishes where $w\ge1$, so it is carried by $\{\mathsf B<1-h'\}$. We therefore replace $Y$ by $\eta(\mathsf B)Y$, with $\eta$ smooth, $\eta=1$ on $[0,1]$ and $\eta=0$ on $[\frac32,\infty)$, extended by $0$: this field equals $A(dw)$, with $\mathrm{div}_\rho Y\ge0$, wherever $v\ne0$. Let $\sigma=\min(\tau^*,w)$ in $T\cap\cR$ and $\sigma=\tau^*$ elsewhere. Then $\sigma\in\cM_\cR$: monotonicity can be checked locally; in $T$, $\sigma=\min(\tau^*,\min(w,1))$ and $dw$ is future timelike on $\{w\le1\}\subset\{\mathsf B\le2\}$; near $\partial T\cap\cR$, $\sigma=\tau^*$.

\emph{Distance to the face.} We shall cut off the comparison at distance $\varepsilon$ from the past face, measured along the verticals. Only the negative part of $dT_s(Y)$ can spoil the inequality, and we show that it gains one factor of the distance, which offsets the derivative of the cut-off. Near $L$ the past face is $\{t=H(x)\}$ with $H$ Lipschitz (Lemma~\ref{lem:secstruct}); put $T_s=t-H(x)$. At almost every $x_0$, $H$ is differentiable, and then $dT_s\ge0$ on the future causal vectors at $P_0=(H(x_0),x_0)$. Otherwise $dT_s(V)<0$ for some future timelike $V$; for small $\kappa>0$ and then small $\epsilon>0$, the point $P_0+\epsilon\partial_t+\kappa V$ lies below the face, in the future of $P_0+\epsilon\partial_t\in\cR$ and in the past of the points of $\cR$ on its vertical, against causal convexity. Since $g$ is $C^1$, a future causal vector $Y$ at $P_0+T_s\partial_t$ is at distance at most $CT_s|Y|$ from a future causal vector at $P_0$. So $dT_s(Y)\ge-CT_s|Y|$ almost everywhere. Moreover $\varsigma\ge cT_s$ in $T\cap\cR$, since $\varsigma\ge0$ on the face and $\partial_t\varsigma\ge c>0$.

\emph{Conclusion.} Let $\chi_\varepsilon=\chi_\varepsilon(T_s)$ be a non-decreasing Lipschitz cut-off, $0$ for $T_s\le\varepsilon$ and $1$ for $T_s\ge2\varepsilon$, with $\chi_\varepsilon'\le1/\varepsilon$. On the support of $\chi_\varepsilon v$, $\varsigma\ge c\varepsilon$ and $Z\ge L_0\varsigma^{1/4}\ge L_0(c\varepsilon)^{1/4}$, so $w$ and $Y$ are $C^1$ near this set. By concavity of $F$ on the future cone, $F(\nabla\sigma)-F(\nabla\tau^*)\ge-\langle Y,\nabla v\rangle$ where $v>0$. The singular part of $D_gv$ is future causal ($BV$ chain rule) and $Y$ is future timelike, so replacing $\nabla v$ by the whole measure $D_gv$ only lowers the right side after integration, and
\[
\begin{aligned}
\int\chi_\varepsilon\big(F(\nabla\sigma)-F(\nabla\tau^*)\big)d\mu\ &\ge\ -\int\chi_\varepsilon\,\rho\,\langle Y,D_gv\rangle\\
&=\int v\,\chi_\varepsilon\,\mathrm{div}_\rho Y\,d\mu+\int v\,\chi_\varepsilon'(T_s)\,dT_s(Y)\,d\mu .
\end{aligned}
\]
The first term is $\ge0$. The formula for $Y$ gives $|Y|\le C\varsigma^{-1/4}\le CT_s^{-1/4}$ where $v>0$, so the second is at least $-C\varepsilon^{-1}\int_0^{2\varepsilon}T^{3/4}dT=-O(\varepsilon^{3/4})$. On $\{v>0\}$, $c\varsigma^{-1/2}\le q(dw)\le C\varsigma^{-5/4}$, so $|F(dw)|\le C(1+|\ln \varsigma|)$ is integrable, and $\varepsilon\to0$ gives $\mathcal S_\rho[\sigma]\ge\mathcal S_\rho[\tau^*]$. By uniqueness $\tau^*\le w$ almost everywhere on $T\cap\cR$. This holds everywhere: if $\tau^*(z)>w(z)$, then $\tau^*>w$ on the points of $I^+(z)$ near $z$, by monotonicity of $\tau^*$ and continuity of $w$. Along the vertical above $L$, $\varsigma\downarrow0$ and $Z\to d$, hence $a(L)\le h'<h$. This contradicts $L\in K_h$.
\end{proof}

\begin{corollary}[The condition is automatic for smooth metrics]\label{cor:nullN}
Under the hypotheses of Theorem~\ref{thm:nulltrace}, for $h\in(0,1)$, (N$-$) holds at every point of the relative interior of $\{a\ge h\}$ in $\partial_-\cR$, and dually. Hence the conclusions of Proposition~\ref{prop:noopen} and of Lemma~\ref{lem:goodmod} hold with no condition on the faces.
\end{corollary}

\begin{proof}
If a causal curve in $\bar\cR$ joined $y\ne P$ to $P$, it would be a null geodesic in $\partial_-\cR$ by the confinement step, and its points close to $P$, which lie in the relative interior of $\{a\ge h\}$, would have $P$ as a distinct successor, hence $a=0$ by Theorem~\ref{thm:nulltrace}. Over an open set $W'\subset K^0_h$, $\tau^*>h$ on every column, so the face over $W'$ lies in the relative interior of $\{a\ge h\}$, and Proposition~\ref{prop:noopen} applies on $W'$. At $h=0$ the claim fails on the null sides of a flat diamond, which is why $h>0$.
\end{proof}

\subsection{Convergence of the smoothed leaves}\label{sec:smoothleaves}

\paragraph{Smoothed leaves.} We use the convention of~\cite{ArtA}, \S7.1. Fix a smooth auxiliary Riemannian metric, with distance $d$, and a smooth, non-negative, compactly supported kernel $\mathsf K$ on $[0,\infty)$ with $\mathsf K>0$ on $[0,\frac12)$, and put $\mathsf K_\varepsilon(x,y)=\varepsilon^{-D}\mathsf K(d(x,y)/\varepsilon)$. For a birth order and a level $h$, let $\mathcal B_h$ be the set of the first $\lfloor hN\rfloor$ points, and
\[
\chi_{h,\varepsilon}(x)=\frac{\sum_{y\in\mathcal B_h}\mathsf K_\varepsilon(x,y)}{\sum_{y\in X_N}\mathsf K_\varepsilon(x,y)}\qquad(x\in\cR),
\]
where the denominator is positive, and $\chi_{h,\varepsilon}(x)=0$ where it vanishes. The \emph{smoothed leaf} $\hat L_{h,\varepsilon}$ is the boundary $\partial_R\{\chi_{h,\varepsilon}>\frac12\}$ relative to the region. The original convention of~\cite{AJ26} sets every smoothed field to $0$ as soon as one ball of radius $\varepsilon/2$ contains no point. On slabs the two agree almost surely for all large $N$, under the condition on $\varepsilon_N$ below; on regions with thin cusps, where empty balls are typical, the original convention is not usable.

\begin{theorem}[Leaves on compact causally convex regions]\label{thm:regleaves}
In setting (Conv$_S$), assume either (N$-$) on $\partial_-\cR$ and (N$+$) on $\partial_+\cR$ (for instance, faces $C^1$ and spacelike over $O$), or $g\in C^3$ and $\rho\in C^1$, $\rho>0$, near $\bar\cR$. Let $\varepsilon_N\to0$ with $N\varepsilon_N^D/\ln N\to\infty$, and let $\hat L_{h,\varepsilon}$ be the smoothed leaf defined above. For $\varepsilon'\in(0,\frac12)$ and $\eta>0$, jointly over the sprinkling and the uniform labeling,
\[
P\Big[\sup_{h\in[\varepsilon',1-\varepsilon']}d_H\big(\hat L_{h,\varepsilon_N},\Lambda_h\big)>\eta\Big]\to0,
\]
and there is $\theta'>0$ such that, almost surely for $N$ large, the conditional probability given $X_N$ is at most $e^{-\theta'N}$. For Poisson sprinklings of intensity $\nu\rho$ and scales $\varepsilon_\nu\to0$ with $\nu\varepsilon_\nu^D/\ln\nu\to\infty$, the first statement holds as $\nu\to\infty$, and the conditional probability given the sprinkling is at most $e^{-\theta'\nu}$ with probability tending to one.
\end{theorem}

Here $d_H$ is the Hausdorff distance between the closures, equal to $+\infty$ when exactly one of the two sets is empty. The supremum over $h$ is measurable. For given $N$, $\hat L_{h,\varepsilon}$ depends on $h$ only through $\lfloor hN\rfloor$. The graph $\Lambda_h$ is continuous in $h$, by Proposition~\ref{prop:regfronts}(c) and $\tau^*_\#\mu=\mathrm{Leb}$. And whether $\hat L_{h,\varepsilon}$ meets a small ball is decided by the extrema, on closed balls of a countable base, of a continuous function: twice the numerator of the smoothed field minus its denominator.

In the Poisson case no almost sure statement is made, because the sprinklings of different intensities are not coupled. One conditions on the number $n$ of points, for which $n/\nu\to1$ in probability, and applies the theorem along sequences $n(\nu)$ with $n(\nu)/\nu\to1$.

The second alternative contains the causal diamonds of Minkowski space in every dimension and of curved spacetimes, whose faces are null. On the flat diamond, Corollary~10.2 of~\cite{ArtA} already gives the exponential uniform convergence of the raw fronts; Theorem~\ref{thm:regleaves} adds the smoothed leaves of Al-Jiddah, on every region of setting (Conv$_S$) that satisfies one of the two alternatives.

\begin{proof}
Hausdorff convergence needs two inclusions. To locate the points of the smoothed leaf, the short fibers can be ignored, since an entire short fiber is close to the limiting front. To find a point of the smoothed leaf near a given point of the front, we need room on both sides for the fraction $\chi_{h,\varepsilon}$ to cross $\frac12$; Lemma~\ref{lem:goodmod} lets us move to a nearby fiber with that room.

This is the proof of Theorem~7.4 and Corollary~7.5 of~\cite{ArtA}, with Proposition~\ref{prop:regfronts} for Lemma~6.10, Proposition~\ref{prop:noopen} and Lemma~\ref{lem:goodmod} for Lemma~7.3 (under the second alternative, by Corollary~\ref{cor:nullN}), and one change in the covering step. Let $O_r=\{G-H\ge r\}$. The event of~\cite{ArtA} that \emph{every} ball of radius $\varepsilon/2$ meets $X_N$ fails at thin cusps; we only ask it for balls centered over $O_{r/2}$. These contain chart boxes of volume $\ge c_r\varepsilon^D$, so an $\varepsilon/4$-net and Borel--Cantelli give the event almost surely for $N$ large, for all rational $r$. Over $O_r$ the kernel denominator is positive and the band argument of~\cite{ArtA} puts $\hat L_{h,\varepsilon}$ within $C(\eta_1+\varepsilon)$ of $\Lambda_h$ on the event that the rank fronts are $\eta_1$-close. Over $O\setminus O_r$ the fibers have height $<r$, so every point lies within $Cr$ of every $\Lambda_h$. The reverse inclusion is checked over $\mathrm{Good}(r')$, $r'=\max(r,\eta_1+2C\varepsilon)$, where $\chi_{h,\varepsilon}$ passes continuously from $1$ to $0$ along a vertical segment in $\cR$, and extended to $O$ by Lemma~\ref{lem:goodmod} and the Lipschitz bound on $G_h$. Choosing $r$ and $\eta_1$, then $N$, concludes; the quenched bound follows as in Corollary~7.5 of~\cite{ArtA}.
\end{proof}

\begin{proposition}[Uniform labels and ranks near faces of zero trace]\label{prop:facelabels}
In setting (Conv$_S$), let $K\subset\partial_-\cR$ be compact with $a=0$ on $K$. For every $\eta>0$ there are a neighborhood $V$ of $K$ and $\theta>0$ such that, almost surely for $N$ large, $P\big(\sup_{y\in X_N\cap V}|\tau_\lambda(y)-\tau^*(y)|>2\eta\mid X_N\big)\le e^{-\theta N}$, and likewise for ranks. The same holds dually where $b=1$.
\end{proposition}

\begin{proof}
For $P\in K$ pick $z_P$ above $P$ with $\tau^*(z_P)<\eta$ and a closed ball $\bar B_P\subset\cR$ with $P\lhd b\lhd z_P$ for $b\in\bar B_P$; the set $V_P$ of points $\lhd$ every point of $\bar B_P$ is an open neighborhood of $P$. Cover $K$ by finitely many $V_{P_i}$. For $y\in X_N\cap V_{P_i}$, monotonicity of the label profile gives $\tau_\lambda(y)\le\eta+\|\tau_\lambda-\tau^*\|_{L^1(\mu)}/(w_{\min}\min_i\mathrm{vol}B_{P_i})$, while $0\le\tau^*(y)\le\eta$. Theorem~\ref{thm:regions} concludes for labels, and the comparison with uniform order statistics (\cite{ArtA}, proof of Corollary~5.4) for ranks.
\end{proof}

For the flat diamond, Proposition~10.3(a) of~\cite{ArtA} gives uniform ranks on compacts of $\bar\diamond\setminus\Sigma_c$ up to the jump of the upper semicontinuous representative; near faces of zero trace, Proposition~\ref{prop:facelabels} has no jump term.

\subsection{Local volume slicing and Al-Jiddah's conjecture}\label{sec:AJC}

Conjecture~7.1(a) of~\cite{AJ26} concerns a compact region of a time-orientable Lorentzian manifold bounded by two achronal spacelike hypersurfaces, with compact spatial sections. It says that the smoothed leaves of a typical birth order converge to the leaves of the solution of equation~(3.5) of~\cite{AJ26} with a multiplier and the stage constraint. We show below that the constraint forces the multiplier to vanish; the leaves then have the local volume slicing of Theorem~3.1 of~\cite{AJ26}.

Three points of reading are needed. Some causality condition must be added to the statement of the conjecture (the abstract of~\cite{AJ26} does speak of a globally hyperbolic region), since otherwise there may be no classical temporal solution (\cite{ArtA}, \S7.1, gives an example with a closed null curve); we take global hyperbolicity, with Cauchy faces. The boundary that defines the smoothed leaf is taken relative to the region, as in~\cite{ArtA}. And the solution in question is $\tau^*$, with zero multiplier: this is Proposition~5.10(ii) of~\cite{ArtA} on toric sections, and the proof of Corollary~\ref{cor:AJC} gives it on every compact section.

As to previous results, Theorem~7.4 of~\cite{ArtA} proves the convergence to the leaves of $\tau^*$ without assuming that the maximizer is regular, and Corollary~7.7 of~\cite{ArtA} adds the local volume slicing when $\tau^*$ is classical, that is, in the flat case with constant density and for small perturbations of it. The smoothed leaves are those of Section~\ref{sec:smoothleaves}. The convergence of Theorem~7.4~\cite{ArtA} is in the Hausdorff distance of an auxiliary Riemannian metric, in probability jointly over the sprinkling and the birth order, uniformly for $h\in[\eta,1-\eta]$, $0<\eta<\frac12$, along scales with $\varepsilon_N\to0$ and $N\varepsilon_N^D/\ln N\to\infty$. Some lower bound on the scale is needed: if $\varepsilon_N=o(N^{-2/D})$, the kernels of distinct points are disjoint with probability tending to one, and the smoothed leaf has pieces around isolated points. With the theorems of this paper:

\begin{corollary}[Local volume slicing, curved settings]\label{cor:AJC}
In each of the following settings, under the hypotheses of the theorem cited (regularity, density, Cauchy property and spacelikeness of the boundaries), $\tau^*$ is a smooth classical temporal solution of $\operatorname{div}_g(\rho A_g(d\tau))=0$, that is, of (3.5) of~\cite{AJ26} with multiplier $\beta_{\mathrm{AJ}}\equiv0$ (notation of~\cite{ArtA}) for the effective metric $\tilde g=\rho^{2/D}g$. Its leaves are smooth spacelike hypersurfaces, and the local volume slicing $\rho\,\alpha_{\mathrm{lap}}\sqrt{\mathfrak h}=C(x)$ holds, where $\alpha_{\mathrm{lap}}$ is the lapse and $\mathfrak h$ the determinant of the induced metric of $g$, in coordinates adapted to the leaves with zero shift. For a sprinkling with density $\rho$, the smoothed leaves converge to the leaves of $\tau^*$ in the sense of Theorem~7.4 of~\cite{ArtA}. When $\rho$ is constant this is the conclusion of Conjecture~7.1(a) of~\cite{AJ26} in these settings, with the reading explained above, for $g$ itself; otherwise it is a weighted extension of it. The settings are:
\begin{enumerate}
\item dimension $1+1$, every smooth metric and density, between two smooth closed spacelike Cauchy curves (Theorem~\ref{thm:D2}; Lemma~\ref{lem:C0} puts the region in the form $\{F_0\le t\le F_1\}$ of \S4~\cite{ArtA}, and the sprinkling by $\rho\,d\mathrm{vol}$ is intrinsic);
\item dimension $D\ge3$, every smooth metric and density, between two smooth spacelike Cauchy hypersurfaces with compact sections (Theorem~\ref{thm:Q1}).
\end{enumerate}
\end{corollary}

\begin{proof}
In each case $\tau^*$ is classical by the theorem cited, and the argument of Corollary~7.7~\cite{ArtA} applies verbatim: the classical solution is $\tau^*$ by Proposition~\ref{prop:Cal}, the flow of $V=A(d\tau^*)$ preserves the flux measure, which in adapted coordinates with zero shift is $\rho\,\alpha_{\mathrm{lap}}\sqrt{\mathfrak h}=C(x)$, and the convergence of the smoothed leaves is \cite[Theorem~7.4]{ArtA} on toric sections and Corollary~\ref{cor:secfronts} on every compact section.

\emph{The multiplier.} We repeat the argument of~\cite{ArtA}, Proposition~5.10(ii), with the calibration of Proposition~\ref{prop:Cal}, which holds on every compact section. Let $u$ be a classical temporal solution of $\operatorname{div}_g(\rho A_g(du))=c\rho\,\beta(u)$, $c=\pm1$, with $\beta$ continuous on $[0,1]$, $u=0$ and $u=1$ on the two faces, and $u_\#\mu=\mathrm{Leb}$. Put $F(0)=0$, $F'(s)=\exp\bigl(c\int_0^s\beta\bigr)$ and $\tilde u=F(u)/F(1)$. Since $A_g$ is homogeneous of degree $-1$ and $du(A_g(du))=1$,
\[
\operatorname{div}_g(\rho A_g(d\tilde u))=F(1)\,\frac{\rho}{F'(u)}\Bigl(c\,\beta(u)-\frac{F''(u)}{F'(u)}\Bigr)=0 .
\]
So $\tilde u=\tau^*$ by Proposition~\ref{prop:Cal}. Both $u$ and $\tau^*$ have the uniform law under $\mu$, and $F/F(1)$ is increasing, so $F(s)/F(1)=s$. Hence $\beta=0$ and $u=\tau^*$.

This proves the assertion for constant density and its weighted extension, under the conventions stated above. Since $\tau^*$ is classical, the limit leaves are smooth spacelike hypersurfaces, not only achronal Lipschitz graphs.
\end{proof}

\paragraph{Regions.} We return to regions where the limiting front need not be smooth. Without classicality, Theorem~\ref{thm:regleaves} gives the convergence of the smoothed leaves to the graphs $\Lambda_h$ of the fronts of the sublevel sets of $\tau^*$, in the form of Theorem~7.4 of~\cite{ArtA}, on every region of setting (Conv$_S$) of \S\ref{sec:secstate}: for continuous metrics when the faces satisfy (N$\pm$), in particular when they are $C^1$ and uniformly spacelike, whatever the edge, and, when $g\in C^3$ and $\rho\in C^1$ is positive near $\bar\cR$, with no condition on the faces, null faces included. Al-Jiddah states the conjecture between two spacelike hypersurfaces~\cite[\S7.3]{AJ26}; regions with null faces go beyond that formulation. The statement uses the convention of~\cite{ArtA} for the smoothed leaves.

\section{Open problems}\label{sec:open}

The question that motivated this paper, whether $\tau^*$ is classical between spacelike Cauchy hypersurfaces of a curved spacetime and in the causal diamond for $D\ge3$ (left open in~\cite{ArtA}, \S\S5 and~10), is answered by Theorems~\ref{thm:D2}, \ref{thm:Q1} and~\ref{thm:Cdiamond}. The questions that remain are the following.

\begin{problem}[Interior and intermediate versions]\label{prob:interior}
\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item \emph{Interior bounds.} Theorem~\ref{thm:Q1} is global: its truncated moment (\S\ref{sec:Q1K}) uses the whole slab. For smooth data, which interior quantity bounds the tilt of a global maximizer in the interior? One candidate is a margin $c\le\tau^*\le1-c$ on the part of the causal past and future of a neighborhood that lies at a fixed distance from the faces. For general classical local solutions, a bound depending only on the local data and the oscillation is impossible (Proposition~\ref{prop:rough}(a)), but the solutions used there are not restrictions of global maximizers with comparable data on a flat slab (\S\ref{sec:rough}). For $D\ge3$, a local moment of the tilt of order $p>2D$ suffices (Proposition~\ref{prop:interior}).
\item \emph{Causally convex regions.} Let $g$ and $\rho>0$ be smooth. Is $\tau^*$ smooth in the interior of a causally convex region of a curved spacetime (setting (Conv$_S$)), for instance of a curved causal diamond?
\item \emph{H\"older data.} This lies between the two-sided bounds of \S\S\ref{sec:bv} and~\ref{sec:cuthr} and the Lipschitz data of \S\ref{sec:lipschitz}. If $g$ and $\ln\rho$ are only $C^{0,\alpha}$, is $\tau^*\in C^{1,\alpha}$?
\item \emph{Rough faces.} If the faces are only Lipschitz and achronal, is $\tau^*$ still continuous, or smooth in the interior, for smooth $\rho>0$?
\end{enumerate}
\end{problem}

\begin{problem}[Sobolev exponent]\label{prob:bv}
\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item \emph{The exponent.} Let $\Lambda>1$. Is $p^*(\Lambda)=(\sqrt\Lambda+1)/(\sqrt\Lambda-1)$ in Corollary~\ref{cor:bvsOrder}? That is, on the cylinders considered there, does every density of contrast at most $\Lambda$ give $\tau^*\in W^{1,p}_{\mathrm{loc}}$ for all $p<(\sqrt\Lambda+1)/(\sqrt\Lambda-1)$? As $\Lambda\to\infty$ the two asymptotic constants in that corollary differ by a factor $2$; as $\Lambda\downarrow1$, of its two explicit bounds only the upper one tends to infinity.
\item \emph{Singular parts.} Can $D^s\tau^*\ne0$ under the moments~\eqref{eq:bvsMom} with $\frac1\beta+\frac1\gamma>2$, or under a lower bound and polynomial moments of every order? In these cases no superlinear integrability of $d\tau^*$ is guaranteed: each $\omega$ is defeated by some density (Theorem~\ref{thm:bvsNoGain}). With one bound only, from above or from below, the jump part $D^j\tau^*$ can be non-zero (Theorems~\ref{thm:cuJump} and~\ref{thm:cuJumpLow}), but the density of Theorem~\ref{thm:cuJumpLow} is in $L^p$ only for $p<\frac85$. Can $D^c\tau^*\ne0$ under one bound?
\item \emph{Defects.} Do the moments~\eqref{eq:bvsMom} with $\frac1\beta+\frac1\gamma\le2$ exclude a defect, that is, is $S=0$ (Section~\ref{sec:cu5})? The two densities of Theorem~\ref{thm:cu5-7} satisfy them for no $\alpha>0$.
\end{enumerate}
\end{problem}

\begin{problem}[Continuity above the threshold]\label{prob:thr}
\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item \emph{The exponent in low dimension.} For $D=3,4$, find an explicit H\"older exponent in Theorem~\ref{thm:thrHol}.
\item \emph{The critical contrast.} For $D\ge5$, find the critical contrast $K_{\mathrm{disc}}(D)$ of Section~\ref{sec:cuhol}. We know $K(D)\le K_{\mathrm{disc}}(D)<\infty$, with $K(D)$ of Theorem~\ref{thm:thrK}, the upper bound being the (finite, not computed) contrast of the density of Theorem~\ref{thm:thr}(b). A formal computation, in which the test function of Theorem~\ref{thm:thrK} is given the homogeneity $1-n$ instead of $-n$, replaces $2\sqrt{D-1}/D$ in \eqref{eq:Kcond} by $2\sqrt{2(D-2)}/D$. This number is $1$ exactly for $D=4$, where the critical contrast becomes infinite. Is this the exact threshold? Does $K_{\mathrm{disc}}(D)\to1$ as $D\to\infty$? Is $\tau^*$ H\"older continuous when $M/m<K(D)$?
\item \emph{The discontinuity set.} Under (B) and $D\ge5$, is $\dim_{\mathcal H}\operatorname{Disc}\tau^*\le D-4$ always? We know that $\operatorname{Disc}\tau^*$ is a union of null segments with $\mathcal H^{D-1-2\varepsilon}(\operatorname{Disc}\tau^*)=0$ (Theorem~\ref{thm:thrH}), and that its dimension can be any integer from $1$ to $D-4$ (Corollary~\ref{cor:thrH}). In a regular model the annulus count of Theorem~\ref{thm:thr}(a) would exclude families of rays of dimension $D-3$ or more, if the flux and overlap estimates it postulates were available.
\end{enumerate}
\end{problem}

\begin{problem}[Null edges]\label{prob:edges}
\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item \emph{Curved tips.} Does Theorem~\ref{thm:edgeU} hold for curved diamonds and lenses $J^+(p)\cap J^-(q)$, whose faces end at a tip?
\item \emph{Refined profile.} Is there a continuous positive function $\lambda_{\mathsf E}$ on $\mathsf E$ with $\tau^*=G(\lambda_{\mathsf E}a,1-b)+o(L^{-1/2})$? In the flat diamond $\lambda_{\mathsf E}\equiv1$ and, for $D\ge3$, the error has exact order $L^{-1}$ along each fixed level of $G$ other than $\frac12$ (Theorem~\ref{thm:diamondrate}).
\item \emph{Other edges.} Can $\tau^*$ have a positive trace at an edge of codimension $2$ that is not simple, for instance at a re-entrant edge where two null pieces of the past boundary meet, as in $\{t>-|x_1|\}$? There (T1)--(T3) cannot hold together, and other collars are needed. For a re-entrant tip of codimension $D$, Proposition~\ref{prop:tipT} gives a positive trace; in codimension $2$ the question is open. Is the tip-free part of (T3)--(T5) necessary?
\end{enumerate}
\end{problem}

\begin{problem}[Fluctuations]\label{prob:random}
Prove parts (b) and (c) of Conjecture~7.1 of~\cite{AJ26}, on the fluctuations of the smoothed ranks, in the smooth setting of Theorem~\ref{thm:Q1}.
\end{problem}

\begin{problem}[The diamond face constant]\label{prob:faceA}
\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item \emph{The constant.} Compute the constant $A_D$ of Theorem~\ref{thm:faceA}, for instance $A_3$.
\item \emph{The next order.} With $X=-\Phi^{-1}(U)$ and $y=\Phi^{-1}(V^{D-1})$, we expect that there is a number $B_D$ such that, uniformly for $V$ in a compact subset $K$ of $(0,1)$,
\[
\ln\frac{\tau^*_\diamond}{G(U,V^{D-1})}=\tfrac12A_D+\frac{(B_D-A_D)\,y}{2X}+O_K\bigl(X^{-5/4}\bigr)\qquad(U\to0).
\]
Prove it. Is $B_D=A_D$, that is, is the first correction independent of $V$?
\item \emph{Curved faces.} Does a face constant exist on curved compact null faces? The proof uses the exact Gaussian structure of the flat diamond, and on a general face Proposition~\ref{prop:faceF} gives only an upper bound: neither the exact coefficient of $\sqrt L$ nor the convergence of the remainder is known.
\end{enumerate}
\end{problem}

\appendix
\clearpage\phantomsection
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}
\section{An interior tilt bound from one moment}\label{sec:appmoment}
Proposition~\ref{prop:rough}(a) shows that the oscillation of a solution alone gives no interior bound for the tilt. We show that a single moment of the tilt suffices. The notation is that of Section~\ref{sec:Q1}.

\begin{proposition}[Interior tilt estimate from one moment]\label{prop:interior}
Let $D\ge3$, $g$ and $\rho$ smooth, $\rho>0$, and $u\in C^3(\Omega)$ a solution of $\operatorname{div}(\rho A(du))=0$ with $du\in\mathcal C$ on an open set $\Omega$. Let $X$ be a smooth unit future timelike field near $\bar\Omega$, $v=g(n,X)=\cosh\theta$ with $n=(du)^\sharp/\sqrt{q(du)}$, $h$ the Riemannian metric built from $X$ (\S\ref{sec:Q1setting}), and $B_{2r}\Subset\Omega$ a coordinate ball. For every $p>2D$ there is $C$, depending only on $p$, $r$, $D$, bounds on $\bar B_{2r}$ of $g$ and $g^{-1}$ in $C^2$ (equivalently, of $g$ in $C^2$ and of the equivalence between $h$ and the Euclidean metric of the chart), of $X$ in $C^2$ and of $\ln\rho$ in $C^2$, such that
\[\sup_{B_r}v\le C\Bigl(\int_{B_{2r}}v^p\,d\mathrm{vol}\Bigr)^{1/(p-2D)} .\]
\end{proposition}

\begin{proof}
$G$, $U_i$, $b_i$, $\alpha$ are defined in \S\ref{sec:Q1setting}, $Q=\nabla^2\ln\rho-\mathrm{Ric}_g$ in \S\ref{sec:Q1W}, and the tilt identity \eqref{eq:W} is Lemma~\ref{lem:W} (\S\ref{sec:Q1W}); its proof is pointwise and uses only $g(X,X)=1$ and the adapted frame, so it holds on any open set and for any smooth unit future timelike $X$. Use $w=\ln v$ and the frame bounds of \S\ref{sec:Q1setting} (``Fields and frame''): $|b_1|_G\le Cv$, $|b_A|_G\le C$, $|\alpha|_G\le Cv$, $|\beta|_h\le2v|\beta|_G$, $|\beta|_G\le2v|\beta|_h$; and $|Q(n,X/v-n)|\le Cv^2$ from $Q=\nabla^2\ln\rho-\mathrm{Ric}_g$ and $|n|_h^2=2v^2-1$.

\emph{Counting powers.} We lose two powers of $v$ in the energy estimate and two more in converting the gradient to the fixed metric. The Sobolev embedding therefore takes an input exponent $p_\ast$ to $\frac D{D-2}(p_\ast-4)$. The fixed point of this map is $2D$, and this is the threshold.

\emph{Caccioppoli step.} Let $\chi\in C_c^\infty(B_{2r})$, $0\le\chi\le1$, $p_\ast>4$ and $q=p_\ast-2>2$. Test \eqref{eq:W} with $\phi=\chi^2v^q$, $d\phi=q\chi^2v^q\,dw+2\chi v^q\,d\chi$:
\begin{align*}&\int\chi^2v^q\rho\Bigl[v^{-2}|U_1|^2_G+\mathcal T\Bigr]+q\int\rho\chi^2v^q|dw|^2_G\\&=-2\int\rho\chi v^qG(dw,d\chi)+\int\rho G(\alpha,d\phi)\\&\quad-\int\phi\rho\Bigl[v^{-2}G(U_1,b_1)+\sum_AG(U_A,b_A)+Q(n,X/v-n)\Bigr].\end{align*}
Young's inequality absorbs every right-hand term into the left side, up to $C(1+q)^2\int v^{q+2}(\chi^2+|d\chi|^2_h)$:
\begin{itemize}
\item $2\chi v^q|G(dw,d\chi)|\le\frac q4\chi^2v^q|dw|^2_G+\frac4qv^q|d\chi|^2_G$, and $|d\chi|_G^2\le4v^2|d\chi|_h^2$;
\item $|G(\alpha,q\chi^2v^qdw)|\le\frac q4\chi^2v^q|dw|^2_G+Cq\chi^2v^{q+2}$;
\item $|G(\alpha,2\chi v^qd\chi)|\le Cv^{q+2}(\chi^2+|d\chi|_h^2)$;
\item $v^{-2}|G(U_1,b_1)|\le\frac12v^{-2}|U_1|^2_G+C$, and $|G(U_A,b_A)|\le\frac12|U_A|^2_G+C$;
\item $|Q(n,X/v-n)|\le Cv^2$, and $v\ge1$; $\rho$ is removed with its upper and lower bounds.
\end{itemize}

Hence $q\int\chi^2v^q|dw|^2_G\le C(1+q)^2\int v^{q+2}(\chi^2+|d\chi|^2_h)$.

\emph{Sobolev step.} With $m=(p_\ast-4)/2>0$ we have $2m+2=q$ and $|d(v^m)|_h=mv^m|dw|_h\le2mv^{m+1}|dw|_G$, so $\int\chi^2|d(v^m)|^2_h\le4m^2\int\chi^2v^q|dw|^2_G$. The Sobolev inequality for $\chi v^m$ in the chart, with $\kappa=D/(D-2)$, and $2m\le p_\ast$, $v\ge1$, give
\[\Bigl(\int(\chi v^m)^{2\kappa}\Bigr)^{1/\kappa}\le C(1+p_\ast)^3\int v^{p_\ast}(\chi^2+|d\chi|_h^2).\]

\emph{Iteration.} Let $r_j=r(1+2^{-j})$, $\chi_j=1$ on $B_{r_{j+1}}$ with support in $B_{r_j}$, $|d\chi_j|\le C2^j/r$, $p_0=p$, $p_{j+1}=\kappa(p_j-4)$, $A_j=\|v\|_{L^{p_j}(B_{r_j})}$ and $K_j=C^{j+1}(1+p_j)^3$. Then $A_{j+1}^{p_j-4}\le K_jA_j^{p_j}$. Since $p>2D=4\kappa/(\kappa-1)$, $p_j-2D=\kappa^j(p-2D)\to\infty$ geometrically. Iterating,
\[A_J\le A_0^{\kappa^Jp/p_J}\prod_{j=0}^{J-1}K_j^{\kappa^{J-j}/p_J},\qquad\frac{\kappa^{J-j}}{p_J}\le\frac{\kappa^{-j}}{p-2D},\]
and $\ln K_j=O(j+1)$, so the product converges; $\kappa^Jp/p_J\to p/(p-2D)$. Letting $J\to\infty$ gives $\sup_{B_r}v\le C\|v\|_{L^p(B_{2r})}^{p/(p-2D)}$.
\end{proof}

\begin{remark}
(1) The iteration is of the type used by Bartnik and Simon~\cite{BS82}, Theorem~3.5, for the tilt of prescribed mean curvature hypersurfaces. The threshold $2D$ is that of the method; its optimality is not known. (2) Proposition~\ref{prop:interior} is an a priori estimate for classical solutions, and its point is uniformity. It controls the direction of $du$, not its size: in flat space with $\rho$ constant and $X=\partial_t$, the solutions $u_c=ct$, $c>0$, all have $v=1$ while $du(X)=c$ is arbitrary. To turn it into a regularity statement for $\tau^*$ one needs, besides, an approximation scheme with uniform moments and a control of $f=du(X)$ and $1/f$. (3) It is thus a conditional partial answer to Problem~\ref{prob:interior}(a). Proposition~\ref{prop:rough}(a) shows that some input beyond oscillation is needed, and Proposition~\ref{prop:rough}(c) that for rough densities no Lipschitz bound holds in general.
\end{remark}

\section{Densities that attain the gradient modulus}\label{sec:appmodulus}
We construct the densities announced in \S\ref{sec:Oopt}, one with a kink that starts at an interior point and one with a kink on a face. In both cases the solution is prescribed first, and the density is recovered by transport along characteristics.

\subsection{A kink in the interior}

We prove Proposition~\ref{prop:O}.

\emph{The candidate.} Work in \((t,x)\) with \(x=x_1\), and take functions independent of \(x_2,\dots\); for such functions on the flat product, the equation is the two-dimensional one. Let \(s=t-\frac12\) and \(R^2=s^2+x^2\). Let \(\chi(R)\) be smooth and radial, with \(\chi=1\) for \(R\le r_1\) and \(\chi=0\) for \(R\ge2r_1\), where \(r_1<\frac18\). Put \[u=t+\varepsilon\,\chi(R)\,(s^2-x^2)\log R .\]
We need two features of this candidate: its differential stays uniformly timelike, and the restriction of \(u_t\) to the axis already has the claimed logarithmic modulus. The function \(u\) is \(C^\infty\) off the origin, \(u=t\) near the faces, and
\[|D(u-t)|\le C\varepsilon R\log(e/R),\qquad|D^2u|\le C\varepsilon(1+|\log R|),\qquad|D^3u|\le C\varepsilon/R .\]
So \(u\in C^1\cap W^{2,s}\), and for \(\varepsilon\le\varepsilon_0\), \(|u_x|\le\frac12u_t\) and \(u_t\in[\frac12,2]\): \(du\) lies in a fixed compact subset of the cone. Moreover \(u\) is even in \(x\), so \(u_x(t,0)=0\), and on the axis \(u_t-1=\varepsilon(2s\log|s|+s)\) for \(|s|\le r_1\) (value \(0\) at \(s=0\)).

\emph{The density.} The equation \(\partial_t(\rho u_t/q)-\partial_x(\rho u_x/q)=0\), with \(q=u_t^2-u_x^2\), is equivalent to the exact transport identity \[r_t+b\,r_x=H,\qquad b=-\frac{u_x}{u_t},\quad H=\frac{(u_t^2+u_x^2)(u_{tt}+u_{xx})-4u_tu_xu_{tx}}{q\,u_t},\qquad r=\ln\rho .\]
Near the origin, where \(\chi=1\), \(\Delta[(s^2-x^2)\log R]=4(s^2-x^2)/R^2\), and \[H=H_0+E,\quad H_0=4\varepsilon\frac{s^2-x^2}{R^2},\quad|E|\le C\varepsilon^2R\log^2(e/R),\quad|\partial_xE|\le C\varepsilon^2\log^2(e/R).\] These follow from \(u_t-1,u_x=O(\varepsilon R\log(e/R))\), \(D^2u=O(\varepsilon\log(e/R))\) and \(D^3u=O(\varepsilon/R)\). Away from the origin \(H\) is smooth, and \(H=0\) where \(\chi=0\). Since \(u\) is even in \(x\), \(b\) is odd and \(H\) is even. So \(b(t,0)=0\), and for a.e. \(t\), \(|\partial_xb(t,x)|\le C\varepsilon(1+|\log R|)\le C\varepsilon(1+|\log|s||)=:\ell(t)\), with \(\int_0^1\ell\le C\varepsilon\).

\emph{Characteristics.} We solve with \(r(0,\cdot)=0\) along the characteristics \(\dot X=b(t,X)\), \(X(0)=x_0\), on the lift to \(\mathbb R\) of the circle. The field \(b\) is continuous, and Lipschitz in \(x\) with the integrable constant \(\ell(t)\). So the flow \(\Phi_t\) exists, is unique, and is bi-Lipschitz with constants \(e^{\pm\Lambda}\), \(\Lambda=\int\ell\le C\varepsilon\). The axis is invariant, so \(e^{-\Lambda}|x_0|\le|X(t;x_0)|\le e^\Lambda|x_0|\). Put \(r(t,X(t;x_0))=\int_0^tH(\sigma,X(\sigma;x_0))\,d\sigma\).

\emph{\(r\) is Lipschitz.} For \(x_0\ne0\) (in a fundamental interval \((-\frac12,\frac12]\) of the period) the trajectory avoids the origin. Using \(|\partial_xH_0|=16\varepsilon|x|s^2/R^4\le16\varepsilon|x|/R^2\) and \(|X|\ge e^{-\Lambda}|x_0|\), \begin{multline*}|\partial_{x_0}r(t,X(t;x_0))|\le e^\Lambda\int_0^1|\partial_xH(\sigma,X(\sigma))|\,d\sigma\\\le e^\Lambda\Bigl(C+16\varepsilon e^\Lambda|x_0|\int_{\mathbb R}\frac{d\sigma}{(\sigma-\frac12)^2+e^{-2\Lambda}x_0^2}+C\varepsilon^2\int_0^1\log^2\frac e{|\sigma-\frac12|}d\sigma\Bigr).\end{multline*} The middle term equals \(16\pi\varepsilon e^{2\Lambda}\), so the bound is uniform in \(x_0\). At \(x_0=0\), \(r(t,\Phi_t(\cdot))\) is continuous, by dominated convergence (\(H\) is bounded and continuous off the origin). So it is Lipschitz on \(\mathbb T\), with a constant independent of \(t\), and since \(\Phi_t\) is bi-Lipschitz, \(r(t,\cdot)\) is Lipschitz, with the same kind of constant. In \(t\), \(|r(t,x)-r(t',x)|\le\|H\|_\infty|t-t'|+\mathrm{Lip}_x(r)\|b\|_\infty|t-t'|\). So \(r\in W^{1,\infty}\). Moreover \(r\) is smooth off the forward trajectory of the origin, which is \(\{x=0,\ t\ge\frac12\}\) because the axis is invariant.

\begin{lemma}[The kink]\label{lem:Okink} For \(t>\frac12\), \[\partial_xr(t,0^\pm)=\mp8\pi\varepsilon\,\frac{J(\frac12)}{J(t)},\qquad J(t)=\exp\int_0^tb_x(\sigma,0)\,d\sigma=1+O(\varepsilon).\] So \(\rho\) is Lipschitz but not \(C^1\).
\end{lemma}

\emph{Proof of Lemma~\ref{lem:Okink}.} Let \(t_*=\frac12\) and \(t>t_*\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{Variational equation.} \(\partial_{x_0}X(t;x_0)=\exp\int_0^tb_x(\sigma,X(\sigma;x_0))d\sigma\to J(t)\) as \(x_0\to0\). This holds by dominated convergence: \(b_x\) is continuous off the origin, with integrable majorant \(\ell\). Also \(X(t;x_0)/x_0\to J(t)\).
\item
  \emph{Formula off the axis.} Differentiating the definition of \(r\) along the flow, \[r_x(t,X(t;x_0))=\frac1{\partial_{x_0}X(t;x_0)}\int_0^tH_x(\sigma,X(\sigma;x_0))\,\partial_{x_0}X(\sigma;x_0)\,d\sigma .\]
\item
  \emph{The parts of \(H\) other than \(H_0\) contribute nothing in the limit.} On the axis, the smooth part of \(H\) (away from the origin) and \(E\) have \(x\)-derivative \(0\) for \(\sigma\ne t_*\), by parity. \(|E_x|\le C\varepsilon^2\log^2(e/|\sigma-t_*|)\) is an integrable majorant, so by dominated convergence their contributions tend to \(0\) as \(x_0\to0\).
\item
  \emph{The \(H_0\) part.} \(\partial_xH_0=-16\varepsilon s^2x/(s^2+x^2)^2\). Let \(x_0>0\) and change variables at the scale of the characteristic: \(\sigma=t_*+X_*z\), \(X_*=x_0J(t_*)\); for fixed \(z\), \(\sigma\to t_*\) as \(x_0\to0\). By step 1, \(\partial_{x_0}X(\sigma;x_0)\to J(\sigma)\) uniformly in \(\sigma\) (dominated convergence with the majorant \(\ell\)); integrating in \(x_0\), \(X(\sigma;x_0)/x_0\to J(\sigma)\) uniformly in \(\sigma\). Since \(J\) is continuous, \(X(t_*+X_*z;x_0)/X_*\to1\) and \(\partial_{x_0}X(t_*+X_*z;x_0)\to J(t_*)\), uniformly for \(z\) in compact sets. The bi-Lipschitz bounds give the integrable majorant \(Cz^2/(1+z^2)^2\) (after the substitution, the integrand is \(-16\varepsilon\,\partial_{x_0}X\cdot z^2(X/X_*)/(z^2+(X/X_*)^2)^2\)). By dominated convergence the contribution tends to \[-16\varepsilon J(t_*)\int_{\mathbb R}\frac{z^2}{(1+z^2)^2}\,dz=-8\pi\varepsilon J(t_*).\]
\item
  \emph{Conclusion.} Dividing by \(J(t)\) gives the formula for \(0^+\), and \(0^-\) follows by oddness. Since \(\int|b_x(\sigma,0)|d\sigma\le C\varepsilon\), \(J=1+O(\varepsilon)\). 
\end{enumerate}

\emph{\(u=\tau^*\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{The equation a.e.} At every point where \(r\) is differentiable, which is a.e., the chain rule along the characteristic gives \(r_t+br_x=H\).
\item
  \emph{Weak form.} The field \(\mathcal X=\rho A(du)=\rho\nabla u/q\) is continuous and in \(W^{1,s}_{\mathrm{loc}}\), since \(\rho\) is Lipschitz and \(D^2u\in L^s\). Its a.e. divergence is \(\rho q^{-1}u_t(r_t+br_x-H)=0\). So \(\operatorname{div}\mathcal X=0\) in \(\mathcal D'\), with no concentrated term.
\item
  \emph{Calibration.} Normalize \(\rho\) by a constant factor. Proposition~\ref{prop:Cal} (\(g\) smooth, \(\rho\) continuous and positive, \(u\in C^1\), \(du\) timelike, traces \(0,1\)) gives \(u=\tau^*\). 
\end{enumerate}

\emph{Remarks.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The construction is of inverse type, like Proposition~\ref{prop:rough}(c): choose the candidate, then find the density by transport.
\item
  The singular set \(\mathcal S\) of \(\rho\) reaches the upper face, but \(\tau^*\) equals \(t\) near both faces: the gradient of \(\tau^*\) attains the modulus at \(\mathcal S_u=\{t=\frac12,\ x_1=0\}\), in the interior. Proposition~\ref{prop:Of} gives an example where it is attained on a face.
\end{enumerate}

\subsection{A kink on a face}
\begin{proof}[Proof of Proposition~\ref{prop:Of}]
We modify the logarithmic profile so that it vanishes on the face while its normal derivative retains the sharp modulus. As before, take functions of $(t,x)$, $x=x_1$. Let $R^2=t^2+x^2$, let $\chi=\chi(R)$ be smooth with $\chi=1$ for $R\le r_1$ and $\chi=0$ for $R\ge2r_1$, $r_1<\frac18$, and put
\[
P=tx\log R-\frac{2tx^3}{3R^2},\qquad u=t+\varepsilon\chi P .
\]
The first term alone gives the modulus; the second, homogeneous of degree $2$, is the correction announced in Section~\ref{sec:lipschitz}. Then $u=0$ on $\{t=0\}$, $u=t$ near $\{t=1\}$, and $\partial_tP(0,x)=x\log|x|-\frac23x$. A direct computation gives
\begin{equation}\label{eq:OfP}
\Delta P=\frac{8tx^3}{R^4},\qquad\partial_x\Delta P=\frac{8tx^2(3t^2-x^2)}{R^6},\qquad|\partial_x\Delta P|\le\frac{24\,tx^2}{R^4}.
\end{equation}
Since $P$ is $tx\log R$ plus a function homogeneous of degree $2$ and smooth off the origin, $|D(u-t)|\le C\varepsilon R\log(e/R)$, $|D^2u|\le C\varepsilon\log(e/R)$ and $|D^3u|\le C\varepsilon/R$ for $R\le1$. For $\varepsilon$ small, $du$ lies in a fixed compact subset of the cone, and $u\in C^1\cap W^{2,s}$ for all $s<\infty$, up to the faces.

\emph{Transport.} We look for $r=\ln\rho$ with $r(0,\cdot)=0$ and $r_t+br_x=H$, where $b=-u_x/u_t$ and $H$ are as in the proof of Proposition~\ref{prop:O}. For $R\le r_1$ we have $H=\varepsilon\Delta P+E$ with $|\partial_xE|\le C\varepsilon^2\log^2(e/R)$, because $\Delta P$ is bounded, $|\partial_x\Delta P|\le C/R$, $u_t-1$ and $u_x$ are $O(\varepsilon R\log(e/R))$ and $D^2u=O(\varepsilon\log(e/R))$. For $R\ge r_1$, $H$ is smooth, and $H$ is bounded everywhere.

\emph{Characteristics.} The field $b$ is continuous, $|b|\le\frac12$, $|b(t,0)|\le C\varepsilon t\log(e/t)$ and $|b_x|\le C\varepsilon\log(e/t)$, which is integrable in $t$. So the flow $X(t;x_0)$, $X(0;x_0)=x_0$, exists and is bi-Lipschitz in $x_0$, with constants $1+O(\varepsilon)$. The axis is no longer invariant. However, for $|x_0|\le\frac12$ (one period), Gronwall's lemma and $|\dot X|\le\frac12$ give
\begin{equation}\label{eq:OfX}
|X|\le C\bigl(|x_0|+\varepsilon t^2\log(e/t)\bigr),\qquad t^2+X^2\ge c\,(t^2+x_0^2):
\end{equation}
for the second bound, $|X|\ge|x_0|/2$ if $t\le|x_0|$, and $t^2\ge\frac12(t^2+x_0^2)$ otherwise. (The perturbation lives in $t\le2r_1<\frac14$, where $|X-x_0|<\frac18$, so the trajectory does not come near the other periods of the origin.) In particular a trajectory with $x_0\ne0$ avoids the origin.

\emph{$r$ is Lipschitz.} Define $r(t,X(t;x_0))=\int_0^tH(\sigma,X(\sigma;x_0))\,d\sigma$. By \eqref{eq:OfP} and \eqref{eq:OfX}, along a trajectory with $x_0\neq0$,
\[
|\partial_x\Delta P|(\sigma,X)\le C\,\frac{\sigma x_0^2}{(\sigma^2+x_0^2)^2}+C\varepsilon^2\sigma\log^2(e/\sigma),
\]
and the first term has integral at most $C/2$ over $\sigma\in(0,\infty)$. The contributions of $E$ and of the region $R\ge r_1$ are bounded as well, so $\int_0^1|\partial_xH(\sigma,X(\sigma;x_0))|\,d\sigma\le C\varepsilon$, uniformly in $x_0\ne0$. Since $H$ is bounded and continuous off the origin, $x_0\mapsto r(t,X(t;x_0))$ is continuous at $x_0=0$ by dominated convergence. Hence it is Lipschitz, uniformly in $t$; as the flow is bi-Lipschitz, $r(t,\cdot)$ is Lipschitz, and the Lipschitz bound in $t$ follows as in the proof of Proposition~\ref{prop:O}, from the boundedness of $H$ and $b$. So $\ln\rho\in W^{1,\infty}$, and $r_t+br_x=H$ at every point where $r$ is differentiable, that is almost everywhere.

\emph{$u=\tau^*$.} The three steps under this heading in the proof of Proposition~\ref{prop:O} use only that $u\in C^1\cap W^{2,s}$ with $du$ in a compact subset of the cone, the transport equation almost everywhere, the Lipschitz bound on $r$, and the traces $0,1$. They apply without change.

\emph{Regularity of $r$.} As in Lemma~\ref{lem:Okink} we follow the derivative along trajectories that approach the singular one. Here the leading term $\partial_x\Delta P$ is even in $x$, so its concentrated contribution has the same sign on both sides, and no kink forms along the curve. The remaining discontinuity is at the initial point of the trajectory. Let $\Xi(t)=X(t;0)$. Off the origin and off the curve $\{x=\Xi(t)\}$, $r$ is $C^1$, since $H$ and $b$ are smooth off the origin. It remains to cross the curve at times $t>0$. Let $x_0\to0^\pm$ in
\[
\partial_{x_0}\bigl[r(t,X(t;x_0))\bigr]=\int_0^t\partial_xH(\sigma,X(\sigma;x_0))\,\partial_{x_0}X(\sigma;x_0)\,d\sigma .
\]
Split at $\sigma=|x_0|^{1/2}$. On $\{\sigma>|x_0|^{1/2}\}$ the majorant above is $C\sigma x_0^2/(\sigma^2+x_0^2)^2$, of integral $O(|x_0|)$, plus a fixed integrable function; so this part converges to $\int_0^t\partial_xH(\sigma,\Xi(\sigma))\,\partial_{x_0}X(\sigma;0)\,d\sigma$, the same limit on both sides. On $\{\sigma<|x_0|^{1/2}\}$ put $\sigma=|x_0|z$: by \eqref{eq:OfX} and $|b_x|\le C\varepsilon\log(e/t)$, $X/x_0\to1$ and $\partial_{x_0}X\to1$ for fixed $z$, the terms bounded by $\log^2(e/\sigma)$ contribute $o(1)$, and the rest converges, by dominated convergence, to
\[
\varepsilon\int_0^\infty\frac{8z(3z^2-1)}{(1+z^2)^3}\,dz=4\varepsilon ,
\]
again on both sides, because $\partial_x\Delta P$ is even in $x$. So $\partial_{x_0}[r(t,X)]$ extends continuously across $x_0=0$, locally uniformly in $t>0$, and $r$ is $C^1$ there. At the origin itself $r_x$ is discontinuous: it is $0$ on the face and tends to $4\varepsilon$ along the curve as $t\to0^+$.
\end{proof}

\section{Corner exponents for Lipschitz faces}\label{sec:gr8}
We compute the homogeneous solutions in a sector and prove the four examples stated in Section~\ref{sec:graphs} (Propositions~\ref{prop:grK}--\ref{prop:grNp}).

Flat \(1+1\), \(\rho\equiv1\). The equation \(\operatorname{div}(\nabla u/q(du))=0\), \(q=u_t^2-u_x^2\), is equivalent to \[(u_t^2+u_x^2)(u_{tt}+u_{xx})-4u_tu_xu_{tx}=0.\] In polar coordinates \(t=r\cos\theta\), \(x=r\sin\theta\) we look for solutions \(W=r^\beta H(\theta)\), \(H(0)=1\), \(H\) even, \(0<\beta<2\), \(\beta\ne1\).

\emph{Heuristics and credit.} To first order the operator is the Laplacian in \((t,x)\) at \(du\approx dt\) (the Hessian of \(\ln\sqrt q\) at \(dt\) is \(-\mathrm{Id}\) in \(1+1\)), and \(1-\beta\approx\frac2\pi m\) matches the Laplace exponent \(\pi/(\pi+2\arctan m)\) of a corner of opening \(\pi+2\arctan m\)~\cite{Kon67,Gri85} at first order only: for the Laplacian the \(m^2\) term does not vanish, whereas here \(1-\beta(m)\) is odd in \(m\). Homogeneous solutions \(r^\beta H(\theta)\) at corners are classical for quasilinear operators (see~\cite{LS23} and the references there; \cite[eq.~(1.5)]{LS23} gives algebraic exponents for the \(p\)-Laplacian). The symmetry \(\beta\leftrightarrow2-\beta\) is the Lorentzian counterpart, at \(p=0\), of the stream-function duality \(p\leftrightarrow p/(p-1)\), established for \(p>1\) by Aronsson and Lindqvist~\cite[Theorem~4]{AL88}; the map \(p\mapsto p/(p-1)\) fixes \(p=0\). With \(\psi_t=u_x/q\), \(\psi_x=u_t/q\) (which exists exactly when \(u\) solves the equation), \(\psi(x,t)\) solves it again, with degree \(2-\beta\). This is not used in the proofs: the formula of Lemma~\ref{lem:gr8-1} proves the symmetry directly.

\begin{lemma}[Homogeneous solutions in a sector]\label{lem:gr8-1} Put \(e=1-\beta\in(-1,1)\setminus\{0\}\). There is \(\theta_\beta\), in \((\pi/2,3\pi/4)\) if \(e>0\) and in \((0,\pi/2)\) if \(e<0\), such that \(H>0\) on \((-\theta_\beta,\theta_\beta)\), \(H(\pm\theta_\beta)=0\), and \(W\) is a smooth temporal solution in the sector \(S_\beta=\{t>-m_\beta|x|\}\), continuous on \(\bar S_\beta\) and zero on \(\partial S_\beta\), where \(m_\beta=-\cot\theta_\beta\) is given by \[m_\beta=\tanh\frac{\pi e}{2\sqrt{1-e^2}} .\] Hence \(\beta\mapsto m_\beta\) is a smooth strictly decreasing bijection of \((0,2)\) onto \((-1,1)\), \(m_{2-\beta}=-m_\beta\), and its inverse is \(\beta(m)=1-2\operatorname{artanh}m/\sqrt{\pi^2+4\operatorname{artanh}^2m}\), with \(1-\beta(m)=\frac2\pi m+\bigl(\frac2{3\pi}-\frac4{\pi^3}\bigr)m^3+O(m^5)\) and \(m_\beta=\frac\pi2e+\bigl(\frac\pi4-\frac{\pi^3}{24}\bigr)e^3+O(e^5)\). \end{lemma}

\begin{proof} \emph{Reduction.} With \(R=W_x/W_t\) and \(g_1=\partial_\theta\ln W_t\) at fixed \(r\), homogeneity of degree \(\beta-1\) of \(W_t\) and the symmetry of mixed derivatives give \(g_1=\frac{(\beta-1)(RC-S)-SR'}{C+RS}\) (\(C=\cos\theta\), \(S=\sin\theta\)); substituted in the equation, the reduced numerator is \((\beta-1)(1-R^2)^2+R'[(C+RS)^2+(S+RC)^2]\). Hence \begin{gather*}R'=\frac{e(1-R^2)^2}{(C+RS)^2+(S+RC)^2},\quad R(0)=0,\qquad\frac{H'}H=\beta\frac{-S+RC}{C+RS},\\ W_t=\frac{\beta r^{\beta-1}H}{C+RS},\qquad W_x=RW_t .\end{gather*} \(R\) is odd and \(W\) even in \(\theta\).

\emph{Integration.} We need the value of \(R\) at the first zero of \(C+RS\). Passing to \(z=\operatorname{artanh}R\), and then to \(Y\) below, turns this moving endpoint into \(Y=1\), with initial value \(Y=-1\). With \(z=\operatorname{artanh}R\), \(\frac{d\theta}{dz}=\frac{\cosh2z+\sinh2z\sin2\theta}{e}\). Put \(T_1=\tan(\theta-\pi/4)\) and \(Y=e^{-2z}T_1\); then \[\frac{dY}{dz}=\frac{(Y-e)^2+1-e^2}{e}.\] At \(\theta=0\), \(Y=-1\); and \(C+RS=0\) if and only if \(Y=1\). As long as \(|R|<1\) and \(\theta<3\pi/4\), \(\theta\), \(z\) and \(Y\) are smooth functions of each other, with \(dY/dz\) of the sign of \(e\) and \(dz/d\theta\) of the sign of \(e\), so \(Y\) increases with \(\theta\). Integrating from \(Y=-1\) to \(Y=1\), \begin{align*}
z_\beta&=e\int_{-1}^1\frac{dY}{(Y-e)^2+1-e^2}\\ &=\frac{e}{\sqrt{1-e^2}}\Bigl[\arctan\frac{1-e}{\sqrt{1-e^2}}+\arctan\frac{1+e}{\sqrt{1-e^2}}\Bigr]=\frac{\pi e}{2\sqrt{1-e^2}},
\end{align*} the two arctangents having positive arguments with product \(1\). So \(z\) stays finite (\(|R|<1\)) up to the first zero \(\theta_\beta\) of \(D_0=C+RS\), \(T_1\) stays finite (so \(\theta_\beta<3\pi/4\)), \(\theta_\beta>\pi/2\) if and only if \(R(\theta_\beta)>0\) if and only if \(e>0\), and \(m_\beta=R(\theta_\beta)=\tanh z_\beta\).

\emph{Zero of \(H\).} At \(\theta_\beta\), \(R'=(1-\beta)/S^2\), \(D_0'=-\beta/S\), and \(\beta(-S+RC)=-\beta/S\), so \(H'/H\) has a simple pole of residue \(+1\) and \(H\) vanishes linearly; \(H>0\) before. \(W_t>0\) (since \(D_0>0\) before \(\theta_\beta\), \(H>0\)) and \(|R|<1\): \(W\) is temporal; it is continuous at the vertex with value \(0\) since \(\beta>0\).

\emph{The rest} follows from the formula: \(z_\beta\) is a smooth odd strictly increasing function of \(e\), \(\tanh\) is strictly increasing and odd. 

\emph{Scope of the statement.} Lemma~\ref{lem:gr8-1} classifies the even positive profiles (\(R(0)=0\) and \(H(0)=1\) fix the solution of the system); at \(\beta=1\) the solution is \(W=t\) on the half-plane. Only existence is used in Propositions~\ref{prop:grK}--\ref{prop:grNp}. \end{proof}

\begin{lemma}[\(H\le1\)]\label{lem:gr8-2} For every \(\beta\in(0,2)\), \(H_\beta\) is strictly decreasing on \((0,\theta_\beta)\), so \(0<H_\beta\le H_\beta(0)=1\). \end{lemma}

\begin{proof} \(H'/H=\beta(RC-S)/D_0\) with \(D_0>0\) on \((0,\theta_\beta)\). If \(e=0\), that is \(\beta=1\), \(H=\cos\theta\). If \(e<0\): \(R<0\) and \(\theta_\beta<\pi/2\), so \(RC-S<0\). If \(e>0\): on \([\pi/2,\theta_\beta)\), \(C\le0<R\) and \(S>0\), so \(RC-S<0\). On \((0,\pi/2)\), \(R<\tan\theta\): \(R(0)=0\) and \(R'(0)=e<1\); at a first point where \(R=\tan\theta\) one would have \(C+RS=1/C\), \(S+RC=2S\), \(1-R^2=\cos2\theta/C^2\), hence \(R'=e\cos^22\theta/(C^2(1+\sin^22\theta))\le e/C^2<\sec^2\theta=(\tan\theta)'\), impossible. So \(RC-S<0\) on \((0,\theta_\beta)\). \end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:grK}] In this proof and the next three we use the flat coordinate \(t\); a function \(T\) affine in \(t\) gives the faces values in \((0,1)\), as setting (Gr) requires. All graph functions, the approximants \(a_{\pm,j}\) included, are expressed in \(t\): if \(T=\alpha t+b\), then \(a_\pm\) and \(a_{\pm,j}\) stand for \((a_\pm-b)/\alpha\) and \((a_{\pm,j}-b)/\alpha\). On the cylinder \(\mathbb R\times(\mathbb R/\ell\mathbb Z)\), take the upper face \(t=1\) and a lower face, Lipschitz, uniformly spacelike, disjoint from \(t=1\), equal to \(t=-m|x|\) near \(x=0\) and smooth elsewhere, \(m\in(0,1)\). Let \(0<\beta''<\beta(m)<\beta'<1\), so that \(m_{\beta'}<m<m_{\beta''}\) (Lemma~\ref{lem:gr8-1}).

\emph{Lower bound.} The truncated sector \(S'=\{t>-m_{\beta'}|x|\}\cap\{r<r_0\}\) lies in \(\Omega\) except for its vertex; its arc \(\{r=r_0\}\cap\bar S'\) is a compact subset of \(\Omega\) (the sides of \(S'\) lie strictly above the face off the vertex), so \(u_j\ge c\) there for \(j\) large (Lemma~\ref{lem:val}), and \(u_j\ge0=W_{\beta'}\) on the sides. If \(cr_0^{-\beta'}W_{\beta'}-u_j\) (recall \(0<H\le1\), Lemma~\ref{lem:gr8-2}) had a positive maximum on \(\bar S'\), it would be at an interior point (both functions are continuous on \(\bar S'\), the vertex included, where \(W_{\beta'}=0\le u_j\); the vertex lies in \(\Omega_j\)); near that point both gradients are timelike and the difference solves a linear equation with matrix \(\int_0^1-DA\bigl((1-s)du_j+s\,dW\bigr)ds\), uniformly elliptic on a neighborhood of the point by convexity of the open cone and continuity (no ellipticity up to the vertex is needed); the strong maximum principle, propagated over the connected sector, gives a contradiction. So \(u_j\ge c'W_{\beta'}\) on \(S'\), and in the limit \(\tau^*(t,0)\ge c_{\beta'}\,t^{\beta'}\).

\emph{Upper bound.} With \(\varepsilon_j>\|a_{-,j}-a_-\|_\infty\), \(\varepsilon_j\to0\), the shifted wide sector \(\{t+\varepsilon_j>-m_{\beta''}|x|\}\) contains \(\Omega_j\cap\{r<r_0\}\) for \(j\) large (its vertex lies strictly below the approximate face); on the part of the arc in \(\bar\Omega_j\), the strict angular gap with the face gives \(W_{\beta''}(t+\varepsilon_j,x)\ge c'>0\) uniformly for \(j\) large; compare \(u_j\) with \(W_{\beta''}(t+\varepsilon_j,x)/c'\) on \(\Omega_j\cap\{r<r_0\}\) (on the lower face \(u_j=0\), on the arc \(u_j\le1\)). In the limit \(\tau^*(t,0)\le C_{\beta''}\,t^{\beta''}\).

So \(\tau^*(t,0)\to0\) and \(\tau^*(t,0)/t\ge c\,t^{\beta'-1}\to\infty\): \(d\tau^*\) is unbounded near the corner, while \(\cosh\theta\le\Theta\) by Theorem~\ref{thm:grG}(3). In dimension \(D\ge3\), take the product with a flat torus: \(W\) independent of the extra variables solves the \(D\)-dimensional equation, the approximants can be taken invariant, and uniqueness makes \(\tau^*\) invariant. \end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:grKp}] Same construction with the lower face equal to \(t=+m|x|\) near \(0\), \(m\in(0,1)\); the domain near the vertex is the salient sector. By Lemma~\ref{lem:gr8-1}, \(m_{2-\beta(m)}=-m\), i.e.~the solution vanishing on \(t=m|x|\) is \(W_{2-\beta(m)}\), of degree \(2-\beta(m)>1\). For \(2>\beta'>2-\beta(m)>\beta''>1\) we have \(m_{\beta'}<-m<m_{\beta''}\), i.e.~the sector \(\{t>-m_{\beta'}|x|\}\) is narrower than \(\Omega\) near the vertex and \(\{t>-m_{\beta''}|x|\}\) is wider. The two comparisons of the proof of Proposition~\ref{prop:grK} apply word for word (the narrow sector lies in \(\Omega\) except for its vertex, the shifted wide sector contains \(\Omega_j\cap\{r<r_0\}\)). Hence \(c_{\beta'}t^{\beta'}\le\tau^*(t,0)\le C_{\beta''}t^{\beta''}\), and with \(\beta''>1\): \(\tau^*(t,0)/t\to0\). Since \(\tau^*(0,0)=0\) (trace, Proposition~\ref{prop:grH}), the mean value theorem gives points \((t_i,0)\to(0,0)\) with \(\partial_t\tau^*(t_i,0)\to0\); temporality gives \(|d\tau^*|\le\sqrt2\,\partial_t\tau^*\) in the flat frame, so \(d\tau^*(t_i,0)\to0\), inside the cone (tilt \(\le\Theta\)). \end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:grN}] Flat \(1+1\) cylinder, \(\rho=1\), upper face \(t=1\), lower face \(a_-\) equal near \(0\) to \(a_-(x)=-|x|/\sqrt{\ln(1/|x|)}\), \(a_-(0)=0\), smooth off \(0\), uniformly spacelike and disjoint from \(t=1\). \(a_-\) is \(C^1\), \(a_-'(0)=0\), with modulus \(\omega(s)\asymp\omega_0(s):=1/\sqrt{\ln(1/s)}\) (for \(x>0\), \(|a_-'(x)|=L^{-1/2}+\frac12L^{-3/2}\), \(L=\ln(1/x)\), increasing and concave at small scale, which gives the comparability), and \(\int_{e^{-N}}^{e^{-1}}\omega_0(s)\,ds/s=2\sqrt N-2\to\infty\): not Dini. For \(n\) large put \(m_n=1/n\), \(r_n=e^{-n^2}\), \(h_n=r_n/n\), and \(\beta_n=\beta(m_n)\), so \(1-\beta_n=\frac2{\pi n}+O(n^{-3})\).

\emph{Choice of the scales.} The slope \(1/n\) is small, so the sector exponent \(\beta_n\) approaches one. The choice \(r_n=e^{-n^2}\) makes \((1-\beta_n)\ln(1/h_n)\) unbounded all the same, and the shift \(h_n\) places the sector above the graph near the origin.

\emph{The sector lies above the face.} For \(|x|\ge r_n\), \(1/\sqrt{\ln(1/|x|)}\ge1/n\), so \(h_n-m_n|x|>-m_n|x|\ge a_-(x)\); for \(|x|\le r_n\), \(h_n-m_n|x|\ge0\ge a_-(x)\). So \(S_n=\{t-h_n>-m_n|x|\}\cap\{|(t-h_n,x)|<r_0\}\) lies in \(\Omega\), its vertex \((h_n,0)\) included.

\emph{Uniform arcs.} The arcs \(\{|(t-h_n,x)|=r_0\}\cap\bar S_n\) converge to the closed upper half circle of radius \(r_0\) centered at \(0\), whose end points \((0,\pm r_0)\) lie strictly above the face (\(a_-(\pm r_0)<0\)). So for \(n\) large all arcs lie in a fixed compact \(K\subset\Omega\), at positive vertical margin from the faces, and \(u_j\ge c_K>0\) there for \(j\) large (Lemma~\ref{lem:val}). Also \(0<H_{\beta_n}\le1\) (Lemma~\ref{lem:gr8-2}).

\emph{Comparison.} As in the lower bound of Proposition~\ref{prop:grK}, \(u_j\ge\frac{c_K}{2r_0^{\beta_n}}W_{\beta_n}(t-h_n,x)\) on \(S_n\), and in the limit \(\tau^*(2h_n,0)\ge c\,h_n^{\beta_n}\) with \(c\) independent of \(n\). By Proposition~\ref{prop:grH}, \(\tau^*(0,0)=0\) (the point \((0,0)\) is on the lower face, away from contact). On the vertical segment \(\{x=0,\ 0<t<2h_n\}\), \begin{gather*}
\sup\partial_t\tau^*\ge\frac{c\,h_n^{\beta_n}}{2h_n}=\frac c2\exp\bigl((1-\beta_n)\ln(1/h_n)\bigr),\\
(1-\beta_n)\ln(1/h_n)=\frac{2n}\pi+O(\ln n/n)\to\infty.
\end{gather*} So \(\sup|d\tau^*|=\infty\) near \((0,0)\), with neither contact nor corner. \end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:grNp}] Same cylinder, lower face \(a_-(x)=+|x|/\sqrt{\ln(1/|x|)}\) near \(0\) (same modulus as in Proposition~\ref{prop:grN}, not Dini), \(m_n,r_n,h_n,\beta_n\) as in Proposition~\ref{prop:grN}. The shifted sector \(\{t+h_n>m_n|x|\}\) contains \(\bar\Omega\) near the vertex strictly: for \(|x|\ge r_n\), \(a_-(x)\ge m_n|x|>m_n|x|-h_n\); for \(|x|\le r_n\), \(m_n|x|-h_n\le0\le a_-(x)\). By Lemma~\ref{lem:gr8-1}, \(W_{2-\beta_n}(t+h_n,x)\) is a temporal solution in that sector vanishing on its sides. On the arc \(\{|(t+h_n,x)|=r_0\}\cap\bar\Omega\), \(t\) has a positive minimum (at the end points, \(t\approx a_-(\pm r_0)>0\)), so the angles stay in a compact subset of \((-\pi/2,\pi/2)\), where the regular ODE gives \(H_{2-\beta_n}\to\cos\theta\) uniformly; hence \(W_{2-\beta_n}(t+h_n,x)\ge c'>0\) on the arc, uniformly in \(n\). The upper comparison of Proposition~\ref{prop:grK} (with the shift \(\varepsilon_j\) for the approximants; \(u_j=0\) on the lower face, \(u_j\le1\) on the arc) gives \(\tau^*\le W_{2-\beta_n}(t+h_n,x)/c'\), so \[\frac{\tau^*(h_n,0)}{h_n}\le C\,2^{2-\beta_n}h_n^{1-\beta_n}\longrightarrow0.\] With \(\tau^*(0,0)=0\) (Proposition~\ref{prop:grH}) and the mean value theorem as in Proposition~\ref{prop:grKp}, \(d\tau^*\to0\) along a sequence tending to the vertex. \end{proof}

\section{Changes of density with fixed leaves}\label{sec:cu7}
Two densities may have the same leaves and different clocks. This appendix, which completes Section~\ref{sec:current} and is not used elsewhere, describes when. The setting and the notation are those of that section: $\mu=\rho\,d\mathrm{vol}_g$, $p=\nabla\tau^*_\rho$, $A=A(p)$, $\mathscr J$ is the set of causal currents of Definition~\ref{def:cuJ}, $X_\gamma$ and $\Pi$ are the trajectories and their law (Theorem~\ref{thm:cuR}), and $\mu_h$ are the leaf laws (Proposition~\ref{prop:cu5-6}).

In the classical case (Corollary~\ref{prop:leaves}(a)), preserving the leaves amounts to factoring the density ratio into a function of the level and a function of the flow line; only the first factor relabels the leaves. In BV we first average the ratio on each leaf, then divide by this average and test the remaining factor by calibration.

\begin{proposition}[Leaves in BV]\label{prop:cu6-3} Let \(\rho>0\) a.e., and \(\sigma=w\mu\) a probability with \(0<c\le w\le C\) (Borel versions of \(w\) and of the conditional densities are fixed). Let \(a_0(h)=\int w\,d\mu_h\) (that is, \(E_\mu[w\mid\tau^*_\rho=h]\)), \(\phi_0(h)=\int_0^ha_0\) and \(r=w/a_0(\tau^*_\rho)\). (a) \emph{Factorization.} Suppose that for some optimal current of \(\mu\), with its decomposition, \(w(X_\gamma(h))=a(h)b(\gamma)\) for \(dh\,d\Pi\)-a.e. \((h,\gamma)\), with \(a,b\) positive and bounded, \(\int a=1\) and \(\int b\,d\Pi=1\). Then \(a=a_0\) a.e. and \(\tau^*_\sigma=\phi_0\circ\tau^*_\rho\). (b) \emph{Exact criterion.} The following are equivalent: (i) \(\tau^*_\sigma=\psi\circ\tau^*_\rho\) \(\mu\)-a.e. for some Borel \(\psi\); (ii) \(\tau^*_\sigma=\phi_0\circ\tau^*_\rho\); (iii) some \(J'\in\mathscr J\) has \(J'_{\mathrm{ac}}=rA\mu\); (iv) \(\tau^*_{r\mu}=\tau^*_\rho\). (c) \(\tau^*_\sigma=\tau^*_\rho\) if and only if some \(J'\in\mathscr J\) has \(J'_{\mathrm{ac}}=wA\mu\). \end{proposition}

\begin{proof}(a) Put \(J'=\int b(\gamma)\llbracket \gamma\rrbracket{}\,d\Pi\in\mathscr J\) (its boundary \(\int b\,(\delta_{\gamma(1)}-\delta_{\gamma(0)})\,d\Pi\) is a difference of probabilities). On \(G\), \(\dot\gamma\,dr=A\,dh\), so \(J'|_G(\xi)=\iint b(\gamma)\,\xi(A)(X_\gamma(h))\,dh\,d\Pi\). Moreover, for a.e. \(h\), \(a_0(h)=\int w(X_\gamma(h))\,d\Pi=a(h)\), so \(r(X_\gamma(h))=b(\gamma)\) for \(dh\,d\Pi\)-a.e. \((h,\gamma)\), hence \(J'|_G=rA\mu\); and \(J'|_{G^c}\perp\mu\). Then (iii) holds, and (iii)\(\Rightarrow\)(ii) below concludes. (i)\(\Rightarrow\)(ii): along arcs, \(\psi\) agrees a.e. with a non-decreasing function, so we may take \(\psi\) non-decreasing. A.e., \(\nabla(\psi\circ\tau^*_\rho)=\psi'(\tau^*_\rho)p\): the chain rule at points of \(G\) where \(\psi\) is differentiable at \(\bar s(x)\), the exceptional set being \(\mu\)-null since \(\bar s_\#\mu=\mathrm{Leb}\). Hence \(\mathcal S_\sigma[\psi\circ\tau^*_\rho]=\int_0^1a_0\ln\psi'\,dh+\mathrm{const}\), with \(\int\psi'\le1\). Gibbs' inequality gives the unique maximizer \(\psi'=a_0\), with \(\psi\) absolutely continuous from \(0\) to \(1\). (ii)\(\Rightarrow\)(iii): the optimal current of \(\sigma\) has a.c. part \(A(a_0(\tau^*_\rho)p)\,\sigma=rA\mu\). (iii)\(\Rightarrow\)(ii): Theorem~\ref{thm:cuD}(iv) for \(\sigma\) and the candidate \(\phi_0\circ\tau^*_\rho\), whose gradient is \(a_0(\tau^*_\rho)p\). (iii)\(\Leftrightarrow\)(iv): \(r\mu\) is a probability (\(\int r\,d\mu=\int_0^1a_0/a_0=1\)) with \(r\) bounded above and below, and Theorem~\ref{thm:cuD}(iv) applies with \(A(p)\,r\mu=rA\mu\). (c) is (b) with \(a_0=1\) a.e., which is forced when \(\tau^*_\sigma=\tau^*_\rho\) (uniform laws). \end{proof}

In the next proposition $\sigma$ denotes the density of the new measure with respect to volume; its density relative to $\mu$ is still $w=\sigma/\rho$.

\begin{proposition}[Relative entropy and angle in BV]\label{prop:cu6-4} Let \(\rho,\sigma>0\) a.e. with finite entropy and \(c\le w=\sigma/\rho\le C\). Let \(u=\tau^*_\rho\), \(\tilde u=\tau^*_\sigma\), \(m_1=\nabla\tilde u(A(\nabla u))\), \(m_2=\nabla u(A(\nabla\tilde u))\) and \(\cosh\theta=g^{-1}(\nabla u,\nabla\tilde u)/\sqrt{q(\nabla u)q(\nabla\tilde u)}\). (a) \(m_1m_2=\cosh^2\theta\), \(\int\rho m_1=1-\delta_1\) and \(\int\sigma m_2=1-\delta_2\), where \(\delta_1:=1-\int\rho m_1\in[0,1)\) and \(\delta_2:=1-\int\sigma m_2\). Along the arcs of \(\rho\), extending \(f=\bar{\tilde u}\circ X_\gamma\) by \(0\) on the left and \(1\) on the right, \(1-\int_0^1f'=f(0^+)+D^sf((0,1))+1-f(1^-)\), so \(\delta_1\) is the mean of the singular increments plus the trace defects at both ends (and symmetrically for \(\delta_2\)). Moreover \begin{gather*}
D_{\mathrm{KL}}(\sigma\Vert\rho)=\mathcal D(\sigma\Vert\rho m_1)+\mathcal D(\sigma\Vert\sigma m_2)+2\int\sigma\ln\cosh\theta,\\
\mathcal D(\sigma\Vert\nu):=\int\sigma\ln\frac{d\sigma}{d\nu}\ge-\ln\nu(\bar{\mathcal R}),
\end{gather*} so \(2\int\sigma\ln\cosh\theta\le D_{\mathrm{KL}}(\sigma\Vert\rho)+\ln(1-\delta_1)+\ln(1-\delta_2)\le D_{\mathrm{KL}}(\sigma\Vert\rho)\). (b) Lift \(\sigma\) to the arc space of an optimal current of \(\rho\): \(\hat\sigma=w(X_\gamma(h))\,dh\,d\Pi\). Let \(a_0,b_0\) be its marginal densities and \(I_\sigma=\mathrm{MI}_{\hat\sigma}(H;\Gamma)\). Then \(2\int\sigma\ln\cosh\theta\le I_\sigma\le D_{\mathrm{KL}}(\sigma\Vert\rho)\), and \(D_{\mathrm{KL}}(\sigma\Vert\rho)=I_\sigma+D_{\mathrm{KL}}(a_0\Vert1)+D_{\mathrm{KL}}(b_0\Vert1)\). \end{proposition}

\begin{proof}(a) \(\int\rho m_1=\int\nabla\tilde u(A)\,d\mu=\iint f_{\tilde u}'\,dh\,d\Pi\), exactly as in the proof of Theorem~\ref{thm:cuK}; and \(f_{\tilde u}\) rises at most from 0 to 1. The masses are \(>0\) because the gradients are timelike a.e. The two log density ratios on the right add up to \(\ln(\sigma/\rho)-\ln(m_1m_2)\), and since \(m_1m_2=\cosh^2\theta\), the angular term cancels the second logarithm. Integrability: \(F(\nabla u)\in L^1(\rho)\subset L^1(\sigma)\) and \(F(\nabla\tilde u)\in L^1(\sigma)\), and \(\int\sigma\ln m_1\le\ln(C\int\rho m_1)\) makes \(\int\sigma\ln\cosh\theta\) finite. The lower bound for \(\mathcal D\) is Jensen. (b) Let \(\rho_0=X_\#(a_0\otimes b_0\,dh\,d\Pi)\), a probability with density between two positive constants relative to \(\mu\). The current \(J''=\int b_0(\gamma)\llbracket \gamma\rrbracket{}\,d\Pi\in\mathscr J\) has \(J''_{\mathrm{ac}}=E[b_0(\Gamma)\mid X=x]\,A\mu=A(a_0(u)\nabla u)\,\rho_0\), so \(\tau^*_{\rho_0}=\phi_0\circ u\) by Theorem~\ref{thm:cuD}(iv). Its gradient is parallel to \(\nabla u\), so it makes the same angle \(\theta\) with \(\nabla\tilde u\). Then (a) for \((\rho_0,\sigma)\) gives \(2\int\sigma\ln\cosh\theta\le D_{\mathrm{KL}}(\sigma\Vert\rho_0)\). Data processing under \(X\) bounds this by \(D(\hat\sigma\Vert a_0b_0\,dh\,d\Pi)=I_\sigma\). Finally \(D(\hat\sigma\Vert dh\,d\Pi)=\int w\ln w\,d\mu=D_{\mathrm{KL}}(\sigma\Vert\rho)\), and the chain rule splits it. \end{proof}

For regular data the two propositions read as follows.

\begin{corollary}[The classical case]\label{prop:leaves}
Let $\rho,\sigma$ be continuous positive probability densities on $\bar\cR$, and suppose that $u=\tau^*_\rho\in C^2(\bar\cR)$ is a classical temporal solution (for smooth data this is Theorem~\ref{thm:Q1}, or Theorem~\ref{thm:D2} if $D=2$). Let $\Psi:[0,1]\times\Sigma_0\to\bar\cR$ be the flow of $A(du)$ from $\Sigma_0$. It is a $C^1$ diffeomorphism with $u(\Psi(s,y))=s$ and $\Psi^*(\rho\,d\mathrm{vol}_g)=ds\otimes\nu$, where $\nu$ is the flux probability of $\rho A(du)$ on $\Sigma_0$; moreover $S=0$, and the trajectories $X_\gamma$ are the curves $\Psi(\cdot,y)$, with $\Pi=\nu$. Put $w=(\sigma/\rho)\circ\Psi$.

(a) $\tau^*_\sigma=\phi\circ u$ for some $\phi$ if and only if $w(s,y)=a(s)\,b(y)$; then, normalizing $\int_0^1a=1$, $\phi(s)=\int_0^sa$. In particular $\tau^*_\sigma=\tau^*_\rho$ if and only if $\sigma/\rho$ is constant along the flow lines of $A(d\tau^*_\rho)$.

(b) If moreover $\tilde u=\tau^*_\sigma\in C^1(\bar\cR)$ is a temporal solution, then in Proposition~\ref{prop:cu6-4} $\delta_1=\delta_2=0$, $\rho m_1$ and $\sigma m_2$ are probability densities, and
\[D_{\mathrm{KL}}(\sigma\Vert\rho)=D_{\mathrm{KL}}(\sigma\Vert\rho m_1)+D_{\mathrm{KL}}(\sigma\Vert\sigma m_2)+2\int\sigma\ln\cosh\theta\,d\mathrm{vol}_g .\]
\end{corollary}

\begin{proof}
$\Psi$ is a diffeomorphism by the argument of Lemma~\ref{lem:Tadapt}(b), with $u$ in place of $T$. Write $\Psi^*d\mathrm{vol}_g=J\,ds\,dA_0$. The weak form of $\operatorname{div}(\rho A(du))=0$ says that $(\rho\circ\Psi)J$ does not depend on $s$; at $s=0$ it is the flux density $\nu_0$ of $\nu$. By Proposition~\ref{prop:cu5-4}, $S$ vanishes in $\cR^\circ$, and it does not charge the spacelike faces, so $S=0$; the arcs of a decomposition are then integral curves of the $C^1$ field $A(du)$, hence the curves $\Psi(\cdot,y)$.

(a) If $w=ab$ with $\int_0^1a=1$, then $\int b\,d\nu=1$ because $\sigma$ is a probability, and Proposition~\ref{prop:cu6-3}(a) applies. Conversely, if $\tau^*_\sigma=\phi\circ u$, then by Proposition~\ref{prop:cu6-3}(b) $u$ is the maximizer for the density $r\rho$, with $r=(\sigma/\rho)/a_0(u)$ continuous and positive. By Proposition~\ref{prop:cu5-4}, applied to $r\rho$, its defect vanishes, so $\operatorname{div}(r\rho A(du))=0$, that is, $\partial_s\bigl((r\circ\Psi)\nu_0\bigr)=0$. So $r\circ\Psi$ is a function $b(y)$ and $w=a_0(s)\,b(y)$. For $\phi=\mathrm{id}$ the uniform laws force $a_0\equiv1$.

(b) Test the equation of $u$ against $\tilde u-u$, which vanishes on both faces: $\int\rho m_1=\int\rho\,d\tilde u(A(du))=\int\rho\,du(A(du))=1$. Symmetrically $\int\sigma m_2=1$. The identity is that of Proposition~\ref{prop:cu6-4}(a).
\end{proof}

By Proposition~\ref{prop:cu6-4}(b), the leaves of $\tau^*_\sigma$ tilt away from those of $\tau^*_\rho$ only through the dependence, under $\sigma$, between the value of $\tau^*_\rho$ at a random point and the foot on $\Sigma_0$ of its trajectory; a relabeling of the leaves has no angular cost.

\end{document}